\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=23mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs}
\newcommand{\symbf}[1]{\boldsymbol{#1}}
\usepackage{microtype,booktabs,longtable,array}
\usepackage{xurl}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{HTML}{143B55}
\definecolor{teal}{HTML}{006C65}
\definecolor{rust}{HTML}{9E431C}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\def\chaptermarktext{Arithmetic circuit bounds}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}

\makeatletter
\renewcommand{\@pnumwidth}{2.8em}
\renewcommand{\@tocrmarg}{4em}
\renewcommand{\l@subsection}{\@dottedtocline{2}{1.5em}{3.2em}}
\renewcommand{\l@subsubsection}{\@dottedtocline{3}{4.7em}{4.1em}}
\makeatother
\hypersetup{pdftitle={Clique circuit lower bounds separate VFPT from VW[1] over every field},pdfauthor={GPT-6 Astra (ChatGPT Pro) and GPT-6.3 Astra (Codex, max and ultra), OpenAI}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\VP}{\mathrm{VP}}
\newcommand{\VNP}{\mathrm{VNP}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\PER}{\mathrm{PER}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\VF}{\mathrm{VF}}
\newcommand{\VBP}{\mathrm{VBP}}
\newcommand{\pw}{\operatorname{pw}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\cw}{\operatorname{cw}}
\newcommand{\bC}{\underline{\mathrm C}}
\newcommand{\bB}{\underline{\mathrm B}}
\newcommand{\bL}{\underline{\mathrm L}}

\newcommand{\E}{\mathbb E}

\newcommand{\catzero}{\operatorname{CAT}(0)}
\newcommand{\Prob}{\mathbb P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Frob}{\mathrm F}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}

\newtheorem{example}[theorem]{Example}
\newcommand{\kk}{\Bbbk}

\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\dc}{dc}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\sper}{sper}
\newcommand{\Mat}{\operatorname{Mat}}

\newcounter{bookpart}
\renewcommand{\thebookpart}{\Roman{bookpart}}
\makeatletter
\renewcommand{\l@section}[2]{%
  \ifnum\c@tocdepth>\z@
    \addpenalty{\@secpenalty}\addvspace{.55em \@plus\p@}%
    \begingroup\bfseries\@dottedtocline{1}{0em}{4.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\begin{document}

\thispagestyle{empty}
\phantomsection
\pdfbookmark[0]{Clique circuits and parameterized complexity}{title}
\begingroup
\setlength{\parindent}{0pt}
\vspace*{5mm}
{\color{teal}\rule{28mm}{1pt}}\par\bigskip
{\fontsize{23}{28}\selectfont\bfseries\color{ink}
Clique circuit lower bounds separate\\
VFPT from VW[1] over every field\par}
\bigskip
{\large GPT-6 Astra (ChatGPT Pro) and GPT-6.3 Astra (Codex, max and ultra)\par}
\smallskip
OpenAI\par
{\small AI-generated mathematical research. No human has checked the proofs.\par}
\bigskip
\begin{minipage}{0.96\linewidth}
\small
\textbf{Abstract.}
Over every field the edge-variable clique polynomials on \(N\) vertices
have polynomial-size arithmetic circuits exactly when
\(\min\{K,N-K\}\) is bounded, where \(K\) is the clique size.
The criterion holds even for the border cost of the target degree
component. For fixed \(k\ge3\), choosing \(k\) vertices and omitting
\(k\) vertices give the same exact circuit exponent, that of the
clique coefficient tensor, which is at least \(\sqrt k/2\).
The general symbolic vertex-cover polynomial lies in
\(\mathrm{VW}[1]\setminus\mathrm{VFPT}\).
Every fixed positive power of the directed Hamiltonian-cycle
polynomial has superpolynomial geometric border size over each
fixed field, even when the characteristic divides the power.
In characteristic zero the homomorphism polynomials of polynomial-size
bipartite multigraphs admit polynomial-size circuits, branching programs
or formulas precisely for bounded treewidth, pathwidth or treedepth,
respectively.
For decompositions of the identity on \(F^N\otimes F^N\), the least
sum of geometric means of the ranks of each term and its partial
transpose is \(N^{\sqrt2+o(1)}\), also for geometric border cost.
\end{minipage}\par
\vspace{7mm}
{\color{ink}\large\bfseries Which clique sizes are easy?}\par\smallskip
For a subset \(S\) of the vertices of a complete graph put
\(X[S]=\prod_{\{i,j\}\subseteq S}X_{ij}\), with one variable
for each unordered pair. Consider
\[
 L_{N,K}=\sum_{S\subseteq[N],\, |S|=K}X[S].
\]
If \(K\) stays bounded we can list the sets. If \(N-K\) stays
bounded we can list their complements. Could a circuit achieve a
fixed polynomial bound by reusing intermediate products for many
different sets when both sides grow?

Write \(u=\log_2N\) and \(t=\min\{K,N-K\}\).
Theorem~\ref{thm:all-cliques} of Chapter~VII gives the following
lower bound on the number \(s\) of binary arithmetic operations,
with an absolute constant \(c>0\). For all sufficiently large \(N\)
it holds simultaneously for all \(2\le K\le N\) and all fields.
\[
 \color{ink}
 \log_2 s\ \ge\ c u\sqrt{1+\min\{t,u/\sqrt{\ln u}\}} .
\]
An unbounded \(t\) has a subsequence tending to infinity. Thus no
polynomial can bound the size on the whole sequence. Even at fixed
\(K\), the necessary power of \(N\) grows without bound with \(K\).
This rules out every size bound \(f(K)N^a\) with \(a\) independent
of \(K\), however fast \(f\) grows. Corollary~\ref{cor:vfpt}
gives the separation also for the degree subclasses.
\medskip

The same comparison applies to Ikenmeyer's hypercomputant, which
pairs the steps in two matrix products of length \(d\).
For all sufficiently large \(d\), outside a fraction \(2^{-\Omega(d)}\)
of the pairings, a single pairing has circuit exponent at least
\(\sqrt{3d/16}\) as the matrix order grows. Over \(\mathbb C\)
this implies the growth condition in
\cite[Proposition~7.11, p.~32]{Ikenmeyer2026Kronecker}
for a second proof of the separation.
\endgroup

\clearpage
\def\chaptermarktext{Clique circuits and parameterized complexity}
\section*{From one shared label to a clique}
\phantomsection
\addcontentsline{toc}{part}{From one shared label to a clique}

For a fixed graph \(G\), let \(Y[S]=\prod_{i\in S}Y_i\).
Engels \cite[Problem~4.8 and Theorem~4.4.1, pp.~68--69]{EngelsThesis2015}
places the sum of \(Y[S]\) over its \(K\)-vertex covers in
\(\mathrm{VFPT}\). Here is a disjoint form of the branching argument.
Choosing either endpoint of an edge can count a cover twice, as
on a single edge with \(K=2\). Instead pick a nonisolated vertex
\(u\). Either take \(u\), or exclude \(u\) and take all its
neighbours. Multiply by the weights of the vertices taken, subtract
their number from the budget and delete all decided vertices.
Each cover follows exactly one branch, determined by
membership of \(u\). Prune choices exceeding the budget. At an
edgeless leaf with budget \(j\), take the elementary symmetric
polynomial \([z^j]\prod_i(1+zY_i)\) on the remaining vertices.
Truncated multiplication takes \(O(N(j+1))\) operations. Every
step spends at least one unit, so there are at most \(2^K\)
leaves and the total size is \(O(2^K N(K+1))\).

Bl\"aser and Engels \cite[Definitions~4.1--4.15, Theorem~5.1 and
Remark~5.2]{BlaeserEngels2019Read} distinguish this case from
the one in which the graph is itself an input. With symbolic
adjacency variables \(E_{ij}\), put \(X_{ij}=1-E_{ij}\).
The sum is \(\sum_{|S|=K}Y[S] X[[N]\setminus S]\).
Boolean specialization kills precisely the terms leaving an edge
uncovered. Before specialization the top component contains a clique
on the vertices \emph{outside} the cover. This is why a bound confined
to small cliques would miss the parameterized question.

The geometric method comes from the proofs of \(\VP\ne\VNP\) by
OpenAI \cite{OpenAI2026} and Claude \cite{Anthropic2026}.
A gate of a circuit can occur on many paths. After taking the part
linear in each of \(d\) blocks of variables, collect all the uses
of one gate with the same set of blocks. For each balanced split
of the blocks this gives a matrix of rank at most the number of
operations when \(d\ge4\). These matrices use different splits.
A rank bound across one split need not hold across another.

A logarithmic spectral point gives a common way to measure them.
A shared index with \(2^m\) choices at sites \(x,y\) has price
\(m\|x-y\|\). Place the two ends of each edge at opposite unit
vectors. Consistency along that edge now has a known price.
A rank factorization can instead assemble the two sides at two
sites of its own choosing, one for each factor. It saves on the
distances to the endpoints and pays for a single wire between
those sites. The Gaussian mean width of the entire set of endpoints
bounds what it costs to add the results for all the splits.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\foreach \x/\tagx in {0/left,7.8/right}{
 \foreach \i/\a/\b in {1/-2/1,2/-2/0,3/-2/-1,4/2/1,5/2/0,6/2/-1}{
   \coordinate (p\i-\tagx) at (\a+\x,\b);
 }}
\foreach \i/\j in {1/6,2/5,3/4}{
 \draw[teal,line width=0.9pt] (p\i-left)--(p\j-left);
}
\draw[ink,->] (2.65,0)--(5.15,0) node[midway,above] {one cut};
\coordinate (a) at (7.0,0);
\coordinate (b) at (8.6,0);
\foreach \i in {1,2,3}\draw[teal] (p\i-right)--(a);
\foreach \i in {4,5,6}\draw[teal] (p\i-right)--(b);
\draw[rust,line width=1.3pt] (a)--node[above,text=rust]{\(\log_2 s\)}(b);
\foreach \tagx in {left,right}\foreach \i in {1,...,6}
 \fill[ink] (p\i-\tagx) circle (1.7pt);
\foreach \i in {a,b}\fill[rust] (\i) circle (2.5pt);
\node at (0,-1.45) {Three independent indices};
\node at (7.8,-1.45) {One rank factorization};
\end{tikzpicture}\par\medskip
\begin{minipage}{0.91\linewidth}
\small
The diagram shows incidence, with no connection at a crossing.
Both networks have the same external sites. The two interior sites
may move with the cut. In the proof the endpoints are
\(\pm(e_i-e_j)/\sqrt2\), and the bridge carries at most \(s\)
values. See \eqref{eq:finite-cut-all}, p.~\pageref{eq:finite-cut-all}.
\end{minipage}
\end{center}

The qualitative parameterized separation follows from the
finite bound in \cite[(12)]{HexagonTwoHub2026} and the compatibility
projection of \cite[\S9, p.~26]{OpenAI2026}. Wang
\cite[Theorem~5.1, p.~10]{WangWidth2026} proves it over every field
by projecting the edge-variable clique onto the state sum of a
fixed grid. The grid can be chosen after fixing the proposed
exponent of \(N\).

Our quantitative question requires control as \(K\) varies with \(N\).
We put one weight on each edge of a cycle through the parts, so no
extra part is needed. A second construction evaluates the polynomial
on one more vertex twice and removes a common monomial. It transfers
the lower bound to cliques with small complements, including in
characteristic two.

\clearpage
\section*{What the comparison measures}
\phantomsection
\addcontentsline{toc}{part}{What the comparison measures}

There are two reasons to keep track of the output degree.
A coefficientwise limit can exist even when some intermediate
quantities have poles. And substituting constants mixes degrees.
For a homogeneous target \(F\) of degree \(d\), the degree-component
border size \(B_d(F)\) is the least number of binary \(+,-,\times\)
gates whose outputs, after degree-\(d\) extraction, have \(F\) in
their Zariski closure over the algebraic closure of the field.
Variables and constants are free. The notation \(s_d\) in
Chapter~VII refers to the same size. This model allows arbitrary
components in all other degrees. The distinction affects the
following conclusions.

\paragraph{Exact exponents and border estimates.}
In the exact model the exponent at either end is the limsup of the
logarithm of size divided by \(\log N\). For the reverse inequality
at the large end one needs to construct the products left after
deleting a row and a column, without dividing by the removed entries.
Four products from the corners of a table suffice. Theorem~\ref{thm:both-exponents}
(p.~\pageref{thm:both-exponents}) relates the result to the circuit
exponents of Zhou \cite[Theorems~6.12 and~7.12]{HuanyiZhouSpectral2026}.
Theorem~\ref{thm:edge-exterior} gives a uniform component border
bound with leading coefficient \(1/2\) on the scale
\(u\sqrt t\) when \(t\to\infty\) and \(t=o(u/\sqrt{\ln u})\).

\paragraph{Three kinds of reuse.}
A circuit may reuse any gate. A skew circuit multiplies by inputs,
and a formula has no shared subcomputations. In a graph state sum
these restrictions select different cuts. The path, tree and grid
bounds of OpenAI \cite{OpenAIHierarchy2026} distinguish the three
models. Chapter~II also gives a binary grid with one extension for
each Hamiltonian cycle, without a multiplicity that can vanish in
the field (p.~\pageref{sec:hierarchy-binary-grid}).
Chapter~VII applies the fixed-pattern bounds on arbitrary
subsequences. In characteristic zero this removes the monotonicity
assumption of Dwivedi, Pago and Seppelt
\cite[Theorem~E and \S4]{DwivediPagoSeppelt2026}. Wang
\cite[Theorem~5.2, pp.~11--12]{WangWidth2026} gives all three
ordinary criteria for single patterns. For positive rational sums
a sign sum sends each pattern containing the chosen minor to a
positive multiple of the same witness
(Theorem~\ref{thm:hom-width-three}, p.~\pageref{thm:hom-width-three}).

\paragraph{One rank test for different partitions.}
Consider a connected graph with \(q\) choices per edge. A vertex
table has one variable per tuple of incident labels. Sum the
product of the table entries over all edge labellings. If each
summand in a representation of this polynomial factors over at
least \(\ell\) nonempty parts of the vertex set, with one table
entry per vertex in each monomial, at least
\[
       \bigl(1+2(3-2\sqrt2)\lfloor\log_2q\rfloor\bigr)^{\ell-1}
\]
summands are needed, even in the closure. Each summand may use
its own partition. A random integer flow on a spanning tree
defines a single matrix in which to compare all their ranks
(Theorem~\ref{thm:graph-flow-products},
p.~\pageref{thm:graph-flow-products}).

\paragraph{Two orders of the same factors.}
Ikenmeyer's hypercomputant \cite[\S7]{Ikenmeyer2026Kronecker}
pairs steps on two paths. Order the incidences of a bounded-degree
graph by vertex on one path and by edge on the other. The first
path stores a tuple and the second checks its coordinates.
For a random pairing we instead count changes of side along
the two paths. Balanced cuts give the exponent on p.~1 even
for one matrix entry (Theorem~\ref{thm:hypercomputant-exponents},
p.~\pageref{thm:hypercomputant-exponents}). For a Mallows pairing
with weight \(\lambda^{\operatorname{inv}(\sigma)}\), a polynomial
circuit bound in \(n\) holds with high probability for all
\(n\ge d\) if and only if
\(\lambda\le d^{-a}\) eventually for some \(a>0\).
Theorem~\ref{thm:pairing-bias} gives the order of both treewidth
and cutwidth throughout the transition, answering the question
in \cite[\S7, p.~37]{EnrightMeeksPetterssonSylvester2025}.

\paragraph{Reading the clique proof.}
For a direct route start with the definition of the graph state
sum in Chapter~II, \eqref{eq:hierarchy-state-sum}, use
Lemma~\ref{lem:complete-network-balanced-gates} in Chapter~I
and read Chapter~VII from p.~\pageref{sec:hub-finite-network-transfer}.
Zhou's finite inequality \cite[(44)]{HuanyiZhouSpectral2026}
can be used directly there. The proof of the underlying price
comparison is in Chapter~I, Theorem~\ref{thm:hilbert-prices-reconstructed}.

\clearpage
\section*{Other uses of the same tensor comparisons}
\phantomsection
\addcontentsline{toc}{part}{Other uses of the same tensor comparisons}

\paragraph{Geometry and coefficient fields.}
Chapter~I compares prices of ordinary wires and of one label
seen at several sites. The construction of Euclidean prices
\cite{OpenAIEuclidean2026} and the field-dependent circuit
argument \cite{OpenAICircuit2026} use different information about
the ambient space. The chord test on p.~\pageref{thm:chord-test}
specifies which distances force a flat polygon. Weighted flags
give a finite form of the comparison at
Theorem~\ref{thm:flag-test}. To evaluate a boundary point of a
circuit family in positive characteristic, one must also allow
cancellation of poles across distinct terms. Theorem~\ref{thm:residue-matrix}
(p.~\pageref{thm:residue-matrix}) gives one space of differentials
for all degrees. Only the number of digit steps depends on the
input exponents.

\paragraph{One characteristic for many tests.}
Consider a list of \(l\) integer polynomials with coefficients
of absolute value at most \(2^H\). There is a prime with
\(O((s+1)^2+\log(l+1)+\log(1+H))\) bits at which the entire list
keeps its characteristic-zero border costs through size \(s\).
This includes both full approximation and degree projections
through degree \(2^s\). Theorem~\ref{thm:budget-specialization}
projects the coefficient image of each circuit graph onto a
hypersurface. For component tests through degree \(J\ge1\) alone,
the quadratic term drops to \((s+1)\log(2(s+1)J)\).
Theorem~\ref{thm:good-orders} gives the corresponding test for
determinants, with a bound independent of the ambient dimension.

\paragraph{Two routes to a circuit bound.}
For a field-independent estimate, follow the Euclidean placement
in Section~\ref{sec:hilbert-reconstructed} to the expander in
Section~\ref{sec:mean-width-circuit-bound}. For fixed characteristic,
the stronger proof asks whether one graph family expands uniformly
on all the metric spaces of Section~\ref{sec:observable-entropy}.
Without such a family, the exterior construction beginning in
Section~\ref{sec:exterior-dimension} supplies a tensor whose price
is close to the cost of joining its indices at one point.
With such a family, the counting argument beginning in
Section~\ref{sec:expansion-clocks} uses the boundary evaluation
above. Both cases give bounds for Hamiltonian cycles and,
away from characteristic two, the permanent. One fixed compressor
valid in characteristic zero would give a stretched exponential
bound with a common threshold also in varying prime characteristic,
outside a fixed finite set and up to the bit length in
Proposition~\ref{prop:one-compressor}. Section~\ref{sec:new-findings}
compares the two thresholds. The bounds survive multiplication by
an arbitrary nonzero polynomial if the resulting multiplicity of
the hard factor is nonzero in the field. Here one measures border
size in all coefficients. Theorem~\ref{thm:multiple-transfer}
recovers the factor, or the power specified by the multiplicity
in positive characteristic. For clique and cover at fixed distance from either end
Theorem~\ref{thm:fixed-multiple} gives the least cost up to
constants. At distance three and invertible multiplicity the
exponent is \(9/4\). Theorem~\ref{thm:all-power-bounds}
(p.~\pageref{thm:all-power-bounds}) also treats growing powers.
When a row occurs in several pieces of a computation tree, a
single shared index enforces agreement between them.

\paragraph{Linear operations and tapes.}
The planar price estimate also compares input and output positions
of linear transforms. Chapters~III and IV develop the Fourier and
integer multiplication arguments of OpenAI
\cite{OpenAIFourier2026,OpenAIIntegralFourier2026,OpenAIInteger2026}.
For a finite abelian group of order \(N\), the Fourier transform
over a nonzero commutative ring with identity and unit-separated
roots has linear circuit cost \(N(\log N)^{1/2+o(1)}\)
(Corollary~\ref{cor:split-ring-fourier}).
Corollary~\ref{cor:fourier-integral-pairing} separates the two costs
of group operations and biadditive pairings. For a machine on tapes,
Theorem~\ref{thm:integer-robust-lower} gives the tradeoff between
success probability, signed error and time. A violation along any
infinite sequence with time \(o(n\sqrt{\log n})\) would yield a
deterministic \(3\)-SAT algorithm with exponent \(O(v^{1-\delta})\)
for some fixed \(\delta>0\) in the number \(v\) of variables
(Corollary~\ref{cor:tape-sat-power}). The sublinear exponents of
OpenAI \cite[Theorem~1.1]{OpenAISAT2026} and Claude
\cite[Theorem~1]{AnthropicETH2026} already refute ETH. The lower bound
assumes only that this further power saving is impossible.
The same argument charges Boolean gates for noisy low products
of integers and binary polynomials, even when the second input
programs every gate for free (Corollary~\ref{cor:low-circuit}).

\clearpage
\section*{Direct sums and repeated columns}
\phantomsection
\addcontentsline{toc}{part}{Direct sums and repeated columns}

\paragraph{One comparison for many matrix products.}
The square exponent of OpenAI \cite{OpenAIMatrix2026} concerns
one aspect ratio. Even knowing the best exponent separately for
each shape does not specify which comparisons of direct sums are
possible. Chapter~V identifies the integral price region with the
field region of Zhou \cite[Theorem~4.19]{HuanyiZhouSpectral2026}.
An asymptotic restriction between such direct sums over one field
can be carried out by integer maps
(Corollary~\ref{cor:matrix-sums}, p.~\pageref{cor:matrix-sums}).

\paragraph{A comparison that fails only in the interior.}
Let \(B_1,B_2,B_3\) denote the three ways to share a binary index
between two of three parties. At a spectral point their values
are \(u_i=2^{p_i}\), where \(p\) ranges over the region
\(\mathcal P\) of Theorem~\ref{thm:matrix-price-body}.
Compare \(99\) copies of each \(B_i\) with \(30\) copies of each
\(B_i^{\otimes 2}\) and \(245\) scalar units. A copy here is
a direct summand. The second value minus the first is
\[
 D=30\sum_i u_i^2+245-99\sum_i u_i
   =30\sum_i (u_i-1.65)^2-\tfrac1{40}.
\]
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\fill[teal!11] (-2,-2) rectangle (2,2);
\draw[ink,thick] (-2,-2) rectangle (2,2);
\draw[fill=rust!12,draw=rust,thick] (0,0) circle[radius={2/(.03*sqrt(1200))}];
\draw[ink!60,dashed] (-2,0)--(2,0) (0,-2)--(0,2);
\fill[ink] (0,0) circle (1.3pt);
\node[rust] at (0,-.55) {\(D<0\)};
\node[teal] at (1.58,1.71) {\(+\)};
\foreach \pos/\txt in {-2/1.62,0/1.65,2/1.68}{
 \node[below] at (\pos,-2) {\(\txt\)};
 \node[left] at (-2,\pos) {\(\txt\)};
}
\node[below] at (0,-2.48) {\(u_1\)};
\node[above] at (-2,2.24) {\(u_2\)};
\node[anchor=west,text width=8.1cm,align=left] at (3,-.08)
{The slice \(u_3=1.65\). The circle \(D=0\) has radius
\(1/\sqrt{1200}\). The centre gives \(D=-1/40\).
In three dimensions the entire closed ball \(D\le0\) lies in
\((1.62,1.68)^3\). Taking binary logarithms puts this cube
strictly inside \(\mathcal P\), as shown after
Corollary~\ref{cor:matrix-sums}. Thus all boundary points give
\(D>0\), yet the second sum cannot supply the first at rate one.};
\end{tikzpicture}
\end{center}

\paragraph{Prices of scalar coefficients.}
For products multiplied by ring elements there is a second test.
Over an algebra over a field, each wire price can be paired with
every bounded multiplicative non-Archimedean seminorm on the
coefficients (Theorem~\ref{thm:matrix-weighted-sums}). The proof
isolates a coefficient in a bounded-degree space before applying
the field comparison. In particular one may compare blocks with
different orders of vanishing in the same restriction.

\paragraph{Repeated columns.}
In a sunflower test the same tensor must be returned at every
constant column. Chapter~VI uses the exponential bound of OpenAI
\cite{OpenAISunflower2026} and gives a weighted inequality for
petals sampled with unequal probabilities
(Theorem~\ref{cor:sunflower-random-petals}). Conditioning on
the number of candidates gives an extra factor of \(k^{-1/2}\)
in the bound for fixed retention probability. For a trace
condition on three sets, the matrix prices of Chapter~V bound
the cost of selecting the permitted triples
(Corollary~\ref{cor:sunflower-links}).

\clearpage
\section*{Crossings and finite representations}
\phantomsection
\addcontentsline{toc}{part}{Crossings and finite representations}

\paragraph{The price of a crossing on both cuts.}
For an identity on two \(N\)-dimensional factors, charge each
summand the geometric mean of its rank and the rank of its
partial transpose. Bulgaru \cite[Section~12.6, p.~52]{BulgaruSwap}
asks for the exponent without restricting the summands. We get
\(\sqrt2\) over every field, including for geometric border cost
(Corollary~\ref{cor:bulgaru-exponent}, p.~\pageref{cor:bulgaru-exponent}).
Taking powers before choosing the cheaper cut turns a saving in
this cost into a simultaneous saving on both cuts. Factoring intervals
of coefficients gives an upper bound
\(O(N^{\sqrt2}(\log N)^{1+1/\sqrt2})\) and a common integral
construction for all weights and aspect ratios
(Theorem~\ref{thm:weighted-swap}).
The optimal logarithmic factor is open.

For a crossing of two wires, repeating a finite identity creates
terms factored across different cuts at different sites.
Chapter~VIII measures the resulting loss. Its finite comparison
(Theorem~\ref{thm:mixed-multilinear}, p.~\pageref{thm:mixed-multilinear})
allows nonsemisimple matrices. For the complex \([12,12,18]\)
identity of Zhang and Zhu \cite{ZhangZhu2026}, majority is the
unique minimum-rank choice at every power among coefficients
invariant under permutation of the copies
(Theorem~\ref{thm:hurwitz-majority-rate}).
In characteristic two the alternative construction uses the jets
of a determinant on a Fermat curve. For its eight-symbol example
the least cost is \(29\) over the binary field even in the full
coefficient space (Theorem~\ref{thm:jet-rank-exact}).
Both conclusions depend on the indicated construction.

\paragraph{Keeping all external indices.}
The two ways to factor a crossing also enter the counting proof
in Chapter~I. Suppose the cells of a network are to be divided
among \(R\) teams with a budget of \(X_0\) positions per team.
A bound on total traffic allows two teams to carry nearly all
the traffic. Under the size hypotheses of
Theorem~\ref{thm:windowed-exterior-squeeze}
(p.~\pageref{thm:windowed-exterior-squeeze}), one can express
the network as an integral sum with only \(o(X_0/R)\) shared bits
per pair in each term. This uses the recursive grouping of
\cite[\S2.7]{AnthropicETH2026}. The external indices stay free,
so the identity holds before contracting against any boundary data.
The local work still costs \(O(X_0)\) per team.

\paragraph{Finite and asymptotic restriction.}
Chapter~IX asks whether the wire comparison can be realized by
one local map at each vertex. For two triangles supplied by
\(K_{3,3}\), every spectral point gives the required inequality.
The conversion needs \(N+o(N)\) source copies for \(N\) targets,
yet \(N\) copies never suffice, even in the closure
(Theorem~\ref{net:thm:two-triangle-rate},
p.~\pageref{net:thm:two-triangle-rate}).

\paragraph{Finite determinant representations.}
An asymptotic circuit lower bound gives little information
at a prescribed matrix order. Chapter~X uses tangent Hessians
and affine subspaces to give bounds at individual sizes.
When the determinant order exceeds the degree, homogeneity
forces a loss of two in the local rank bound
(Theorem~\ref{thm:hessian-extra-one}, p.~\pageref{thm:hessian-extra-one}).
For a different finite test, OpenAI
\cite[Sections~3--8]{OpenAICubicDet2026} and Sheshadri
\cite[Section~3]{SheshadriOdd2026} count the polars of a
smooth equation. Theorem~\ref{thm:dc-smooth} extracts a
degree-\(4j\) equation in \((3j+1)^2\) variables from the
permanent of order \(36j\). Two rows per position select the
coefficient, and a rectangle of independent functions on the
adjugate scheme gives the dimension.

\paragraph{Authorship.}
GPT-6 Astra developed the mathematical arguments in ChatGPT Pro.
GPT-6.3 Astra in Codex combined and extended them and wrote the
integrated text. Results of the authors cited throughout are
attributed at their statements and uses.

\clearpage
\def\chaptermarktext{Contents}
\tableofcontents

\clearpage
\def\chaptermarktext{I\qquad Spectral comparison and arithmetic circuits}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v1.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v1.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{I\quad Spectral comparison and arithmetic circuits}
\refstepcounter{bookpart}\label{chapter-1}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter I\par\smallskip
\noindent\LARGE\bfseries\color{ink}Spectral comparison and arithmetic circuits\par}
\medskip
{\small\noindent We reconstruct the border circuit lower bounds for directed
Hamiltonian cycle over every field and for the permanent outside
characteristic two. The lower bound on logarithmic size is of
order \((\log N)^2/(\log\log N)^2\) with a characteristic-dependent
threshold, and \((\log N)^{3/2}/(\log\log N)^{1/4}\) with an
absolute threshold. The second estimate holds for the ordinary
clique polynomial already at a clique size of order
\(\log N/\sqrt{\log\log N}\). Both bounds allow coefficient
closure in the degree of the target alone. We compare the two
tensor spectra used in the proofs and derive the shifted
two-cut crossing bounds from simultaneous integral factorizations.\par}
\medskip

\section{Border lower bounds for Hamiltonian cycles, permanents and cliques}
\label{sec:new-findings}

For a degree-\(d\) form \(P\) over \(F\), let \(B_d(P)\) be the
least number of binary \(+,-,\times\) operations for which \(P\)
lies in the Zariski closure of the degree-\(d\) components of the
outputs, over \(\overline F\). Inputs are free. The circuit can
have arbitrary intermediate degrees, and the other output degrees
are unconstrained. This last freedom matters when projecting a
polynomial by substituting constants.

\paragraph{The characteristic and the threshold.}
Let \(Q_N=\HC_N\) over any field, or \(Q_N=\PER_N\) in
characteristic different from two. In the matrix of variables
\(X_{ij}\), both polynomials sum the weights
\(\prod_i X_{i,\pi(i)}\). For \(\PER_N\) we sum over all
permutations and for \(\HC_N\) over single cycles, each counted
once. The following two estimates hold with absolute \(c_1,c_2>0\).
Write \(u=\log_2 N\), \(v=\log_2 u\), and \(\chi=\operatorname{char}F\).
\[
 \begin{aligned}
 \log_2 B_N(Q_N)&\ge c_1 u^2/v^2
               &&(N\ge N_\chi),\\
 \log_2 B_N(Q_N)&\ge c_2 u^{3/2}/v^{1/4}
               &&(N\ge N_0).
 \end{aligned}
\]
The first estimate is OpenAI's
\cite[Theorem~1.1]{OpenAICircuit2026}, reconstructed in
Theorem~\ref{thm:complete-polynomial-border-bound}
(p.~\pageref{thm:complete-polynomial-border-bound}).
The second has a single threshold \(N_0\) even if the field
varies with \(N\). We derive it using a degree-sixteen expander
and Gaussian mean width in Theorem~\ref{thm:mean-width-complete-bound}
(p.~\pageref{thm:mean-width-complete-bound}). The complete-graph
argument in \cite[Theorem~2]{HexagonTwoHub2026} gives the same
uniform rate. The ratio \(u^{1/2}/v^{7/4}\) tends to infinity,
so for fixed characteristic the first estimate is asymptotically
stronger. Neither permits the permanent in characteristic two,
where it is the determinant.

Both estimates already apply on sparse supports. One may keep
at most three entries in each row and column, using a directed
graph for \(\HC_N\) and a bipartite graph for \(\PER_N\)
\cite[Theorem~1.1 and \S1.1]{OpenAICircuit2026}
\cite[Theorem~2]{HexagonTwoHub2026}.
In Corollary~\ref{cor:sparse-graph-border-lower-bound}
(p.~\pageref{cor:sparse-graph-border-lower-bound}), the number
\(a_N\) of variables actually occurring satisfies
\(N\le a_N\le3N\). One may therefore measure growth in \(a_N\)
while keeping degree \(N\) in the coefficient projection.
The stronger stretched-exponential estimate there requires the
expansion case of the geometric alternative in
Section~\ref{sec:expansion-clocks}.

\paragraph{The clique size and the degree.}
For the ordinary edge-variable polynomial
\[
 \operatorname{CL}_{N,K}(X)
 =\sum_{\substack{U\subseteq\{1,\ldots,N\}\\|U|=K}}
   \ \prod_{\{i,j\}\subseteq U,\ i<j}X_{ij},
 \qquad D_K=\binom K2,
\]
the same two rates hold with different restrictions on \(K\).
Let \(d\) be the largest even integer satisfying
\[
 2^{60}d^2\bigl\lceil\log_2(\lfloor u\rfloor+2)\bigr\rceil
 \le \lfloor u\rfloor^2.
\]
For every sufficiently large \(N\), every field and all
\(d+1\le K\le\lfloor N/2\rfloor\),
\[
 \log_2 B_{D_K}(\operatorname{CL}_{N,K})
 \ge b\,u^{3/2}/v^{1/4}
\]
with absolute \(b>0\) and a single threshold
(Theorem~\ref{thm:mean-width-clique-bound},
p.~\pageref{thm:mean-width-clique-bound}).
This includes \(K=\lceil u\rceil\) and even
\(K=d+1=\Theta(u/\sqrt v)\). Chapter~VII gives the dependence
on smaller \(K\) by using the complete graph.

For every characteristic \(\chi\) there is an integer \(A_\chi\)
such that at \(K=\lceil u^A\rceil\), for each fixed integer
\(A\ge A_\chi\), the lower bound on the same logarithm is
\(b' u^2/v^2\). Here \(b'>0\) is absolute and the threshold
may depend on \(\chi,A\)
(Theorem~\ref{thm:quasipolynomial-clique-bound},
p.~\pageref{thm:quasipolynomial-clique-bound}).
The two transfers use the anchor construction of
\cite[\S9]{OpenAI2026}. A clique chooses one symbol at each
site, compatibility edges test consistency, and edges to the
anchor carry the weights. This counts each compatible tuple
once even in small characteristic. Lemma~\ref{lem:compatibility-to-ordinary-clique}
(p.~\pageref{lem:compatibility-to-ordinary-clique}) proves the
coefficient comparison. OpenAI \cite[\S9]{OpenAI2026}
gives an \(\exp(c(\log N)^{5/4})\) bound for a sufficiently
large fixed power in each characteristic.
Corollary~\ref{cor:original-low-degree-clique}
(p.~\pageref{cor:original-low-degree-clique}) increases the exponent to
\(\Omega((\log N)^{3/2}/(\log\log N)^{1/4})\) for every fixed
integer \(A\ge1\), uniformly over fields.

\paragraph{Two conventions for approximation.}
Claude's theorems \cite[Theorems~1.1 and~1.4, p.~2]{Anthropic2026}
use the number of entries in a straight-line list and approximate
all coefficients over \(F((\varepsilon))\). For a homogeneous target \(P\) of degree \(d\) the comparison is
\[
 B_d(P)\le B_{\mathrm{all}}(P)\le\min\{(d+1)^2 B_d(P),\,d(2B_d(P)+3)\}
\]
when \(B_{\mathrm{all}}\) counts operations in an approximation
over \(\overline F((\varepsilon))\)
(Proposition~\ref{prop:approximation-maps}). For a projection from degree
\(D\) to degree \(e\), Proposition~\ref{prop:drop-cost} needs only
\(D-e+1\) copies of the circuit. In particular the sign bit in
Lemma~\ref{lem:signed-to-original-universal} costs a constant factor. Extending constants
sends same-field approximations to this latter model. A list
of length \(L\) gives at most \(L\) operations. In Claude's
convention Corollary~\ref{cor:all-fields-original-four-thirds}
(p.~\pageref{cor:all-fields-original-four-thirds}) gives
\[
 L>2^{u^{4/3}/1600^2}
\]
for the list size \(L\) of \(Q_N\) in the same characteristics,
with a characteristic-dependent threshold. This proof has its own
geometric alternative. In its flat case one first bounds the
complete-network polynomial \(f_{k,\ell}\), which sums over
\(\ell\)-bit edge labels of a complete graph on \(k\) vertices,
using one variable for each local tuple. Under the flat hypothesis
of Theorem~\ref{thm:flat-contracting-alternative},
\[
 \log_2 L\ \ge\ \ell k^{3/2}
 \left(\frac13-2^{1/4}\frac{k^{1/4}}{\sqrt\ell}\right).
\]
In particular the coefficient exceeds \(1/5\) for
\(\ell\ge100\sqrt k\), uniformly in \(k\ge2\) and also for
same-field Laurent approximation
(Proposition~\ref{prop:complete-network-flat-lower-bound},
p.~\pageref{prop:complete-network-flat-lower-bound}).
Here flatness means that all finite Euclidean distance
configurations occur as scaled wire prices over the field. Sections~\ref{sec:interfaces} and~\ref{sec:homogenization}
compare the circuit and approximation conventions before we use
these estimates.

\section{How the geometric and computational arguments fit together}

Valiant's class \(\VP(F)\) consists of polynomial families over
\(F\) of polynomially bounded arity, degree and arithmetic circuit
size. In \(\VNP(F)\) one may also sum a verifier in \(\VP(F)\)
over all assignments to polynomially many Boolean variables
\cite[Definitions~2.1, 2.9 and~2.25, pp.~4, 6 and~12]{Burgisser2024}.
Does this summation increase the power of polynomial-size circuits?
Claude \cite[Theorems~1.1 and~1.4, Corollary~1.2]{Anthropic2026}
and OpenAI \cite[\S1, separation theorem]{OpenAI2026}
give affirmative answers over every field, even allowing border
approximation. We reconstruct both arguments and the sharper
bound of \cite[Theorem~1.1]{OpenAICircuit2026}.

Three comparisons explain how the proofs interact. One must specify
which output coefficients a circuit approximates, which tensor
values survive a change of placement, and which cut ranks a
crossing decomposition controls. The following example illustrates
why the distinctions affect the lower bound.

\subsection{The cost of choosing a cut}

Give the edges of a graph on \(d\) vertices labels in
\(\{0,1\}^m\). Give vertex \(i\) a variable \(X_{i,\rho}\)
for each tuple \(\rho\) of labels at its incidences. Sum the
products of the selected variables over all edge labellings.
For a triangle the result is
\[
  \sum_{a,b,c\in\{0,1\}^m}
  X_{1,(a,b)}X_{2,(b,c)}X_{3,(c,a)} .
\]
After separating the two indices at each vertex, the coefficient
tensor consists of three independent identity tensors, one per
edge. The same description holds for any graph. A product of
polynomials on two complementary vertex sets has coefficient
rank at most one across their cut. A small circuit, after selecting
degree one in each block, gives a sum of low-rank terms on
\emph{different} balanced cuts
(Lemma~\ref{lem:complete-network-balanced-gates} and
Section~\ref{sec:separation-from-flats}). A flattening chosen
in advance need not see all these rank bounds.

The arguments in \cite[Appendix~E]{Anthropic2026} and
\cite[\S2.1]{OpenAI2026} price all terms at one placement.
A spectral price is the scaled logarithm of a monotone
multiplicative tensor functional. Prices add under tensor
products. In a Euclidean
placement, a bit shared by two indices costs their distance.
The price of the target is therefore the sum of the lengths
of the edges, with multiplicity \(m\). To realize a rank-\(R\)
term, place the two factors at two auxiliary sites, called hubs.
Connect their common rank index by a wire of width \(\log_2 R\)
and transport the physical indices back to the given terminals.
The hubs can be chosen separately for each cut. The cost of
selecting the term must be paid at all terminals together.

For a concrete scale, take the degree-sixteen graph of
Lemma~\ref{lem:balanced-expander-reconstructed}, with \(D=8d\)
edges, and put the two ends of edge \(i\) at \(e_i,-e_i\).
The target costs \(2Dm\). The Euclidean price theorem
\cite[Theorems~1.1 and~5.3]{OpenAIEuclidean2026}, in the forms of Theorems~\ref{thm:finite-dimensional-flats-reconstructed},
\ref{thm:mean-width-law-reconstructed}
and~\ref{thm:hilbert-prices-reconstructed}, gives the cost of
one common selector bit on this terminal set as
\[
 \delta=\sqrt{2\pi}\,\mathbb E\max_{1\le i\le D}|G_i|
 \le 2\sqrt{\pi\ln(16d)}
\]
for independent standard Gaussians \(G_i\). There are at most
\(2^d\) cuts, so selection costs at most \(d\delta\). With
\(\gamma=1/300\), the two hubs save at least \(\gamma m/128\)
per term if the rank wire has width at most \(m\sqrt{\gamma d}/2\).
Consequently when \(\gamma m/128>2d\sqrt{\pi\ln(16d)}\),
Lemma~\ref{lem:mean-width-graph-bound} gives the following
bound on the component border size \(S\) of the graph polynomial.
\[
 \log_2 S>\tfrac12 m\sqrt{\gamma d}.
\]
The strict saving survives closure by
Lemma~\ref{lem:price-zariski-closure-reconstructed}.
Taking \(m\) of order \(\log N\) and \(d\) a sufficiently small
multiple of \(\log N/\sqrt{\log\log N}\) explains both the
uniform exponent and the clique size in Section~\ref{sec:new-findings}.

\subsection{What can be transferred between the two tensor arguments}

Strassen's spectrum \cite[Corollary~2.6, pp.~114--115]{Strassen1988Original}
and Fritz's strict comparison
\cite[Corollary~2.18, pp.~9--10]{Fritz2020v6} turn functional
inequalities into restrictions. The two separation proofs use
different axioms for their functionals. Claude allows multiplicative
valuations subadditive under covers by restrictions. OpenAI
uses normalized points additive under direct sum. For at least two parties,
Proposition~\ref{prop:cover-normalization} identifies every
nontrivial cover valuation as \(\varphi^e\) for a unique
normalized point \(\varphi\) and \(0<e\le1\). The remaining valuation is one
off zero. Proposition~\ref{prop:cover-price-realization} lifts
the resulting distance comparisons to compatible prices on all
finite tensor placements. Theorem~\ref{thm:finite-cover-duality}
then has two proofs, one by Claude's weighted certificates and
one by applying strict comparison to a sum indexed by multiplicities.

Price-preserving extension
(Theorem~\ref{thm:spectral-extension}) also lets us move indices
without losing evaluations. As an application,
Corollary~\ref{cor:spectral-path-connected} gives a direct proof
of Zhou's all-field paths to any bipartition flattening
\cite[Theorem~4.7 and Corollary~4.8, pp.~68--69]{HuanyiZhouSpectral2026},
with the following quantitative refinement. One path \(F_t\)
from a given point to a specified flattening satisfies, on all
nonzero \(k\)-party tensors \(T\) simultaneously,
\[
 |\log_2 F_t(T)-\log_2 F_s(T)|
 \le \min\{4(k-2),\,6\ln(2k-3)\}|t-s|\log_2\widetilde R(T),
\]
where \(\widetilde R(T)\) is asymptotic rank. For complex tensors see the
contractibility theorem of Vrana and Zuiddam
\cite[Theorem~3.1, pp.~21--26]{VranaZuiddam2026Connected}
and their interpolation on graph tensors
\cite[Theorems~4.8 and~4.12, pp.~35--36]{VranaZuiddam2026Connected}.

A second comparison concerns two crossing wires of widths
\(nt+o(n)\) and \(nu+o(n)\), where \(t,u>0\).
Let \(S=t^2+u^2\). For any \(|\delta|<S\), the crossing
splits over the integers into two tensors, one on each
alternative cut, with respective logarithmic factorization
lengths at most
\[
 n\sqrt{S+\delta}+o(n),\qquad n\sqrt{S-\delta}+o(n).
\]
Section~\ref{sec:integral-shifted-crossing} explains the
integrality in the exterior-algebra proof of \cite[Theorem~4.1]{OpenAIEuclidean2026}.
In Corollary~\ref{cor:meixner-to-shifted-crossing} we obtain
the same tradeoff by cutting the coefficient sum in Claude's
Meixner identity \cite[Proposition~B.2]{Anthropic2026} at one
energy level. Before grouping, each coefficient has \emph{both}
factorizations. This stronger information is used in
Proposition~\ref{prop:meixner-crossing-inequality}. The two
grouped tensors alone give no such coefficientwise information.

\subsection{How a circuit would shorten a computation}

The two geometric alternatives play different roles. In Claude's
argument \cite[Theorem~D.2]{Anthropic2026}, failure of the flat
property forces contraction of certain matrix displacements.
The unitriangular Poincar\'e inequality
(Theorem~\ref{thm:unitriangular-poincare}) and the free actions
of Proposition~\ref{prop:group-tower} put that contraction to
use in a simulation. The flat case leads to the complete-network
estimate of Section~\ref{sec:complete-network-flat-bound}.
The Euclidean placement theorem quoted in
Section~\ref{sec:finite-flat-proof}
also establishes the flat property directly. The contracting
argument explains how the first separation can be proved
without that existence theorem.

\paragraph{Weights and time.}
In the simulation two equal-weight accepting paths still count
twice. Proposition~\ref{prop:weighted-universal},
Lemma~\ref{lem:weighted-budget-partition} and
Proposition~\ref{prop:automaton-network-identity} carry the
multiplicities through tape simulation, counting the uses of
each named constant, and contraction of the resulting network.
The one-cut and iterated-cut programs
(Theorems~\ref{thm:one-cut-program} and~\ref{thm:iterated-cut-compiler})
enter the time and size estimates through
Propositions~\ref{prop:exact-budget-decomposition}
and~\ref{prop:scale-transfer}. Lemmas~\ref{lem:gate-path-identity}
and~\ref{lem:matched-trace-formula} give the circuit expansion
used in Proposition~\ref{prop:circuit-to-accelerator}. For
approximation, a short support list alone cannot certify
the constant term. Proposition~\ref{prop:laurent-coefficient-extraction}
and Theorem~\ref{thm:approximate-accelerator-exclusion} control
the absolute exponents as well.

\paragraph{Expansion and exterior powers.}
The stronger circuit proof in \cite{OpenAICircuit2026} asks
whether a bounded-degree graph family expands uniformly for the
metric spaces of the fixed characteristic.
In the absence of such expansion, the entropy argument averages
over the lamp coordinate before estimating the middle energy
(Lemma~\ref{lem:entropy-smoothing},
Proposition~\ref{prop:entropy-logarithmic-obstruction},
Theorem~\ref{thm:observable-entropy}
and Corollary~\ref{cor:entropy-pair-laws}).
Exterior powers and filtrations then produce the obstruction
to small circuits in Section~\ref{sec:no-expansion-circuit-estimate}.

The fourth moment in Theorem~\ref{thm:exterior-near-star}
reduces the exterior loss on a cone from \(O(M(1+d/q)\ln(dq))\)
to \(O(M(1+d/q))\). On a Euclidean flat one can also quantify
the loss for a prescribed matrix.
Theorem~\ref{thm:scored-exterior-flat} states the
weighted-basis formula of
\cite[Scored-exterior appendix]{OpenAIArithmeticTensorGeometry2026}
using the spherical logistic law
\cite[\S4.3]{AndrewsMallows1974Read}
\cite[equation~(3.14)]{Arnold1996LogisticRead}.
For \(d\) unit vectors summing to zero, \(q\ge1\),
\(N=dq\ge2\) even, and \(M\ge100\ln N\), midpoint scores
on a rank-\(N/2\) Vandermonde matrix over a field with at least
\(N\) elements give a deficit of at most \(dM/(8q)+1\)
(Corollary~\ref{cor:flat-vandermonde-star}).
This estimate precedes the conversion to a binary tensor.

\paragraph{Counting boundary values.}
When expansion holds, a compressor reduces the number of shared
bits in a network. Applying it to a counting computation requires
the entire degree component of a putative small circuit, including
coefficients that should vanish. Proposition~\ref{prop:effective-boundary-curve}
places these coefficients on a branch of a curve. Its parameters
may have poles. Theorem~\ref{thm:residue-matrix} nevertheless
reads each regular polynomial combination by a matrix on a common
eigenvector. Cartier extraction before and after multiplication gives one test space for all degrees. Only the number of digit transitions depends on the exponents. The contradiction in
Section~\ref{sec:boundary-counting-contradiction} needs just
one nonzero coordinate of the eigenvector.

For the unsigned family of \cite[\S1]{OpenAI2026}, let \(U_n(x)\)
count accepting paths of a fixed efficient binary universal
machine with a self-delimiting program prefix, input \(x\) of
length \(n\), and clock \(n^{1000}\). Set
\[
 f_n(Z)=\sum_{x\in\{0,1\}^n}U_n(x)\prod_{i=1}^{n}Z_{i,x_i},
\]
mapping the integer coefficients to the field. The graph-header
projection of Lemma~\ref{lem:graph-header-projection} sends
\(f_n\) to the expander polynomial. Theorem~\ref{thm:original-separation-reconstructed}
gives both rates of Section~\ref{sec:new-findings} for \(B_n(f_n)\)
and the \(\VNP\) presentation.

The separate argument from strict shortening keeps that clock
and uses degree cap \(L=r^2\). For the placement and available
capacity see Lemmas~\ref{lem:windowed-epoch}
and~\ref{lem:windowed-transcript-placement} and
Proposition~\ref{prop:windowed-bulk-capacity}.
The integral identity, the exterior bound and the counting program
(Lemma~\ref{lem:integral-exterior-packet},
Theorem~\ref{thm:windowed-exterior-squeeze} and
Lemma~\ref{lem:windowed-counting-compiler}) give the unique
replay of Theorem~\ref{thm:original-windowed-replay}.
Lemma~\ref{lem:original-windowed-boundary} and
Theorem~\ref{thm:original-shortening-stretch} deduce a
stretched-exponential bound under a premise excluded by
\eqref{eq:nonshortening-from-flats}. The boundary matrices and
the pairwise capacity in Theorem~\ref{thm:windowed-exterior-squeeze}
are independent of that premise. The latter uses the integral
two-cut factorizations to reduce the fraction of external bits
needed by any one pair to \(o(1)\).

\subsection{Returning to the complete polynomials}

Propositions~\ref{prop:gate-maps}, \ref{prop:class-maps}
and~\ref{prop:padding} compare gate counts, Boolean witness sums
and variable sets. Proposition~\ref{prop:approximation-maps}
compares closure in a degree component with Laurent approximation
over the algebraic closure. For integer polynomials the separate
descent of constants in Lemmas~\ref{lem:circuit-constant-descent},
\ref{lem:same-field-laurent-truncation}
and~\ref{lem:laurent-circuit-constant-descent}
keeps the circuit graph fixed.

Propositions~\ref{prop:formula-sum-permanent},
\ref{prop:all-fields-hc-formula-sum} and
\ref{prop:hamiltonian-grid-projection} turn Boolean formula sums
and incidence sums into weighted graphs. In the Hamiltonian
formula construction each cycle of a permitted cover contains
one marked edge. Threading those edges into a single tour has
a weight-preserving inverse. Theorem~\ref{thm:sparse-verifier-projections}
controls the graph degree. Lemmas~\ref{lem:signed-to-original-universal}
and~\ref{lem:hc-to-universal-projections} relate the signed and
unsigned families.

The transfer to the determinant allows even a padding variable already present
in \(Q_m\). To remove \(z^{N-m}\), discard degrees in \(z\)
below \(N-m\) and shift the remaining coefficients down.
This linear map works on the whole coefficient space, including
approximants not divisible by the padding power
(Proposition~\ref{prop:determinant-degree-closure}
and Lemma~\ref{lem:padding-shift-circuit}).
Theorem~\ref{thm:determinantal-orbit-lower-bound} excludes
\(z^{N-m}Q_m\) from the order-\(N\) determinant orbit closure
over \(\overline F\), for all
\(m\le N\le\exp(c(\log m)^2/(\log\log m)^2)\)
and all sufficiently large \(m\) in each characteristic,
in any ambient space containing its variables and at least
\(N^2\) independent variables. Proposition~\ref{prop:order-padding}
uses at most one extra determinant row and column in the component
model for any linear padding power. Theorem~\ref{thm:multiple-transfer}
recovers the hard form at invertible multiplicity. For multiplicity
\(Qv\), where \(Q\) is the characteristic part and \(v\) is
invertible, it recovers the \(Q\)-th power. In characteristic
zero any degree-\(d\) divisor costs \(O(d^2(s+1))\) in full
approximation if the multiple costs \(s\) in that model.

\section{Circuit transformations and polynomial-family projections}
\label{sec:interfaces}

The public statements use different costs even for a fixed polynomial
\(f\in F[V]\). Write \(L_F(f)\) for the least number of binary
operations \(+,-,\times\) with free variables and scalars. Write
\(A_F(f)\) for the least length of a list containing \(f\), with
one entry per input or binary operation \(+,\times\). Both allow
repeated operands and reuse of any earlier entry
\cite[definition \texttt{Computes}]{OpenAIStatement}
\cite[definition \texttt{Computes}]{AnthropicStatement}.

\begin{proposition}[Circuit maps]\label{prop:gate-maps}
Over any field \(F\), \(L_F(f)\le A_F(f)\le3L_F(f)+2\).
\end{proposition}
\begin{proof}
Delete the input entries for the first inequality. Conversely, retain
only the ancestors of the output. With \(t\) operations and \(b\)
distinct inputs this connected graph has \(2t\) edges counted with
multiplicity. Thus \(t+b-1\le 2t\). List the inputs and \(-1\), then
the gates in topological order, replacing \(u-v\) by \(u+(-1)v\).
This gives at most \(b+1+2t\le3t+2\) entries, also when \(t=0\).
\end{proof}

\begin{lemma}[A common exponent]\label{prop:bound-envelopes}
Finitely many functions \(b:\N\to\N\) are each eventually bounded
by a polynomial if and only if a common \(n^a+a\), \(a\in\N\),
bounds them for all \(n\).
\end{lemma}
\begin{proof}
If \(b(n)\le Cn^d\) for \(n\ge N\), take \(a\ge1\) at least
\(d+\lceil\log_2\max(1,C)\rceil\) and at least every value with
\(n<\max(N,2)\). Take the largest of the resulting exponents.
The reverse implication is immediate.
\end{proof}

Write \(\VP_A\) for the list convention, with a common bound \(n^a+a\)
on arity, degree and length, and \(\VP_L\) for the operation convention
with eventual polynomial bounds. In \(\VNP_A\) one sums a \(\VP_A\)
verifier over bits indexed by \(0,\ldots,r(n)-1\). In \(\VNP_L\) the
witness set \(W_n\) is any finite set of polynomially bounded size,
the verifier belongs to \(\VP_L\) and the target has polynomial arity
and degree \cite[definitions \texttt{VP}, \texttt{VNP}]{AnthropicStatement}
\cite[definitions \texttt{IsVP}, \texttt{IsVNP}]{OpenAIStatement}.

\begin{proposition}[Class maps]\label{prop:class-maps}
For every field and every sequence of finite variable sets,
\(\VP_A=\VP_L\) and \(\VNP_A=\VNP_L\).
\end{proposition}
\begin{proof}
Apply the two preceding bounds, appending arbitrary constants for
an exact list length. A bijection
\(\beta:\{0,\ldots,|W_n|-1\}\to W_n\) relabels the witness
variables. The assignment \(e:W_n\to\{0,1\}\) then corresponds
to \(e\circ\beta\), with exactly the same summand. Verifier arity
bounds both kinds of input count, and specialization and addition
cannot increase the maximum degree.
\end{proof}

\begin{proposition}[Padding to fixed variable sets]\label{prop:padding}
Any family \(f_n\in F[V_n]\) of polynomial arity and degree embeds
at polynomially bounded, strictly increasing indices \(m(n)\)
in a family \(h_k\) on \(\{0,\ldots,k-1\}\times\{0,1\}\).
For either \(\mathcal C=\VP\) or \(\VNP\),
\((f_n)\in\mathcal C\) if and only if \((h_k)\in\mathcal C\).
\end{proposition}
\begin{proof}
Use Valiant projections \cite[Definition~2.15, p.~8]{Burgisser2024}.
If \(|V_n|\le c(n+1)^d\), take \(m(n)=c(n+1)^{d+1}+n+1\)
with \(c,d\) nonnegative integers. Inject \(V_n\) into the \(2m(n)\)
positions and relabel \(f_n\) to obtain \(h_{m(n)}\). Send unused
variables to zero and the others back along the injection for the
inverse. Both maps commute with witness sums and cost no operations.
Put zero at the remaining indices, with an empty witness set.
The bounds compose in both directions since \(n\le m(n)\) and
the families are nonuniform. Thus strict inclusion on arbitrary
finite variable sets is equivalent to inequality on these fixed
ones, since an empty witness set gives \(\VP\subseteq\VNP\).
\end{proof}

\section{Homogeneous components and approximation}
\label{sec:homogenization}

Substituting \(Y=1\) sends the uncontrolled term \(X^dY\) to degree
\(d\). There are two ways to avoid contamination by other degrees.
The exact construction keeps all components up to a cutoff. For a
border comparison one can instead scale just the constants being
substituted. The number of evaluations then depends only on the
\emph{drop} in degree.

\begin{proposition}[Truncated homogenization]\label{prop:homogeneous-components}
For any \(d\ge0\), a circuit with \(s\) operations over \(F\)
gives a homogeneous circuit of at most \((d+1)^2s\) operations
computing the components \((f_v)_{[j]}\) of every gate polynomial
for \(0\le j\le d\).
\end{proposition}
\begin{proof}
This is Strassen's homogenization, with the single-component form
in \cite[Theorem~4.9]{ChouKumarSolomon2018}. Inputs already have
homogeneous components available for free. Add or subtract componentwise.
At a product, \((fg)_{[j]}=\sum_{i=0}^j f_{[i]}g_{[j-i]}\) costs
\(2j+1\) operations, summing to \((d+1)^2\). No higher degree
enters the recurrence.
\end{proof}

The cutoff is necessary in \cite[Proposition~2.2, p.~4]{Burgisser2024}.
Over \(\Q\), repeated squaring computes \((1+X)^{2^k}\) in \(k+1\)
operations. The \(2^k-1\) nonzero components of degrees \(2\)
through \(2^k\) need distinct gates. In the proof of
\cite[Theorem~4.8, p.~23]{Burgisser2024} it suffices to truncate
at a polynomial bound on the output degree.

Let \(K=\overline F\). Write \(B_{\rm all}(f)\) for the minimum
operation size over \(K((\varepsilon))\) with output in
\(K[[\varepsilon]][V]\) reducing to \(f\) at zero. By Alder's
characterization this is closure in all coefficients over \(K\)
\cite[Theorem~2.4 and proof of Theorem~5.7, pp.~10, 25--26]{Burgisser2004}.
The fixed-layout argument there applies in every characteristic.
At size \(s\) all degrees are at most \(2^s\). The circuit outputs
form a finite union of coefficient images, one per layout.
In contrast \(B_d\) takes closure \emph{after} projecting the outputs
to degree \(d\).

\begin{lemma}[One coefficient by coalescing evaluations]\label{lem:collapse-samples}
Let \(A(T)\) be a polynomial over \(K\) with values in a finite
dimensional vector space. For \(h\ge0\), choose distinct
\(a_0,\ldots,a_h\in K\) and put
\(\lambda_i=\prod_{j\ne i}(a_i-a_j)^{-1}\). Then
\[
 [T^h]A=\left.t^{-h}\sum_{i=0}^h\lambda_i A(ta_i)\right|_{t=0},
\]
where the expression on the right is regular at zero. The \(h+1\)
evaluations are necessary for a universal linear rule of this type,
even allowing varying points and weights and testing only degrees
through \(2h\).
\end{lemma}
\begin{proof}
Lagrange interpolation gives \(\sum_i\lambda_i a_i^j=[j=h]\) for
\(0\le j\le h\). Higher powers vanish after scaling and specialization.
For necessity apply the rule to \(T^{i+j}\), \(0\le i,j\le h\).
Each weighted evaluation gives a matrix of rank at most one.
The target matrix is the invertible antidiagonal permutation matrix.
The rank bound on the sum survives closure by minors. This tests
linear combinations of evaluations, without any restriction on the
cost of evaluating \(A\). It gives no general circuit lower bound.
\end{proof}

\begin{proposition}[The approximation maps]\label{prop:approximation-maps}
For a homogeneous form \(f\) of degree \(d\) over \(K\) and
\(s=B_d(f)\),
\[
 s\le B_{\rm all}(f)\le\min\{(d+1)^2s,\ d(2s+3)\}.
\]
Rational functions and Laurent series give the same cost.
Extension of scalars preserves every given circuit and approximation
with its size.
\end{proposition}
\begin{proof}
For the equality of costs see
\cite[Lemma~5.6(2), pp.~24--25]{Burgisser2004}. Explicitly, in a
circuit of size \(l\) with constant valuations at least \(-b\),
\(b\ge0\), discard all terms of exponents at least
\((2^l-1)b+1\) in the input series. Output coefficients have
degree at most \(2^l\) in those inputs. Telescoping any monomial
leaves valuation at least one in each difference. The reverse
inclusion and extension of scalars use the coefficient embeddings.

Projection to degree \(d\) gives the lower inequality. For the upper
bounds first take an actual circuit output \(P\) of size \(s\).
The preceding homogenization gives the quadratic cost for \(P_{[d]}\).
Alternatively apply Lemma~\ref{lem:collapse-samples} to \(P(TX)\)
with \(a_0=0\). The first value is a free scalar. Each of the other
\(d\) terms needs at most \(s+1\) input scalings, \(s\) operations
and a scalar multiplication. Adding the terms costs \(d\) more.
This gives a full approximation to \(P_{[d]}\) even when \(P\)
has much higher degree. The full border set for each budget is
closed, so contains the closure of these components, including \(f\).
\end{proof}

\begin{proposition}[Cost of a drop in degree]\label{prop:drop-cost}
Let \(P\) be homogeneous of degree \(D\). Replace each variable by a
variable or a scalar, and let \(Q\) be the component of degree
\(e\le D\) in the result. For \(h=D-e\),
\begin{equation}\label{eq:drop-cost}
 B_e(Q)+1\le (h+1)(B_D(P)+2).
\end{equation}
For \(h=0\) one even has \(B_e(Q)\le B_D(P)\).
\end{proposition}
\begin{proof}
For an arbitrary circuit output \(R\), write \(R(X,c)\) for the
substitution, allowing identifications. The two gradings give
\[
 \bigl(R_{[D]}(X,c)\bigr)_{[e]}=
 [T^h]\bigl(R(X,Tc)\bigr)_{[e]}.
\]
Only the substituted scalars are scaled. For \(h=0\) set them to
zero. Otherwise combine \(h+1\) copies of the circuit as in
Lemma~\ref{lem:collapse-samples}. At each nonzero \(t\) this costs
at most \(h+1\) scalar products and \(h\) additions beyond the copies.
Only its degree-\(e\) component has to specialize regularly. Its limit
lies in the component border set. The map on the left is linear on
degree-\(D\) forms, so taking closure a second time gives
\eqref{eq:drop-cost} for \(P\).
\end{proof}

\section{An exact weighted universal tape automaton}
\label{sec:weighted-universal}

A simulation that recognizes the right inputs can still change
an algebraic sum by duplicating an accepting run. We reconstruct
Claude's universal automaton
\cite[Proposition~I.1, pp.~49--50]{Anthropic2026} with an
explicit correspondence of occurrences, including the padding
to a prescribed length. The verification of a guessed
random-access trace by sorting memory records follows Gurevich
and Shelah \cite[Theorem~2, p.~113]{GurevichShelah1989}.
The immutable heap lets the simulated program return a large
tree in a bounded number of steps.

\subsection{The program and automaton semantics}

Let \(A\) be a commutative ring, and fix a finitely supported map
\(\theta:\{0,1\}^{*}\longrightarrow A\) giving the named weights.
A data tree is either \(\mathsf{nil}\) or a pair \((u,v)\).
Its size is its number of vertices, with
\[
 |\mathsf{nil}|=1,\qquad |(u,v)|=1+|u|+|v|.
\]
The word of a tree is its preorder encoding: \(\mathsf{nil}\) contributes
the bit \(0\), and a pair contributes \(1\), followed by the words of
its two children. Its word therefore has exactly its size in bits.

Programs have the constructors constant, argument, first projection,
second projection, pair, conditional, dynamic evaluation, binary guess,
failure, weight and use. Subprograms are evaluated from left to right.
The weight of a run is the product of the selected weights, in evaluation
order; a use appends its evaluated name to a tally. The output of a weight
or a use is \(\mathsf{nil}\). A failure has no accepting continuation.
The two outputs of a guess are \(\mathsf{nil}\) and
\((\mathsf{nil},\mathsf{nil})\). Every constructor evaluation costs one
step. A conditional evaluates its second subprogram for a
nonnil test output and its third for \(\mathsf{nil}\).
Dynamic evaluation first obtains a code and an argument and then evaluates
that code at that argument. Unknown weight names have weight \(0\).
The name represented by a tree is the word defined by
\[
 \operatorname{path}(\mathsf{nil})=(),\qquad
 \operatorname{path}((u,v))=[u\ne\mathsf{nil}]\,
                                    \operatorname{path}(v),
\]
where the bracket is a Boolean bit and juxtaposition prefixes that bit.
Thus a weight multiplies by \(\theta(\operatorname{path}(u))\), where
\(u\) is the value of its subprogram; a use appends that same word.

The first component of an instance is a program code and its second
component an argument; the instance \(\mathsf{nil}\) denotes the two nil
components. We use the plainness definition of Appendix~I.1, printed
p.~49 of \cite{Anthropic2026}. A \(\tau\)-plain instance has terminating evaluation, and
every accepting run has empty tally and costs at most \(\tau\). Write
\(\operatorname{sum}(z)\) for the sum of the weights of these accepting
runs. Terminating evaluation is the least inductively generated condition
with the following clauses. Constants, the argument, guesses and failure
terminate. A unary constructor terminates when its subprogram does. Pair
formation requires both subprograms to terminate, even when the first
has no accepting run. A conditional requires its condition to terminate
and, for each accepting condition run, its selected branch to terminate.
Dynamic evaluation requires both of its immediate subprograms to
terminate, even when either has no accepting run, and the decoded
application to terminate for every pair of their accepting outputs.
These clauses supply a finite evaluation tree and hence a finite sum.
The cost bound applies to each accepting run. They are the clauses of
\texttt{NS1.Ev}; \texttt{NS1.Hl} means the existence of its finite
accepting-run list, and \texttt{NS1.Plain} is precisely this termination
condition together with the stated tally and cost bounds
\cite[\texttt{NS1/Machine.lean}, lines~229--248 and~282,
\texttt{NS1/Accel.lean}, definition \texttt{Plain}]{ClaudeVPFormal2026}.
Runs here retain the choices of the binary guess occurrences. Equivalently,
one may list their cost, weight, tally and output records in evaluation
order and retain repeated records. The recursive listing concatenates
the two guess branches and takes the indicated Cartesian products for
sequential subprograms. Induction on evaluation proves that erasing each
choice-labelled derivation produces exactly one occurrence in that list,
with the same cost, weight, tally and output. All sums below count these
occurrences, including repetitions of identical records.

We use the decoder of
\cite[\texttt{NS1/Machine.lean}, lines~147--176]{ClaudeVPFormal2026}.
The code
\(\mathsf{nil}\) denotes the constant nil program. For a pair \((o,a)\),
the length of the right spine of \(o\) selects a constructor. Lengths
\(0,1,\ldots,10\) select the constructors in the order just listed, with
failure at length \(8\), weight at length \(9\), and use at length
\(10\). At length at least \(11\) the code denotes failure. Unary
constructors take their subcode from \(a\); pair and dynamic evaluation
take subcodes from its two projections; a conditional takes them from
\(a.\mathsf{first}\), \(a.\mathsf{second}.\mathsf{first}\) and
\(a.\mathsf{second}.\mathsf{second}\). Nil projections return nil.
Thus a constructor is decoded by at most eleven successive spine tests
and a fixed number of projections. The printed convention that rejects
noncanonical unary tags can also be implemented by checking each head
during these same eleven tests. The distinction matters for the
value of an individual input. For example, put
\[
 e=\mathsf{nil},\quad a=(e,e),\quad o=(a,e),\quad
 c=(o,e),\quad z=(c,e).
\]
The tag \(o\) of \(c\) has length one but a nonempty head. Under
the unary convention \(c\) fails. Under the length convention
\(c\) is the identity and \(z\) has one accepting run, of cost
one and weight one. Thus over \(\mathbb Z\) the two values
are zero and one, respectively. As explained in
\cite[Appendices I.1 and Q, pp.~48--49, 69]{Anthropic2026},
the decoders differ. The simulation below works with either
consistent choice.

A tape automaton has finite sets of states, tape names and symbols, and
distinguished initial and final states. Each letter writes one symbol on
one of two sides of one tape, writes one symbol on the input channel, or
is idle. A word of letters is matched to an input word when the two sides
of each tape spell the same word and the input channel spells exactly the
given input. For each letter there is a matrix over \(A\), indexed by the
states. The value in \(t\) steps is the sum, over matched words of length
\(t\), of the initial-to-final entry of the corresponding matrix product.
Expanding the product shows that this is exactly the sum of the weights
of all matched state paths. All sums here are finite.

\begin{proposition}[Weighted universal simulation]
\label{prop:weighted-universal}
There are a tape automaton over \(A\) and a positive integer \(C\),
depending only on the fixed language and its finite set of named weights,
such that, for every \(\tau\)-plain instance \(z\) and every integer
\[
 t\ge C\bigl(|z|+\tau\bigr)
       \bigl(\lfloor\log_2(|z|+\tau)\rfloor+1\bigr)^2,
\]
the automaton's value on the word of \(z\), in \(t\) steps, is
\(\operatorname{sum}(z)\).
\end{proposition}

\paragraph{Proof idea.}
An immutable heap represents trees by pointers, so evaluating one
constructor takes bounded work even when its output denotes a large tree.
The tape automaton guesses the contents of every heap read. It validates
all guesses by sorting an allocation/read log and comparing records with
the same address. Allocations use consecutive addresses, so an induction
through the chronological trace recovers the actual heap. A forced address
width and a single final idle loop prevent additional multiplicities in
the sum of weights.

\begin{proof}
We construct the evaluator, its checking protocol and the weighted
automaton, and then count the emitted letters.

\paragraph{The immutable heap.}
Address \(0\) denotes nil. Every positive address denotes a pair of earlier
addresses, allocated consecutively and never changed. The interpretation
of an address as a tree is well-defined by induction on the address.
A fixed number of registers hold addresses. Loading a pair, allocating
a pair from two registers, selecting a register, testing a register for
zero, making a binary choice and selecting a named weight are primitive
instructions. A finite control determines the next instruction.

An evaluator stack is represented in the same heap. Each frame has one
of finitely many tags and a bounded tuple of pointers. This uses only
pairs: a frame with tag \(j\) and pointers \(p_1,\ldots,p_r\) is the
nested pair
\[
  \bigl(c_j,(p_1,(p_2,\ldots,(p_r,0)\ldots))\bigr),
\]
where \(c_j\) is a fixed heap representation of the tag. Allocation of a
frame and access to any of its fields take boundedly many primitive
instructions. The bounds depend on the finite frame list, not on the
data. Decoding the displayed representation returns the tag and pointers
that were encoded; loading or allocating a field therefore agrees with
the corresponding abstract frame operation. The initial fixed tag trees
cost a constant number of allocations.

\paragraph{Parsing.}
The parser reads the preorder word. A bit \(1\) pushes a frame awaiting
the first child; a bit \(0\) returns pointer \(0\). Returning a first child
changes its frame to one awaiting the second child. Returning the second
allocates the pair and returns its pointer to the preceding frame.
Induction on a tree proves that this consumes exactly its preorder word,
returns a pointer representing that tree, and makes a bounded number of
instructions per vertex. A single completed top-level tree ends parsing;
the input channel condition subsequently rules out any missing or extra
input bits.

\paragraph{Evaluation.}
Maintain a current code, argument and continuation. A constant returns
the pointer of its literal subtree, and the argument constructor returns
the current argument pointer. A projection pushes its projection frame,
evaluates its subcode and returns the selected field, with nil fields
equal to \(0\). For a pair, the first frame remembers the second subcode
and original argument. After the first value has returned, a second frame
remembers that value while the second subcode is evaluated. Its return
allocates the resulting pair. A conditional remembers its two branches
and original argument while it evaluates the condition, then evaluates
the selected branch with the previous continuation. Dynamic evaluation
uses the corresponding two frames to obtain its code and argument and
then installs them as the current code and argument. A guess branches
once into the two prescribed outputs, and failure rejects.

For a weight constructor, a frame obtains the name, recognizes it against
the fixed finite list, multiplies the path weight by the prescribed
element of \(A\), and returns nil. Recognition reads at most a fixed
number of name symbols: a name extending beyond the longest supported
name already has weight zero. Following the displayed path recursion
uses one pair load, one test for nil and one move to the second pointer
per symbol, so it takes boundedly many heap accesses per symbol. The printed
finite list of tree names is handled by the same bounded examination of
their finite patterns. In either convention this operation is fixed once
the weight list has been fixed. We retain a zero-weight continuation for
an unsupported name. This makes the trace correspondence literal also
for accepting runs of weight zero.

An executed use can be rejected immediately. Every tally entry persists
to the end of an accepting evaluation, because tallies are concatenated
and never deleted. Consequently no accepting run of a plain instance
executes a use. Immediate rejection removes no accepting run relevant
to the stated proposition.

These rules constitute a finite-control pointer machine: the program
and its stack are data, and each rule manipulates only a fixed number of
pointers and frame fields. Constructor decoding takes bounded work by
the preceding decoder description. Each entry into and return from a
constructor is processed a bounded number of times. For an accepting
program run of cost \(n\), its pointer trace therefore has at most
\[
 a|z|+bn+c
\]
primitive instructions, for fixed integers \(a,b,c\). All values passed
between frames denote the source-language values. This invariant is
proved by induction on the finite evaluation derivation, using the
explicit frame actions above in the pair, conditional and dynamic
evaluation cases. The only choices are precisely the choices of the
source guess constructors. Reading the pointer trace recovers those
choices and that derivation. Thus accepting source runs and accepting
pointer traces correspond bijectively and have equal weights. This
argument uses neither division nor a test of a ring element.

\paragraph{A guessed sequential trace.}
The checker first chooses a positive width \(\beta\), records it in unary
and initializes the register words and free-address counter at that
width. The first unary token is mandatory. The counter starts at
\(1\), and the fixed initial heap is allocated using the same increment
rule as every later allocation. The counter increases by one at each
allocation; a carry beyond its \(\beta\) bits rejects. Thus every
initialized cell, as well as the next free address, fits in the chosen
width before input parsing begins.
When a primitive instruction loads a cell, the checker guesses its two
pointer fields. It follows the pointer-machine transition table on the
register words, and appends the read record \((a,1,u,v)\) to a log.
An allocation appends \((a,0,u,v)\) with its forced fresh address and
the fields specified by its registers. The fixed initial cells are
included as allocation records. No heap is kept on the checking tapes.

Register updates, the carry rule and comparisons with zero are finite
bit protocols. All pointer words are delimited and have the common
width \(\beta\). A unary width tape is circulated while each pointer
field is processed: one token authorizes one bit and its end marker
authorizes the field delimiter. This proves equality of all field widths
without an unbounded finite-control state. The local transition table
is checked while the register bits are scanned. Each primitive step
uses \(O(\beta+1)\) letters.

At a halting trace, the checker requires the most significant bit of the
next free address to be \(1\). If the final next free address is \(f\),
the two checks give
\[
  2^{\beta-1}\le f<2^\beta.
\]
They force \(\beta=\lfloor\log_2 f\rfloor+1\). Thus the preliminary
choice of width creates exactly one successful width for a given trace.
The initial heap guarantees \(f\ge1\).

\paragraph{Sorting and checking the log.}
Give a record the integer key \(2a+\epsilon\), where \(a\) is its address
and \(\epsilon\) is \(0\) for an allocation and \(1\) for a read. Its
key has \(\beta+1\) bits, stored least significant bit first. One pass
stably distributes records into two queues according to the first key
bit, rotates that key bit to the end of its key, and concatenates the
zero queue followed by the one queue. After \(j\) passes the records are
ordered by their original \(j\) least significant key bits: this follows
by induction, because the next stable partition puts the next bit first
and preserves the preceding ordering within each part. After
\(\beta+1\) passes all keys have returned to their original encodings
and the log is sorted by address, with allocations preceding reads.
The unary width chosen at initialization also fixes the pass count.

A final scan checks that each nonempty address group begins with exactly
one allocation and that every read has the same two fields as that
allocation. The allocation fields circulate on fixed auxiliary tapes
while the remaining records of the group are compared with them. A
record has \(O(\beta+1)\) bits; each pass, including the final scan,
therefore takes \(O(r(\beta+1))\) letters for \(r\) records.

\paragraph{Why the guessed reads are forced.}
The successful log supplies one immutable value for each allocated
address, and every guessed read agrees with that value. We recover the
actual pointer computation by induction through the original chronological
trace. At its start every register and fixed cell is valid. An allocation
stores existing register values at the next unused address, so it creates
exactly the indicated cell. At a load, the address in the selected
register already denotes an earlier allocated cell by the induction
hypothesis. Its allocation record is the unique allocation at that
address. The log check therefore forces the guessed fields to be exactly
the two previously stored fields. All other operations follow the fixed
transition table. This proves both that every successful log describes
an actual pointer trace and that the entire successful log is uniquely
determined by that trace. It also proves that all pointer fields obtained
from a read denote earlier cells; a reference to a future cell cannot
enter the simulated computation.

Conversely, an actual pointer trace supplies its true read fields, its
unique width and its deterministic sorted log. Every check passes. The
weights assigned to the pointer steps are copied unchanged; parsing,
bit operations, sorting and validation have weight \(1\).

\paragraph{Realization by the stated tape automaton.}
The protocols just given use a fixed finite set of queues with a finite
alphabet, delimited records and a finite control. They operate by scans,
fixed-length bit-local updates, stable distribution and concatenation.
Each such operation is performed by reading a symbol from a designated
queue, retaining its finite symbol in the control and writing a designated
symbol to a designated queue. A scan ends at its delimiter. A counter
loop consumes or circulates unary tokens. These descriptions specify
finite transition tables: the control state consists of the current
phase, its fixed subinstruction, a bounded number of symbols, and, for
addition, the carry bit. No unbounded address is retained in the control.

Here is the batch invariant that makes queue simulation valid. Every
queue has a distinguished end-of-batch marker, disjoint from record and
field delimiters. A queue read is enabled only in the phase for consuming
a batch that was completely written in an earlier phase. Initially the
register, counter and width batches are written to completion before
their first read. A circulation consumes its completed old batch and
appends a replacement; the next circulation is enabled only after the
old end marker has been read and the replacement end marker written.
The trace log is write-only until its final end marker has been written.
In each sorting pass, both distribution batches are completed before
concatenation starts reading them; concatenation completes the next list
batch before the next sorting pass starts. An empty distribution batch
still contains its end marker. Comparison buffers obey the same
circulation rule; changing a comparison buffer first consumes its old
batch, then writes its replacement completely. At termination a fixed
draining phase consumes precisely the completed batches still pending.
The finite phase control forbids a read from an empty queue, and never
starts reading a batch whose writing is incomplete. Only a fixed number
of queues and phase flags is used.

Replace a queue read by a guessed emission on the second side of its tape
and a queue write by emission on the first side. Consider a matched
initial-to-final transcript. On each tape the complete read word equals
the complete write word. The end markers in these words force identical
batch boundaries. By induction on the phases, before a batch is read
its entire write word has already been produced: the base case is
initialization, and each of the circulation, log, distribution,
concatenation, comparison and draining rules above preserves this
assertion. Equality of the complete words now forces every symbol of
that read batch to be the symbol already written in the corresponding
position. It follows at every prefix that the symbols consumed are a
prefix of the symbols previously written, with the unread suffix being
the current queue. This proves ordinary queue semantics for each
matched transcript, including the absence of reads of a future batch.
Conversely the queue protocol followed with its actual contents gives
equal complete words after draining. Thus the translation has exactly
one matched transcript for each successful queue computation.

A primitive control transition with several emissions is expanded into
a fixed sequence of one-emission transitions with private intermediate
states. Its weight is placed on the first transition and the other
transitions receive weight \(1\). A transition with no data emission uses two matching marker
emissions on a dedicated auxiliary tape. Their states force both
emissions. Thus no idle letter is used during computation. The resulting
finite weighted transition graph gives the matrices of the tape
automaton by summing weights of transitions with the same letter and
endpoints. Matrix multiplication expands into the weighted paths of
this graph, so parallel transitions, including zero-weight transitions,
give precisely their intended contributions.

After the final successful checks and queue draining, enter the final
state. Give that state one idle loop of weight \(1\), and no other
outgoing transition; allow idle nowhere else. For every \(t\) at least
the length of a completed trace, exactly one suffix of idle letters
extends it to length \(t\). Thus passage to fixed length introduces no
multiplicity.

\paragraph{The time bound and the sum.}
Put \(N=|z|+\tau\), so \(N\ge1\). Every accepting pointer trace has
\(m\le c_0(N+1)\) instructions and \(O(m+1)\) log records. Its final
free address is \(O(m+1)\), so
\(\beta+1=O(\log_2(N+2))\). Trace generation costs
\(O((m+1)(\beta+1))\) letters. The \(\beta+1\) sorting passes, log
validation and final draining cost
\(O((m+1)(\beta+1)^2)\) letters. The finite-table expansion changes
this by a constant factor. For \(N\ge1\),
\[
 N+1\le2N,\qquad
 \log_2(N+2)+1\le 3\bigl(\lfloor\log_2N\rfloor+1\bigr).
\]
Increasing a fixed integer \(C\) therefore bounds every completed
accepting trace by the displayed threshold in the proposition.

At any length above that threshold, the preceding correspondences and
unique idle padding identify the weighted sum of matched automaton
paths with the weighted sum of accepting program runs. This is the
claimed equality.
\end{proof}

\paragraph{Zero weights and the prefix test.}
In the Lean formalization the two sum identities are
\texttt{Paper.prop\_universal\_machine} and
\texttt{Paper.prop\_universal\_automaton}
\cite[\texttt{Paper/UniversalSteps.lean}, lines~25 and~84]{ClaudeVPFormal2026}.
The program semantics multiply by \(\theta(q)\) even at a name
of weight zero. The pointer machine can stop sooner. It tracks
the prefixes of a finite set containing the support of \(\theta\).
If the next bit leaves the prefix set, there is no transition.
Every completion of that prefix has weight zero. In contrast,
a name ending at a valid prefix can complete the weight instruction
with weight zero
\cite[\texttt{Nc/Uni/EvalU.lean}, lines~187--211 and~228--260,
\texttt{Nc/Uni/Rules.lean}, lines~114--119]{ClaudeVPFormal2026}.
Our pointer machine retains a zero-weight continuation in both
cases. On a plain instance, deleting the runs cut off by the prefix
test leaves the same sum, since each deleted run has a zero
factor. The correspondence of individual occurrences above uses
the convention that retains those runs.

\section{The finite group tower}
\label{sec:group-tower}

We use a tower of finite group actions with fixed-size fibres
and a polynomial bound on generator length. This is the construction
of \cite[Proposition~H.1, p.~44]{Anthropic2026}.
Fix \(h\ge3\), and write
\[
 R_n=\mathbb F_2[s]/(s^{n+1}),\qquad
 G_n=\operatorname{SL}_h(R_n),\qquad \zeta=1+s,
\]
and index rows and columns by \(\mathbb Z/h\mathbb Z\).
Let \(E_{jk}\) denote a matrix unit and put
\[
 e_{jk}(r)=I+rE_{jk}\quad(j\ne k),\qquad
 X_k=e_{k-1,k}(1)\ (k\ne0),\qquad
 X_0=e_{h-1,0}(\zeta).
\]
Every \(X_k\) is an involution, since the characteristic is
two and \(E_{jk}^2=0\) for \(j\ne k\).
Let \(U_h\) be the group of upper unitriangular matrices over
\(\mathbb F_2\), and set
\[
 d=\frac{h(h-1)}2,\qquad b=|U_h|=2^d.
\]
The count follows by choosing independently the \(d\)
strictly upper triangular entries.

\begin{proposition}[A coset tower with short generator words]
\label{prop:group-tower}
For every \(n\ge1\), let \(M=|G_n|\). There are finite
\(G_n\)-sets
\[
 V_0=G_n,\ V_1,\ldots,V_J
\]
and equivariant maps \(V_j\longrightarrow V_{j+1}\) with
every fibre of size \(b\), having the following properties.
For each \(i\in\mathbb Z/h\mathbb Z\), the subgroup
\[
 H_i=\langle X_k:k\ne i\rangle
\]
is a copy of \(U_h\), with its ordered generators corresponding
to \(X_{i+1},\ldots,X_{i-1}\), and acts freely on every
\(V_j\). Its orbits are the type-\(i\) cosets. The two
points \(c,X_i c\) belong to different such cosets. Each
projection maps a type-\(i\) coset bijectively to one at the
next level, and exactly \(b\) cosets map to each.

The terminal set has
\[
 |V_J|<b|\operatorname{SL}_h(\mathbb F_2)|,
 \qquad
 |G_{n+1}|=2^{h^2-1}|G_n|.
\]
Every element of \(G_n\) is a word in the \(X_k\) of
length at most \(C_h(n+1)^3\), where \(C_h\) depends only
on \(h\). \end{proposition}

This is \cite[Proposition~H.1(a)--(d) and proof, p.~44]{Anthropic2026}.
Here are the features of the construction that determine the indices
and lengths below. Write \(K_n\) for the kernel of reduction at
\(s=0\). Successive kernels in reduction modulo \(s^j\) consist
of \(I+s^jB\) modulo \(s^{j+1}\) with \(\operatorname{tr} B=0\).
Reduction is onto by correcting one lifted row by the inverse
determinant. Hence
\[
  \log_2 M=\log_2|\operatorname{SL}_h(\mathbb F_2)|+(h^2-1)n.
\]
Use \(V_j=G_n/\Gamma_j\) for a subgroup chain in \(K_n\) with
successive indices \(b\) and final index in \(K_n\) less than \(b\).
No normality of the \(\Gamma_j\) is needed. Point stabilizers
are contained in \(K_n\) because \(K_n\) is normal, while
reduction embeds each \(H_i\). Freeness gives the required
bijection on each orbit.

We use the cubic length estimate in the proof of part (d).
The exponent seven in the statement suffices as well.
To see explicitly where the hypothesis \(h\ge3\) enters,
take commutators with upper elementary generators to pass from
\(X_0\) to \(e_{j0}(\zeta)\) for \(j>0\), then to
\(e_{jk}(\zeta)\) for \(j,k>0,\ j\ne k\).
For \(e_{0k}(\zeta)\) use an intermediate index different
from \(0,k\). Balanced commutators give words for
\(e_{jk}(\zeta^a)\) of length \(O_h(a^2)\).
The powers \(1,\zeta,\ldots,\zeta^n\) are a triangular basis,
so their translates by the unit \(\zeta\) are also a basis.
Summing the lengths up to \(n+1\) and using elementary elimination
over the local ring gives \(O_h((n+1)^3)\).

\paragraph{Map to the Kaufman--Oppenheim coset complexes.}
The orbits at level zero are right cosets \(H_i g\).
Inversion sends them to left cosets \(g^{-1}H_i\), taking
right translation by \(a\) to left translation by \(a^{-1}\).
We use the latter coset convention for the comparison.
Kaufman and Oppenheim
\cite[Section~3.1, especially Lemma~3.1]{KaufmanOppenheim2023}
construct subgroups of an elementary matrix group by omitting one
cyclic edge type. The following subgroup and coset maps relate
the two constructions. Take their coefficient ring
to be \(\mathbb F_2\), their algebra to be \(R_n\),
and their generating module to be
\[
 T=\operatorname{span}_{\mathbb F_2}\{1,s\}.
\]
With their cyclic row indexing, write their subgroups as
\[
 \mathcal K_j=
 \langle e_{k,k+1}(t):k\ne j,\ t\in T\rangle.
\]
The local elimination above gives the ambient equality
\(\operatorname{EL}_h(R_n)=\operatorname{SL}_h(R_n)\).
Every generator of \(H_i\) belongs to
\(\mathcal K_{i-1}\): its row index is \(k-1\),
the omitted row is \(i-1\), and its coefficient is either
\(1\) or \(1+s\), both in \(T\). Thus inclusion of
matrices gives an explicit subgroup homomorphism
\[
 H_i\hookrightarrow\mathcal K_{i-1}.
\]
It induces the well-defined equivariant surjection
\[
 G_n/H_i\longrightarrow G_n/\mathcal K_{i-1},
       \qquad gH_i\longmapsto g\mathcal K_{i-1}.
\]
Indeed two representatives of the first coset differ by an
element of \(H_i\), hence by one of
\(\mathcal K_{i-1}\); surjectivity follows by choosing the
same representative. If two differently typed cosets intersect,
any element in their intersection is also in both image cosets.
Consequently this map, with the type shift \(i\mapsto i-1\),
maps edges to edges and induces a simplicial map on the clique
coset complexes of their unnumbered definition in Section~2.2,
on pp.~9--10 of \cite{KaufmanOppenheim2023}.
The map preserves types up to the displayed cyclic shift and
preserves incidence of differently typed cosets. Freeness
at higher levels follows from the stabilizer calculation above,
independently of this surjection.

\paragraph{What the quotient remembers.}
In fact the congruence projections in this tower preserve all
incidences in a vertex link. This is stronger than the bijections
on individual orbits. We give the criterion and check it for the
tower, since freeness alone only controls one subgroup at a time.

\begin{lemma}[Link criterion]\label{lem:tower-links}
Let \(q:G\to\bar G\) be onto, with kernel \(D\) meeting each
of the subgroups \(H_i\) trivially. Use the flag complexes of
typed left cosets, joining cosets of different types when they
meet, as in \cite[Section~2.2, pp.~9--10]{KaufmanOppenheim2023}.
Then the map to the complex for \(q(H_i)\) is an isomorphism on
every vertex link if and only if
\[
             D\cap H_iH_jH_k=\{1\}\quad\text{for all }i,j,k,
\]
with repetitions allowed. This condition holds for reduction
\(G_n\to G_0\) in Proposition~\ref{prop:group-tower}.
\end{lemma}

\paragraph{Proof outline.}
Products of two subgroups detect collisions of neighbors.
Products of three detect additional edges between them.
For the cyclic matrix groups, the intersection law in the image
reduces the second test to the first.

\begin{proof}
At \(H_i\) the neighbors of type \(j\) are the \(aH_j\) with
\(a\in H_i\), and similarly after projection. This proves
surjectivity on neighbors. Injectivity is equivalent to
\(D\cap H_iH_j=1\). Indeed if \(q(a)=q(b)\) for \(a\in H_i\),
\(b\in H_j\), the neighbors \(aH_j,H_j\) have the same image.
If they coincide then \(a=b\) by injectivity on \(H_j\).
Conversely apply the product condition to the difference of two
representatives in \(H_i\). The condition for two factors also gives
injectivity on \(H_jH_k\), since \(q(bc)=q(b'c')\) implies
\(b'^{-1}b\,c\,c'^{-1}\in D\cap H_jH_k\).

For distinct \(i,j,k\), translate two neighbors to \(H_j,aH_k\)
with \(a\in H_i\). Adjacency of their images means
\(q(a)=q(bc)\) for \(b\in H_j,c\in H_k\).
Under the three-factor condition \(a=bc\), so the neighbors meet.
Conversely reflection of adjacency gives \(a\in H_jH_k\).
Injectivity on that product then gives \(a=bc\), as required.
Repeated types reduce to the two-factor condition by cyclically
rotating a product in the normal subgroup \(D\). The complexes
are flag, so the vertex and edge tests suffice.

Here is the reduction of the test. Write \(A_i=q(H_i)\) and
suppose, for distinct types, that
\[
 A_i\cap A_j A_k=(A_i\cap A_j)(A_i\cap A_k).
\]
This follows from axiom (A2) of
\cite[Definition~2.2, p.~10]{KaufmanOppenheim2023} in the image:
intersect \(A_j A_k\) first with \(A_i A_k\), giving
\((A_i\cap A_j) A_k\), then with \(A_i\).
If the inverse lifts on \(A_i,A_j\) agree on each pairwise
intersection, the two-factor condition holds. Moreover every
\(q(a)\) as above now factors into two elements whose lifts in
\(H_i\) lie respectively in \(H_j,H_k\). Thus \(a\in H_jH_k\),
which proves the three-factor condition.

For reduction at \(s=0\), \(A_i\) is the upper
unitriangular group in the order starting at \(i\). In the ordinary
order \(0,\ldots,h-1\), the unique lift of an allowed off-diagonal
entry in position \((r,t)\) multiplies it by
\(\zeta^{\mathbf1_{\{r>t\}}}\). Indeed the directed path of
successive generators from \(r\) to \(t\) crosses the edge into
zero precisely in that case. Equivalently this is conjugation
by a diagonal matrix with two constant blocks in the cyclic
order. Thus the lifts agree on pairwise intersections. The groups
\(A_i\), with the type shift above, are precisely the example of
\cite[Theorem~3.5, pp.~19--20]{KaufmanOppenheim2023} over
\(\mathbb F_2\) with \(T=\mathbb F_2\), so they satisfy (A2).
\end{proof}

After inversion the intermediate vertices are double cosets
\(\Gamma_\ell g H_i\). The map onto their complex is surjective
on each link's vertices and edges. For vertices, translate a
meeting pair to the chosen lift by \(\Gamma_\ell\). For edges,
a pair of neighbors in the intermediate link projects to an
adjacent pair at level zero of the coefficient ring, so its unique
lifts in the original link meet by Lemma~\ref{lem:tower-links}.
Here uniqueness follows because the composite to \(G_0\) is
injective on the original link. Taking flag completions proves the
link assertion at all intermediate steps, without assuming
normality of \(\Gamma_\ell\).

\paragraph{Why one must compare the lifts.}
In \cite[Proposition~2.12, p.~16]{KaufmanOppenheim2023}, injectivity
on the individual subgroups is insufficient even for a subgroup
geometry system. Take the three coordinate planes in \(\mathbb F_2^3\)
and divide by the diagonal line. The intersection for a set of types
is the space supported on the remaining coordinates. Hence the sum
of two intersections corresponds to the intersection of their type
sets (A1), adding a plane of a missing type gives the whole space
(A2), and omitting any one type enlarges the total intersection
(A3). Each plane maps injectively onto the entire quotient.
A vertex link changes from a four-cycle to a single edge, since
there were two cosets per type and all cosets of different types met.

The covering of \cite[Section~3.3, pp.~26--27]{KaufmanOppenheim2023}
does follow by the same test as for our tower. In the Steinberg
map \(x_{ij}(a)\mapsto e_{ij}(a)\) on \(h\ge3\) indices, take the
subgroups generated by the cyclic simple roots with one edge
omitted and coefficients in the generating module \(T\) of the
cited paper. Each lies in a positive root group system, by ordering
indices starting just after the omitted edge. The map is injective
there. Indeed, filter the positive roots by height, the column
position minus the row position in this order. A commutator is
trivial or has the sum of the heights by the Steinberg relations.
Modulo higher roots the parameters at a given height therefore
add, and they are exactly the matrix entries at that height.
A kernel element lies successively in every higher subgroup, down
to the trivial one. By \cite[Corollary~3.4 and Theorem~3.5,
pp.~19--20]{KaufmanOppenheim2023} the intersections in the image
are generated by the simple roots common to the types in question,
and (A2) holds there. The lifts agree on those generators.
Lemma~\ref{lem:tower-links} gives the covering, since the open
stars over a vertex are disjoint by type and each maps isomorphically
onto its star.

\section{Finite weighted sums and Laurent coefficient extraction}
\label{sec:finite-weighted-extraction}

Postponing the uses of named constants separates two costs.
The number of supported terms controls the number of choices.
The largest absolute exponent controls the counter width.
We give the finite identities used in the proof of
\cite[Lemma~K.4, p.~57 and Proposition~N.4, pp.~63--64]{Anthropic2026}.
Section~\ref{sec:budget-interpreter} implements the counting
step with explicit constants.

Let \(A\) be a commutative ring and \(E\) a commutative
\(A\)-algebra. Fix a program \(D\) with weights in \(A\),
terminating on the given input domain, with accepting cost at
most \(T\). The leaves \(l\) of a binary trie of \(Q\) nodes
and height \(\eta\) carry Laurent polynomials
\(\xi_l\in E[\epsilon,\epsilon^{-1}]\). On every accepting run
each tally entry names a power \(c_{l,i}=\xi_l^{2^i}\),
\(0\le i<B\), where \(B\ge1\). Names remain distinct if values
coincide. Append the suffix \(1^i0\) at each leaf, using at most
\(2B\) new nodes per old leaf. The expanded trie has
\(Q_B\le 2Q(B+1)\) nodes and height at most \(\eta+B\).

\begin{lemma}[Weighted budget partition]\label{lem:weighted-budget-partition}
Choose \(J\ge1\) with \(T<2^J\). For each accepting occurrence
\(\rho\) let \(w_\rho\in A\) be its base weight and \(m_j(\rho)\)
the number of uses of the expanded name \(j=(l,i)\).
For \(e\in\{0,\ldots,2^J-1\}^{\{\text{expanded names}\}}\) put
\(S_e(z)=\sum_{\rho:\,m(\rho)=e}w_\rho\). Then
\[
 \operatorname{val}_{\xi}(D,z)
 =\sum_\rho w_\rho\prod_j c_j^{m_j(\rho)}
 =\sum_e S_e(z)\prod_j c_j^{e_j}.
\]
The sum \(S_e(z)\) is the value of a plain instance of size
\(|D|+|z|+O(Q_B(J+1))\) and accepting cost
\(O(T(\eta+B+J+1)+Q_B(J+1))\).
\end{lemma}
\begin{proof}
Each use costs a step, so every occurrence belongs to exactly
one of the indicated classes. The interpreter of
\cite[Lemma~K.4, p.~57]{Anthropic2026} carries \(J\)-bit counters
initialized at \(e_j\). It decrements the appropriate counter
at each use, rejecting on an invalid name or underflow, and checks
for all zeros at the end. Erasing these deterministic updates
gives a bijection with the indicated occurrences, preserving their
weights even when zero. A use traverses at most \(\eta+B+1\)
bits of a path and reconstructs the path and at most \(J\) bits.
Other constructors cost bounded overhead, and the final scan
costs \(O(Q_B(J+1))\). For the exact encoding, termination proof
and bounds see Proposition~\ref{prop:exact-budget-decomposition}
with the expanded trie.
\end{proof}

\begin{lemma}[Rescaling a list of computations]\label{lem:rescaled-list-value}
For an integer \(r\ge1\) let \(\sigma_r\) fix \(E\) and send
\(\epsilon\) to \(\epsilon^r\). A list of calls on
\(y_1,\ldots,y_L\) can be rescaled with a single budget, giving
\[
 \sigma_r\!\left(\prod_{\nu=1}^L\operatorname{val}_\xi(D,y_\nu)\right)
 =\sum_e S_e^{\mathrm{list}}\prod_{l,i}
         \sigma_r(\xi_l)^{2^i e_{l,i}},
\]
where \(2^J\) now exceeds the total sequential accepting time.
The output names use the rescaled trie and power indices below \(B+J\).
\end{lemma}
\begin{proof}
Discard each call's output. Splitting at the fixed call boundaries
gives the Cartesian product of the occurrence lists, with weights
multiplied and tallies concatenated. The empty list has one
execution of weight one. Apply Lemma~\ref{lem:weighted-budget-partition}
to the concatenation to define \(S_e^{\mathrm{list}}\).
The substitution is an algebra map fixing each base weight.
Guess all the \(J\)-bit counters once. For each set bit \(j\) in
\(e_{l,i}\) use the name of \(\sigma_r(\xi_l)^{2^{i+j}}\)
in the rescaled trie, then run the plain interpreter. This
enumerates each budget once and \(i+j<B+J\).
\end{proof}

\begin{lemma}[Rescaling the positive part]\label{lem:rescaled-positive-part}
Write \(\Pi_{\le0}\) for the projection onto nonpositive exponents.
For Laurent polynomials \(L,p\) with \(\supp L\subset[-F,F]\)
and \(r>F\ge0\),
\[
 \Pi_{\le0}(L\sigma_r(p))
 =\Pi_{\le0}(L\sigma_r(\Pi_{\le0}p)).
\]
\end{lemma}
\begin{proof}
All powers contributed by \(p-\Pi_{\le0}p\) have exponents
at least \(r-F>0\) after dilation and multiplication.
\end{proof}

Successive dilations compose by \(\sigma_r\sigma_{r'}=\sigma_{rr'}\).
If \(\xi=\sigma_\rho(\xi^{(0)})\) and
\(\supp\xi^{(0)}\subset[-\Delta,\Delta]\), then for \(i<B\),
\(0\le e<2^J\),
\[
 \xi^{2^ie}=\sigma_\rho\big((\xi^{(0)})^{2^ie}\big).
\]
There are at most \(2\cdot 2^{B+J}\Delta+1\) supported terms
because dilation is injective on the exponents. Their absolute
exponents, however, can be as large as \(\rho\,2^ie\Delta\).

\begin{proposition}[Extraction from finite Laurent data]
\label{prop:laurent-coefficient-extraction}
Put \(M_{\rm act}=\max(\{1\}\cup\{|d|:d\in\supp\xi_l
\text{ for some }l\})\). If
\[
 Q_B2^J2^BM_{\rm act}<2^W,\qquad
 2^m\ge\max_{j,\,0\le e<2^J}|\supp(c_j^e)|,
\]
an \(E\)-weighted finite program with a \(W\)-bit exponent
counter and \(J+m\) choice bits per expanded name, besides the
choices inside the interpreter, computes
\([\epsilon^0]\operatorname{val}_\xi(D,z)\).
\end{proposition}
\begin{proof}
Tabulate \(c_j^e=\sum_{a<2^m}u_{j,e,a}\epsilon^{d_{j,e,a}}\)
using each supported exponent once, padding unused slots with
coefficient and exponent zero. For each \(j\), guess \(e_j,a_j\),
multiply the weight by \(u_{j,e_j,a_j}\), and add \(d_{j,e_j,a_j}\)
to the counter initially at zero. Store signed exponents by their
residues. Bitwise addition with the last carry discarded computes
the sum modulo \(2^W\), since the carry from bit \(i\) has value
\(2^{i+1}\) times that carry. Require the final counter to be zero
and run the plain interpreter on \(e\). All tables and guesses are
finite and termination follows from that of the interpreter.

Equivalently we have applied the algebra map
\[
 E[\epsilon,\epsilon^{-1}]\longrightarrow E[\mathbb Z/2^W\mathbb Z],
 \qquad \epsilon^d\longmapsto[d\bmod 2^W],
\]
then taken the coefficient of \([0]\) in the budget identity.
Each chosen exponent has absolute value at most
\(2^J2^BM_{\rm act}\). Their sum has absolute value less than
\(2^W\), so it is divisible by \(2^W\) exactly when it is zero.
\end{proof}

The range condition cannot be replaced by a support count alone.
The single term \(\epsilon^{2^W}\) has zero constant coefficient
and maps to \([0]\).

\section{A separable boundary curve with short evaluators}
\label{sec:effective-boundary-curve}

We use the deformation of OpenAI
\cite[Proposition~17.2, pp.~69--71]{OpenAICircuit2026}.
The feature of the parse table needed here is that one can evaluate
one particular linear combination of its coordinates at low cost.
We state the condition independently of the table and specify
the field over which the curve and the residue computation are
taken. A degree count in the same deformation gives \(d+1\)
in place of the sufficient \(d+2\) in that proof. For the related
bounded approximation theorem see Guo, Saxena and Sinhababu
\cite[Theorem~14, pp.~9--10]{GuoSaxenaSinhababu2018}.

We use degree to mean the degree of the projective closure; for a
reducible set we sum the degrees of its irreducible components.
We use the degree inequalities of Heintz
\cite[Lemma~2, p.~247, Theorem~1, p.~251, Lemma~3 and Remark~4,
pp.~255--256]{Heintz1983} for closed varieties and closures of
images. We only intersect closed varieties here, so the
constructible-set issue in Heintz's corrigendum does not arise
\cite[pp.~2, 8, 11--13]{PardoSebastian2021v2}.
Linear projections followed by closure
and linear sections do not increase the sum of degrees, intersection
with a hypersurface of degree \(e\) multiplies that sum by at most
\(e\), and a point outside an irreducible variety of degree \(D\)
is separated from it by a polynomial of degree at most \(D\).
Multiplying separators gives the last assertion for a finite
union with the sum of the degrees as bound. In particular
a rational image of an open set in \(\mathbb A^h\), with a
common denominator and numerators of degree at most \(e\ge1\),
has closure of degree at most \(e^h\). Pull back a general linear
section complementary to the image dimension. Its points lie in
the image, each with a separate component of the pulled-back
equations meeting the open set. During the cuts the sum over
components \(V\) of \((\deg V)e^{\dim V}\) never increases,
by the hypersurface bound. Initially it is \(e^h\).

\begin{proposition}[Effective separable boundary curve]
\label{prop:effective-boundary-curve}
Let \(E_0\) be a finite field, let
\(Y_\nu\in E_0[X_1,\ldots,X_h]\) have degree at most \(d\ge1\),
and let \(c=(c_\nu)\in E_0^I\) belong to the closure of their
joint image over \(\overline E_0\). Here \(h\ge1\) and \(I\)
is a finite index set. Choose distinct integers
\(0\le e_\nu<B\). Suppose the data are bounded by a parameter
\(M\): \(h,d,\log_2 B,\log_2|E_0|\) are polynomially bounded
in \(M\), and
\[
 T_a(X)=\sum_{\nu\in I}a^{e_\nu}Y_\nu(X)
\]
has an evaluator using polynomially many bit operations and advice
bits over every specified finite extension of polynomial bit length.
There is a finite extension \(E/E_0\), with
\(\log_2|E|=M^{O(1)}\), and polynomials
\(g_1,\ldots,g_h\in E[X,t]\), each of degree at most \(d+1\),
with the following properties. Their common zero set has an
irreducible curve component over \(E\), with function field
\(K=E(t,x_1,\ldots,x_h)\), such that
\[
 [K:E(t)]<\infty,\qquad K/E(t)\text{ is separable},\qquad
 \det\left(\frac{\partial g_i}{\partial X_j}(x,t)\right)\ne0.
\]
Its projective degree is at most \((d+1)^h\). At one place
over \(t=0\), every \(Y_\nu(x)\) is regular and has residue
\(c_\nu\). On every specified extension of \(E\) of bit length polynomial in
\(M\), the \(g_i\) have evaluators of polynomial bit cost with
polynomial advice, allowing the same field data as for \(T_a\). No representation of
the residue field of the chosen place is required by that evaluator.
\end{proposition}

\begin{proof}
We recall the two choices in the deformation. The first isolates a
boundary point with \(h\) equations. The second keeps the generic
point of the resulting branch away from the boundary and the
critical locus. Both choices use coefficients in a small field.

Over \(\overline E_0\) close the graph of \(Y\) in
\(\mathbb P^h\times\mathbb A^I\). Properness of projection
to the second factor \cite[Lemma~29.44.5, Tag~01WC]{StacksCurveProper}
gives a nonempty projective fibre over \(c\). Each standard chart
of the graph has degree at most \((d+1)^h\) by the rational image
bound, since the parameter coordinates have one linear denominator.
The fibre is cut out by linear equations, so the sum of its component
degrees is at most \((h+1)(d+1)^h\). Cut the fibre by successive
parameter hyperplanes containing no current positive-dimensional
component. Projectivity guarantees a nonempty intersection as long
as a positive-dimensional component remains. Stop at a finite set.

Fix a point \(P\) of this set and a standard chart containing it.
Write \(G\) for the graph in the chart, with coordinates \(z,y\),
and \(\ell_1,\ldots,\ell_b\) for the hyperplane forms.
Define
\[
 D_a(z,y)=\sum_\nu a^{e_\nu}(y_\nu-c_\nu)
                  +\sum_{j=1}^b a^{B+j}\ell_j(z).
\]
Choose \(a_1,\ldots,a_h\) so the \(D_i=D_{a_i}\) cut \(G\) to a
finite set containing \(P\). Indeed, each surviving positive-dimensional
component has a point where some original form is nonzero. There
\(D_a\) is nonzero as a polynomial in \(a\), precisely by distinctness
of the exponents. Each of at most \(\deg G\) components therefore
forbids at most \(B+b\) choices at a step.

On \(G\times\mathbb A^1\) impose
\begin{equation}\label{eq:curve-new-deformation}
 D_i(z,y)+t(z_i-v_i)=0\qquad (1\le i\le h).
\end{equation}
Over \(\overline E_0(t)\) this is a fibre of the affine map
\(\psi_t=z+t^{-1}D\). On the finite-parameter chart \(U\) of \(G\)
write \(\widetilde D(z)=D(z,Y(X(z)))\). The determinant of
\(tI+\partial\widetilde D/\partial z\) is monic in \(t\), even
if all output derivatives vanish. Its zero locus in \(U\) and
the boundary \(G\setminus U\) thus have dimension less than \(h\).
The boundary is cut by a linear equation. Clearing the common
denominator, a linear form to power \(d+1\) in each derivative
row, gives a determinant of degree \(O(h(d+1))\) in \(z\).
The closures of the two images under \(\psi_t\) consequently
lie in one hypersurface of degree \(O(h(d+1))\deg G\).
Choose \(v\) outside it.

All the avoidance conditions at each step have product of degree
at most \(2^{M^{O(1)}}\), uniformly in the earlier choices.
A field \(E\) of greater cardinality suffices even for a
polynomial over \(\overline E_0(t)\). A polynomial of lower
degree vanishing on the constant grid would be identically zero
by repeated univariate interpolation. Take the extension degree
just large enough, so \(\log_2|E|=M^{O(1)}\).

At \((P,0)\) the \(h\) equations on an \((h+1)\)-dimensional
variety have a component of dimension at least one
\cite[Proposition~10.60.9 and Lemmas~10.60.12--10.60.13, Tag~00KD]{StacksCurveDimension}.
It dominates the line since the special fibre is finite. The
generic Jacobian makes the generic fibre zero-dimensional.
Thus we have a curve, and at a place above \((P,0)\) the regular
functions \(y_\nu=Y_\nu(X)\) have residues \(c_\nu\).

Write the chart coordinates \(z_i=u_i(X)/\delta(X)\) with
\(u_i,\delta\) affine linear. Return to the affine variables by
\[
 g_i=\delta(X)D_i(z,Y(X))+t(u_i(X)-v_i\delta(X)).
\]
The three contributions from the outputs, affine chart terms
and deformation have total degrees at most \(d+1,1,2\), respectively.
At the generic point the coordinate change has invertible derivative,
and clearing \(\delta\) multiplies the Jacobian rows by a unit
because the equations vanish. The closure in \(X,t\) is therefore
a component. Its degree, even summed with its conjugates, is at
most \(\prod_i\deg g_i\le(d+1)^h\).

This geometric component may be defined over a larger field
than \(E\). Contract its prime ideal to \(E[X,t]\).
Since a finite field is perfect, base change of the resulting
irreducible component is reduced, and its geometric components
are precisely the Galois conjugates of the chosen one. Indeed
its equations descend to a finite Galois extension of \(E\).
The union of the conjugates is defined over \(E\) and has the
contracted ideal there, since an \(E\)-polynomial vanishing on
one conjugate vanishes on all.
Its degree is bounded by the same total-component estimate.
Let \(K\) be its function field, embedded in that of the
chosen geometric component. The identities \(g_i(x,t)=0\)
and the nonvanishing Jacobian hold in \(K\). The restriction
of the chosen valuation to \(K\) is nontrivial, because
\(t\) has positive order. Its value group is a nonzero
subgroup of \(\mathbb Z\). Divide by its positive generator
to normalize it. The resulting place still has every
\(Y_\nu(x)\) regular with residue \(c_\nu\). The
normalization of the projective closure of the curve over \(E\)
gives the same place
and a residue field finite over \(E\) \cite[Lemma~33.27.2, Tag~0BXQ; Lemma~33.43.8, Tag~0B8Y]{StacksCurveNormalization,StacksCurveDVR}.

Dominance and dimension one give that \(K/E(t)\) is
finite. Differentiating the equations over \(E(t)\)
and using the invertible Jacobian gives \(dx_j=0\) for
every \(j\). Hence \(\Omega_{K/E(t)}=0\), which is the
separability criterion for a finite field extension \cite[Lemma~10.158.1, Tag~090W]{StacksCurveSeparable}. This
proves the asserted separating property of \(t\).

Finally, the long output sum in \(D_i\) is one evaluation
of \(T_{a_i}\). Store \(a_i\), the hyperplane
coefficients, \(v\), the offsets and the field data as
advice. There are polynomially many such field elements,
each of polynomial bit length. Evaluate the cleared
polynomial expression, so the evaluator also works at
\(\delta=0\). Binary powering for the listed exponents,
the supplied evaluation of \(T_a\), and the remaining
affine arithmetic have polynomial bit cost. Neither the
geometric point nor the residue field is part of this
advice, which completes the proof.
\end{proof}

\section{Reading boundary values in one space for all degrees}
\label{sec:residue-matrix-reconstruction}

Suppose \(x_1=t^{-1}\) and \(x_2=t^{-1}-t\).
A computation may deliver the two monomials of \(X_1^2-X_1X_2\)
on different paths. Neither has a value at zero. Their difference
has value one. To count the paths it suffices to assign a matrix
to each monomial so that their difference acts as the identity on
one nonzero vector. The vector may depend on the branch of the
curve. The matrices must be computable from its equations alone.

OpenAI \cite[Lemma~5.1]{OpenAI2026}
\cite[Lemma~18.1 and the example on p.~71]{OpenAICircuit2026}
does this for all polynomials up to a given degree, using a box of
test differentials whose size depends on that degree. We show that
the space can be fixed once the curve is given. One can then feed
the exponents to the matrix computation one digit at a time.
The idea of using Cartier operators as transitions on differentials
is due to Speyer, as developed by Bridy
\cite[Propositions~3.7--3.8, pp.~11--13]{Bridy2016}.
Here the input is a vector of exponents of functions that can have
poles. Only the sum to be evaluated has to be regular.

Let \(E\) be a finite field of characteristic \(p\),
\(Q=|E|\), \(e=[E:\mathbb F_p]\). Let \(h\ge1\) and
\(g_1,\ldots,g_h\in E[X_1,\ldots,X_h,t]\). Use a component with
function field \(K=E(t,x_1,\ldots,x_h)\) finite separable over
\(E(t)\), such that
\[
 g_i(x,t)=0,\qquad J(x,t)\ne0,\qquad
 J=\det\left(\frac{\partial g_i}{\partial X_j}\right).
\]
Choose a place over \(t=0\) on the normalized projective curve.
Write \(v\) for its normalized valuation and \(\kappa\) for its
residue field. The affine component need not meet that fibre.
Take \(S=\sum_i\deg g_i\) and a bound \(D\) on the projective
degree, for example \(\prod_i\deg g_i\). For the complexity
statements use the representations and equation evaluators of
Proposition~\ref{prop:effective-boundary-curve}, with parameter
\(M\). Upper bounds for \(S,D\) of polynomial bit length suffice.

\begin{theorem}[Simultaneous boundary evaluation]\label{thm:residue-matrix}
Put
\[
 d=e\binom{S+1}{h+1},\qquad d'=e\binom{S+h}{h+1}.
\]
There are matrices \(W_{a,\mu}\in\operatorname{Mat}_d(\mathbb F_p)\)
for all \(a\in E,\ \mu\in\mathbb N^h\), linear in \(a\) over
\(\mathbb F_p\), and a single nonzero vector
\(\Omega\in\mathbb F_p^d\) such that
\begin{equation}\label{eq:common-branch-value}
       \left(\sum_\mu W_{a_\mu,\mu}\right)\Omega=z\Omega
\end{equation}
whenever \(A=\sum_\mu a_\mu X^\mu\) is regular at the chosen place
after evaluation at \(x\) and has residue \(z\in\mathbb F_p\).

A fixed initial map, multiplication by \(a\), one transition per
base-\(Q\) digit vector of \(\mu\) in order of increasing significance,
and a fixed final map give \(W_{a,\mu}\). The intermediate dimension
is at most \(d'\). Each entry is an accepting path count modulo \(p\)
of a binary nondeterministic computation of length polynomial in
\(M+\log_2(2+|\mu|)\). One advice string of length polynomial in
\(M\) works for all entries, coefficients and exponents. It requires
neither the place nor its residue field.
\end{theorem}

\paragraph{Proof outline.}
A Cartier operator preserves traced residues. Apply it first to
make the subsequent residue computation insensitive to the regular
part beyond the constant term. After multiplying by a monomial,
apply it again as often as needed to return to a small space.
The order matters. The initial operation must
be common to all monomials, whereas the final operations may depend
on the individual exponent.

\begin{proof}
\emph{The residue functional.}
Choose a uniformizer \(s\in K\). The completed field is
\(\kappa((s))\), with coefficient field given by the lifts of the
simple roots of \(U^{|\kappa|}-U\). Differentiating the equations
and using \(J(x,t)\ne0\) expresses each \(dx_i\), hence \(ds\),
as a multiple of \(dt\). Thus \(\eta_0=dt/J(x,t)\ne0\), even
at a ramified place. Set
\[
 \ell(\eta)=\operatorname{Tr}_{\kappa/\mathbb F_p}
                    (\operatorname{Res}\eta),\qquad
 \rho(f)=\ell(f(x,t)\eta_0).
\]
For \(u\) a positive power of \(Q\), write
\[
 C_u\left(\sum_j c_js^j\,ds\right)
     =\sum_i c_{ui+u-1}^{1/u}s^i\,ds.
\]
Then \(C_u(b^u\eta)=bC_u(\eta)\) and \(\ell C_u=\ell\).
Indeed the coefficient at index \(-1\) undergoes inverse
Frobenius, which fixes the absolute trace even if \(\kappa\ne E\).

For \(Z=(X_1,\ldots,X_h,t)\) let \(\Lambda_u\) take the coefficient
at \(u\gamma+(u-1)\mathbf1\) to exponent \(\gamma\), discarding
other terms. The coefficients lie in \(E\), so their \(u\)-th
roots are unchanged. On \(E[X,t,t^{-1}]\) put
\[
 G=\prod_i g_i,\qquad \mathcal P_u(f)=\Lambda_u(fG^{u-1}).
\]
We use the adjunction formula of
\cite[Lemma~18.2, pp.~72--73]{OpenAICircuit2026},
\begin{equation}\label{eq:reconstructed-adjunction}
 C_u(f(x,t)\eta_0)=(\mathcal P_u f)(x,t)\eta_0 .
\end{equation}
To see where the Jacobian enters, use \(y_i=g_i(X,t)\) as formal
coordinates transverse to the branch. The invertible Jacobian
solves \(X=\widetilde x(y)\) degree by degree with
\(\widetilde x(0)=x\). The top form \(dX_1\wedge\cdots\wedge
dX_h\wedge dt\) acquires the factor \(1/J(\widetilde x,t)\).
Cartier commutes with this substitution
\cite[Theorem~7.2, pp.~200--202]{Katz1970}.
After multiplication by \(fG^{u-1}\), extraction in the
\(y,s\) coordinates takes the constant \(y\)-term from precisely
the factor \(\prod_i y_i^{u-1}\) times the constant term of
\(f(\widetilde x,t)/J(\widetilde x,t)\) and \(dt=t'(s)ds\).
This gives \eqref{eq:reconstructed-adjunction}. In particular
\(\rho\mathcal P_u=\rho\). On formal polynomials, even before
evaluation on the branch,
\[
 \mathcal P_u(B^u f)=B\mathcal P_u(f),\qquad
 \mathcal P_v\mathcal P_u=\mathcal P_{uv}
\]
for powers \(u,v\) of \(Q\). For the second identity move
\(G^{v-1}\) inside \(\Lambda_u\) as \(G^{u(v-1)}\) and use
\(\Lambda_v\Lambda_u=\Lambda_{uv}\).

\emph{A space independent of the requested degree.}
Put \(R=S-h\ge0\), and let
\(V_l=\{t^{-1}P(X,t): P\in E[X,t],\ \deg P\le l\}\).
Use total degree. Thus
\(\dim_{\mathbb F_p}V_l=e\binom{l+h+1}{h+1}\).
For \(l\ge R\),
\begin{equation}\label{eq:simplex-cartier}
 \mathcal P_u(V_l)\subseteq V_{R+\lfloor(l-R)/u\rfloor}.
\end{equation}
Indeed, in \(PG^{u-1}\) the surviving terms have exponent
\(u\beta+(u-1)\mathbf1\) in the \(h\) variables \(X\) and
\(uj\) in \(t\), with \(\beta,j\) nonnegative. They give a
multiple of \(t^{-1}X^\beta t^j\), with
\(u(|\beta|+j)\le l+(u-1)(S-h)\).

Let \(\Omega\) list the values of \(\rho\) on the basis of
\(V_R\) given by shifted monomials times a prime-field basis of
\(E\). To see that \(\Omega\ne0\), lift a residue element of
absolute trace one to \(w\) in the valuation ring. Such an element
exists since the trace polynomial has degree less than
\(|\kappa|\) and is nonzero. Then \(\ell(w\,ds/s)=1\).
Express \((w\,ds/s)/\eta_0\in K\) as a linear combination of
monomials in \(x\) over \(E(t)\). This is possible since the
finite-dimensional domain \(E(t)[x]\) is a field. Truncating the
Laurent expansions of these finitely many coefficients sufficiently
far preserves the residue, as \(v(t)>0\). This gives a Laurent
polynomial \(f\) with \(\rho(f)=1\). Choose \(u\) larger than
every absolute value of a negative exponent of \(t\) in \(tf\)
and larger than the excess of its total degree over \(R\).
In \((tf)G^{u-1}\) no surviving \(t\)-exponent can be negative,
since it must be a multiple of \(u\). The preceding degree calculation
now gives \(\mathcal P_u(f)\in V_R\) with the same traced residue.

\emph{Multiplication between two extractions.}
Choose \(k\ge1\) least with \(q=Q^k>(R+1)D\). Every differential
from \(V_R\) has pole order at most \((R+1)D\). Indeed its factor
before \(dt\) is \(P/(tJ)\), with both degrees at most \(R+1\)
since \(\deg J\le S-h\). Homogenize to that degree and intersect
the denominator hypersurface with the curve. The degree of this
divisor bounds the order on each branch. Also \(dt\) is regular.
Choose \(b\ge1\) least with \(Q^b>h-1\).
Represent by rows the images of the basis under
\begin{equation}\label{eq:fixedresidue-map}
 W_{a,\mu}:\quad f\longmapsto
 \mathcal P_Q^{m+b}\bigl(aX^\mu\mathcal P_Q^k(f)\bigr),
 \qquad f\in V_R,
\end{equation}
where \(m\ge1\) is the number of digits of the largest exponent.
Use one digit for zero.

Write \(\mu=\sum_{i=0}^{m-1}Q^i\nu_i\). After the initial
\(k\) steps and multiplication by \(a\), apply
\[
 D_{\nu_i}(f)=\mathcal P_Q(X^{\nu_i}f),\qquad 0\le i<m.
\]
The rule for \(Q\)-th powers pulls the unprocessed higher digits
outside each extraction. Thus these are exactly the next \(m\)
steps of \eqref{eq:fixedresidue-map}. Every \(D_\nu\) preserves
\(V_{S-1}\), because
\((S-1)+h(Q-1)-R=hQ-1\). The final \(b\) zero digits return
to \(V_R\) by \eqref{eq:simplex-cartier}. This proves the
dimension and linearity assertions.

At a basis element \(f\), the left side of
\eqref{eq:common-branch-value} now reads
\[
 \sum_\mu\rho\bigl(a_\mu X^\mu\mathcal P_Q^k(f)\bigr)
   =\ell\bigl(A(x)C_q(f(x,t)\eta_0)\bigr)
   =\ell\bigl(A(x)^q f(x,t)\eta_0\bigr)
   =z\rho(f).
\]
The last equality uses \(v(A(x)^q-z)\ge q\).
The outer steps disappeared under \(\rho\) separately, so the
number of digits can differ from term to term. The inner \(k\)
steps were common. This is precisely where cancellation of poles
across the entire polynomial is permitted. For \(z\in E\) the
same proof gives the vector with entries \(\rho(zf)\), as in
\cite[\S18.3, p.~74]{OpenAICircuit2026}.

\emph{Counting an entry.}
For a basis input \(cZ^\alpha\) of \(D_\nu\) and output exponent
\(\gamma\), take the requested prime-field coordinate of
\[
 [Z^j]U,\qquad j=Q\gamma+(Q-1)\mathbf1,\qquad
 U=cZ^{\alpha+(\nu,0)}G^{Q-1}.
\]
First return zero outside the box with lower corner
\(\alpha+(\nu,0)\) and side lengths \((Q-1)S\). For the remaining
indices use the least extension \(E'/E\) with
\(N=|E'|-1>(Q-1)S\). Then
\[
 [Z^j]U=N^{-(h+1)}\sum_{y\in((E')^\times)^{h+1}}U(y)y^{-j}.
\]
Cyclic orthogonality leaves just this coefficient since no two
exponents in the box agree modulo \(N\) in every coordinate.
Testing the box first prevents aliasing from an absent exponent.
Each path guesses one canonically encoded tuple, rejects invalid
encodings, and evaluates the summand including its scalar factor.
Extend the prime-field coordinate linearly to \(E'\). For its
value represented by \(v'\in\{0,\ldots,p-1\}\), accept on exactly
\(v'\) continuations by guessing an integer below \(v'\).
Use the same rule for entries of multiplication by \(a\).
Guessing intermediate indices and accepting when all successive
tests accept computes an entry of the composite modulo \(p\).

Here \(|E'|\le Q((Q-1)S+2)\). The field data, bases and equation
evaluators therefore take advice of length polynomial in \(M\)
independent of \(\mu\). Indices fit in polynomially many bits
since \(d'\le e(S+h)^{h+1}\). For consecutive numbering, prefixes
with remaining degree budget \(r\) and \(j'\) unchosen coordinates
have \(\binom{r+j'}{j'}\) completions. Subtract the count with
budget \(r-v'\) to count those with next coordinate below \(v'\),
using zero for a negative budget. Binary search thus recovers each
coordinate in polynomial time. Finally \(k,b\) are polynomially
bounded in \(M\) and \(m=O(1+\log_2(2+|\mu|))\).
\end{proof}

For the example at the start of the section take
\(g_1=tX_1-1,\ g_2=tX_2-1+t^2\) over \(\mathbb F_p\).
Here \(S=4,\ h=2,\ d=10,\ J=t^2\) and \(\eta_0=dt/t^2\).
The test \(f=t\in V_2\) gives \(\rho(t)=1\), whereas
\(\rho(1)=0\). Neither monomial in
\(X_1^2-X_1X_2\) is regular. To see cancellation at arbitrarily
large degrees, take powers of their difference. For every \(l\ge1\),
\[
 \left(\sum_{i=0}^l(-1)^i\binom li W_{1,(2l-i,i)}\right)
 \Omega=\Omega
\]
over every prime field, including when most binomial coefficients
vanish.

\section{Spectral prices extend without changing old tensor values}
\label{sec:spectral-foundations}

The arguments below use two distinct operations on a placement.
We can extend it by a new point while preserving every old tensor
value. We can also move several indices along geodesics with
arbitrarily correlated endpoint choices. We state these results
of OpenAI in the form needed for the path estimate and for comparing
the two kinds of tensor valuations.

\subsection{The tensor semiring and placement}

Fix a coefficient field \(k\) for each tensor semiring and throughout
its completion and ultralimit constructions. Changes of field use
Lemma~\ref{lem:spectral-field-comparison}.

For a finite set \(J\) with at least two elements, a tensor has one
finite-dimensional vector space at each member of \(J\). Write
\(U\le V\) when a tensor product of local linear maps takes \(V\)
to \(U\). Tensor product groups factors at each party; direct sum
uses separate blocks at every party. Mutual restriction gives a
commutative semiring whose integer \(q\) is
\[
 \Delta_J(q)=\sum_{a=1}^q\bigotimes_{j\in J}e_a.
\]
A spectral point is a monotone semiring homomorphism to
\(\mathbb R_{\ge0}\) preserving zero and one. For every nonzero
tensor \(T\),
\(1\le F(T)\le\operatorname{rank}(T)\), by restricting a
nonzero entry and expanding \(T\) into pure tensors.
Thus the spectrum lies in a product of compact intervals, with
zero evaluated at zero. The semiring identities and monotonicity
inequalities are closed conditions, giving compactness for
pointwise evaluation.
Flattening rank across any nontrivial cut supplies a spectral point.

Adjoin trivial factors outside a nonempty subset \(S\), and denote
the corresponding diagonal by \(\Delta_S(q)\).
Write \(E_{ab}(q)=\Delta_{\{a,b\}}(q)\) for a wire between
distinct sites. For \(H=c\log_2F\), \(c\ge0\), on nonzero
tensors, put
\[
 \delta(S)=H(\Delta_S(2)),\qquad
 d(a,b)=H(\Delta_{\{a,b\}}(2)).
\]
When \(a=b\) the singleton diagonal has price zero.
Write \(d_F\) for the distance when \(c=1\). The diagonal of size \(q^n\)
lies by restriction between the diagonals of sizes
\(2^{\lfloor n\log_2q\rfloor}\) and
\(2^{\lceil n\log_2q\rceil}\). Divide prices by \(n\)
and pass to the limit to get
\(H(\Delta_S(q))=\delta(S)\log_2q\) for \(q\ge1\). Concatenating two wires
proves the triangle inequality. Copying a common label along a tree,
and deleting all but two diagonal factors, give
\begin{equation}\label{eq:spectral-tree}
 \operatorname{diam}(S)\le\delta(S)
       \le\sum_{ab\in\mathcal T}d(a,b)
\end{equation}
for every tree joining \(S\), including trees with auxiliary sites.

The normalization on a subset must be retained. Let \(G\) be the
evaluation induced on \(S\) by a spectral point on \(J\), and put
\(e=\log_2G(\Delta_S(2))\). For \(e=0\), rank bounds give
\(G(T)=1\) on every nonzero tensor on \(S\). For \(e>0\),
\(G^{1/e}\) is a normalized spectral point on \(S\). To verify
the only nonautomatic axiom, expand \((U\oplus V)^{\otimes n}\)
according to the number of copies of \(U\). The block indexed by
\(j\) has value
\[
 G(U)^jG(V)^{n-j}\binom nj^e.
\]
Each block is a restriction of the whole; the whole is an ordinary
sum of its \(n+1\) blocks. Its value lies between the largest
displayed number and \(n+1\) times that number. The same comparison
applied to the binomial expansion of
\((G(U)^{1/e}+G(V)^{1/e})^n\), followed by roots and a limit,
proves additivity of \(G^{1/e}\).

A spectral space carries compatible such prices on all its finite
placements, with distance equal to binary-wire price. Inserting trivial
factors or grouping indices at a common point leaves the price unchanged. Transporting an index of dimension \(q_i\)
along a wire, in either direction, proves
\begin{equation}\label{eq:spectral-transport}
 |H(T;x)-H(T;y)|\le\sum_i d(x_i,y_i)\log_2q_i.
\end{equation}
Thus zero-distance points can be identified, and a nonzero tensor
at one point has price zero. Normalization on the occupied set gives
the ordinary-sum estimate
\begin{equation}\label{eq:spectral-sum}
 H\left(\sum_{i=1}^r T_i\right)
 \le\delta(S)\log_2\sum_{i=1}^r2^{H(T_i)/\delta(S)}
 \le\max_iH(T_i)+\delta(S)\log_2r.
\end{equation}
The first displayed bound is used when \(\delta(S)>0\). When
\(\delta(S)=0\), every nonzero tensor on \(S\), including a
nonzero sum, has price zero. We use \(H(0)=-\infty\), so the
zero sum is also covered by the final maximum bound whenever a
summand is nonzero.

\begin{lemma}\label{lem:spectral-limits}
Metric completions and pointed metric ultralimits of spectral spaces,
including common positive rescalings of their distances and prices,
carry the induced compatible spectral prices.
\end{lemma}
\begin{proof}
For completion, use the limit of prices along each Cauchy placement.
Equation~\eqref{eq:spectral-transport} proves existence and independence
of its representing sequences. In an ultralimit each placed index
remains at bounded distance from the basepoint. Moving them all to
that basepoint bounds every fixed nonzero tensor price. The ultralimit
of these prices is again independent of representatives by the same
inequality. For any positive-diameter finite limit set,
\eqref{eq:spectral-tree} bounds its diagonal scale above and away
from zero. Divide by that scale; the spectral axioms are closed
equalities and inequalities, so they persist in the limit. A collapsed
set has zero price on every nonzero tensor by transport. These rules
agree upon inserting trivial factors or merging indices, proving
compatibility.
\end{proof}

\subsection{Strict inequalities give exact restrictions with one catalyst}

Fritz's strict comparison theorem
\cite[Corollary~2.18, pp.~9--10]{Fritz2020v6}
strengthens Strassen's Positivstellensatz and Zuiddam's formulation.
Strict inequality at every monotone semiring homomorphism gives
an inequality after a common nonzero multiplicative factor and
an additive summand. In using the separation argument
\cite[pp.~14--17]{Fritz2020v6}, one takes extreme points of
the compact cap, and division of a certificate with additive
term \(w\) by \(n\) leaves \(w/n\) on both sides.
The following consequence is
\cite[Lemma~2.2, pp.~9--10]{OpenAIEuclidean2026}.
We derive it directly from the additive certificate to keep track
of the quantifier on the tensor power.

\begin{lemma}\label{lem:spectral-comparison}
For nonzero tensors \(X,Y\) on \(J\) satisfying \(F(X)<F(Y)\)
at every spectral point, there is an integer \(K\ge1\) such that
\(X^{\otimes n}\le K Y^{\otimes n}\) for every \(n\ge1\).
\end{lemma}
\begin{proof}
The tensor semiring satisfies the boundedness hypotheses of Fritz's
corollary: every nonzero element lies between one and an integer,
and flattening rank proves that the embedded integers keep their
usual order. Compactness supplies an integer \(b\) such that
\(bF(Y)>(b+1)F(X)\) simultaneously. The cited corollary gives
nonzero \(c\) and some \(w\) with
\[
 bcY+w\ge(b+1)cX+w.
\]
Choose an integer \(q\) with \(qcY\ge w\). Repeating this
inequality \(q\) times while retaining the additive factor yields
\[
 q(b+1)cY\ge qbcY+w\ge q(b+1)cX+w\ge q(b+1)cX.
\]
With \(c'=q(b+1)c\), we have \(c'Y\ge c'X\). Reusing this
same factor proves \(c'Y^n\ge c'X^n\). Finally
\(1\le c'\le K\) for an integer \(K\), and monotonicity gives
the required restriction.
\end{proof}

For bilinear maps the field-extension theorem is Strassen's
\cite[Theorem~3.10, p.~126]{Strassen1988Original}. We use the
arbitrary-party form of OpenAI
\cite[Lemma~2.3, pp.~10--11]{OpenAIEuclidean2026}.

\begin{lemma}\label{lem:spectral-field-comparison}
For a field extension \(k\subseteq K\), spectral points over the
two fields have the same possible simultaneous values on any
family of tensors defined over \(k\).
\end{lemma}
The order of the two powers in the cited proof is important.
A missing spectral point would be separated from the compact
image on finitely many coordinates by a rational polynomial.
Clearing denominators and separating its two signs would give
\(F(X)>F(Y)\) over \(k\), with the reverse strict inequality
at every point over \(K\). Lemma~\ref{lem:spectral-comparison}
would give \(X^m\le CY^m\) over \(K\) with \(C\) independent of
\(m\). Specializing the maps at a maximal ideal gives the
restriction over a finite extension \(L_m/k\)
\cite[Tag~00FV]{Stacks00FV00FY}. Expand the local maps of its
\(n\)-th power in a basis and apply a \(k\)-linear functional
taking one to one. There is only one map per party even after
powering. Thus
\[
 F(X)^{mn}\le[L_m:k]^{|J|}C^n F(Y)^{mn}.
\]
Taking \(n\)-th roots and letting \(n\) tend to infinity first
eliminates the field degree. Then the \(m\)-th root eliminates
\(C\), a contradiction.

\subsection{Extending a placement and moving its indices}

The next theorem is \cite[Theorem~3.1, pp.~11--13]{OpenAIEuclidean2026}.
In the first assertion the specified distances add to exactly the
old distance. In the second the total price of the new star is
minimized over extensions of the \emph{given} spectral point.
Agreement just on the old wires would be insufficient.

\begin{theorem}\label{thm:spectral-extension}
Let \(F\) be a spectral point on \(J\), and let \(a,b\in J\) be distinct.
For any nonnegative \(\lambda_a,\lambda_b\) with
\(\lambda_a+\lambda_b=d_F(a,b)\), it extends to a spectral
point on \(J\cup\{p\}\) preserving every old tensor value and
satisfying
\(d_{F'}(a,p)=\lambda_a\),
\(d_{F'}(p,b)=\lambda_b\).
More generally, for nonnegative integers \(w_i\), define
\[
 g_F(w)=\sup_{h\in\mathbb Z_{\ge1}}\ \sup_{T\in\bigotimes_{i\in J}k^{2^{hw_i}},\ T\ne0}
                 h^{-1}\log_2F(T).
\]
The minimum of \(\sum_iw_i d_{F'}(p,i)\) over all extending
spectral points exists and equals \(g_F(w)\).
\end{theorem}

For the convexity statement it matters that the endpoint law
may be supported on two opposite corners of the choice cube.
Separate convexity would only give the product law.
The following results are \cite[Lemma~3.2, Proposition~3.3
and Corollary~3.4, pp.~13--16]{OpenAIEuclidean2026}.

\begin{proposition}\label{prop:spectral-joint-convexity}
For each marked index \(i\), let \(z_i\) divide the distance
between \(a_i,b_i\) in the fraction \(t_i\). For every
probability law \(\mu\) on endpoint choices with those
marginals,
\[
 H(T;z)\le\mathbb E_\mu H(T;x).
\]
\end{proposition}

Here \(x_i=b_i\) with probability \(t_i\) and \(x_i=a_i\)
otherwise. The one-index case uses exterior multiplication
\(L_i\) and contraction \(D_j\), with
\(D_j L_i+L_i D_j=\mathbf1_{i=j}I\). In the joint case the
proof splits tensor powers until the endpoint bounds are nearly
additive functions of the individual endpoint choices. The
expectation of an additive function depends only on the marginals.
For synchronized motion all the \(t_i\) equal \(t\), and we can
use the first tuple with probability \(1-t\) and the second
with probability \(t\).

\begin{corollary}\label{cor:spectral-geodesic}
Every spectral space embeds, preserving all prices, in a complete
uniquely geodesic spectral space. Tensor prices are convex when
all indices move along synchronized geodesics. In particular
\[
 d([a,b]_t,[c,e]_t)\le(1-t)d(a,c)+td(b,e).
\]
\end{corollary}

In particular the bound holds between any two choices of a
segment with the same endpoints. Its right side is then zero.
The embedding uses midpoint extensions on finite sets, compactness
for simultaneous prescriptions, iteration and completion by
Lemma~\ref{lem:spectral-limits}.

\subsection*{A logarithmic bound for paths to flattening ranks}

Zhou constructs paths to all bipartition flattenings over every
field \cite[Corollary~4.8, p.~69]{HuanyiZhouSpectral2026}. In fact
the open set where a specified edge has positive price strongly
deformation retracts onto the locus where that price is one
\cite[Theorem~4.7, p.~68]{HuanyiZhouSpectral2026}. Over \(\mathbb C\),
Vrana and Zuiddam prove global contractibility
\cite[Theorem~3.1, pp.~21--26]{VranaZuiddam2026Connected}.

We ask how far one has to travel if we measure \emph{all} the
evaluations at once. For nonzero \(T\), let
\(\widetilde R(T)=\lim_n\operatorname{rank}(T^{\otimes n})^{1/n}\).
Taking powers gives \(1\le F(T)\le\widetilde R(T)\). Thus
\[
 \rho(F,G)=\sup_{\widetilde R(T)>1}
 \frac{|\log_2 F(T)-\log_2 G(T)|}{\log_2\widetilde R(T)}
\]
is a metric bounded by one on the normalized spectrum. The omitted
evaluations are constant.

\begin{corollary}[Paths to a flattening rank]
\label{cor:spectral-path-connected}
Over any field, let \(J=A\sqcup B\) be a bipartition of \(k\ge2\)
parties into nonempty sets. From any normalized spectral point \(F\)
there is a path to the flattening rank \(R_{A\mid B}\) satisfying
\[
 \rho(F_s,F_t)\le C_k |s-t|,\qquad
 C_k=\min\{4(k-2),\,6\ln(2k-3)\}.
\]
On each open set \(d_F(a,b)>0\) for specified \(a\in A,b\in B\)
one can choose paths jointly continuous in \(F,t\) for pointwise
evaluation, with a speed bound depending on \(k,d_F(a,b)\).
\end{corollary}

\paragraph{Proof outline.}
Keep the two ends of a cross edge fixed. Move each remaining party
to the end on its own side. Transport gives a linear bound in \(k\).
To get a logarithm, use convexity before dividing by the diagonal
price. A large negative slope forces that price to have been large
earlier. Its reciprocal square therefore supplies a single change of
parameter for every tensor.

\begin{proof}
Realize \(F\) at sites \(x_j\) in a complete geodesic spectral space
by Corollary~\ref{cor:spectral-geodesic}, identifying sites at
distance zero. Set
\[
 D_*=\max_{i\in A,j\in B}d(x_i,x_j),\qquad D=d(x_a,x_b)>0.
\]
A spanning tree across the cut gives \(1\le(k-1)D_*\) by
\eqref{eq:spectral-tree}, so such an edge exists. The case \(k=2\)
is constant by matrix rank. Suppose \(k\ge3\).
Put \(y_j=x_a\) on \(A\), \(y_j=x_b\) on \(B\), and
\[
 x_j(u)=[x_j,y_j]_u,\qquad
 \delta(u)=H(\Delta_J(2);x(u)),\qquad
 h(u)=\frac{H(T;x(u))}{\log_2\widetilde R(T)}
 \quad(\widetilde R(T)>1).
\]
Here \(H(T;x)=\log_2 F(T)\) at the initial placement. At every
\(u\), dividing prices by \(\delta(u)\) gives the logarithms of
a normalized spectral point. Indeed, grouping coincident legs
preserves products and restrictions and takes a direct sum to the
direct sum of the grouped tensors up to mutual restriction. Project
each grouped leg onto the two pure blocks and include them back.
The fixed edge gives \(\delta\ge D\). At \(u=1\) grouping leaves
a matrix, equivalent to a wire of dimension \(R_{A\mid B}(T)\).
Thus the endpoint is the required flattening.

Both \(h,\delta\) are convex, \(0\le h\le\delta\), and \(\delta\)
is nonincreasing from \(1\) to \(D\). Both are \(L\)-Lipschitz
for \(L=2(k-2)D_*\). Indeed only \(k-2\) sites move and each
travels at most \(2D_*\), via the opposite anchor. In a rank
decomposition of \(T^{\otimes n}\), each leg is supported on a
space of dimension at most \(\operatorname{rank}(T^{\otimes n})\). Apply \eqref{eq:spectral-transport}
on these spaces, divide by \(n\) and pass to the limit. The binary
diagonal itself has rank two. Consequently \(h/\delta\) is
\(2L/D\)-Lipschitz. Taking \(D=D_*\) proves the first bound.

For the second, define
\[
 I(u)=L^{-1}+\int_0^u\frac{dv}{\delta(v)^2},
 \qquad W(u)=\ln I(u)-\ln(1-u+D/L).
\]
For \(g=h\) or \(\delta\), we claim that almost everywhere
\begin{equation}\label{eq:spectral-speed}
 -2\frac{I'(u)}{I(u)}\le \frac{g'(u)}{\delta(u)}
                 \le \frac{2}{1-u+D/L}.
\end{equation}
For a positive derivative use the two upper bounds \(L\) and
\((g(1)-g(u))/(1-u)\le D/(1-u)\). For \(g'(u)=-b<0\), the
supporting line gives \(\delta(v)\ge g(v)\ge b(u-v)\) for
\(0\le v\le u\). Extend \(\delta(v)=1-Lv\) to \(v<0\).
The same lower bound holds there since \(bu\le g(0)\le1\)
and \(b\le L\). Hence
\[
 I(u)=\int_{-\infty}^u\frac{dv}{\delta(v)^2}
 \le\int_0^\infty\frac{dr}{\max\{\delta(u),br\}^2}
 =\frac{2}{b\delta(u)}.
\]
This proves \eqref{eq:spectral-speed}. Since the interval in that
estimate contains zero, it contains both \(h'/\delta\) and
\((h/\delta)\delta'/\delta\). Their difference has absolute value
at most its length \(2W'\). Integrate for each tensor separately
and then take the supremum. Making \(W\) affine in the new parameter
gives a path of speed at most
\[
 2(W(1)-W(0))\le 2\ln\big((1+L/D^2)(1+L/D)\big).
\]
For \(D=D_*\) we have \(1+L/D=2k-3\) and
\(1+L/D^2\le1+2(k-2)(k-1)\le(2k-3)^2\).
Use the better of the two parametrizations.

For joint continuity fix a positive cross edge, without requiring
maximality. Use the same construction, for instance with the
parameter \(W\). Here \(D_*\le1\), so the bound depends only on
\(k,D\). As in \cite[Theorem~4.7, p.~68]{HuanyiZhouSpectral2026},
retain both old and moving slots. The joint diagonal price stays
one by convexity and deletion. Any cluster point of these enlarged
spectral points along a convergent net of \((F,u)\) retains the
old prices and all distances specifying the interpolations.
In a complete geodesic extension these data determine every price
by \cite[Lemma~5.2, pp.~18--19]{OpenAIMatrix2026} and the curvature
theorem below. Compactness gives joint continuity. In particular
\(\delta\) varies continuously in the uniform norm on \([0,1]\)
by the common Lipschitz bound. So do \(W\) and the inverses of
its increasing affine normalizations locally where \(D>0\).
This gives the asserted continuity on the open set.
\end{proof}

Thus even in \(\rho\) two points can be joined through a fixed
flattening. Finite joint evaluation images are path-connected.
For a single tensor the image is the interval from asymptotic
subrank to asymptotic rank by Strassen duality
\cite[Theorem~2.15, p.~25]{HuanyiZhouSpectral2026}.
Here subrank is the largest diagonal size restricting from the
tensor, and its asymptotic value is the limit of its \(n\)-th
roots on tensor powers. For the zero tensor the image is \(\{0\}\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.2cm,y=2.65cm,font=\small]
\draw[->,ink] (0,0)--(1.09,0) node[right]{\(u\)};
\draw[->,ink] (0,0)--(0,1.15);
\draw[gray,dotted] (.5,0)--(.5,.5)--(0,.5);
\draw[very thick,teal] (0,1)--(.5,.5)--(1,.5) node[right]{\(\delta\)};
\draw[thick,rust,dashed] (0,1)--(1,0) node[pos=.78,above right]{\(h\)};
\node[left] at (0,1){\(1\)};
\node[left] at (0,.5){\(\tfrac12\)};
\node[below] at (.5,0){\(\tfrac12\)};
\node[below] at (1,0){\(1\)};
\begin{scope}[xshift=7.1cm]
\draw[->,ink] (0,0)--(1.09,0) node[right]{\(u\)};
\draw[->,ink] (0,0)--(0,1.15);
\draw[gray,dotted] (.5,0)--(.5,1);
\draw[very thick,ink] (0,1)--(.5,1)--(1,0);
\node[above right] at (.54,.91){\(h/\delta\)};
\node[left] at (0,1){\(1\)};
\node[below] at (.5,0){\(\tfrac12\)};
\node[below] at (1,0){\(1\)};
\end{scope}
\end{tikzpicture}
\caption{Why estimate slopes before normalization in
Corollary~\ref{cor:spectral-path-connected}? Fix sites at \(0\)
and \(1/2\) on a spectral segment. A third moves from \(-1/2\)
to \(1/2\). Its wire to \(1/2\) costs \(h=1-u\). The common
label costs the diameter \(\delta=\max\{1/2,1-u\}\) by
\eqref{eq:spectral-tree} along the ordered sites. Both curves
are convex. The normalized wire price on the right is concave.}
\label{fig:price-speed}
\end{figure}

\section{An integral crossing identity with a controllable imbalance}
\label{sec:integral-shifted-crossing}

OpenAI's shifted crossing theorem
\cite[Theorem~4.1, pp.~16--19]{OpenAIEuclidean2026}
trades one of two factorization ranks against the other. We will
derive it from the simultaneous finite factorizations of Claude
\cite[Proposition~B.2]{Anthropic2026} in
Corollary~\ref{cor:meixner-to-shifted-crossing}. We state it here
to explain which information enters the metric argument.

\begin{theorem}[Integral shifted crossing]\label{thm:integral-shifted-crossing}
For positive real numbers \(t,u\), set \(S=t^2+u^2\). For every
\(\delta\in(-S,S)\), there are positive integers \(d_X(n),d_Y(n)\)
and integer tensors \(A_n,B_n\) such that
\[
 E_{X_+X_-}(d_X(n))E_{Y_+Y_-}(d_Y(n))=A_n+B_n,
 \qquad
 \log_2d_X(n)=nt+o(n),\quad \log_2d_Y(n)=nu+o(n).
\]
The tensor \(A_n\) factors through an integer free module of rank
at most \(2^{n\sqrt{S+\delta}+o(n)}\) on the cut
\(X_+Y_+\mid X_-Y_-\). The tensor \(B_n\) factors through one of
rank at most \(2^{n\sqrt{S-\delta}+o(n)}\) on the cut
\(X_+Y_-\mid X_-Y_+\). Base change therefore gives the same
decomposition and bounds over every field.
\end{theorem}

In the exterior-algebra proof the two cuts come from the two
orders of expansion of a product of operators. A shift \(s\)
in the extracted coefficient changes the two intermediate energy
bounds from \(E+H\) to \(E+H+s\) and \(E+H-s\).
The change of basis at the boundary is integral. Indeed, the
scalar pairing in \cite[(4.1), pp.~17--18]{OpenAIEuclidean2026}
is, up to row signs, a minor of the matrix
\(\bigl(\binom{i+j}{i}\bigr)_{i,j\ge0}=PP^{\mathsf T}\), where
\(P_{ij}=\binom ij\). For a fixed number of particles the
corresponding compound of \(P\) is unit lower triangular in
lexicographic order. A nonzero minor requires the increasing
column indices to be componentwise bounded by the row indices.
Thus restricting to subsets \(I\) with
\(\sum_{i\in I}(i+1/2)\le H\) retains every nonzero Cauchy--Binet
term. The restricted pairing is unimodular.
In the half-integer grading of Kac and Wang
\cite[\S4, pp.~37--38]{KacWang1993v1} the modes
\(\phi_{-r-1/2}\) and \(\phi_{r+1/2}\) act by wedging with
\(e_r\) and contracting by its dual. Thus
\(\phi_i\phi_j+\phi_j\phi_i=\delta_{i,-j}\), and positive
modes annihilate the vacuum.
For another integral construction see Khoruzhii
\cite[\S\S3--4]{Khoruzhii2026Assisted}, who credits OpenAI Codex
for work on its formalization.

The two bounds in the theorem apply to \emph{different} tensors.
When a price estimate needs both bounds on the same tensor,
we will instead choose a coefficient before grouping them
(Proposition~\ref{prop:meixner-crossing-inequality}).

\section{Crossing decompositions force nonpositive curvature}
\label{sec:euclidean-geometry}

We retain the fixed coefficient field and the compatible tensor prices
\(H(T;x)\) of the preceding sections. The metric between two sites is the
price of their binary wire. Corollary~\ref{cor:spectral-geodesic} supplies
complete uniquely geodesic extensions, preserving all old tensor prices,
and the inequality
\begin{equation}\label{eq:geom-busemann}
 d([a,b]_s,[c,e]_s)
 \leq(1-s)d(a,c)+s d(b,e),\qquad 0\leq s\leq1.
\end{equation}
The metric results we use here are OpenAI's
\cite[Lemma~4.2, Theorem~4.3 and Lemma~4.4,
pp.~19--22]{OpenAIEuclidean2026}. A free shift in
Theorem~\ref{thm:integral-shifted-crossing} forces the parallelogram
identity in the dual of any realized normed plane. Their proof of
curvature applies this to sectors, passing to rescaled limits at
a midpoint. We state the sector conclusion because the matrix
argument of Chapter~V needs its equality information.

\begin{lemma}[Sectors with linear separation]\label{lem:geom-affine-sector}
Let \(a,b\) be constant-speed geodesics from \(o\) in a complete
geodesic spectral space, both defined on \([0,R]\), and suppose
\(d(a(r),b(r))=cr\) there. The map
\[
 \Phi(u,v)=[a(u+v),b(u+v)]_{v/(u+v)},\qquad
 \Phi(0,0)=o,
\]
on \(u,v\geq0\), \(u+v\leq R\), has a pullback distance induced by a
positive semidefinite quadratic form on the coordinate plane.
The same statement holds on the whole quadrant for rays satisfying
the same separation identity.
\end{lemma}

\begin{lemma}[The squared midpoint bound and its equality case]
\label{lem:geom-squared-midpoint}
For three points \(x,y,z\) of a complete geodesic spectral space, and
\(m=[x,y]_{1/2}\),
\begin{equation}\label{eq:geom-midpoint}
 d(z,x)^2+d(z,y)^2\geq2d(z,m)^2+\frac12d(x,y)^2.
\end{equation}
At equality, the sectors formed by the original segments
\((mx,mz)\) and \((my,mz)\) have the Euclidean pullback distances of
Lemma~\ref{lem:geom-affine-sector}, allowing degeneracy.
\end{lemma}

For clarity we include the passage to triangle comparison. It
also specifies the inequality used for the stability estimates.

\begin{theorem}[Nonpositive curvature of spectral spaces]
\label{thm:geom-catzero}
Every complete geodesic spectral space is a \(\operatorname{CAT}(0)\)
space. Every spectral space embeds, preserving all tensor prices, in a
complete \(\operatorname{CAT}(0)\) spectral space.
\end{theorem}
\begin{proof}
The midpoint bound is the classical characterization recorded by
Ballmann \cite[Proposition I.5.1, p.~20]{Ballmann1995Author}. We give the
comparison calculation. Iteration at dyadic fractions, followed by
continuity, gives
\begin{equation}\label{eq:geom-cn}
 d(z,[x,y]_s)^2\leq(1-s)d(z,x)^2+s d(z,y)^2
                         -s(1-s)d(x,y)^2.
\end{equation}
Consider a triangle with vertices \(A,B,C\), side lengths
\(a=d(B,C)\), \(b=d(A,C)\), \(c=d(A,B)\), and points
\(p=[A,B]_s\), \(q=[A,C]_t\). Apply \eqref{eq:geom-cn} first on
\(AB\) with comparison point \(q\), and then on \(AC\) with
comparison point \(B\). Substitution gives
\[
 d(p,q)^2\leq s(s-t)c^2+t(t-s)b^2+st a^2.
\]
In a Euclidean comparison triangle with \(A\) at the origin, the right
side is exactly \(\|sB-tC\|^2\), by the cosine identity. This is the
triangle comparison required for \(\operatorname{CAT}(0)\); pairs on
one edge already have their comparison distance. Every pair of triangle
edges has a common vertex, so these cases exhaust the definition.
The embedding assertion follows from
Corollary~\ref{cor:spectral-geodesic}.
\end{proof}

\begin{lemma}[Filling a rectangle]\label{lem:geom-rectangle}
Four points of a complete geodesic spectral space with the six
distances of a Euclidean rectangle lie in an isometrically embedded
copy of that whole rectangle, obtained by successive geodesic
interpolation.
\end{lemma}

We record the equality condition for the quadrilateral inequality
as well. It will be used in the rank comparison before we know that
the four points are a rectangle.

\begin{proof}
The midpoint bound gives, for any four points,
\begin{equation}\label{eq:geom-quadrilateral}
 d(A,C)^2+d(B,D)^2\leq
 d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2.
\end{equation}
Indeed apply \eqref{eq:geom-midpoint} on \(AC\) with comparison
points \(B,D\), add, and use
\(d(B,D)^2\leq2d(B,m)^2+2d(m,D)^2\).
At equality, equality in the last estimate puts \(m\) at the
midpoint of \(BD\), and both preceding midpoint inequalities are
equalities. Apply the midpoint inequality on \(BD\) with comparison
points \(A,C\) as well. If \(x,y,z,w\) are the four cyclic squared
side lengths and \(Q=d(A,m)^2+d(B,m)^2\), the same total equality
forces \(x+y=z+w=x+w=y+z=2Q\). Thus \(x=z\) and \(y=w\):
opposite sides have equal lengths in every equality configuration.

For a rectangle, center its Euclidean model at zero. The opposite
vertices have their full distances. The assertion follows from
Corollary~\ref{cor:exact-forced-flat} below, whose proof uses only
the squared-distance inequality and the barycenter estimates.
This also gives the cube assertion in
\cite[\S4.4, pp.~22--23]{OpenAIEuclidean2026}.
\end{proof}

\begin{lemma}[Filling a cube]\label{lem:geom-cube}
The corners of a scaled Euclidean cube in a complete geodesic spectral
space extend, by finitely many successive coordinate interpolations,
to an isometric copy of the whole cube. Its image is compact and convex.
\end{lemma}

Indeed the cube is again centrally symmetric. The isometry of
its filled hull carries the successive coordinate interpolations
to geodesic interpolations by uniqueness.

\paragraph{The classical splitting used later.}
The routing argument uses the following form of Ballmann's parallel-set
splitting. It requires neither properness nor geodesic completeness of
the ambient space.

\begin{theorem}[Parallel-set splitting, Ballmann]
\label{thm:geom-parallel-splitting}
Let \(X\) be a Hadamard space and \(\sigma:\mathbb R\to X\) a
unit-speed line. The union \(P\) of lines parallel to \(\sigma\) is
closed and convex, and splits isometrically as \(Q\times\mathbb R\),
where \(Q\) is closed and convex. The second-factor lines are precisely
the parallel lines \cite[Corollary I.5.8(ii) and Proposition I.5.9,
pp.~22--23]{Ballmann1995Author}.
\end{theorem}

\section{A missing flat dimension excludes a cube uniformly}
\label{sec:geometric-cube-exclusion}

Suppose for contradiction that some dimension is missing.
The reduction to a finite prime field and the uniform cube gap
are due to OpenAI \cite[\S7, pp.~29--30, in particular Lemma~7.1]{OpenAIEuclidean2026}.
A spectral \(a\)-flat means an isometric copy of Euclidean
\(\mathbb R^a\) in a spectral space over the indicated field.

\begin{lemma}[Transfer of spectral flats between fields]
\label{lem:geom-field-transfer}
For a fixed positive integer \(a\), existence of a spectral
\(a\)-flat over every finite prime field implies existence of a
spectral \(a\)-flat over every field.
\end{lemma}
For positive characteristic apply
Lemma~\ref{lem:spectral-field-comparison} to the wires on each
finite configuration. For characteristic zero, the same lemma
reduces the problem to \(\mathbb Q\). The compactness argument
in the cited proof takes limits of the evaluations of all rational
tensors at increasing primes. The scale of a positive-diameter
configuration stays between its diameter and a fixed spanning-tree
length by \eqref{eq:spectral-tree}. Every fixed rational
restriction survives away from finitely many primes.
An exhaustion of \(\mathbb Q^a\), a pointed ultralimit at zero
and completion give the flat.

\begin{proposition}[Uniform exclusion of a larger cube]
\label{prop:geom-cube-exclusion}
When a finite prime field has a largest realized spectral flat
dimension \(k\), the distance array of the corners of the Euclidean
unit \((k+1)\)-cube has positive distance, in the maximum norm, from
the arrays of equally many points in complete
\(\operatorname{CAT}(0)\) spectral spaces over that field, allowing
arbitrary positive common rescaling of their metrics and prices.
\end{proposition}
\begin{proof}
A zero gap would realize all corners in a pointed ultralimit.
By Lemma~\ref{lem:geom-cube} they fill the cube in a complete
geodesic extension. Rescaling about its center would give a
\((k+1)\)-flat. We detail this last implication in the stronger
test \eqref{eq:cube-from-diameters} below, which requires only
one price in addition to upper bounds on wire lengths.
\end{proof}

To apply this proposition in the existence argument, a missing
dimension over any field yields a missing dimension over some finite
prime field by Lemma~\ref{lem:geom-field-transfer}. Realized dimensions
are downward closed. A spectral line always exists: start with a
two-point flattening-rank metric, use geodesic extension to insert its
segment, rescale that segment to unbounded lengths, and take a pointed
ultralimit at its midpoint. Thus the largest realized dimension in
the resulting contradiction argument satisfies \(k\geq1\).

\section{Barycenters and projections in complete nonpositively curved spaces}
\label{sec:anthropic-cat0-toolkit}

The unitriangular argument uses minimization of squared distances,
barycenters and nearest-point projections. Unless otherwise specified we work in any complete
geodesic space satisfying \eqref{eq:geom-cn}, in particular
the space of Theorem~\ref{thm:geom-catzero}. The finite-measure forms below are classical: minimization, the weighted quadrilateral inequality, variance and projection are proved by Sturm \cite[Proposition~1.7, p.~3; Propositions~2.4 and~2.6, pp.~6--9; Propositions~4.3--4.4, pp.~14--15; Theorem~4.9, pp.~18--20]{Sturm2003Read}. His Wasserstein contraction theorem \cite[Theorem~6.3, p.~25]{Sturm2003Read} applies to the explicit coupling \(W^{-1}\sum_iw_i\delta_{(x_i,x_i')}\). Page numbers in these citations refer to the author preprint.

For points \(x,y\), write \([x,y]_t\) for the point at fraction
\(t\in[0,1]\) on their geodesic. The input inequality is
\begin{equation}\label{eq:toolkit-cn-input}
 d(z,[x,y]_t)^2\le (1-t)d(z,x)^2+t d(z,y)^2
                 -t(1-t)d(x,y)^2.
\end{equation}
It also proves uniqueness of this point from its distances to the
endpoints. Indeed, when a point \(q\) has distances \(t d(x,y)\)
and \((1-t)d(x,y)\) to \(x,y\), substituting \(z=q\) in
\eqref{eq:toolkit-cn-input} makes its right side zero. In particular
all isometries preserve these geodesics.

\begin{lemma}[Ba\v{c}\'{a}k's strongly convex minimization theorem]
\label{lem:toolkit-minimum}
Let \(F\) be a nonempty closed convex subset of the space, and let
\(G:F\to\mathbb R_{\ge0}\) be continuous. Suppose that a number
\(c>0\) satisfies
\[
 G([x,y]_t)\le(1-t)G(x)+tG(y)-c t(1-t)d(x,y)^2
 \quad(x,y\in F,\ 0\le t\le1).
\]
Then \(G\) has a unique minimizer \(b\) on \(F\), and
\begin{equation}\label{eq:toolkit-variance-general}
 G(y)\ge G(b)+c d(y,b)^2\qquad(y\in F).
\end{equation}
\end{lemma}
\begin{proof}[Specialization of Ba\v{c}\'{a}k's minimization theorem]
The closed convex subspace \(F\), with its induced metric, is a
Hadamard space. Apply the strong-convexity minimization theorem
stated and proved by B\"erd\"ellima
\cite[Proposition~3, pp.~4--5]{Berdellima2020Mosco}, who credits
Ba\v{c}\'{a}k \cite[Proposition~2.2.17]{Bacak2014Hadamard},
to \(f=G\) and \(\mu=2c\). The function is finite, continuous and
bounded below, so it satisfies the properness and closedness
conditions. We use the convention in the one-segment argument
on p.~5, with penalty \(\mu t(1-t)d(x,y)^2/2\).
Equation~(10) gives \eqref{eq:toolkit-variance-general}, which
also implies uniqueness.
\end{proof}

\begin{lemma}[The two-parameter quadrilateral estimate]
\label{lem:toolkit-box}
For four points \(x,v,p,p'\) and \(s,t\in[0,1]\),
\begin{align}
 &t(1-t)d(x,v)^2+s(1-s)d(p,p')^2 \notag\\
 &\quad\le(1-t)(1-s)d(x,p)^2+(1-t)s d(x,p')^2
       +t(1-s)d(v,p)^2+ts d(v,p')^2.
 \label{eq:toolkit-box}
\end{align}
Consequently, for arbitrary \(x,y,u,v\),
\begin{equation}\label{eq:toolkit-reshetnyak}
 d(x,v)^2+d(y,u)^2
 \le d(x,u)^2+d(y,v)^2+2d(x,y)d(u,v).
\end{equation}
In particular,
\begin{equation}\label{eq:toolkit-quadrilateral}
 d(x,v)^2+d(y,u)^2
 \le d(x,u)^2+d(y,v)^2+d(x,y)^2+d(u,v)^2.
\end{equation}
Equality in \eqref{eq:toolkit-quadrilateral} forces
\(d(x,y)=d(u,v)\) and \(d(x,u)=d(y,v)\).
\end{lemma}
\begin{proof}
For \(q=[p,p']_s\), the triangle inequality and
\[
 (1-t)a^2+t b^2-t(1-t)(a+b)^2=((1-t)a-tb)^2\ge0
\]
give
\(t(1-t)d(x,v)^2\le(1-t)d(x,q)^2+t d(v,q)^2\).
Apply \eqref{eq:toolkit-cn-input} to both terms on the right. Their
negative terms add to \(-s(1-s)d(p,p')^2\), giving
\eqref{eq:toolkit-box}.

To derive the second assertion, first denote four points in cyclic
order by \(x_1,x_2,x_3,x_4\). In \eqref{eq:toolkit-box} take
\(x=x_1\), \(v=x_3\), \(p=x_4\), \(p'=x_2\), and
\(s=t=\tau/(1+\tau)\), where \(\tau>0\). Multiplication by
\((1+\tau)^2/\tau\) yields
\[
 d(x_1,x_3)^2+d(x_2,x_4)^2-d(x_1,x_2)^2-d(x_3,x_4)^2
 \le \tau^{-1}d(x_1,x_4)^2+\tau d(x_2,x_3)^2.
\]
The infimum of \(a^2/\tau+\tau b^2\) over \(\tau>0\)
is \(2ab\). For \(a,b>0\), take \(\tau=a/b\); when
either vanishes, let \(\tau\) tend to the appropriate endpoint.
Relabel \((x_1,x_2,x_3,x_4)=(x,u,v,y)\). This proves
\eqref{eq:toolkit-reshetnyak}.

The inequality \(2ab\le a^2+b^2\) now proves
\eqref{eq:toolkit-quadrilateral}. Equality in the latter forces
\((d(x,y)-d(u,v))^2=0\). Interchange \(y\) and \(u\) in
the same argument to obtain the other asserted equality.
\end{proof}

\begin{proposition}[Barycenters and their displacement bound]
\label{prop:toolkit-barycenter}
Let \(x_1,\ldots,x_n\) be points, and let \(w_i\ge0\) with
\(W=\sum_iw_i>0\). There is a unique point
\(b=\operatorname{bar}((w_i,x_i)_i)\) minimizing
\(\sum_iw_i d(y,x_i)^2\). It satisfies
\begin{equation}\label{eq:toolkit-barycenter-variance}
 \sum_iw_i d(y,x_i)^2\ge
 Wd(y,b)^2+\sum_iw_i d(b,x_i)^2.
\end{equation}
For another list \(x'_i\) with the same weights and barycenter
\(b'\),
\begin{equation}\label{eq:toolkit-barycenter-wone}
 Wd(b,b')\le\sum_iw_i d(x_i,x'_i).
\end{equation}
Every isometry takes the barycenter of a list to the barycenter of
its image list, as in \cite[Lemma~5.1, p.~20]{Sturm2003Read}. Permuting the weighted list leaves its barycenter
unchanged.
\end{proposition}
For existence and variance apply Lemma~\ref{lem:toolkit-minimum}
with \(c=W\). The displacement bound follows by using the indicated
coupling in \cite[Theorem~6.3, p.~25]{Sturm2003Read}.

The finite-group conclusions below combine the variance inequality
with isometry equivariance of the barycenter
\cite[Proposition~4.4, p.~15; Lemma~5.1, p.~20]{Sturm2003Read}.
The orbit estimate and commuting-action consequence are spelled out
for the finite actions used here.

\begin{proposition}[Projection and finite group actions]
\label{prop:toolkit-projection}
Every nonempty closed convex subset \(F\) has a unique nearest-point
map \(P_F\). For every point \(y\) and every \(q\in F\),
\begin{equation}\label{eq:toolkit-projection-pythagoras}
 d(y,q)^2\ge d(y,P_Fy)^2+d(P_Fy,q)^2.
\end{equation}
If an isometry \(g\) preserves \(F\), then
\(P_F(gy)=gP_Fy\). The distance function \(y\mapsto d(y,F)\)
is \(1\)-Lipschitz.

Let a finite group \(G\) act by isometries. Its fixed set is
nonempty, closed and convex. The barycenter of the orbit of \(z\)
equals \(P_{\operatorname{Fix}(G)}z\) and satisfies
\begin{equation}\label{eq:toolkit-orbit-projection}
 2d(z,P_{\operatorname{Fix}(G)}z)^2
 \le \frac1{|G|}\sum_{g\in G}d(z,gz)^2.
\end{equation}
If another subgroup commutes with \(G\), its isometries commute
with the projection onto \(\operatorname{Fix}(G)\).
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:toolkit-minimum} with \(G(q)=d(y,q)^2\),
\(c=1\). Uniqueness gives equivariance, and the triangle
inequality gives Lipschitz continuity of distance to the set.
The fixed set is closed and convex by continuity and geodesic
uniqueness. It contains the orbit barycenter \(b\), since a
group action permutes the list. For each fixed point \(q\), every summand
\(d(q,gz)^2\) equals \(d(q,z)^2\). Thus \(b\) minimizes
distance to \(z\) among fixed points. Apply
\eqref{eq:toolkit-barycenter-variance} at \(z\) to obtain
\eqref{eq:toolkit-orbit-projection}, since the mean squared
distance from \(b\) to the orbit is itself \(d(z,b)^2\).
A commuting isometry preserves the fixed set.
\end{proof}

The projection identity along a joining segment is recalled in
\cite[paragraph preceding Proposition~3.1, p.~13]{ArizaRuizLeusteanLopezAcedo2012Read},
where it is credited to Bridson--Haefliger's Proposition~II.2.4.
Here it follows directly from nearestness and the triangle inequality.

\begin{lemma}[Projection along a segment]
\label{lem:toolkit-projection-segment}
Let \(v=P_Fa\), and put \(q=[v,a]_s\), where \(0\le s\le1\).
Then \(P_Fq=v\).
\end{lemma}
\begin{proof}
For \(y\in F\), nearestness gives
\(d(a,v)\le d(a,y)\le d(a,q)+d(q,y)\).
Since \(d(a,q)=(1-s)d(a,v)\), it follows that
\(d(q,y)\ge s d(a,v)=d(q,v)\). Uniqueness of the nearest
point proves the result.
\end{proof}

The following weighted product closure is Sturm's Lemma~3.9
\cite[p.~11]{Sturm2003Read}. Its finite map-space case is also
contained in his Proposition~3.10(ii), p.~12.

\begin{lemma}[Finite Euclidean products]
\label{lem:toolkit-products}
A finite product of complete spaces satisfying
\eqref{eq:toolkit-cn-input}, equipped with
\[
 D(x,y)^2=\sum_{i=1}^n a_i d_i(x_i,y_i)^2,
 \qquad a_i>0,
\]
is complete and satisfies the same inequality. Its geodesics are
taken coordinate by coordinate. In particular, the space of maps
from a finite nonempty set to such a space, equipped with the
uniform quadratic mean of its distances, has these properties.
\end{lemma}

The rectangle conclusion of \cite[Lemma~C.4(f)]{Anthropic2026} is
Lemma~\ref{lem:geom-rectangle}. The identification is literal:
the two sides have common length \(h\), the equal distances
between corresponding endpoints have length \(\delta\), and the
two diagonals have squared length \(h^2+\delta^2\). Points at
fractions \(s,t\) on the two sides therefore have squared distance
\(\delta^2+h^2(s-t)^2\). No change of metric or tensor placement
is made in applying that result.

These metric arguments give the operations in
\cite[Lemma~C.4 and Appendix~O]{Anthropic2026}.

\subsection{How accurately do opposite pairs determine a flat?}
\label{sec:antipodal-stability}

A binary wire measures the distance between its two sites. Suppose we
know upper bounds on all such distances, but can certify lower bounds
only for a few pairs. The case of the opposite vertices of a
cross-polytope is particularly useful. Its diameters are the wires in
the tensor \(C_{D,m}\) of \eqref{eq:diameter-price-original}.
We show that errors in these measurements control the entire filled
polytope. The estimate for squared distances has the best possible
power of the error, already for a square in the plane.

We use the convention that a \(\mathrm{CAT}(0)\) space is geodesic and
satisfies \eqref{eq:toolkit-cn-input}. We first give the quantitative
argument for maps defined on a convex hull. We then construct the exact
flat from the vertices alone, even when the target is incomplete.

\begin{theorem}[Stability from opposite pairs]\label{thm:antipodal-stability}
Let \(V=-V\ne\varnothing\) lie in the closed unit ball of a real Hilbert
space. Put \(K=\operatorname{conv} V\). Suppose \(f:K\to X\) is
nonexpansive into a \(\mathrm{CAT}(0)\) space. Write
\[
 e_v^2=\|v\|^2-\tfrac14 d(f(v),f(-v))^2,\qquad
 a=\sup_{v\in V}e_v .
\]
Then for \(x,y\in K\),
\begin{equation}\label{eq:filled-deficit}
 0\le \|x-y\|^2-d(f(x),f(y))^2\le20a .
\end{equation}
For a probability vector \(\mu\) of finite support in \(V\) with
\(\sum_v\mu_vv=x\), put \(a_\mu^2=\sum_v\mu_v e_v^2\). The image of
\(x\) is within \(2a_\mu\) of the barycenter of
\(\sum_v\mu_v\delta_{f(v)}\) in the completion of \(X\).
Moreover
\begin{equation}\label{eq:sharp-radial}
 0\le \|x\|^2-d(f(x),f(0))^2\le4a_\mu \|x\|.
\end{equation}
\end{theorem}

The key point is that one can discard mass without increasing a
suitably weighted variance deficit. This permits testing an arbitrary
point of the polytope using only a distribution on its vertices.
We write \(\delta_z\) for the unit point mass at \(z\). All measures in
the proof have finite support. We work in the metric completion for
barycenters. Indeed, geodesic interpolation extends to the completion
by convexity of distance between synchronized segments, and
\eqref{eq:toolkit-cn-input} passes to the limit. The convexity just used
also follows by applying \eqref{eq:toolkit-cn-input} twice to segments
with a common endpoint, then using an intermediate segment to treat
two different endpoints.

\begin{lemma}[Monotonicity of the weighted variance deficit]
\label{lem:variance-deficit}
For positive mass \(L=\sum_i w_i\), source points \(u_i\) and images
\(p_i=f(u_i)\), put
\[
 V_w=\min_z\sum_i w_i d(z,p_i)^2,\quad
 b_w=\mathop{\rm argmin}_z\sum_i w_i d(z,p_i)^2,\quad
 \mathcal D(w)=\tfrac12\sum_{i,j}w_iw_j\|u_i-u_j\|^2-LV_w.
\]
Set \(\mathcal D(0)=0\). Then \(\mathcal D\) is nonnegative, homogeneous
of degree two in the weights, and increasing under addition of mass.
More precisely, for \(t\ge0\),
\begin{align}
 \mathcal D(w+t\delta_y)&\ge
 \mathcal D(w)+t\sum_i w_i\big(\|u_i-y\|^2-d(p_i,f(y))^2\big),
 \label{eq:variance-monotone}\\
 \mathcal D(w+t\delta_y)&\le
 \mathcal D(w)+t\bigg(\sum_i w_i\|u_i-y\|^2-V_w
                         -L d(b_w,f(y))^2\bigg).
 \label{eq:variance-upper}
\end{align}
\end{lemma}

\begin{proof}
For the lower bound on the deficit, bound the new minimum from above.
Use the point on \([b_w,f(y)]\) at fraction \(t/(L+t)\).
In \eqref{eq:toolkit-cn-input} the negative terms summed over the old
points cancel the contribution of the new point. Thus
\[
 (L+t)V_{w+t\delta_y}\le L V_w+t\sum_i w_i d(p_i,f(y))^2 .
\]
Subtracting proves \eqref{eq:variance-monotone}. A single atom has zero
deficit, and adding further atoms proves nonnegativity. Homogeneity
follows from the definition. For \eqref{eq:variance-upper}, the old
objective at \(z\) is at least \(V_w+L d(b_w,z)^2\) by
\eqref{eq:toolkit-barycenter-variance}. Adding \(t d(z,f(y))^2\)
and minimizing gives at least \(V_w+Lt\,d(b_w,f(y))^2/(L+t)\),
as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:antipodal-stability}]
The source variance of a probability \(\mu\) with mean \(x\) is
\(U_\mu=\sum_v\mu_v\|v-x\|^2\). Thus \(\mathcal D(\mu)=U_\mu-V_\mu\).
For its reflection \(\check\mu\) put \(w=\mu+\check\mu\).
The mean of \(w\) is zero. At every \(z\) each pair contributes at least
\[
 d(z,f(v))^2+d(z,f(-v))^2
 \ \ge\ \tfrac12 d(f(v),f(-v))^2
 =2(\|v\|^2-e_v^2)
\]
before multiplication by \(\mu_v\). Consequently
\begin{equation}\label{eq:variance-double}
 \mathcal D(\mu)\le\mathcal D(w)\le4a_\mu^2,\qquad
 d(b_\mu,f(x))^2\le U_\mu-V_\mu,\qquad
 d(b_w,f(0))\le a_\mu .
\end{equation}
For the two distance estimates, evaluate the respective objectives at
the images of their source means, use nonexpansiveness, and apply the
variance inequality. The mass in the last estimate is two.

To compare \(x\) with a test point \(y\in K\), write \(r=d(f(x),f(y))\)
and \(E(x,y)=\|x-y\|^2-r^2\). Evaluate the objective for
\(\mu+t\delta_y\) at \(f(x)\). Its value is at most \(U_\mu+t r^2\).
Expanding the source sum gives
\[
 tE(x,y)-t^2r^2\le\mathcal D(\mu+t\delta_y)
       \le \mathcal D(w+t\delta_y).
\]
By \eqref{eq:variance-upper} the last member is at most
\[
 4a_\mu^2+t\big(2a_\mu^2+2\|y\|^2-2d(b_w,f(y))^2\big).
\]
Divide by \(t\) and use
\(\inf_{t>0}(t r^2+4a_\mu^2/t)=4a_\mu r\), including the cases
of zero factors by limits. We obtain
\begin{equation}\label{eq:variance-probe}
 \|x-y\|^2
 \le (r+2a_\mu)^2+2\big(\|y\|^2-d(b_w,f(y))^2\big).
\end{equation}
For \(y=0\) this gives \(\|x\|\le d(f(x),f(0))+2a_\mu\) and hence
\eqref{eq:sharp-radial}. Apply the same conclusion to \(y\) with any
representing probability \(\nu\). Now \eqref{eq:variance-double} gives
\[
 \|y\|\le d(f(y),f(0))+2a_\nu
       \le d(f(y),b_w)+a_\mu+2a_\nu .
\]
Thus the last term in \eqref{eq:variance-probe} is at most
\(4\|y\|(a_\mu+2a_\nu)\).
If \(r+2a_\mu\le\|x-y\|\), the difference
\((r+2a_\mu)^2-r^2\) is at most \(4a_\mu\|x-y\|\).
Otherwise \(E(x,y)\) itself has that bound. In either case
\begin{equation}\label{eq:asymmetric-filled}
 E(x,y)\le 4a_\mu\|x-y\|+4\|y\|(a_\mu+2a_\nu).
\end{equation}
The diameter is at most two and \(\|y\|\le1\), proving the claim.
\end{proof}

\begin{remark}[Data on a subset and the exponent of the error]
\label{rem:antipodal-sharp}
A nonexpansive map on any subset of the Hilbert space extends to the
whole space if the target is complete and \(\mathrm{CAT}(0)\), by
Kirszbraun's theorem in the form of Alexander, Kapovitch and Petrunin
\cite[Theorem~10.17, p.~163]{AKPFoundations}. Thus
\eqref{eq:filled-deficit} already holds on any set of measured points
in \(K\) provided the data include the vertices. One may first pass to
the completion if just the estimate at the measured points is needed.

For sharpness take \(V=\{\pm e_1,\pm e_2\}\) in the Euclidean plane,
\(x=(e_1+e_2)/2\), \(0<a<1/2\), and \(s=\sqrt{1-a^2}\). Prescribe
\[
 f(v)=s v\quad(v\in V),\qquad f(0)=0,\qquad f(x)=(s-a)x .
\]
For \(i=1,2\), the vectors \(x-e_i\) and \(x\) are perpendicular
and have equal norms. Thus \(d(f(x),f(e_i))^2=(s^2+a^2)/2=1/2\).
The distances to the negative vertices decrease, since
\(\langle x,x+e_i\rangle>0\) and both coordinates of
\((s-a)x+s e_i\) lie between zero and those of \(x+e_i\).
All other checks follow from \(s\le1\). Extend these data by the
theorem just cited. Each squared diameter loses \(4a^2\), whereas
\(\|x\|^2-\|f(x)\|^2=sa\). Hence no estimate with a power greater
than \(1/2\) of the maximum loss in squared diameter is uniform even
in dimension two.
\end{remark}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.02,>=stealth]
 \coordinate (P) at (2.6,0);
 \coordinate (Q) at (0,2.6);
 \coordinate (X) at (1.3,1.3);
 \coordinate (Y) at (.7,.7);
 \draw[gray,dashed] (P)--(Q)--(-2.6,0)--(0,-2.6)--cycle;
 \draw[gray,thin] (-2.6,0)--(P) (0,-2.6)--(Q);
 \draw[blue!65!black] (2.4,0)--(0,2.4)--(-2.4,0)--(0,-2.4)--cycle;
 \draw[very thick,blue!65!black] (2.4,0)--(Y)--(0,2.4);
 \draw[densely dotted] (0,0)--(Y);
 \draw[->,thick] (X)--(Y);
 \fill (X) circle(1.6pt) node[above right]{\(x\)};
 \fill[blue!65!black] (Y) circle(1.6pt) node[below=4pt,xshift=4pt,inner sep=.65pt,fill=white]{\(f(x)\)};
 \fill (P) circle(1.3pt) node[right]{\(e_1\)};
 \fill (Q) circle(1.3pt) node[above]{\(e_2\)};
 \fill[blue!65!black] (2.4,0) circle(1.6pt) node[below right=2pt]{\(s e_1\)};
 \fill[blue!65!black] (0,2.4) circle(1.6pt) node[left]{\(s e_2\)};
 \fill (0,0) circle(1.2pt) node[below left]{\(0\)};
 \begin{scope}[xshift=4.2cm]
 \node[anchor=west] at (0,1.2) {\(\displaystyle a=\frac{5}{13},\quad s=\frac{12}{13}\)};
 \node[anchor=west] at (0,.25) {\(\|x-e_i\|=\|f(x)-s e_i\|\)};
 \node[anchor=west] at (0,-.55) {\(\|x\|^2-\|f(x)\|^2=sa\)};
 \node[anchor=west] at (0,-1.35) {\(4-\|2s e_i\|^2=4a^2\)};
 \end{scope}
\end{tikzpicture}
\caption{A square with two preserved half-edges
(Remark~\ref{rem:antipodal-sharp}). The light outline joins the
source vertices. The thin blue outline joins their images. The thick
segments meet at the image of the edge midpoint. Their equalities in
length force the indicated segments in every nonexpansive extension.}
\label{fig:antipode}
\end{figure}

\begin{remark}[The variance factor for extension by one point]
\label{rem:akp-kirszbraun-variance-factor}
In the notation of Alexander, Kapovitch and Petrunin
\cite[Lemma~10.16, pp.~161--162]{AKPFoundations}, write
\(h(z)=\tfrac12\sum_i\alpha_i d(z,y^i)^2\) for nonnegative
weights of sum one. At its minimizer \(b\),
\[
 4h(b)\le\sum_{i,j}\alpha_i\alpha_j d(y^i,y^j)^2 .
\]
Indeed, \eqref{eq:toolkit-variance-general} gives
\(2h(y^i)\ge2h(b)+d(y^i,b)^2\). Average in \(i\).
For Euclidean data the expansion about the weighted mean gives
equality with the same factor \(4\). Thus a map decreasing
pairwise distances from Euclidean data can only decrease the
minimum of \(h\), as required in the one-point extension argument.
\end{remark}

\subsection{General variance equality and the exact hull}

The monotonicity argument also works intrinsically, without a given
Hilbert configuration. Lytchak
\cite[Proposition~1.4 and Section~13.1, pp.~4 and~23--25]{Lytchak2026Flats}
proves that equality in the integrated variance inequality for a
probability of finite second moment and separable support in a complete
\(\mathrm{CAT}(0)\) space forces the closed convex hull of its support
to be flat. See also his disclosure of collaboration with ChatGPT in
Section~1.4. The next estimate controls the failure of the corresponding
Euclidean identity between barycenters when there is a small variance
deficit. It uses no information about the size of the support beyond
the indicated bounds on the weights.

\begin{proposition}[Distances between barycenters]
\label{prop:variance-barycenter-stability}
For finite weights on a complete \(\mathrm{CAT}(0)\) space put
\[
 P(\mu,\nu)=\sum_{u,v}\mu_u\nu_v d(u,v)^2,\qquad
 D(\mu)=\tfrac12 P(\mu,\mu)-\mu(X)V_\mu ,
\]
where \(V_\mu\) is the minimum of the weighted sum of squared distances.
Let \(\sigma,\mu,\nu\) be probability measures of finite support,
\(\mu\le c\sigma\), \(\nu\le h\sigma\), and \(a=\sqrt{D(\sigma)}\).
Write \(r=d(b_\mu,b_\nu)\) and \(R=d(b_\mu,b_\sigma)\). Then
\begin{equation}\label{eq:barycenter-stability}
 0\le P(\mu,\nu)-V_\mu-V_\nu-r^2
       \le 2ch a^2+2h a r+2ch a R .
\end{equation}
One can also interchange the two probabilities and their bounds.
\end{proposition}

\begin{proof}
The proof of Lemma~\ref{lem:variance-deficit} used only pairwise
upper bounds on target distances. Use the actual target distances
as these bounds, so that \(D\) is increasing. Define
\[
 J_\mu(z)=\sum_u\mu_u d(u,z)^2-V_\mu-d(b_\mu,z)^2\ge0 .
\]
This is the slack in \eqref{eq:toolkit-barycenter-variance}.
Using \(b_\mu\) as competitor for the extra atom, then domination
and \eqref{eq:variance-upper}, gives
\[
 tJ_\mu(z)-t^2d(b_\mu,z)^2\le D(\mu+t\delta_z)
 \le D(c\sigma+t\delta_z)\le c^2a^2+ctJ_\sigma(z).
\]
Divide by \(t\) and optimize to get
\(J_\mu(z)\le2ca\,d(b_\mu,z)+cJ_\sigma(z)\).
Also \(\int J_\mu\,d\mu=2D(\mu)\), and
\[
 \int J_\mu\,d\sigma+J_\sigma(b_\mu)
  =P(\mu,\sigma)-V_\mu-V_\sigma-R^2
  =\int J_\sigma\,d\mu+J_\mu(b_\sigma)
  \le 2ca^2+2caR .
\]
Here \(J_\sigma(b_\sigma)=0\). The expression to be bounded in
\eqref{eq:barycenter-stability} is
\(\int J_\mu\,d\nu+J_\nu(b_\mu)\). It lies between zero and
\[
 h\int J_\mu\,d\sigma + 2ha r + hJ_\sigma(b_\mu)
 \le 2ch a^2+2ha r+2ch a R .
\]
\end{proof}

At \(a=0\) the proposition gives a short proof of the finite form of
Lytchak's result. By monotonicity \(D(\mu)=0\) for every probability
on the support of \(\sigma\). Hence for any two such probabilities
\begin{equation}\label{eq:flat-mass-distance}
 d(b_\mu,b_\nu)^2
   =-\tfrac12\sum_{u,v}(\mu_u-\nu_u)(\mu_v-\nu_v)d(u,v)^2 .
\end{equation}
Every real vector of sum zero is a multiple of such a difference.
Thus the quadratic form on the right is positive semidefinite on
that vector space. Quotient by its null space, and translate probability
vectors by one fixed probability to put them in the vector space.
Equation~\eqref{eq:flat-mass-distance} identifies the image of their
simplex isometrically with the set of barycenters. This is a compact
convex set. It is the convex hull of the initial points, since the
simplex is generated by its vertices using successive line segments.
The proof also works in the completion of a geodesic target. Every
finite sequence of these segment operations stays in the target.

\begin{corollary}[The exact forced flat]\label{cor:exact-forced-flat}
Let \(V=-V\ne\varnothing\) in a real Hilbert space, with no boundedness
or finiteness hypothesis. Let \(f:V\to X\) be nonexpansive into a
possibly incomplete \(\mathrm{CAT}(0)\) space and suppose
\(d(f(v),f(-v))=2\|v\|\) for every \(v\in V\).
There is a unique isometric extension from \(\operatorname{conv} V\)
onto the geodesic convex hull of \(f(V)\). Any nonexpansive extension
to that domain agrees with it. For complete \(X\) the result extends
to closed convex hulls.
\end{corollary}

\begin{proof}
First restrict to a finite symmetric set of vertices. For a symmetric
probability of full support, the opposite-pair inequality gives
\(\mathcal D=0\) in Lemma~\ref{lem:variance-deficit}.
Its two nonnegative contributions are the loss in half the mean
squared pairwise distance and the intrinsic deficit \(D\) of the
images. Both vanish. All the vertex distances are therefore preserved.
By \eqref{eq:flat-mass-distance} the distance between two target
barycenters is exactly that between the corresponding source means.
This proves existence, including coincident means and all affine
dependencies. A nonexpansive extension preserving the endpoint
distance of a segment takes its points to the uniquely parametrized
geodesic, since the two upper bounds on distances to the endpoints
sum to their distance. Thus successive segments force every value.
The maps for finite symmetric subsets agree on overlaps by considering
the union of the two generating sets. Taking the union, and then
completing when allowed, proves the assertion.
\end{proof}

Three consequences clarify what is forced by the equality.
First, suppose a nonexpansive map is already defined on a symmetric
convex set \(K\). The set
\[
 S=\{x\in K:d(f(x),f(-x))=2\|x\|\}
\]
is symmetric and relatively closed. Apply the corollary with \(V=S\).
Every point of its convex hull is saturated, so \(S\) is convex and
the restriction to \(S\) is isometric. Conversely, for any nonempty
closed symmetric convex set in the whole Hilbert space, projection
onto that set realizes precisely that saturation set. Indeed the
projection commutes with negation and the projection inequality with
test point zero gives \(\|\pi x\|^2+\|x-\pi x\|^2\le\|x\|^2\).

Second, equality of the sum of the two squared diagonals and the sum
of the four squared sides of a quadrilateral forces its whole filled
parallelogram. For cyclic vertices \(A,B,C,D\),
Lemma~\ref{lem:toolkit-box} gives
\(AB=DC=L\) and \(AD=BC=M\), where juxtaposition denotes distance.
Write \(AC^2=L^2+M^2+2b\), so \(BD^2=L^2+M^2-2b\).
The triangle bounds \(|L-M|\le AC\le L+M\) give \(|b|\le LM\).
Choose Euclidean vectors of lengths \(L,M\) and inner product \(b\).
The four vertices of their parallelogram have exactly the prescribed
distances. Translate its center to zero and apply
Corollary~\ref{cor:exact-forced-flat}. In particular
\begin{equation}\label{eq:skew-parallelogram}
 d([A,B]_t,[D,C]_s)^2=M^2+L^2(t-s)^2+2b(s-t).
\end{equation}
This includes coincident and collinear vertices. For opposite pairs
\(x,-x\) and \(y,-y\) the cyclic order is \(x,y,-x,-y\), so the
antipode of the point at fraction \(t\) on the first side is at
fraction \(1-t\) on the other side in the orientation of
\eqref{eq:skew-parallelogram}.

Third, the \(D\) coordinate diameters force the entire cross-polytope
\[
 C_D=\operatorname{conv}\{\pm e_i:1\le i\le D\}
     =\{x:\|x\|_1\le1\}\supset D^{-1/2} B_2^D .
\]
The inclusion follows from Cauchy--Schwarz. Projection onto \(C_D\)
fixes its vertices and maps \(r(1,\ldots,1)/\sqrt D\) to
\((1,\ldots,1)/D\) for \(r\ge1/\sqrt D\), by symmetry and one-variable
minimization. Thus the guaranteed radius cannot increase.

\begin{corollary}[Calibrating a tensor price by the diameter wires]
\label{cor:diameter-calibration}
Take sites \(S\subseteq C_D\) containing all the vertices. Suppose
compatible spectral prices have wire distances \(p(u,v)\le\|u-v\|\)
on \(S\). Set \(\epsilon_i=1-p(e_i,-e_i)^2/4\). Then
\[
 0\le \|x-y\|^2-p(x,y)^2\le20\sqrt{\max_i\epsilon_i}
 \qquad(x,y\in S).
\]
In a common complete geodesic spectral extension, choose for each
\(x\in S\) a representation as a mean of the vertices, with weights
\(\mu_{x,v}\). Replace the site of each leg \(j\) of a nonzero tensor
by the corresponding metric barycenter. The absolute change in price
is at most
\[
 2\sum_j \log_2(\dim U_j)
   \left(\sum_i(\mu_{x_j,e_i}+\mu_{x_j,-e_i})\epsilon_i\right)^{1/2},
\]
where \(U_j\) is its leg space and \(x_j\) its old site.
If all \(\epsilon_i=0\), the vertex placement extends uniquely to the
entire flat \(C_D\) in that space and agrees on \(S\).
\end{corollary}
\begin{proof}
Identify points at distance zero and use Corollary~\ref{cor:spectral-geodesic}
and Theorem~\ref{thm:geom-catzero}. The resulting map on \(S\)
extends nonexpansively by Remark~\ref{rem:antipodal-sharp}.
Apply Theorem~\ref{thm:antipodal-stability} to the extended map.
Moving a leg of dimension \(q\) across distance \(d\) can be carried
out in either direction by one wire of price \(d\log_2q\), followed
by a local contraction. Sum the resulting bounds and apply
Corollary~\ref{cor:exact-forced-flat} for the equality statement.
\end{proof}

The tensor estimate compares placements within one price system.
It makes no comparison between different systems with the same wire
metric.
The exponent in the wire estimate is sharp even among spectral
placements. Apply Theorem~\ref{thm:finite-dimensional-flats-reconstructed}
to the plane in Remark~\ref{rem:antipodal-sharp}.

\paragraph{A single tensor tests a whole flat.}
Fix the field. Consider the product \(C_{D,m}\) of the \(D\)
diameter wires of dimension \(2^m\) in
\eqref{eq:diameter-price-original}. Only the \(2D\) terminal sites
are prescribed. Among nonexpansive spectral placements of
\(\{\pm e_i\}_{i=1}^D\), put
\[
 \eta_D=\inf\left(1-\frac{H(C_{D,m})}{2Dm}\right).
\]
This is independent of \(m\ge1\) by the wire scaling rule.
Let \(\gamma_D\) be the infimum of the maximum entrywise distance
error on the corners of a unit \(D\)-cube over all spectral
placements, allowing common rescaling as in
Proposition~\ref{prop:geom-cube-exclusion}. Then
\begin{equation}\label{eq:cube-from-diameters}
 \gamma_D\le 5D^{3/2}\sqrt{2\eta_D}.
\end{equation}
In particular \(\eta_D=0\) is equivalent to the existence of a
spectral \(D\)-flat. Thus even a supremum of prices at \(m=1\)
tests the dimension, without a prescribed placement of the cube.

Indeed, for a placement of fractional loss \(\eta\) the mean of
the \(\epsilon_i\) is at most \(2\eta\), since \(1-r^2\le2(1-r)\)
for \(r=p(e_i,-e_i)/2\). Extend nonexpansively into a complete
geodesic spectral extension. Each corner of
\([-1/D,1/D]^D\) is the uniform mean of \(D\) signed basis
vectors, one on each axis. Thus in
\eqref{eq:asymmetric-filled} both errors \(a_\mu,a_\nu\)
are at most \(\sqrt{2\eta}\). Both norms are \(1/\sqrt D\), so
the loss in squared distance is at most \(20\sqrt{2\eta/D}\).
For distinct corners divide by the sum of the two distances,
at least \(2/D\), then rescale by \(D/2\) and take the infimum.
If \(\gamma_D=0\), a pointed ultralimit realizes the corners.
Fill the cube by Lemma~\ref{lem:geom-cube} in a complete geodesic
extension and take a second pointed ultralimit at the center,
rescaling by integers \(j\to\infty\). Each \(v\in\mathbb R^D\)
is represented by \(v/j\) in centered coordinates for all large
\(j\). This gives a spectral flat by Lemma~\ref{lem:spectral-limits}.
Conversely that flat realizes all the diameters at full price.

\subsection{Radial measurements give linear error on the entire span}
\label{sec:measured-radii}

The example in Figure~\ref{fig:antipode} loses much more on a radius
than on a diameter. What happens when the radial measurements are
good as well? We will need no upper bound on how far a new site lies
outside the region occupied by the old sites. Instead the estimate
depends on the coefficients needed to write it in their span.

Let \(f\) be nonexpansive on a finite set in a real Hilbert space,
with values in a \(\mathrm{CAT}(0)\) space. Assume the domain contains
\(0\), write \(o=f(0)\), and put
\[
 E(x,y)=\|x-y\|^2-d(f(x),f(y))^2.
\]
Use \(\mathcal D\) from Lemma~\ref{lem:variance-deficit}, with the
source distances in its definition. For any weights \(w\),
\begin{equation}\label{eq:missing-energy}
 \tfrac12\sum_{u,v}w_uw_vE(u,v)\le \mathcal D(w).
\end{equation}
Indeed, subtracting the left side leaves the intrinsic deficit of the
images. We count repeated labels with their full weights.

\begin{theorem}[Linear stability on the span]\label{thm:radial-calibration}
Let \(\sigma\) be a probability on the old sites \(u\) of mean zero
and set \(\delta=\mathcal D(\sigma)\). Consider two sites \(x,y\).
For \(v=x,y\) suppose
\begin{equation}\label{eq:coeff-radial}
 v=\sum_u\sigma_u\beta_{v,u}u,\qquad
 \sum_u\sigma_u\beta_{v,u}=0,\qquad
 |\beta_{v,u}|\le M,\qquad E(0,v)\le\epsilon ,
\end{equation}
where \(M\ge1\). Then
\begin{equation}\label{eq:linear-radial}
 0\le E(x,y)\le 384M^2\delta+24M\epsilon.
\end{equation}
In particular, when \(\delta=0\), every collection of sites in the
linear span with exact radial measurements, together with the old
sites of positive weight and the origin, generates a flat hull.
\end{theorem}

For the last statement note that any linear representation on the
support can be centered by subtracting a constant from the
coefficients \(\beta_{v,u}\). The cost is finite for each pair.
Also \(E(0,u)=0\) on the support when \(\delta=0\), since the
objective at \(o\) is at most the source variance and at least the
target minimum, then equal. The estimate itself is homogeneous in
squared lengths.

\begin{proof}
The main difficulty is to add a distant atom without paying for the
square root of the variance deficit. Tilt the old distribution a
little \emph{towards} the atom. The distance from the tilted
barycenter to the origin and the measured radius now give a lower
bound on the distance still to travel. After adding the atom we
use monotonicity to tilt the distribution the other way, bringing
the mean back to zero.

Write \(t=1/(3M)\). For \(v=x,y\) put
\[
 \mu^\pm_u=(1\pm t\beta_{v,u})\sigma_u,\qquad
 \lambda_v=\mu^-+t\delta_v .
\]
The two probabilities have means \(\pm tv\), with densities between
\(2/3\) and \(4/3\). Write \(U\) for the source variance of \(\mu^+\),
\(b=b_{\mu^+}\), \(D_+=\mathcal D(\mu^+)\). By monotonicity
\(D_+\le16\delta/9\). The variance inequality at \(o\) gives
\[
 d(o,b)^2\le U+t^2\|v\|^2-V_{\mu^+}=t^2\|v\|^2+D_+ .
\]
The weighted Cauchy--Schwarz inequality for the triangle through
\(b\) gives
\[
 \|v\|^2-\epsilon\le d(o,f(v))^2
 \le \frac{d(o,b)^2}{t}+\frac{d(b,f(v))^2}{1-t}.
\]
It follows that
\[
 (1-t)^2\|v\|^2-d(b,f(v))^2
       \le (1-t)(\epsilon+D_+/t).
\]
Since \(\sum_u\mu^+_u\|u-v\|^2=U+(1-t)^2\|v\|^2\),
inequality~\eqref{eq:variance-upper} yields
\[
 \mathcal D(\mu^++s\delta_v)\le
 (1+s/t)D_++s(1-t)\epsilon\qquad(s\ge0).
\]
Now \(\lambda_v\le 2(\mu^++(t/2)\delta_v)\). Thus
\begin{equation}\label{eq:centered-extra}
 \mathcal D(\lambda_v)\le 6D_++2t\epsilon
 \le (32/3)\delta+2t\epsilon.
\end{equation}

The two measures \(\lambda_x,\lambda_y\) have equal mass and mean
zero. Source variances add for measures of common mean. The minimum
of a sum of target objectives is at least the sum of their minima.
Consequently
\[
 t^2E(x,y)\le\mathcal D(\lambda_x+\lambda_y)
       \le2\mathcal D(\lambda_x)+2\mathcal D(\lambda_y).
\]
Here the first inequality is \eqref{eq:missing-energy}. Substituting
\(t\) proves \eqref{eq:linear-radial}. At zero error,
\eqref{eq:centered-extra} gives a centered measure of zero deficit
on the support enlarged by each additional point. Any finite sum of
these has zero deficit. One may add the origin by
\eqref{eq:variance-upper}, since the barycenter is then \(o\).
Apply \eqref{eq:flat-mass-distance} and take the union of the compatible
finite hulls as in Corollary~\ref{cor:exact-forced-flat}.
\end{proof}

\begin{corollary}[Wire measurements beyond the cross-polytope]
\label{cor:exterior-wire}
Let the measured sites in \(\mathbb R^D\) include \(0,\pm e_i,x,y\).
Suppose the wire distances are nonexpansive and realized together
in a \(\mathrm{CAT}(0)\) space. Put \(L=\max\{1,\sum_i
\max(|x_i|,|y_i|)\}\). If the squared diameters lose at most \(4\eta\)
and the two squared radii to \(x,y\) lose at most \(\epsilon\), the
squared distance between \(x,y\) loses at most
\(384L^2\eta+24L\epsilon\).
\end{corollary}
\begin{proof}
Take probabilities \(w_i\ge\max(|x_i|,|y_i|)/L\) summing to one.
Give each of \(\pm e_i\) mass \(w_i/2\). The opposite-pair bound
gives \(\delta\le\eta\). Use
\(\beta_{v,\pm e_i}=\pm v_i/w_i\) on positive masses in
Theorem~\ref{thm:radial-calibration}. The common realization for
spectral prices is supplied as in Corollary~\ref{cor:diameter-calibration}.
\end{proof}

\paragraph{Dependence on the coefficients.}
Both powers of \(M\) in \eqref{eq:linear-radial} are necessary.
For the first take equal masses on \(\pm1\), put \(x=M,y=-M\)
and use \(f(s)=|s|\). Here \(\beta_{v,\pm1}=\pm v\),
\(\delta=1,\epsilon=0\), and \(E(x,y)=4M^2\). The same ratio occurs
after rescaling to an arbitrarily small deficit.
For the second, take \(M>1\), keep the interval \([-1,1]\) fixed on
the horizontal axis and send the two remaining sites to
\[
 f(\pm M)=(\pm s,(M-1)\sin\theta),\qquad
 s=1+(M-1)\cos\theta,\qquad 0<\theta<\pi/2.
\]
The broken line through these points and \(\pm1\), parameterized
by length, is nonexpansive. Now \(\delta=0\), the two radial losses
equal \(\epsilon=2(M-1)(1-\cos\theta)\), and
\[
 E(M,-M)=4(M^2-s^2)=2(M+s)\epsilon .
\]
Both tests take place in Euclidean targets. In particular they also
apply to the Euclidean spectral distances of
Theorem~\ref{thm:finite-dimensional-flats-reconstructed}.

\subsection{Which chords certify a flat polygon?}
\label{sec:chords}

We now have a way to use incomplete distance data. A second question
is whether the measurements themselves identify a suitable centered
distribution. It is natural to require that no movement of the center
strictly shorten every spoke. We show exactly which chords one must
test in addition for a convex polygon. In higher dimension even
testing all chords can fail.

Let \(q_0=0,q_1,\ldots,q_n\) be distinct Euclidean points and write
\(x_i=f(q_i)\) for a nonexpansive placement in \(X\) as above. Write
\(A=\{x_1,\ldots,x_n\}\). Say that \(x_0\) is \emph{\(A\)-minimal}
if
\begin{equation}\label{eq:undominated-spokes}
 \text{for each }z\in X\text{ there exists }i>0
       \text{ with }d(z,x_i)\ge d(x_0,x_i).
\end{equation}
This is the terminology of Goodwin, Lewis, L\'opez-Acedo and Nicolae
\cite[Definition~2.1, Theorem~6.1 and Corollary~6.5]{GLLNMeans}.
Their characterization gives a probability \(\omega\) on the indices
\(1,\ldots,n\) whose target barycenter is \(x_0\).
Indeed the upper set
\[
 \left\{(d(z,x_i)^2-d(x_0,x_i)^2)_{i=1}^n+r:
       z\in X,\ r\in[0,\infty)^n\right\}
\]
is convex by geodesic convexity, contains zero and misses the open
negative orthant. A separating functional is nonzero and nonnegative
and can be normalized to give \(\omega\). Its minimum is attained at
\(x_0\), also in the completion. Conversely this minimizing property
implies \eqref{eq:undominated-spokes}.

For \(m=\sum_i\omega_iq_i\), the variance bound now reads
\begin{equation}\label{eq:spoke-energy}
 \|m\|^2+\mathcal D(\omega)
   =\sum_i\omega_i E(0,q_i).
\end{equation}
If all spokes have exact length, \(m=0\) and \(\mathcal D(\omega)=0\).
In particular, positive weights on a spanning set suffice for a flat
hull by Theorem~\ref{thm:radial-calibration}. The distinction between
a positive Euclidean representation of \(0\) and one that minimizes
the target objective is essential.

\begin{theorem}[A necessary and sufficient chord test]\label{thm:chord-test}
Let \(q_1,\ldots,q_n\) be exactly the vertices of a convex polygon in
the plane, with \(0\) in its interior. Designate a set of pairs of
vertices for measurement. The following are equivalent.
\begin{enumerate}
\item Every diagonal through \(0\) is crossed in its relative interior
by a designated segment with endpoints strictly on opposite sides of
the diagonal line.
\item In every nonexpansive placement in a \(\mathrm{CAT}(0)\) space
with \(x_0\) \(A\)-minimal, exact spoke lengths and exact designated
lengths force an isometry of the entire filled polygon onto the
geodesic convex hull.
\item There is a constant \(C\) depending only on the polygon and
the position of \(0\) such that in every such placement with \(x_0\)
\(A\)-minimal, losses of at most \(\epsilon\) in the squared lengths
of the spokes and designated segments imply
\(E(q_i,q_j)\le C\epsilon\) for all \(i,j\).
\end{enumerate}
No designated chords are required when no diagonal contains \(0\).
If there are at least two such diagonals, designating any two of them
suffices.
\end{theorem}

\begin{proof}
Suppose first that a diagonal through \(0\) has no designated crossing.
Use coordinates in which its line is horizontal. The map
\((u,v)\mapsto(u,|v|)\) preserves the spokes and all designated
lengths, since a segment between vertices strictly on opposite sides
crosses the diagonal. The images of its endpoints still have \(0\)
between them, so the triangle inequality gives
\eqref{eq:undominated-spokes}. Some vertices lie strictly on either
side, and the distance between any two on opposite sides decreases.
This proves necessity for both conclusions.

For sufficiency we first find a small set of vertices enclosing \(0\)
with controlled variance deficit. If this set is a segment, a measured
crossing supplies the missing direction. In both cases we finish
by applying Theorem~\ref{thm:radial-calibration}. We give constants
to make the assertion uniform over the target and the placement.

Scale the polygon to \(\max_i\|q_i\|=1\). Let \(\rho>0\) be the
minimum distance to \(0\) of the convex hulls of nonempty subsets of
the vertices whose hulls omit \(0\). Put \(\alpha=\rho/(4n)\).
For \(\epsilon\ge \rho^2/16\) use the bound \(E(q_i,q_j)\le4\).
Otherwise take \(\omega\) as in \eqref{eq:spoke-energy}, giving
\(\|m\|<\rho/4\) and \(\mathcal D(\omega)\le\epsilon\).
Discard weights below \(\alpha\) and renormalize. The mean now has
norm at most \((\rho/2)/(1-\rho/4)<\rho\). Hence the remaining hull
contains \(0\). Take an inclusion-minimal subset with this property.
It is a segment or triangle, since an affine dependence would permit
varying the coefficients of a positive representation until one
vanished. Its centered probability \(\sigma\) satisfies
\[
 \sigma\le\alpha^{-1}\omega,\qquad
 \mathcal D(\sigma)\le\alpha^{-2}\epsilon .
\]
For a triangle this is already a spanning distribution.

For a segment write its endpoints as \(a,b\), using letters for source
points. Choose a designated crossing \([c,d]\), write
\(r=(1-s)c+sd\) for the crossing point and
\(z=[f(c),f(d)]_s\). Orient the segment so \(r\in[0,a)\).
Let \(\ell=\|a-r\|>0\). The squared-distance inequality and the
measured length of the crossing give
\[
 d(f(a),z)^2\le\ell^2+s(1-s)\epsilon.
\]
At the same time \eqref{eq:missing-energy} bounds the loss in the
squared length of \([a,b]\) by
\(\alpha^{-2}\epsilon/(\sigma_a\sigma_b)\). Subtracting the upper
bound for \(d(f(a),z)\) from the lower bound for \(d(f(a),f(b))\)
gives
\[
 d(z,f(b))\ge\|r-b\|-K\epsilon,\qquad
 K=\frac{1}{\alpha^2\sigma_a\sigma_b\|a-b\|}+\frac1{8\ell}.
\]
Thus \(d(z,f(b))^2\ge\|r-b\|^2-2\|r-b\|K\epsilon\).

Write \(0=\lambda r+(1-\lambda)b\), where \(0<\lambda\le1\), and
take \(\nu=(1-s)\delta_c+s\delta_d\),
\(\tau=\lambda\nu+(1-\lambda)\delta_b\). The target variance of
\(\tau\) is at least
\[
 \lambda s(1-s)d(f(c),f(d))^2+
 \lambda(1-\lambda)d(z,f(b))^2.
\]
Indeed the objective of \(\nu\) at any point is at least its minimum
plus the squared distance to \(z\). The corresponding expression in
the plane gives the source variance exactly. Since \(\|r-b\|\le2\),
\(\mathcal D(\tau)\le(1/4+K)\epsilon\). This includes \(r=0\).
The probability \((\sigma+\tau)/2\) is centered and spanning. Its
deficit is at most the average of the two deficits.

In either case take the resulting spanning probability in
Theorem~\ref{thm:radial-calibration}. For an explicit choice of
coefficients put \(H=\sum_u p_u uu^{\mathsf T}\), where \(p\) denotes
this probability. Then \(H\) is invertible and
\(\beta_{v,u}=u^{\mathsf T}H^{-1}v\) satisfies
\eqref{eq:coeff-radial} with \(M\) the maximum of \(1\) and the
absolute values over all vertices and support points. Only finitely
many triangles, segments and crossings are possible. Taking the
largest resulting constant and \(64/\rho^2\) proves the estimate.
At \(\epsilon=0\) the same theorem gives the whole flat hull.
Finally, any two distinct diagonals through \(0\) cross each other
there, which proves the assertion about the number of tests.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05]
\foreach \x in {0,5.9}{
 \begin{scope}[xshift=\x cm]
 \foreach \i in {0,...,5}{\coordinate (p\i) at ({60*\i}:2);}
 \draw[gray] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--cycle;
 \foreach \i in {0,...,5}{\draw[gray,dashed] (0,0)--(p\i);}
 \fill (0,0) circle(1.25pt);
 \foreach \i in {0,...,5}{\fill (p\i) circle(1.55pt);}
 \ifdim \x pt=0pt
   \draw[very thick,blue!70!black] (p0)--(p3);
   \draw[very thick,blue!70!black] (p1)--(p4);
 \else
   \draw[very thick,blue!70!black] (p0)--(p3);
   \draw[very thick] (p0)--(p1)--(p2)--(p3);
   \draw[->] (-1,-1.47) .. controls (-.47,-.94) and (-.47,.94) .. (-1,1.47);
   \draw[->] (1,-1.47) .. controls (.47,-.94) and (.47,.94) .. (1,1.47);
 \fi
 \node[fill=white,inner sep=.6pt] at (0,.51){\(0\)};
 \end{scope}}
\end{tikzpicture}
\caption{The chord test for a regular hexagon
(Theorem~\ref{thm:chord-test}). On the left the blue diameters,
together with all six radii and minimality of the center, determine
the filled hexagon. On the right one blue diameter allows the two
halves to coincide. Every side length is still exact.}
\label{fig:chord-test}
\end{figure}

\subsection{Euclidean arrays with a nonflat hull}
\label{sec:failed-array}

Exercise~10.18 of Alexander, Kapovitch and Petrunin
\cite[pp.~164 and~284]{AKPFoundations} asks for a flat convex set
containing an isometric Euclidean array under the sole additional
hypothesis \eqref{eq:undominated-spokes}. We interpret the ambient
space in its conclusion as the target of the array. Even in complete
geodesic targets the conclusion fails. We give the smallest examples
with distinct points and identify the step that fails in the proposed
solution. The interior and vertex assumptions below are possible
additional hypotheses, not part of the exercise.

\begin{proposition}\label{prop:minimal-array}
For an isometric Euclidean array with \(x_0\) \(A\)-minimal,
the support of a barycentric probability for \(x_0\), together with
\(x_0\) and \emph{any one} further site, generates a flat hull.
Among arrays of distinct points a nonflat hull requires at least
five points in total. Five suffice even when \(q_0\) is interior to
the convex hull of the other points in the plane.
If \(q_0\) is in the relative interior and all the other points
are vertices, the minimum is six.
\end{proposition}

\begin{proof}
For a barycentric probability \(\omega\), \eqref{eq:spoke-energy}
gives \(m=0\) and \(\mathcal D(\omega)=0\). For any label \(q\),
the coefficient of \(t\) in \eqref{eq:variance-upper} vanishes,
since
\[
 \sum_i\omega_i\|q_i-q\|^2
       =V_\omega+\|q\|^2=V_\omega+d(x_0,f(q))^2.
\]
Thus \(\mathcal D(\omega+t\delta_q)=0\). One may first add an atom at
\(0\), normalizing the resulting measure to a probability. Formula
\eqref{eq:flat-mass-distance} proves the assertion. Distinctness
forces at least two support points, proving the first lower bound.

Call the sites besides the center controls. Suppose there are four controls \(q_1,\ldots,q_4\), all vertices, and
\(0\) is in the relative interior of their convex hull. In affine
dimension three the controls form a simplex. Its unique barycentric
coordinates for \(0\) are positive and equal to \(\omega\). In the
plane Theorem~\ref{thm:chord-test} applies, because every diagonal
through an interior point of the quadrilateral is crossed by the other
one. Four distinct vertices cannot be collinear. This proves the
second lower bound.

\paragraph{Five points with an interior center.}
Take
\[
 q_1=(-1,0),\quad q_2=(1,0),\quad q_3=(2,1),\quad q_4=(2,-1).
\]
The weights \((3/5,1/5,1/10,1/10)\) have mean zero, so \(0\) is
interior. Here \(q_2\) is not a vertex. Take two copies of the plane
identified along the closed half-plane
\[
 H=\{(u,v):u+v\le 3-\sqrt2\}.
\]
In coordinates parallel and normal to the boundary this space with
its path metric is the Euclidean product of a line and a tripod
of three infinite rays. It is complete and \(\mathrm{CAT}(0)\).
Indeed on a tree segment with length parameter \(s\) the distance to
a fixed point has the form \(h+|s-s_0|\) with \(h\ge0\), so its square
minus \(s^2\) is convex. Apply Lemma~\ref{lem:toolkit-products}.

Keep \(q_0,q_1,q_2\) in \(H\) and take for \(x_3,x_4\) the two copies
of \((2,1)\). Distances from the first three sites agree with those
in the source by reflection across the horizontal axis in the source.
The two copies have distance two, as each lies at distance one from
\(H\) and has the same foot
\[
 P=(2-1/\sqrt2,1-1/\sqrt2).
\]
The closed unit balls at \(x_1,x_2\) meet only at \(x_0\), so
\eqref{eq:undominated-spokes} holds. But the midpoint of \(x_3,x_4\)
is \(P\), with \(d(x_0,P)^2=6-3\sqrt2\), whereas the Euclidean
midpoint has squared norm \(4\). These numbers would agree in any
flat convex set by the Euclidean median identity.

In the proposed solution on p.~284 the map on the labels is extended
nonexpansively, then composed with the logarithm at \(x_0\). The
assertion that this composition preserves distances already fails
on the labels. Here the two segments to \(x_3,x_4\) coincide up to
the boundary of \(H\) and have equal length. Their logarithms, which
record initial direction and total length, are identical. The
extension theorem itself is unaffected.

\paragraph{Six points in convex position around the center.}
Put \(R=2/\sqrt3\). Take a metric tree with center \(p\), one leaf
\(a\) at distance \(R-1\) and three leaves \(b,c,d\) at distance one.
In its Euclidean product with the line use
\[
 x_0=(0,a),\quad x_1=(-1,a),\quad x_2=(1,a),\quad
 x_3=(0,b),\quad x_4=(0,c),\quad x_5=(0,d).
\]
In \(\mathbb R^3\) take the origin, the two poles \(\pm e_1\) and
the three points
\[
 (0,R,0),\quad(0,-R/2,1),\quad(0,-R/2,-1).
\]
In both arrays the last three sites form an equilateral triangle
of side two, at distance \(R\) from the origin and
\(\sqrt{1+R^2}\) from each pole. The five controls are the vertices
of a triangular bipyramid. The center is interior by the weights
\(1/4,1/4,1/6,1/6,1/6\). Again the poles force minimality. The
midpoint of \(x_3,x_4\) is \((0,p)\), at distance one from \(x_5\)
instead of \(\sqrt3\). This finishes the proof.
\end{proof}

There is also a five-point example with all controls vertices if
one allows the center to lie on the boundary. In the last construction
take \(R=2\), omit \(d\), and use \((0,2,0),(0,1,\sqrt3)\) for the
two remaining off-axis controls. The distances involving each
off-axis direction follow from the same product calculation. The
midpoints from the center to the two off-axis sites coincide at
\((0,p)\), whereas in a flat their separation would be one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.42]
\begin{scope}
 \draw[thin] (-1,0)--(2,1)--(2,-1)--cycle;
 \draw[gray] (-1,0)--(2,0);
 \draw[very thick,blue!70!black] (2,1)--(2,-1);
 \fill (-1,0) circle(1.25pt) node[left]{\(q_1\)};
 \fill (1,0) circle(1.25pt) node[below]{\(q_2\)};
 \fill (0,0) circle(1.25pt) node[below]{\(0\)};
 \fill (2,1) circle(1.25pt) node[above]{\(q_3\)};
 \fill (2,-1) circle(1.25pt) node[below]{\(q_4\)};
 \fill[blue!70!black] (2,0) circle(1.4pt) node[right]{\((2,0)\)};
\end{scope}
\begin{scope}[xshift=4.8cm]
 \coordinate (P) at ({2-1/sqrt(2)},{1-1/sqrt(2)});
 \fill[gray!13] (-1.25,-1.15)--({3-sqrt(2)+1.15},-1.15)--
     ({3-sqrt(2)-1.15},1.15)--(-1.25,1.15)--cycle;
 \draw ({3-sqrt(2)+1.15},-1.15)--({3-sqrt(2)-1.15},1.15);
 \node at (-.7,.74){\(H\)};
 \draw[gray] (-1,0)--(1,0);
 \draw[densely dashed] (0,0)--(2,1);
 \draw[blue!70!black,very thick] (P)--(2,1) node[midway,below right]{\(1\)};
 \fill[blue!70!black] (P) circle(1.4pt) node[right=5.5pt,yshift=-1pt]{\(P\)};
 \fill (-1,0) circle(1.25pt) node[above]{\(x_1\)};
 \fill (1,0) circle(1.25pt) node[below]{\(x_2\)};
 \fill (0,0) circle(1.25pt) node[below]{\(x_0\)};
 \fill (2,1) circle(1.25pt) node[right]{\(x_3,x_4\)};
\end{scope}
\end{tikzpicture}
\caption{The five-point example of Proposition~\ref{prop:minimal-array}.
On the right both copies are projected onto the same plane. Only
the shaded half-plane is identified. The two blue unit segments in
distinct copies meet at the midpoint \(P\). The initial part of the
dashed segment is common to both geodesics from \(x_0\).}
\label{fig:array-hinge}
\end{figure}

\paragraph{What the measurements leave open.}
In the plane we used that two crossing chords supply the two
directions of a centered distribution. The bipyramid shows why a list
of all pairwise distances cannot replace this step in general. In
higher dimension a sufficient condition is a spanning support for
the weights minimizing the target objective at the center. Which
Euclidean configurations and sets of measured pairs force a flat
hull for every minimal placement? We have no general criterion.
For tensor prices there is a separate issue. The counterexamples
are metric placements. We do not assert that a spectral point
realizes either nonflat hull. In applications to wires we will use
certified centered distributions or the full spectral inequalities.

\section{From cover valuations to compatible spectral prices}
\label{sec:cover-price-bridge}

The diagonal exponent measures exactly how much information
is lost when we replace additivity on direct sums by
subadditivity under covers. A positive exponent determines
the root that restores additivity. Exponent zero forgets
everything except vanishing. We use the binomial argument
of \cite[p.~8]{OpenAIEuclidean2026} for arbitrary cover valuations.

Let \(k\) be a field and \(V\) a finite nonempty party set. A
\emph{cover valuation} is a function \(\varphi\) from tensors over
\(V\) to \(\mathbb R_{\ge0}\), invariant under mutual restriction, with
\(\varphi(1)=1\), \(\varphi(ST)=\varphi(S)\varphi(T)\), and
\[
 \varphi(S)\le\sum_{j=1}^r\varphi(T_j)
\]
whenever \(S\) is a sum of restrictions of the \(T_j\).
The empty cover implies \(\varphi(0)=0\), and restriction of
\(1\) from every nonzero tensor implies \(\varphi(T)\ge1\)
for \(T\ne0\). This is the function called a spectral point in
\cite[Definition~A.1, p.~19]{Anthropic2026}. We give its exact relation to the additive
spectral points used in Section~\ref{sec:spectral-foundations}.

For \(|V|\ge2\), write \(\Delta_V(q)\) for the diagonal tensor
of size \(q\), and put
\[
 e=\log_2\varphi(\Delta_V(2)).
\]
Multiplicativity, monotonicity in \(q\), and the cover by \(q\)
copies of \(1\) give
\begin{equation}\label{eq:cover-diagonal-exponent}
 \varphi(\Delta_V(q))=q^e,\qquad 0\le e\le1.
\end{equation}
For the exponent use the two powers of two bracketing \(q^n\)
as in Section~\ref{sec:spectral-foundations}.

\begin{proposition}[The exact change of valuation]
\label{prop:cover-normalization}
Suppose \(|V|\ge2\). Every cover valuation with \(e>0\)
has the unique expression
\[
 \varphi(T)=F(T)^e,
\]
where \(F\) is an additive normalized spectral point on the
tensor semiring over \(V\). For \(e=0\), the valuation is
\(1\) on every nonzero tensor. Conversely, for an additive
normalized spectral point \(F\) and \(0<e\le1\), the function
\(F^e\) is a cover valuation. The function that is \(1\) on
nonzero tensors and \(0\) at zero is also a cover valuation.
\end{proposition}
\begin{proof}
For rank \(R>0\), restriction from \(\Delta_V(R)\) gives
\(1\le\varphi(T)\le R^e\). Suppose \(e>0\).
The binomial argument in Section~\ref{sec:spectral-foundations}
used just the two inequalities available here. Namely, set
\[
 M_n=\max_{0\le j\le n}\binom nj^e\varphi(A)^j\varphi(B)^{n-j}.
\]
Restriction to one multiplicity block gives
\(M_n\le\varphi(A\oplus B)^n\), and the cover by those blocks
gives the reverse bound with \((n+1)M_n\). The blocks have the
displayed values because \(q\) equal direct summands are a
product with \(\Delta_V(q)\). Thus taking the \(n\)-th root
and passing to the limit gives
\(\varphi(A\oplus B)^{1/e}=\varphi(A)^{1/e}+\varphi(B)^{1/e}\).
This forces the asserted unique \(F\), including zero arguments.

Conversely, a cover \(S=\sum_j S_j\), with local maps taking
\(T_j\) to \(S_j\), makes \(S\) a restriction of
\(\bigoplus_jT_j\). At each party, use on block \(j\) the
local map chosen for \(T_j\); contracting the direct sum applies
the same block index at all parties and produces exactly the
stated sum. Therefore \(F(S)\le\sum_jF(T_j)\). For
\(0<e\le1\),
\((\sum_j a_j)^e\le\sum_j a_j^e\) for nonnegative \(a_j\),
so \(F^e\) satisfies the cover inequality. Its other axioms are
preserved by powers. Finally, a nonzero tensor covered by a list
has at least one nonzero member of that list. This proves the
cover inequality for the valuation with value \(1\) off zero;
multiplicativity uses that a tensor product of two nonzero tensors
over a field is nonzero.
\end{proof}

A map \(\pi:V\to W\) sends a tensor to the tensor on \(W\)
obtained by grouping all indices with the same image, and inserting
one-dimensional indices outside the image. For each party \(w\),
the new space is \(\bigotimes_{v\in\pi^{-1}(w)}k^{q_v}\).
The canonical reassociation and permutation maps show that this
operation preserves tensor products and composition of maps.
Tensoring the old local restriction maps within each fiber proves
that it preserves restrictions. It preserves ordinary sums
because all grouping maps are linear. It therefore takes covers
to covers. In particular, \(T\mapsto\varphi(\pi T)\) is a
cover valuation. This construction is the pullback of a valuation
along a placement of its parties; it is the map used below.

\begin{proposition}[Finite and arbitrary prices]
\label{prop:cover-price-realization}
Let \(w\) be a pointwise limit on a finite set \(V\) of
\(c\,d_\varphi\), where \(c\ge0\), \(\varphi\) is a cover
valuation and
\(d_\varphi(x,y)=\log_2\varphi(\Delta_{\{x,y\}}(2))\).
Then \(w\) is the binary-wire metric of compatible spectral
prices on all tensors placed in \(V\).

More generally, on any set \(Y\), every pseudometric whose
pullbacks to finite sets have this property is the binary-wire
metric of compatible spectral prices on all finite tensor
placements in \(Y\). After identifying points at zero distance,
it embeds isometrically in the complete geodesic spectral space
of Corollary~\ref{cor:spectral-geodesic}, and hence in the space
of Theorem~\ref{thm:geom-catzero}.
\end{proposition}
\paragraph{Proof outline.}
On a finite set, the diagonal scale lies between the diameter and a
fixed spanning-tree length, so compactness gives simultaneous tensor
prices. Compactness over all finite placements then makes those prices
compatible on an arbitrary set.

\begin{proof}
First suppose that \(V\) has at least two elements. By
Proposition~\ref{prop:cover-normalization}, every nonzero term
\(c\,d_\varphi\) in the limit has the form
\(\delta\,d_F\), where \(\delta=ce\) and \(F\) is an
additive normalized spectral point. The equality is pointwise:
\[
 c\log_2\varphi(\Delta_{\{x,y\}}(2))
 =ce\log_2F(\Delta_{\{x,y\}}(2)).
\]
Terms with \(e=0\) give the zero metric and can instead be
represented with \(\delta=0\) and any flattening-rank spectral
point.

For the metric \(w_\nu=\delta_\nu d_{F_\nu}\),
the tree comparison \eqref{eq:spectral-tree} gives
\begin{equation}\label{eq:cover-scale-bound}
 \max_{x,y}w_\nu(x,y)\le\delta_\nu
       \le\sum_{xy\in\mathcal T}w_\nu(x,y).
\end{equation}
Pointwise convergence bounds the right side. The normalized
spectrum is compact by Section~\ref{sec:spectral-foundations}.
A convergent subnet therefore gives
\(\delta_\nu\to\delta\) and \(F_\nu\to F\), simultaneously
on every tensor coordinate. It follows that
\(w(x,y)=\delta\log_2F(\Delta_{\{x,y\}}(2))\).
Thus \(H(T)=\delta\log_2F(T)\) is the required joint price.
At a singleton all nonzero tensors are mutually restricted with
\(1\), and their price is zero, which treats that case as well.

For a tensor with index dimensions \(q_1,\ldots,q_m\) placed
at \(x_1,\ldots,x_m\), choose one index as root. The tensor is
a restriction of the star with a wire of dimension \(q_i\)
from the root to each other index. At the root, the coefficient
array of the tensor is the local linear map from the tuple of
incoming labels to the root index. Every other party uses its
identity map. After merging parties at coincident points, this
remains a restriction by the pushforward just defined. Therefore
every compatible price for the metric \(w\) obeys
\begin{equation}\label{eq:cover-joint-bound}
 0\le H(T;x_1,\ldots,x_m)
 \le\sum_{i\ne i_0}w(x_{i_0},x_i)\log_2q_i
 \quad(T\ne0).
\end{equation}

Use the compact intervals in \eqref{eq:cover-joint-bound} for all
nonzero finite placed tensors in \(Y\). Impose compatibility
under grouping and relabeling, and require that each finite
collection of occupied points carry spectral prices with the
prescribed wires. These conditions are closed. To see the latter
point without an implicit normalization, on any finite occupied
set the scale is the price of its full binary diagonal. It lies
in the bounded interval \eqref{eq:cover-scale-bound}; its joint
prices are the continuous image of this interval times the
compact normalized spectrum under \((\delta,F)\mapsto
(\delta\log_2F(T))_T\). At \(\delta=0\), every nonzero
coordinate is zero, as required.

Every finite collection of these conditions mentions only finitely
many points. Their finite metric is a price by the stated
finite-set property, so the preceding finite construction gives
one joint price on their union. Its restrictions are the required
placements via the explicit pushforward. Hence the closed
conditions have the finite intersection property. Compactness
gives a joint price for every finite placement in \(Y\).

Finally, transporting an index of dimension \(q_i\) from
\(x_i\) to \(y_i\) by a wire gives, in both directions,
\[
 |H(T;x)-H(T;y)|\le\sum_iw(x_i,y_i)\log_2q_i.
\]
Thus choices of representatives at zero distance give identical
tensor prices. The quotient map is an exact placement-preserving
map onto a metric spectral space. The stated geodesic embedding
preserves every placed tensor price, hence in particular every
binary wire and therefore every distance. The CAT(0) theorem then
applies to this very metric.
\end{proof}

Thus the metric realization in \cite[Proposition~C.3, p.~28]{Anthropic2026}
follows from the joint spectral extension theorem through the grouping,
zero-distance quotient and geodesic embedding above. Subsequent
barycenter arguments take place in this resulting metric space.

\section{Minimal upper functionals and finite-cover duality}
\label{sec:tensor-cover-duality}

There are two uses of a finite cover. To extend a valuation
one must preserve comparisons after multiplication by an arbitrary
tensor. To route a finite collection of wires one needs actual
covers with few summands. We recall Claude's result for the
first task and derive the second directly from strict comparison.

On the monoid \(M\) of tensor classes under mutual restriction,
write \(s\preceq_\Sigma(t_j)\) if \(s\) is a sum of restrictions
of the \(t_j\), as in Section~\ref{sec:cover-price-bridge}.
This is independent of representatives by composition of local
maps. A \emph{gauge} obeys
\[
 p:M\to\mathbb R_{\ge0},\quad p(1)=1,\quad p(st)\le p(s)p(t),\quad
 p(s)\le\sum_j p(t_j)\ \ (s\preceq_\Sigma(t_j)).
\]
A multiplicative gauge is a cover valuation. A gauge keeps
\((x,y,c)\) for \(c\ge0\) when \(p(tx)\le c\,p(ty)\)
for every \(t\in M\).

\begin{proposition}[A minimal gauge is multiplicative]
\label{prop:minimal-upper-spectral}
For every gauge \(p_0\), there is a cover valuation \(\phi\le p_0\) which keeps every triple kept by \(p_0\).
\end{proposition}

This is \cite[Proposition~A.5, p.~20]{Anthropic2026}.
The two operations on a minimal admissible gauge used there are
\[
 p(t)\longmapsto\inf_{n\ge1}p(t^n)^{1/n},
 \qquad
 p(t)\longmapsto p_f(t)=\inf_{n\ge0}\frac{p(tf^n)}{p(f)^n}
       \quad(p(f)>0).
\]
The second applies after power homogeneity has been obtained.
The quotient decreases in \(n\), which lets any fixed finite
cover pass to the limit. A comparison in all contexts passes
by using \(tf^n\) as context, so \(p_f\) keeps the required
triples. This is the precise localization used below.
For the related semiring regularization by contextual quotients
and a root limit see Bug\'ar and Vrana
\cite[Propositions~3.15--3.16 and~3.21, first proof of Theorem~3.23]{BugarVrana2023UpperRead}.

The next equivalence includes zero tensors. For the nonzero case
see \cite[Theorem~A.6, pp.~20--21]{Anthropic2026}, which uses
Proposition~\ref{prop:minimal-upper-spectral}.

\begin{theorem}[Finite-family tensor-cover duality]
\label{thm:finite-cover-duality}
Let \(C\) be a tensor and \((A_\beta)_{\beta\in B}\) a finite nonempty family of tensors over the same parties. The following two assertions are equivalent:
\[
 \phi(C)\le\max_{\beta\in B}\phi(A_\beta)
 \quad\text{for every cover valuation }\phi;
\]
and, for every \(\varepsilon>0\), all sufficiently large integers \(N\) admit a cover of \(C^N\) by at most \(2^{\varepsilon N}\) terms, each term a product of exactly \(N\) members of the family \((A_\beta)\), with repetitions allowed.
\end{theorem}

\begin{proof}[Proof by strict comparison]
For a cover, apply any cover valuation, take \(N\)-th roots and
let \(\varepsilon\) tend to zero to obtain the inequality.
Conversely we prove the stronger assertion that it suffices to
test normalized additive spectral points when there are at least
two parties. We want to pay once per multiplicity vector of the
alternatives, whereas taking powers of their sum would charge
once per ordered word.

Assume \(C\ne0\), as zero has an empty cover. Some \(A_\beta\)
is then nonzero. For one party use the valuation which is
one off zero. For two or more, every normalized additive
spectral point has value at least one on nonzero tensors by
restriction to a scalar, and such a point exists, for example
matrix rank across a fixed bipartition.
A single party needs just this one alternative, since every
nonzero vector restricts to any vector. For at least two parties,
write \(b=|B|\), and for \(m\ge1\) put
\[
 U_m=\bigoplus_{\substack{v\in\mathbb N^B\\\sum_\beta v_\beta=m}}
       \prod_{\beta\in B}A_\beta^{v_\beta},\qquad
 D_m=\binom{m+b-1}{b-1}.
\]
Every normalized additive spectral point \(F\) is a cover
valuation by Proposition~\ref{prop:cover-normalization}. Hence
\[
 F(C^m)\le\max_\beta F(A_\beta)^m\le F(U_m)<F(2U_m),
\]
where \(2U_m=U_m\oplus U_m\). Strict comparison gives an
integer \(K_m\) with \(C^{mn}\le K_m(2U_m)^n\) for every
\(n\ge1\). Distribute the products over direct sums and compose
each block inclusion with the local maps of this restriction.
This covers \(C^{mn}\) by \(K_m(2D_m)^n\) products of exactly
\(mn\) alternatives. For \(N=mn+j\), \(0\le j<m\), cover
the remaining \(C^j\) using \(c^j\) copies of one nonzero
alternative raised to \(j\), where \(c\ge1\) is the
number of nonzero coordinates of \(C\): restrict the chosen
alternative to a scalar and expand \(C\) in the product basis.
Choose \(m\) first so that
\(\log_2(2D_m)/m<\varepsilon/2\), possible since \(D_m\)
is polynomial in \(m\). Then \(K_m c^m\) is fixed, giving
at most \(2^{\varepsilon N}\) terms for all large \(N\).
\end{proof}

\section{The finite Meixner crossing identity}
\label{sec:meixner-finite-crossing}

We use the finite identity in \cite[Proposition~B.2]{Anthropic2026}.
It gives simultaneous integer factorizations of every summand across
two cuts.  Theorem~\ref{thm:integral-shifted-crossing} has a different
finite construction.  At the end of this section we derive that
theorem's asymptotic statement from the finite identity by grouping
coefficients; thus the relation between the two statements is explicit.

The polynomial input is the Meixner generating function and
orthogonality recorded by Koekoek--Swarttouw
\cite[\S1.9, (1.9.1), (1.9.2), (1.9.5), p.~38]{KoekoekSwarttouw1996Read}.
With their parameters \(\beta=1\), \(c=y\), argument \(r\), and
generating variable \(-yt\), our polynomial is
\(B(r,n)=(-y)^nM_n(r;1,y)\).  Its finite orthogonality identity is
over \(\mathbb Z[y]\), so no analytic specialization or
division by a field element is used in the tensor construction.

\subsection{Integer polynomials and a finite orthogonality identity}

For \(r,n\ge0\), define
\[
 B(r,n)=[t^n]\frac{(1+t)^r}{(1+yt)^{r+1}},\qquad
 C(r,n)=[t^n]\frac{(1+yt)^r}{(1+t)^{r+1}}.
\]
The negative binomial expansion gives
\[
 B(r,n)=\sum_{k=0}^{n}(-1)^k
       \binom r{n-k}\binom{r+k}{k}y^k\in\mathbb Z[y],
 \qquad C(r,n)=y^nB(r,n)\big|_{y\mapsto y^{-1}}\in\mathbb Z[y].
\]
The latter relation is a polynomial identity, since \(\deg_y B(r,n)\le n\).
At \(y=1\), both polynomials equal \((-1)^n\).

\begin{lemma}[Finite Meixner orthogonality]
\label{lem:meixner-truncated-orthogonality}
For all integers \(R,i,j\ge0\),
\[
 (1-y)\sum_{r=0}^{R-1}y^rB(r,i)B(r,j)
       \equiv\delta_{ij}y^i\pmod {y^R}
 \quad\hbox{in }\mathbb Z[y].
\]
\end{lemma}
See \cite[equation~(B.1), p.~23]{Anthropic2026}. Multiplying
the generating functions for the two columns and summing the
geometric series gives \(1/(1-ytt')\) modulo \(y^R\).
The \(t^i(t')^j\) coefficient gives the displayed formula.

\subsection{Symbols and the exact finite statement}

A symbol is a pair \(s=(I,J)\) of finite subsets of
\(\mathbb Z_{\ge0}\) with \(|I|=|J|\).  Its size is this common
cardinality and its energy is
\[
 e(s)=\sum_{i\in I}(2i+1)+\sum_{j\in J}(2j+1).
\]
Let \(P(E)\) count all symbols of energy at most the nonnegative
integer \(E\), including the empty symbol.  Fix nonempty classes
\(\Sigma_1,\Sigma_2\) of all symbols of size and energy
\((n_1,e_1)\) and \((n_2,e_2)\), respectively.  These classes are
finite.  The involution \(\iota(I,J)=(J,I)\) preserves each class.

\begin{proposition}[Finite crossing with two simultaneous integer bounds]
\label{prop:meixner-finite-crossing}
Set \(\Theta=2(e_1+e_2)\).  There are integer tensors
\(\Psi_0,\ldots,\Psi_\Theta\), indexed by \(\Sigma_1\) at
\(a,c\) and by \(\Sigma_2\) at \(b,d\), with the following
properties:
\begin{enumerate}
\item Their sum is the product of the two identity wires,
\[
 \sum_{N=0}^{\Theta}\Psi_N(s_a,s_b,s_c,s_d)
       =\delta_{s_a,s_c}\delta_{s_b,s_d}.
\]
\item For each \(N\), the tensor \(\Psi_N\) is a sum of at most
\((N+1)P(N)\) products of an integer-valued function of
\((s_a,s_d)\) and an integer-valued function of \((s_b,s_c)\).
\item Writing \(N'=\Theta-N\), the same tensor is a sum of at most
\((N'+1)P(N')\) products of an integer-valued function of
\((s_a,s_b)\) and an integer-valued function of \((s_c,s_d)\).
\end{enumerate}
These are integer factorizations, so all three assertions remain true
after base change to every commutative ring.
\end{proposition}
This is the coefficient form of
\cite[Proposition~B.2 and proof, pp.~22--24]{Anthropic2026}.
We give the matrix for comparison with the digit weights of
Chapter~VIII and make the integral signs in its minor expansion
explicit.

\begin{proof}[Integral signs and the two cuts]
Write \(y=X^2\), \(p=n_1+n_2\), and
\(s_v=(I_v,J_v)\).  Define a \(2p\)-by-\(2p\) matrix \(M(X)\)
whose row groups are \(I_a,I_d,I_c,I_b\) and whose column groups
are \(J_a,J_d,J_c,J_b\), with each set in increasing order.
For a row value \(i\) and column value \(j\), the entries are
\[
\begin{array}{c|cccc}
 &a&d&c&b\\\hline
a&0&C(i,j)&\delta_{ij}X^{2i+1}&(y-1)X^{2i+1}B(i,j)\\
d&-C(j,i)&0&X^{2j+1}B(j,i)&-\delta_{ij}X^{2i+1}\\
c&-\delta_{ij}X^{2i+1}&-X^{2i+1}B(i,j)&0&-(y-1)C(i,j)\\
b&-(y-1)X^{2j+1}B(j,i)&\delta_{ij}X^{2i+1}&(y-1)C(j,i)&0
\end{array}
\]
and put \(\widehat\Psi(X;s_a,s_b,s_c,s_d)=\det M(X)\).
All its coefficients are integers.  We first prove both factorization
bounds for its coefficients, then normalize the endpoint indices.

At \(X=1\) the bottom right \(p\)-square block vanishes.
The two off-diagonal blocks are triangular by groups, with
diagonal blocks the four matching matrices, two carrying
minus signs. Their signs and the column exchange contribute
\((-1)^{p+n_1+n_2}=1\), giving
\begin{equation}\label{eq:meixner-value-one}
 \widehat\Psi(1;s_a,s_b,s_c,s_d)
       =[I_a=J_c][J_a=I_c][I_d=J_b][J_d=I_b].
\end{equation}

\paragraph{A factorization of each coefficient across the first cut.}
Fix \(N\ge0\), put \(R=N+1\), and let
\(D_R=\operatorname{diag}(X^{2r+1}:0\le r<R)\).
Define the four auxiliary matrices explicitly by
\[
\begin{array}{ll}
 F_{(a,i),r}=\delta_{ir},&F_{(d,i),r}=B(r,i),\\
 G_{r,(c,j)}=\delta_{rj},&G_{r,(b,j)}=(y-1)B(r,j),\\
 G'_{(c,i),r}=\delta_{ir},&G'_{(b,i),r}=(y-1)B(r,i),\\
 F'_{r,(a,j)}=\delta_{rj},&F'_{r,(d,j)}=B(r,j).
\end{array}
\]
Thus \(F,F'\) depend only on \((s_a,s_d)\), whereas \(G,G'\)
depend only on \((s_b,s_c)\).  Let \(M_1,M_2\) be the diagonal
blocks of \(M\) for these two groups.  The off-diagonal blocks satisfy
\[
 M_{12}\equiv FD_RG,\qquad M_{21}\equiv-G'D_RF'
                  \pmod {X^{2R+1}}.
\]
For the blocks with a Kronecker delta, the omitted indices are at least
\(R\), so all omitted terms have degree at least \(2R+1\).
The remaining \((d,b)\) block is
\(X(y-1)\sum_{r<R}y^rB(r,i)B(r,j)\), which has the required
congruence to \(-\delta_{ij}X^{2i+1}\) by
Lemma~\ref{lem:meixner-truncated-orthogonality}; the \((b,d)\)
block has the opposite sign.  Taking determinants preserves the
congruence.  In particular, the coefficient of degree \(N\) is
unchanged when we replace \(M\) by
\[
 H_R=\begin{pmatrix}M_1&FD_RG\\-G'D_RF'&M_2\end{pmatrix}.
\]

For completeness, the determinant expansion used to separate these
two groups is an exact polynomial identity.  Introduce
\[
 K_R=\begin{pmatrix}
 M_1&0&F&0\\
 0&M_2&0&G'\\
 0&D_RG&-I_R&0\\
 D_RF'&0&0&I_R
 \end{pmatrix}.
\]
Elimination of the two identity diagonal blocks uses only integer
elementary operations and gives
\(\det H_R=(-1)^R\det K_R\).
Expand each of the last \(2R\) rows into its nonidentity part and
its single identity entry.  Let \(T_1,T_2\subseteq\{0,\ldots,R-1\}\)
be the rows for which the nonidentity part was chosen in the third and
fourth block rows, respectively.  Put
\[
 E(T_1,T_2)=\sum_{r\in T_1}(2r+1)+\sum_{r\in T_2}(2r+1).
\]
After deleting the inactive identity rows and their identically
indexed columns, the determinant is zero unless \(|T_1|=|T_2|\).
Indeed its remaining support splits into blocks with row counts
\(p+|T_2|,p+|T_1|\) and column counts
\(p+|T_1|,p+|T_2|\); unequal counts preclude a permutation supported
in these blocks.  When \(|T_1|=|T_2|=k\), write
\[
 L_T=\begin{pmatrix}M_1&F_{\cdot,T_1}\\F'_{T_2,\cdot}&0\end{pmatrix},
 \qquad
 Q_T=\begin{pmatrix}M_2&G'_{\cdot,T_2}\\G_{T_1,\cdot}&0\end{pmatrix}.
\]
The inactive \(-I_R\) entries contribute \((-1)^{R-k}\).
Moving the retained fourth row block after the first row block and
the retained third column block after the first column block
contributes \((-1)^{k(p+k)+pk}=(-1)^k\).  Together with the
outer \((-1)^R\), these signs multiply to one.  Factoring the
diagonal monomials from the retained rows therefore gives the exact
identity
\begin{equation}\label{eq:meixner-integer-factorization}
 \det H_R=
 \sum_{\substack{T_1,T_2\subseteq\{0,\ldots,R-1\}\\|T_1|=|T_2|}}
 X^{E(T_1,T_2)}\det L_T\det Q_T.
\end{equation}
The first determinant depends only on \((s_a,s_d)\) and the second
only on \((s_b,s_c)\), and both lie in \(\mathbb Z[X]\).

Only pairs of energy at most \(N\) can contribute to degree \(N\).
They are symbols, so there are at most \(P(N)\) of them.  For each,
\[
 [X^N]\bigl(X^{E(T)}\det L_T\det Q_T\bigr)
 =\sum_{h=0}^{N-E(T)}
    [X^h]\det L_T\;[X^{N-E(T)-h}]\det Q_T.
\]
This is a sum of at most \(N+1\) products of integer-valued functions
on the stated groups.  Hence \([X^N]\widehat\Psi\) has the bound in
part~2.

\paragraph{Reflection and the second cut.}
Use the reciprocal row and column scaling of
\cite[proof of Proposition~B.2, p.~24]{Anthropic2026}.
For index \(i\) at \(a,d,c,b\) the factors on \(M(X^{-1})\)
are respectively \(X^{2i+1},(y-1)y^i,X^{2i+1},y^{i+1}\).
The reciprocal relations exchange \(b,d\), with total power
\(X^\Theta\). The two determinants have common factor
\((y-1)^{2n_2}=(1-y)^{2n_2}\) and the two group permutations
have the same sign. Cancelling in \(\mathbb Z[X,X^{-1}]\) gives
\begin{equation}\label{eq:meixner-reflection}
 X^\Theta\widehat\Psi(X^{-1};s_a,s_b,s_c,s_d)
       =\widehat\Psi(X;s_a,s_d,s_c,s_b).
\end{equation}
Since the right side is a polynomial, \(\deg_X\widehat\Psi\le\Theta\).
Its coefficient of degree \(N\) is the degree \(\Theta-N\)
coefficient with \(b,d\) exchanged.  Applying the proved first-cut
bound to that coefficient gives part~3, with groups \((a,b)\) and
\((d,c)\).

Finally, define
\[
 \Psi_N(s_a,s_b,s_c,s_d)=
 [X^N]\widehat\Psi(X;s_a,s_b,\iota(s_c),\iota(s_d)).
\]
These local permutations of index sets preserve both factorization
bounds.  Summing coefficients and using
\eqref{eq:meixner-value-one} gives part~1.  All operations and
factorization functions have integer coefficients.  The cancellation
above proved a polynomial identity over \(\mathbb Z\) before any
base change, and no division is requested in the target ring.
\end{proof}

\subsection{From finite coefficients to shifted crossing}

\begin{lemma}[Symbol growth]
\label{lem:meixner-symbol-count}
There is a constant \(\kappa>0\) such that, for every integer \(E\ge0\),
\(\log P(E)\le\kappa\sqrt E\), and
\[
 \log P(E)=\kappa\sqrt E+o(\sqrt E)\qquad(E\longrightarrow\infty).
\]
Here \(\log\) denotes the natural logarithm.
\end{lemma}
For the finite inequality and the limit see
\cite[Lemma~B.1, p.~22]{Anthropic2026}. In particular interleaving
\(t\) symbols in disjoint residue classes gives \(P(t^2 E)\ge P(E)^t\).
Taking the limit at fixed \(E>0\) gives the finite bound,
and \(P(0)=1\).

\paragraph{The constant from Frobenius symbols.}
The symbols just used are the classical Frobenius symbols of partitions.
Write \(I=\{a_1>\cdots>a_s\}\) and
\(J=\{b_1>\cdots>b_s\}\). The corresponding partition has
\(a_i\) boxes to the right of, and \(b_i\) below, its \(i\)-th
diagonal box. These two lists recover the whole diagram, and every
partition gives exactly one such pair; see
\cite[equation~(2.2) and the following coordinate formulas, p.~943]
{AbramskyJahnKing1973Read}. Its weight is
\(\sum_i(a_i+b_i+1)=e(I,J)/2\). Hence, with \(p(m)\) the
ordinary partition number and \(p(0)=1\),
\[
 P(E)=\sum_{m=0}^{\lfloor E/2\rfloor}p(m).
\]
The Hardy--Ramanujan formula
\cite[equation~(1.41), p.~79]{HardyRamanujan1918Read} gives
\[
 p(m)\sim\frac{\exp(\pi\sqrt{2m/3})}{4m\sqrt3}.
\]
For \(M=\lfloor E/2\rfloor\), monotonicity of the partition
numbers gives \(p(M)\le P(E)\le(M+1)p(M)\); the monotonicity
map adds a box to the first row. Therefore
\[
 \log P(E)=\frac{\pi}{\sqrt3}\sqrt E+o(\sqrt E).
\]
The constant \(\kappa\) in Lemma~\ref{lem:meixner-symbol-count}
is consequently \(\pi/\sqrt3\). 

\subsection{Using all energies and unequal row and column sets}
\label{sec:crossing-intervals}

There are two losses in applying the finite identity literally.
Only one size and one energy are used on each external wire.
Moreover, adding the rank bounds for consecutive coefficients
charges the same intermediate coordinates many times. We will
remove both losses. This is the finite estimate used to bound
the logarithmic factor in Theorem~\ref{thm:weighted-swap}.

Allow a pair \(s=(I,J)\) of finite subsets of the nonnegative
integers with no equality of cardinalities. Keep the energy \(e(s)\)
above and write \(t(s)=|I|+|J|\). Let \(Q(E)\) count such pairs
of energy at most \(E\). In particular \(Q(E)=0\) for \(E<0\).
For \(K\ge0\) set
\[
 A(K)=\sum_{j=0}^K Q(j).
\]

\begin{theorem}[Integral bounds for intervals of coefficients]
\label{thm:crossing-intervals}
Let \(\mathcal S_i\) be finite nonempty families of these pairs,
of energies at most \(E_i\), for \(i=1,2\). Within each family
fix the two cardinalities modulo four. Take the integer \(E_i\)
of the parity of the energies in its family. Put
\[
 H=\max_{s\in\mathcal S_2}t(s),\qquad
 M=2(E_1+E_2)+H .
\]
There are integer tensors \(Z_0,\ldots,Z_M\) summing to the two
identity wires on \(\mathcal S_1,\mathcal S_2\), with ends
\(a,c\) and \(b,d\), respectively. For any \(0\le l\le h\le M\),
every integer linear combination of \(Z_l,\ldots,Z_h\) factors
over \(\mathbb Z\) through at most
\[
 A(h)\quad\text{coordinates on }ad\mid bc,\qquad
 A(M-l)\quad\text{coordinates on }ab\mid cd .
\]
In particular a whole initial interval costs no more on the first
cut than the bound for its last coefficient.
\end{theorem}

\paragraph{Proof outline.}
Use the same determinant as in Proposition~\ref{prop:meixner-finite-crossing},
with rectangular blocks. At one, two blocks of rank at most one
prevent a mismatch of sizes by more than two. The congruences
therefore suffice to recover the identity. At zero, a minor now
has two independent auxiliary sets. At infinity, the change in
their external sizes contributes a power of \(X\) and a unit
series. Both separate over individual sites.

\begin{proof}
For labels on \(a,b,c,d\) interchange the two sets at \(c,d\)
first, exactly as in the definition of \(\Psi_N\).
In the rest of the proof \(s_v=(I_v,J_v)\) denotes the label
\emph{after} this interchange, and \(e_v=e(s_v)\), \(t_v=t(s_v)\).
Write \(E_a=E_c=E_1,\ E_b=E_d=E_2\). Form the displayed matrix
\(M(X)\) of that proposition with the new row and column lists,
using the convention that a nonsquare determinant is zero. Set
\[
 D(X)=\det M(X),\qquad
 w=\sum_{v=a,b,c,d}(E_v-e_v)/2,\qquad
 Z(X)=\xi X^w D(X).
\]
Here \(\xi\) is the common sign on the matching entries at one,
computed next. The letter \(M\) without argument denotes the
degree bound.

\paragraph{At one.}
Rows \(b\) can meet only columns \(d\), and columns \(b\)
only rows \(d\). In rows \(d\) the two other possible blocks
have rank at most one each, as \(B(i,j)=C(i,j)=(-1)^j\)
at \(y=1\). The same holds for columns \(d\). Thus a nonzero
determinant requires
\[
 0\le |I_d|-|J_b|\le2,\qquad 0\le |J_d|-|I_b|\le2.
\]
Both differences are zero by the congruences. The matching
matrices must use all these rows and columns. What remains
matches \(a,c\) in the two directions. Thus the original labels
agree at opposite ends. Conversely each such entry has sign
\[
 \xi=(-1)^{(|I_a|+|I_d|)(|I_c|+|I_b|)+|I_d|+|I_c|},
\]
from the column order \(c,b,a,d\) and the two negative matching
blocks. The parities are fixed. Hence \(Z(1)\) is the identity.

\paragraph{At zero.}
For a cutoff \(K\), take \(R=K+1\). The truncated block
factorizations preceding \eqref{eq:meixner-integer-factorization}
remain valid entrywise. In its determinant expansion allow
\(k_i=|T_i|\) to differ. For the right group \(c,b\) write
\(p_2=|I_c|+|I_b|\), \(q_2=|J_c|+|J_b|\). The term is
\[
 (-1)^{k_1+k_2(p_2+k_1)+k_1q_2}
 X^{e(T_1,T_2)}\det L_T\det Q_T .
\]
Indeed the outer sign and the unused negative diagonal give
\((-1)^{k_1}\). The row move crosses \(p_2+k_1\) rows and the
column move crosses \(q_2\) columns. A term with a nonsquare
block vanishes, and if the full matrix is nonsquare at least
one block is nonsquare. The sign belongs to the right factor.

This calculation still works after multiplying by any product
of four one-site series in \(\mathbb Z[[X]]\), including
\(X^w\). After absorption into the factors, a term reads
\(X^e L(X)R(X)\), one function on each side. For any integers
\(\alpha_j\) the functional \(\sum_{j=0}^K\alpha_j[X^j]\) on it
is
\[
 \sum_{i=0}^{K-e} ([X^i]L)
       \left(\sum_{j=e+i}^K\alpha_j[X^{j-e-i}]R\right).
\]
Thus the number of coordinates is at most
\(\sum_{T_1,T_2}(K+1-e(T_1,T_2))_+=A(K)\).
No number of selected coefficients multiplies this bound.

\paragraph{At infinity.}
Let \(D^{\rm sw}\) denote the determinant on the same lists
with \(b,d\) exchanged. Apply the row and column factors from
\eqref{eq:meixner-reflection} to \(M(X^{-1})\). Their product
is \(X^{\sum_v e_v+t_b-t_d}(y-1)^{t_d}\). After the exchange
the entrywise result has an extra \(1-y\) on each former \(b\)
row and column. For example, position \(a,b\) becomes
\((1-y)C(i,j)\), and \(a,d\) becomes
\((y-1)X^{2i+1}B(i,j)\). Therefore
\[
 X^M Z(X^{-1})=
 \xi'\, X^{w+H-t_b+t_d}(1-X^2)^{t_b-t_d}D^{\rm sw}(X),
\]
where \(\xi'\) is \(\xi(-1)^{t_d}\) times the two permutation
signs, constant by the fixed parities. The power of \(X\)
uses \(2w=2(E_1+E_2)-\sum_v e_v\).
Since \(t_b\le H\), the extra factors split into integral power
series at the individual sites, even if \(t_b<t_d\).
In particular \(\deg Z\le M\). Apply the zero argument with
\(K=M-l\) to this reversed polynomial and with \(K=h\) to
\(Z\) itself. These are precisely the two asserted bounds
for \(Z_j=[X^j]Z\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.53cm,y=.53cm,font=\small]
\foreach \offset/\start/\last/\heading in {0/2/5/{\(ad\mid bc\)},14/3/6/{\(ab\mid cd\)}}{
 \begin{scope}[shift={(\offset,0)}]
 \node[anchor=west,ink] at (-.3,8.35){\heading};
 \foreach \i in {0,...,\last}{
  \pgfmathtruncatemacro{\stop}{\last-\i}
  \foreach \j in {0,...,\stop}{
   \pgfmathtruncatemacro{\idx}{\i+\j}
   \ifnum\idx<\start
     \fill[gray!13] (\i,\j) rectangle ++(1,1);
   \else
     \fill[teal!17] (\i,\j) rectangle ++(1,1);
     \node[teal] at (\i+.5,\j+.5){\idx};
   \fi
   \draw[white,thick] (\i,\j) rectangle ++(1,1);
  }
  \node[below] at (\i+.5,0){\i};
 }
 \draw[->,ink] (0,0)--(7.7,0) node[right]{\(i\)};
 \draw[->,ink] (0,0)--(0,7.65) node[above left]{\(j\)};
 \end{scope}}
\end{tikzpicture}
\caption{One intermediate pair in Theorem~\ref{thm:crossing-intervals}.
The diagram shows the convolution for \(M=2e+8\) and
coefficients \(e+2,\ldots,e+5\), where \(e\) is the
intermediate energy. The degrees \(i,j\) of the two local
factors contribute when \(2\le i+j\le5\). After reversal the
selected degrees are \(e+3,\ldots,e+6\), hence
\(3\le i+j\le6\). The numbers show the sums \(i+j\).
Each column needs just one product, even with arbitrary weights
on the selected degrees.}
\label{fig:crossing-band}
\end{figure}

\begin{lemma}[Counting unrestricted pairs]\label{lem:charged-count}
For \(\kappa=\pi/\sqrt3\), uniformly in integers \(E\ge0\),
\[
 Q(E)\asymp\frac{\exp(\kappa\sqrt E)}{(1+E)^{1/4}},
 \qquad A(E)\ll (1+E)^{1/4}\exp(\kappa\sqrt E).
\]
\end{lemma}
\begin{proof}
Weight a pair by \(z^{|I|-|J|}x^{e(I,J)}\). Its generating
function is
\[
 G(z,x)=\prod_{r\ge0}(1+zx^{2r+1})(1+z^{-1}x^{2r+1}).
\]
In Jacobi's triple product \cite[Eq.~20.5.9]{DLMFTriple}, the
coefficient of \(z^d\) here is \(x^{d^2}\) times that of \(z^0\).
Indeed \(G(zx^2,x)=z^{-1}x^{-1}G(z,x)\) by shifting indices,
which gives the recurrence directly. Thus
\[
 Q(E)=\sum_{d\in\mathbb Z} P(E-d^2)
\]
with \(P\) zero on negative arguments. The partition formula
above gives \(P(E)\asymp (1+E)^{-1/2}\exp(\kappa\sqrt E)\).
To see the power, the last \(\asymp\sqrt E\) summands each
have order \(E^{-1}\exp(\kappa\sqrt E)\) for large \(E\).
In the upper half of the sum the terms at distance \(j\) from
the end have the extra upper factor \(O(\exp(-c j/\sqrt E))\)
for some absolute \(c>0\). The lower half is exponentially
smaller. Likewise in the sum over \(d\), the range \(d^2\le E/2\)
costs a Gaussian sum of order \(E^{1/4}\), using
\[
 \frac{d^2}{2\sqrt E}\le\sqrt E-\sqrt{E-d^2}
                   \le\frac{d^2}{\sqrt E}.
\]
The remaining terms are exponentially smaller. Summing the
resulting bound on \(Q\) once more as for \(P\) proves the
bound on \(A\).
\end{proof}

\begin{corollary}[The finite identity implies shifted crossing]
\label{cor:meixner-to-shifted-crossing}
Proposition~\ref{prop:meixner-finite-crossing} and
Lemma~\ref{lem:meixner-symbol-count} imply every assertion of
Theorem~\ref{thm:integral-shifted-crossing}.
\end{corollary}
\paragraph{Proof outline.}
Choose large size--energy classes to obtain the prescribed wire dimensions.
Split the coefficient sum at one energy threshold; the two factorization
bounds then give the required ranks on opposite sides of that threshold.

\begin{proof}
Fix \(t,u>0\), write \(S=t^2+u^2\), and fix \(-S<\delta<S\).
For an asymptotic integer parameter \(n\), set
\[
 T_n=\frac{n\log2}{\kappa},\qquad
 E_1=\lfloor t^2T_n^2\rfloor,\qquad
 E_2=\lfloor u^2T_n^2\rfloor.
\]
The symbols of energy at most \(E_i\) split into at most
\((E_i+1)^2\) size-energy classes.  Choose a largest class
\(\Sigma_i\), with energy \(e_i\le E_i\), and set
\(d_X=|\Sigma_1|\), \(d_Y=|\Sigma_2|\).
The symbol-growth lemma gives
\[
 \log_2d_X=nt+o(n),\qquad \log_2d_Y=nu+o(n).
\]
Moreover,
\(\log|\Sigma_i|\le\log P(e_i)\le\kappa\sqrt{e_i}\)
and the matching lower bound from the largest class imply
\(e_i=E_i+o(T_n^2)\).  Hence
\(\Theta=2(e_1+e_2)=2ST_n^2+o(T_n^2)\).

Apply the finite crossing proposition to these two classes, with
\((a,b,c,d)=(X_+,Y_+,X_-,Y_-)\).  Put
\[
 N_0=\lfloor(S-\delta)T_n^2\rfloor,\qquad
 A_n=\sum_{N>N_0}\Psi_N,\qquad B_n=\sum_{N\le N_0}\Psi_N.
\]
For all sufficiently large \(n\), one has \(0\le N_0<\Theta\).
The sum of these two integer tensors is the two-wire tensor.  By
part~3 of the proposition and concatenation of the integer
factorizations, \(A_n\) factors on \(ab\mid cd\) through rank at most
\[
 (\Theta+1)^2P(\Theta-N_0-1).
\]
Part~2 gives for \(B_n\), on \(ad\mid bc\), the bound
\((\Theta+1)^2P(N_0)\).  Taking binary logarithms and using the
symbol-growth upper bound gives, respectively,
\[
 n\sqrt{S+\delta}+o(n),\qquad
 n\sqrt{S-\delta}+o(n).
\]
The finitely many initial values of \(n\) can be filled by the
one-dimensional wire and its trivial decomposition.  Since every
factorization is integral, all the same bounds survive base change.
\end{proof}

The corollary groups coefficients and loses their individual
simultaneous bounds.  The asymptotic shifted statement by itself
does not identify the finite tensors of
Proposition~\ref{prop:meixner-finite-crossing} or recover its bounds.
For a different integral construction retaining both
factorizations of each piece see Zhou's Schur-basis argument
\cite[Lemma~6.6 and the discussion on p.~104]{HuanyiZhouSpectral2026}.
The next argument uses precisely this simultaneous control.

\subsection{The two simultaneous crossing inequalities}
\label{sec:meixner-crossing-inequality}

Grouping by energy is useful for the shifted bounds. For the
metric comparison one must instead choose a single coefficient
and apply both of its factorizations. This recovers the simultaneous
conclusion of
\cite[Proposition~B.3]{Anthropic2026}, including the possibility
that either wire has zero asymptotic weight.  This uses the
individual coefficient factorizations of
Proposition~\ref{prop:meixner-finite-crossing} before grouping
them into the two asymptotic tensors.

\begin{proposition}[Simultaneous crossing inequalities]
\label{prop:meixner-crossing-inequality}
Let \(d\) be a pointwise limit, on a finite set of labels,
of nonnegative multiples of the binary-wire metrics of cover
valuations.  For any labelled points
\(x,v,y,u,o,o',w,w'\) and any \(p,q\ge0\), there are
\(r,r'\ge0\) with \(r^2+(r')^2\le2(p^2+q^2)\) such
that both inequalities hold:
\[
\begin{split}
 p\,d(x,v)+q\,d(y,u)
 &\le p\,d(x,o)+q\,d(y,o)+p\,d(v,o')+q\,d(u,o')
                                      +r\,d(o,o'),\\
 p\,d(x,v)+q\,d(y,u)
 &\le p\,d(x,w)+q\,d(u,w)+q\,d(y,w')+p\,d(v,w')
                                      +r'\,d(w,w').
\end{split}
\]
Consequently, for every \(t_0>0\),
\[
\begin{split}
 2p\,d(x,v)+2q\,d(y,u)
 \le{}&p\bigl(d(x,o)+d(v,o')+d(x,w)+d(v,w')\bigr)\\
 &+q\bigl(d(y,o)+d(u,o')+d(u,w)+d(y,w')\bigr)\\
 &+t_0(p^2+q^2)
       +\frac{d(o,o')^2+d(w,w')^2}{2t_0}.
\end{split}
\]
Repeated positions and zero distances are allowed.  The hypothesis
is precisely the finite price convention of
Proposition~\ref{prop:cover-price-realization}.
\end{proposition}
This is \cite[Proposition~B.3, pp.~24--25]{Anthropic2026}.
The use of the same coefficient for both estimates is essential.
The classes of size \(\exp((p+o(1))\kappa\sqrt m)\) and
\(\exp((q+o(1))\kappa\sqrt m)\) can be taken with energies
\(e_1\le p^2m\), \(e_2\le q^2m\) by partitioning the symbols by
size and energy. The empty symbol covers a zero rate.
Choosing a coefficient of largest valuation costs at most
\(\log(\Theta+1)=o(\sqrt m)\) in logarithmic value.
Its two factorizations give the rates
\(\sqrt{N/m}\) and \(\sqrt{(\Theta-N)/m}\), up to \(o(1)\),
in units of \(\kappa\sqrt m\). Use \(a=x,c=v,b=u,d=y\), so the first rate is on
\(ad\mid bc\). Placing the two factors at \(o,o'\) and joining
them by their rank wire gives the first inequality. Use \(w,w'\)
on \(ab\mid cd\) for the second. The squared sum of the limiting
rates is at most \(2(p^2+q^2)\) since
\(\Theta/m\le2(p^2+q^2)\). Compactness of this quarter disk
preserves the common witness through both limits, including
coincident positions by Proposition~\ref{prop:cover-price-realization}.

\section{Rank distances in Hilbert space and the contraction test}
\label{sec:rank-spheres}

The contraction test of \cite[Definition~D.1]{Anthropic2026} compares
a full-rank step with a rank-one step in a binary matrix space.
All Hilbert placements will be available as tensor prices, by
Theorem~\ref{thm:finite-dimensional-flats-reconstructed}.
How much of the test do they detect? We determine what a near maximizer
must look like and how the comparison changes if the reference step
has arbitrary rank. In particular, we will distinguish equality of
average energies from equality in the distortion problem.

Write \(G=\operatorname{Mat}_{m,n}(\mathbb F_q)\), where \(q\) is a
prime power and \(d=\min(m,n)\ge2\). The finite field indexes the sites and
need not be the coefficient field of the tensors. Let \(\mathcal R_t\)
be the matrices of rank \(t\). For a real Hilbert-valued map \(f\) put
\[
 D_f(t)^2=\mathbb E_{A,W}\|f(A+W)-f(A)\|^2,\qquad
 N_t(f)=\frac{D_f(t)^2}{1-q^{-t}}\qquad(1\le t\le d),
\]
where \(A\) and \(W\) are independent and uniform on \(G\) and
\(\mathcal R_t\), respectively.
The sharp comparison with \(t=1\) is known. See
\cite[Proposition~3.1, p.~14]{HexRank2026} for binary square matrices
at the two extreme ranks. For all ranks relative to rank one, the
comparison and its strictness off the first nonconstant eigenspace
follow from Kurihara's theorem on distance-regular graphs
\cite[Theorem~1.1, p.~2]{Kurihara2026}, applied to the bilinear forms
graph. In his notation \(u_t(\theta_j)\) is the normalized eigenvalue
of rank-\(t\) averaging on the eigenspace indexed by \(j\), and the ratio
\((1-u_t)/(1-u_1)\) is maximal at \(j=1\). See also
\cite[Section~7, pp.~22--23]{BCIM2018} for the spectrum, and
\cite[Section~5, pp.~12--14]{CGIK2022} for Euclidean distortion.
We compare \emph{successive} ranks with an explicit remainder.

Use the additive characters
\[
 \chi_Z(A)=\psi\Big(\sum_{i,j}Z_{ij}A_{ij}\Big),\qquad
 \widehat f(Z)=\mathbb E_A\overline{\chi_Z(A)}f(A),
 \qquad
 \mathcal E_{\ge2}(f)=
 \sum_{\operatorname{rank}Z\ge2}\|\widehat f(Z)\|^2,
\]
where \(\psi\) is any nontrivial additive character of \(\mathbb F_q\).
The finite affine span can be translated and complexified for these
calculations. Nondegeneracy of the pairing gives all characters.
The last expression is the mean squared error of the orthogonal
projection onto the constant and rank-one frequencies.

\begin{theorem}[Sharp successive rank gaps]\label{thm:rank-gap}
For \(2\le r\le d\), set \(Q=q^r\) and
\[
 \rho_r=(1-1/Q)(1-q/Q),\qquad
 b_{q,r}=\begin{cases}
 8/21 &(q,r)=(2,3),\\
 \rho_r &\text{otherwise}.
 \end{cases}
\]
Then
\begin{equation}\label{eq:rank-gap}
 N_{r-1}(f)-N_r(f)\ \ge\
 2b_{q,r}\left(\frac1{1-q^{1-r}}-\frac1{1-q^{-r}}\right)
       \mathcal E_{\ge2}(f).
\end{equation}
For fixed \(q,r\) this coefficient is best possible uniformly over
\(m,n\ge r\). In particular, for \(1\le s<r\le d\),
\[
 D_f(r)^2\le\frac{1-q^{-r}}{1-q^{-s}}D_f(s)^2,
\]
with equality precisely for maps supported on constant and rank-one
frequencies.
\end{theorem}

\paragraph{Proof outline.}
On an \(r\)-by-\(r\) square, dropping one rank amounts to multiplying
a uniform invertible matrix by a map of nullity one. On a character,
this changes the dual rank by at most one. A rectangular matrix is
tested on random affine copies of the square. A dual matrix of rank two
survives both random projections with an exactly computable probability.
The high-rank terms have more room, except in the binary three-dimensional
square where the rank-three character gives a smaller constant.

\begin{proof}
Put \(\lambda_t(Z)=\mathbb E_{W\in\mathcal R_t}\chi_Z(W)\).
These averages are real by symmetry under negation and depend only on
the dual rank \(j=\operatorname{rank} Z\), by left and right invariance.
Orthogonality gives
\[
 D_f(t)^2=2\sum_Z\|\widehat f(Z)\|^2(1-\lambda_t(Z)).
\]
For rank-one \(Z=uv^{\mathsf T}\), the row \(u^{\mathsf T}W\)
is zero with probability \((q^{m-t}-1)/(q^m-1)\) and is otherwise
uniform among nonzero rows. The latter character average is
\(-1/(q^n-1)\). Hence
\begin{equation}\label{eq:rank-one-characters}
 1-\lambda_t(Z)=\frac{1-q^{-t}}{(1-q^{-m})(1-q^{-n})}
       \qquad(\operatorname{rank} Z=1).
\end{equation}
This proves the equality assertion in one direction.

\smallskip\noindent\textit{The square.}
Let \(m=n=r\), and abbreviate the full-rank eigenvalue of dual rank
\(j\) by \(\ell_j\). The full-rank formula
\cite[proof of Proposition~7.3(ii), p.~22]{BCIM2018} is
\[
 \ell_0=1,\qquad
 \ell_j=-\frac{\ell_{j-1}}{q^{r-j+1}-1}
       =\frac{(-1)^j}{\prod_{i=0}^{j-1}(q^{r-i}-1)} .
\]
For a direct derivation take the dual matrix with ones in the first
\(j\) diagonal positions and zeros elsewhere. The corresponding
columns of a uniform invertible matrix are uniform ordered independent
vectors. Condition on the first \(j-1\). The average of the character
of the \(j\)-th coordinate of the next column vanishes unless the
previous columns lie in the coordinate hyperplane. In that case the
average is \(-1/(q^{r-j+1}-1)\) by subtracting the character sum over
their span. The hyperplane event has probability
\[
 \prod_{i=0}^{j-2}\frac{q^{r-1}-q^i}{q^r-q^i}
       =\frac{q^{r-j+1}-1}{q^r-1}.
\]
Conditionally the previous columns form a uniform frame in that
hyperplane. The remaining average is therefore the full-rank
eigenvalue of dual rank \(j-1\) in dimension \(r-1\).
Induction gives the product formula.

For a uniform rank-\((r-1)\) matrix \(P\) and an independent uniform
invertible matrix \(W\), the product \(PW\) has rank \(r-1\) and is
uniform there. The image of \(Z\) contains \(\ker P^{\mathsf T}\)
with probability \((q^j-1)/(Q-1)\). Averaging the full-rank character
for \(P^{\mathsf T}Z\) thus gives, for \(j>0\),
\[
 \lambda_{r-1}(Z)=\ell_j+\frac{q^j-1}{Q-1}(\ell_{j-1}-\ell_j).
\]
Divide the difference of the two normalized energies of one character
by \(2((1-q^{1-r})^{-1}-(1-q^{-r})^{-1})\).
The result for rank zero is \(g_0=0\). For positive rank it is
\begin{align}
 g_j&=1-\ell_j-\frac{Q-1}{q-1}(\lambda_{r-1}(Z)-\ell_j)
 \notag\\
    &=1+\big(Q(1+q^{-1}+\cdots+q^{1-j})-1\big)\ell_j.
 \label{eq:rank-gap-g}
\end{align}
In particular \(g_1=0\), \(g_2=1/\rho_r\). When \(r\ge3\) and
\(j\ge3\),
\begin{equation}\label{eq:rank-gap-coarse}
 g_j\ge1-
 \frac{Qq/(q-1)}{(Q-1)(Q/q-1)(Q/q^2-1)} .
\end{equation}
This uses only that every omitted denominator is at least one.

\smallskip\noindent\textit{Rectangular restriction.}
Take independent uniform full-rank matrices \(U\) of size \(m\)-by-\(r\)
and \(V\) of size \(r\)-by-\(n\). A uniform rank-\(t\) square step \(W\)
gives a uniform rank-\(t\) step \(UWV\) in \(G\), by left and right
invariance. For a character indexed by \(Z\) the normalized gap just
computed is therefore
\[
                 \mathbb E_{U,V}g_J,\qquad
                 J=\operatorname{rank}(U^{\mathsf T}ZV^{\mathsf T}).
\]
Equivalently one can restrict a map to \(B\mapsto A+UBV\) with
independent uniform \(A\). Averaging its energies over these copies
recovers the two rectangular energies exactly.

If \(Z\) has rank two, retaining rank two under a uniform surjection
from dimension \(k\) to \(r\) has probability \(\rho_r/\rho_k\),
where \(\rho_k=(1-q^{-k})(1-q^{1-k})\). Indeed, a fixed independent
pair becomes a uniform independent pair under a random basis change.
The probability that the first \(r\) coordinates remain independent
is the ratio of the two independence probabilities for unrestricted
pairs. Apply this first to the column space and then to the row space.
We obtain
\begin{equation}\label{eq:rank-gap-two}
 \mathbb E g_J=\frac{\rho_r}{\rho_m\rho_n}\ge\rho_r .
\end{equation}
The limit as both ambient dimensions tend to infinity proves optimality
whenever the stated coefficient is \(\rho_r\).

Suppose now that \(Z\) has rank at least three. In a projection to
dimension \(r\), a fixed independent triple has image of rank at most
one with probability at most
\[
 \frac{1+(Q-1)(q^2+q+1)}{Q^3}\le\frac{q^2+q+1}{Q^2}.
\]
The fraction counts matrices of rank zero or one among all
\(r\)-by-three matrices. Conditioning the three full columns in
ambient dimension \(k\) to be independent can only reduce the
probability. Indeed, given a rank-\(i\) projection of the three
columns, independence asks the remaining \(k-r\) rows to be
injective on a space of dimension \(3-i\), an event whose probability
increases with \(i\).
For two projections one must also allow the first to leave exactly
two dimensions. In that case the second projection acts on a
two-dimensional space. Its conditional mean of \(g_J\) is at least
\(\rho_r g_2=1\). This exact compensation is important. Counting
every loss of rank two as an error gives a weaker bound.

For \(r=2\) the first projection can retain at most two dimensions.
The preceding two estimates give
\(\mathbb E g_J\ge 1-(q^2+q+1)/q^4\ge\rho_2\), where the last
inequality is \(q^3\ge 2q+1\).

For \(r\ge3\) outside \((q,r)=(2,3)\), put
\[
 P_0=(1-1/Q)(1-q/Q)(1-q^2/Q)\ge9/16 .
\]
The bound follows by checking \(q=2,r=4\) and \(q=3,r=3\), since
each factor is increasing in \(q\) and \(r\). By
\eqref{eq:rank-gap-coarse}, a final rank at least three has
\(g_J\ge 1-q^4/((q-1)P_0 Q^2)\).
Using the triple bound once at the first projection and again only
when at least three dimensions remain, we get
\[
 \mathbb E g_J
 \ge 1-\frac{2(q^2+q+1)+16q^4/(9(q-1))}{Q^2}
 \ge \rho_r.
\]
For \(q=2\) the numerator is less than \(43\), while \(3Q-2\ge46\).
For \(q\ge3\) it is at most \((1+8/3)q^3\le(q+1)Q-q\).
These verify the last inequality.

For \(q=2,r=3\), formula \eqref{eq:rank-gap-g} gives
\(g_2=32/21\) and \(g_3=8/21\).
In the three-dimensional square the invertible character attains
the latter value. Otherwise transpose if necessary to take \(n\ge4\).
The first projection leaves rank at least two with probability
at least \(57/64\). Conditional on rank two, the mean is at least one.
Conditional on rank three, the probability of retaining rank three
in the second projection is at most
\[
 \prod_{i=0}^2\frac{1-2^{i-3}}{1-2^{i-4}}=\frac8{15},
\]
by the independent-triple count. The conditional mean is therefore
at least
\[
 \frac{32}{21}\frac{57}{64}-\frac{24}{21}\frac8{15}>\frac23 .
\]
Multiplying by \(57/64\) gives more than \(8/21\).
This exhausts the ranks. The real and imaginary parts of a character,
taken together as a real two-dimensional map, have exactly its
energies. Thus all sharpness examples are real. Summing
\eqref{eq:rank-gap} over adjacent ranks and using
\eqref{eq:rank-one-characters} finishes the proof.
\end{proof}

\subsection{Which embeddings realize the least distortion?}

For \(1/2\le\alpha\le1\) let
\(d_\alpha(A,B)=\operatorname{rank}(A-B)^\alpha\).
This is a metric by subadditivity of rank. The case \(\alpha=1/2\)
is the square root of the rank metric occurring in the contraction
test. For \(h_t=(1-q^{-t})/(1-q^{-1})\), the map using all rank-one
characters, suitably scaled, gives distances \(\sqrt{h_t}\) on rank
\(t\). This follows from \eqref{eq:rank-one-characters} by interchanging
the roles of step and character. The ratios \(h_t/t^{2\alpha}\)
decrease with \(t\), since \(h_t/t\) is the mean of the first \(t\)
terms of a strictly decreasing geometric progression.

\begin{theorem}[Rigidity of the least-distortion realization]
\label{thm:rank-unique}
The least Hilbert distortion of \(d_\alpha\) is
\[
                        \frac{d^\alpha}{\sqrt{h_d}} .
\]
After scaling the largest Lipschitz ratio to one, every optimizer
has squared distances \(h_t\) on every pair at rank \(t\).
Consequently it is unique up to isometry of its affine span, of real
dimension
\[
                  |\mathcal R_1|=\frac{(q^m-1)(q^n-1)}{q-1}.
\]
If a map with that scaling has distortion at most \(1+\eta\) times
optimal, then
\begin{equation}\label{eq:rank-near}
 \mathcal E_{\ge2}(f)\le
   \frac{q+1}{2\rho_2}\big(1-(1+\eta)^{-2}\big).
\end{equation}
\end{theorem}

For \(\alpha=1\) the value of the distortion is the bilinear forms
entry of \cite[p.~14]{CGIK2022}. The issue of uniqueness asks for
the unsymmetrized map. The eigenvalue comparison alone allows
arbitrary combinations of the rank-one frequencies. We show that
the individual rank-one edges determine their Gram matrix.

\begin{lemma}[Recovering a Gram matrix from edge lengths]
\label{lem:rank-edge-inverse}
Suppose \(f\) and \(g\) have only constant and rank-one frequencies.
For \(\operatorname{rank}Z=\operatorname{rank}Z'=1\), put
\[
 M_{Z,Z'}=\langle\widehat f(Z),\widehat f(Z')\rangle
         -\langle\widehat g(Z),\widehat g(Z')\rangle
\]
using the complex inner product linear in the first entry. Write
\(L(A,W)=\|f(A+W)-f(A)\|^2-\|g(A+W)-g(A)\|^2\). Then
\[
 \|M\|_{\rm F}
 \le \frac{9q}{2\sqrt{q-1}}\,
          \big(\mathbb E_{A\in G,\,W\in\mathcal R_1}
                  |L(A,W)|^2\big)^{1/2},
\]
where the two averages are independent and uniform.
\end{lemma}

\paragraph{Proof outline.}
Fourier transformation in the base point separates the diagonals
\(Z-Z'=B\) of the matrix. The mean over the step \(W\) gives the sum
on each diagonal. Recovery of its entries then reduces to a Fourier
transform on rank-one steps. Conditioning on one of the vectors in
such a step reduces this last problem to counting pairs of independent
linear forms.

\begin{proof}
For fixed \(B\), put \(c_Z=M_{Z,Z-B}\), setting it to zero if either
index has rank different from one, and write \(S_B=\sum_Z c_Z\).
For real maps \(c_Z=c_{B-Z}\), by conjugation and Hermitian symmetry.
Thus the Fourier coefficient in \(A\) at \(B\) is
\begin{equation}\label{eq:rank-edge-Fourier}
 L_B(W)=S_B(\chi_B(W)+1)-2\sum_Z c_Z\chi_Z(W).
\end{equation}
Only \(\operatorname{rank}B\le2\) can occur. The multiplier of \(S_B\)
in the mean over rank-one \(W\) is
\[
 1+\lambda_1(B)-2\lambda_1(Z_1)
 =\frac{2(1-q^{-1})-(1-q^{-\operatorname{rank}B})}
        {(1-q^{-m})(1-q^{-n})}\ge\tfrac14
\]
for any rank-one \(Z_1\). Indeed, averaging over nonzero column
vectors \(u,v\) in \(W=uv^{\mathsf T}\), the probability of
\(B^{\mathsf T}u=0\) is \((q^{m-\operatorname{rank}B}-1)/(q^m-1)\).
Otherwise the character average over \(v\) is \(-1/(q^n-1)\).
Thus \(|S_B|\le4\|L_B\|_2\), with the norm taken on rank-one steps.
For \(M_c(W)=\sum_Z c_Z(\chi_Z(W)-1)\), equation
\eqref{eq:rank-edge-Fourier} gives
\[
 2M_c(W)=S_B(\chi_B(W)-1)-L_B(W),\qquad
 \|M_c\|_2\le\tfrac92\|L_B\|_2 .
\]

We claim \(\|M_c\|_2^2\ge(q-1)q^{-2}\sum_Z |c_Z|^2\).
Use independent uniform columns \(u,v\) now including zero.
The resulting mean square on \(uv^{\mathsf T}\) can only decrease,
since \(M_c(0)=0\). For each fixed \(u\), Fourier transformation in
\(v\) at \(w\ne0\) gives
\[
 \sum_{Z^{\mathsf T}u=w} c_Z
       =\sum_{x:\,u^{\mathsf T}x=1}c_{xw^{\mathsf T}} .
\]
For arbitrary coefficients \(b_x\) on nonzero \(x\), pairs of
independent linear forms take the prescribed values with probability
\(q^{-2}\). Distinct proportional forms cannot both equal one. Thus
\begin{align*}
 \mathbb E_u\left|\sum_{x:\,u^{\mathsf T}x=1}b_x\right|^2
 &=q^{-1}\sum_x|b_x|^2+q^{-2}\left|\sum_x b_x\right|^2
       -q^{-2}\sum_{\ell}\left|\sum_{x\in\ell\setminus\{0\}}b_x\right|^2\\
 &\ge q^{-2}\sum_x|b_x|^2 ,
\end{align*}
where \(\ell\) runs through the one-dimensional subspaces. The last
step uses \(q-1\) nonzero elements per line. Apply this bound with
\(b_x=c_{xw^{\mathsf T}}\), sum over \(w\ne0\), and use Parseval in
\(v\). Every rank-one matrix occurs \(q-1\) times. This proves the
claim. Combining the bounds and using Parseval in \(A\), summing
over \(B\), proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-unique}]
With Lipschitz constant one,
\(D_f(d)^2\le h_d D_f(1)^2\le h_d\). Some full-rank step therefore
has length at most \(\sqrt{h_d}\). The rank-one character map attains
the resulting lower bound by the ratios computed above. With
distortion within the stated factor, every such step has squared length
at least \(h_d/(1+\eta)^2\). Consequently
\[
 N_1(f)-N_d(f)\le\frac{1-(1+\eta)^{-2}}{1-q^{-1}}.
\]
Using just the first gap in Theorem~\ref{thm:rank-gap} gives
\eqref{eq:rank-near}.

For an optimizer, all rank-one edges have length exactly one by equality
of their mean square with the pointwise upper bound. The map has no
frequencies of rank two or higher. Compare it with the normalized
rank-one character map using Lemma~\ref{lem:rank-edge-inverse}.
The Fourier Gram matrices agree, hence so do the centered point
Gram matrices by Fourier inversion. The latter determine all distances
and the real dimension of the affine span. The rank-one characters are
orthogonal, and taking real and imaginary parts gives the same real
dimension as the number of characters. Indeed, conjugate pairs
contribute two real dimensions and real characters contribute one.
This proves the assertion.
\end{proof}

Thus a Hilbert placement of binary square matrices detects at most
\(2(1-2^{-d})\) for the ratio of the two squared energies at ranks
\(d\) and one, whereas the squared distances equal to rank would
give \(d\). In particular, proving the contraction estimate for
Hilbert placements leaves open the estimate for arbitrary prices.

\section{Contraction and the Poincar\'e inequality for unitriangular groups}
\label{sec:unitriangular-poincare}

We use the window argument of \cite[Section~F, pp.~38--41]{Anthropic2026}.
A direct estimate for a uniform rectangular block replaces the
rank-by-rank estimate at the start. At the end a sharp bound for
intersections of closed sets gives the dependence on all the
individual window displacements.

Let \(U_n\) be the group of upper triangular \(n\)-by-\(n\)
matrices over \(\mathbb F_2\) with diagonal entries equal to one.
Use indices from \(0\) to \(n-1\), and write
\(x_j=I+e_{j,j+1}\), for \(0\le j<n-1\). These matrices
generate \(U_n\): elementary elimination clears the entries one
superdiagonal at a time, and
\([I+e_{ij},I+e_{jk}]=I+e_{ik}\) supplies all upper elementary
matrices from the adjacent ones.

A length on a group is a function \(l\ge0\) with
\(l(1)=0\), \(l(g^{-1})=l(g)\), and
\(l(gh)\le l(g)+l(h)\). Fix an integer \(\mu\ge2\) and a
real number \(s\ge1\) with \(s^2<\mu\). A length is
\emph{contracting with parameters \((\mu,s)\)} when every
homomorphism from the additive group \(\operatorname{Mat}_\mu
(\mathbb F_2)\) to the group satisfies
\begin{equation}\label{eq:unitriangular-length-contraction}
 \mathbb E_{\operatorname{rank}W=\mu}l(\theta W)^2
 \le s^2\mathbb E_{\operatorname{rank}W=1}l(\theta W)^2.
\end{equation}
The expectations are uniform over the indicated finite sets.
Composing with a homomorphism preserves this property.

\begin{lemma}[Uniform rectangular blocks]\label{lem:unitriangular-rank-growth}
Let \(a,b\ge1\), let \(j=\lceil\log_\mu\min(a,b)\rceil\), and
let \(\theta\) be a homomorphism from the additive group of binary
\(a\)-by-\(b\) matrices to a group with contracting length. For
\(M\) uniform on the whole space and \(R\) uniform of rank one,
\begin{equation}\label{eq:unitriangular-rank-growth}
 \mathbb E l(\theta M)^2\le
 s^{2j}\big(1-2^{-\max(a,b)}\big)\mathbb E l(\theta R)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose \(a\ge b\), transposing otherwise. Set \(N=\mu^j\).
Take independent uniform invertible matrices \(W_1,\ldots,W_j\)
of order \(\mu\), a uniform \(a\)-by-\(N\) matrix \(L\) with
no rank restriction and a uniform injection
\(J:\mathbb F_2^b\to\mathbb F_2^N\), all independent.
Then \(L(W_1\otimes\cdots\otimes W_j)J\) is uniform, since the
map after \(L\) in the written product has full column rank.
The empty tensor product is \(1\).

Hold all but one \(W_i\) fixed, including \(L,J\). The argument
of \(l\) is a homomorphism in that one matrix. By
\eqref{eq:unitriangular-length-contraction} we can replace it
by a uniform rank-one matrix at cost \(s^2\) in the second moment.
After \(j\) such steps the middle product has rank one. Its
image under left and right multiplication by \(L,J\) has rank
at most one. Conditional on rank one it is uniform by the two
changes of basis, and \(L\) alone kills its column with
probability \(2^{-a}\).
\end{proof}

The distinction from \cite[Lemma~F.1, p.~38]{Anthropic2026} is
the distribution on the left. An estimate on every individual
rank would require further work. For a uniform group element we
can leave one of the two outer matrices unrestricted and avoid
summing over the digits of a rank.

\begin{lemma}[Four occurrences per generator]\label{lem:unitriangular-rank-one-word}
For a length \(l\) on \(U_n\), write \(T(M)\) for the matrix
with identity diagonal blocks of sizes \(a,b>0\), \(a+b=n\),
and upper right block \(M\). If \(\operatorname{rank}M\le1\), then
\[
 l(T(M))\le4\sum_{j=0}^{n-2}l(x_j).
\]
The coefficient four is best possible when \(a,b\ge2\).
\end{lemma}

\begin{proof}
Let \(e\) be the last basis vector in the first block and \(f\)
the first in the second. Write \(M=uv^{\mathsf T}\), and denote
the distinguished entries of \(u,v\) by \(u_a,v_1\), using local
indices starting at one. As in \cite[Lemma~F.2, p.~38]{Anthropic2026},
a vector with last entry one has the form \(Ae\) with \(A\)
using each internal generator at most twice. First add coordinates
successively from right to left to obtain all ones. Then clear
the unwanted entries from left to right. The reflected row
construction gives \(f^{\mathsf T}B\) for any row starting in one.

Choose \(A,B\) so that over \(\mathbb F_2\)
\[
 u=Ae+\epsilon e,\qquad v^{\mathsf T}=f^{\mathsf T}B+\eta f^{\mathsf T},
 \qquad \epsilon=1-u_a,\quad\eta=1-v_1 .
\]
Regard \(A,B\) as diagonal block elements, put \(x=x_{a-1}\),
and follow the four diagonal states
\(1,A,AB^{-1},B^{-1}\), returning to \(1\). This gives
\[
 T(M)=x^{\epsilon\eta}\,A\,x^\eta\,B^{-1}\,x\,A^{-1}\,x^\epsilon\,B .
\]
Indeed, each inserted \(x\) contributes its conjugate by the
current state. The four upper right blocks add to the expansion
of \(uv^{\mathsf T}\). Each internal word occurs once forwards
and once backwards, and the crossing letter occurs at most four times.

For sharpness let \(a,b\ge2\) and take \(u,v\ne0\) with
\(u_a=v_1=0\). Give each word cost equal to the number of crossing
letters. The minimum over all words for an element defines a length.
Each crossing contributes an outer product with both distinguished
entries one, so their number is even. Two contributions with
vanishing sum on the last row and first column of the block
must be identical and would cancel. Thus at least four are
necessary, and only the crossing generator has positive length.
\end{proof}

\begin{proposition}[A preliminary group bound]\label{prop:unitriangular-preliminary}
Put \(m=\lceil\log_2 n\rceil\) and
\[
 \kappa_n=4\sum_{i=0}^{m-1}s^{\lceil\log_\mu(2^i)\rceil}
                         \sqrt{1-2^{-2^i}}.
\]
Every contracting length on \(U_n\) satisfies
\begin{equation}\label{eq:unitriangular-preliminary}
 \left(\mathbb E_{g\in U_n}l(g)^2\right)^{1/2}
 \le\kappa_n\sum_{j=0}^{n-2}l(x_j).
\end{equation}
In particular \(\kappa_n=O_{\mu,s}(n^{\log_\mu s})\) for
\(s>1\), and \(\kappa_n=O(\log n)\) for \(s=1\).
\end{proposition}

\begin{proof}
Use the block induction of \cite[Lemma~F.3, pp.~38--39]{Anthropic2026}.
In \(U_{2a}\) a uniform matrix has independent uniform coordinates in
\[
 \begin{pmatrix}A&M\\0&B\end{pmatrix}
  =\operatorname{diag}(I,B)\,T(M)\,\operatorname{diag}(A,I).
\]
The diagonal factors charge disjoint sets of generators with
coefficient \(\kappa_a\). Apply \eqref{eq:unitriangular-rank-growth}
to the middle factor, followed by Lemma~\ref{lem:unitriangular-rank-one-word}.
For \(a=2^i\) the quadratic mean triangle inequality adds exactly
the indicated \(i\)-th summand to the bound.
For other \(n\), pull back the length by the leading block
quotient \(U_{2^m}\to U_n\). The estimates follow by summation,
since \(s^{\lceil\log_\mu 2^i\rceil}\le s\,2^{i\log_\mu s}\).
In both cases \(\kappa_n^2/n\to0\).
\end{proof}

Now let \(U_h\) act by isometries on a complete geodesic space
satisfying \eqref{eq:toolkit-cn-input}, and suppose its displacement
lengths \(l_z(g)=d(z,gz)\) belong to the defined class of
contracting lengths. All actions used below will be constructed
explicitly and this property will be proved for them.

For a coordinate interval \([p,p+n)\), let its subgroup be the
copy of \(U_n\) supported on those coordinates, and let
\(P_{[p,p+n)}\) denote projection onto its fixed set. The set
is nonempty, closed and convex by
Proposition~\ref{prop:toolkit-projection}. Put
\(\delta_j(z)=d(z,x_jz)\) and \(C(n)=(n-1)\kappa_n^2\).
Apply \eqref{eq:toolkit-orbit-projection} to the
interval subgroup. Its displacement length is still contracting
by composition with the subgroup inclusion. Thus
\eqref{eq:unitriangular-preliminary} and Cauchy--Schwarz give
\begin{equation}\label{eq:unitriangular-window-bound}
 d(z,P_{[p,p+n)}z)^2
 \le \tfrac12 C(n)\sum_{j=p}^{p+n-2}\delta_j(z)^2,
 \qquad C(n)=o(n^2).
\end{equation}
Subgroups on disjoint coordinate intervals commute, because their
matrix supports are disjoint. Their isometries therefore preserve
each other's fixed sets and commute with the corresponding
projections, by Proposition~\ref{prop:toolkit-projection}.

\begin{lemma}[Two overlapping windows]
\label{lem:unitriangular-overlap}
Let \(u\ge2\), \(p+3u\le h\), and choose \(\zeta\ge0\)
with \(2C(3u)\le\zeta^2(u-1)^2\). A point \(a\) fixed by
\([p,p+2u)\) satisfies
\begin{equation}\label{eq:unitriangular-overlap}
 d(a,P_{[p+u,p+3u)}a)
 \ge(1-\zeta)d(a,P_{[p,p+3u)}a).
\end{equation}
\end{lemma}
\begin{proof}
Use the tail projections of \cite[Lemma~F.4, p.~39]{Anthropic2026}.
Write \(R=d(a,P_{[p,p+3u)}a)\) and
\(b_k=P_{[p+k,p+3u)}a\), \(u\le k<2u\).
For \(k>u\), only \(x_{p+k-1}\) can move \(b_k\). Earlier
generators fix \(a\) and commute with the tail, and later
ones belong to it. The exception fixes \(b_{k-1}\). If \(b\)
is the barycenter of the \(u-1\) points with \(k>u\), barycenter
contraction and projection Pythagoras on the nested fixed sets give
\[
 \sum_{j=p}^{p+3u-2}\delta_j(b)^2
 \le\frac4{(u-1)^2}\sum_{k=u+1}^{2u-1} d(b_{k-1},b_k)^2
 \le\frac{4d(a,b_u)^2}{(u-1)^2}.
\]
Thus \eqref{eq:unitriangular-window-bound} bounds the distance
of \(b\) to the large fixed set by \(\zeta d(a,b_u)\).
Also \(d(a,b)\le d(a,b_u)\) by nesting and variance.
Consequently \(R\le(1+\zeta)d(a,b_u)\), which suffices.
\end{proof}

\begin{lemma}[Distances between window projections]
\label{lem:unitriangular-projection-pair}
For two windows satisfying Lemma~\ref{lem:unitriangular-overlap},
let \(Q,Q'\) be their projections. Choose \(0<c\le1\) and
\(0\le\zeta\le1\) with
\(1-c^2\le(1-\zeta)^2\). For \(r=d(z,Qz)\) and
\(r'=d(z,Q'z)\),
\begin{equation}\label{eq:unitriangular-projection-pair}
 d(Qz,Q'z)^2\le r^2+(r')^2+2crr'
                 \le(1+c)(r^2+(r')^2).
\end{equation}
For disjoint windows, the sharper bound
\begin{equation}\label{eq:unitriangular-projection-disjoint}
 d(Qz,Q'z)^2\le r^2+(r')^2
\end{equation}
holds.
\end{lemma}
\paragraph{Proof outline.}
We give the parameter choices in
\cite[Lemma~F.5 and proof of Theorem~F.6, pp.~40--41]{Anthropic2026}.
The overlap estimate first bounds the angle defect at the common fixed set. A two-parameter squared-distance comparison transfers that bound
to the two projections of the original point. Disjoint windows give
the limiting estimate because their projections preserve each other's
fixed sets.

\begin{proof}
Let \(F,F'\) be the two fixed sets, set
\(a=Qz\), \(a'=Q'z\), and let \(v\) be the projection of
\(a\) onto the fixed set of the large window. This fixed set
is exactly \(F\cap F'\), because the adjacent generators in
the two intervals together are all the adjacent generators in
the large interval. Put
\(\alpha=d(a,v)\), \(\beta=d(v,a')\), and \(d=d(a,a')\).

First suppose \(\alpha\beta>0\). Choose \(\sigma,\sigma'>0\)
not exceeding one and satisfying
\(\sigma'\beta=c\sigma\alpha\); for example, use
\(\sigma=\min(1,\beta/(c\alpha))\) and then define
\(\sigma'\). Let \(q=[v,a]_\sigma\) and
\(q'=[v,a']_{\sigma'}\). The first lies in \(F\), and its
projection onto the large fixed set is \(v\), by
Lemma~\ref{lem:toolkit-projection-segment}. The second lies in
\(F'\). Lemma~\ref{lem:unitriangular-overlap}, applied to
\(q\), gives
\[
 d(q,q')^2\ge(1-\zeta)^2\sigma^2\alpha^2
             \ge(1-c^2)\sigma^2\alpha^2.
\]
Applying \eqref{eq:toolkit-cn-input} successively along both
segments gives the exact upper bound
\[
 d(q,q')^2\le\sigma^2\alpha^2+\sigma'^2\beta^2
                  -\sigma\sigma'(\alpha^2+\beta^2-d^2).
\]
Substitution of \(\sigma'\beta=c\sigma\alpha\) yields
\begin{equation}\label{eq:unitriangular-angle-lower}
 \alpha^2+\beta^2-2c\alpha\beta\le d^2.
\end{equation}

Now suppose also that \(rr'>0\). Projection Pythagoras gives
\(r^2+\alpha^2\le d(z,v)^2\) and
\((r')^2+\beta^2\le d(z,v)^2\). Apply the two-parameter
estimate \eqref{eq:toolkit-box} to the segments from \(a\) to
\(a'\) and from \(z\) to \(v\). With parameters \(\eta,t\),
it gives
\begin{align*}
 &t(1-t)d(z,v)^2+\eta(1-\eta)d^2\\
 &\quad\le(1-t)(1-\eta)r^2+(1-t)\eta(r')^2
                +t(1-\eta)\alpha^2+t\eta\beta^2.
\end{align*}
On the left, replace \(d(z,v)^2\) by
\((1-\eta)(r^2+\alpha^2)+\eta((r')^2+\beta^2)\), and use
\[
 \eta=\frac{r\alpha}{r\alpha+r'\beta},\qquad
 t=\frac{rr'}{rr'+\alpha\beta}.
\]
The resulting right-minus-left expression is exactly
\[
 \frac{\alpha\beta rr'}{(\alpha\beta+rr')(r\alpha+r'\beta)^2}
 \left[\alpha\beta(r^2+(r')^2)+rr'(\alpha^2+\beta^2)
                        -(rr'+\alpha\beta)d^2\right].
\]
Its prefactor is positive. Using
\eqref{eq:unitriangular-angle-lower} in the bracket and cancelling
\(\alpha\beta>0\) proves
\(d^2\le r^2+(r')^2+2crr'\).

All zero cases have direct proofs. When \(r=0\), one has
\(z=a\) and \(d=r'\); the case \(r'=0\) is symmetric.
When \(\alpha=0\), the point \(a=v\) lies in \(F'\), and
Pythagoras for projection onto \(F'\) gives
\((r')^2+d^2\le r^2\). When \(\beta=0\), the same argument
with \(a'=v\in F\) gives \(r^2+d^2\le(r')^2\). Thus the
first inequality always holds. The second follows from
\(2rr'\le r^2+(r')^2\).

For disjoint windows, the projection onto \(F'\) preserves
\(F\) by commutation. Thus, for every \(a\in F\), its
nearest point in \(F'\) is already in \(F\cap F'\), and
\(d(a,F')=d(a,F\cap F')\). The preceding segment proof
therefore applies with \(\zeta=0\) and any \(c>0\), using
\(v=P_{F\cap F'}a\). The intersection is nonempty because
the whole finite group has a fixed point. Letting \(c\downarrow0\)
proves \eqref{eq:unitriangular-projection-disjoint}.
\end{proof}

\subsection{A sharp distance bound from pairwise projection estimates}
\label{sec:projection-matrix}

In Hilbert space, Kassabov \cite[Theorem~5.1, p.~17]{Kassabov2011Subspaces}
bounds the squared distance to an intersection of subspaces by a
quadratic form in the individual distances. Its matrix is the inverse
of the matrix of angle bounds. We give a metric version with exactly
that quadratic form. The hypothesis uses distances between projected
points, which are available from
Lemma~\ref{lem:unitriangular-projection-pair}. It makes sense even
when the sets have several nearest points.

\begin{theorem}[Distance to an intersection]\label{thm:metric-inverse}
In a nonempty complete \(\mathrm{CAT}(0)\) space let \(F_1,\ldots,F_k\)
be nonempty closed sets. Write \(r_i(x)=d(x,F_i)\) and
\(r(x)=(r_i(x))_{i=1}^k\). Let \(C=(c_{ij})\) be symmetric,
entrywise nonnegative, with zero diagonal and spectral radius less
than one. Suppose that at every \(x\) we can choose nearest points
\(p_i\in F_i\) simultaneously so that, for \(i\ne j\),
\begin{equation}\label{eq:metric-inverse-pair}
 d(p_i,p_j)^2\le r_i(x)^2+r_j(x)^2+2c_{ij}r_i(x)r_j(x).
\end{equation}
Then \(F=\bigcap_i F_i\) is nonempty and, for \(A=I-C\),
\begin{equation}\label{eq:metric-inverse}
 d(x,F)^2\le r(x)^{\mathsf T}A^{-1}r(x).
\end{equation}
For every such matrix and every nonnegative distance vector there
are Euclidean hyperplanes attaining equality.
\end{theorem}

\paragraph{Proof outline.}
An appropriate weighted average of the projections moves towards a
common point. Following only a fraction of each segment gives a
bound on total distance travelled without losing a factor in the
limit. We choose the weights once, using the starting distances.
A diagonal matrix inequality then keeps those same weights valid
at all subsequent points.

\begin{proof}
First take any positive weights \(w_i\) such that, with
\(W=\operatorname{diag}(w_i)\),
\begin{equation}\label{eq:metric-inverse-diagonal}
             A\succeq W^{-1}.
\end{equation}
Here the difference is positive semidefinite. Put
\(S=\sum_i w_i\), \(E(z)=\sum_i w_i r_i(z)^2\).
In particular \(w_i\ge1\). At the current point \(z\), take the
projections in \eqref{eq:metric-inverse-pair} and their barycenter
\(b\) for the probabilities \(w_i/S\). Write \(V=\sum_i w_i
d(b,p_i)^2\), \(D=d(z,b)\), \(a=Wr(z)\). Summing the variance
inequality \eqref{eq:toolkit-barycenter-variance} at the points
\(p_j\), with weights \(w_j\), gives
\[
  2SV\le \sum_{i,j}w_iw_jd(p_i,p_j)^2
    \le 2S E(z)-2 a^{\mathsf T}A a .
\]
Indeed, omitting the diagonal from the sum of the two squared
radii subtracts \(2\sum_i a_i^2\), and the cross terms add
\(2a^{\mathsf T}Ca\). Thus
\[
 E(z)-V\ge \frac{a^{\mathsf T}Aa}{S}
             \ge \frac{a^{\mathsf T}W^{-1}a}{S}
             =\frac{E(z)}{S}.
\]

Fix \(0<t<1\) and set \(z'=[z,b]_t\). Bound each \(r_i(z')\)
by \(d(z',p_i)\). Squared-distance convexity
\eqref{eq:toolkit-cn-input} gives
\begin{align}
 E(z)-E(z')&\ge t\big(E(z)-V+(1-t)SD^2\big)\notag\\
 &\ge t\big(E(z)/S+(1-t)SD^2\big)
 \ge 2\sqrt{1-t}\,\sqrt{E(z)}\,d(z,z').\label{eq:projection-step}
\end{align}
In particular \(E(z')\le(1-t/S)E(z)\). Dividing by the sum of
the square roots of the two energies bounds the step length by
\[
 d(z,z')\le
 \frac{\sqrt{E(z)}-\sqrt{E(z')}}{\sqrt{1-t}}.
\]
At zero energy one can stop. Otherwise iteration from \(x\)
has total length at most \(\sqrt{E(x)/(1-t)}\). Its limit lies
in every \(F_i\), since the individual distances tend to zero.
Taking \(t\downarrow0\) gives \(d(x,F)^2\le E(x)\). The limit
point need not be the same for different step sizes.

It remains to minimize the starting energy. For any column \(R>0\)
put \(q=A^{-1}R\) and \(w_i=q_i/R_i\). Since
\(A^{-1}=\sum_{j\ge0}C^j\), one has \(q_i\ge R_i\). For every
real column \(y\),
\[
 y^{\mathsf T}(A-W^{-1})y
  =\sum_{i<j} c_{ij}q_iq_j
         \left(\frac{y_i}{q_i}-\frac{y_j}{q_j}\right)^2 .
\]
This follows by expanding and using \(Aq=R\). It proves
\eqref{eq:metric-inverse-diagonal}, with equality on \(q\).
Take \(R=r(x)+\delta\mathbf1\), \(\delta>0\). Then
\[
 d(x,F)^2\le E(x)\le R^{\mathsf T}WR
             =R^{\mathsf T}A^{-1}R.
\]
Letting \(\delta\downarrow0\) handles zero starting distances.
Conversely \eqref{eq:metric-inverse-diagonal} implies
\(W\succeq A^{-1}\) by inversion, so this is the infimum
over the permitted weights.

For sharpness take a basis of unit vectors \(n_i\) in
\(\mathbb R^k\) with Gram matrix \(A\), and let
\(F_i=n_i^\perp\). For \(s_i=\langle z,n_i\rangle\) the
projection displacements are \(s_i n_i\). Their pairwise
squared differences are \(s_i^2+s_j^2+2c_{ij}s_is_j\), which
gives \eqref{eq:metric-inverse-pair}. Given \(R\ge0\), take
\(x=\sum_i(A^{-1}R)_i n_i\). Then \(r(x)=R\), \(F=\{0\}\)
and \(d(x,F)^2=\|x\|^2=R^{\mathsf T}A^{-1}R\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=1.38cm,>=stealth,font=\small]
 \coordinate (O) at (0,0);
 \coordinate (X) at (2,{4/sqrt(3)});
 \coordinate (P) at (0,{4/sqrt(3)});
 \coordinate (Q) at (2.5,{2.5/sqrt(3)});
 \draw[ink,very thick] (0,-.17)--(0,2.88) node[above] {\(F_1\)};
 \draw[ink,very thick] (-.18,{-.18/sqrt(3)})--(3.55,{3.55/sqrt(3)})
   node[right] {\(F_2\)};
 \draw[rust,thick] (O)--(X) node[pos=.48,sloped,above=2pt]{\(\sqrt{28/3}\)};
 \draw[teal,thick,->] (X)--(P) node[midway,above] {\(2\)};
 \draw[teal,thick,->] (X)--(Q) node[midway,right] {\(1\)};
 \draw[gray,dashed] (P)--(Q);
 \fill (O) circle (1.3pt) node[below right]{\(0\)};
 \fill (X) circle (1.3pt) node[above right]{\(x\)};
 \fill (P) circle (1.3pt) node[left]{\(p_1\)};
 \fill (Q) circle (1.3pt) node[below right]{\(p_2\)};
 \node[anchor=west,align=left] at (4.38,1.4) {
 \(\displaystyle A=\begin{pmatrix}1&-1/2\\-1/2&1\end{pmatrix}\)\\[7pt]
 \(\displaystyle r=\binom{2}{1},\quad A^{-1}r=\binom{10/3}{8/3}\)\\[7pt]
 \(\displaystyle (w_1,w_2)=(5/3,8/3)\)\\[7pt]
 \(\displaystyle 4w_1+w_2=28/3\)};
\end{tikzpicture}
\caption{Equality in Theorem~\ref{thm:metric-inverse}. The unit
normals are \((1,0)\) and \((-1/2,\sqrt3/2)\).
At \(x=(2,4/\sqrt3)\) the dashed segment has squared length \(7\).
The best uniform weight \(2\) gives the weaker bound \(10\).}
\label{fig:metric-inverse}
\end{figure}

\paragraph{Why the strict threshold matters.}
For \(k\ge2\) choose the \(k\) unit normals of a regular simplex
in \(\mathbb R^{k-1}\), with sum zero and off-diagonal inner
products \(-1/(k-1)\). Take the halfspaces
\(\langle z,n_i\rangle\le-1\).
The displacement to each projection is a nonnegative multiple
of \(n_i\), so \eqref{eq:metric-inverse-pair} holds with equality
for \(c_{ij}=1/(k-1)\), \(i\ne j\). Now the spectral radius is
one and summing the inequalities rules out a common point.

\paragraph{Relation to angles and averaged projections.}
In the subspace case let \(P_i\) be orthogonal projection onto
\(F_i\). The Friedrichs cosine of \(F_i,F_j\) is the supremum of
the absolute inner products of unit vectors in the two subspaces
orthogonal to their intersection, with value zero if one reduced
space is zero. If this cosine is at most \(c_{ij}\), then
\(\|P_j v\|\le c_{ij}\|v\|\) on
\(F_i\ominus(F_i\cap F_j)\), since \(P_jv\) is orthogonal
to the intersection. Decomposing \(a\in F_i\) into such a \(v\)
and a point of the intersection gives
\[
 d(a,F_j)\ge\sqrt{1-c_{ij}^2}\,d(a,F_i\cap F_j).
\]
This is the overlap estimate with \(1-\zeta=\sqrt{1-c_{ij}^2}\).
The segment argument of
Lemma~\ref{lem:unitriangular-projection-pair} uses only this
estimate and projection onto the intersection. It gives
\eqref{eq:metric-inverse-pair}, by passage to the limit for
\(c_{ij}=0\). This recovers Kassabov's conclusion.
For equal weights the barycenter is \(k^{-1}\sum_iP_i z\).
For a convergence theorem for powers of this average under
Banach space angle and norm hypotheses, see Oppenheim
\cite[Lemmas~3.10--3.12 and Theorem~3.13, pp.~13--16]{Oppenheim2017Averaged}.
Here the weights in the distance estimate depend on the starting
point and the pairwise comparison matrix.

We now connect these actions to the metric prices. Call
\((\mu,s)\) contracting parameters for the prices over \(k\)
when, for every price \(w\) on
\(\operatorname{Mat}_\mu(\mathbb F_2)\),
\begin{equation}\label{eq:unitriangular-price-contraction}
 \mathbb E_{a,\operatorname{rank}W=\mu}w(a,a+W)^2
 \le s^2\mathbb E_{a,\operatorname{rank}W=1}w(a,a+W)^2.
\end{equation}
Here \(a\) is uniform over all matrices. These are precisely
the parameters of the contracting branch in
\cite[Definition~D.1]{Anthropic2026}.

\begin{theorem}[Unitriangular Poincar\'e bound]
\label{thm:unitriangular-poincare}
For contracting parameters \((\mu,s)\) choose any \(u\ge2\)
with \(2C(3u)\le(u-1)^2/32^2\), and set \(C_0=8C(2u)\).
Every price \(w\) on \(U_h\), \(h\ge1\), satisfies
\begin{equation}\label{eq:unitriangular-poincare}
 \mathbb E_{a,b\in U_h}w(a,b)^2
 \le C_0\sum_{j=0}^{h-2}\mathbb E_{a\in U_h}w(a,x_ja)^2.
\end{equation}
\end{theorem}
\paragraph{Proof outline.}
Realize the price in a product space on which the group acts by
translation. Barycenters of overlapping-window projections decrease
the sum of squared distances to their fixed sets. The comparison matrix of the windows is supported on a path.
Theorem~\ref{thm:metric-inverse} bounds the distance to a global
fixed point, and the window estimates pay for it with the
adjacent-generator energy.

\begin{proof}
By Proposition~\ref{prop:cover-price-realization}, realize the
given price as \(w(a,b)=d(f(a),f(b))\) in a complete geodesic
spectral space \(Y\) satisfying \eqref{eq:toolkit-cn-input}.
Let \(Z\) be the space of maps from \(U_h\) to \(Y\), with
\[
 d_Z(z,z')^2=\mathbb E_{a\in U_h}d(z(a),z'(a))^2.
\]
Lemma~\ref{lem:toolkit-products} makes \(Z\) complete with the
same squared-distance inequality. Define the action by
\((gz)(a)=z(g^{-1}a)\). Reindexing the uniform average proves
that it is isometric.

For any \(z\in Z\), its displacement \(l_z(g)=d_Z(z,gz)\)
is a length: symmetry follows by replacing \(a\) with \(ga\),
and subadditivity follows from the quadratic mean triangle
inequality and the same reindexing. To prove contraction, let
\(\theta:\operatorname{Mat}_\mu(\mathbb F_2)\to U_h\) be
an additive homomorphism. For each \(a\), pull back the metric
of \(Y\) by \(M\mapsto z(\theta(M)^{-1}a)\). This is a
price, so \eqref{eq:unitriangular-price-contraction} applies.
Average its squared inequality over \(a\). In its average
over \(M\), replace \(a\) by \(\theta(M)a\). This is a
permutation of the uniform group, and
\(\theta(M+W)=\theta(M)\theta(W)\). The resulting two
expressions are exactly
\(\mathbb E_{\operatorname{rank}W=r}l_z(\theta W)^2\),
for \(r=\mu,1\). Thus every displacement length of this
action is contracting, as required in the window arguments.

Such a choice of \(u\) exists since \(C(n)=o(n^2)\).
First let \(h=lu\) with \(l\ge2\).
Take \(\zeta=1/32\), \(c=1/4\), and \(a_0=1-2c=1/2\).
The required numerical relation is
\(1-c^2=15/16\le(31/32)^2\).
Write \(k=l-1\), and let \(Q_i\), for
\(0\le i<k\), be the projection associated with the interval
\([iu,(i+2)u)\). For \(z\in Z\), put
\[
 r_i=d_Z(z,Q_i z),\qquad \Phi(z)=\sum_{i=0}^{k-1}r_i^2.
\]
By Lemma~\ref{lem:unitriangular-projection-pair},
the comparison matrix \(C\) in
Theorem~\ref{thm:metric-inverse} has \(c\) in the two diagonals
adjacent to the main diagonal and zeros elsewhere. In particular
\(I-C\succeq(1-2c)I=a_0 I\) by \(2v_iv_{i+1}\le
v_i^2+v_{i+1}^2\). The intersection of the fixed sets is the
fixed set of the entire group, since the windows together contain
all the adjacent generators. Thus
\begin{equation}\label{eq:fixed-path-inverse}
 d_Z(z,P_{U_h}z)^2\le
 r^{\mathsf T}(I-C)^{-1}r
 \le \frac{\Phi(z)}{1-2c\cos(\pi/(k+1))}
 \le \frac{\Phi(z)}{a_0}.
\end{equation}
Indeed, for \(j=1,\ldots,k\) the vector with entries
\(\sin((i+1)j\pi/(k+1))\), \(0\le i<k\), has eigenvalue
\(2c\cos(j\pi/(k+1))\) for \(C\). The eigenvalues are distinct
and these vectors form a basis. For \(k=1\) the middle
denominator is one.

The unweighted iteration also has a useful rate. In the proof of
Theorem~\ref{thm:metric-inverse} take all \(w_i=1/a_0\).
Then \(S=k/a_0\) and for the full step to the barycenter \(b\)
the estimate \(\Phi(b)/a_0\le V\) there gives
\begin{equation}\label{eq:unitriangular-energy-contraction}
 \Phi(b)\le(1-a_0/k)\Phi(z).
\end{equation}
For the distance bound we used fractional steps, so we can take
the infimum of their total length bounds.

Each adjacent generator occurs in at most two windows. Applying
\eqref{eq:unitriangular-window-bound} to their energies gives
\[
 \Phi(z)\le C(2u)\sum_{j=0}^{h-2}d_Z(z,x_jz)^2.
\]
Since \(P_{U_h}z\) is fixed, every group element obeys
\(d_Z(z,gz)\le2d_Z(z,P_{U_h}z)\). Combining these estimates
yields
\[
 \mathbb E_g d_Z(z,gz)^2
 \le\frac{4C(2u)}{a_0}\sum_{j=0}^{h-2}d_Z(z,x_jz)^2.
\]
Finally take \(z=f\). The map \((g,a)\mapsto(a,g^{-1}a)\)
is a bijection of \(U_h^2\), so the left side is exactly
\(\mathbb E_{a,b}w(a,b)^2\). Each \(x_j\) is its own
inverse, so the right-side terms are exactly those in
\eqref{eq:unitriangular-poincare}. One may therefore take
\(C_0=8C(2u)\). The factor \(1/2\) in
\eqref{eq:unitriangular-window-bound} comes from retaining the
orbit variance at the nearest fixed point.

For general \(h\), pull the price back to a larger allowed
\(U_{lu}\) along the leading block quotient. Uniform pairs push
forward to uniform pairs, and the extra adjacent generators
project to the identity.
\end{proof}

This gives the conclusion of \cite[Theorem~F.6]{Anthropic2026}
with the stated explicit constants. The alternative between flat
prices and contracting parameters is a separate geometric result.

\section{The alternative between Euclidean prices and matrix contraction}
\label{sec:flat-contracting-alternative}

The geometric alternative of \cite[Theorem~D.2]{Anthropic2026}
uses a rigidity statement about the binary matrix space. In its
equality case, squared distances between individual points can be
recovered from two averages. The proof by exchanges of three independent
directions applies in square size at least three. We give a proof by
midpoints which includes size two, works for every finite field and
for rectangular matrices, and bounds the average error away from
equality. We then determine the additional constraints on tensor
values when equality holds.

Keep the matrix space \(G\), the rank classes \(\mathcal R_i\), and
\(d=\min(m,n)\ge2\) of Section~\ref{sec:rank-spheres}.
Use \(d_X\) for the distance in a geodesic \(\mathrm{CAT}(0)\)
target \(X\). For \(f:G\to X\), set
\[
 n_A(U)=d_X(f(A),f(A+U))^2,\qquad
 D_f(i)^2=\mathbb E_{A\in G,\,U\in\mathcal R_i}n_A(U).
\]
The two averages use independent uniform choices. A family of matrices
is \emph{transversal} if their column spaces form a direct sum and
their row spaces form a direct sum. They can simultaneously be written
as \(L E_i R\) for invertible \(L,R\) and pairwise disjoint blocks of
ones on the rectangular diagonal. Indeed, factor each matrix as a
product of independent columns and independent rows, concatenate
the two lists separately, and complete each to a basis. Consequently
any sum with nonzero coefficients has rank the sum of the ranks.

\begin{theorem}[Rigidity of the averaged rank inequality]
\label{thm:all-rank-rigidity}
For every such map,
\begin{equation}\label{eq:alternative-rank-subadditive}
 D_f(i+j)^2\le D_f(i)^2+D_f(j)^2\qquad (i+j\le d).
\end{equation}
In particular \(D_f(d)^2\le dD_f(1)^2\), with equality if and only if
\begin{equation}\label{eq:alternative-rank-price}
 n_A(U)=D_f(1)^2\operatorname{rank}U\qquad(A,U\in G).
\end{equation}
In a square, equality forces the images of every two points with
invertible difference to have the same midpoint. If \(D_f(1)=1\) and
\(\delta=d-D_f(d)^2\), then for every \(1\le i\le d\),
\[
 \mathbb E_{A\in G,\,U\in\mathcal R_i}|n_A(U)-i|
       \le (2i+1)L+\delta ,
\]
where the explicit \(L\) of \eqref{eq:rank-rigidity-modulus} tends to
zero with \(\delta\) for fixed \(d\), independently of \(q\) and
\(\max(m,n)\).
\end{theorem}

\paragraph{Proof outline.}
Take all affine changes of coordinates at once, as the factors of a
metric product. A pair of matrices of fixed rank difference now has
a distance depending only on that rank. For a square, flipping a
rank-one part of an invertible difference exchanges the diagonals
of a parallelogram. Two such flips implement a shear. They suffice
to move the midpoint to every base point, even when two is zero in
the field. Projecting the common midpoint back to the individual
factors recovers the lengths before averaging. A common complement
handles every smaller rank. We first prove the geometric step with
its error terms, so that the equality and stability arguments can use
the same construction.

\begin{lemma}[Moving a midpoint in a square]\label{lem:rank-center}
Let \(F\) map \(\operatorname{Mat}_d(\mathbb F_q)\) into a
\(\mathrm{CAT}(0)\) space, with squared distances \(s_i\) on
rank-\(i\) differences, \(s_1=1\) and \(i-\delta\le s_i\le i\).
Put \(R=\sqrt{s_d}/2\) and
\[
 e=\sqrt{\delta/2},\qquad b=\sqrt{2Re+2e^2},
 \qquad H=d(2e+3b),\qquad K=\sqrt{2RH+H^2}.
\]
Denote the midpoint of the images of \(A,A+U\) by \(c(A,U)\) for
invertible \(U\). Every such midpoint is within \(K\) of \(c(0,I)\).
\end{lemma}

\begin{proof}
For a rank-one idempotent \(P\), write \(P^2=P\). The operation
\[
 (A,U)\longmapsto (A+UP,\,U(I-2P))
\]
gives the pair \(A+UP,A+U(I-P)\). Its difference is invertible
since \((I-2P)^2=I\). The four cross distances squared are
\(s_1,s_{d-1},s_{d-1},s_1\) in some order. Applying
\eqref{eq:toolkit-cn-input} to each midpoint in turn bounds their
squared separation by \((s_1+s_{d-1}-s_d)/2\le e^2\).

Let \(N\) have rank one and \(N^2=0\). Choose a projection \(P\)
onto its image and put \(P'=P-N\). Then \(PN=N\), \(NP=0\),
\(P'\) is another projection onto the same line, and \(PP'=P'\).
Flipping first \(P\) and then \(P'\) gives
\[
 (A,U)\longmapsto (A+UN,\,U(I-2N)).
\]
In particular the new second endpoint is \(A+U(I-N)\).
Its image is within \(R+2e\) of \(c(A,U)\), whereas \(F(A)\) is
at distance \(R\). The two endpoints \(A,A+U(I-N)\) have invertible
difference. The midpoint inequality gives
\begin{equation}\label{eq:rank-shear}
 d_X\big(c(A,U),c(A,U(I-N))\big)^2
 \le \tfrac12\big(R^2+(R+2e)^2\big)-R^2=b^2 ,
\end{equation}
where \(d_X\) denotes the metric of the target of \(F\).
This also holds for \(N=0\).

Now fix any rank-one increment \(J\). We can replace \(U\) by
\(V=U(I-M)\) with \(M^2=0\) of rank at most one so that
\(N=V^{-1}J\) has square zero. To see this, write
\(U^{-1}J=u\ell\) with \(u\) a column and \(\ell\) a row.
If \(\ell u=0\), use \(M=0\). Otherwise choose a nonzero
\(v\in\ker\ell\). The columns \(u,v\) are independent. Choose
a functional \(\phi\) with \(\phi(u)=\phi(v)=1\) and set
\(M=(v-u)\phi\). Then \(M^2=0\) and
\(V^{-1}J=(I+M)u\ell=v\ell\), as desired.

At cost at most \(b\) change \(U\) to \(V\) by
\eqref{eq:rank-shear}. Make the two flips for \(N\) at cost at
most \(2e\), reaching \((A+J,V(I-2N))\).
Undo the two shears at that base point using \eqref{eq:rank-shear}
with \(-2N\) and \(-M\). Thus
\[
 d_X(c(A,U),c(A+J,U))\le 2e+3b .
\]
Every matrix is a sum of at most \(d\) rank-one matrices. With \(U=I\)
we conclude that all \(F(A)\) are within \(R+H\) of \(c(0,I)\).
Both endpoints of every full-rank pair satisfy this bound. Applying
the midpoint inequality gives the claimed \(K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-rank-rigidity}]
Let \(\Gamma\) be the finite group of changes \(A\mapsto C+LAR\)
with \(L,R\) invertible. It acts transitively on ordered pairs of
each fixed rank difference. Use the map
\[
 F(A)=\big(f(\gamma A)\big)_{\gamma\in\Gamma}
\]
into the product with the root mean square distance. We may first
pass to the completion, since all the midpoints we use already
belong to the given space.
Lemma~\ref{lem:toolkit-products} gives the required squared-distance
inequality, and midpoints are coordinatewise. The product distances
squared are \(s_i=D_f(i)^2\).
Apply \eqref{eq:toolkit-quadrilateral} to the image of
\(A,A+V,A+V+W,A+W\) for transversal \(V,W\) of ranks \(i,j\).
Both diagonals have squared length \(s_{i+j}\).
This proves \eqref{eq:alternative-rank-subadditive}. If \(s_1=0\)
all distances are zero. Otherwise scale so that \(s_1=1\). We have
\(i-\delta\le s_i\le i\), by subadditivity with the complementary rank.

We use \(\|\cdot\|_p\) for the uniform \(L^p\) norm over \(\gamma\).
Write \(l(A,B)=d_X(f(\gamma A),f(\gamma B))\) as a random variable,
and \(n(A,B)=l(A,B)^2\). In the following expressions \(R,e,b,H,K\)
are as in Lemma~\ref{lem:rank-center}. Set
\begin{equation}\label{eq:rank-rigidity-modulus}
 \begin{split}
 C&=\delta+2\sqrt{2d\delta}+24\sqrt d\,K,\\
 L&=2C+8d\sqrt{2d\delta}.
 \end{split}
\end{equation}

\smallskip\noindent\textit{Full-rank lengths in one square.}
Assume \(m\le n\), transposing if necessary. A square is a translate of
the matrices with rows in one fixed \(d\)-dimensional subspace of
\(\mathbb F_q^n\). Choosing a basis of that subspace identifies
the square with all \(d\)-by-\(d\) matrices, preserving ranks of
differences. On this square use the preceding lemma for the restriction
of \(F\). Write \(o_\gamma\) for the coordinates of the resulting
central point and \(r_A=d_X(f(\gamma A),o_\gamma)\). For every full-rank
pair in this square the bound on its midpoint gives
\[
 \|l(A,B)-2r_A\|_2\le2K,\qquad
 \|r_A-r_B\|_2\le2K .
\]
Any two distinct sites in a square are joined by at most two full-rank
steps. Indeed, reduce a singular difference to a diagonal block of
ones followed by zeros. Left multiplication by a cyclic permutation
matrix makes it nilpotent, since a coordinate is missing from the
cycle. A nilpotent \(Z\) is the sum of \(I\) and the invertible \(Z-I\).
Undo the invertible changes. Consequently any two full-rank lengths
in that square differ in \(L^2\) by at most \(12K\), by comparing
their first endpoints. Their squares differ in \(L^1\) by at most
\(24\sqrt d\,K\) by Cauchy--Schwarz.

\smallskip\noindent\textit{Transversal translations.}
In any transversal parallelogram the expected sum of the four squared
sides minus the two squared diagonals is
\(2(s_i+s_j-s_{i+j})\le2\delta\). It is nonnegative pointwise.
By \eqref{eq:toolkit-reshetnyak}, this difference bounds the squared
difference of the lengths of any two opposite sides. Thus the squared
length of an edge changes in \(L^1\) by at most \(2\sqrt{2d\delta}\)
when translated by a transversal matrix.

Fix a nonzero difference \(V\) of rank less than \(d\). Any rank-one
translation is a sum of at most four rank-one translations transversal
to \(V\). In fact a column in the column space of \(V\) is the
difference of two outside it. Use the same observation on the rows
and expand the outer product. Thus any change of base costs at most
\(8d\sqrt{2d\delta}\) in \(L^1\). The reasoning works both inside a
fixed square and in the whole rectangle.

\smallskip\noindent\textit{Complementary ranks.}
Within a square take transversal \(V,W\) of ranks \(i,d-i\),
\(0<i<d\), and fix any full-rank pair \(P,Q\) there. Then
\[
 \|n(A,A+V)+n(A,A+W)-n(P,Q)\|_1\le C .
\]
Indeed, halve the quadrilateral identity with its nonnegative slack.
The slack costs at most \(\delta\) in mean. Replacing the two opposite
sides by the sides at \(A\) costs at most \(2\sqrt{2d\delta}\) after
halving. Replacing both diagonal squares by \(n(P,Q)\) costs at most
\(24\sqrt d\,K\).

Any two rank-\(i\) differences in the square admit a common such
complement \(W\). Choose common complements to their two column
spaces and to their two row spaces separately. To construct one for
two subspaces of the same dimension, extend a basis of their
intersection by lists \(u_j\) and \(v_j\), respectively. Take the
span of \(u_j+v_j\) together with a complement of the sum of the two
subspaces. A matrix with the prescribed column and row spaces is
obtained by multiplying their two basis matrices. Subtract the last
estimate for the two choices of \(V\). With the change of base this
proves that any two squared lengths of rank \(i\) in one square differ
in \(L^1\) by at most \(L\). The same holds for rank \(d\) by the
full-rank estimate.

\smallskip\noindent\textit{Returning to the rectangle.}
Two rank-one edges at the same base always lie in a common square,
because their row spaces together span at most two dimensions.
The change-of-base bound therefore compares the squares of
any two rank-one edge lengths in the rectangle with error at most \(2L\). Averaging the
second edge over the whole rectangle gives the constant \(1\) for
each \(\gamma\). Hence \(\|n(A,A+V)-1\|_1\le2L\) for rank one.

Fix a square through the pair to be tested. For each \(\gamma\), write
\(s_i^\gamma\) for the mean squared length at rank \(i\) inside that
square after applying \(f\circ\gamma\). The square comparison implies
\(\|n(A,A+V)-s_i^\gamma\|_1\le L\) for the tested pair. Also
\(\|s_1^\gamma-1\|_1\le2L\). By subadditivity for the individual
square, \(i s_1^\gamma-s_i^\gamma\ge0\), and its mean over \(\gamma\)
is \(i-s_i\le\delta\). Adding the three errors proves the bound.
At \(\delta=0\) all terms vanish, proving pointwise rigidity since
the group is finite. The midpoint assertion in square size follows
by taking the identity coordinate in Lemma~\ref{lem:rank-center}.
The reverse implication in the equality assertion follows directly
from the definition.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=1cm,>=stealth]
 \draw[thin] (0,0) rectangle (3,2);
 \draw[blue!70!black,very thick] (0,0)--(3,2);
 \draw[orange!80!black,very thick] (0,2)--(3,0);
 \fill (0,0) circle(1.7pt) node[below]{\(A\)};
 \fill (3,2) circle(1.7pt) node[above]{\(A+U\)};
 \fill (0,2) circle(1.7pt) node[above]{\(A+UP\)};
 \fill (3,0) circle(1.7pt) node[below]{\(A+U(I-P)\)};
 \fill (1.5,1) circle(1.8pt) node[above=3pt]{\(c\)};
 \node[left] at (0,1){\(1\)};
 \node at (1.5,2.28){\(\sqrt{d-1}\)};
 \node[anchor=west] at (4,1.9){\((A,U)\)};
 \draw[->] (4.25,1.6)--(4.25,1.26) node[midway,left]{\(P\)};
 \node[anchor=west] at (4,1){\((A+UP,U(I-2P))\)};
 \draw[->] (4.25,.7)--(4.25,.36) node[midway,left]{\(P-N\)};
 \node[anchor=west] at (4,.1){\((A+UN,U(I-2N))\)};
\end{tikzpicture}
\caption{A single flip at equality in Lemma~\ref{lem:rank-center},
and the two flips realizing a shear. The left rectangle is schematic.
Its diagonals have length \(\sqrt d\), and their midpoint \(c\)
does not move. In characteristic two the two flips translate the
first endpoint while keeping the difference \(U\).}
\label{fig:rank-flips}
\end{figure}

\paragraph{An algebraic proof in ranks at least three.}
The exchange argument of \cite[Theorem~D.2, Steps 2--7]{Anthropic2026}
has a useful feature. It needs only the two quadrilateral inequalities
\eqref{eq:toolkit-quadrilateral} and \eqref{eq:toolkit-reshetnyak}
on the labels. Here is its finite-field form, with the sign in the
exchange made explicit. Assume \(d\ge3\) and equality of the two means
\(D_f(d)^2=dD_f(1)^2\). Every transversal quadrilateral is tight, by
averaging, and opposite sides agree. In particular
\begin{equation}\label{eq:alternative-opposite}
 n_{A+W}(V)=n_A(V)
\end{equation}
for transversal \(V,W\).
For a difference \(V\) of rank less than \(d\), the translation
argument in the proof above shows that \(n_A(V)\) is independent of
\(A\). Put
\(B_A(X,Y)=(n_A(X+Y)-n_A(X)-n_A(Y))/2\).
The diagonal identity reads
\begin{equation}\label{eq:alternative-diagonal}
 d_X(f(A+X),f(A+Y))^2=2n_A(X)+2n_A(Y)-n_A(X+Y).
\end{equation}
For a transversal triple \(X,Y,Z\) this implies
\begin{equation}\label{eq:alternative-mixed-additive}
 B_A(X,Y+Z)=B_A(X,Y)+B_A(X,Z).
\end{equation}
Indeed, use the diagonal identity at \(A+Y\) with increments
\(X,Z-Y\). On the left this gives the squared distance between
\(A+X+Y\) and \(A+Z\). Expand it at \(A\), as well as the two
terms on the right with increments \(Z-Y\) and \(X+Z-Y\).
The remaining term is \(2n_A(X)\) by opposite sides. Collecting
gives
\[
 n_A(X+Y+Z)=n_A(X+Y)+n_A(X+Z)+n_A(Y+Z)-n_A(X)-n_A(Y)-n_A(Z).
\]

Fix \(W\) of rank at most \(d-2\). Suppose \(\Phi\) is real valued
and additive on pairs jointly transversal to \(W\). For columns
\(u,v\) independent modulo the column space of \(W\), and rows
\(x,y\) independent modulo its row space, write
\(\chi(u,x)=\Phi(ux)\). The identity
\(ux+vy=u(x+y)+(v-u)y\) gives
\[
 \chi(u,x)-\chi(u,x+y)=\chi(v-u,y)-\chi(v,y).
\]
Replacing \(x\) by \(x+ty\) for each element \(t\) of the prime
subfield and summing makes the left side telescope. The right
side is a constant real number multiplied by the characteristic.
Thus both sides vanish. One can connect any two nonzero classes
in the quotient by passing through an independent class if necessary.
The same reasoning applies to columns by transposition. It follows
that \(\Phi\) is constant on rank-one matrices transversal to \(W\).

Use \(\Phi(V)=B_A(W,V)\) for rank-one \(W\).
Symmetry and a further rank-one matrix transversal to each of any two
given rank-one matrices give one common value for \(B_A\) on transversal
rank-one pairs. It is zero. Indeed \eqref{eq:alternative-diagonal}
and base independence in ranks one and two give
\(B_A(X,-Y)=-B_A(X,Y)\).
Decomposing transversal summands in their independent row and column
bases and using \eqref{eq:alternative-mixed-additive} now gives
\begin{equation}\label{eq:alternative-transversal-n}
 n_A(V+W)=n_A(V)+n_A(W)
\end{equation}
for every transversal pair. Apply the exchange with fixed matrix zero
to \(\Phi=n_A\). All rank-one lengths agree, and a rank decomposition
proves \eqref{eq:alternative-rank-price}. This proof explains why
two ranks alone are insufficient for the exchange step.

\subsection{Which target spaces realize the equality metric?}

There is a genuine distinction between Hilbert targets,
\(\mathrm{CAT}(0)\) targets, and spectral targets. In the first class,
Theorem~\ref{thm:rank-gap} excludes equality for a nonconstant map
when \(d\ge2\). In the second it is attained, as the following
construction shows. For the third class we obtain a criterion and
constraints on any realization. The curvature condition alone does
not certify a spectral metric. An example in which it fails to do so
is \cite[Theorem~1]{NonStrassen2026}.

\begin{proposition}[A realization by subspaces]\label{prop:rank-building}
For subspaces of a finite-dimensional vector space over a finite
field, the metric with squared distance
\(\dim U+\dim W-2\dim(U\cap W)\) embeds in a complete
\(\mathrm{CAT}(0)\) space. Consequently equality in
Theorem~\ref{thm:all-rank-rigidity} is attained with \(D_f(1)=1\).
\end{proposition}
\begin{proof}
Use the orthoscheme complex of the subspace lattice, as in the
binary square construction of \cite[Proposition~3.2, pp.~14--15]{HexRank2026}.
A full flag gives a Euclidean simplex with vertices the indicators
of the successive initial segments of a basis. Faces for common
subflags are identified. The intrinsic length metric is
\(\mathrm{CAT}(0)\) by Haettel, Kielak and Schwer
\cite[Definition~2.17, p.~6 and Theorem~5.6, p.~25]{HKS2016}.
Indeed the lattice is bounded, graded by dimension, complemented by
basis extension, and modular by \(U+(Z\cap W)=(U+Z)\cap W\)
for \(U\subseteq W\). The complex is finite and hence compact.

The subspaces spanned by subsets of a fixed basis yield the usual
triangulation of a Euclidean cube. To check for shortcuts through
other flags, write \(F_i\) for the initial coordinate flag. Map a
subspace \(U\) to the indicator of the indices with
\(\dim(U\cap F_i)-\dim(U\cap F_{i-1})=1\).
For \(U\subseteq W\) the induced map of successive quotients is
injective, so these indicators are nested. Their weights are the
dimensions. The map is therefore isometric on each flag simplex
and fixes the coordinate cube. Applying it to piecewise linear
paths gives a nonexpansive retraction. A basis adapted to the
intersection and then to both subspaces gives their asserted distance.

Finally use the graphs of the linear maps
\(A:\mathbb F_q^n\to\mathbb F_q^m\) in the direct sum of domain
and codomain. Each graph has dimension \(n\), and two intersect in
dimension \(n-\operatorname{rank}(A-B)\). Divide all distances by
\(\sqrt2\).
\end{proof}

\begin{corollary}[The fixed-size contraction test]
\label{cor:rank-contracting}
Over any tensor coefficient field \(k\), for each \(G\) as above put
\[
 R_G(k)=\max\{D_w(d)^2:w\text{ is a price on }G,\ D_w(1)=1\}.
\]
The maximum exists and satisfies
\[
 \frac{1-q^{-d}}{1-q^{-1}}\le R_G(k)\le d.
\]
Equality on the right holds precisely when
\(w(A,B)=\sqrt{\operatorname{rank}(A-B)}\) is a price on \(G\).
In particular this criterion also applies to the binary two-by-two
test in \cite[Definition~D.1]{Anthropic2026}.
\end{corollary}
\begin{proof}
There are \(N=q^{mn}\) sites and
\(R_1=(q^m-1)(q^n-1)/(q-1)\) rank-one increments. For every price
the contribution of one step and the triangle inequality give
\begin{equation}\label{eq:alternative-compact-bound}
 w(A,B)\le d\sqrt{NR_1}\,D_w(1).
\end{equation}
The normalized set is closed by the definition of a price and bounded
by this estimate. It is nonempty since a rank-one character gives a
Hilbert placement, available by
Theorem~\ref{thm:finite-dimensional-flats-reconstructed}.
Alternatively a cut according to any nonconstant indicator of a single
entry gives a flattening price whose nonconstant Fourier frequencies
all have rank one. This also proves the lower bound without the
Euclidean realization theorem. The upper bound and equality criterion
follow from Proposition~\ref{prop:cover-price-realization} and
Theorem~\ref{thm:all-rank-rigidity}.
\end{proof}

Call \(k\) \emph{flat} when every finite Euclidean distance
configuration is a price over \(k\). Contracting parameters satisfy
\eqref{eq:unitriangular-price-contraction}, with \(\mu\ge2\),
\(1\le s\), and \(s^2<\mu\).

\begin{theorem}[The geometric alternative {\cite[Theorem~D.2]{Anthropic2026}}]
\label{thm:flat-contracting-alternative}
For every field \(k\), either \(k\) is flat or the prices over \(k\)
have contracting parameters.
\end{theorem}
\begin{proof}
If there are no contracting parameters, the maximum in
Corollary~\ref{cor:rank-contracting} equals \(\mu\) on every binary
\(\mu\)-by-\(\mu\) space, \(\mu\ge2\). Otherwise its square root
would supply an \(s\) in the required interval.
Hence the square root of rank is a price. The binary diagonal matrices
indexed by subsets \(S\) of the coordinate set have squared distances
\(|S\mathbin{\triangle}T|\), and thus realize the corners of a unit
Euclidean cube. In a common complete geodesic spectral extension,
Corollary~\ref{cor:exact-forced-flat} fills the entire cube. Any
finite Euclidean configuration can be translated, scaled by a positive
constant, and padded by zeros to lie in such a cube. Restrict its
prices and undo the scaling. This proves flatness.
\end{proof}

For \(\mu\ge3\) the criterion in the binary square is also
\cite[Corollary~3.3, p.~15]{HexRank2026}. The alternative is inclusive.
The existence of Euclidean prices alone does not decide the rank
test.

\subsection{Tensor values on the rays of a matrix space}
\label{sec:rank-radial}

Suppose that \(G=\operatorname{Mat}_d(\mathbb F_q)\), \(d\ge2\),
has a spectral point \(\psi\) with
\[
 d_\psi(A,B)=\lambda\sqrt{\operatorname{rank}(A-B)},\qquad
 g=\lambda\sqrt d>0.
\]
Thus the full binary diagonal has exponent one. By
Proposition~\ref{prop:cover-price-realization} and normalization,
the existence of such a point at some scale is exactly the equality
case of Corollary~\ref{cor:rank-contracting}. Throughout this subsection
we retain the prices of all tensors in the extension of
Corollary~\ref{cor:spectral-geodesic}. Use
\(H=\log_2\psi\) at the original sites. Denote by \(o\) the common
midpoint of the full-rank pairs and by \(tA\) the point at fraction
\(t\) from \(o\) towards \(A\). This notation does not denote scalar
multiplication in the label field.

\begin{proposition}[Radii, triangles and scale]\label{prop:rank-radii}
For \(0\le t,s\le1\) and \(r=\operatorname{rank}(A-B)\),
\begin{align}
 d(tA,sB)^2&=\lambda^2\left(\tfrac d4(t-s)^2+tsr\right),
       \label{eq:rank-rays}\\
 \delta(\{o,tA,sB\})&=\tfrac12\left((t+s)g/2+d(tA,sB)\right).
       \label{eq:rank-perimeter}
\end{align}
The scale satisfies
\begin{equation}\label{eq:rank-normalizations}
        \frac{2}{q^{d^2}}\le g\le \frac{1}{\sqrt d}.
\end{equation}
Adjoining any collection of these radial sites preserves normalization
on every finite set containing \(G\).
\end{proposition}

\begin{proof}
Choose invertible \(L,R\) such that
\(B-A=L\operatorname{diag}(I_r,0)R\). All the matrices
\[
 A+L\operatorname{diag}(\varepsilon_1,\ldots,\varepsilon_d)R,
                  \qquad \varepsilon\in\{0,1\}^d ,
\]
make up a cube with Euclidean edge length \(\lambda\).
Its opposite vertices differ by invertible matrices even in
characteristic two. Corollary~\ref{cor:exact-forced-flat} fills the
cube with center \(o\). In centered coordinates the two radii are
multiples of sign vectors of norm \(g/2\) differing in \(r\) signs.
This gives \eqref{eq:rank-rays}.

By Lemma~\ref{lem:euclidean-patch-diagonal} below, the diagonal
exponent for a finite set \(S\) in the solid cube equals
\(\sqrt{2\pi}\,\mathbb E\max_{x\in S}\langle Z,x\rangle\) for standard
Gaussian \(Z\). For three real numbers their range is half the sum
of their three pairwise absolute differences. By Gaussian symmetry
the expected maximum is half the expected range, and
\(\mathbb E|\langle Z,v\rangle|=\sqrt{2/\pi}\|v\|\).
This proves \eqref{eq:rank-perimeter} even for a degenerate triangle.
For the cube the Gaussian maximum is
\((\lambda/2)\sum_j |Z_j|\), so its diagonal exponent is \(d\lambda\).
It cannot exceed one. This is the cube bound of
\cite[Lemma~2, p.~1]{NonStrassen2026} applied to a full system of
matrix labels.

For a finite nonempty set \(S\), adjoining a point of a geodesic
between two of its members leaves \(\delta(S)\) unchanged. Indeed,
convexity of the price of the enlarged diagonal in its new index
bounds it above by \(\delta(S)\), since collocated copies can be
created or removed locally. Contraction of the new index gives the
lower bound. Apply this first to \(o\), then to the radial points.
Finally the star from \(o\) to \(G\) has price \(q^{d^2}g/2\),
so \eqref{eq:spectral-tree} proves the lower bound.
\end{proof}

The upper estimate uses all \(d\) bits of one cube. A three-site
test alone would give a weaker constraint. For instance, multiplication
by three distinct elements of \(\mathbb F_{q^d}\) gives three
\(d\)-by-\(d\) matrices with all differences invertible. Their three
binary wires form the two-by-two matrix multiplication tensor. Its
value \(2^{3g}\) is at most its asymptotic rank: take tensor powers,
bound each by a diagonal on \(G\) of size its rank, and take roots.
Corollary~\ref{cor:matrix-tight} in Chapter~V thus gives \(g\le3/4\).
For \(d=1\) over the binary field there is just one wire, so \(g=1\)
and the ray formulas still hold. Over \(\mathbb F_3\) the three
one-by-one matrices admit a Euclidean equilateral realization, with
no common midpoint.

\paragraph{Collinear triples.}
On a segment the price of \emph{every} three-tensor is fixed.
For a nonzero tensor \(T\) on three ordered sites write
\[
 \zeta^{(\rho,1-\rho,0)}(T)=
 \min_{\text{local bases}}\ \max_{P\text{ on }\operatorname{supp}T}
  2^{\rho\,{\rm H}(P_1)+(1-\rho){\rm H}(P_2)},
\]
where \(P\) ranges over probability distributions, \(P_i\) is the
\(i\)-th marginal and \({\rm H}\) denotes entropy in bits.
This is Strassen's upper support functional, in the notation of
Alman, Li and Pratt \cite[equation~(3), p.~3]{AlmanLiPratt2026v2Read}.

\begin{corollary}\label{cor:rank-edge-values}
Let \(z\) be between \(x,y\), and set \(a=d(x,z)\), \(b=d(z,y)\)
with \(a+b>0\). For nonzero \(T\) in the order \(x,y,z\),
\[
 H(T;x,y,z)=(a+b)\log_2\zeta^{(\rho,1-\rho,0)}(T),
 \qquad \rho=\frac{a}{a+b}.
\]
In particular, for every full-rank difference \(A-B\) the order
\(tA,sB,o\) gives \(a+b=(t+s)g/2\) and \(\rho=t/(t+s)\) whenever
\(t+s>0\). One extension works for all these pairs at once.
\end{corollary}
\begin{proof}
By \eqref{eq:spectral-tree} the triple diagonal has exponent
\(a+b\). Normalize by dividing prices by \(a+b\), keeping three
formal indices even at coincident sites. The first two sites now
have a wire of value \(h\) in every dimension \(h\). In the convention
\(\langle n,h,p\rangle=\sum_{i,j,\ell}x_{ij}y_{j\ell}z_{\ell i}\)
this wire is \(\langle1,h,1\rangle\).
Alman, Li and Pratt \cite[Corollary~8.10, p.~53]{AlmanLiPratt2026v2Read}
classify exactly these normalized points over an arbitrary field.
They are the displayed upper support functionals. On
\(\langle h,1,1\rangle\), the first-to-third wire, the value is
\(h^\rho\), determining \(\rho\). Equation~\eqref{eq:rank-rays}
puts \(o\) between the asserted sites.
\end{proof}

For the next result we allow \(0\le t<\infty\), identifying all
\((0,A)\). We call this set with the distance
\eqref{eq:rank-rays} the cone of matrix labels. It is a metric
space since every finite part scales into the unit range. Only the
rays themselves are included.

\begin{theorem}[A homogeneous choice of all tensor prices]
\label{thm:rank-homogeneous}
If the square root of rank is a price on \(G\), there is a spectral
point \(\psi_*\) of largest diameter \(g_*\) among normalized
realizations and a compatible system \(H_*\) on the entire cone,
at scale \(\lambda_*=g_*/\sqrt d\), such that
\begin{align}
 H_*(T;(A_i)_i)&=\log_2\psi_*(T),\\
 H_*(T;(ut_i A_i)_i)&=u H_*(T;(t_i A_i)_i)
           \qquad(u\ge0).
\end{align}
Here \(T\) is any nonzero tensor, with indices grouped at equal
sites. The second assertion includes unequal \(t_i\).
In particular, on one copy at radius \(t\) the multiplicative
value is exactly \(\psi_*(T)^t\).
\end{theorem}

\paragraph{Proof outline.}
Maximizing the normalized diameter forces the scale of each smaller
copy. Among maximizers choose a minimal evaluation to force every
tensor value on a copy. Finally take a derivative at the center.
It preserves the prescribed copy values and gives homogeneity even
when indices occupy different radii.

\begin{proof}
Inside the compact spectrum impose the closed conditions
\(d_\psi(A,B)=g\sqrt{\operatorname{rank}(A-B)/d}\), where \(g\) is
the distance of a fixed full-rank pair. The maximum \(g_*\) is
positive by hypothesis. In the compact maximizing set choose a
pointwise minimal \(\psi_*\). Indeed every chain has a lower bound,
since the closed conditions of lying below its elements have the
finite intersection property. Apply Zorn's lemma with reversed order.

Work in the complete spectral extension and write \(H\) for its
prices. For \(0<t\le1\), let \(H_t\) denote prices on the copy of
\(G\) at radius \(t\). Synchronized convexity gives
\(H_t(T)\le t\log_2\psi_*(T)\), since \(H_0(T)=0\) for \(T\ne0\).
For the diagonal exponent \(h_t=H_t(\Delta_G(2))\), this implies
\(tg_*\le h_t\le t\), using one diameter. Normalization of the
copy by \(h_t\) yields an ordinary point of diameter \(tg_*/h_t\).
Maximality forces \(h_t\ge t\). Thus \(h_t=t\) and
\(2^{H_t/t}\) is another maximizer, pointwise below \(\psi_*\).
Minimality gives equality.

For any finite list of sites put
\[
 H_*(T;(t_iA_i)_i)=
       \lim_{v\downarrow0}\frac{H(T;(vt_iA_i)_i)}v .
\]
This is a finite right derivative. The numerator is convex in \(v\)
near zero and vanishes at zero. The transport bound
\eqref{eq:spectral-transport} bounds its quotient.
All the rescaled distances are exactly \eqref{eq:rank-rays}.
On each finite set of positive diameter the diagonal scale stays
between its diameter and a fixed spanning-tree length. After
normalization all spectral identities therefore pass to the limit,
as in Lemma~\ref{lem:spectral-limits}. A singleton gives zero
prices. The limits commute with grouping and restriction. Substitution
of \(uv\) for \(v\) proves homogeneity for \(u>0\), and at zero all
indices coincide. The equality for copies shows that the derivative
has retained all base values.
\end{proof}

The conclusion concerns the existence of one system. An arbitrary
extension need not be used in the derivative construction, and
the wire distances alone have not been shown to determine general
mixed-radius values. There is nevertheless an explicit upper bound.
Let \(I\) index the tensor legs. For \(J\subseteq I\) set
\(h(J)=H_*(T;(x_i)_i)\), where \(x_i=A_i\) for \(i\in J\)
and \(x_i=o\) otherwise. Then
\[
 H_*(T;(t_iA_i)_i)\le
   \min_{\substack{\alpha_J\ge0\\\sum_{J\ni i}\alpha_J=t_i}}
               \sum_J\alpha_J h(J)
       \le \int_0^\infty h(\{i:t_i\ge v\})\,dv .
\]
Indeed, joint convexity on the rays survives the derivative.
Together with homogeneity this gives subadditivity in the vector
of radii. Apply it to \(\sum_J\alpha_J\mathbf1_J\); the minimum
exists after dropping the empty set. Slicing by a common threshold
gives the last feasible choice. Equivalently, on the unit interval
the threshold is a coupled choice in
Proposition~\ref{prop:spectral-joint-convexity}. In the diagonal
case with a fixed extra index at \(o\), the threshold minimizes the
displayed linear program. In fact \(h\) is then submodular by
Proposition~\ref{prop:common-label-copying-reconstructed}. Order the
radii decreasingly, write \(S_j\) for the first \(j\) indices, and
give index \(j\) the increment \(h(S_j)-h(S_{j-1})\). By diminishing
returns their sum on each \(J\) is at most \(h(J)\), whereas their
scalar product with the radii equals the integral by telescoping.
This proves optimality among those decompositions.

\section{Matrix contraction is equivalent to an obstruction on weighted flags}
\label{sec:rank-flags}

The matrix test and the filtration metric used in
Section~\ref{sec:filtration-insertion} can be compared in both
directions. The label spaces here are ordinary vector spaces.
We make no realization assumption about an abstract dimension
function on formal subspace expressions.

First there is a transfer without any change of dimension in one
direction. Write \(\operatorname{Gr}_d(E)\) for the \(d\)-planes in
\(E=\mathbb F_q^{2d}\), \(d\ge2\), and put
\[
 j(U,V)=d-\dim(U\cap V),\qquad
 B_i=\mathbb E_{j(U,V)=i} d_X(f(U),f(V))^2
\]
for a map \(f\) to a geodesic \(\mathrm{CAT}(0)\) space, with the
uniform average over ordered pairs. Fix a \(d\)-plane \(W\). The
set of its complements will be called its chart. Choosing one
complement \(P\), all the others are graphs of maps \(P\to W\).
On graphs \(j\) is the rank of the difference. This is the lifting
identity of Silva, Kschischang and K\"otter
\cite[Definition~3 and Proposition~4, p.~13]{SKK2008}, in half
their subspace distance.

\begin{proposition}[The Grassmannian test]\label{prop:grass-rigid}
We have \(B_d\le dB_1\), and on spectral targets even
\[
 B_d\le R_{\operatorname{Mat}_d(\mathbb F_q)}(k) B_1.
\]
At equality in the first inequality, every squared distance is
\(j(U,V) B_1\), and every complementary pair has the same midpoint.
If \(B_1=1\) and \(\delta=d-B_d\), then
\[
 \mathbb E_{j(U,V)=i}\big|d_X(f(U),f(V))^2-i\big|\le 2L+\delta
          \qquad(1\le i\le d),
\]
with \(L\) from \eqref{eq:rank-rigidity-modulus}.
\end{proposition}

\begin{proof}
Any two planes belong to a common chart by the common-complement
construction in Theorem~\ref{thm:all-rank-rigidity}. Uniformly
translating one chart by \(\operatorname{GL}(E)\) sends each pair
of separation \(i\) to the uniform law at separation \(i\), by
basis extension. Averaging the chart inequalities proves the two
comparisons, including the case of charts constant under \(f\).
It also gives \(B_{i+j}\le B_i+B_j\) for \(i+j\le d\). Thus
\(B_1=0\) implies constancy, and otherwise we normalize to \(B_1=1\).

Two charts, for \(W,W'\), contain a common pair of every separation
\(i\). Take a common complement \(P\) and write \(W'\) as the graph
of \(T:W\to P\) relative to \(P\oplus W\).
We seek a rank-\(i\) map \(J:P\to W\) with \(I-TJ\) invertible.
Then \(P,\operatorname{graph}J\) work. Choose bases putting \(T\)
in diagonal rank form. For \(i<d\), take a cyclic permutation on
\(d\) coordinates with all but \(i\) columns zeroed. Then \(TJ\)
is nilpotent. For \(i=d\) the same permutation works when \(T\)
is singular, since a row is missing from the cycle. If \(T\) is
invertible, let \(TJ\) be multiplication by an element of
\(\mathbb F_{q^d}\setminus\{0,1\}\).

For the error estimate use the product map
\(U\mapsto(f(\gamma U))_{\gamma\in\operatorname{GL}(E)}\) with
uniform quadratic mean. In any fixed chart its squared lengths
are \(B_i\). The one-square comparison in the proof of
Theorem~\ref{thm:all-rank-rigidity} says that for two fixed pairs
of separation \(i\) in that chart, their coordinate squared lengths
differ by at most \(L\) in \(L^1(\gamma)\). Indeed the comparison
used only the product distances at each rank and pointwise
quadrilateral inequalities. The common pair just constructed
therefore compares any two pairs at cost \(2L\). Average the second
over the whole Grassmannian at separation \(i\), obtaining \(B_i\)
in every coordinate. As \(i-\delta\le B_i\le i\), the estimate
follows. When \(\delta=0\), every chart is an exact realization.
Its common midpoint from Theorem~\ref{thm:all-rank-rigidity}
agrees with that of every other chart by their shared complementary
pair.
\end{proof}

\subsection{Finite flags and the size of the matrix test}

A real weighted flag on an \(n\)-dimensional space \(V\) over a field
\(K\) assigns real levels to a basis. Its intrinsic data are the
subspaces \(F_{\ge a}\) spanned by the vectors of level at least
\(a\), for each \(a\in\mathbb R\). Two bases give the same flag
if these subspaces agree. For two flags use a basis adapted to
both, with levels \(x_i,y_i\), and set
\begin{equation}\label{eq:ordinary-flag-metric}
 D(F,F')^2=\sum_{i=1}^n(x_i-y_i)^2.
\end{equation}
To find the basis, extend a basis of the sum of the two next
deeper intersections to a basis of each intersection, starting
from the deepest and reusing the vectors already chosen. The two
deeper bases agree on their common intersection by construction.
The number of new vectors is the difference of the four adjacent
intersection dimensions with signs \(+,-,-,+\). This proves both
existence and independence of the formula. It gives the ordinary
dimension case of Cornut's filtration metric
\cite[Sections~2.2--2.3]{Cornut2018Read}. Dividing \(D^2\) by
\(n\) gives the probability convention of
Proposition~\ref{prop:filtration-metric}. A fixed basis identifies
a Euclidean space of flags, called an apartment.
For indicators, with level one on \(U\) and zero on a complement,
the formula reads
\[
 D(1_U,1_{U'})^2=\dim U+\dim U'-2\dim(U\cap U').
\]

\begin{theorem}[Finite transfer to weighted flags]\label{thm:flag-test}
Fix \(q=2^a\), \(n,h\ge2\), and set
\begin{equation}\label{eq:flag-index-cost}
 e=\min\{2n-2,\ \lceil\log_q(2+(n-1)h^2)\rceil\},
 \qquad m=ane .
\end{equation}
If the square root of rank on binary \(m\)-by-\(m\) matrices
is a price over \(k\), so is every \(h\)-site table of
\eqref{eq:ordinary-flag-metric} on \(\mathbb F_q^n\).
The size \(m=2an(n-1)\) works simultaneously for the full flag
space, irrespective of the number and real levels of the flags.

In particular, for a fixed tensor field \(k\), the following
statements are equivalent.
\begin{enumerate}
\item There are no contracting parameters over \(k\).
\item For every \(d\ge2\), the metric \(\sqrt{j}\) on
\(\operatorname{Gr}_d(\mathbb F_2^{2d})\) is a price over \(k\).
\item For every field \(K\) of characteristic two and every
finite-dimensional \(K\)-space, the entire space of weighted flags
admits compatible spectral prices over \(k\) with distance \(D\).
These can be chosen homogeneous under simultaneous positive
dilation of all levels, on all tensors.
\end{enumerate}
Consequently a finite flag table over \(\mathbb F_q\) which is
not a price gives contracting parameters at the explicit size
\eqref{eq:flag-index-cost}.
\end{theorem}

\paragraph{Proof outline.}
Double a subspace by its annihilator. This replaces subspaces
of different dimensions by planes of a single dimension, without
changing the squared distances. A single chart then suffices for
all the planes. A Moore matrix provides such a chart over a small
extension independently of the size of the table. For a short list
we instead choose a complement successively. Filling the symmetric
sets of vertices in pairs of apartments recovers the flags.

\begin{proof}
Write \(V=\mathbb F_q^n\). In \(E=V\oplus V^\vee\) put
\[
 P_U=U\oplus U^\circ,\qquad
 U^\circ=\{\ell\in V^\vee:\ell(U)=0\}.
\]
Each \(P_U\) has dimension \(n\). Since the intersection is
\((U\cap U')\oplus(U+U')^\circ\), we have exactly
\begin{equation}\label{eq:flag-rank-doubling}
       n-\dim(P_U\cap P_{U'})=D(1_U,1_{U'})^2 .
\end{equation}
In particular the right side is a separation of planes with
no dependence on a chosen basis. We need these planes in one
chart after scalar extension to \(L=\mathbb F_{q^e}\).

\smallskip\noindent\textit{One chart for all subspaces.}
Take \(e=2n-2\). Choose \(b,c\) with
\(X^2+bX+c\) irreducible over \(\mathbb F_q\), for instance from
an element of degree two. Inside \(E\) consider the plane
\[
 Z=\{((u,v,0,\ldots,0),(u+bv,cv,0,\ldots,0)):u,v\in\mathbb F_q\}.
\]
For a nonzero vector \((x,\ell)\) in \(Z\), one has
\(\ell(x)=u^2+buv+cv^2\ne0\). On every \(P_U\) the same pairing
vanishes. Thus an \(\mathbb F_q\)-linear map
\(\alpha:E\to L\) with kernel \(Z\) is injective on each \(P_U\).
The kernel here is taken \emph{before} extending scalars.

Map a rational basis of \(E\) to the columns
\[
      x\longmapsto(\alpha(x),\alpha(x)^q,\ldots,
                           \alpha(x)^{q^{n-1}})^{\mathsf T}
\]
and extend \(L\)-linearly to \(E_L\). On rational vectors this
agrees with the displayed formula by additivity of Frobenius.
The map restricts to an isomorphism \((P_U)_L\to L^n\) for every
\(U\). Indeed, a nonzero linear relation among the rows on a
rational basis of \(P_U\) would give a nonzero polynomial
\(\sum_{j=0}^{n-1}a_j X^{q^j}\) vanishing on the entire
\(q^n\)-element image \(\alpha(P_U)\), impossible by degree.
This is the Moore determinant test
\cite[p.~1]{BZ2020}. The kernel of the extended map is therefore
a common complement. The two-dimensional kernel \(Z\) in the
first step saves two extension degrees compared with using an
injection on \(E\).

\smallskip\noindent\textit{A short list.}
Suppose only \(s\) planes are required. When \(|L|\ge s\),
construct their common complement one vector at a time. If its
current span is \(C\) of dimension less than \(n\), disjoint from
each plane, avoid the union of the \(s\) proper subspaces
\(C+(P_U)_L\). They do not cover \(E_L\): they each have at most
\(|L|^{2n-1}\) elements and share zero. The new span is again
disjoint from all the planes.

\smallskip\noindent\textit{From the chart to prices.}
In either construction represent the planes as graphs in this
chart. Intersection dimensions are unchanged by extension of
scalars. Now represent an \(n\)-by-\(n\) graph matrix over \(L\)
as a binary matrix of size \(ane\), by taking an
\(\mathbb F_2\)-basis of \(L\). The binary rank of every difference
is \(ae\) times the rank over \(L\), by counting dimensions of
images. Pull back the hypothesized prices and divide them by
\(\sqrt{ae}\). By \eqref{eq:flag-rank-doubling} the indicators
have exactly the required distances in the resulting geodesic
spectral extension.

\smallskip\noindent\textit{From indicators to flags.}
For each of \(h\) flags take all of its proper nonzero steps, at
most \(n-1\) of them, together with \(0,V\). For each unordered
pair of flags choose a common adapted basis. Add the coordinate
complements of the steps of both flags in that basis. At most
\[
             2+h(n-1)+2\binom h2(n-1)=2+(n-1)h^2
\]
subspaces are needed. This justifies the short-list choice in
\eqref{eq:flag-index-cost}. After a common translation and positive
rescaling we may put all levels in \([0,1]\). Each flag is the
convex combination of its threshold indicators given by
\(\int_0^1 1_{F_{\ge t}}\,dt\) in any adapted basis. This integral
is a finite sum.

For any pair, its steps and the selected complements are centrally
symmetric about the half-constant vector. Distances of their
images agree with the Euclidean ones in the common basis.
Corollary~\ref{cor:exact-forced-flat} fills their convex hull
isometrically. In particular we may perform the successive
geodesic interpolations for each flag using its own ordered list
of steps and coefficients. This prescription is independent of
its partner. The flat just obtained computes the distance for
each pair as \eqref{eq:ordinary-flag-metric}. Undo the common
scaling. This proves the claimed finite transfer. With all
subspaces available, Proposition~\ref{prop:cover-price-realization}
turns the finite realizations into compatible prices on the full
space.

\smallskip\noindent\textit{Equivalence.}
By Corollary~\ref{cor:rank-contracting}, (1) gives the hypothesis
at every size. The finite-field case of (3) follows. For an
arbitrary \(K\) of characteristic two consider any finite list of
flags. Record bases of all the steps, the containing ambient basis,
and one nonzero maximal minor for each nonzero matrix of columns
of one step or two steps side by side. In the finitely generated
\(\mathbb F_2\)-subalgebra of \(K\) generated by the entries and
inverses of those minors, take a maximal-ideal quotient. This is
a finite field by the weak Nullstellensatz
\cite[Tag~00FV]{Stacks00FV00FY}. The selected minors stay nonzero and
larger minors remain zero, so inclusions, dimensions and all
pairwise intersection dimensions persist. The flag levels do not
change. The finite table is therefore realized over a finite
label field. Again use Proposition~\ref{prop:cover-price-realization}.
In dimension one all tables lie on a Euclidean line, already
obtained by restricting a two-dimensional flag space.

For homogeneity take the derivative of prices at the zero flag as
in Theorem~\ref{thm:rank-homogeneous}. Positive scaling of levels
is an exact homothety by \eqref{eq:ordinary-flag-metric} and moves
each flag along a geodesic from zero. The derivative therefore
gives compatible homogeneous prices on the same space. Restricting
(3) to indicators of \(d\)-planes and dividing by \(\sqrt2\)
gives (2). Restrict (2) to a chart to get square-root rank on
every binary square, which implies (1). The finite contrapositive
uses the maximum in Corollary~\ref{cor:rank-contracting}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \node (z) at (1,0) {\(0\)};
 \node (a) at (-.35,1.3) {\(\langle e_1\rangle\)};
 \node (b) at (1,1.3) {\(\langle e_2\rangle\)};
 \node (c) at (2.65,1.3) {\(\langle e_1+e_2\rangle\)};
 \node (p) at (1,2.6) {\(V\)};
 \foreach \i in {a,b,c}{\draw (z)--(\i)--(p);}
 \node at (1,-.44) {\(\mathbb F_2^2\)};
 \begin{scope}[shift={(4.2,0)}]
  \draw[fill=blue!5] (0,0) rectangle (2.5,2.5);
  \draw[thin,dashed] (0,0)--(2.5,2.5);
  \draw[thin,dashed] (2.5,0)--(0,2.5);
  \foreach \x/\y in {0/0,0/2.5,2.5/0,2.5/2.5} \fill (\x,\y) circle(1.7pt);
  \node[below] at (0,0){\(0\)};
  \node[below] at (2.5,0){\(1_U\)};
  \node[above] at (0,2.5){\(1_{U'}\)};
  \node[above] at (2.5,2.5){\(1_V\)};
  \draw[very thick,blue!70!black] (.625,1.875)--(1.875,.625);
  \fill[blue!70!black] (.625,1.875) circle(2pt) (1.875,.625) circle(2pt);
  \node[below] at (1.25,-.26){\(U\ne U'\)};
 \end{scope}
 \node at (8.5,2.55) {\(U\oplus U^\circ\)};
 \draw[->] (8.5,2.22)--(8.5,1.8);
 \node at (8.5,1.45) {\(\operatorname{graph} A_U\)};
 \node at (8.5,1) {\(A_U\in\operatorname{Mat}_2(\mathbb F_4)\)};
 \draw[->] (8.5,.74)--(8.5,.35);
 \node at (8.5,0) {\(\operatorname{Mat}_4(\mathbb F_2)\)};
\end{tikzpicture}
\caption{The construction of Theorem~\ref{thm:flag-test} for
\(n=2,\ q=2\). The left diagram shows inclusions. Any two distinct
lines give the unit square in the middle, with a common diagonal
from \(0\) to \(1_V\). The blue endpoints have weights
\((1/4,3/4)\) and \((3/4,1/4)\), so their distance is \(1/\sqrt2\).
The right diagram sends all five subspaces to one binary
matrix space. Its ranks must be divided by two to recover squared lengths.}
\label{fig:flag-prices}
\end{figure}

\begin{corollary}[A scale bound from spare coordinates]
\label{cor:flag-spare}
Suppose no contracting parameters exist over \(k\). For \(q=2^a\)
and \(N=q^{d^2}\), the maximal normalized diameter in
Theorem~\ref{thm:rank-homogeneous} satisfies
\[
 \frac{2}{\sqrt{2\pi}\,N\phi(\Phi^{-1}(1-1/N))}
                 \le g_*\le\frac1{\sqrt d}.
\]
Here \(\phi,\Phi\) are the standard Gaussian density and distribution
function. The lower bound is of order \(1/(d\sqrt{\ln q})\).
\end{corollary}
\begin{proof}
On the \(2d\)-dimensional direct sum of the domain and codomain,
give the graph of \(A\) weight \(1/(2\sqrt2)\) and a complement
weight \(-1/(2\sqrt2)\). The resulting flag is independent of the
complement. Its norm is \(\sqrt d/2\) and its squared distance to
the flag for \(B\) is \(\operatorname{rank}(A-B)\).
Give \(j\) extra independent coordinate lines arbitrary levels.
Common adapted bases show that this adds a quadratic product with
\(\mathbb R^j\). Every finite subset of the product of the flag
space with \(\ell_2\) lies isometrically in such a product by
taking the finite span of its Hilbert coordinates.
Theorem~\ref{thm:flag-test} and
Proposition~\ref{prop:cover-price-realization} provide one
compatible system. The zero flag is the center of the ball
containing the graph flags. Apply Lemma~\ref{lem:ball-diagonal-rate}
to these \(N\) flags and divide prices by their diagonal exponent
to get a normalized point. Its diameter is at least the displayed
lower bound and at most \(g_*\). The upper estimate is
\eqref{eq:rank-normalizations}. The order assertion follows, for
\(t=\Phi^{-1}(1-1/N)>0\), by integration by parts:
\[
 \frac{t}{1+t^2}\phi(t)\le 1-\Phi(t)\le\frac{\phi(t)}{t}.
\]
In particular \(t\sim\sqrt{2\ln N}\) as \(N\to\infty\).
\end{proof}

A natural approach to Theorem~\ref{thm:flag-test} would seek
incompatible diagonal prices on intersecting apartments.
Theorem~\ref{thm:flag-width} below shows why the Gaussian
mean-width law, convexity and submodularity together cannot
yield that contradiction. Its construction also tests which
properties of the exterior powers used later come from linear
algebra alone.

\section{Finite rerouting identities with an outcome-wise load bound}
\label{sec:finite-rerouting-laws}

The finite laws of \cite[Theorem~G.2]{Anthropic2026} turn the
Poincar\'e inequality into exact local tensor identities. Their
cost is a bound on the vector of lengths in each outcome, including
the bits that identify that outcome. Two different outcomes may put
their longest strings on different edges. Taking the longest string
on each edge before estimating the norm could therefore lose the
bound needed for iteration. We keep the lengths together and fix
a single coefficient ring for all subsequent programs.

Fix contracting parameters for the prices over \(k\), and let
\(u,C_0\) be given by Theorem~\ref{thm:unitriangular-poincare}.
Choose a multiple \(h\) of \(u\) with \(h\ge2u\). Write
\(b=|U_h|\), let \(P\) be the set of unordered distinct pairs
of elements of \(U_h\), and let \(E\) be the undirected Cayley
edges for the adjacent generators. Then
\[
 m=|P|=\frac{b(b-1)}2,\qquad
 |E|=\frac{b(h-1)}2.
\]
Indeed, each pair \((j,a)\) gives the edge \(\{a,x_ja\}\).
Each edge has exactly two such descriptions, obtained by changing
its initial endpoint. The generators are distinct involutions,
so two different generator labels cannot describe the same edge.

Choose an integer \(C\ge2C_0+1\). The Poincar\'e bound gives,
for every price \(w\),
\begin{equation}\label{eq:rerouting-price-energy}
 \frac1m\sum_{e\in P}w(e)^2
 \le C\frac2b\sum_{e\in E}w(e)^2.
\end{equation}
To check the factors, symmetry and the zero diagonal give
\(\sum_{a,b}w(a,b)^2=2\sum_{e\in P}w(e)^2\).
Thus the left side in \eqref{eq:rerouting-price-energy} is
\(b/(b-1)\) times the ordered-pair mean, with
\(b/(b-1)\le2\). Also
\(\sum_j\mathbb E_aw(a,x_ja)^2=(2/b)\sum_{e\in E}w(e)^2\).
These are exact counting maps between the two formulas.

For real loads on pairs and edges define
\[
 \|n\|=\left(m\sum_{e\in P}n_e^2\right)^{1/2},\qquad
 \|v\|_*=
 \left(\frac b2\sum_{e\in E}v_e^2\right)^{1/2}.
\]
Their dual norms are respectively
\((m^{-1}\sum w_e^2)^{1/2}\) and
\(((2/b)\sum w_e^2)^{1/2}\), as follows directly from
Cauchy--Schwarz, with equality at a scalar multiple of the
coordinate vector \(w\). Put
\[
 d_*:=\|\mathbf1_E\|_*=\frac b2\sqrt{h-1}.
\]

\begin{definition}[A finite local law]\label{def:rerouting-law}
A law has finitely many slots joining distinct nodes, an integer
\(\lambda\ge1\), a finite nonempty outcome set \(I\) with
an injective code \(\operatorname{lab}:I\to\{0,1\}^{\lambda}\),
and for each outcome \(i\) a nonnegative integer edge load
\(\beta_i\). At node \(g\), it has a coefficient table
\(T_{i,g}\) depending on the bits at its slot ends and at the
ends of its incident edge channels. If \(\sigma_e\) counts
the slots on pair \(e\), the tables satisfy the finite identity
\begin{equation}\label{eq:rerouting-law-identity}
 \prod_{e=\{g,g'\}\in P}
       [x_{g,e}=x_{g',e}]
 =\sum_{i\in I}\ 
   \sum_{y\in\prod_{e\in E}\{0,1\}^{\beta_i(e)}}\;
          \prod_{g\in U_h}T_{i,g}(x_g,y_g).
\end{equation}
Here \(x_{g,e}\) is the string of the \(\sigma_e\) slot
bits at that end. Its channel load in outcome \(i\), including
the outcome code, is
\(\lambda\mathbf1_E+\beta_i\).
\end{definition}

\begin{theorem}[Uniform finite laws]
\label{thm:finite-rerouting-laws}
There are a positive integer \(a_1\), a finite family of laws
on the stated node and edge sets, and a finitely generated
subring \(A\subseteq k\), with all table entries in \(A\),
having the following properties. For every nonnegative integer
pair load \(n\) and integer \(t\ge0\) with
\(\|n\|\le a_1t\), some law has slot load \(\widehat\sigma\)
satisfying \(n_e\le t\widehat\sigma_e\) at every pair.
Every outcome of every law satisfies
\begin{equation}\label{eq:rerouting-selected-norm}
 \|\lambda\mathbf1_E+\beta_i\|_*
 \le\sqrt{4C}\,a_1.
\end{equation}
All identities remain valid over every commutative \(A\)-algebra.
\end{theorem}
\begin{proof}
Use the rounding construction of
\cite[Theorem~G.2, pp.~42--43]{Anthropic2026}. We specify a
common block size, including slack for the code on every edge.
Choose an integer \(a\ge m+3\lceil d_*\rceil+1\). Round up
the nonnegative pair ball of radius \(a\) coordinatewise to a
finite set \(\mathcal S\) of loads \(\sigma\) of norm at most \(a+m\).
Likewise round up the nonnegative edge ball of radius
\(\sqrt C(a+m)\) in the starred norm to a finite set
\(\mathcal B\). Every member has norm at most
\(\sqrt C(a+m)+d_*\).

For each price \(w\), duality of the two norms and
\eqref{eq:rerouting-price-energy} give
\[
 \langle\sigma,w\rangle\le\sqrt C(a+m)
    \left(\tfrac2b\sum_{e\in E}w(e)^2\right)^{1/2}
 \le\max_{\beta\in\mathcal B}\langle\beta,w\rangle .
\]
Indeed the maximizing direction of the continuous edge ball
is nonnegative and rounding up cannot lower the pairing.
For a load \(n\), let \(W_n\) have a wire of dimension \(2^{n_e}\)
on each pair. A cover valuation \(\varphi\) takes value
\(2^{\langle n,d_\varphi\rangle}\) on \(W_n\). Thus
Theorem~\ref{thm:finite-cover-duality} with \(\varepsilon=1/4\)
gives, for one sufficiently large \(q\ge2\) common to all the
finitely many \(\sigma\),
\begin{equation}\label{eq:rerouting-actual-cover}
 W_{q\sigma}
 =\sum_{i\in I}\left(\bigotimes_g L_{i,g}\right)W_{\beta_i},
 \quad |I|\le2^{q/4},\quad
 \beta_i=\sum_{r=1}^q\beta_{i,r},\quad\beta_{i,r}\in\mathcal B.
\end{equation}
Tensoring wires concatenates their bit strings.
Taking entries gives \eqref{eq:rerouting-law-identity} with
\(T_{i,g}(x_g,y_g)=L_{i,g}[x_g,y_g]\) and
\(\widehat\sigma=q\sigma\). The left hand side is nonzero.
Choose \(\lambda=\max(1,\lceil\log_2 |I|\rceil)\). For
each outcome the starred norm of the coded load is at most
\[
 q\bigl(\sqrt C(a+m)+d_*\bigr)+(q/4+2)d_*
      \le 2\sqrt C\,aq
\]
by the choice of \(a\). This gives \(a_1=aq\).

Here is the precise channel interpretation when the payload
lengths differ between outcomes. On an edge \(e\), the finite
alphabet is the disjoint union
\begin{equation}\label{eq:rerouting-channel-alphabet}
 \coprod_{i\in I}
     \{\operatorname{lab}(i)\}\times\{0,1\}^{\beta_i(e)}.
\end{equation}
A node accepts its incident channel labels only when all their
prefixes give the same valid \(i\), and every payload has the
length \(\beta_i(e)\) prescribed for that outcome. Its table
then evaluates \(T_{i,g}\). Because the Cayley graph is
connected, a channel assignment surviving all checks has one
common index \(i\) everywhere. Conversely, for a given \(i\)
and a label assignment in its inner sum, prefixing each edge by
\(\operatorname{lab}(i)\) gives exactly one surviving channel
assignment. Forgetting the prefixes is the inverse map. Thus
\eqref{eq:rerouting-channel-alphabet} realizes the sum in
\eqref{eq:rerouting-law-identity} with multiplicity one.
Its actual lengths on the branch with index \(i\) are exactly
\(\lambda+\beta_i(e)\), so the bound already proved is the
norm bound for that selected branch. The construction never
replaces these vectors by a coordinatewise maximum across
different indices.

To verify domination of an arbitrary load, first let \(t>0\)
and put \(x=n/(a_1t)\). Its norm is at most one, so
\(\sigma=\lceil ax\rceil\in\mathcal S\). Coordinatewise,
\[
 n=a_1t x=aqt x\le tq\sigma.
\]
This law has slot load \(\widehat\sigma=q\sigma\), as
required. If \(t=0\), the norm bound forces \(n=0\), and
any member of the nonempty family works.

The finitely many entries of the \(L_{i,g}\) generate \(A\)
as a ring. The finite identities hold there by inclusion in \(k\)
and pass to every \(A\)-algebra by the structure map.
\end{proof}

\section{Tree decomposition of finite tensor networks}
\label{sec:tree-network-decomposition}

The decomposition of \cite[Theorem~H.2, pp.~45--48]{Anthropic2026}
replaces a bounded-load tensor network by a finite sum of tree
networks with a controlled set of extra packets. The distinction
between a bound on the final tree and a bound on the local work
matters here. A packet that disappears in the construction can leave
an argument in a node tensor. We first control the packets that
survive. Section~\ref{sec:tree-plan-copies} then counts the
arguments needed to evaluate those tensors.

The initial spreading uses Valiant and Brebner's intermediate-vertex routing method \cite[Section~4, pp.~266--267]{ValiantBrebner1981Read}. Here is the precise relation. For a demand \(d_{\alpha\beta}\), index a two-part route by \((\alpha,g,\beta)\), and let \(P_{e,\alpha g\beta}\) count its uses of edge \(e\). Uniform choice of \(g\) gives mean edge load \(\sum_{\alpha,\beta,g}(d_{\alpha\beta}/M_0)P_{e,\alpha g\beta}\). We distribute the packets into integer batches \(q_{\alpha g\beta}\) instead. They satisfy
\[
 q_{\alpha g\beta}=d_{\alpha\beta}/M_0+\epsilon_{\alpha g\beta},
 \qquad |\epsilon_{\alpha g\beta}|<1,
 \qquad \sum_g\epsilon_{\alpha g\beta}=0.
\]
Applying the same linear edge-load map gives the mean load plus \(\sum_{\alpha,\beta,g}\epsilon_{\alpha g\beta}P_{e,\alpha g\beta}\). The group-word paths and their deterministic load bound are specified below. The later stages use the finite tensor identities of Theorem~\ref{thm:finite-rerouting-laws}.

The constant \(C\) in Theorem~\ref{thm:finite-rerouting-laws}
is independent of the multiple \(h\) of \(u\). Put
\(C_1=4C\), and choose this multiple with
\[
 h\ge3,\qquad 1+8C_1\le h/4.
\]
Fix its laws, coefficient ring \(A\), scale \(a_1\), and
the group tower of Proposition~\ref{prop:group-tower}.
Write \(b=|U_h|\ge8\) and \(\gamma=1/\log_2b\).

A packet is a string of \(\ell\ge1\) bits. A network has
finitely many nodes, a number of packets on each unordered pair
of distinct nodes, and at each node a tensor in the bits at its
packet ends. Its value is the sum of the product of the node
tensors over one shared string for each packet. The coefficients
may lie in any commutative \(A\)-algebra.

\begin{theorem}[Tree-network decomposition]
\label{thm:tree-network-decomposition}
There is a constant \(d\) with the following property. For
\(M\ge2\), \(N\ge1\), and a network on at most \(M\)
nodes with at most \(N\) incident packets at each node, put
\(\Lambda=(\lfloor\log_2M\rfloor+1)^d\). The network value
is a finite sum of values of networks whose nodes form rooted
trees with the following properties.

The original nodes are at stage zero; parents lie at the next
stage. The depth is at most \(\Lambda\), a node other than
the root has at most \(b\) children, and the root has at most
\(d\) children. At most \(M^d\) possible named dead packets
may join arbitrary pairs of nodes. Every other packet joins a
node to its parent. There are computable numbers \(u_p\ge0\),
with \(u_{\mathrm{root}}=0\), bounding these parent packets,
such that
\begin{align}
 u_p+\sum_{q:\operatorname{par}(q)=p}u_q
 &\le\Lambda M^{1-\gamma}(N+M^2),
 \label{eq:tree-local-load}\\
 \sum_pu_p&\le\Lambda M(N+M^2).
 \label{eq:tree-total-load}
\end{align}
If \(D_p\) counts possible dead incidences at \(p\), the
number of all packet records and local cells ever held there,
including consumed packets and padded zero slots, is at most
\[
 d\left(u_p+\sum_{q:\operatorname{par}(q)=p}u_q+D_p\right)
       +\Lambda N\,[p\text{ is original}].
\]
The node tensor is its original tensor, or \(1\), multiplied
by the local relay and law factors and summed over its consumed
local cells. At stage zero only equality tests are added. At
each other node, the number of law layers is bounded by the
number of packet bits counted there, up to a fixed factor.

The sum is indexed by finite sequences of good outcomes. From
the initial packet counts and proposed outcomes, a fixed finite
integer program computes parents, moves, incidence records,
goodness tests, and all \(u_p\). Its number of instructions
and its integer range are at most \((MN)^d\); its instructions
are inputs, constants and binary operations specified by finite
tables. The total numbers of nodes, moves and packet names have
the same bound. Invalid bounded inputs have a defined rejecting
output before any unbounded allocation.
\end{theorem}
\paragraph{Proof outline.}
Two finite tensor identities drive the construction: a relay inserts
an equality constraint, and a coset law replaces a bounded collection
of packets by a sum of new local factors. We first spread the initial
packets along two-part group-word routes. We then apply the coset laws
and pass up the group tower, controlling the incident load by one
recurrence. The last part records every local argument introduced
during these operations, so the final bounds control the local
evaluators as well as the packets that remain in the tree.

\begin{proof}
\par\medskip\noindent\textbf{The two value-preserving operations.}\quad 
A relay replaces a packet \(xy\) by packets \(xw,wy\), with
the equality indicator at \(w\), where the three nodes are
distinct. The old endpoint arguments are renamed to the new
ones. The map from an old packet value \(t\) to the pair
\((t,t)\) is a bijection onto the assignments surviving this
indicator, proving equality of values. Relay histories carry
only argument aliases, as specified in
Proposition~\ref{prop:tree-plan-operations}.

For a law move on a coset of \(U_h\), assign its old packets
to \(t\) copies of the law's slots and fill unused slots by
zero strings. Apply the finite law identity at each of the
\(t\ell\) bit layers. Old packet ends become independent
local cells in the new node factors; the law identity supplies
the equality formerly supplied by the packet. For each channel,
concatenate at each layer its valid outcome code and its payload.
For each channel let \(w\) be the resulting concatenation in the
fixed order of copies and bit positions. Packetize it as \(w1\), followed by enough
zeros to end at a packet boundary. This uses exactly
\(\lfloor|w|/\ell\rfloor+1\) packets. The inverse locates
the last one, requires it to lie in the last packet, deletes it
and the subsequent zeros, and recovers \(w\). An all-zero
purported encoding, or one with at least \(\ell\) padding
zeros, is rejected.

With \(L_e\) the unpadded channel length, let
\(o_e=\lfloor L_e/\ell\rfloor\), and call the last of the
\(o_e+1\) packets dead. It is never moved again. Every actual
outcome satisfies
\begin{equation}\label{eq:tree-good-outcome}
 \|o\|_*\le\sqrt{C_1}a_1t,
 \qquad o_e\ge t\quad(e\in E).
\end{equation}
Indeed, its \(t\ell\) layers each have load vector of norm
at most \(\sqrt{C_1}a_1\). Coordinatewise,
\(o\le\ell^{-1}(L_e)_e\); monotonicity of the positive
Euclidean norm and its triangle inequality prove the first
bound. Each layer has at least one code bit on every channel,
so \(L_e\ge t\ell\), proving the second. These inequalities
define good outcomes. For fixed \(t\), they allow only finitely
many integer vectors. A proposed vector fixes the number of packets on each edge. At
each end, delete the padding as above, read a \(\lambda\)-bit code
and then the prescribed number of payload bits per layer, and require
exact exhaustion after \(t\ell\) layers. Use a zero factor for any
failure or disagreement between incident codes. When \(t=0\),
each edge has just the packet \(10^{\ell-1}\), so even an empty
law move has only one admissible channel assignment.
The code-and-payload parsing in
\eqref{eq:rerouting-channel-alphabet} has one valid global
outcome per layer. Its unique packetization determines exactly
one outcome vector \(o\). Grouping the finite law sum by that
vector proves that the law move preserves the value when summed
over its good outcomes, including the case \(t=0\).

\paragraph{The routing and its quantitative input.}
We use the routing and the load estimates of
\cite[Theorem~H.2(a)--(c), pp.~45--48]{Anthropic2026}, with
the following conventions for recording a route.
Take the least group in the tower of cardinality \(M_0\ge M\)
and pad by isolated unit tensors. Then \(M_0=O(M)\).
Spread the batches above using the words for \(g\alpha^{-1}\)
and \(\beta g^{-1}\), stopping at the first arrival at \(\beta\).
For maximum word length \(L=O((1+\log M_0)^3)\), the initial
load per edge is at most \(4L(N+M_0^2)\). Indeed the batches
from \(\alpha\) through \(g\) total at most \(N/M_0+M_0\).
At a fixed letter of a fixed word, translating the starting
vertex uses an undirected edge at most twice. Sum over the
\(M_0\) words and use the same estimate for arrivals.

At stage \(j\) write \(n_e\) for live loads and put
\[
 N_{j,i}^2=\frac{|V_j|}{2}\sum_{e\text{ of type }i}n_e^2,\qquad
 Q_j^2=\sum_i N_{j,i}^2 .
\]
Choose the first type \(i\) of minimum load. Above each
type-\(i\) coset \(\omega\) of \(V_{j+1}\), match the
\(b\) source cosets \(\chi\) to the \(b\) points of
\(\omega\) in fixed orders. The point \(\widehat\chi\)
is parent of every \(c\in\chi\). Route all other types
through their common parent. A type-\(i\) edge \(cc'\)
uses the path
\[
 c,\widehat\chi,\pi c,\pi c',\widehat{\chi'},c'
\]
with trivial steps deleted. On each \(\omega\) use the
first law covering the outer segments at the least possible
\(t\). This includes \(t=0\).
The middle segment has \(b\) preimages per edge. An ordered
outer pair \((\widehat\chi,\pi c)\) determines \(c\) uniquely.
Forgetting the ordering costs at most a factor two in squared
load, and there are two ends of the old edge.

Here is the norm calculation for these multiplicities
\cite[p.~47]{Anthropic2026}. Put \(v=|V_{j+1}|\), and let
\(z_\omega\) count the outer segments by pair in \(\omega\).
Then \(\sum_\omega\|z_\omega\|^2\le
4m\sum_{e\text{ of type }i} n_e^2\), and the least number of
copies satisfies \(a_1t_\omega\le\|z_\omega\|+a_1\).
By \eqref{eq:tree-good-outcome} the contribution of the channels
to \(Q_{j+1}\) is at most
\[
 \sqrt{C_1v/b}\left(\sqrt{\sum_\omega\|z_\omega\|^2}
                   +a_1\sqrt{v/b}\right)
 \le 2\sqrt{C_1}\,N_{j,i}+\sqrt{C_1}\,a_1v/b .
\]
The middle segments contribute at most \(N_{j,i}\) by
Cauchy--Schwarz on the \(b\) preimages, and use only type \(i\),
which no channel uses. Add the two contributions in quadrature,
using the triangle inequality for the additive term. Since
\(N_{j,i}\le Q_j/\sqrt h\) and \(\sum_{j\ge1}(2/b)^j\le1\),
this gives
\begin{equation}\label{eq:tree-decay}
 \begin{split}
 Q_{j+1}&\le\sqrt{1+4C_1}\,N_{j,i}+C_2|V_{j+1}|
          \le Q_j/2+C_2|V_{j+1}|,\\
 Q_j&\le 2^{-j}(Q_0+C_2M_0),\qquad C_2=\sqrt{C_1}a_1/b .
 \end{split}
\end{equation}
Here \(Q_0=O(M_0 L(N+M_0^2))\). At the final level use a new
common root. Every incidence just before routing level \(j\)
produces exactly one parent packet. Its node count \(u_p\)
is at most \(\sqrt{2h/|V_j|}\,Q_j\), and the sum on the level
is at most \(2\sqrt h Q_j\) by Cauchy--Schwarz. Since
\(|V_j|=M_0b^{-j}\) and \(2^{-J}=O(M_0^{-\gamma})\)
at the last level, these are \eqref{eq:tree-local-load}
and \eqref{eq:tree-total-load} after absorbing fixed factors
and logarithms into \(\Lambda\). The number of possible dead
names is \(O(M_0)\), as each coset has a bounded number of
channels and the level sizes decrease geometrically.

\par\medskip\noindent\textbf{Exact records and local storage.}\quad 
Proposition~\ref{prop:tree-plan-operations} gives the finite
integer algorithm for these exact moves, including its
invalid-input extension, argument aliases for relays and the
independent local cells consumed by laws. Its count applies
here because \eqref{eq:tree-good-outcome} has now been derived
from the actual laws, and the polynomial live-load bound follows
from \eqref{eq:tree-decay}. Its local charge is
\[
 E_p\le C'\left(u_p+\sum_{q:\operatorname{par}(q)=p}u_q+D_p\right)
       +C'(L+1)N\,[p\text{ is original}].
\]
The initial term counts the successive relay aliases at an
original endpoint. At later levels every route has at most
five segments, and slot padding is charged through
\(t\le o_e\) to a live channel incident to that role.
Thus each local record is charged a bounded number of times
to the indicated incidences. Multiplying the slot-layer charge
by \(\ell\) gives the law-layer assertion. The same algorithm
computes the incidence sums defining \(u_p\), so all stated
operations and counts follow with one fixed enlargement of
the exponent \(d\).

Finally, every relay is an exact index bijection, and every law
move is the finite identity grouped by its uniquely determined
outcome. Iterating and distributing these finite sums proves
the asserted value equality for the completed tree networks.
\end{proof}

\section{Computing the tree plan and counting its local copies}
\label{sec:tree-plan-copies}

We give a direct proof of the program and local count in
\cite[Theorem~H.2(d),(e), pp.~45--48]{Anthropic2026}. The note on
p.~46 refers to the Lean development for the exact operations
and bounds. We use the single-packet relay on p.~45. In the
formal construction, a batch of relays is itself a law move,
with copies and terminal packets \cite[Appendix~Q,
pp.~68--69]{Anthropic2026}. Here a relay changes an argument
name. Only a law leaves new local summation variables at the
old ends. This distinction will also determine how the evaluator
in Section~\ref{sec:one-cut-program} reads its inputs.

Use the tower of Proposition~\ref{prop:group-tower}. After adding isolated
nodes, let \(M=|V_0|\), so \(|V_j|=M/b^j\); the final level has
bounded size. The allowed group sizes have bounded successive ratios,
so this changes the original node bound by a fixed factor. The fixed
word bound is \(L_0=O((\log M)^3)\). A live packet is one that is
still routed. The last packet of a law channel is declared dead and is
never routed again. Write \(D_p\) for the number of possible named
dead packets incident to a node \(p\), whether they are present or
not. All constants in this section depend only on the fixed tower
parameters and laws.

\begin{proposition}[The exact finite operations of the tree plan]
\label{prop:tree-plan-operations}
The integer algorithm below is total on its bounded input encoding
and has a number of binary-table instructions and register range
at most \((MN)^C\), for a constant fixed by the finite move
tables. Every valid encoded move sequence produces exactly its
current packets, relay argument aliases, law-consumed local cells,
node roles and incidence counts. Invalid encoded choices receive
the absorbing invalid flag before an unbounded allocation.

For these valid records, the number \(E_p\) of local cells,
relay accounting records, zero-slot copies and role/relay count
records satisfies
\[
 E_p\le C\left(u_p+
       \sum_{q:\operatorname{par}(q)=p}u_q+D_p\right)
       +C(L_0+1)N\,\mathbf1_{\{p\text{ is given}\}}.
\]
The number of law layers at a role is at most its incident live
channel bits, up to a fixed factor. The laws in Theorem~\ref{thm:finite-rerouting-laws} supply the good continuations used by Theorem~\ref{thm:tree-network-decomposition}.
\end{proposition}

\paragraph{Proof outline.}
We represent each move by bounded integer records. A relay renames
its old endpoint arguments to their replacements; a law retains
separate local variables for the packet ends it consumes. These
rules give the exact correspondence between records and tensor
arguments. We next bound all possible names before unrolling the
algorithm into finite-table instructions. Charging each retained
record to an incident live channel or a named terminal packet
then gives the local count.

\begin{proof}\leavevmode\par
\subsection{The integer records of a move}

Name an original packet by its ordered endpoint pair and its
rank within that pair. For a live packet created by a relay or law,
use the move number, channel or new edge, and rank. For a dead
packet use only the level, selected type, coset and channel.
There is just one terminal packet on that channel. Its position
\(o_e+1\) is data, never part of its name. Thus even as the
outcomes vary, there are \(O(M)\) possible dead names, since
there are \(h\) types and the level sizes decrease geometrically.
Distinguish these three kinds by a tag.

At every stage retain an incidence record for
each possible name: a presence bit, its two endpoints and the move
that created it. Also retain a bit saying whether it is current.
Historical incidences are recorded by their name and endpoint, and
have no stored contents. Some are accounting records only, as made
precise for relays below. Ring coefficients and packet bits are absent
from these records.

In a relay of a current packet between distinct nodes \(x,y\)
through \(w\notin\{x,y\}\), mark the old packet noncurrent and
create the packets \(xw\) and \(wy\). At \(x\), rename the
argument slot for the old packet to the new packet \(xw\); at
\(y\), rename its old argument slot to \(wy\). Insert the
equality test at \(w\). The old endpoint records are now
accounting records only: they introduce no additional cell to be
summed. Record their respective aliases to the new endpoint records.
Each alias stays at the same node and goes to a strictly later move
number, so following aliases terminates at a unique current cell or
a cell subsequently consumed by a law. All factor arguments use this
terminal representative. In particular two records related by an
alias never supply two independently guessed values.

To see precisely what an implementation with explicit old cells
would have to enforce, fix all other arguments. Let \(a,b\) denote old endpoint
arguments and \(u,v\) the new packet values. With
\(\delta_{r,s}\) the equality indicator, the endpoint rename is
the identity
\[
 f_x(u)=\sum_a f_x(a)\delta_{a,u},\qquad
 f_y(v)=\sum_b f_y(b)\delta_{b,v}.
\]
The new middle test is \(\delta_{u,v}\). Thus
\[
 \sum_t f_x(t)f_y(t)g_w
 =\sum_{a,b,u,v}f_x(a)f_y(b)g_w
                \delta_{a,u}\delta_{u,v}\delta_{v,b}.
\]
The assignments with nonzero indicators are exactly
\((a,b,u,v)=(t,t,t,t)\); restriction to \(t\) and this
diagonal extension are inverse. Removing the uniquely determined
\(a,b\) is the argument-slot renaming just specified. No
independent sum over a historical relay incidence remains.
Successively relaying the moving final segment of a path performs
exactly the stated route. Omit an adjacent repeated vertex, and stop
on first reaching the final endpoint. Every remaining relay then has
three distinct vertices. Each packet assigned to a route is handled
in its rank order.

For a law move, list the live packets assigned to it on every
required pair in rank order. Packets already declared dead stay
out of these lists even if they have the same endpoints. List the \(t\) copies of the slots in the fixed order
of the law, and place the first listed packet in the first available
slot of its pair, then the next, and so forth. The choice
\(n\le t\sigma\) supplies enough slots. Every current packet in
these pair lists is assigned exactly once, because different pairs
and different ranks occupy disjoint positions. The remaining slots
receive the prescribed zero strings. Mark assigned packets
noncurrent, retain their distinct endpoint copies, and create
\(o_e+1\) named packets on each channel \(e\). Declare its last
packet dead and its other packets live. This is precisely the law
move: the entries of its node factors sum over the layer indices and
bits whose coded channel string has that packet content and length.
The recorded information specifies those factors without evaluating
one of their coefficients or reading any packet bit.

\paragraph{A relay followed by a law.}
Consider one bit. Relay \(xy\) through \(w\), then consume \(xw\)
as a slot of a law on a coset containing \(x,w\), leaving \(wy\)
untouched. Denote the two new local slot bits at \(x,w\) by
\(a,b\), and the shared bit of \(wy\) by \(v\).
With unused slots padded by zeros and no other occupied slot,
write \(K(a,b)\) for the sum of the law's products over all
its outcomes and channel contents. Equation~\eqref{eq:rerouting-law-identity}
gives \(K(a,b)=\delta_{a,b}\). The contribution is
\[
 \sum_{a,b,v} f_x(a)g_w\delta_{b,v}f_y(v)K(a,b)
      =\sum_v f_x(v)g_w f_y(v).
\]
The original \(x\)-argument ends at \(a\), the \(y\)-argument
at \(v\), and the relay at \(w\) now tests \(b=v\).
An extra free old bit would multiply the answer by two. Conversely
one cannot set \(a=b\) inside a single law outcome merely from
the identity for their sum. For instance, over any field a
decomposition of the equality matrix can contain an extra pair of
terms \(E_{01},-E_{01}\), each a product of local functions
supported off the diagonal. The cancellation takes place only
after summing those terms.

Induction on the move order proves the following invariant. The
current-name records are exactly the packets of the current network;
the historical records consist of relay aliases used only for
accounting and the local cells retained by law moves; and the
recorded incidences, aliases, slot assignments, numbers
and node roles describe the stated relay or law tensor at each node.
The base case is the original network. The relay and law updates just
listed are the respective induction steps. In particular every
current endpoint has exactly one local use, in an
original tensor, a relay test, or a law factor. Initially this holds
by definition. Renaming transfers a use and gives the two new middle
ends one use each. Consuming preserves the old use, supplies one new
slot use for that cell, and gives each new channel end one use. Thus
each cell is read in at most two such places, counting the two uses
of a consumed cell separately.

\subsection{A uniform polynomial bound before unrolling the algorithm}

There is a polynomial bound on all possible records independent of
the particular good outcomes. The initial routing gives at most
\(2L_0MN\) path segments and a comparable number of historical
copies. At a later stage, a live packet is routed along at most five
segments. For every successful least-\(t\) law search, one has
\(t\le\max_e n_e\) when the load is nonzero: a law supporting
all positive coordinates has a positive integer slot count there,
so \(t=\max_e n_e\) already suffices for that law. For zero
load \(t=0\) suffices. A search with no law supporting the load
is declared invalid. The good-outcome norm bound
gives \(\sum_e o_e\le C(t+1)\). Summing over the disjoint
cosets, if \(P_j\) is the number of live packets before stage
\(j\), the numbers of new live packets, new historical records,
zero-slot records and count records in that stage are each at most
\begin{equation}
 C(P_j+M).
 \label{eq:computation-h-2-1}
\end{equation}
There are \(O(\log M)\) stages. Iterating this bound shows that
the entire construction, including all its ranks and integer counts,
has at most \((MN)^{d_0}\) records for some fixed integer
\(d_0\). Indeed, \(C^{c\log M}=M^{c\log C}\), and the
additional logarithmic factors are bounded by a fixed power of
\(M\) for \(M\ge2\). There is one law move per coset at each
stage and a fixed number of channels per law; hence the number of
possible dead names is bounded by a fixed power of \(M\),
independently of \(N\).

This estimate precedes the straight-line compilation, so that
compilation does not assume its own size bound. It also permits a
fixed array of potential records, padded by absent records. Such
padding has no effect on a network or on its sum.

\subsection{The straight-line program}

All groups, words, cosets, projections, representatives and fixed
bijections in Proposition~\ref{prop:group-tower} are constants. The following bounded
algorithm uses only the input packet counts and proposed outcomes.

First form the initial pair lists. Divide a list of length \(n\)
into \(M\) consecutive batches, indexed by the intermediate group
element: their lengths are \(\lfloor n/M\rfloor\), with the
first \(n\bmod M\) batches one longer. For each rank, the fixed
path identifies its sequence of relays. Apply the record update
above. This determines all initial edge loads exactly.

At a stage, sum squared loads separately for every edge type and
select the first least type. The common positive factor
\(|V_j|/2\) in the definition of its squared norm does not affect
this comparison. This selected type determines the parents through
the fixed maps \(\chi\mapsto\widehat\chi\). The routes are
the two-edge route through that parent for the other edge types,
and
\begin{equation}
 c,\ \widehat\chi,\ \pi c,\ \pi c',\
                 \widehat{\chi'},\ c'
 \label{eq:computation-h-2-2}
\end{equation}
for the selected type. The record updates give the pair loads in
each next-level coset. Search \(t\) in increasing order and then
the finite law list in its fixed order to choose the first pair for
which \(n\le t\sigma\). The previous polynomial bound makes
this a bounded search. Test whether the proposed outcome is good
before applying its prescribed law update. Its norm test has a fixed
number of coordinates and can be evaluated by its finite table;
in our normalization \eqref{eq:tree-good-outcome} is exactly
\(b\sum_e o_e^2\le 2C_1a_1^2t^2\), together with
\(o_e\ge t\) for each channel. Finish by routing the final
level through the root. The incidence sums at the beginning of
each level's routing give the numbers \(u_p\) defined below.

To obtain a straight-line program, let \(B=(MN)^{d_1}\)
strictly exceed the preceding record, loop and integer bounds. Every loop
can be run through all \(B\) potential positions, suppressing the
update when its presence or range bit is false. Every array can be
kept as separate integer registers. A variable-index read or write
is implemented by a scan of these registers with equality indicators
and selections. A least-index choice is a scan retaining the first
successful index. Thus the algorithm uses polynomially many
operations on polynomially bounded integers. It never packs a whole
variable-length array into one integer.

Every fixed-arity operation can be expressed using binary operations
on a polynomially enlarged integer range. For example, encode two
bounded values by \((a,b)\mapsto Ba+b\) and use a finite table
to select between them according to a Boolean argument. Sums and
products used here have polynomial bounds by construction. Unroll
the bounded loops in their fixed order. Inputs, constants and these
binary tables are precisely the allowed straight-line instructions
in Theorem~\ref{thm:tree-network-decomposition}. The number of instructions and their value range
are at most \((MN)^C\) after one increase of a fixed exponent.
The program is independent of the actual packet counts, outcomes
and node tensors. To make its extension to invalid choices explicit,
fix the uniform record bound before the first input-dependent move.
First test each original count against its prescribed input bound.
Also sum the counts incident at each node and reject if that sum
exceeds \(N\). Before each law move, test every proposed outcome
coordinate against the uniform integer bound, then test the fixed-arity good-outcome
inequalities. Only coordinates passing the range test enter the squaring table.
Only a tuple passing both tests determines a loop bound, array index
or allocation. A failure sets an absorbing
invalid flag; all subsequent updates use fixed zero records and no
outcome-dependent allocation. In a tree encoding, a bounded scan
parses each count, using an overflow flag instead of constructing a
larger integer. In the straight-line version the finite register
range has one additional overflow value, and each binary table
propagates it to the invalid flag. Consequently every input in the
specified finite domain has a defined, polynomially bounded output,
and every overlong encoded input is rejected before use. On a valid
choice the move invariant proves the output exactly. No good outcome
has a coordinate beyond the chosen bound, by \eqref{eq:computation-h-2-1}.

\subsection{What a node can hold during the start}

Consider one original packet, initially on \(\alpha\beta\),
routed along a path of at most \(2L_0\) edges, stopping at its
first visit of \(\beta\). At each step the segment ending at
\(\beta\) moves forward, leaving the preceding segment in its
final place. The endpoint \(\beta\) therefore sees at most
\(2L_0+1\) named copies of this packet. Charge these to the
original incidence at \(\beta\).

Every interior visit of a node produces the entering settled segment
and the departing moving segment. The latter is either the final
segment, or is replaced at the following relay, leaving a settled
segment incident to this node. Consequently, outside the final
endpoint charge, each visit and its historical copies are charged
to at most a fixed number of incidences of the settled route. This
argument counts repeated visits separately, together with their
separate segment names, so it remains valid for a path with repeated
vertices. Summing over the initial packets shows that the historical
incidence records and relay-count records at a node after the start are bounded
by
\begin{equation}
 C u_p+C(L_0+1)N\,\mathbf1_{\{p\text{ is given}\}},
 \label{eq:computation-h-2-3}
\end{equation}
where \(u_p\) at level zero is its incident load after the start.

\subsection{The local accounting at one later stage}

For \(p\in V_j\), define \(u_p\) as the sum of the live
edge loads incident to \(p\) just before level \(j\) is routed
to level \(j+1\), or to the root at the final level. Set
\(u_{\rm root}=0\). Every such incidence gives exactly one
final packet between \(p\) and its parent. In particular these
numbers bound all nondead parent packets.

We count records at a node \(p\in V_j\) by the only stages in
which it participates. In the routing out of its own level, it is
an endpoint of at most \(u_p\) packets and each route has bounded
length. The copies and count records at \(p\) in this routing
are therefore at most \(C u_p\). In the preceding stage there
are three kinds of incidences at \(p\).

First, \(p\) can be the selected representative
\(\widehat\chi\). The packets reaching it from its children
are counted by \(\sum_{q:\operatorname{par}(q)=p}u_q\).
Their routes have bounded length, so their local relay records have
a fixed-multiple charge to that sum. Second, \(p\) can be an
endpoint of a middle segment \(\pi c\,\pi c'\). These
segments are the selected-type live packets in its own level, and
their incidence is part of \(u_p\).

Third, \(p\) can be incident to an outer segment
\(\widehat\chi\,\pi c\). These are the packets consumed
by its coset's law. If that law uses \(t\) copies of its slots,
their number at this role, with zero padding included, is at most
\(S_0t\), where \(S_0\) is the maximum number of slots at
a role in the fixed law list. Every role has an incident channel:
its channel graph is the fixed connected Cayley graph on \(U_h\).
The good-outcome inequality gives \(t\le o_e\) on any such
channel. Its first \(o_e\) packets are live in level \(j\)
and incident to \(p\). Hence the slot and count records at
\(p\) that depend on the copies are bounded by
\((S_0+1)u_p\). Even when \(t=0\) the fixed header for the role
can be charged to a terminal incidence in \(D_p\). The relay records for
the outer segments have the same fixed-multiple bound. The newly
created law-channel copies consist of these live packets and the
dead terminal packets, and contribute at most \(u_p+D_p\).

This exhausts the route \eqref{eq:computation-h-2-2}, with adjacent repetitions omitted.
A node is in exactly one chosen coset in its creation stage and in
exactly one subsequent routing level, so this accounting has no
extra factor equal to the tower depth. At the root the same direct
relay count is charged to its children's \(u_q\). Dead packets
are never moved, so each possible dead incidence is counted only
a bounded number of times. Combining this with \eqref{eq:computation-h-2-3}, if \(E_p\)
denotes all local packet cells retained at \(p\), the accounting
records of relay incidences, zero-slot copies and the role/relay count
records, we obtain
\begin{equation}
 E_p\le C\left(u_p+\sum_{q:\operatorname{par}(q)=p}u_q+D_p\right)
       +C(L_0+1)N\,\mathbf1_{\{p\text{ is given}\}}.
 \label{eq:computation-h-2-4}
\end{equation}
In particular, the number of layers at a role is charged to that
role's incident live channel packets: multiply \(t\le o_e\)
by \(\ell\). Different law occurrences have different packet
names, so adding this charge over the occurrences at a node causes
no identification of the summation variables.
\end{proof}

\section{Tape words as a finite tensor network}
\label{sec:automaton-network-identity}

Hopcroft, Paul and Valiant represent time segments by vertices and carry the information needed by a later segment on incoming edges \cite[Section~2, pp.~333--334, conditions~(2.1)--(2.2); consistency argument, pp.~335--336]{HopcroftPaulValiant1977Read}. In the matched-word
model of \cite[Lemma~I.2, pp.~50--51]{Anthropic2026}, a writing
block and a reading block occupy intervals in the same tape word.
Their intersection fixes the word carried by the corresponding
edge. Boundary states record the sequential control. Uniqueness
of these intersections matters even when symbols repeat, since
a second admissible segmentation could count the same computation
twice.

Let \(A\) be a commutative ring. A weighted tape automaton has
finite sets \(Q,S,\Gamma\) of states, tapes and symbols. A letter
is idle, writes one symbol on one side of one tape, or writes one
symbol on the input. Its transition weight is a matrix
\(\mu(a)\in A^{Q\times Q}\). A sequence of letters is
matched when the words on the two sides of each tape agree and
the word on the input is the prescribed input. Expanding the
matrix product expresses the value in \(t\) steps as the finite
sum over matched letter sequences and state paths of
\(\prod_{j=1}^t\mu(a_j)_{q_{j-1},q_j}\).

Fix \(K,T,\ell\ge1\), and partition the time into \(K\)
blocks of \(T\) steps. Partition the input into \(K\)
consecutive parts of length at most \(T'\le T\), with all
but the last nonempty part having length \(T'\). There are
\(m=2K\) ordered nodes: the blocks first and then the input
parts. Regard the input as another tape, written by its parts
and read by the blocks. Write \(\sigma=|S|+1\). Fix a
positive integer \(c\) and an injective code of
\(\Gamma\sqcup\{\#\}\) in \(\{0,1\}^c\).

\begin{lemma}[The unique ordered segment matrix]
\label{lem:ordered-segment-matrix}
Let \((W_a)_{a<m}\) and \((R_b)_{b<m}\) be two lists of
finite words whose concatenations agree. There is exactly one
matrix of words \((X_{ab})\) with these row and column
concatenations and with staircase support:
\[
 X_{ab}\ne\varnothing,\quad X_{a'b'}\ne\varnothing,
 \quad a<a'\quad\Longrightarrow\quad b\le b'.
\]
Its entries are the common subwords in the intersections of the
position intervals occupied by \(W_a\) and \(R_b\).
\end{lemma}
\begin{proof}
Number positions in the common word from zero. The words
\(W_a\) give consecutive half-open intervals \(I_a\), and
the words \(R_b\) give consecutive half-open intervals
\(J_b\). Set \(X_{ab}\) to the subword on
\(I_a\cap J_b\). These intersections partition every
\(I_a\) in increasing \(b\) and every \(J_b\) in
increasing \(a\), giving the two concatenations. If both
\(I_a\cap J_b\) and \(I_{a'}\cap J_{b'}\) are
nonempty and \(a<a'\), every position in the first interval
precedes every position in the second, so \(b\le b'\).

Conversely, in any matrix with staircase support, the nonempty
entries have the same order in row-major and column-major order.
Indeed, different rows are ordered by the displayed inequality,
and within one row the columns are already increasing. Thus the
two ordered lists of nonempty entries are identical. In their
common concatenation, the positions of one entry belong both to
its row interval and to its column interval. All positions of
the intersection belong to that entry, since each position has
exactly one row and one column. The entry is therefore exactly
the subword on \(I_a\cap J_b\), which proves uniqueness.
Empty intervals and the empty common word obey the same argument.
\end{proof}

For one tape, row data \(\rho_a\) consist of an empty-row
flag and first and last column indices \(f_a,r_a\). For a
nonempty row, require its nonempty entries to have first index
\(f_a\) and last index \(r_a\), and no entries outside
that interval. For an empty row require every entry to be empty.
The data are valid when a nonempty row satisfies
\(r_{a-1}\le f_a\le r_a\), and an empty row satisfies
\(f_a=r_a=r_{a-1}\); put \(r_{-1}=0\).
Staircase support determines exactly one such valid sequence:
use the actual first and last nonempty column and propagate the
previous last column through an empty row. Conversely, valid
data and the stated row tests imply staircase support, by
induction through the intermediate rows. This proves both maps
between staircase matrices and their admissible row metadata.

For an ordered pair \((a,b)\), concatenate the \(\sigma\)
words \(X^s_{ab}\), each followed by \(\#\), in a fixed
tape order, and apply the symbol code. Call the resulting bit
string \(z_{ab}\). Packetize it by appending one bit \(1\)
and then enough zeros to reach a multiple of \(\ell\).
The number of packets is
\begin{equation}\label{eq:automaton-packet-count}
 n_{ab}=\left\lfloor\frac{|z_{ab}|}{\ell}\right\rfloor+1,
 \qquad
 |z_{ab}|=c\left(\sum_s|X^s_{ab}|+\sigma\right).
\end{equation}
This encoding has an explicit inverse. The last \(1\) of
the packet string must lie in its last packet and is its terminal
bit; delete that bit and everything following it. Decode the remaining consecutive
\(c\)-bit blocks and separate at the \(\sigma\) end
marks. Reject all-zero packet strings, an incomplete or invalid
symbol code, the wrong number of end marks, trailing data, or
\(\ell\) or more padding zeros.
The recovered length has quotient \(n_{ab}-1\) on division
by \(\ell\), so the packet number is also forced. An unused
packet name has its single distinguished absent value.

Fix boundary states \(q_0,\ldots,q_K\), with the prescribed
initial and final states, valid row data on every tape, and
packet numbers \(n_{ab}\). A network has these \(m\) nodes
and \(n_{ab}\) shared \(\ell\)-bit packets directed from
\(a\) to \(b\); direction is a naming convention and
does not affect the contraction. A node tensor decodes its
outgoing and incoming packet strings. It is zero on a decoding
failure. At a block node it is the sum of weights of all
\(T\)-step letter and state paths with the prescribed boundary
states, whose emitted and read words are the concatenations of
the decoded outgoing and incoming words in partner order, and
whose outgoing rows pass the row tests. At an input node it is
the indicator that its emitted word on the input channel is its
given part (possibly empty), every other emitted word and every
read word is empty, and its outgoing rows pass the same tests. Thus all local sums are finite.

\begin{proposition}[Runs as tensor networks]
\label{prop:automaton-network-identity}
The automaton value in \(KT\) steps equals the sum of these
network values over boundary states, valid row data, and packet
numbers in the range
\begin{equation}\label{eq:automaton-pair-bound}
 0\le n_{ab}\le
 \left\lfloor\frac{(T+\sigma)c}{\ell}\right\rfloor+1.
\end{equation}
For every packet assignment where a node tensor is nonzero,
its incident packet count, counting both ends of a self packet,
is at most
\begin{equation}\label{eq:automaton-incidence-bound}
 2\left(
 \left\lfloor\frac{(T+m\sigma)c}{\ell}\right\rfloor+m
 \right).
\end{equation}
\end{proposition}
\paragraph{Proof outline.}
The interval partition makes the row metadata and packet contents
functions of the global run. We use this uniqueness to compare
expanded occurrences and their weights, then charge packet incidences
to the total word length at each node.

\begin{proof}
Expand every local tensor into its finite sum of letter and
state paths. Given a matched global path, cut its state path at
the block boundaries. On every tape its common word has one
partition by writing nodes and one by reading nodes. Apply
Lemma~\ref{lem:ordered-segment-matrix}, form the unique row
metadata, and use the unique packet encoding. A writing or
reading block has at most \(T\) symbols; an input part has
at most \(T'\le T\). Therefore each ordered pair has at
most \(T\) symbols on all tapes together, proving that its
forced packet count is within \eqref{eq:automaton-pair-bound}.
The block paths and these data give one expanded network term.

Conversely, an expanded term passing every indicator test gives
one decoded word for every tape and every ordered pair. Shared
packet variables make the word decoded at its writer and its
reader equal, since the packet code is injective. The valid row
data imply staircase support. The row-major and column-major
concatenations therefore agree by the proof of
Lemma~\ref{lem:ordered-segment-matrix}. Hence the concatenated
block path is matched on every tape and reads the prescribed
input. Cutting this path recovers the same block paths and
boundary states. The uniqueness in that lemma then recovers
every segment, row datum, packet count and packet value. The
two constructions are inverse.

The weight of a term is the product of its transition weights
in both descriptions. Thus the bijection proves equality after
finite distributivity. Terms failing indicator tests contribute
zero. This argument retains zero transition weights and does
not use division or infer termwise nonvanishing from a sum.

For the incidence bound, a nonzero node tensor has at least one
nonzero term in its finite defining sum. For that term the total
length of all outgoing words is at most \(T\), and the same
is true of all incoming words. By
\eqref{eq:automaton-packet-count} and
\(\sum_j\lfloor x_j/\ell\rfloor
\le\lfloor\sum_jx_j/\ell\rfloor\),
\[
 \sum_b n_{ab}
 \le\left\lfloor\frac{(T+m\sigma)c}{\ell}\right\rfloor+m.
\]
The identical calculation for \(\sum_b n_{ba}\) proves
\eqref{eq:automaton-incidence-bound}. This counts a self packet
twice, once on each side, as required by the local incidence
description.
\end{proof}

For example, the writing parts \((aa,\varnothing,a)\) and
the reading parts \((a,\varnothing,aa)\) have precisely three
nonempty entries, at \((0,0),(0,2),(2,2)\). Each is \(a\).
The empty second row has \(f_1=r_1=2\). Allowing an arbitrary
column marker there would introduce a multiplicity, even though
the strings decoded at every end would be unchanged.

\section{Partitioning a computation into pieces}
\label{sec:computation-pieces}

The partition of \cite[Proposition~J.2, pp.~52--53]{Anthropic2026}
must achieve two different savings. A piece should take about a
\(1/k\) share of the work, but the boundary of each piece must be
much smaller still. The boundary strings all have to be written
during the cut, before the pieces can be evaluated.

Fix the coefficient ring and finite laws of
Theorem~\ref{thm:finite-rerouting-laws}, with the group and dimension
chosen in Theorem~\ref{thm:tree-network-decomposition}.

For a positive integer \(u\) write
\(\operatorname{lg}u=\lfloor\log_2u\rfloor+1\) for its bit length.

\begin{proposition}[Pieces of a computation]
\label{prop:computation-pieces}
There are fixed positive integers \(a,a_K\), with \(a_K\ge300\),
such that every weighted tape automaton over this ring has constants
\(C,v_0\) with the following property. For every integer
\(v\ge v_0\) there is an integer \(K\) with
\(v^{a_K}\le K\le C v^{a_K}\). For every
\(T\ge v^a\), \(\operatorname{lg}T\le(\operatorname{lg}v)^2\),
and \(2\le k\le v^{64}\), put
\(\Lambda=(\operatorname{lg}v)^C\).
Partition an input word of length at most \(KT'\), where
\(T'\le T\), into its \(K\) consecutive parts of length
at most \(T'\), filling the parts from the left.

The automaton value in \(KT\) steps is a finite sum of products
of values of at most \(k\Lambda\) pieces. Its outer indices
are the boundary states, valid row data, packet counts, good law
outcomes and values of the packets joining different pieces. A
piece contains at most \(CK/k\) original blocks and input parts,
at most \(KT\Lambda/v^{300}\) boundary bits, and at most
\(KT\Lambda/k\) bits in all its packet cells and prescribed zero
slots, including law-consumed cells.

Packet names, moves, the partition and each local factor recipe
are computed from packet counts and proposed outcomes by at most
\(v^C\) binary operations on integers below \(v^C\). The
parameters \(T\) and the packet length are passed separately to
the evaluator in binary. Invalid bounded data receive a defined
rejecting output. All scale and count parameters are integers. The constants \(a,a_K\) are chosen before the
automaton and are independent of it.
\end{proposition}
\paragraph{Proof outline.}
Choose the packet length so that the automaton network has bounded
local load, and apply the tree decomposition. Two subtree sums
measure the number of original blocks and the total parent-packet
load. Nodes whose combined normalized sum is large become singleton
pieces; each remaining piece is a whole light subtree. This gives
both the block bound and the bound on internal work. The shape of
these pieces controls their boundary, and the same subtree sums
give a finite integer algorithm for the partition.

\begin{proof}\leavevmode\par
\subsection{The packet scale and the initial network}

Write \(L=\operatorname{lg}v\). Constants determined by the
tower and its laws are fixed before the automaton is chosen. Choose
an integer \(a_K\ge300\) so large that
\(a_K\gamma\ge300\), where \(\gamma\) is the gain in
Theorem~\ref{thm:tree-network-decomposition}. We may choose \(K\) from the bounded-ratio sequence
needed by the tower, with
\begin{equation}
 v^{a_K}\le K\le C_Kv^{a_K}.
 \label{eq:computation-j-2-1}
\end{equation}
The constant \(C_K\) is independent of the automaton. In the
application of Theorem~\ref{thm:tree-network-decomposition} put \(M=2K\).

Let \(C_{\rm tree}\) be its fixed exponent. Choose another fixed
integer \(a'\) larger than \(a_KC_{\rm tree}+302\) and
\(2a_K+2\), and choose \(a\ge a'+2\). For
\(T\ge v^a\), use packets of length
\[
 \ell=\left\lfloor T/v^{a'}\right\rfloor.
\]
For all sufficiently large \(v\),
\begin{equation}
 1\le T/(2v^{a'})\le\ell\le T/v^{a'},\qquad
 M^{C_{\rm tree}}\ell\le T/v^{300}.
 \label{eq:computation-j-2-2}
\end{equation}
The second inequality follows from \eqref{eq:computation-j-2-1} and the strict choice of
\(a'\); its fixed multiplicative constant is absorbed by the
lower bound on \(v\). Thus the possible dead packets together
have at most \(T/v^{300}\) bits. Their count depends polynomially
on \(M\), rather than on the packet load \(N\); this fact is
essential to \eqref{eq:computation-j-2-2}.

For a fixed automaton, let \(c\) be the length of its symbol and
end-marker codes and let \(S\) be its tape set. Proposition~\ref{prop:automaton-network-identity} gives
the incidence bound
\begin{equation}
 2\left(\frac{(T+2K(|S|+1))c}{\ell}+2K\right)
 \label{eq:computation-j-2-3}
\end{equation}
at a node with a nonzero tensor. Since
\(T/\ell\le2v^{a'}\), \(\ell\ge1\), and
\(a'>2a_K+2\), a number of the form
\[
 N=\left\lceil v^{a'}L^{c_0}\right\rceil
 \label{eq:computation-j-2-4}
\]
dominates \eqref{eq:computation-j-2-3} and \(M^2\) for sufficiently large \(v\).
Here \(c_0\) and the lower bound on \(v\) may depend on the
fixed automaton, whereas \(a'\) and \(a\) do not. In particular,
\begin{equation}
 N\ell\le2TL^{c_0}.
 \label{eq:computation-j-2-5}
\end{equation}

Discard the packet-number choices violating the bound \(N\).
Proposition~\ref{prop:automaton-network-identity} makes a node tensor identically zero for each such choice,
so all removed network sums are zero. Sum each packet from a node
to itself into that node tensor. For fixed values of all other
packets, finite distributivity gives exactly this local contraction;
its variable occurs nowhere else. The remaining network has no
self packets and satisfies the hypotheses of Theorem~\ref{thm:tree-network-decomposition}. The
self-packet variables will be restored as local cells in its script,
at most \(N\) additional packets per base node.

Apply Theorem~\ref{thm:tree-network-decomposition}. After enlarging one fixed power of \(L\),
write its computed-load bounds as
\[
 \sum_pu_p\le Y,\qquad
 u_p+\sum_{q:\operatorname{par}(q)=p}u_q\le B,
\]
where
\[
 Y=L^{c_1}M(N+M^2),\qquad
 B=L^{c_1}M^{1-\gamma}(N+M^2).
 \label{eq:computation-j-2-6}
\]
The depth is at most \(L^{c_1}\); every nonroot node has at
most the fixed number \(b\) of children, and the root also has
a fixed bound. By \eqref{eq:computation-j-2-1},
\begin{equation}
 B\le Y/v^{300},\qquad
 Y\ell\le KT L^{c_2}
 \label{eq:computation-j-2-7}
\end{equation}
for a fixed exponent \(c_2\). The second inequality uses
\(N\ge M^2\) and \eqref{eq:computation-j-2-5}.

\subsection{An exact partition by heavy nodes}

For a node \(p\), let \(A_p\) be the number of the original
\(M\) block or input nodes in its rooted subtree, and put
\(U_p=\sum_{q\text{ in that subtree}}u_q\). Define
\[
 w_p=\frac{A_p}{4M}+\frac{U_p}{2Y}.
\]

\begin{lemma}[The exact heavy-node partition]
\label{lem:heavy-piece-partition}
For the finite rooted tree and nonnegative subtree sums just
defined, the heavy-node rule below partitions every node into
exactly one heavy singleton or one whole light subtree. At each
stage there are fewer than \(k\) heavy nodes. With tree depth
\(D\) and maximum child count \(\delta\), the number of
pieces is at most \((\delta+1)k(D+1)\). A light-subtree
piece satisfies \(A_p\le4M/k\) and \(U_p\le2Y/k\);
every piece has at most \(4M/k\) original nodes, using the
verified range \(2\le k\le M\).
\end{lemma}

\begin{proof}
Use the rule in \cite[proof of Proposition~J.2, p.~53]{Anthropic2026}.
The root is heavy and a nonroot node is heavy when \(w_p>1/k\).
The heavy set is ancestor closed. On each nonroot level its
subtrees are disjoint, so the sum of their weights is at most
\(1/4+1/2=3/4\). The root alone also satisfies the count since
\(k\ge2\). Take each heavy node singly and the whole subtree
of each light child of a heavy node. Every path from the root
leaves the heavy set at most once, proving the partition.
There are at most \(\delta\) such subtrees per heavy node.
Their two bounds follow from \(w_p\le1/k\),
\begin{equation}\label{eq:computation-j-2-9}
             A_p\le4M/k,\qquad U_p\le2Y/k .
\end{equation}
This gives
\(4M/k=8K/k\) original parts at most, also for a singleton.
In particular there are at most \(kL^{c_3}\) pieces for a
fixed exponent \(c_3\).
\end{proof}

\paragraph{Relation to weighted tree separators.}
The greedy separator in \cite[Lemma~9, p.~9]{DistelEtAl2024TreeSeparatorRead}
applies to the node weight
\(w(p)=a_p/(4M)+u_p/(2Y)\), where \(a_p\) is the local
original-node indicator. Its sum over a subtree is the \(w_p\)
used above, because the corresponding sums are \(A_p\) and \(U_p\).
Let \(H\) be the heavy vertices. Apply the greedy rule with
threshold \(1/k\), taking the vertices whose remaining subtree
weight exceeds the threshold, from leaves towards the root.
Deleting descendants can only reduce a subtree weight. Thus every
chosen vertex was heavy before any deletions. For this greedy cut
set \(Z\subseteq H\), every component of
\(T\setminus Z\) is the disjoint union of the contained components
of \(T\setminus H\) and all its singleton vertices in
\(H\setminus Z\). This is the exact refinement map to the present
partition. The displayed height, two-budget and boundary estimates
use the particular tree data proved here.

\subsection{The boundary and the bits inside a piece}

A light subtree has only its root-parent edge as a nondead
boundary edge. A heavy singleton has only its own parent edge
and its child edges. The number of nondead boundary packets is
therefore at most \(B\) in either case. Adding all possible dead
packets gives, by \eqref{eq:computation-j-2-2} and \eqref{eq:computation-j-2-7}, at most
\begin{equation}
 \ell B+\ell M^{C_{\rm tree}}
       \le KT L^{c_4}/v^{300}
 \label{eq:computation-j-2-10}
\end{equation}
boundary bits for a fixed exponent \(c_4\).

Use the local-record bound of Theorem~\ref{thm:tree-network-decomposition}. For a whole light subtree
\(P\), each child of a node in \(P\) is again in \(P\),
so
\[
 \sum_{p\in P}\left(u_p+
              \sum_{q:\operatorname{par}(q)=p}u_q\right)
       \le2U_{\operatorname{root}(P)}\le4Y/k.
 \label{eq:computation-j-2-11}
\]
The original-node contribution is at most a fixed logarithmic
factor times \(NA_{\operatorname{root}(P)}\le4MN/k\).
This is bounded by the same form \(YL^{c}/k\).

For a heavy singleton the corresponding incident-load term is
at most \(B\le Y/v^{300}\le Y/k\). Its original-node
contribution, when present, is also bounded by
\(NL^c\le YL^c/k\), because \(k\le M\). The restored
self packets contribute at most \(N\) per original node and
are absorbed by this same term. Finally, the incidences of dead
packets in any one piece are at most twice their total number.
Thus in both kinds of pieces the number of all local packet,
zero-slot and count bits is at most
\begin{equation}
 C\ell YL^c/k+2C\ell M^{C_{\rm tree}}
       \le KT L^{c_5}/k.
 \label{eq:computation-j-2-12}
\end{equation}
For the last inequality, use \eqref{eq:computation-j-2-7}, \eqref{eq:computation-j-2-2}, and \(k\le K\).
The count includes the separate local copies of consumed packets,
so it controls the evaluator's work, not only the final network.

\subsection{Computing the partition}

Theorem~\ref{thm:tree-network-decomposition} computes the parent relation, present and
consumed packets, move numbers, good-outcome flags and \(u_p\)
by a polynomial-size integer straight-line program. In this
application both \(M\) and \(N\) are bounded by fixed powers
of \(v\), after increasing the lower scale bound. Hence all
its ranges and its running time are bounded by \(v^d\) for
a fixed exponent \(d\).

Compute \(A_p\) and \(U_p\) from the bottom stage upward:
their values are the local original-node indicator or \(u_p\),
respectively, plus the sums over children. Every parent relation
is already known. The exact heaviness test can be made without
rational arithmetic:
\[
 w_p>1/k\quad\Longleftrightarrow\quad
 k(YA_p+2MU_p)>4MY.
 \label{eq:computation-j-2-13}
\]
All factors and partial sums have polynomial bounds in \(v\).
Use the fixed root flag separately. Passing from the root down
the stages, a heavy node receives its own piece label, a light
child of a heavy node receives its own label, and any remaining
node inherits its parent's label. This recurrence proves that the
computed labels are exactly the partition just described. It
also computes each packet's status as internal or crossing by
comparing its endpoints' labels.

To resolve aliases, follow each forward chain for at most the
total number of records, holding its last index fixed after reaching
a terminal cell. This uses a polynomial number of bounded lookups.
Finally list, for every piece, the base tensors, move roles,
historical local copies, relay tests and boundary tests assigned
to its nodes. Names are their fixed tuples of node and packet
identifiers, with an additional flag for the second copy of a
self packet. This is a polynomial number of integer and Boolean
records by Theorem~\ref{thm:tree-network-decomposition}. The same bounded-scan compilation as
in Section~\ref{sec:tree-plan-copies} expresses all these
operations as polynomially many binary operations on integers
below a fixed power of \(v\). In particular, the program that
computes the pieces is independent of their packet contents and
of the node-tensor entries.

The exact factorization follows by restricting the full assignment
of present packets to the crossing packets and to the internal
packets of each piece. These restrictions are bijective, with
inverse union of the disjoint assignments; the local-cell formulation copies each shared packet value to its incident endpoints and inserts equality tests. Restriction to one endpoint is the inverse on assignments satisfying those tests. All absent names have their
single forced value. Applying finite distributivity proves the
sum of products asserted in Proposition~\ref{prop:computation-pieces}. The bounds
\eqref{eq:computation-j-2-9}, \eqref{eq:computation-j-2-10}, \eqref{eq:computation-j-2-12} and the preceding integer algorithm
give its other clauses after choosing one common fixed power
\(\Lambda=L^C\). The choices of \(a_K\) and \(a\)
preceded the automaton-specific constants, as required.

\end{proof}

\section{The program for one cut}
\label{sec:one-cut-program}

We prove the program bounds of \cite[Theorem~J.3,
pp.~53--54]{Anthropic2026} directly in the tree language. The
formalization note on p.~53 refers to Lean for the exact program
(see also \texttt{Paper/Cuts.lean} in that development).
The issue is to make the cost of checking cell assignments nearly
linear in the number of bits, even when the cells used in a single
instruction are far apart.

The tensor factors of Proposition~\ref{prop:computation-pieces}
have finite tree-program evaluators. Boundary packets are guessed
once by the cutting program and passed to the two incident pieces.
The independently summed cells consumed by a law remain local to
their respective endpoints. We prove the resulting weighted identity
and count the code, output size and running time.

The named weight map \(\theta\) has finite support, and every
coefficient used below is a finite expression in \(0\), \(1\),
named weights, sums and products. To obtain such a map from the
finitely generated \(\mathbb Z\)-algebra supplied by the law
construction, include \(-1\) among the named generators. Expand
an integer-coefficient polynomial into sums of monomials; positive
integer coefficients are sums of \(1\), and negative coefficients
use the named \(-1\). This proves the required semiring generation
and gives a fixed finite expression for every entry of the finite
automaton and law tables.

\begin{definition}[A cut of a weighted computation]\label{def:computation-cut}
Let \(\tau,s,\tau',s',P,t\) be nonnegative integers. A program cuts \((\tau,s)\) into \((\tau',s')\), with at most \(P\) pieces and in time \(t\), when it has terminating evaluation on every input tree \(z\) of size at most \(s\), and every accepting run has empty tally, cost at most \(t\), and an output list of at most \(P\) instances of size at most \(s'\). On each such \(\tau\)-plain input, every returned instance is \(\tau'\)-plain and
\[
 \operatorname{sum}(z)=
 \sum_{\text{accepting cutter runs }b}w_b
       \prod_{y\text{ in the output list of }b}\operatorname{sum}(y).
\]
The sum counts branch occurrences, and the product counts list occurrences. An empty list contributes \(1\). Plainness, termination and the program language are defined in Section~\ref{sec:weighted-universal}. This is the finite weighted cut identity in \cite[Definition~J.1, p.~52]{Anthropic2026}.
\end{definition}

\begin{theorem}[One cut]
\label{thm:one-cut-program}
Fix the coefficient ring and finite laws supplied by Theorem~\ref{thm:finite-rerouting-laws} and
the finitely supported weight map satisfying the finite-expression
generation convention just stated, as in
Proposition~\ref{prop:computation-pieces}. There are integers \(a_0,C,v_0\) such that, for natural integers \(v,\tau,s,k\) satisfying
\[
 v\ge v_0,\qquad \tau\ge v^{a_0},\qquad
 4\operatorname{lg}\tau\le(\operatorname{lg}v)^2,\qquad
 s\le\tau,\qquad 2\le k\le v^{64},
\]
there is a program of code size at most \(v^{a_0}\) that cuts
\((\tau,s)\) into
\[
 \left(\left\lfloor\frac{\tau\Lambda}{k}\right\rfloor,
       \left(\left\lfloor\frac{s}{k}\right\rfloor+
             \left\lfloor\frac{\tau}{v^{256}}\right\rfloor\right)
                 \Lambda\right),\qquad
 \Lambda=(\operatorname{lg}v)^C,
\]
with at most \(k\Lambda\) pieces and in at most
\[
 \left(s+\left\lfloor\frac{\tau k}{v^{256}}\right\rfloor\right)
          \Lambda
\]
steps, with cutting understood as in
Definition~\ref{def:computation-cut}.
\end{theorem}

\paragraph{Proof outline.}
First resolve relay aliases and expand the remaining local factors
as a finite sum over their separate endpoint variables. This gives
the exact product identity for a fixed choice of boundary data.
We then implement each local factor and each input packet by a
concrete tree program. The cutting program chooses the shared
boundary data once and returns the resulting piece instances.
The last part chooses the scale parameters and bounds the code,
the returned lists, and the total running time.

\begin{proof}\leavevmode\par
\subsection{Local copies and the finite sum}

Fix one valid choice of boundary states, row data, packet numbers and
good outcomes in Proposition~\ref{prop:computation-pieces}. These data determine the complete plan,
including the moves, the final packets and the partition of its nodes
into pieces. Let the packet length be \(\ell\). A cell names one local
copy of a packet at one node. Before assigning cell names, resolve all
relay argument-slot aliases: at each old endpoint, the old packet
argument is renamed to its replacement packet argument. Every alias
stays at its node and points to a later move, so a bounded traversal
has a unique terminal representative. Historical relay incidences
are accounting records only and supply no extra guessed cell. The
equality contraction in Section~\ref{sec:tree-plan-copies} proves
the exact relation with the old tensor arguments. Cells retained by
a law move are distinct and remain independently summed at its
respective endpoints. Distinct local cells have distinct names,
even when their packet identifiers agree. For a packet from a base node
to itself, distinguish the copy used by its write side from the copy
used by its read side. The two are related by an explicit equality test.
Each cell has exactly \(\ell\) bits.

The plan supplies the following finite factors. A base factor is the
block or input tensor of Proposition~\ref{prop:automaton-network-identity}. A role factor is the part of one law
move at one node, with its slots, channels and number of layers specified.
A relay contributes an equality factor. A fixed zero slot contributes
the factor that is \(1\) on its specified zero string and \(0\) otherwise.
The product of these factors, summed over the cells no longer exposed
in the final network, is exactly the node tensor specified by
Theorem~\ref{thm:tree-network-decomposition}. This is its definition: local copies of consumed packets
are independently summed at the respective nodes, and only the stated
relay and law factors relate them.

Fix values \(b\) for all final packets joining different pieces. In a
piece \(P\), add an equality test for the two local copies of each final
packet internal to \(P\). Add a test equating a local copy to its value
in \(b\) for each final packet crossing the boundary of \(P\).
Give the boundary copies and padded slots their prescribed values
and omit them from the sum. Let \(\mathcal C_P\) be all the other
local cells, including both copies of each internal packet, and let
\(F_P(x,b)\) be the product of all these factors. Define
\[
 V_P(b)=\sum_{x\in\{0,1\}^{\mathcal C_P\times\{0,\ldots,\ell-1\}}}
                 F_P(x,b).
 \label{eq:computation-j-3-1}
\]
An equality or prescribed-value factor is always an indicator with
values \(0\) and \(1\) in the coefficient ring.

\begin{lemma}[Factorization by local cells]
\label{lem:local-cell-factorization}
For the finite factors and cells just defined, the value of the
network is \(\sum_b\prod_P V_P(b)\). Assignments passing the
added copy and boundary tests correspond bijectively to assignments
of the exposed packets and locally summed law-consumed cells.
This correspondence preserves the old factors, including zero factors. Every absent cell has
one forced value and supplies no summation multiplicity.
\end{lemma}

\begin{proof}
Here is the exact relation with the network sum. Given the values of
its exposed packets and its locally summed cells, copy each exposed
packet value to its incident local cells. This produces the unique
assignment satisfying the new equality and boundary tests. Conversely,
an assignment satisfying these tests recovers each packet value from
either incident copy. The two operations are inverse, including for
self packets because their two distinguished copies have an equality
test. There is no condition here on whether the original relay tests
pass. They remain factors on both sides. Assignments failing an
added test contribute zero. Hence the network
value for this plan is
\begin{equation}
 \sum_b\prod_P V_P(b).
 \label{eq:computation-j-3-2}
\end{equation}
Indeed, after the boundary values are fixed, the remaining cells split
as the disjoint union of the \(\mathcal C_P\), so the equality follows
by distributing a finite product over these finite sums. The argument
works over every commutative ring and uses no cancellation or division.

Absent named packets cause no multiplicity. Give each absent cell the
single distinguished value \(\bot\), and allow it no guessed bits.
Equivalently, one can sum over a larger set of assignments and insert
an indicator forcing every absent cell to \(\bot\) and every present
cell to be a bit string. The terms removed by this restriction have
a zero indicator. This gives the optional packet values of
\cite[Appendix~Q, pp.~68--69]{Anthropic2026}.
It also explains why one must not guess arbitrary values for unused
names or identify the two local copies of a consumed packet.
\end{proof}

\paragraph{Relation to finite tensor contraction.}
The identity can first be written over the polynomial ring
\(\mathbb Z[X_{v,\alpha}]\) in the tensor entries. A global
assignment is uniquely a compatible tuple of assignments to cell
interiors and shared boundary indices; union is the inverse map.
Evaluation in any commutative coefficient ring preserves this finite
sum of products. This gives the precise coefficient map from the
finite contraction construction of
\cite[Section~4, pp.~10--12]{MarkovShi2009v7Read}.
The implicit instruction stream and its aggregate work are bounded
by the subsequent program estimates.

\subsection{Elementary tree programs and their cost}

All the algorithms below are programs in the fixed tree language.
We spell out the implementation fact used to count their cost. A fixed
tuple of values is represented by a nested pair, and a finite list by
its usual nil-terminated pairs. Access to a fixed tuple position,
inspection of a list head and construction of a pair each use a fixed
number of language constructors. A finite control is a fixed list of
conditionals. Tests for a bit, an end marker or a fixed tag therefore
have bounded cost.

An iteration with a changing state is implemented by dynamic evaluation.
Let a fixed body receive the pair of its own code and the current state.
It tests the stopping condition. Otherwise it constructs the new state
and calls the code in its first field on the pair of that same code and
the new state. An outer wrapper quotes the body code and starts this
application. Each iteration has the cost of the stopping test and state
update plus a fixed number of constructors. No copy of the body is
expanded at each iteration. A stack of frames in the state implements
finite recursive traversals by this same tail iteration. Induction on
the number of remaining iterations gives both the asserted result and
the corresponding cost bound.

Represent a binary dictionary as a tree whose branches are its key bits.
Lookup follows the key. An update records the siblings on a temporary
list and rebuilds the traversed branch on returning. For a key of length
\(r\), these operations make at most a fixed multiple of \(r+1\)
constructor evaluations. The stored values can be arbitrary trees.
In particular, to read arbitrary bits of long packet strings in this
time, use the fixed-width pair consisting of the cell name and bit
position as the dictionary key. This avoids scanning a packet from
its start for every requested bit.

Binary counters and comparisons are list scans with a carry or borrow
bit. Increment, decrement and comparison of words of length at most
\(r\) cost \(O(r+1)\). School multiplication costs \(O((r+1)^2)\),
by at most \(r\) shifted additions. The numerical operations used in
the plan can also be evaluated directly from their supplied finite
tables. Store each table in a binary dictionary keyed by its two
arguments. A table on integers below \(v^d\) has at most \(v^{2d}\)
entries; its whole encoding has polynomial size in \(v\), and a lookup
costs a polynomial in \(\log v\). Consequently a polynomial number
of such tables and their straight-line evaluation have polynomial size
and polynomial time in \(v\). The exponent is fixed once the
decomposition theorem has been fixed.

There is a similarly exact implementation of every ring coefficient
that the evaluator uses. The finitely supported weight map generates
the coefficient ring in the sense that every coefficient in the finite
automaton and law tables has a finite expression formed from
\(0\), \(1\), named weights, sums and products. Implement \(0\)
by failure, \(1\) by a constant program of weight \(1\), and a named
weight by its weight constructor. A binary guess followed by a
conditional implements a sum, with one branch for each summand.
Sequential evaluation implements a product. Induction on the expression
shows that the sum of accepting weights is precisely its value and
that every branch terminates. The expressions for the fixed finite
tables have a common constant size and cost bound. This statement
continues to hold when a coefficient is zero through cancellation:
the program sums its branches and does not test the ring element.

These constructions give explicit algorithms in the language and their
costs. Their constants depend on the fixed automaton, fixed laws and
fixed coefficient expressions. They do not depend on the scale, the
instance or its time bound.

\subsection{The evaluator}

A script lists the local cells and instructions of one piece, the
binary integers \(T\) and \(\ell\), its input symbols, and its
prescribed boundary strings. Every cell name has one canonical binary
encoding; unused names have no entry. The script contains these
instructions in a fixed order:

\begin{enumerate}
\item A block instruction gives its two boundary states, its row data,
its packet counts, and the local cells belonging to each partner and
tape side. An input instruction instead gives its prescribed input
symbols and the same incidence data.
\item A role instruction gives the law and node role, its number of
layers, its slot-cell lists and its channel-cell lists. Specified zero
slot positions are marked as such.
\item A test equates two local cell strings or equates one string to a
prescribed string, including a zero string.
\end{enumerate}

Call a script \emph{valid} if its instructions, names and
incidences are those of a piece of a valid plan, with arbitrary
strings of the prescribed lengths at the boundary. The cutter
constructs such scripts directly. The incidence condition is needed
for the time bound, since the same cell could otherwise occur in
arbitrarily many tests.

\begin{proposition}[The exact finite script evaluator]
\label{prop:finite-script-evaluator}
The evaluator constructed below uses no tally instruction, halts
on every finite valid script, and has value \(V_P(b)\).
With \(B_P\) block/input instructions, \(L_P\) role layers,
\(U_P\) local cell and count bits, and \(W\) metadata entries,
let \(r\) bound the binary lengths of cell keys, counters and
metadata values. Its time is
\[
 O\!\left((B_PT+L_P+U_P+W)
          (r+1)^{d_1}\right).
\]
The fixed finite coefficient-expression data determine the
constant and \(d_1\). For the records counted in
Proposition~\ref{prop:tree-plan-operations}, the role-layer term
is absorbed by \(U_P\). For scripts produced below, the packet and cell identifiers range
over a fixed power of \(v\), and the positions and time counters
over a fixed power of \(v\tau\). Hence
\(r=O(1+\log\tau+\log v)\), giving \eqref{eq:computation-j-3-4}.
\end{proposition}

\paragraph{Proof outline.}
We guess each free local cell once and reuse it through an indexed
dictionary, so every factor sees the same assignment. The finite
coefficient expressions supply the remaining weighted choices.
Indexed access lets the running time follow the charged local bits
without repeatedly scanning whole packets.

\begin{proof}
The evaluator first guesses exactly \(\ell\) bits for each free local
cell, in the listed order, and inserts them into the indexed-bit
dictionary. Boundary or zero cells are inserted from their prescribed
values. Each bit assignment occurs in exactly one
initial guessing sequence. It may have no accepting continuation,
or many, depending on the subsequent tests, state paths and
coefficient programs.

For a block, it guesses exactly \(T\) letters and the intervening
states, retaining the prescribed endpoints. Each finite choice is
implemented by a fixed-length binary guess followed by rejection of
unused encodings. It multiplies the weight by the compiled expression
for each transition-matrix entry. It collects the emitted symbols by tape and side. Independently
decode each listed packet string, testing the last \(1\), padding,
symbol codes and end marks as in
Section~\ref{sec:automaton-network-identity}. While doing this,
record the first and last nonempty outgoing partner for each tape,
or the empty flag, and test the given row data. In partner order
compare the decoded subwords with successive symbols of the
corresponding collected list. Require exhaustion on both sides.
Decoding first avoids any free choice of a split between two
partners when the symbols agree.
An input instruction performs the same comparisons with its given
symbols and has no free choice of those symbols. The row data and
number bounds are checked numerically; no matrix entry is compared as
an element of the ring.

For a role with \(t\ell\) layers, the evaluator reads the designated
slot bits in order, inserting zeros in the padded positions. For each
layer it guesses one of the finite index values and the finitely many
channel bits for that index, and multiplies by the compiled expression
for the corresponding node-table entry. It concatenates the channel
strings with their index codes, then adds the packet terminal bit and
padding, and compares them with the listed channel cells. A test scans
the indicated strings and rejects at their first disagreement. All
loops have their lengths explicitly bounded by script numbers or by
the length of a script list.

For a fixed cell assignment, temporarily leave the coefficient
expressions unevaluated. The block choices passing the comparisons
are exactly the state paths and letters in its defining matrix sum.
The role choices passing the comparisons are exactly the indices
and channel bits in its defining node tensor. Injectivity of the specified symbol
and index codes makes the comparisons impose those conditions exactly.
Now sum the branches of each coefficient expression. This gives
the stated coefficient even when the expression has no accepting
branch. Coefficient outputs are discarded, so these branches are
independent of the comparisons and of one another. Multiplying
these identities in the fixed instruction order and then summing over
the initially guessed cells proves
\begin{equation}
 \operatorname{sum}(\text{evaluator},\text{script of }P)=V_P(b).
 \label{eq:computation-j-3-3}
\end{equation}
This is a finite distributive identity, with every branch occurrence
retained, even when two occurrences yield the same final output or
their weights cancel. The evaluator uses no tally instruction. Its
bounded loops show that every run terminates, including rejected runs.

Let \(B_P\) be the number of blocks and input parts of the piece, and
let \(U_P\) count the bits in all local copies ever held by its nodes,
including consumed copies, padded zeros and the counts used to run
its roles. Let \(W\) bound the number of metadata entries. The counts
in Theorem~\ref{thm:tree-network-decomposition} and Proposition~\ref{prop:computation-pieces} bound the total number of role
layers by these local bit counts. Input instructions have at most
\(T\) symbols each. To count accesses, trace an argument backwards through the unique
chain of renamings of Section~\ref{sec:tree-plan-copies}. A final
endpoint appears in one generating factor and one copy or boundary
test. A consumed endpoint appears in one generating factor and one
slot of the consuming law. A self packet has one write and one read
copy and a single equality test. A padded slot is fixed. Each factor
reads each of its argument strings in a bounded number of passes,
including the check of the last packet. The bits produced during
a role comparison cost a bounded amount per layer even when the
comparison fails, since its possible codes and payloads belong to
fixed finite tables. Thus the number of bit operations and list
visits is \(O(B_PT+L_P+U_P+W)\), independently of the order in
which the instructions refer to the cells. Using the dictionary
and binary counters above, the implementation therefore takes
\begin{equation}
 O\!\left((B_PT+U_P+W)
                  (1+\log\tau+\log v)^{d_1}\right)
 \label{eq:computation-j-3-4}
\end{equation}
steps, for a fixed integer \(d_1\), after increasing the metadata
bound to cover the finite lists and counters. Dictionary construction
and comparisons are charged once per accessed bit, with their key
length absorbed in the displayed logarithm. In particular, this bound
does not conceal a scan of a whole packet at every layer.
\end{proof}

\subsection{The cutting program}

The program first writes the preorder word of the given tree and
partitions it into \(K\) consecutive parts of length
\(u=\lfloor s/K\rfloor+1\), allowing the final parts to be shorter
or empty. It guesses the boundary states, row data, packet counts and
outcomes of Proposition~\ref{prop:computation-pieces} by their fixed-length encodings. It rejects
an encoding outside its prescribed finite range or a choice failing
one of that proposition's validity tests. In a padded array it
guesses values only at present positions. For a law whose activation
depends on previous outcomes, it first computes that flag and writes
the unique absent symbol if the flag is false. It evaluates the
straight-line tables to compute the plan, the final packets and the
pieces. All rankings, names, orders of instructions and choices of
representatives use the fixed order stored with these tables.

For each present packet whose endpoints lie in different pieces, it
guesses its \(\ell\) bits once. It uses this same value at the two
boundary occurrences. An absent packet is never guessed. The program
then writes, in fixed order, the scripts described above and returns
the list of instances consisting of the fixed evaluator and each
script. Input parts are distributed to their unique pieces; they are
not copied into every piece. No evaluation of the input program is
performed by the cutter.

Thus a valid global choice and a boundary assignment determine exactly
one accepting branch of the cutter, of weight \(1\). Conversely an
accepting branch records precisely these choices. Choices producing
identical output lists still give different branch occurrences, as
required by the outer finite sum. Equations~\eqref{eq:computation-j-3-2} and \eqref{eq:computation-j-3-3}, summed
over the global choices of Proposition~\ref{prop:computation-pieces}, prove the cut identity for
the universal automaton value. Proposition~\ref{prop:weighted-universal} identifies that value
with the sum of every input that is plain at the required time. Every
run of the cutter halts for every input tree of the stipulated size,
whether or not its decoded program halts: all guesses and loops in
the cutter have the explicit finite bounds just described. It uses
no tally instruction. Its output scripts have terminating evaluators
regardless of the plainness of the input program.

\subsection{The parameter inequalities}

We finish the bounds without equating different uses of the same
polylogarithmic factor. Put \(L=\lfloor\log_2v\rfloor+1\).
Choose a fixed exponent \(c\) large enough for the universal
simulation overhead, the bounds of Proposition~\ref{prop:computation-pieces} and the elementary
operations above; write \(R=L^c\). Increase the lower bound on
\(v\) as needed. From \(4\operatorname{lg}\tau\le L^2\),
\(s\le\tau\), and Proposition~\ref{prop:weighted-universal}, the integer
\[
 t_U=(C_{\rm univ}+1)(2\tau+2)
                 \operatorname{lg}(2\tau+2)^2
\]
is at least the universal simulation threshold for all inputs of size
at most \(s\), and satisfies
\[
 \tau\le t_U\le\tau R.
 \label{eq:computation-j-3-5}
\]
Choose the integer \(K\) of Proposition~\ref{prop:computation-pieces} and set
\[
 T=\lfloor t_U/K\rfloor+1.
\]
The decomposition has \(v^{a_K}\le K\le C_Kv^{a_K}\)
for fixed constants, with \(a_K\ge300\). By choosing the fixed
exponent \(a_0\) sufficiently large in \(\tau\ge v^{a_0}\),
and then increasing the lower bound on \(v\), we obtain
\begin{equation}
 v^a\le T\le\tau,\quad u\le T,\quad
 t_U\le KT\le t_U+K\le2\tau R,\quad
 \operatorname{lg}T\le\operatorname{lg}\tau\le L^2.
 \label{eq:computation-j-3-6}
\end{equation}
For example, the first inequality follows from
\(K T>t_U\ge\tau\) and
\(K\le C_Kv^{a_K}\), once
\(\tau\ge C_Kv^{a+a_K}\); the upper bound follows from
\(T\le\tau R/K+1\) and \(K\ge2R\). The inequality
\(u\le T\) follows directly from \(s\le\tau\le t_U\).

There is a fixed exponent \(d\) such that the entire plan, its tables,
all its packet names and its non-payload metadata have size and
construction time at most \(v^dR\). To see this from the third clause
of Proposition~\ref{prop:computation-pieces}, encode each of its polynomially many integer
operations by the two-argument table construction above. All its
integer ranges and output index sets have polynomial size. The binary
integers \(T\), \(\ell\) and their bit positions add only
\(O(\log\tau)=O(L^2)\) bits per occurrence. Increasing \(d\)
and \(c\) gives the claimed common bound. Both are fixed before
the final choice of \(a_0\).

Proposition~\ref{prop:computation-pieces}, \eqref{eq:computation-j-3-6} and an increase of \(c\) give at most
\(kR\) pieces and, for each piece,
\begin{equation}
 B_P\le C_0K/k,\qquad
 U_P\le2\tau R^2/k,\qquad
 Z_P\le2\tau R^2/v^{300},
 \label{eq:computation-j-3-7}
\end{equation}
where \(Z_P\) is the number of its boundary bits. Its input part
contains at most
\[
 C_0(K/k)(s/K+1)=C_0(s/k+K/k)
 \label{eq:computation-j-3-8}
\]
symbols. Increase \(a_0\) so that, for all the admissible parameters,
\begin{equation}
 K\le\tau/v^{256},\qquad
 v^dR\le\tau/v^{256},\qquad
 kv^dR\le\tau,
 \label{eq:computation-j-3-9}
\end{equation}
using \(k\le v^{64}\) and \(R\le v\) for large \(v\).
For instance it is enough to take \(a_0\) larger than
\(a+a_K+2\), \(a_K+258\), \(d+258\) and
\(d+66\), and then absorb the finitely many constants by the
choice of the lower scale bound.

The evaluator cost in \eqref{eq:computation-j-3-4} is now at most
\(\tau R^{d_2}/k\) for a fixed exponent \(d_2\): its block
term uses \(B_PT\le C_0KT/k\), its local-bit term uses
\eqref{eq:computation-j-3-7}, and its metadata term uses the last inequality of \eqref{eq:computation-j-3-9}.
The tree size of each output instance, by \eqref{eq:computation-j-3-7}--\eqref{eq:computation-j-3-9}, is at most
\[
 (s/k+\tau/v^{256})R^{d_3}
 \label{eq:computation-j-3-10}
\]
for another fixed exponent. This counts the evaluator code, names,
delimiters, binary parameters, input symbols and boundary strings.
The cutter takes at most
\[
 sR^{d_4}+v^dR^{d_4}
       + kR\,(2\tau R^2/v^{300})R^{d_4}
 \le (s+\tau k/v^{256})R^{d_5}
 \label{eq:computation-j-3-11}
\]
steps after increasing a fixed exponent. Here the first term writes
and distributes the input once, the second builds the plan and all
metadata, and the third guesses and distributes boundary bits. Each
boundary string is used at its two endpoints, a bounded factor. The
literal tables and all program bodies have polynomial size in \(v\);
an increase of \(a_0\) bounds the cutter's code size by \(v^{a_0}\).

Finally choose a fixed \(C\) so large that
\(\Lambda=L^C\) dominates all the fixed powers of \(R\)
and constants in these inequalities. This yields exactly the times,
input sizes, piece count and code size of Theorem~\ref{thm:one-cut-program}. For the downward-rounded quotients, natural-number costs bounded
by a real quotient are bounded by its floor. In the input-size and
cutter-time bounds, use
\[
 x\le\lfloor x\rfloor+1,\qquad
 y\le2\lfloor y\rfloor\quad(y\ge1),
\]
with \(y=\tau/v^{256}\) or
\(y=\tau k/v^{256}\). The constant surplus is absorbed into
\(\Lambda\), since \(\tau/v^{256}\ge1\). Thus the
input-size bound retains the floor on \(s/k\), including for
\(s<k\).
\end{proof}

\section{Composition and iteration of cutting programs}
\label{sec:repeated-cuts}

The iteration in \cite[Theorem~J.4, pp.~54--55]{Anthropic2026}
needs more than substitution of identities. Code for the second
cut is quoted twice in the loop that applies it to successive
outputs of the first cut. We count these copies and the time for
assembling the returned lists.

For a plain input \(x\), write the identity in
Definition~\ref{def:computation-cut} as
\[
 {\rm val}(x)=\sum_{b\in B_x}w_b\prod_{y\in L_b}{\rm val}(y).
\]
Here \({\rm val}=\operatorname{sum}\), \(b\) indexes occurrences
of accepting cutter runs and repeated elements of \(L_b\) are
separate occurrences. The empty product is \(1\), and the sum over
no accepting runs is \(0\).

\begin{lemma}[Finite composition]
\label{lem:finite-cut-composition}
Given a first cut and a second cut applicable to each occurrence
in its output lists, the composed cut has branches indexed by a
first-stage branch and a second-stage branch for each occurrence
in that branch's list. The weight is the product of those weights.
The output concatenates the second-stage lists in reverse order
of the first-stage occurrences, preserving the order within each
list.
\end{lemma}

\begin{proof}
For a first-stage branch \(b\), enumerate its list as \(L_b=(y_{b,1},\ldots,y_{b,m_b})\). Write the second cut at occurrence \(j\) as
\[
 {\rm val}(y_{b,j})
 =\sum_{c\in C_{b,j}}v_{b,j,c}\prod_{z\in M_{b,j,c}}{\rm val}(z).
\]
Finite distributivity gives
\[
\begin{split}
 {\rm val}(x)
 &=\sum_b w_b\prod_{j=1}^{m_b}
       \left(\sum_{c\in C_{b,j}}v_{b,j,c}
                    \prod_{z\in M_{b,j,c}}{\rm val}(z)\right)\\
 &=\sum_b\sum_{(c_1,\ldots,c_{m_b})\in\prod_j C_{b,j}}
       w_b\prod_j v_{b,j,c_j}
       \prod_j\prod_{z\in M_{b,j,c_j}}{\rm val}(z).
\end{split}
\]
The Cartesian product of the \(C_{b,j}\) contains one empty tuple when \(m_b=0\). If some \(C_{b,j}\) is empty it contains no tuple. The last product is unchanged on reversing the order of its blocks,
by commutativity. In particular if \(L_b=(y,y)\), the two calls
have independent choices \(c_1,c_2\). Reusing the first choice
would omit all the off-diagonal terms of \({\rm val}(y)^2\).
The fold below realizes precisely the Cartesian product.
\end{proof}

The following tree expressions implement the list operations and expose every constructor needed for their cost and code-size bounds. Let \(I\) be the identity expression, \(Q(a)\) the quoted finite tree \(a\), \(H(e)\) and \(T(e)\) its head and tail, \(C(e,f)\) pairing, \({\rm Run}(e,f)\) evaluation of the code produced by \(e\) on the argument produced by \(f\), and \({\rm If}(e,f,g)\) the nonempty/empty conditional. For a fixed program \(p\),
\[
 {\rm App}(p,a)={\rm Run}(Q({\rm code}(p)),a),\qquad
 {\rm Let}(a,b)={\rm Run}(Q({\rm code}(b)),a).
\]
Each application includes the literal code tree of the called program.

The fold state is encoded as \(({\rm code}(B),(s,L))\). In this environment put
\[
 K=H(I),\quad L=T(T(I)),\quad S=H(T(I)),\quad
 E=H(T(T(I))),\quad L'=T(T(T(I))).
\]
For a body \(b\), evaluated on a pair \(({\rm element},{\rm state})\), define
\[
\begin{split}
 B_b&={\rm If}\!\left(
   L,\ {\rm Run}\bigl(K,C(K,C({\rm Let}(C(E,S),b),L'))\bigr),\ S\right),\\
 {\rm foldF}(b,s,l)
   &={\rm App}\bigl(B_b,C(Q({\rm code}(B_b)),C(s,l))\bigr).
\end{split}
\]
The occurrence of \(K\) in the recursive call reads the code already stored in the environment. The definition of \(B_b\) therefore contains no infinite self-quotation. A nonempty step replaces the state by \(b({\rm head}(L),S)\) and the list by its tail. An empty step returns \(S\). Induction on the list length proves this behavior on every finite list.

Taking \(b=I\) builds the reverse of the input list, because \(I\) returns the pair \(({\rm element},{\rm old\ state})\). Thus
\[
 {\rm append}(a,b)=
 {\rm foldF}\bigl(I,b,{\rm foldF}(I,Q({\rm nil}),a)\bigr).
\]
The inner fold reverses the value of \(a\); the outer fold prepends that reverse onto the value of \(b\), giving the elements of \(a\) followed by the elements of \(b\), with no duplication or reversal left over.

For a second cut program \(G\), define
\[
 {\rm stepC}(G)=
 {\rm Let}\bigl(C({\rm App}(G,H(I)),T(I)),
                 {\rm append}(H(I),T(I))\bigr).
\]
On a pair consisting of the next input and the accumulated output list, it runs \(G\) on that input and prepends the newly returned list to the accumulation. Finally,
\[
 {\rm compC}(G_1,G_2)=
 {\rm Let}\bigl({\rm App}(G_1,I),
      {\rm foldF}({\rm stepC}(G_2),Q({\rm nil}),I)\bigr).
\]
After \(j\) iterations the accumulator equals
\(M_{b,j,c_j}\mathbin{\|}\cdots\mathbin{\|}M_{b,1,c_1}\),
where \(\|\) denotes concatenation. For example, two successive
lists \((a,b)\) and \((c,d)\) give \((c,d,a,b)\). Each
iteration evaluates its input exactly once. The empty accumulator
has one run of weight one. Thus induction on the first list proves
the asserted correspondence of branch occurrences, with weights
multiplied and tallies concatenated in evaluation order. Both
arguments of every pair and dynamic evaluation terminate on the
given size domain. This follows by induction on the list length,
since the only call besides the fold itself is to a cut on an
input within its size bound. The induction includes a call of
the second cut with no accepting output.

We count the primitive operations. Identity and quotation each cost \(1\); head and tail add \(1\) to their child's cost; pairing adds \(1\) to the sum of its children's costs; a conditional adds \(1\) to the condition and selected branch; a run adds \(1\) to the code expression, argument expression, and executed body's costs. For a nonempty fold step, let the body cost be \(d\) and the recursive run cost be \(t\). Direct substitution gives
\[
\begin{array}{c|c}
\text{expression}&\text{cost}\\ \hline
K&2\\
L,\ S&3\\
E,\ L'&4\\
C(E,S)&8\\
{\rm Let}(C(E,S),b)&d+10\\
C(K,C({\rm Let}(C(E,S),b),L'))&d+18\\
{\rm Run}(K,C(K,C({\rm Let}(C(E,S),b),L')))&d+t+21\\
B_b\text{ on a nonempty list}&d+t+25\\
B_b\text{ on an empty list}&7
\end{array}
\]
The initial call of \({\rm foldF}\) costs \(c_s+c_l+5\) before executing its body. Consequently the uniform bound
\[
 t({\rm foldF})\le c_s+c_l+
       \sum_{\text{list occurrences}}(d+30)+20
\]
follows from the sharper primitive count. For the identity body, its direct contribution is \(1\), so a uniform list-length bound is \(31m+20\), after separating the costs of the two supplied expressions. Two such traversals, with their quotations and call wrapper, give
\[
 t({\rm append}(a,b))\le c_a+c_b+62m+41
\]
when the first list has length \(m\). Substituting into \({\rm stepC}\) gives the bound
\[
 t({\rm stepC}(G_2))\le t_2+62P_2+70,
\]
where \(P_2\) bounds the second output length and the evaluations of the simple head and tail expressions are included. Summing this bound through the outer fold yields
\[
 t({\rm compC})\le
 t_1+P_1(t_2+62P_2+110)+100.
\]
Indeed, the first pair in \({\rm stepC}\) costs \(t_2+7\).
The two projections inside the append cost four together, and
\({\rm Let}\) adds two, giving \(t_2+62P_2+54\).
The enclosing fold costs at most thirty more per step. Its
initial and terminal overhead, including the first application
and outer \({\rm Let}\), is at most \(3+2+1+1+20=27\)
beyond \(t_1\).

The code size convention counts tree nodes. Numeral \(j\) has size \(2j+1\). In a code pair for opcode \(j\), the tag and outer pair thus
cost \(2j+2\), with an extra nil argument for a nullary
constructor and one additional pair per extra child. Hence
\[
 |Q(a)|=|a|+2,\quad |I|=5,\quad
 |H(e)|=|e|+6,\quad |T(e)|=|e|+8,
\]
\[
 |C(e,f)|=|e|+|f|+11,\quad
 |{\rm If}(e,f,g)|=|e|+|f|+|g|+14,\quad
 |{\rm Run}(e,f)|=|e|+|f|+15.
\]
Expanding the displayed syntax, with each quoted copy counted, gives
\[
\begin{array}{c|c}
\text{code}&\text{size}\\ \hline
B_b&|b|+216\\
{\rm foldF}(b,s,l)&2|b|+|s|+|l|+473\\
{\rm append}(a,b)&|a|+|b|+969\\
{\rm stepC}(G)&|G|+1062\\
{\rm compC}(G_1,G_2)&|G_1|+2|G_2|+2644.
\end{array}
\]
For instance \(|K|=11,\ |L|=21,\ |S|=19,\
|E|=27,\ |L'|=29\). The inner let has size \(|b|+74\),
the argument of the recursive run \(|b|+136\), and the run
\(|b|+162\). The conditional adds \(21+19+14\). The two
quoted occurrences of this body in the fold add \(2\cdot216\)
to its fixed wrapper of size \(41\). In particular
\[
 |{\rm compC}(G_1,G_2)|\le |G_1|+3|G_2|+3000.
\]
The extra occurrence in this last bound is slack; it is not an implicit sharing convention.

\begin{theorem}[Iterated cuts]
\label{thm:iterated-cut-compiler}
For the coefficient ring and named weights already constructed,
there are integers \(H,C_0,v_0\), with \(16\mid H\) and
\(H\ge272\), having the following property. Let \(v,\alpha,\tau,s\) be natural integers with
\[
 v\ge v_0,\qquad
 (\operatorname{lg}v)^{C_0\alpha}\le v,\qquad
 v^H\le\tau\le v^{H\alpha},\qquad sv^{48}\le\tau.
\]
There is a tree program of code size at most \(v^H\) which
cuts \((\tau,s)\) into \((v^H,v^{H-32})\), with at most
\(\lfloor\tau v^2/v^H\rfloor\) pieces and in at most
\(\lfloor\tau/v^{24}\rfloor\) steps, in the sense of
Definition~\ref{def:computation-cut}.
\end{theorem}
\paragraph{Proof outline.}
At each stage we choose the number of pieces so that the time
parameter decreases and the returned input sizes remain in the
domain of the next cut. An integer stage parameter bounds the
depth of this recursion. The finite-composition identity preserves
every branch occurrence and its weight. The explicit fold programs
then realize that composition, after which geometric sums bound
the total work and the accumulated code.

\begin{proof}
Let \(a_0,C\) be the constants of
Theorem~\ref{thm:one-cut-program}. Increase the lower bound
on \(v\) so that \(v\ge4000\) and
\(L=\operatorname{lg}v\ge100\). Set
\[
 H=16(a_0+217),\qquad
 C_0=(3C+4)(2H+2),\qquad \Lambda=L^{C+1}.
\]
We use the same one-cut programs with \(\Lambda\) in place
of \(L^C\). This changes only the permitted bounds: their
code, branches and weights are unchanged. Increasing a plainness
time bound preserves its defining inequalities, as does
increasing an output size, list length or cutter time bound.
This gives the exact identity map between the old and enlarged
cut records.

\par\medskip\noindent\textbf{The integer recursion.}\quad 
At a state \((t,s,c,q)\), where \(q\ge1\), use the
invariants
\begin{equation}\label{eq:cut-state-invariants}
 v^H\le t\le v^{H\alpha},\quad
 t\Lambda<v^H v^{64+62(q-1)},\quad
 sv^{48}\le ct,\quad c\ge1,\quad c4^q\le v.
\end{equation}
In this paragraph the one-cut range has been verified for all
times up to \(v^{H\alpha}\), and \(2\le\Lambda\le v\).
The verification for the final parameters follows below.
Since \(c\le v\le v^{48}\), the size invariant gives
\(s\le t\), so the program of
Theorem~\ref{thm:one-cut-program} applies.

We prove by induction on \(q\) that the recursion produces
a cut to time \(v^H\), with output size \(s_*\), list
bound \(P\), time \(t_*\) and code \(G\) satisfying
\begin{align}
 Pv^H&\le t(4\Lambda^2)^q,
 \label{eq:cut-induction-pieces}\\
 t_*v^{48}&\le ct(100\Lambda^3)^q,
 \label{eq:cut-induction-time}\\
 s_*v^{48}&\le cv^H(8\Lambda)^q,
 \label{eq:cut-induction-size}\\
 |G|&\le4^{q-1}(v^{a_0}+3000).
 \label{eq:cut-induction-code}
\end{align}

\par\medskip\noindent\textbf{The last cut.}\quad 
When \(t\Lambda<v^{H+64}\), put
\[
 k=\left\lfloor\frac{t\Lambda}{v^H}\right\rfloor+1.
\]
Then \(2\le k\le v^{64}\),
\(t\Lambda<kv^H\), and
\(kv^H\le t\Lambda+v^H\le2t\Lambda\).
The one-cut output time \(\lfloor t\Lambda/k\rfloor\)
is below \(v^H\), and its list bound obeys
\(k\Lambda v^H\le2t\Lambda^2\le4t\Lambda^2\).
Its time is
\(t_1=(s+\lfloor tk/v^{256}\rfloor)\Lambda\).
Since \(k\le v^{64}\),
\[
 \left\lfloor\frac{tk}{v^{256}}\right\rfloor v^{48}
 \le t,
 \qquad t_1v^{48}\le2ct\Lambda.
\]
For its output size
\(s_1=(\lfloor s/k\rfloor+
\lfloor t/v^{256}\rfloor)\Lambda\), the first term
satisfies
\[
 \left\lfloor\frac sk\right\rfloor v^{48}
 \le\frac{ct}{k}\le cv^H.
\]
The second satisfies
\(\lfloor t/v^{256}\rfloor v^{48}
\le t/v^{208}\le v^H\), because
\(t\le t\Lambda<v^{H+64}\).
Thus \(s_1v^{48}\le2cv^H\Lambda\).
The one-cut code has size at most \(v^{a_0}\).
These estimates prove all four bounds for \(q=1\), and
also for a larger allowance \(q\), since their bases are at
least one. The state invariant forces this last-cut case when
\(q=1\).

\par\medskip\noindent\textbf{A continuing cut.}\quad 
Otherwise \(q\ge2\). Take \(k=v^{63}\) and write
\[
 t_1=\left\lfloor\frac{t\Lambda}{v^{63}}\right\rfloor,
 \qquad
 s_1=\left(\left\lfloor\frac{s}{v^{63}}\right\rfloor+
            \left\lfloor\frac{t}{v^{256}}\right\rfloor\right)
             \Lambda.
\]
The lower threshold gives \(t_1\ge v^{H+1}\). Division
with remainder therefore gives
\begin{equation}\label{eq:cut-floor-sandwich}
 t_1v^{63}\le t\Lambda\le2t_1v^{63},\qquad t_1\le t.
\end{equation}
Dividing the strict upper invariant by \(v^{63}\) and then
using \(\Lambda\le v\) gives
\[
 t_1\Lambda<v^H v^{64+62(q-2)}.
\]
For the size invariant, multiply by \(v^{63}\). The two
terms satisfy
\[
 \left\lfloor\frac{s}{v^{63}}\right\rfloor
        v^{63}v^{48}\le ct,
 \qquad
 \left\lfloor\frac{t}{v^{256}}\right\rfloor
        v^{63}v^{48}\le t\le ct.
\]
After multiplication by \(\Lambda\) and use of
\eqref{eq:cut-floor-sandwich}, this proves
\(s_1v^{48}\le4ct_1\). Also
\((4c)4^{q-1}=c4^q\le v\). Thus the recursive call at
\((t_1,s_1,4c,q-1)\) satisfies every invariant.

Call its list, time, size and code bounds
\(P_2,t_2,s_2,G_2\). The first cut has list bound
\(P_1=v^{63}\Lambda\). The program
\(\operatorname{compC}(G_1,G_2)\) above evaluates it and
then the second cut once at each returned occurrence. Its
weighted identity follows from
Lemma~\ref{lem:finite-cut-composition}. Every run halts on
every bounded input: the first cut halts and returns a finite
list of inputs of size at most \(s_1\), on all of which
the second cut halts. Its tally is empty because it is the
concatenation of empty tallies.

The composed list has length at most \(P_1P_2\), and
\[
 P_1P_2v^H
 \le v^{63}\Lambda t_1(4\Lambda^2)^{q-1}
 \le t\Lambda^2(4\Lambda^2)^{q-1}
 \le t(4\Lambda^2)^q.
\]
For the time, put \(X=(100\Lambda^3)^{q-1}\). The
primitive compiler bound gives
\[
 t_*\le t_{\rm first}+P_1(t_2+62P_2+110)+100.
\]
After multiplying by \(v^{48}\), its four contributions
have the following bounds:
\[
\begin{array}{c|c}
 \text{contribution}&\text{upper bound divided by }ct\\ \hline
 t_{\rm first}v^{48}&2\Lambda\\
 P_1t_2v^{48}&4\Lambda^2X\\
 62P_1P_2v^{48}&(4\Lambda^2)^q\\
 (110P_1+100)v^{48}&2.
\end{array}
\]
The first row follows exactly as in the last-cut case. The
second uses \(t_2v^{48}\le4ct_1X\) and
\eqref{eq:cut-floor-sandwich}. For the third,
\(62v^{48}\le v^{49}\le v^H\), followed by the list
bound, suffices. For the fourth,
\[
 110v^{63}\Lambda v^{48}\le v^{113}\le v^H\le t,
 \qquad100v^{48}\le v^{49}\le t.
\]
Since \(\Lambda\ge1\) and
\(4\Lambda^2\le100\Lambda^3\), the four normalized
bounds total at most
\[
 2\Lambda^3X+4\Lambda^3X+4\Lambda^3X+2\Lambda^3X
 \le100\Lambda^3X.
\]
This proves \eqref{eq:cut-induction-time}. The smaller input
size is unchanged by composition and satisfies
\[
 s_2v^{48}\le4cv^H(8\Lambda)^{q-1}
             \le cv^H(8\Lambda)^q.
\]
Finally, the displayed code compiler bound gives
\[
 |G|\le v^{a_0}+3\cdot4^{q-2}(v^{a_0}+3000)+3000
       \le4^{q-1}(v^{a_0}+3000).
\]

\par\medskip\noindent\textbf{Admissible scales and final bounds.}\quad 
The range for \(\tau\) forces \(\alpha\ge1\). Set
\(r=H\alpha\), \(q=r+1\). From
\(L^{C_0\alpha}\le v<2^L\) and \(L\ge2\) follows
\(C_0\alpha\le L\). Since \(C_0\ge4H\), every
\(t\le v^{H\alpha}\) satisfies
\[
 4\operatorname{lg}t\le4H\alpha L\le L^2.
\]
Also \(H\ge a_0\), so every time used by the recursion
lies in the one-cut theorem's range.

The complete accumulated loss obeys
\begin{equation}\label{eq:cut-polylog-loss}
 X_0=(100\Lambda^3)^{r+1}
 \le L^{(3C+4)(H\alpha+1)}
 \le L^{C_0\alpha}\le v.
\end{equation}
The first inequality uses \(100\le L\); the second uses
\(H\alpha+1\le(2H+2)\alpha\). In particular,
\(2\le\Lambda<v\) and \(4^{r+1}\le v\).
The initial state \((\tau,s,1,r+1)\) satisfies the size
and density invariants, and
\[
 \tau\Lambda<\tau v\le v^{r+1}
                   \le v^H v^{64+62r}.
\]
Thus the proved recursion applies.

Both \((4\Lambda^2)^{r+1}\) and
\((8\Lambda)^{r+1}\) are at most \(X_0\le v\).
The four resulting bounds therefore imply
\[
 Pv^H\le\tau v\le\tau v^2,
 \qquad t_*v^{48}\le\tau v,
 \qquad s_*v^{48}\le v^{H+1}.
\]
They give \(t_*\le\tau/v^{24}\) and
\(s_*\le v^{H-32}\) after cancelling positive powers
of \(v\). Since \(P,t_*\) are integers, their rational
upper bounds give the stated floors. The code satisfies
\[
 |G|\le4^r(v^{a_0}+3000)
 \le v(v^{a_0}+v)
 \le2v^{a_0+2}\le v^{a_0+3}\le v^H.
\]
The finite composition identity and the plainness statements
were preserved at every recursion call, so these numerical
enlargements prove every claimed clause.
\end{proof}

\section{Exact budgets for named constants}
\label{sec:budget-interpreter}

We realize the coefficients in \cite[Lemma~K.4]{Anthropic2026}
by a program that never issues a named use. Instead it carries a
trie of remaining multiplicities. This makes the coefficient a
plain computation to which the cut theorem applies.

A run has a weight in \(A\) and a finite ordered tally of
names. For a table \(\lambda\) in a commutative \(A\)-algebra,
its interpreted weight is its original weight, mapped into the
algebra, times the product of the named entries. Let \(L\)
be a finite binary trie of named entries, with \(Q_L\) nodes
and height \(\eta_L\). Empty trie positions count as nodes
but carry no name. Measure the height of a constant trie by
the maximum number of edges from the root to a leaf or an empty
position, with height zero for a single node. For the interpreter
we allow one extra unit for the terminal node and count the
counter digits as well.

We separate the ordered control path from the multiplicities of its
named uses. The value identity uses the finite-series operations of
\cite[pp.~5--7, 11--13, 16--17]{DrosteKuich2009Read}, under the
abelianization and coefficient maps displayed below. The operational
invariant is that each
successive subcall receives the remaining-budget trie from its
predecessor. The program realizes the filtered weights and
time bound of \cite[Lemma~K.4 and \texttt{Paper/Postpone.lean},
lines~30--56]{Anthropic2026}.

A budget replaces each named leaf by a word of \(J\) bits,
least significant bit first. Its value is the integer
\(\sum_{j<J}b_j2^j\). A budget trie has three kinds of
nodes: empty, a leaf with a bit word, and a binary node. Encode
them by
\[
 \operatorname{enc}(\varnothing)=\mathrm{nil},\qquad
 \operatorname{enc}(w)=C(\mathrm{nil},\operatorname{bits}(w)),
 \qquad
 \operatorname{enc}(l,r)=C(C(\operatorname{enc}(l),
                              \operatorname{enc}(r)),\mathrm{nil}).
\]
Here \(C\) denotes pairing of data trees. Count a leaf with
\(J\) digits as \(J+1\) nodes and height \(J+1\).
Then the budget has at most \(Q_L(J+1)\) nodes and height
at most \(\eta_L+J+1\), and its tree encoding has size at
most four times its node count. The latter follows by induction:
a bit list has size at most \(4J+1\), a leaf adds two nodes,
and a binary budget node adds three.

Decrementing a named budget follows its path, rejects a missing
name or a zero counter, and otherwise subtracts one using the
binary borrow rule. A successful decrement preserves the trie
shape and every counter length. After a tally \(b\) has been
processed, all counters are zero exactly when each name occurred
its prescribed number of times. This follows by induction on
the tally, since each successful decrement lowers just the
corresponding integer by one.

We specify the interpreter's finite implementation to obtain
uniform numerical bounds. Use the tree-expression notation of
Section~\ref{sec:repeated-cuts}, and write \(U(e)\) for
the primitive which appends the name produced by \(e\) to
the tally. Its cost is one plus the cost of \(e\), and its
code size is \(|e|+22\).

A program expression \(q\) has an encoded data tree
\(\operatorname{code}(q)\). A raw program tree \(d\)
is executed using its decoder \(\operatorname{decode}(d)\).
Induction on the eleven constructors gives the exact identity
\[
 \operatorname{decode}(\operatorname{code}(q))=q:
\]
the encoded unary tag selects the same constructor, and its
encoded children decode to the original children by induction.
In the budget instances below, \(p\) is the original raw
program tree, retained unchanged. Its execution means the
execution of \(\operatorname{decode}(p)\).

\subsection{Counter primitives}

The decrement program for a bit word receives its own code and
the word. Its body is
\[
 \mathrm{DW}=\operatorname{If}\bigl(T(I),
  \operatorname{If}\bigl(H(T(I)),
    C(Q(\mathrm{nil}),T(T(I))),
    C(Q(1),\operatorname{Run}(H(I),C(H(I),T(T(I)))))\bigr),
  \mathrm{fail}\bigr).
\]
The datum \(1\) is the nonempty bit tree
\(C(\mathrm{nil},\mathrm{nil})\). On a leading one it
replaces that digit by zero in twelve primitive steps. On a
leading zero it writes one and recurses on the remaining digits,
with eighteen additional steps. The empty word rejects. Thus a
successful decrement of a \(J\)-bit counter costs at most
\(20J\), and every decrement halts.

For decrementing a whole trie, the environment is
\((d,(n,t))\), where \(d\) is the code of this decrement
program, \(n\) is the name and \(t\) is the encoded trie.
The following finite control gives a complete tree-expression
expansion rule. The tests are evaluated in the order shown.
\[
\begin{array}{c|l}
 \text{test}&\text{operation}\\ \hline
 T(T(I))=\mathrm{nil}&\text{reject}\\
 H(T(T(I)))\ne\mathrm{nil}&
   \text{require }H(T(I))\ne\mathrm{nil};
       \text{ follow its first bit}\\
 H(T(T(I)))=\mathrm{nil}&
   \text{require }H(T(I))=\mathrm{nil};
       \text{ call }\mathrm{DW}\text{ on }T(T(T(I))).
\end{array}
\]
In the binary-node case the left and right subtries are
\(H(H(T(T(I))))\) and \(T(H(T(T(I))))\); the remaining
name is \(T(H(T(I)))\). The recursive call is
\[
 \operatorname{Run}\bigl(H(I),
    C(H(I),C(T(H(T(I))),\text{chosen subtrie}))\bigr).
\]
Rebuild the binary node by pairing that result with the unchanged
other subtrie, then pairing with a quoted nil. In the leaf case
rebuild by pairing a quoted nil with the word returned by
\(\mathrm{DW}\). These instructions use only the displayed
primitive expressions and finite conditionals.

On a successful binary-node step, the four tests cost
\(4+5+4+5=18\), the recursive-call wrapper costs
\(16\), and the unchanged child and rebuilding cost
\(8\), for a total of \(42\) beyond the recursive call.
At a leaf the tests and wrapper cost \(23\), besides the
word decrement. Thus the trie decrement \(\mathrm{DC}\)
costs at most \(60\eta\), where \(\eta\) is the budget
height. In these tests the name is the raw output tree of the simulated
subprogram. Its next bit is the nonemptiness of its head, and its
remaining word is the path of its tail, exactly as in
Section~\ref{sec:weighted-universal}. No conversion of the whole
tree to a word is necessary. A missing child, an exhausted path at
a binary node, and a nonempty path at a leaf all reject. Every
rejection halts since the finite trie or the bit word shortens on
each recursive call.

A zero-word test uses the same word recursion, rejecting a one
and continuing past a zero. The empty case costs four and each
zero costs sixteen, so its successful cost is at most
\(20J+5\). A zero-trie test \(\mathrm{AZ}\) recurses on
both children of a binary node and calls this zero-word test
at a leaf. Using the same encoded fields, the binary-node
overhead is \(28\) and the leaf overhead is \(14\).
Here the trie environment is \((d,t)\). The tests on \(T(I)\)
and \(H(T(I))\) use seven steps together on a nonempty node.
A recursive call on either child \(z\) uses
\(\operatorname{Run}(H(I),C(H(I),z))\), of overhead ten.
Pairing the two calls gives \(7+10+10+1=28\).
At a leaf, calling the quoted word test on \(T(T(I))\),
with its own code as first field, adds seven to the two tests.
The empty case costs four. Induction therefore gives successful
cost at most \(40N_t\), where \(N_t\) counts the budget
nodes and digits. These tests are total on every finite budget.

\subsection{The evaluator with remaining budgets}

Its environment is \((i,(f,(x,t)))\), containing its own
code, the program tree, the argument and the budget. Define
the following field expressions:
\[
 F=H(T(I)),\quad X=H(T(T(I))),\quad S=T(T(T(I))),
 \quad O=H(F),\quad A_f=T(F).
\]
For any expression \(b\) giving an environment, use the
same symbols with argument \(b\) for the corresponding field
expressions. Define a recursive-call expression by
\[
 R(b,a,x,s)=\operatorname{Run}
       \bigl(H(b),C(H(b),C(a,C(x,s)))\bigr).
\]
If the costs of its four arguments are
\(k_b,k_a,k_x,k_s\), this adds
\(2k_b+k_a+k_x+k_s+6\) to the recursive evaluation cost.
This formula follows by counting its two appearances of
\(H(b)\), its three pair constructors and its run constructor.

The two saved-call expressions are
\[
 C_1=C(I,R(I,H(A_f),X,S)),
\]
\[
 C_2=C\bigl(I,R(H(I),T(A_f(H(I))),X(H(I)),T(T(I)))\bigr).
\]
The first returns the old environment together with the first
result and its remaining budget. The second keeps that data
and evaluates the second subprogram on the original argument
with the updated budget. Their overheads are respectively
\(23\) and \(26\). More explicitly, on
\(e=(i,(f,(x,t)))\), write \((y_1,t_1)\) for the first
recursive result and \((y_2,t_2)\) for the second. The two
successive environments are
\[
 (e,(y_1,t_1)),\qquad ((e,(y_1,t_1)),(y_2,t_2)).
\]
In the first of these, \(X(H(I))\) retrieves \(x\) while
\(T(T(I))\) retrieves \(t_1\). The second call therefore
receives the original argument and the residual budget. In the
last environment a pair must return \(((y_1,y_2),t_2)\) and
a dynamic evaluation must execute \(y_1\) on \(y_2\) with
budget \(t_2\). This explains why neither of the saved records
can yet be discarded.

Dispatch on the eleven possible unary opcode lengths. This is
implemented by a list of nested conditionals which test \(O\),
then \(T(O)\), and so on, and reject after eleven nonempty
tails. Its cost is at most
\(11(4+11+1)=176\). The following table specifies each
selected body. In the table, every result is a pair consisting
of the simulated output and its remaining budget.
\[
\begin{array}{c|l|r}
 \text{construct}&\text{body}&
       \begin{array}{c}\text{overhead beyond}\\\text{recursive costs}\end{array}\\ \hline
 \text{quote}&C(A_f,S)&9\\
 \text{argument}&C(X,S)&9\\
 \text{head}&\operatorname{Let}(R(I,A_f,X,S),C(H(H(I)),T(I)))&28\\
 \text{tail}&\operatorname{Let}(R(I,A_f,X,S),C(T(H(I)),T(I)))&28\\
 \text{pair}&\begin{aligned}[t]&\operatorname{Let}(C_1,\\&\quad\operatorname{Let}(C_2,C(C(H(T(H(I))),H(T(I))),T(T(I)))))\end{aligned}&65\\
 \text{conditional}&\text{the branch expression below}&54\\
 \text{run}&\begin{aligned}[t]&\operatorname{Let}(C_1,\\&\quad\operatorname{Let}(C_2,R(H(H(I)),H(T(H(I))),H(T(I)),T(T(I)))))\end{aligned}&75\\
 \text{guess}&C(\mathrm{guess},S)&6\\
 \text{fail}&\mathrm{fail}&\text{no accepting run}\\
 \text{weight}&\operatorname{Let}(R(I,A_f,X,S),
              C(\operatorname{weight}(H(I)),T(I)))&28\\
 \text{use}&\begin{aligned}[t]&\operatorname{Let}(R(I,A_f,X,S),\\&\quad C(Q(\mathrm{nil}),\\&\qquad\operatorname{Run}(Q(\operatorname{code}\mathrm{DC}),C(Q(\operatorname{code}\mathrm{DC}),I))))\end{aligned}&29+60\eta.
\end{array}
\]
The conditional body is
\[
 \begin{gathered}
 \operatorname{Let}\bigl(C_1,\\
 \operatorname{If}\bigl(H(T(I)),\\
 R(H(I),H(T(A_f(H(I)))),X(H(I)),T(T(I))),\\
 R(H(I),T(T(A_f(H(I)))),X(H(I)),T(T(I)))\bigr)\bigr).
 \end{gathered}
\]
For the pair and run rows the two lets and saved calls contribute
\(2+23+2+26=53\). The final reconstruction costs twelve in the
pair case and the last recursive wrapper costs twenty-two in
the run case. In the conditional row the first let and saved
call cost twenty-five, the test four and the selected wrapper
twenty-five. The use row adds \(2+20+7\) before charging the
decrement. The recursive code in these finite expressions is
read from the environment.
The quoted expressions \(\mathrm{DW}\), \(\mathrm{DC}\)
and \(\mathrm{AZ}\) were defined first.

Let \(\mathrm{IF}\) be this dispatcher. Induction on the
finite evaluation tree of the original program proves that its
accepting runs correspond, in order, to the original accepting
runs for which the budget decrements all succeed. The simulated
output and the residual budget are exactly as specified. In
the pair and run cases, the saved-call expressions pass the
updated budget to the next evaluated subprogram; in the run
case the third recursive call uses the program code and argument
just returned. In the conditional case only the chosen branch
is evaluated. A use changes only its indicated counter and emits
an empty tally. A weight performs the original multiplication
in \(A\). Thus every retained branch has its original weight
and an empty tally. Failures remove precisely the branches with
an invalid decrement. For termination the induction is on the original evaluation
derivation, with the claim quantified over every initial budget
of the stated shape. The original pair and run rules supply
terminating derivations for both immediate subprograms, even
when the first has no accepting run. Whenever the first saved
call succeeds, the induction hypothesis for the second applies
to its residual budget. Every successful pair of outputs in a
run is also an original pair of outputs, so the original
derivation supplies the needed third subderivation. If a
saved call has no output, the enclosing let has a terminating
quoted code and a terminating argument with no accepting pair
on which to invoke its body. The dispatch tests, projections,
decrements and final zero checks themselves terminate.

Successful decrements preserve budget height. The displayed
per-construct bounds, including the dispatcher, are at most
\[
 M(\eta)=1000+100\eta.
\]
Since the original evaluation cost is one plus the costs of
its evaluated subprograms, the same induction gives interpreter
cost at most \(M(\eta)\) times the original accepting cost.

To require that every counter has been used up, apply the
zero-trie test to the residual budget. The complete fixed wrapper
is the expression
\[
 W=\operatorname{Let}\bigl(
 C(Q(\operatorname{code}\mathrm{AZ}),
   T(\operatorname{Let}(C(Q(\operatorname{code}\mathrm{IF}),I),
                        \mathrm{IF}))),\mathrm{AZ}\bigr).
\]
The outer let, pair and quotation, tail projection, inner let
and inner pair of a quotation and \(I\) add
\(2+1+1+1+2+3=10\) steps, for which we allow \(40\).
The final test
costs at most \(40N_t\). Its output is immaterial to its
sum of accepting weights.

\begin{proposition}[Exact-budget decomposition]
\label{prop:exact-budget-decomposition}
For a finite halting computation of the raw program tree \(p\)
on \(x\), whose
accepting runs have cost at most \(T<2^J\) and names in
the trie \(L\), let
\[
 z_e=C(\operatorname{code}W,C(p,C(x,\operatorname{enc}(e))))
\]
for every \(J\)-bit leaf-budget vector \(e\). Each
\(z_e\) is plain within
\begin{equation}\label{eq:budget-wrapper-time}
 (1000+100(\eta_L+J+1))T+40Q_L(J+1)+40
\end{equation}
steps, and its size is at most
\begin{equation}\label{eq:budget-wrapper-size}
 |W|+|p|+|x|+4Q_L(J+1)+3.
\end{equation}
Its accepting branch weights are those of exactly the runs
whose tally has multiplicity vector \(e\). Consequently
\begin{equation}\label{eq:exact-budget-identity}
 \operatorname{val}_{\lambda}(p,x)
   =\sum_e\left(\prod_a\lambda_a^{e_a}\right)
             \operatorname{sum}(z_e).
\end{equation}
\end{proposition}
\begin{proof}
The wrapper proof establishes halting, weight preservation,
empty tallies and the exact counter test. The budget height and
node bounds give \eqref{eq:budget-wrapper-time}; the three
instance pairs and the budget encoding give
\eqref{eq:budget-wrapper-size}. Every accepting run has at
most \(T\) tally entries, since a use costs one step. Its
per-name multiplicities are therefore all below \(2^J\),
and have unique \(J\)-bit encodings. It is retained for
exactly that one vector. Its named product is the factor
\(\prod_a\lambda_a^{e_a}\). Partitioning the finite list
of accepting branches by this unique vector proves the identity,
including repeated branches, zero weights and empty tallies.
\end{proof}

\paragraph{Relation to weighted series.}
Give every finite run its ordered word of named uses and its weight.
The resulting finite noncommutative polynomial maps to
\(\sum_b w_bX^{\nu(b)}\) by sending each named-use letter to its
commuting tally variable. This is the abelianization homomorphism
for the finite-series operations in
\cite[pp.~5--7, 11--13, 16--17]{DrosteKuich2009Read}.
The exact-budget value is then the linear coefficient map
\([X^e]\); multiplication is handled by convolution over the
budget vectors, exactly as in the proof.

\subsection{Generating the coefficient of a budget}

A constant trie \(K\) with \(Q\) nodes and height
\(\eta\) is expanded by replacing a leaf \(\xi\) with
the comb of powers \(\xi^{2^i}\), \(0\le i<B\).
The power name appends \(1^i0\) to the original leaf path.
The expanded trie has at most \(Q(2B+1)\) nodes and height
at most \(\eta+B\): a comb has exactly \(2B+1\) nodes,
and the two claims then follow by induction on \(K\).

For a name \(a\), the program
\[
 g_a=\operatorname{If}(\mathrm{guess},
                 C(U(Q(\operatorname{bits}(a))),Q(\mathrm{nil})),
                 Q(\mathrm{nil}))
\]
returns bit zero with cost three and empty tally, or bit one
with cost six and tally \((a)\). Its weight in \(A\)
is one in both cases. To guess a counter for \(\xi^{2^i}\),
pair the \(J\) such bit programs with names
\(\operatorname{path}(\xi)1^{\nu(i+j)}0\),
\(0\le j<J\), followed by nil. Here the prescribed
integer map \(\nu\) satisfies
\(\xi^{2^{\nu(i+j)}}=\xi^{2^{i+j}}\).
Thus its named product is \((\xi^{2^i})^{e_i}\).

Reproduce the expanded budget trie using
\(C(Q(\mathrm{nil}),\text{counter})\) at a leaf,
\(C(C(\text{left},\text{right}),Q(\mathrm{nil}))\)
at a binary node, and \(Q(\mathrm{nil})\) at an empty
position. There is exactly one branch for every complete budget
vector, with the correct product of powers. With
\(N_B\) the expanded trie size, its time is at most
\begin{equation}\label{eq:budget-generator-time}
 (8J+10)N_B.
\end{equation}
Indeed, pairing successive bit programs costs at most eight
per bit, a leaf wrapper costs two, and a binary-node wrapper
costs three; induction on the trie gives the displayed bound.

If \(\nu(i+j)\le M\), every name has length at most
\(\eta+M+1\), and its bit-tree size is at most
\(4(\eta+M+1)+1\). Expanding the constructors above gives
the one-bit code size \(|\operatorname{bits}(a)|+72\).
Each digit's outer list pair adds eleven. The resulting
counter code, for a prefix of length \(d\), has size at
most \(J(4(d+M)+100)+4\). A comb layer adds thirty-nine
nodes and a binary trie layer adds twenty-five; these are
absorbed by one further factor \(4(d+M)+100\). Induction
therefore gives the complete generator bound
\begin{equation}\label{eq:budget-generator-size}
 |g|\le N_B(J+1)(4(\eta+M)+100).
\end{equation}
For the code count, a guess has size \(17\), the true
branch has size \(|\operatorname{bits}(a)|+38\), and the
false branch has size \(3\). Adding the conditional's \(14\)
gives the claimed \(72\). A leaf wrapper contributes \(11+3\)
and a binary wrapper \(11+11+3\), giving \(39\) for the two
together at a comb step.

For scale transfer use \(\nu(i+j)=i+j\) and
\(M=B+J\). For a finite ring use its simultaneous
repeated-squaring reduction and a common bound for its image.

\section{Passing from one computation scale to larger scales}
\label{sec:scale-transfer}

The scale change of \cite[Proposition~K.5]{Anthropic2026}
uses a program \(p\) known to halt only on plain inputs.
We first construct an instance containing its code. The cutter
can act on this instance even when executing \(p\) would
diverge. This distinction gives termination on the input needed
for diagonalization.

Fix the coefficient ring and the finite named weights of
Theorem~\ref{thm:iterated-cut-compiler}, and write its constant
\(H\) as \(16h\). Thus \(h\ge17\). All scale parameters,
time bounds, trie sizes and exponents below are nonnegative
integers. Recall that \(u<2^{\operatorname{lg}u}\) for \(u\ge1\).

An accelerator at scale \(u\) consists of a code \(D\), a
finite trie \(K\) with entries in a commutative \(A\)-algebra, and
an integer \(B\). In \(\operatorname{val}_K\) a use of the
path of a leaf \(\xi\) followed by \(1^i0\) contributes
\(\xi^{2^i}\). The code has two properties. On every input
\(z\) with \(|z|\le u^{H-32}\), all its runs halt, its
accepting runs cost at most \(u^{H-16}\), and every name in
such a run is an expanded power name of \(K\) of index less
than \(B\). On every such \(u^H\)-plain input, its
interpreted value is the image of \(\operatorname{sum}(z)\).
We also use programs satisfying these two assertions with another
accepting-time bound, and programs for which the halting, cost and
name assertions are required only on the short plain inputs.
We call the latter programs preliminary evaluators. These are
explicit properties of the finite computation; no time
bound on a rejected branch is inferred from them.

Let \(Q\) and \(\eta\) be the node count and height of
\(K\). The universal program
\[
 U=\operatorname{Run}(H(I),T(I))
\]
is a preliminary evaluator at every scale with the enlarged
time allowance \(u^H+5\). On an instance
\(z=(p,x)\), it executes \(p\) on \(x\). Its wrapper
cost is five, its tally is the tally of that execution, and its
branch weights are unchanged. Thus a plain time bound \(T\)
becomes \(T+5\). This is the initial program for the finite
iteration below.

The fixed-scale accelerator becomes useful at a larger scale after
exact budgets turn a preliminary evaluation into a plain instance.
The cut theorem divides that instance into inputs within the
accelerator's size domain. This pays for the budget overhead while
reducing the time exponent by eight. Iterating the same transformation
keeps the constant trie fixed. Halting follows from the cutter's and
accelerator's size guarantees before the value identity is used.

\subsection{The program for one round}

For a raw code tree \(d\) and an argument expression \(e\),
write
\[
 \operatorname{AppCode}(d,e)=\operatorname{Run}(Q(d),e).
\]
For a constructed program expression \(q\), the earlier
notation is
\(\operatorname{App}(q,e)=
\operatorname{AppCode}(\operatorname{code}(q),e)\).
The identity
\(\operatorname{decode}(\operatorname{code}(q))=q\)
proved in the budget section explains this application. Raw
codes such as \(D,G,p\) are quoted as their actual data
trees, with their original sizes.

For a fixed code \(D\), define the list program
\[
 \operatorname{LP}_D=
 \operatorname{If}\!\left(T(I),
  C\!\left(\operatorname{AppCode}(D,H(T(I))),
    \operatorname{Run}(H(I),C(H(I),T(T(I))))\right),
  Q(\mathrm{nil})\right).
\]
Its argument is \((\operatorname{code}\operatorname{LP}_D,L)\).
A nonempty step applies \(D\) to the head of \(L\) and
recurses on the tail; it pairs the two outputs. The recursive
code is read from the argument. Each list occurrence receives
its own independent run of \(D\). If the list has \(m\)
entries, the value is therefore the product of their \(D\)-values.
This assertion follows by induction on \(m\), using finite
distributivity at each step. The empty list has one branch with
weight one. Zero weights and repeated entries are retained.

The nonempty step has eighteen primitive steps besides the two
executed bodies, and the empty step has four. Indeed the test
costs three including the conditional, the first application
adds five, the tail application nine and the pair one. The
empty case adds only a quotation. Even if the head has no
accepting run, termination of the tail follows by induction,
as required by the pair rule. Thus, for accepting
\(D\)-runs of cost at most \(t_D\),
\[
 t(\operatorname{LP}_D)\le(t_D+30)m+10.
\]
The code-size identities from Section~\ref{sec:repeated-cuts}
give
\[
 |\operatorname{LP}_D|=|D|+146.
\]

For a program expression \(f\) and a budget generator \(g\),
put
\[
 Z(f,g)=C(Q(\operatorname{code}W),C(f,C(I,g))),
\]
where \(W\) is the exact-budget wrapper of
Proposition~\ref{prop:exact-budget-decomposition}. In particular,
\(Z(Q(p),g)\) returns the instance \(z_e(p,z)\) without
executing \(p\). Its accepting cost is at most \(t_g+6\),
and its code size is
\[
 |W|+|p|+|g|+42.
\]
For a cutter \(G\) define
\[
 \mathcal S(D,G,p,g)=
 \operatorname{App}\!\left(\operatorname{LP}_D,
 C\!\left(Q(\operatorname{code}\operatorname{LP}_D),
       \operatorname{AppCode}(G,Z(Q(p),g))\right)\right).
\]
It guesses the exact budgets, forms the corresponding budget
instance, cuts it, and applies \(D\) to each returned instance.
If the cutter costs at most \(t_G\) and returns at most
\(P\) instances, the syntax gives
\begin{align}
 t(\mathcal S)&\le t_g+t_G+(t_D+30)P+30,
 \label{eq:scale-step-time}\\
 |\mathcal S|&=2|D|+|G|+|p|+|g|+|W|+381\\
 &\le2|D|+|G|+|p|+|g|+|W|+1500.
 \label{eq:scale-step-size}
\end{align}
For the time count, forming the instance costs six beyond the
generator, the cutter application adds two, and the outer pair
and application add four. Adding the list's terminal allowance
of ten gives twenty-two, bounded by the displayed thirty. For
the size count, substitution of \(|\operatorname{LP}_D|=|D|+146\)
into the two quoted copies gives
\(2\cdot146+42+17+11+2+17=381\). Here each application of
quoted code adds \(15+2=17\), and the intermediate argument
pair and its extra quotation contribute \(11+2\).

The generator is the explicit program of
Section~\ref{sec:budget-interpreter}, with the map
\(\nu(j)=j\). A budget for the power of index \(i\),
with a one in digit \(j\), requests the power of index
\(i+j\). Its interpreted product is exactly
\((\xi^{2^i})^{e_i}\). Its names have power indices less
than \(B_p+J\), where \(B_p\) is the old program's power
bound. The final program consequently has power bound
\(\max(B_p+J,B)\).

On a short plain input and for each fixed budget, the cut
identity and the list-product
identity show that the contribution of the new program is
\[
 \lambda^e\sum_b w_b\prod_{y\in L_b}
               \operatorname{val}_K(D,y).
\]
The exact-budget proposition makes each
\(z_e(p,z)\) plain; the cut makes all its returned instances
plain at the base scale; the accelerator's correctness then
replaces each factor by the corresponding plain sum. The two
finite identities give \(\operatorname{val}_K(p,z)\).
Every morphism on coefficients here is the given algebra map,
applied to the displayed finite sums and products.

There is a separate all-input termination argument. Even when
\(p\) does not halt on \(z\), the generator and construction
of \(z_e(p,z)\) halt. The cutter halts on all inputs within
its size bound and returns only instances within the base
accelerator's size bound. The list is finite, and every such
accelerator call halts. Hence \(\mathcal S\) halts on all
short inputs. This argument precedes, and does not use, the
plain-input value identity.

\subsection{Bounds for one round}

Fix a base scale \(u\), a target exponent \(\alpha\ge5\),
and a base accelerator with
\(Q,|D|\le u^{h\alpha}\). Let the current preliminary
evaluator \(p\) at target scale \(u^\alpha\) have cost
\(u^{e+8}\), code size at most \(u^{4h\alpha}\), and
power bound \(B_p\). In the finite iteration below its
parameters satisfy
\begin{equation}\label{eq:scale-round-parameters}
 \begin{gathered}
 u^{e+8}<2^J,\qquad
 \eta+B_p+J+1\le X,\qquad X\ge10,\qquad1000X^3\le u,\\
 e\ge\alpha(H-32)+40,\qquad e+9\le H(2\alpha).
 \end{gathered}
\end{equation}
We enlarge the fixed lower scale once so that
\[
 u\ge |U|+|W|+2000.
\]
Apply Theorem~\ref{thm:iterated-cut-compiler} with parameters
\[
 \tau'=u^{e+9},\qquad
 s'=u^{\alpha(H-32)+1},\qquad 2\alpha.
\]
Its lower time condition follows from \(H\le e+9\);
its upper condition is in \eqref{eq:scale-round-parameters};
and its density condition is the exact exponent comparison
\[
 \alpha(H-32)+1+48\le e+9.
\]
The logarithmic scale condition for \(2\alpha\) is
verified for the whole iteration below.

The expanded trie for \(B_p\) has node count
\(N_B\le Q(2B_p+1)\le2QX\). A convenient common
bound, valid for every nonnegative integer \(c\) with
\(cX^2\le1000X^3\), is
\begin{equation}\label{eq:scale-trie-template}
 N_B(cX)\le2u^{h\alpha+1}.
\end{equation}
It follows simply by multiplication of
\(N_B\le2QX\), \(Q\le u^{h\alpha}\), and
\(cX^2\le u\).

Set \(\mathrm M(X)=1000+100X\). Since \(X\ge10\),
\(\mathrm M(X)+2\le1000X^3\le u\).
The budget proposition bounds each accepting run of a plain
instance by
\[
 \mathrm M(X)u^{e+8}+40N_B(J+1)+40\le u^{e+9}.
\]
For the last inequality, each of the last two summands is at
most \(u^{e+8}\), by \eqref{eq:scale-trie-template} and
\(h\alpha+2\le e+8\). Its size is at most
\[
 |W|+|p|+|z|+4N_B(J+1)+3
 \le4u^{\alpha(H-32)}\le s'.
\]
Indeed \(|W|+3\), \(|p|\), \(|z|\), and
\(4N_B(J+1)\) are separately at most
\(u^{\alpha(H-32)}\). Here
\(4h\alpha\le\alpha(H-32)\) and
\(h\alpha+2\le\alpha(H-32)\), since \(h\ge17\).

The cutter has code size at most \(u^H\), accepting
time at most \(u^{e-15}\), and list length at most
\(u^{e+11-H}\). The exponents are nonnegative by
\eqref{eq:scale-round-parameters}. The generator has bounds
\[
 t_g\le(8J+10)N_B\le2u^{h\alpha+1},\qquad
 |g|\le14X^2N_B\le2u^{h\alpha+1}.
\]
For the second bound,
\((J+1)(4(\eta+B_p+J)+100)\le X(4X+100)\le14X^2\).
Use \eqref{eq:scale-trie-template} with \(c=14X\);
\(14X^3\le1000X^3\). For the first use \(c=9\)
and \(8J+10\le9X\).

Each of the four summands in \eqref{eq:scale-step-time}
is at most \(u^{e-1}\). For the list term, specifically,
\[
 (u^{H-16}+30)u^{e+11-H}
 \le31u^{e-5}\le u^{e-4}\le u^{e-1}.
\]
For the generator use \(h\alpha+2\le e-1\); for
the constant use \(u\ge2000\). Since \(u\ge4\),
their sum is at most \(u^e\). The new program is therefore
an evaluator at the target scale, with all-input halting,
accepting time \(u^e\), and power bound
\(\max(B_p+J,B)\).

Finally, \eqref{eq:scale-step-size} gives
\begin{equation}\label{eq:scale-round-size}
 |p'|\le |p|+u^{h\alpha+2}+u^{H+1}.
\end{equation}
To see the numerical absorption directly, bound the two copies
of \(D\) and the generator together by
\(2u^{h\alpha}+2u^{h\alpha+1}\le4u^{h\alpha+1}
\le u^{h\alpha+2}\). Bound the cutter and
\(|W|+1500\) by \(2u^H\le u^{H+1}\).

\begin{proposition}[Scale transfer]
\label{prop:scale-transfer}
For each fixed nonnegative integer \(k\), the cut constants
give constants \(C_*,u_*\) and the explicit program
transformation above. Its input data are an accelerator at
scale \(u\ge u_*\), an integer \(\alpha\ge5\), and
the bounds
\[
 (\operatorname{lg}u)^{C_*\alpha}\le u,
 \qquad Q,|D|\le u^{h\alpha},
 \qquad B,\eta\le(\alpha\operatorname{lg}u)^k.
\]
Its output uses the same constant trie and has all-input
halting at scale \(u^\alpha\), the same plain-input
values, and the bounds
\begin{equation}\label{eq:scale-transfer-output}
 t'\le(u^\alpha)^{H-17},\qquad
 |D'|\le(u^\alpha)^{4h},\qquad
 B'\le B+51h\alpha^2\operatorname{lg}u.
\end{equation}
\end{proposition}
\paragraph{Proof outline.}
The one-round construction above removes eight powers of \(u\)
from the time bound. We apply it \(3\alpha\) times, using one
allowance \(X\) for all counter and name lengths; the code grows
additively at each round.

\begin{proof}
Let \(C_0\) be the constant of Theorem~\ref{thm:iterated-cut-compiler} and set
\[
 C_*=2C_0+6(k+3)+4.
\]
Choose the fixed lower scale so that all earlier thresholds hold
and \(\ell=\operatorname{lg}u\ge1001+100h\). Put
\[
 J=(H\alpha+1)\ell,\qquad
 X=B+(3\alpha+1)(J+1)+\eta+10.
\]
Then \(u^{H\alpha+1}<2^J\). Furthermore
\[
 (3\alpha+1)(J+1)
 \le72h(\alpha\ell)^2
 \le72h(\alpha\ell)^{k+3},
\]
and therefore
\[
 X\le(12+72h)(\alpha\ell)^{k+3}
 \le\ell(\alpha\ell)^{k+3}.
\]
Since \(\alpha\le2^\alpha\le\ell^\alpha\),
\(\alpha\ell\le\ell^{\alpha+1}\). It follows that
\[
 1000X^3
 \le\ell^{4+3(\alpha+1)(k+3)}
 \le\ell^{[6(k+3)+4]\alpha}\le u.
\]
The penultimate exponent inequality uses \(\alpha\ge1\).
The same assumed logarithmic bound gives
\(\ell^{C_0(2\alpha)}\le u\), exactly the condition
of the cut theorem for every round.

Starting with \(p_0=\operatorname{code}(U)\), perform
\(3\alpha\) rounds, storing each constructed expression's
code as \(p_{n+1}\).
At stage \(n\), \(0\le n\le3\alpha\), the invariants are
\begin{align*}
 f_n&=H\alpha+1-8n,\\
 t_n&\le u^{f_n},\qquad B_n=B+nJ,\\
 |p_n|&\le u+n\bigl(u^{h\alpha+2}+u^{H+1}\bigr).
\end{align*}
At stage zero, \(u^{H\alpha}+5\le u^{H\alpha+1}\)
and \(|U|\le u\), so all three assertions hold for the
universal preliminary evaluator. After the first round, every
program also has all-input halting in the target size domain.

For the next round choose \(e=f_{n+1}\). It obeys
\[
 e\ge\alpha(H-24)+1
 \ge\alpha(H-32)+40,
 \qquad e+9\le2H\alpha.
\]
The middle comparison is \(8\alpha+1\ge40\).
Also \(\eta+B_n+J+1\le X\), and
\(u^{e+8}\le u^{H\alpha+1}<2^J\).
Thus all the displayed one-round checks apply. The new power
bound is exactly bounded by \(B+(n+1)J\), because
\(\max(B+nJ+J,B)=B+(n+1)J\).

The code bound needed at each round holds uniformly. We have
\(n\le3\alpha\le X\le u\), and
\[
 \begin{split}
 u+n(u^{h\alpha+2}+u^{H+1})
 &\le u+u^{h\alpha+3}+u^{H+2}\\
 &\le3u^{4h\alpha-1}\le u^{4h\alpha}.
 \end{split}
\]
The exponent comparisons use \(\alpha\ge5\) and
\(H=16h\); in particular \(H+2\le4h\alpha-1\).
This closes the induction.

At its last stage,
\[
 f_{3\alpha}=\alpha(H-24)+1
 \le\alpha(H-17),
\]
and
\[
 3\alpha J
 =3\alpha(H\alpha+1)\ell
 \le51h\alpha^2\ell.
\]
Together with the code invariant these are
\eqref{eq:scale-transfer-output}. The construction and the
finite identities already proved give the operational and value
assertions.
\end{proof}

\subsection{A sequence of scales with a fixed constant trie}

We record the exact iteration needed for exclusion. The usual
size bound \(s\) on accelerator data means
\[
 Q,|D|\le s,\qquad
 \eta\le\beta^2,\qquad B\le\beta^3,
 \qquad \beta=\operatorname{lg}(\max(u^H,s)).
\]
Use the scale-transfer constants with \(k=4\), and increase
the fixed lower scale so that
\[
 (\operatorname{lg}w)^{5C_*}\le w
 \quad\text{for all larger }w,
 \qquad \operatorname{lg}u\ge C_h+1,
 \qquad C_h=100000h^3.
\]
Such a threshold exists: writing \(w=2^x\), every fixed
power of \(x+1\) divided by \(2^x\) tends to zero. This
follows, for example, by comparing successive ratios for
integer \(x\) once \((1+1/x)^m<\sqrt2\), and then
using the monotone bounds between consecutive powers of two.

For size \(s\le u^a\) and
\((\operatorname{lg}u)^{C_*a}\le u\), put
\(\alpha=\max(5,a)\). The scale condition for \(\alpha\)
comes either from the given inequality, when \(a\ge5\),
or from the fixed threshold. Put \(\ell=\operatorname{lg}u\)
and \(P=h\alpha\ell\). The binary-digit estimate
\(\operatorname{lg}(u^m)\le m\operatorname{lg}u\) gives
\[
 \beta\le16P,\qquad B\le4096P^3,
 \qquad \eta\le256P^3.
\]
Since \(\ell\ge C_h+1\),
\(4096P^3\le(\alpha\ell)^4\). Thus Proposition~\ref{prop:scale-transfer} applies. At \(u_1=u^\alpha\),
\[
 Q\le u_1,\qquad |D_1|\le u_1^{4h},\qquad
 B_1,\eta\le C_h\operatorname{lg}(u_1)^3.
\]
For the last claim, the increase is at most
\(51h\alpha^2\ell\le51P^3\). Moreover
\(\alpha\ell\le2\operatorname{lg}(u^\alpha)\),
since \(\operatorname{lg}(u^\alpha)\ge\alpha(\ell-1)\)
and \(\ell\ge2\). Hence
\[
 (4096+51)P^3\le12500P^3
 \le100000h^3\operatorname{lg}(u^\alpha)^3.
\]

Now repeat with exponent five. At a scale \(w\), put
\(L=\operatorname{lg}w\). The bounds
\(Q\le w\), \(|D|\le w^{4h}\), and
\(B,\eta\le C_hL^3\) meet the input bounds
\(Q,|D|\le w^{5h}\) and
\(B,\eta\le(5L)^4\). A round to \(w^5\) adds at most
\(1275hL\le C_hL^3\) to the power bound. Since
\(\operatorname{lg}(w^5)\ge2L\), its new cubic
allowance is at least \(8C_hL^3\); both old bounds and
the increase fit it. The trie is unchanged, and the code is
at most \((w^5)^{4h}\). Thus the scales
\[
 u_n=u_1^{5^{n-1}}\quad(n\ge1)
\]
give arbitrarily large evaluators with the same constant trie,
\begin{equation}\label{eq:all-scales-accelerator}
 Q\le u_n,\quad |D_n|\le u_n^{4h},\quad
 B_n,\eta\le C_h\operatorname{lg}(u_n)^3,
 \quad t_n\le u_n^{H-16}.
\end{equation}
Each transfer gives the stronger bound
\(u_n^{H-17}\); the final displayed inequality merely enlarges
that time allowance and leaves all programs, branches and values
unchanged.

\section{Excluding exact accelerators}
\label{sec:exact-accelerator-exclusion}

In the diagonal argument of \cite[Theorem~K.6,
pp.~58--59]{Anthropic2026}, a program needs budgets for names
it issues while guessing its own budget. Over a finite field
one can close this apparent regress by reducing all power indices
simultaneously. The scale changes of
Section~\ref{sec:scale-transfer} keep this field fixed. The
coefficient ring \(A\) is now assumed to be a nonzero
commutative ring finitely generated over \(\mathbb Z\),
with the finite named weights used in the cut theorem. The
constant trie may take values in any nonzero commutative
\(A\)-algebra. The passage to a finite coefficient field
will preserve every program and its control tree.

\begin{lemma}[Finite residue fields and computation values]
\label{lem:finite-residue-run-values}
A field which is finitely generated as a ring over
\(\mathbb Z\) is finite. For any finite constant trie in a
nonzero commutative \(A\)-algebra \(R\), there is a finite
field receiving the subring generated by the image of \(A\)
and the trie entries. This map preserves every equality between
the corresponding finite computation values and the base-ring
target values.
\end{lemma}
\begin{proof}
Apply \cite[Lemma~10.34.2, Tag~00FY]{Stacks00FV00FY} to the image
of \(\mathbb Z\) in the field. Inverting one nonzero element of
that image must give a field over which the extension is finite.
This rules out characteristic zero, since there is always a prime
not dividing the inverted integer. In positive characteristic the
image is already a finite field.
For the assertion about computations, put
\[
 S=\mathbb Z[\operatorname{image}(A),
                   \text{entries of }K]\subset R.
\]
This means the subring generated by the image of \(A\) and
the finitely many entries, so \(S\) is finitely generated
over \(\mathbb Z\). The inclusion \(S\hookrightarrow R\)
reflects equality. This conclusion uses the inclusion; the
original algebra map \(A\to S\) need not be injective.
All values under discussion lie in \(S\), because they
are finite sums of products of base weights and named entries.

Choose a maximal ideal \(\mathfrak m\) of \(S\). Since
\(S\) contains the nonzero unit of \(R\), its quotient
\(E=S/\mathfrak m\) is a field. It is finitely generated
over \(\mathbb Z\), so the first part makes it finite.
The quotient map preserves the displayed finite sums and
products, and hence their equalities.

Control operations inspect finite trees and their emptiness,
not coefficients. A weight instruction and a named-use
instruction have fixed output trees independent of the value
of their weight. Sending all coefficients to \(E\) therefore
leaves the branch tree, halting, accepting costs, names, code,
and trie shape unchanged. It maps each interpreted branch
weight, and consequently each whole value, to its image in
\(E\). This is the required exact transport of accelerator
data and correctness.
\end{proof}

\begin{lemma}[Simultaneous periodicity of repeated squaring]
\label{lem:simultaneous-square-periodicity}
For every finite commutative ring \(E\), there are an integer
\(M\ge1\) and a function
\(r:\mathbb N\to\{0,\ldots,M-1\}\) such that
\[
 c^{2^j}=c^{2^{r(j)}}\qquad(c\in E,\ j\ge0).
\]
\end{lemma}
\begin{proof}
Let \(f_j:E\to E\) be \(f_j(c)=c^{2^j}\).
The finite function set contains equal terms \(f_p=f_q\)
with \(p<q\). Squaring every value gives the next function,
so this equality persists under all subsequent common shifts.
Define
\[
 r(j)=\begin{cases}
       j,&j<p,\\
       p+((j-p)\bmod(q-p)),&j\ge p.
      \end{cases}
\]
Repeated application of the equality gives \(f_j=f_{r(j)}\),
and \(r(j)<q\). Take \(M=q\). One function \(r\)
works for every entry of every trie over \(E\).
\end{proof}

The finite-iteration statement in Brent's equations (1.1)--(1.3)
\cite[p.~176]{Brent1980Read} applies here to the finite set
\(E^E\), with transition
\(\Phi(\varphi)(c)=\varphi(c)^2\) and initial state
\(\operatorname{id}_E\). Induction gives
\(\Phi^j(\operatorname{id}_E)(c)=c^{2^j}\).
Thus one orbit repetition gives a single index map for all
\(c\in E\), as the proof above explicitly shows.

\begin{theorem}[Exact accelerator exclusion]
\label{thm:exact-accelerator-exclusion}
For the coefficient ring and named weights above, there are
integers \(H,C,v_1\), with \(16\mid H\) and
\(H\ge272\), such that for every natural integer
\(v\ge v_1\) and every natural integer \(a\) satisfying
\[
 (\operatorname{lg}v)^{Ca}\le v,
\]
there is no accelerator at scale \(v\) of size at most
\(v^a\), with constants in any nonzero commutative
\(A\)-algebra. Size includes the trie height and power
conditions stated in Section~\ref{sec:scale-transfer}.
\end{theorem}
\paragraph{Proof outline.}
Scale transfer keeps one finite trie while the input scale grows.
Over a finite field, repeated squaring then bounds the power names
needed for exact budgets of a program's own short description.
We establish that this self-application halts before invoking the
accelerator's value guarantee; its two branches then give \(V=1+V\).
For the related earlier use of composition to amplify easiness
of circuit descriptions, see Murray and Williams
\cite[Section~1.2, Lemma~4 and Theorem~2]{MurrayWilliams2017}.

\begin{proof}
Take \(H=16h\) from the cut theorem, and the
constants \(C=C_*\) and \(v_1\) used for the last
iteration of Section~\ref{sec:scale-transfer}. Enlarge the
fixed threshold to contain \(|W|+|U|+2000\).
Suppose that prohibited accelerator data have been given.
Lemma~\ref{lem:finite-residue-run-values} transports those
same data to a finite field \(E\). We keep \(A\) as the base
ring for the cut programs and regard \(E\) as an \(A\)-algebra
by this specialization. In particular no new cut theorem over
\(E\) is needed. The same-trie scale
construction then supplies arbitrarily large scales \(u\)
with programs satisfying
\[
 Q\le u,\qquad |D|\le u^{4h},\qquad
 B,\eta\le C_h\operatorname{lg}(u)^3,
 \qquad C_h=100000h^3,
\]
and all the operational and value properties of an accelerator.
No change of the entries is required as the scale grows.

Let \(M,r\) be the simultaneous reduction for \(E\).
Choose one of these scales large enough that, with
\(\ell=\operatorname{lg}u\),
\[
 \ell\ge M+2000h,
 \qquad1000(3C_h)^3\ell^9\le u.
\]
These are fixed polynomial-logarithmic thresholds along an
unbounded sequence. Their existence follows from the elementary
comparison already given in the scale-transfer proof. Put
\[
 B'=\max(B,M),\qquad J=H\ell,\qquad
 X=\eta+B'+J+10.
\]
Then \(X\le3C_h\ell^3\), \(X\ge10\), and
\(1000X^3\le u\). For the first estimate, bound
\(\eta\) by \(C_h\ell^3\), bound both \(B\)
and \(M\) by \(C_h\ell^3\), and use
\(H\ell+10\le C_h\ell^3\).

Expand the constant trie through the indices less than \(B'\).
Its node count \(N_B\) satisfies
\[
 N_B\le Q(2B'+1)\le2uX.
\]
Use the explicit budget generator with \(J\) bits per
expanded leaf and with \(\nu(i+j)=r(i+j)\).
A one in digit \(j\) of the budget for \(\xi^{2^i}\)
requests the name for \(\xi^{2^{r(i+j)}}\). Its index
is less than \(M\le B'\), and its interpreted value is
\(\xi^{2^{i+j}}\). Hence the generator branch for a
budget \(e\) has the exact interpreted weight
\[
 \lambda^e=\prod_b\lambda_b^{e_b},
\]
where \(b\) runs through the expanded leaves and
\(\lambda_b\) is that leaf's value. There is one branch
for each bit vector, including a branch of weight zero whenever
the product is zero.

The generator bounds from
\eqref{eq:budget-generator-time} and
\eqref{eq:budget-generator-size} give
\begin{align*}
 t_g&\le(8J+10)N_B\le18uX^2\le2u^2,\\
 |g|&\le N_B(J+1)(4(\eta+M)+100)
          \le28uX^3\le2u^2,\\
 4N_B(J+1)&\le8uX^2\le2u^2.
\end{align*}
We used \(J+1\le X\), \(8J+10\le9X\),
\(4(\eta+M)+100\le14X\), and
\(1000X^3\le u\). 

Define the finite program
\begin{equation}\label{eq:accelerator-diagonal-code}
 P=\operatorname{If}\bigl(\mathrm{guess},Q(\mathrm{nil}),
              \operatorname{AppCode}(D,Z(I,g))\bigr).
\end{equation}
Put \(d_P=\operatorname{code}(P)\), so that
\(\operatorname{decode}(d_P)=P\). It takes \(d_P\)
as input in the argument below; its
definition itself contains only the finite code \(D\),
the fixed wrapper, and the finite budget generator. Thus there
is no infinite self-quotation. In the second branch, \(Z(I,g)\)
uses the argument as both the program code and that program's
argument. As for the other constructed expressions,
\(|P|=|\operatorname{code}(P)|=|d_P|\) is its code size.
The exact code-size rules give
\[
 |P|=|D|+|g|+|W|+96\le u^{4h+1}.
\]
Indeed \(|Z(I,g)|=|W|+|g|+45\), its fixed application
adds \(|D|+17\), and the outer guess, nil quotation and
conditional add \(17+3+14\).

For every guessed budget, the plain-wrapper instance submitted
to \(D\) on input \(d_P\) is exactly
\[
 z_e(d_P,d_P)=
 C(\operatorname{code}W,C(d_P,C(d_P,\operatorname{enc}(e)))).
\]
Its size is bounded, without executing \(P\), by
\[
 |W|+2|d_P|+4N_B(J+1)+3
 \le u^{4h+2}\le u^{H-32}.
\]
For the first comparison use the three bounds just proved and
\(u\ge|W|+2000\); the second is
\(4h+2\le16h-32\), valid for \(h\ge17\).

We can now establish halting of \(P\) on its own code.
The first branch halts immediately. The generator and instance
constructor in the second branch halt. Every instance they
produce is short enough for the accelerator's all-input
termination property. Thus all runs of \(P(d_P)\) halt,
before any claim that these instances are plain is made.
An accepting run costs at most
\[
 t_g+u^{H-16}+30\le u^{H-15}<2^J,
\]
and all of its names have indices less than \(B'\).
The strict last inequality follows from
\(u<2^\ell\) and \(H-15<H\).

Apply the exact-budget proposition to this now established
halting computation. Each of its instances \(z_e(d_P,d_P)\)
is plain with accepting cost at most
\[
 \mathrm M(X)u^{H-15}+40N_B(J+1)+40\le u^H.
\]
To verify the last inequality, \(\mathrm M(X)+2\le u\),
\(40N_B(J+1)\le80uX^2\le u^2\), and
\(40\le u^{H-15}\). Thus the left side is already at
most \(u^{H-14}\). Thus the instances are plain. Only now may we apply the
accelerator's value guarantee.

Let \(V=\operatorname{val}_K(d_P,d_P)\in E\).
The exact-budget identity now gives
\begin{equation}\label{eq:diagonal-budget-value}
 V=\sum_e\lambda^e\operatorname{sum}(z_e(d_P,d_P)),
\end{equation}
where the base-ring sums are mapped to \(E\).
On these verified short plain instances the accelerator's
correctness is available. The program
\eqref{eq:accelerator-diagonal-code} consequently has value
\[
 \begin{split}
 V&=1+\sum_e\lambda^e
                 \operatorname{val}_K(D,z_e(d_P,d_P))\\
  &=1+\sum_e\lambda^e\operatorname{sum}(z_e(d_P,d_P))
   =1+V.
 \end{split}
\]
All these sums are finite: both the budget bit set and every
computation tree are finite. Subtracting \(V\) in the
nonzero field gives \(0=1\), a contradiction.
\end{proof}

\section{Approximate acceleration and exact coefficient extraction}
\label{sec:approximate-scale-transfer}

We prove the exclusion of approximate accelerators in
\cite[Proposition~N.4, pp.~63--64]{Anthropic2026}. The printed
argument gives the scale exponents and refers to Lean for the
behavior of the programs. We give those programs in the tree
language. Our round and scale estimates follow the accompanying
\texttt{Paper/ApproxRound.lean}, lines~25--469, and
\texttt{Paper/ApproxScales.lean}, lines~59--466. The coefficient
program below implements the finite choices and counters of
\texttt{NS1/ApproxExtract.lean}, lines~250--381.

Two costs must remain separate. The number of terms in
a power determines how many choices must be encoded in a finite
table. The magnitudes of their exponents determine how many bits
an addition must process. Only the former cost enters the depth
of the binary choice tree.

Fix the nonzero commutative ring \(A\), finitely generated over \(\mathbb Z\), together with the named weights and constants
\(H=16h,C_0,v_0\) of Theorem~\ref{thm:iterated-cut-compiler}. Let \(E\)
be a nonzero commutative \(A\)-algebra. An approximate
accelerator has the same all-input halting, accepting-time,
name and size conditions as an exact accelerator, with its
constant trie in \(E[\epsilon,\epsilon^{-1}]\). Its value
condition is
\[
 \operatorname{val}(D,z)-\operatorname{sum}(z)
       \in\epsilon E[\epsilon]
\]
on the stated short plain inputs, with the base-ring sum mapped
into this Laurent ring. Thus the difference has zero
coefficients at every nonpositive exponent. An approximate
preliminary evaluator requires halting and the numerical bounds
only on the short plain inputs. The universal program is such
an evaluator with an empty constant trie and accepting-time
allowance \(u^H+5\) at scale \(u\).

For a Laurent polynomial \(c\), write \(\operatorname{Span}_M(c)\)
when every exponent in its support has absolute value at most
\(M\). Also write
\[
 \operatorname{Thin}_\Delta(c):\quad
 |\operatorname{supp}(c^n)|\le2n\Delta+1
 \quad\text{for every }n\ge0.
\]
An initial bound \(\operatorname{Span}_\Delta(c)\) gives
this property, because every exponent of \(c^n\) is in
\([-n\Delta,n\Delta]\). For a positive integer \(r\),
the algebra homomorphism
\[
 \sigma_r\left(\sum_d c_d\epsilon^d\right)
       =\sum_d c_d\epsilon^{rd}
\]
fixes the image of \(A\), sends a span bound \(M\) to
\(rM\), and preserves the number of supported terms.
Indeed \(d\mapsto rd\) is injective on \(\mathbb Z\),
and the coefficient at its image is the original coefficient.
The identity \(\sigma_r(c)^n=\sigma_r(c^n)\) proves
preservation of \(\operatorname{Thin}_\Delta\). These
are the precise maps used when copies of a trie are rescaled.

\paragraph{Rescaling the inner list.}
Suppose an inner value \(0\) is replaced by the permitted
approximation \(\epsilon\). If its outer multiplier is
\(\epsilon^{-1}\), this introduces an error of \(1\), even
though the exact summand vanished. A dilation by \(r=2\) would
leave an error of \(\epsilon\). More generally choose one
\(r\) exceeding the absolute exponents in \emph{all} guessed
outer multipliers. For each cut, apply this same dilation to the
entire inner product by running one budget interpreter on the list.
The point is that the approximation guarantee holds after summing
the runs of each computation. Individual runs may have negative
exponents.

\subsection{Changing the named constants of an entire list}

The budget generator depends on the shape of its trie and the
chosen names; its code does not inspect the coefficients. To
replace a table by its image under an \(A\)-algebra map
\(f\), give each generated name a new fixed prefix and
place the corresponding coefficient \(f(\xi)\) at that
prefixed leaf. The lookup equation is
\[
 K_{\rm new}(\mathrm{prefix}\,a)=f(K(a)).
\]
Each binary-power name still denotes the corresponding power,
because \(f(\xi^{2^i})=f(\xi)^{2^i}\).

For a raw code \(d\) define
\[
 \operatorname{Reb}(g,d)=\operatorname{App}(U,Z(Q(d),g)),
\]
where \(Z\) and the constructed expression \(U\) were
defined in Section~\ref{sec:scale-transfer}. The operation
\(\operatorname{App}\) quotes \(\operatorname{code}(U)\)
once; \(d\) is retained as its original raw code tree.
The program generates an aggregate budget for the whole
computation, then executes its exact-budget wrapper.
Proposition~\ref{prop:exact-budget-decomposition} gives its value
as
\[
 \sum_e f(\lambda^e)\operatorname{sum}(z_e(d,x))
       = f(\operatorname{val}_K(d,x)).
\]
The equality uses the finite budget partition and the fact that
\(f\) fixes every base-ring branch weight. In particular,
for \(d=\operatorname{code}(\operatorname{LP}_D)\), one
budget covers the concatenated tally of the entire list, and
the value, as in Lemma~\ref{lem:rescaled-list-value}, is
\[
 f\left(\prod_{y\text{ in the list}}
                  \operatorname{val}_K(D,y)\right).
\]
Repeated list occurrences supply separate runs in this product.
For instance, two calls with tallies \((a,b,a)\) and \((b)\)
spend the single budget \((2,2)\) in coordinates \(a,b\).
The first call leaves \((0,1)\) for the second. There is no
extra choice of a split of this budget. Conversely the interpreter
admits each tuple of runs with that total tally, because every
partial tally is bounded by the total, coordinate by coordinate.

Let \(T\) bound the accepting time of the whole list,
\(T<2^J\), and let \(N\) and \(\eta+B\) bound the
expanded trie node count and height. The primitive counts in
the budget proof give
\begin{equation}\label{eq:approx-rebudget-time}
 t(\operatorname{Reb})
 \le(8J+10)N+\mathrm M(\eta+B+J+1)T
                +40N(J+1)+60,
 \qquad \mathrm M(x)=1000+100x.
\end{equation}
The wrapper contributes at most forty steps beyond its
interpreter and zero test; universal execution adds five,
instance construction adds six, and fixed application adds
two. Their sum is at most sixty. The exact code count is
\[
 |\operatorname{Reb}(g,d)|=|U|+|W|+|d|+|g|+59.
\]
Every rejection halts, because the fixed budget loops are
finite and the simulated list computation halts. Its accepting
time bound comes from the displayed interpreter count.

\subsection{One approximate round}

Let \(K',D\) denote the approximate accelerator at the base
scale \(u\), with power bound \(B'\), and let \(K,p\)
be the current preliminary evaluator at scale \(u^\alpha\),
with power bound \(B\). Here \(D,p\) are raw code trees.
Choose \(J\) for both the outer computation and the whole
inner list as below. The outer generator \(g_0\) uses names
prefixed by \(0\); the inner generator \(g_1\) uses names
prefixed by \(1\). The new trie is exactly
\[
 K_+=\operatorname{node}(K,\sigma_r(K')),
\]
and the lookup maps on its two children are
\[
 K_+(0a)=K(a),\qquad K_+(1a)=\sigma_r(K'(a)).
\]
The new constructed program expression is
\[
 \begin{split}
 F&=\operatorname{Reb}(g_1,\operatorname{code}(\operatorname{LP}_D)),\\
 P_+&=\operatorname{App}\!\left(F,
  C\!\left(Q(\operatorname{code}(\operatorname{LP}_D)),
     \operatorname{AppCode}(G,Z(Q(p),g_0))\right)\right).
 \end{split}
\]
The stored next code is \(p_+=\operatorname{code}(P_+)\).
Here \(G\) is the cutter code. The previous code appears as
quoted data, and the list program
reads its recursion code from its argument. Substitution of the
exact size formulas gives
\begin{equation}\label{eq:approx-round-code-exact}
 |p_+|=2|D|+|G|+|p|+|g_0|+|g_1|
                     +2|W|+|U|+440.
\end{equation}
Indeed the outer application and instance construction contribute
\(89\) beyond \(|F|+|\operatorname{LP}_D|+|G|+|p|+|g_0|+|W|\);
indeed \(89=17+11+2+17+42\). The inner budget wrapper
contributes \(59=17+42\), and the two list codes contribute
\(2\cdot146\). The new power bound is
\(\max(B,B')+J\), since each generator names the power with
index \(i+j\) for the \(j\)-th digit of the \(i\)-th power.
Both prefixes are attached to the names emitted by the generators.
Inside the interpreters the unprefixed old names merely select
counters.

Use a bound \(M\ge1\) on the current outer constants' span.
Let \(N\) be the number of nodes of \(K\) expanded
through power bound \(B\). Every guessed outer budget
coefficient has support in \([-F_0,F_0]\), where
\[
 F_0=N2^J2^BM,\qquad r=F_0+1.
\]
The bound applies to every budget, including one whose exact
plain value is zero. It follows by adding the exponent bounds
of at most \(N\) powers, each of multiplicity less than
\(2^J\) and individual span at most \(2^BM\).

For a short plain input \(z\), the exact finite value of
the new program is
\begin{equation}\label{eq:approx-round-value}
 \sum_e\lambda^e
       \sum_{b\text{ of }G(z_e)}w_b\,
          \sigma_r\!\left(
             \prod_{y\in L_b}\operatorname{val}_{K'}(D,y)
                    \right).
\end{equation}
Indeed, the first generator has one branch of interpreted
weight \(\lambda^e\) for each budget. For every run of the
cutter the second generator and interpreter realize the displayed
dilation by the list identity. The two sets of generated names
are disjoint because they begin with different bits. The cut makes every \(y\)
plain at the base scale, so each factor is its exact plain sum
plus an element of \(\epsilon E[\epsilon]\). Expanding
the finite product shows that its error is again in
\(\epsilon E[\epsilon]\). Rescaling places that error in
\(\epsilon^rE[\epsilon]\), and the base-ring weights of
the cut preserve this order. The cut identity gives the inner
sum as
\[
 \operatorname{sum}(z_e)+\epsilon^r q_e,
 \qquad q_e\in E[\epsilon].
\]
Multiplication by \(\lambda^e\) leaves every error exponent
at least \(r-F_0=1\). The budget partition therefore proves
\[
 \operatorname{val}(p_+,z)-\operatorname{val}(p,z)
                   \in\epsilon E[\epsilon].
\]
This proves the required approximation after each round. It is
also the concrete use of Lemma~\ref{lem:rescaled-positive-part}.

All-input halting is established independently of this value
calculation. The code only constructs the outer instance; it
does not execute \(p\) there. The cutter halts on all short
instances. Each returned instance is short enough for \(D\)
to halt, so the complete list computation halts. The finite
inner budgets and their interpreter then halt. This proves
all-input halting for the new target-scale program even where
the old preliminary evaluator has no termination assertion.

\paragraph{Numerical bounds for the round.}
Use the parameters of \eqref{eq:scale-round-parameters}, now
with the strengthened height allowance
\[
 \eta+\eta'+\max(B,B')+J+1\le X,
 \qquad1000X^3\le u,
\]
and with both trie node counts and \(|D|\) at most
\(u^{h\alpha}\), while \(|p|\le u^{4h\alpha}\).
The previous numerical proof applies to the outer instance
without change: its accepting time on plain inputs is at most \(u^{e+9}\),
its size on every short input is at most \(u^{\alpha(H-32)+1}\), and the cut
has time \(u^{e-15}\) and list bound \(u^{e+11-H}\).
The generator's additional prefix affects only its emitted
name. The budget tree given to the cutter has the same size
as in the exact round.

Both expanded trie counts \(N,N'\) obey
\[
 N(cX),N'(cX)\le2u^{h\alpha+1}
 \quad\text{whenever }cX^2\le1000X^3.
\]
The whole inner list takes at most
\[
 T_L=(u^{H-16}+30)u^{e+11-H}+10
       \le u^{e-4}<2^J.
\]
The first inequality follows from
\(31u^{e-5}+10\le u^{e-4}\), using \(u\ge2000\)
and \(e\ge5\). Hence the same \(J\) is sufficient
for both budgets.

Combining \eqref{eq:approx-rebudget-time} with the outer
syntax bounds the new accepting time by
\begin{equation}\label{eq:approx-round-time}
 \begin{split}
 &(8J+10)N+u^{e-15}+(8J+10)N'\\
 &\quad+\mathrm M(\eta'+B'+J+1)T_L
                   +40N'(J+1)+80\le u^e.
 \end{split}
\end{equation}
Each of the first, third and fifth terms is at most
\(u^{e-1}\), by the common expanded-trie bound and
\(h\alpha+2\le e-1\). The cut term also fits this
bound. The interpreter term is at most
\(u\,u^{e-4}=u^{e-3}\), since \(\mathrm M(X)\le u\).
Finally \(80\le u^{e-1}\). Six copies of
\(u^{e-1}\) fit \(u^e\).

Each generator has size at most \(2u^{h\alpha+1}\).
The extra prefix bit adds at most four nodes per quoted name.
By \eqref{eq:budget-generator-size}, the factor per expanded
node is bounded by
\((J+1)(4(X+1)+100)\le18X^2\) for \(X\ge10\), and
\(18X^3\le1000X^3\). The exact code formula therefore
gives
\[
 |p_+|\le|p|+u^{h\alpha+2}+u^{H+1}.
\]
For example, the two generators and two copies of \(D\)
fit \(6u^{h\alpha+1}\le u^{h\alpha+2}\); the cut
and fixed wrappers fit \(4u^H\le u^{H+1}\), after the
fixed lower threshold is enlarged.

The dilation is encoded in the Laurent constants. We nevertheless need its size to choose the modulus
for coefficient extraction. We have
\(N\le2u^{h\alpha+1}\le u^{e+8}<2^J\), and
\(M\ge1\). Consequently
\begin{equation}\label{eq:approx-rescale-bound}
 r=N2^J2^BM+1
   \le2^{2J+B+1}M\le2^{3X}M.
\end{equation}
The last comparison uses \(B+J+1\le X\).
This bounds the integer multiplying the exponents, in
addition to preserving their support cardinalities.

\subsection{Iteration, absolute spans and strengthened time}

For target exponent \(\alpha\ge5\), set
\[
 J=(H\alpha+1)\operatorname{lg}u,
 \qquad
 X=B'+(2\alpha+2)(J+1)+2\eta'+10.
\]
Start with \(p_0=\operatorname{code}(U)\) and an empty
trie, and perform \(n_*=2\alpha+1\) of the displayed
rounds. The base code \(D\) and base trie \(K'\) are
fixed throughout this one scale change. At stage \(n\),
the accepting-time exponent is
\[
 H\alpha+1-8n,
\]
the power bound is \(B'+nJ\), the height is at most
\(\eta'+n\), and the node count is at most
\(n(Q'+1)+1\). These follow by induction from the exact
operation \(K_{n+1}=\operatorname{node}(K_n,\sigma_{r_n}K')\).
In particular,
\[
 Q_n\le(4\alpha+5)Q'.
\]
The initial empty trie has one node; \(Q'\ge1\), and
\(n\le2\alpha+1\) gives this last bound directly.

Suppose the base constants have span \(M'\ge1\), and
put \(\Gamma=2^{3X}M'\). Induction proves that every
current constant at stage \(n\) has span at most
\(\Gamma^n\). At stage zero the assertion is vacuous.
The retained left child has the old bound, hence the enlarged
one. By \eqref{eq:approx-rescale-bound}, the right child's
span is at most
\[
 r_nM'\le2^{3X}\Gamma^nM'=\Gamma^{n+1}.
\]
Every inserted leaf is a rescaled copy of an earlier leaf, so
the same \(\operatorname{Thin}_\Delta\) bound persists.

The one-round exponent inequalities hold at all these stages:
\[
 H\alpha+1-8(2\alpha+1)
       =\alpha(H-16)-7
       \ge\alpha(H-32)+40,
\]
because \(16\alpha\ge47\). The upper bound
\(e+9\le2H\alpha\) is immediate. Before a round, \(n\le2\alpha\), so
\[
 \eta_n+\eta'+\max(B_n,B')+J+1
 \le 2\eta'+B'+(n+1)(J+1)\le X.
\]
We use the general time estimate
\(\alpha(H-16)-7\) only for the accelerator allowance
\(\alpha(H-16)\). It yields the stronger exponent
\(\alpha(H-17)\) for \(\alpha=5\), which is the step used
before extraction. The code induction from
Proposition~\ref{prop:scale-transfer} applies with
\(2\alpha+1\le3\alpha\); thus its final code size is
at most \((u^\alpha)^{4h}\). Whenever
\((4\alpha+5)Q'\le u^{h\alpha}\), every current
trie meets the one-round node bound. This exact inequality is
verified for the first and fifth-power steps below.

For the first scale change, take input size \(v^a\), put
\(\alpha=a+5\), and write \(\ell=\operatorname{lg}v\),
\(P=h\alpha\ell\). Set \(C_1=2C_0+40\).
The fixed initial lower threshold enforces
\(\ell^{10C_1}\le v\). Together with
\(\ell^{2C_1a}\le v\), this implies
\[
 (\ell^{C_1\alpha})^2
   =\ell^{2C_1a}\ell^{10C_1}\le v^2,
 \qquad \ell^{C_1\alpha}\le v.
\]
This gives the cut condition for \(2\alpha\).
The original size definition gives
\(\beta\le H\alpha\ell=16P\), because
\(\max(v^H,v^a)\le v^{H\alpha}\) and
\(\operatorname{lg}(v^{H\alpha})\le H\alpha\ell\).
Consequently
\[
 B\le4096P^3,\qquad\eta\le256P^3,
 \qquad J\le17P,
 \qquad(2\alpha+2)(J+1)\le54P^3,
\]
so \(X\le7000P^3\). For the second-to-last estimate
use \(H\alpha+1\le17h\alpha\); for the last use
\(2\alpha+2\le3P\) and \(J+1\le18P\).
With \(\kappa=1000(7000h^3)^3\) and a fixed threshold
\(\ell\ge\kappa\), we have
\[
 1000X^3\le\kappa\alpha^9\ell^9
       \le\ell^{19\alpha}
       \le\ell^{C_1\alpha}\le v.
\]
Here \(\alpha\le\ell^\alpha\),
\(\kappa\le\ell^\alpha\), and
\(\ell^9\le\ell^{9\alpha}\) supply the displayed
nineteen. Also \(4\alpha+5\le2X\le v\), so
\[
 (4\alpha+5)Q\le v^{a+1}\le v^\alpha
                       \le v^{h\alpha}.
\]
This verifies the uniform trie bound for the first iteration;
the code bound follows from \(|D|\le v^a\le v^{h\alpha}\).

Choose an integer \(\Delta\ge0\) bounding the absolute
exponents in all initial constants. We may use \(M'=2^\Delta\),
since \(\Delta\le2^\Delta\). At the resulting scale
\(u_0=v^\alpha\), the resulting program has
\[
 Q_0\le u_0,\qquad |D_0|\le u_0^{4h},\qquad
 B_0,\eta_0\le c_B\operatorname{lg}(u_0)^3,
 \quad c_B=100000h^3.
\]
For the cubic bounds, each is at most \(12500P^3\):
the power increase is at most \(54P^3\), and the height
increase is at most \(2\alpha+1\le3P\).
Use \(\alpha\ell\le2\operatorname{lg}(v^\alpha)\)
to compare with the displayed \(c_B\). Let
\[
 b_0=B_0+\eta_0,
 \qquad s_0=(3X+\Delta)(2\alpha+1),
 \qquad c_\Delta=7c_B+s_0\in\mathbb N.
\]
The first absolute span is at most \(2^{s_0}\), so it
fits \(2^{c_\Delta\operatorname{lg}(u_0)^3}\).
All constants retain \(\operatorname{Thin}_\Delta\).

Now repeat the scale change with exponent five. At a
current scale \(u\), put \(L=\operatorname{lg}u\).
Maintain, in addition to the size and approximation conditions,
\begin{equation}\label{eq:approx-invariants}
 \begin{gathered}
 Q\le u,\quad |D|\le u^{4h},\quad
 B,\eta\le c_BL^3,\quad
 B,\eta\le b_0+2000hL,\\
 \operatorname{Span}_{2^{c_\Delta L^3}}(c),\qquad
 \operatorname{Thin}_\Delta(c)
 \quad\text{for every trie leaf }c.
 \end{gathered}
\end{equation}
The initial scale satisfies these assertions. Choose the fixed
lower scale so that, at every larger \(u\), the cut condition
for exponent ten holds and
\(1000(6c_B)^3L^9\le u\). These are fixed polynomial-logarithmic
conditions; they depend on \(A,h\), not on the input trie's
span or coefficients.

The fifth-power change uses
\[
 J=(80h+1)L,\qquad X=B+12(J+1)+2\eta+10\le6c_BL^3.
\]
The last bound follows from \(B+2\eta\le3c_BL^3\),
\(J\le81hL\), and \(c_B\ge2000h\).
The node input condition is
\(25Q\le25u\le u^{5h}\), and the code input condition
is \(u^{4h}\le u^{5h}\). Thus the eleven-round
construction applies. Eleven rounds are at most fifteen, and
its accepting time is bounded by
\begin{equation}\label{eq:approx-strengthened-time}
 u^{80h+1-8\cdot11}=u^{80h-87}
                  \le(u^5)^{H-17}.
\end{equation}
In fact \(80h-87=5(H-17)-2\), so the bound already
saves the full factor \(u^5\) relative to \((u^5)^{H-16}\)
needed to pay for extraction at the new scale.

The new node count is at most \(25Q\le u^5\), and its
code is at most \((u^5)^{4h}\). The increase in \(B\)
is \(11J\le891hL\), and the height increase is at most
eleven; each is at most \(2000hL\). Since
\(\operatorname{lg}(u^5)\ge2L\), the linear bounds in
\eqref{eq:approx-invariants} persist. The cubic bounds persist
as well, since these increases are at most \(c_BL^3\)
and \(\operatorname{lg}(u^5)^3\ge8L^3\).

For the absolute span put \(s=c_\Delta L^3\). The
eleven-round span calculation, enlarged conservatively, gives
\[
 s_+\le16(s+3X)
      \le16(c_\Delta+18c_B)L^3.
\]
Since \(u\ge8\), we have \(L\ge4\) and
\(\operatorname{lg}(u^5)\ge5(L-1)+1\ge4L\). Since
\(c_\Delta\ge7c_B\),
\begin{equation}\label{eq:approx-actual-span-induction}
 16(c_\Delta+18c_B)
 \le\frac{400}{7}c_\Delta<64c_\Delta,
 \qquad s_+\le c_\Delta\operatorname{lg}(u^5)^3.
\end{equation}
This proves the exponent bound for every inserted
rescaled leaf. It is separate from the support-count bound,
which holds because the leaves remain rescaled copies of initial
leaves. The sequence \(u_0^{5^n}\) is unbounded, and all
its stages satisfy these invariants and, after a fifth-power
step, \eqref{eq:approx-strengthened-time}.

\subsection{Binary choice and the exponent counter}
\label{sec:coefficient-compiler-counts}

Each trie leaf returns a budget and an exponent residue, while its
selected coefficient contributes to the run weight. Internal nodes
join the budget trees and add the residues. We implement these
operations using the notation and primitive cost rules of
Section~\ref{sec:repeated-cuts}, writing \(R\) for its call
constructor \(\operatorname{Run}\).

For code size, the binary choice expression \(G\) has size
\(17\), and
\[
 |\operatorname{If}(a,b,c)|=|a|+|b|+|c|+14.
\]
Define the finite choice tree by
\[
 \operatorname{Ch}_0(f)=f(\varnothing),\qquad
 \operatorname{Ch}_{n+1}(f)=
 \operatorname{If}\bigl(G,
   \operatorname{Ch}_n(w\mapsto f(1w)),
   \operatorname{Ch}_n(w\mapsto f(0w))\bigr).
\]
Thus its two child sizes have exactly \(17+14=31\) additional
nodes. When every terminal program has size at most \(C_0\),
induction gives
\begin{equation}\label{eq:coefficient-choice-size}
 |\operatorname{Ch}_n(f)|+31\le2^n(C_0+31).
\end{equation}
The choice instruction and the selected conditional cost at most three
steps per bit, so a branch that executes a terminal program of
cost at most \(t\) has cost at most \(3n+t\).

The counter stores its bits with the least significant bit first.
For carry \(c\) and input bits \(a,b\), put
\[
 s=a\mathbin{\mathrm{xor}}b\mathbin{\mathrm{xor}}c,
 \qquad c'=(a\wedge b)\vee(c\wedge(a\vee b)).
\]
The identity \(a+b+c=s+2c'\) holds for each of the eight bit
triples. Repeated substitution proves that discarding the final
carry computes addition modulo the power of two determined by
the input length.

The recursive addition program has the environment
\[
 (\operatorname{code}(A),(c,(x,y))).
\]
In a nonempty step, it tests the nonemptiness of \(x\), then its
first bit, the first bit of \(y\), and the carry. The test
expressions are, respectively,
\[
 H(T(T(I))),\quad H(H(T(T(I)))),\quad
 H(T(T(T(I)))),\quad H(T(I)),
\]
of costs \(4,5,5,3\). The four conditionals add four more
steps, so the complete selection of \(s,c'\) costs \(21\).
For the selected values, its continuation is the actual tree
expression
\begin{align*}
 B_{s,c'}=C\bigl(Q(s),R(&H(I),\,
 C(H(I),C(Q(c'),\\
 &C(T(H(T(T(I)))),T(T(T(T(I))))))))\bigr).
\end{align*}
This expression outputs \(s\), recurses on both tails and uses
the stored program as its code. The following table counts every
part of its fixed overhead. Let \(t\) be the recursive cost.
\[
\begin{array}{c|c}
\text{expression}&\text{cost}\\\hline
H(I)&2\\
T(H(T(T(I)))),\ T(T(T(T(I))))&5\\
\text{pair of the two tails}&11\\
\text{carry paired with those tails}&13\\
\text{stored code paired with that argument}&16\\
\text{recursive run}&t+19\\
B_{s,c'}&t+21
\end{array}
\]
An empty step performs the first test and quotes the empty word,
for cost \(4+1+1=6\). A nonempty step costs the recursive cost
plus \(21+21=42\). Therefore the addition program on equal
length words of length \(W\) has cost
\begin{equation}\label{eq:coefficient-counter-cost}
 42W+6\le60W+20.
\end{equation}
Its recursion shortens both words by one, so this also proves
termination on every counter input used in the coefficient
construction.

At an internal node of the coefficient trie, the environment is
\(((t,o),(t',o'))\), with two budget trees and two counters.
The program that combines them is
\[
 \begin{gathered}
 \operatorname{Comb}=C\bigl(C(C(H(H(I)),H(T(I))),Q(\varnothing)),\\
 R(Q(\operatorname{code}(A)),\\
 C(Q(\operatorname{code}(A)),C(Q(0),C(T(H(I)),T(T(I))))))\bigr).
 \end{gathered}
\]
The first component costs \(9\). The argument of the run costs
\(11\), its quoted code costs \(1\), and the run constructor
costs \(1\). Including the outer pairing, its full cost is
\[
 9+1+11+1+(42W+6)+1=42W+29\le60W+90.
\]
The internal trie program first evaluates and pairs its two child
programs, then calls this fixed combiner. Pairing contributes one
step and the quoted call contributes two. Its cost is therefore
at most the sum of the child costs plus \(42W+32\).

The first component is \(C(C(t,t'),\mathrm{nil})\),
the encoding of the binary budget node. The second component
returns \((o+o')\bmod 2^W\). Thus induction on subtries
returns the exact budget with the same shape as the expanded
trie, along with the sum of all selected exponents modulo
\(2^W\). The two child choices are independent and every
combining step is deterministic.

At a leaf, the choice tree has depth \(J+m\). Its terminal
program names one coefficient and outputs one quoted pair of a
budget and a counter. These fixed operations cost at most ten
steps. At an empty node, quote the pair consisting of the empty
budget tree and the \(W\)-bit zero word. The empty budget tree
has value one, and the word contributes zero to the exponent
counter. This quotation costs one step and has code size
at most \(4W+5\) (the list has size at most \(4W+1\),
the pair and its nil field add two and quotation adds two).
This fits the per-node allowance in
\eqref{eq:coefficient-full-size}. Induction on
the number \(N_B\) of nodes of the expanded trie consequently
gives the coefficient-selection cost
\begin{equation}\label{eq:coefficient-trie-time}
 N_B\bigl(60W+3(J+m)+100\bigr).
\end{equation}

\subsection{The complete coefficient program and its resources}

We spell out the wrapper around the finite coefficient selection
of Proposition~\ref{prop:laurent-coefficient-extraction}.
In the formulas below write \(W_{\rm bud}\) for the fixed
interpreter wrapper \(W\) of
Section~\ref{sec:budget-interpreter}, reserving \(W\) for the
counter width. Let \(\operatorname{AZ}\) be the zero-trie test already defined,
and let \(g\) return the pair of a guessed exact-budget tree
and a \(W\)-bit exponent counter. On an argument
\((x,(e,o))\), define the constructed expression
\[
 \begin{split}
 \operatorname{Fin}_D=C\bigl(&
  \operatorname{Run}(Q(\operatorname{code}\operatorname{AZ}),
    C(Q(\operatorname{code}\operatorname{AZ}),
       C(Q(\mathrm{nil}),T(T(I))))),\\
 &\operatorname{App}\bigl(U,
  C(Q(\operatorname{code}W_{\rm bud}),
      C(Q(D),C(H(I),H(T(I)))))\bigr)\bigr),\\
 P_{\rm coef}&=\operatorname{App}(\operatorname{Fin}_D,C(I,g)),
 \qquad D_{\rm coef}=\operatorname{code}(P_{\rm coef}).
 \end{split}
\]
Here \(D\) is the original raw code, and every application
of a constructed expression quotes its code exactly once.
The first component tests that the exponent counter is zero,
treating it as a single budget leaf. It has weight one on
success and no successful branch otherwise. The second runs
the exact-budget instance of \(D\). The same accepting
weights and counter identity from the finite extraction
proposition therefore apply to this literal code.

Choose the fixed integer
\[
 c_x=|\operatorname{Comb}|+2|\operatorname{AZ}|+|U|+|W_{\rm bud}|+1000.
\]
The counter test has size \(2|\operatorname{AZ}|+65\).
The second component has size \(|D|+|U|+|W_{\rm bud}|+84\).
The outer pair adds eleven, so
\[
 \begin{aligned}
 |\operatorname{Fin}_D|
      &=|D|+2|\operatorname{AZ}|+|U|+|W_{\rm bud}|+160,\\
 |D_{\rm coef}|&\le|D|+|g|+c_x.
 \end{aligned}
\]
The final application adds thirty-three nodes to
\(|\operatorname{Fin}_D|+|g|\). Its accepting cost is
at most
\begin{equation}\label{eq:coefficient-full-time}
 \begin{split}
 &N_B(60W+3(J+m)+100)
       +\mathrm M(\eta+B+J+1)T\\
 &\qquad+40N_B(J+1)+40(W+1)+120.
 \end{split}
\end{equation}
The first term is \eqref{eq:coefficient-trie-time}; the
second and third are the exact-budget interpreter and its final
budget test; the fourth is the zero-counter test. Directly
counting the displayed final syntax costs less than the last
constant: the zero-counter call wrapper adds nine, construction
and universal execution of the budget instance add seventeen,
and the remaining pair/application wrappers add five. Together with the
forty steps allowed for the exact-budget wrapper they total at
most \(9+17+5+40=71\le120\). The pair rule requires
termination of the second component even when the counter test
fails. For every guessed budget, the second component terminates
by Proposition~\ref{prop:exact-budget-decomposition}, since
\(D\) halts on all short inputs.

For completeness the selector's code and coefficient-table
counts are
\begin{equation}\label{eq:coefficient-full-size}
 \begin{gathered}
 Q_{\rm coef}\le N_B2^{J+m+1},\qquad
 \eta_{\rm coef}\le\eta+B+J+m,\qquad B_{\rm coef}=1,\\
 |g|\le N_B2^{J+m}
       \bigl(8(\eta+B+J+m+W)+c_x+31\bigr).
 \end{gathered}
\end{equation}
At an expanded leaf replace its value by the full binary
coefficient tree of depth \(J+m\). It has at most
\(2^{J+m+1}\) nodes. The first \(J\) choice bits
are the budget; the last \(m\) bits are the support index.
The coefficient's name is the old leaf path followed by these
bits and the single power bit \(0\). The support lists
are padded by zero coefficients as in
Proposition~\ref{prop:laurent-coefficient-extraction}. At each
old empty node keep an empty node. A binary node keeps its two
children. This proves the first line by induction on the old
trie. The finite coefficient lists and exponent residues are
nonuniform data. Their existence uses only the finite Laurent
expansions. No algorithm testing equality in \(E\) is part of
the program.

At a leaf the selector is the choice tree
\(\operatorname{Ch}_{J+m}\) already defined, with terminal
expression
\[
 \operatorname{If}\bigl(U_{\rm name}(Q(\operatorname{bits}(a))),
      \mathrm{fail},
      Q(C(\operatorname{enc}(e),\operatorname{bits}(d\bmod2^W)))\bigr).
\]
Here \(\operatorname{enc}(e)\) denotes the single budget leaf
carrying the guessed \(J\)-bit word. The exponent \(d\) belongs
to the selected term of that power of the expanded leaf. For a
padded index set \(d=0\). The symbol \(U_{\rm name}\) denotes
the named-use constructor,
whose output is nil, and \(a\) is the just specified
coefficient name. Thus the conditional performs the named use
and then returns the budget and residue, with their coefficient
weight. It uses no test on the coefficient value itself.
The name tree has size at most
\(4(\eta+B+J+m+1)+1\); the quoted data have size at
most \(4J+4W+7\). The fixed name-use and sequencing
constructors therefore fit
\(4(\eta+B)+8(J+m+W)+c_x\). The complete choice tree
then obeys \eqref{eq:coefficient-choice-size}, including its
constant thirty-one. At an internal node the two child programs
are paired and passed to the fixed combiner; the extra size is
\(|\operatorname{Comb}|+28\), bounded by the same per-node
allowance. This proves the second line of
\eqref{eq:coefficient-full-size}, including every quoted
occurrence. No storage sharing is assumed in these code counts.

\begin{theorem}[Approximate accelerator exclusion]
\label{thm:approximate-accelerator-exclusion}
For the coefficient ring and named weights of the cut theorem,
there are constants \(C,v_1\) such that, for every natural
integer \(v\ge v_1\) and natural integer \(a\) with
\[
 (\operatorname{lg}v)^{Ca}\le v,
\]
there is no approximate accelerator at scale \(v\) of size
at most \(v^a\), with Laurent polynomial constants over any
nonzero commutative \(A\)-algebra.
\end{theorem}
\paragraph{Proof outline.}
The preceding iteration reduces the claim to exact accelerator
exclusion. The number of supported terms controls the coefficient
table, whereas the absolute exponent span controls the counter
modulus. We choose these two sizes separately and use the saved
factor of \(u\) in the running time to perform the extraction.

\begin{proof}
Take \(C=2C_1\) and the fixed initial threshold used above.
Suppose such data exist. Use the unbounded sequence of scales
after at least one fifth-power step. By
\eqref{eq:approx-strengthened-time} these have
\eqref{eq:approx-invariants} and accepting time
\(T\le u^{H-17}\). The constants \(b_0,\Delta,c_\Delta\)
may depend on the initial finite table, but they are fixed
throughout this sequence. Choose a scale large enough that
\[
 b_0,\Delta\le\ell=\operatorname{lg}u,
 \qquad1000Z^3\le u,
 \qquad
 Z=(c_\Delta+20000h+c_x+1000)\ell^3,
 \qquad u\ge2000.
\]
Choose it also above the fixed exclusion threshold and with
\(\ell^{C_e(4400h+6)}\le u\), where \(C_e\)
is the exact exclusion constant. Every extra requirement is a
fixed polynomial-logarithmic threshold, so the unbounded
sequence contains a suitable scale.

At this scale set
\[
 J=H\ell,\qquad m=B+J+\ell+2,
 \qquad W=2\ell+J+B+c_\Delta\ell^3+1.
\]
These are integers, including the exponent cap. The strengthened
time gives \(T<2^J\). For every expanded leaf \(c\) and \(0\le j<2^J\), the power \(c^j\) has at most
\[
 2\cdot2^{B+J}\Delta+1\le2^m
\]
supported terms. Indeed \(\Delta\le\ell\le2^\ell\),
and \(2x+1\le4x\) for the positive integer
\(x=2^{B+J+\ell}\). The absolute bound from the
span induction is
\[
 M_{\rm act}\le2^{c_\Delta\ell^3}.
\]
Also \(N_B\le Q(2B+1)\le u^2<2^{2\ell}\), since
the linear bound on \(B\) and \(1000Z^3\le u\)
give \(2B+1\le u\). It follows that
\[
 N_B2^J2^BM_{\rm act}
     <2^{2\ell+J+B+c_\Delta\ell^3}<2^W.
\]
Thus every possible total exponent \(d\), including those
from budgets whose exact value vanishes, satisfies \(|d|<2^W\).
A zero residue then forces \(d=0\). The counter need not
distinguish two different nonzero exponents. This is exactly the
condition used by Proposition~\ref{prop:laurent-coefficient-extraction}.

The linear invariants give
\(B,\eta\le(2000h+1)\ell\). The choices above imply
\[
 J+m+1\le2200h\ell,\qquad
 \eta+B+J+m\le6600h\ell.
\]
For the first, substitute
\(J+m+1=B+2J+\ell+3\); for the second substitute
\(\eta+B+J+m=\eta+2B+2J+\ell+2\).
The margins follow from \(h\ge17\) and \(\ell\ge2\).
Further, \(J,m,W,\eta+B+J+1\le Z\), and the
specific primitive overhead factors obey
\[
 \mathrm M(\eta+B+J+1)+1\le u,
 \quad60W+3(J+m)+100\le u,
\]
\[
 8(\eta+B+J+m+W)+c_x+31\le u.
\]
The first factor is at most \(1000+100Z+1\), the
second at most \(66Z+100\), and the third at most
\(40Z+c_x+31\). Since \(Z\ge c_x+1000\), each
is at most \(1000Z^3\le u\).

The non-interpreter terms of
\eqref{eq:coefficient-full-time} are at most
\(42u^3\le u^4\le u^{H-17}\): the first is at most
\(u^3\), the third at most \(40u^3\), and the last
two together are at most \(u\), using
\(40(W+1)+120\le1000Z^3\le u\).
Thus the exact coefficient program has accepting time
\[
 t_{\rm coef}\le
   \bigl(\mathrm M(\eta+B+J+1)+1\bigr)u^{H-17}
       \le u^{H-16}.
\]
Its all-input halting follows from that of the
approximate program and the finite budget and coefficient loops.
On plain inputs its value is the constant coefficient of
\(\operatorname{sum}(z)+\epsilon q_z\), hence is
exactly \(\operatorname{sum}(z)\).

Finally \(2^\ell\le2u\le u^2\), so
\[
 2^{J+m+1}\le2^{2200h\ell}\le u^{4400h}.
\]
Equations \eqref{eq:coefficient-full-size} give
\[
 Q_{\rm coef}\le u^{4400h+2},\qquad
 |D_{\rm coef}|\le u^{4400h+6}.
\]
For the second, the selector term is at most
\(u^2u^{4400h}u=u^{4400h+3}\); the old code
is at most \(u^{4h}\), and the fixed code is at most
\(u\). Their sum fits the displayed bound.
Let
\[
 Y=\operatorname{lg}(\max(u^H,u^{4400h+6})).
\]
Since \(\operatorname{lg}(u^k)\ge k(\ell-1)\),
we have \(Y\ge2200h\ell\). The height is at most
\(6600h\ell\le3Y\le Y^2\), and the new power
bound is one, hence at most \(Y^3\). The coefficient
program is consequently an exact accelerator of size
\(u^{4400h+6}\) in the complete size definition.
The chosen scale obeys the exact exclusion condition for this
fixed exponent. Theorem~\ref{thm:exact-accelerator-exclusion}
gives a contradiction.
\end{proof}

\section{Evaluating bounded degree by a weighted stack}
\label{sec:low-degree-evaluator}

Homogeneous components obey the coefficient recurrence used in
\cite[Fact~1, p.~642]{VSBR1983Read}.
The gate-path coefficients below retain the degree-zero part of the
other input at a product. Their binary expansions are weighted parse
trees. The corresponding depth-first stack evaluation is the
exploration in \cite[Definition~2.1, pp.~5--6, and the forward
construction of Lemma~6.6, pp.~29--30]{AllenderJiaoMahajanVinay1998Read}.
Here a compressed path ends at a positive-degree branching vertex
or a variable leaf; the stored path weight multiplies the weight of
that exploration. We prove the resulting evaluator and its costs directly; this
is the construction of \cite[Lemma~K.2, p.~56]{Anthropic2026}.
For a related parametrization of individual homogeneous components
by degree and split indices, see
\cite[Lemma~16.1]{OpenAICircuit2026}. Here the stored path
weights will be independent of both indices.

For \(d\ge1\), after the degree-preserving paths have been compressed,
a degree-\(d\) parse tree has at most \(d-1\) positive-degree
branchings. One decreasing stack budget therefore controls the
evaluation, with the path contributions already stored as constants.

\subsection{Eliminating the degree-zero paths}

Let \(R\) be a commutative ring, and let a circuit have gates
\(g=0,\ldots,S-1\), ordered so that every predecessor has smaller
index. Its gates are constants, variables, binary additions, and
binary multiplications. Write \(p_g\) for the polynomial at a gate
and \(p_g^{[i]}\) for its homogeneous component of degree \(i\).
Parallel predecessor edges remain distinct: at a gate \(a+a\) or
\(a a\), either choice of predecessor is counted.

A downward edge at a sum gate has weight \(1\). At a product gate
\(ab\), its edge toward \(a\) has weight \(p_b^{[0]}\), and its
edge toward \(b\) has weight \(p_a^{[0]}\). For gates \(g,h\), let
\(c_{g,h}\) be the sum of products of these weights along all
downward paths from \(g\) to \(h\), including the empty path with
weight \(1\) when \(g=h\). Define
\[
 a_{g,j}=\sum_{\substack{h\text{ a variable input gate}\\
                        \text{labelled }X_j}}c_{g,h},\qquad
 b_{g,u,v}=\sum_{\substack{h\text{ a product gate}\\
                       \text{ordered predecessors }(u,v)}}c_{g,h}.
\]
The definition uses finite sums in \(R\); it does not divide by
any circuit constant.

\begin{lemma}[The gate-path identity]\label{lem:gate-path-identity}
For every positive integer \(i\),
\begin{equation}\label{eq:gate-path-homogeneous}
 p_g^{[i]}=
 \begin{cases}\displaystyle\sum_j a_{g,j}X_j,&i=1,\\
 \displaystyle\sum_{u,v}b_{g,u,v}
             \sum_{r=1}^{i-1}p_u^{[r]}p_v^{[i-r]},&i>1.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
For a sum gate, its degree-\(i\) component is the sum of the two
predecessor components. For a product gate it is
\[
 p_a^{[0]}p_b^{[i]}+p_b^{[0]}p_a^{[i]}
       +\sum_{r=1}^{i-1}p_a^{[r]}p_b^{[i-r]}.
\]
Expand only the first two, degree-preserving terms. Each such expansion
moves to a smaller gate index, so it ends after finitely many moves.
Reaching a constant input gives zero. Every remaining term
ends either at a variable input, which contributes only in degree
one, or at the displayed product of two positive components. The choices
made before that endpoint are precisely the distinct paths counted
by \(c_{g,h}\). Collecting equal endpoints proves the formula.
\end{proof}

For example, the gate \(X_j+0\) computes a variable, but
only its variable \emph{input} ends a path in \(a_{g,j}\).
Counting the sum gate as well would double this contribution.
In contrast, at \(X_j+X_j\) the two edges to the same input
must both be counted, including in characteristic two.

For an assignment \(x\), define the formal series
\[
 E_g(T)=\sum_{r\ge0}p_g^{[r+1]}(x)T^r,
 \qquad A_g(x)=\sum_j a_{g,j}x_j.
\]
Lemma~\ref{lem:gate-path-identity} gives the exact identity
\begin{equation}\label{eq:gate-path-series}
 E_g=A_g(x)+T\sum_{u,v}b_{g,u,v}E_uE_v.
\end{equation}
For a finite stack \(w=(g_1,\ldots,g_k)\) and a budget \(b\ge0\),
put
\[
 W_b(w)=\sum_{r=0}^{b}[T^r]\prod_{j=1}^{k}E_{g_j}.
\]
The empty product gives \(W_b(())=1\). Multiplying
\eqref{eq:gate-path-series} by the remaining stack and taking the
first \(b+1\) coefficients gives
\begin{equation}\label{eq:stack-value-recurrence}
 W_b(g,w)=A_g(x)W_b(w)+
 \begin{cases}
 0,&b=0,\\
 \displaystyle\sum_{u,v}b_{g,u,v}W_{b-1}(u,v,w),&b>0.
 \end{cases}
\end{equation}
This calculation explains why one budget counts branching vertices,
without separately guessing a degree split at every product.

\subsection{The input dictionary and the constant dictionary}

There are \(N\) positions, with variables
\(X_{j,\gamma}\), where \(\gamma\in\{0,1,\bot\}\) and
\(\bot\) is the end mark. For a binary word \(w\) of length
less than \(N\), its assignment \(\iota(w)\) has value one at
\((j,w_j)\) for \(j<|w|\), at \((|w|,\bot)\), and zero
elsewhere. In particular every padded position has all its variables
zero. The input tree \(z\) has a preorder word \(w(z)\) with
\(|w(z)|=|z|\): the empty tree writes \(0\), and a pair writes
\(1\) followed by the words of its two children.

Choose integers \(M,m\ge0\) with \(S\le2^M\) and
\(N\le2^m\). Unused gate indices below \(2^M\) receive zero
coefficients. For these unused gates set \(E_g=0\) and pad
both coefficient arrays by zero in every unused gate index. This
extends \eqref{eq:gate-path-series} to every address the program
can guess. The constant dictionary is the binary tree
\[
 K=\operatorname{node}\bigl(
       \operatorname{node}(K_{\mathrm{prod}},K_{\mathrm{leaf}}),
       \operatorname{leaf}(p_{\mathrm{out}}^{[0]})\bigr).
\]
The first dictionary is full at depth \(3M\), and stores
\(b_{g,u,v}\) at the concatenation of the three gate addresses.
The second is full at depth \(M+m+2\). It stores
\(a_{g,(j,\gamma)}\) at the gate address, position address, and
two-bit code of \(\gamma\), using \(0\mapsto10\),
\(1\mapsto11\), and \(\bot\mapsto01\).
The unused code \(00\) and positions \(j\ge N\) store zero.
The product and leaf subtries have prefixes \(00\) and
\(01\), respectively. The constant term has prefix \(1\).
Every name ends with the power suffix \(0\), so the exponent
bound is \(1\).

A full binary tree of depth \(r\) has \(2^{r+1}-1\) nodes.
The two subtries begin at depth two. Thus the maximum path
length is \(2+\max(3M,M+m+2)\le3M+m+4\), even for \(M=0\).
Consequently
\begin{equation}\label{eq:low-degree-table-bounds}
 |K|\le2^{3M+1}+2^{M+m+3}+3,
 \qquad \operatorname{ht}K\le3M+m+4.
\end{equation}
No circuit coefficient is computed by a run. The finite constants
just defined are stored in \(K\), and a run writes their names.

Append the end mark to \(w(z)\), encode the three symbols by
the displayed two-bit trees, and repeatedly pair neighbouring entries.
An unpaired last entry is paired with the empty tree. After \(m\)
rounds one tree remains, with empty subtrees beyond the input.
Reading either child of an empty tree returns the
empty tree. At the end of the walk, map an empty entry to the unused
code \(00\). Thus every padded position has coefficient zero,
including positions below \(N\) but beyond the end mark.

A walk that guesses \(m\) branch bits chooses each position below
\(2^m\) once. The stored-name convention is little endian:
\[
 \operatorname{val}(b_0,\ldots,b_{m-1})
       =\sum_{i=0}^{m-1}b_i2^i.
\]
The root-to-leaf path \(p_0,\ldots,p_{m-1}\) selects position
\[
 \sum_{i=0}^{m-1}p_i2^{m-1-i}
       =\operatorname{val}(\operatorname{reverse}p).
\]
The first pairing round decides the least significant bit, and
its choice is read last by the root-to-leaf walk. Prepending each
chosen bit to the accumulator therefore writes exactly the reversed
path, with no second reversal.
Thus a leaf step at gate \(g\), naming the entry read at its
guessed position, has total weight
\[
 \sum_{j<2^m}a_{g,(j,\text{symbol at }j)}
       =\sum_{j,\gamma}a_{g,(j,\gamma)}\iota(w(z))_{j,\gamma}
       =A_g(\iota(w(z))).
\]
Terms outside the word and end mark are zero by construction.

\subsection{Literal programs for input preparation}
\label{sec:evaluator-primitive-programs}

The four programs below supply the primitive bounds used in
Proposition~\ref{prop:bounded-degree-evaluation}. They are the
input programs of \cite[Lemma~K.2]{Anthropic2026}, expressed in the
tree language already used for the cutting programs. The syntax
follows the accompanying Lean definitions for the guess and walk
(\texttt{Nc/Acc/Loop.lean}, lines~20--99), preorder traversal
(\texttt{NS1/Util.lean}, lines~22--72) and input dictionary
(\texttt{Nc/Acc/Prog.lean}, lines~18--106). For the coordinate
map see also \texttt{Nc/Acc/Trie.lean}, lines~164--229,
in the same development.

Write \(0=\varnothing\), \(1=\langle0,0\rangle\), and
\([a_1,\ldots,a_r]=
\langle a_1,\langle a_2,\ldots,\langle a_r,0\rangle\cdots\rangle\rangle\).
For a finite sequence \(l\), write \(\operatorname{list}(l)\)
for this proper-list tree encoding.
The expression \(I\) returns its argument, \(Q(a)\) returns the
quoted tree \(a\), \(H,T\) read its head and tail, and \(C\)
constructs a pair. Both projections send \(0\) to \(0\).
The expression \(G\) has two accepting branches, returning \(1\)
and \(0\), each with weight one and cost one.
The conditional \(\operatorname{If}(e,f,g)\) evaluates \(f\)
when the value of \(e\) is nonempty and evaluates \(g\) otherwise.
The call expression is \(\operatorname{Run}(e,f)\).
As before,
\[
 \operatorname{App}(b,a)=
   \operatorname{Run}(Q(\operatorname{code}(b)),a),\qquad
 \operatorname{Let}(a,b)=
   \operatorname{Run}(Q(\operatorname{code}(b)),a).
\]
Here \(a,b\) are program expressions. In particular every
displayed quotation contains the code of the stated finite
expression exactly once.

Identity, quotation and a guess each cost one step. A projection
adds one step, a pair adds one step to its two evaluations,
a conditional adds one step to its test and selected evaluation,
and a call adds one step to its code, argument and body evaluations.
Thus a quoted call or \(\operatorname{Let}\) has overhead two.
For the code-node count \(\operatorname{cs}\), the constructor rules are
\[
\begin{gathered}
 \operatorname{cs}(I)=5,\quad \operatorname{cs}(G)=17,\quad
 \operatorname{cs}(Q(a))=|a|+2,\\
 \operatorname{cs}(H(e))=\operatorname{cs}(e)+6,\qquad
 \operatorname{cs}(T(e))=\operatorname{cs}(e)+8,\\
 \operatorname{cs}(C(e,f))=\operatorname{cs}(e)+\operatorname{cs}(f)+11,\\
 \operatorname{cs}(\operatorname{If}(e,f,g))
   =\operatorname{cs}(e)+\operatorname{cs}(f)+\operatorname{cs}(g)+14,\\
 \operatorname{cs}(\operatorname{Run}(e,f))
   =\operatorname{cs}(e)+\operatorname{cs}(f)+15.
\end{gathered}
\]
Consequently
\(\operatorname{cs}(\operatorname{Let}(a,b))
=\operatorname{cs}(a)+\operatorname{cs}(b)+17\).
All aliases below stand for literal substitution of these
expressions, so repeated occurrences are counted separately.

\paragraph{A word of guessed bits.}
Put
\[
 \operatorname{Bits}_0=Q(0),\qquad
 \operatorname{Bits}_{M+1}
  =C\bigl(\operatorname{If}(G,Q(1),Q(0)),\operatorname{Bits}_M\bigr).
\]
Its accepting runs are in bijection with the \(M\)-bit words;
each run has weight one and returns the proper list of those
bits. This follows by choosing the first bit and then applying
the same statement to the tail. The time recurrence and code
recurrence are
\[
 t_0=1,\quad t_{M+1}=t_M+4,\qquad
 s_0=3,\quad s_{M+1}=s_M+50.
\]
Indeed the bit conditional costs three steps, and the outer pair
costs one. Its code size is
\(17+5+3+14=39\), and the pairing adds eleven.
Therefore every run costs \(4M+1\le6M+1\), and
\[
                  \operatorname{cs}(\operatorname{Bits}_M)=50M+3.
\]
This construction has a fixed number of guesses and no rejected
alternative encoding of a valid word.

\paragraph{A guessed walk with its reversed path.}
The environment is \(\langle t,a\rangle\), with a tree \(t\)
and a bit-list accumulator \(a\). Define
\[
\begin{split}
 S=\operatorname{If}\bigl(G,\,
  &C(T(H(I)),C(Q(1),T(I))),\\
  &C(H(H(I)),C(Q(0),T(I)))\bigr),\\
 \operatorname{Walk}_0&=I,\qquad
 \operatorname{Walk}_{m+1}
   =\operatorname{Let}(S,\operatorname{Walk}_m).
\end{split}
\]
A true choice reads the right subtree and prepends \(1\);
a false choice reads the left subtree and prepends \(0\).
Induction on \(m\) gives one accepting run for every
\(p\in\{0,1\}^m\), with output
\[
   \left\langle\operatorname{look}(p,t),
              [\operatorname{reverse}(p)]\mathbin{\Vert}a\right\rangle .
\]
Here \(\Vert\) denotes list concatenation, and
\(\operatorname{look}\) reads left at \(0\) and right at \(1\).
The projections of an empty tree are empty, so this statement
also covers paths that encounter empty subtrees before their
last bit.

On the read entry itself, the literal leaf-code expression
\[
                  U_{\rm sym}=\operatorname{If}(I,I,Q([0,0]))
\]
returns an existing two-bit letter unchanged and returns the
unused code \(00\) on an empty entry. Each run costs three
steps, and its code has \(5+5+7+14=31\) nodes.
These are fixed costs in the existing leaf-name allowance.

In either selected branch, the subtree expression costs three,
the accumulator pair costs \(1+2+1=4\), and their outer pair
costs eight in total. The guess and conditional add two.
Hence \(S\) costs ten and the quoted continuation adds two:
\[
 t(\operatorname{Walk}_0)=1,\qquad
 t(\operatorname{Walk}_{m+1})=12+t(\operatorname{Walk}_m).
\]
Every run therefore costs exactly \(12m+1\).
The displayed constructor rules give
\(\operatorname{cs}(S)=17+14+59+55=145\) and
\[
             \operatorname{cs}(\operatorname{Walk}_m)=162m+5.
\]

\paragraph{Writing the preorder word in front of a list.}
Fix two letter trees \(t_0,t_1\). The environment is
\(\langle\operatorname{code}(W),\langle z,a\rangle\rangle\).
Within it abbreviate
\[
 K=H(I),\quad Z=H(T(I)),\quad A=T(T(I)),\quad
 Z_\ell=H(H(T(I))),\quad Z_r=T(H(T(I))).
\]
Define the following finite expressions:
\[
\begin{split}
 R_r&=\operatorname{Run}\bigl(K,C(K,C(Z_r,A))\bigr),\\
 R_\ell&=\operatorname{Run}\bigl(K,C(K,C(Z_\ell,R_r))\bigr),\\
 W&=\operatorname{If}\bigl(Z,C(Q(t_1),R_\ell),C(Q(t_0),A)\bigr).
\end{split}
\]
The right-subtree computation occurs inside the argument of
the left-subtree call. Thus \(W\) returns the proper list
\[
 \operatorname{word}(z)\mathbin{\Vert}a,\qquad
 \operatorname{word}(0)=[t_0],\qquad
 \operatorname{word}(\langle x,y\rangle)
   =[t_1]\mathbin{\Vert}\operatorname{word}(x)
           \mathbin{\Vert}\operatorname{word}(y).
\]
This is proved by structural induction on \(z\), with an arbitrary
accumulator. The calls use the code \(K\) stored in the environment;
the expression defining \(W\) contains no quotation of itself.
Calling this finite expression with its code in the environment
therefore implements the indicated structural recursion.

For the time count, \(K,Z,A,Z_\ell,Z_r\) cost
\(2,3,3,4,4\), respectively.
Let \(u,v\) be the costs of the recursive calls on the left
and right subtrees. Direct substitution yields
\[
\begin{array}{c|c}
 \text{expression}&\text{cost}\\ \hline
 C(Z_r,A)&8\\
 C(K,C(Z_r,A))&11\\
 R_r&v+14\\
 C(Z_\ell,R_r)&v+19\\
 C(K,C(Z_\ell,R_r))&v+22\\
 R_\ell&u+v+25\\
 C(Q(t_1),R_\ell)&u+v+27\\
 W\text{ on a pair}&u+v+31\\
 W\text{ on }0&9 .
\end{array}
\]
Since \(|0|=1\) and
\(|\langle x,y\rangle|=|x|+|y|+1\), induction gives
\[
                         t(W,z,a)\le60|z|
\]
for every accumulator \(a\). There is exactly one accepting
run and it has weight one. Its code size is
\[
                    \operatorname{cs}(W)=|t_0|+|t_1|+271,
\]
since \(R_r,R_\ell\) have sizes \(107,191\), and the
conditional adds \(14+19\) to its two branches of sizes
\(204+|t_1|\) and \(34+|t_0|\).

\paragraph{Pairing neighbouring list entries.}
Use the environment
\(\langle\operatorname{code}(B),\operatorname{list}(l)\rangle\),
where \(l\) is a finite sequence of trees, and define
\[
 B=\operatorname{If}\left(
 T(I),\
 C\left(
    C(H(T(I)),H(T(T(I)))),
    \operatorname{Run}\bigl(H(I),C(H(I),T(T(T(I))))\bigr)
   \right),\
 Q(0)\right).
\]
If \(l\) has at least two entries, the output begins with their
pair and continues by applying \(B\) to the remaining list.
If it has one entry \(a\), the second read and the remaining
tail are empty, so the output is \([\langle a,0\rangle]\).
On the empty list it returns the empty list. These are precisely
the three defining clauses
\[
 \operatorname{pairL}([])=[],\quad
 \operatorname{pairL}([a])=[\langle a,0\rangle],\quad
 \operatorname{pairL}(a::b::l)=\langle a,b\rangle::
                                        \operatorname{pairL}(l).
\]
Each nonempty recursive step removes two entries, or the only
remaining entry, so the program halts on every proper list.

The condition \(T(I)\) costs two. In the nonempty branch,
the new entry costs \(3+4+1=8\).
The recursive argument costs \(2+4+1=7\), so the recursive
call costs \(u+10\) when its body's cost is \(u\).
The outer pair and the conditional give \(u+22\).
The empty case costs four. Consequently
\[
 t_B(0)=4,\qquad
 t_B(r)=22+t_B(\max(r-2,0))\quad(r>0),
\]
and
\[
 t_B(r)=22\lceil r/2\rceil+4\le40(r+1),\qquad
                         \operatorname{cs}(B)=175.
\]

For the size, the new entry has \(57\) nodes, the recursive
call has \(77\), and \(14+13+11+57+77+3=175\).

For an expression \(l\) returning a proper list, put
\[
 \mathcal P_0(l)=l,\qquad
 \mathcal P_{m+1}(l)=
 \mathcal P_m\!\left(
  \operatorname{App}(B,C(Q(\operatorname{code}(B)),l))\right).
\]
This expression performs \(m\) pairing passes. One pass adds
four steps to the execution of \(B\): two for pairing its
quoted code with the already evaluated list and two for the
quoted call. Since \(\operatorname{pairL}\) never increases
a list's length, a supplied list expression of cost \(c_l\)
and length \(r\) gives
\[
 t(\mathcal P_m(l))
       \le c_l+m(40(r+1)+10).
\]
The allowance ten is larger than the exact wrapper overhead four.
There is one occurrence of \(l\) in each substitution, and the
two occurrences of the quoted code of \(B\) give
\[
             \operatorname{cs}(\mathcal P_m(l))
                    =\operatorname{cs}(l)+380m.
\]

\paragraph{The complete input dictionary.}
Take
\[
 t_0=[1,0],\qquad t_1=[1,1],\qquad t_\bot=[0,1],
\]
and define
\[
 \operatorname{Tree}_m=
 H\!\left(\mathcal P_m\!\left(
  \operatorname{App}
    \bigl(W,C(Q(\operatorname{code}(W)),C(I,Q([t_\bot])))\bigr)
                          \right)\right).
\]
The inner call produces
\(\operatorname{word}(z)\mathbin{\Vert}[t_\bot]\) with its
one end mark. Its wrapper costs seven, so its time is at most
\(60|z|+7\). The list has length \(|z|+1\), because the
preorder word has one letter for every tree node.
The outer head adds one. Hence
\[
\begin{split}
 t(\operatorname{Tree}_m,z)
 &\le60|z|+7+m(40(|z|+2)+10)+1\\
 &\le60|z|+m(40(|z|+2)+10)+12.
\end{split}
\]
Every preprocessing step is deterministic and all runs halt.
For these fixed letter trees,
\(|t_0|=7\), \(|t_1|=9\), and \(|t_\bot|=7\).
The preceding code recurrences give
\(\operatorname{cs}(W)=287\) and
\[
                      \operatorname{cs}(\operatorname{Tree}_m)
                                      =637+380m.
\]
Thus every unrolled fragment has code size linear in its stated
bit length, with explicit coefficients.

The exact address map can also be checked from the pairing
clauses. For a list \(l\), the head and tail of its \(k\)-th
paired entry are its entries \(2k\) and \(2k+1\), with an empty
tree at every missing entry. Iterating this fact gives, for
\(\operatorname{length}(l)\le2^m\) and an \(m\)-bit path \(p\),
\[
 \operatorname{look}\left(p,
       \operatorname{hd}\bigl(
          \operatorname{list}(\operatorname{pairL}^{\,m}(l))\bigr)\right)
           =l_{\operatorname{val}(\operatorname{reverse}p)},
 \qquad
 \operatorname{val}(b_0,\ldots,b_{m-1})
     =\sum_{j=0}^{m-1}b_j2^j,
\]
where \(\operatorname{hd}\) is the data-tree head projection,
and a missing entry means the empty tree.
For \(m=0\) there is at most one entry. For the induction step
write \(p=q\mathbin{\Vert}[b]\). The first \(m\) reads select
the pair with index \(\operatorname{val}(\operatorname{reverse}q)\),
and the last read selects its \(b\)-th child; its index in the
original list is
\(2\operatorname{val}(\operatorname{reverse}q)+b
=\operatorname{val}(\operatorname{reverse}p)\).
This proves the formula, including every empty padded branch.
The walk accumulator therefore contains exactly the address
used by the coefficient dictionary.

\begin{lemma}[Primitive bounds for the evaluator]
\label{lem:evaluator-primitive-bounds}
The programs above implement the fixed-length guessed word,
the input walk, the preorder word and the repeated pairing
dictionary on all of their stated finite inputs.
Each guessed word or path has exactly one run; each deterministic
program has one run. All runs halt, have weight one and have
empty tallies. The bounds
\[
 6M+1,\qquad12m+1,\qquad60|z|,\qquad
 60|z|+m(40(|z|+2)+10)+12
\]
hold, respectively, and the guessed-word code size is \(50M+3\).
\end{lemma}
\begin{proof}
The output identities, decreasing recursion measures,
constructor counts and finite recurrences above prove each
assertion. None of these programs uses a named weight, so their
tallies are empty and their branch weights are one.
\end{proof}

\subsection{The evaluator and its finite costs}

The evaluator first chooses between its constant branch and its
positive-degree branch. The constant branch names
\(p_{\mathrm{out}}^{[0]}\) and accepts. For \(d\ge1\), the other
branch starts with the unary budget \(d-1\), the one-element stack
containing the output gate, and the input dictionary. Its loop is:
\[
\begin{array}{ll}
\text{empty stack:}&\text{accept};\\
\text{leaf choice at top }g:&
 \text{walk the input dictionary, name its leaf coefficient,
 pop }g;\\
\text{product choice at top }g:&
 \text{reject if the budget is zero; otherwise guess }u,v,\\
&\text{name }b_{g,u,v},\text{ replace }g\text{ by }u,v,
 \text{ and decrement the budget.}
\end{array}
\]
Each gate address is guessed in exactly \(M\) binary choices.
There are no guessed integer encodings of variable length.
The loop measure \(2b+|w|\) decreases by one in both choices,
so all runs halt. Starting from \((d-1,[\mathrm{out}])\), a run
has at most \(2d-1\) nonterminal rounds. Induction on this measure,
using \eqref{eq:stack-value-recurrence}, proves that its positive
branch has value \(W_{d-1}([\mathrm{out}])\). Adding the constant
branch gives exactly
\begin{equation}\label{eq:low-degree-evaluator-value}
 \sum_{i=0}^{d}p_{\mathrm{out}}^{[i]}(\iota(w(z))).
\end{equation}
For \(d=0\), use only the constant branch.

\paragraph{A loop with one copy of each guess.}
To specify both the cost and the multiplicities, write
\(\mathsf{use}\) for the name instruction and \(G\) for the
binary guess. For an environment \(e=(k,(b,(w,t)))\) write
\(b(e),w(e),t(e)\) for \(H(T(e)),H(T(T(e))),T(T(T(e)))\),
respectively. The first field \(k\) is the code of the loop.
Write \(g(e)=H(w(e))\), \(w'(e)=T(w(e))\). In the
continuations below set
\[
 e=H(I),\qquad u=H(T(I)),\qquad v=T(T(I)).
\]
Thus the continuation's argument is the old environment paired
with a result \((u,v)\). All abbreviations here denote literal
substitution in tree expressions. Put
\[
 \begin{split}
 \mathcal R(b',w_1)&=\operatorname{Run}\bigl(H(e),
       C(H(e),C(b',C(w_1,t(e))))\bigr),\\
 \mathcal T(i,j,k)&=\operatorname{append}\bigl(i,
    \operatorname{append}(j,\operatorname{append}(k,Q([0])))\bigr),\\
 \mathcal N(q,j,k)&=C(Q(0),C(Q(q),\mathcal T(g(e),j,k))),\\
 \mathcal V(N,F)&=\operatorname{If}(\mathsf{use}(N),\mathrm{fail},F).
 \end{split}
\]
The name starts with \(0q\), then the three lists, then the
power suffix \(0\). Since a use returns nil, \(\mathcal V\)
executes \(F\) after issuing the use. Let \(U_{\rm sym}\)
be the two-bit letter program of
Section~\ref{sec:evaluator-primitive-programs}. The leaf
and product branches are
\[
 \begin{aligned}
 L={}&\operatorname{Let}\bigl(
 C(I,\operatorname{App}(\operatorname{Walk}_m,C(t(I),Q(0)))),\\
 &\hspace{12mm}\mathcal V\bigl(
    \mathcal N(1,v,\operatorname{App}(U_{\rm sym},u)),
    \mathcal R(b(e),w'(e))\bigr)\bigr),\\
 P={}&\operatorname{Let}\bigl(
 C(I,C(\operatorname{Bits}_M,\operatorname{Bits}_M)),\\
 &\hspace{12mm}\mathcal V\bigl(
    \mathcal N(0,u,v),
    \mathcal R(T(b(e)),C(u,C(v,w'(e))))\bigr)\bigr).
 \end{aligned}
\]
In \(L\) the result \((u,v)\) is the letter tree and the
reversed path. In \(P\) it is the pair of guessed gate
addresses. Reusing the projections in both the name and the new
stack therefore reuses the \emph{same} guesses. With
\(\underline{b}\) the list of \(b\) zeros and \(\mathbf o\)
the output gate's bit list, the loop and initial call are
\[
 \begin{aligned}
 J_0&=\operatorname{If}\bigl(w(I),
        \operatorname{If}(G,L,\operatorname{If}(b(I),P,\mathrm{fail})),
        Q(0)\bigr),\\
 D_+&=\operatorname{App}\bigl(J_0,C(Q(\operatorname{code}J_0),
       C(Q(\underline{d-1}),C(Q([\mathbf o]),\operatorname{Tree}_m)))\bigr),\\
 D&=\operatorname{If}\bigl(G,\mathsf{use}(Q([1,0])),D_+\bigr).
 \end{aligned}
\]
For \(d=0\) set \(D=\mathsf{use}(Q([1,0]))\) directly.

\paragraph{Counting a round.}
The cost of \(\mathcal T\) beyond its three list expressions
is at most \(62\) times the sum of their lengths, plus
\(3\cdot41+1\), by the append bound in
Section~\ref{sec:repeated-cuts}. These lengths sum to
\(M+m+2\) in \(L\), and \(3M\) in \(P\).
The head \(g(e)\) costs six steps, \(u,v\) three each, and
\(\operatorname{App}(U_{\rm sym},u)\) eight.
The two prefix bits cost four, including their pairs. The
use and its conditional cost two more. The resulting name
costs are bounded by \(62(M+m)+271\) and \(186M+142\).
The two lets, including their respective argument computations,
cost \(12m+13\) in \(L\) and \(8M+7\) in \(P\), by
Lemma~\ref{lem:evaluator-primitive-bounds} and the exact
\(4M+1\) cost of \(\operatorname{Bits}_M\).
The two recursive wrappers add \(25\) and \(34\) steps
respectively. For example the first uses
\(1+3+1+3+1+4+1+6+5=25\), and the second replaces
the two fields of costs \(4,6\) by ones of costs \(5,14\).
The dispatch tests cost at most \(5+2+4=11\). Thus every
nonterminal round costs at most \(400(M+m)+2000\) beyond
the next call. The terminating test, branch selection, initial
quotations and call add fewer than thirty steps. Using at most
\(2d-1\) rounds and the input preparation bound gives
\begin{equation}\label{eq:low-degree-evaluator-time}
 (d+1)(800(M+m)+4000)
       +( |z|+2)(40m+60)+10m+100
\end{equation}
as a time bound, including the terminal tests and initial choice.

For the code count every append adds \(969\) nodes, every
let adds \(17\) beyond its two expressions, and a failure has
\(19\) nodes. The two continuations use exactly one unrolled
walk and two unrolled word guesses between them. Substitution
of the constructor sizes gives
\[
 \begin{aligned}
 |L|&=162m+3405,& |P|&=100M+3377,\\
 |J_0|&=100M+162m+6909,&
 |D|&\le204M+704m+2d+14575.
 \end{aligned}
\]
For the last bound \(J_0\) is quoted twice,
\(|\operatorname{Tree}_m|=637+380m\),
\(|\underline{d-1}|=2d-1\), and \(|[\mathbf o]|\le4M+3\).
The outer conditional adds \(17+14\) plus the \(31\) nodes
of the constant branch. The case \(d=0\) satisfies the
same inequality. Thus one may take \(c_{\mathrm{ev}}=15000\) in
\begin{equation}\label{eq:low-degree-evaluator-size}
 |D|\le c_{\mathrm{ev}}(M+m+1)+2(d+1).
\end{equation}

\begin{proposition}[Bounded-degree evaluation]
\label{prop:bounded-degree-evaluation}
For the circuit, input encoding, and table above, there is a tree
program with value \eqref{eq:low-degree-evaluator-value} on every
input \(|z|<N\). All its runs halt. Its constants and trie height
satisfy \eqref{eq:low-degree-table-bounds}, its time satisfies
\eqref{eq:low-degree-evaluator-time}, and its code satisfies
\eqref{eq:low-degree-evaluator-size}. It names only the zeroth
binary powers of its table constants.
\end{proposition}
\begin{proof}
The table, program, measure induction, and explicit counts above
establish every assertion. The case \(d=0\) is the single named
constant branch and obeys the same upper bounds.
\end{proof}

\section{From arithmetic circuits to evaluators of run sums}
\label{sec:universal-polynomial-accelerators}

Fix the finite-support weighted tree language and its universal
automaton from Proposition~\ref{prop:weighted-universal}. Its tapes,
states, and alphabet are fixed throughout this section. The maps
below give the circuit-to-program construction in
\cite[Lemma~K.3 and the proof of Theorem~N.5]{Anthropic2026}.
We first encode a matched trace by Boolean variables with a
unique completion at every unused tape position. The formula
projections of Propositions~\ref{prop:all-fields-hc-formula-sum}
and~\ref{prop:formula-sum-permanent} then give a circuit whose
low-degree part supplies the accelerator.

\subsection{A polynomial that records the input word}

Write \(s,q,g\) for the numbers of internal tapes, states, and
symbols, and \(\mathcal L\) for the finite action alphabet, of size
\(\lambda\). An action emits at most one symbol on one channel:
one of the two sides of an internal tape, or the input channel;
the idle action emits none. Its state transition has a weight
\(\mu_a(i,j)\in A\). A sequence of actions is matched when the
two emitted words of each internal tape agree. Its input word is
the word emitted on the input channel. These are precisely the
objects summed in the universal automaton; its separate simulation
proof establishes the required queue-causality invariant.

For integers \(t,N\ge1\), put
\begin{equation}\label{eq:universal-word-polynomial}
 \Phi_{t,N}(X)=
 \sum_{\substack{w\in\Gamma^*\\ |w|<N}}
   \operatorname{RunVal}_{t}(w)
   \left(\prod_{j<|w|}X_{j,w_j}\right)X_{|w|,\bot}.
\end{equation}
The run value includes the sum over all state paths from the fixed
initial state to the fixed accepting state. This is a polynomial of
degree at most \(N\). At the indicator assignment of a word \(u\),
one recorded monomial is nonzero only when \(w=u\): equality of
the end-mark position first gives the common length, and then the
symbol at every position must agree. Thus
\begin{equation}\label{eq:universal-word-evaluation}
           \Phi_{t,N}(\iota(u))=\operatorname{RunVal}_{t}(u).
\end{equation}

\begin{lemma}[Finite formula for matched traces]
\label{lem:matched-trace-formula}
Let
\[
                  B=t+N+q+s+g+\lambda+10.
\]
There is an arithmetic formula \(Q(X;y)\), with at most
\(1000B^6\) binary additions and multiplications, such that
\[
                       \Phi_{t,N}(X)=\sum_{y\in\{0,1\}^{r}}Q(X;y).
\]
Every summed bit occurs syntactically in the formula. Its constants
are automaton weights, zero, one, and minus one. The identity holds
over every commutative ring receiving the weights.
\end{lemma}
\paragraph{Proof outline.}
The auxiliary variables must encode each trace uniquely so that
summing over them preserves its weight. Counters and common word
cells enforce matching, with every unused cell forced blank.
Replacing each finite domain by a one-hot Boolean block then gives
indicator polynomials valid in every characteristic.

\begin{proof}
First use variables with finite domains, and then replace each by
a one-hot family of Boolean variables. Use one action per step, one common state and \(2s+1\)
channel counters at every boundary, a common symbol cell for each internal tape and
position less than \(t\), one input cell at each of the \(N\)
positions, and an input length \(d\in\{0,\ldots,N-1\}\).

Counters range from zero to \(t\). Internal cells have domain
\(\Gamma\cup\{\square\}\), with \(\square\) a new blank symbol.
Input cells have domain \(\Gamma\cup\{\bot,\square\}\).
There are at most \(6B^2\) finite variables, each with at most
\(B\) values. For example their total number is
\[
 t+(t+1)+(2s+1)(t+1)+st+N+1
                         =3st+3t+2s+N+3\le6B^2.
\]
Impose the following finite-domain relations, each of arity at
most three.

The boundary states are the prescribed initial and final states.
Every channel counter starts at zero. Its next value equals its
old value plus the indicator that the action emits on this
channel, a relation on two counters and one action. For every action time, tape side, and position \(p<t\),
an emission whose old counter equals \(p\) must equal the common
cell at \(p\). At the end, the two counters of an internal tape
are equal. A common cell is a symbol when its position is smaller
than that final count, and is blank otherwise. The analogous input
emission constraint compares with the input cell at its old
counter. The final input count is \(d\), and the input cells are
symbols before \(d\), the end mark at \(d\), and blank after
\(d\). In particular the final count condition excludes any
trace whose emissions would go past the last input cell. There
are at most \(10B^3\) relations. The internal and input emission
tests use \(2st^2+tN\) relations. The two fixed states,
initializations and updates, final tape comparisons, internal
blank tests, final input count and input cell tests use
\(2+(2s+1)(t+1)+s+st+1+N\) more.

For a finite variable with domain \(D\), the polynomial
\[
 \left(1-\prod_{a\in D}(1-y_a)\right)
          \prod_{\{a,b\}\subseteq D}(1-y_ay_b)
\]
is exactly the indicator of one-hotness on Boolean inputs.
For a relation of arity \(k\le3\), multiply
\[
                         1-\prod_{i=1}^{k}y_{a_i}
\]
over its forbidden tuples \((a_1,\ldots,a_k)\). On one-hot
inputs this is its exact indicator. Every negation here is the
arithmetic expression \(1+(-1)u\), so the assertion and its
operation count hold in characteristic two as well.

Multiply all these indicators. For each step also multiply the
transition factor
\[
 \sum_{a\in\mathcal L,\;i,j\in Q}
               \mu_a(i,j)y_{
                  \mathrm{action},a}y_{\mathrm{state},i}
                                      y_{\mathrm{nextstate},j}.
\]
Finally, for each input position and each symbol or end mark,
multiply \((1-y_{p,\gamma})+y_{p,\gamma}X_{p,\gamma}\).
On a valid assignment this last product is exactly the recorded
monomial in \eqref{eq:universal-word-polynomial}.

Fix a matched action sequence whose input has length less than
\(N\), and a state path with the prescribed endpoints. Its counters are
forced by the initial zero values and increment relations.
Its internal cells before the final count are the common emitted
word, and every later cell is forced blank. Its input length and
all input cells are forced by the input word. Thus there is exactly
one valid finite-domain assignment and a unique one-hot
Boolean encoding for that trace and state path. Conversely the
relations force the two tape words to agree cell by cell, and force
the stated input word and boundary states. Its transition weight is
the product of the corresponding matrix entries. Summing proves
the identity, including zero-weight paths and cancellations.

For a domain of size \(p\le B\), the nonempty test uses at
most \(3p+1\) operations, including the final negation. Each
pair exclusion uses four operations including its multiplication
into the product. Thus a one-hot indicator
including its multiplication into the accumulated product uses at
most \(20B^2\) operations. All such indicators therefore use at
most \(120B^4\). A forbidden tuple has at most three bits, and
its factor and multiplication into the product use at most six
operations; there are at most \(B^3\) tuples per relation. The
relations use at most \(60B^6\). The transition sums use at most
\(5t\lambda q^2\le5B^4\), and recording the input and multiplying
the remaining factors use at most \(20B^2\). Since \(B\ge10\),
their sum is smaller than \(1000B^6\). Every bit appears in its
one-hot indicator, even when some later relation makes it redundant.
\end{proof}

\subsection{The projections to the two polynomial families}

Proposition~\ref{prop:all-fields-hc-formula-sum} applied to the
formula just constructed gives a variable/constant substitution
\[
          \mathrm{HC}_{n_0}\longmapsto\Phi_{t,N},
                  \qquad n_0\le100000B^6.
\]
For the permanent we use the coupling and rosette in the proof
of Proposition~\ref{prop:formula-sum-permanent}. That proposition
is stated for a particular formula over fields. Here is why the
same proof applies to our formula over any commutative ring in
which \(2\) is invertible. Give each unsummed leaf a formal
weight. The acyclic formula graph represents addition by a choice
of paths and multiplication by concatenation. Its closing edge
and the unused vertices' loops make paths into cycle covers.
At each occurrence of a summed bit the coupling has total internal
weight one when both distinguished edges are used or both are
omitted, and zero otherwise. The six subpermanent identities of
that proof hold in \(\mathbb Z[1/2]\) by direct expansion.
Consequently a cover using \(j\) occurrences of a given bit
has rosette multiplicity \(1\) for \(j>0\) and \(2\) for
\(j=0\). This is \(\sum_{a=0}^1a^j\), with \(a^0=1\).
Multiplication over bits gives the Boolean sum as a polynomial
identity over \(\mathbb Z[1/2]\) in the formal weights.
Sending \(1/2\) to the inverse of \(2\) and the weights to
their formula values proves it over the given ring. For
Hamiltonian cycles the corresponding weight-preserving
bijections already give an identity over \(\mathbb Z\). To make its size explicit,
a formula of size \(u\) has an acyclic formula graph with at most
\(4u+2\) vertices. Its summed-bit occurrences number
\(\nu\le u+1\). Rosettes add \(2\nu\) vertices, subdivision
of their connectors adds \(\nu\), and the three-vertex
permanent coupling adds \(3\nu\). Hence its final order is at
most \(10u+8\le50(u+1)\). For both projections \(50(1000B^6+1)\le100000B^6\).
For a larger permanent order pad by an identity block with zero
cross entries. For a larger Hamiltonian order replace all exits
of a fixed vertex by a forced unit-weight chain ending at a new
vertex with those same exits. Every Hamiltonian cycle must use
the entire chain, and contraction of the chain is the inverse
weight-preserving map.

For binary input words, send \(X_{j,b_0}\) to \(X_{j,0}\),
\(X_{j,b_1}\) to \(X_{j,1}\), the end mark to the end mark, and
all other symbol variables to zero. The universal automaton's two
symbols are distinct. One can also deduce this directly from its
value property: the instances with program and argument respectively
\((\operatorname{quote}(\mathrm{nil}),\operatorname{fail})\) and
\((\operatorname{fail},\operatorname{quote}(\mathrm{nil}))\)
have equal encoded size but values one and zero. Identical symbols
would give identical automaton words, contrary to those values over
a nonzero coefficient ring. This proves injectivity of the displayed
two-symbol substitution on the actual input alphabet. From now on
\(\Phi_{t,N}\) denotes its image, with only the binary input
symbols and the end mark. The indicator evaluation on binary
words is unchanged.

Now fix \(H\ge32\), set
\[
       N=v^{H-32}+1,\qquad t=v^{H+1},\qquad
                         B_0=6(H+2)+1.
\]
For all sufficiently large \(v\), depending only on the fixed
automaton, \(B\le v^{H+2}\) and \(v\ge100000\). Therefore
\(100000B^6\le v^{B_0}\). The universal simulation cost obeys
\[
 C_{\mathrm{uni}}(|z|+v^H)\lg(|z|+v^H)^2
 \le 2C_{\mathrm{uni}}(H+1)^2v^H(\lg v)^2
 \le v^{H+1}.
\]
The last inequality holds at every sufficiently large \(v\).
Thus \eqref{eq:universal-word-evaluation} gives
\begin{equation}\label{eq:actual-universal-polynomial-value}
  \Phi_{t,N}(\iota(w(z)))=\operatorname{sum}(z)
\end{equation}
for every short \(v^H\)-plain instance. Under a coefficient map
\(A\to R\), both sides are mapped through that map: finite sums
and products of automaton entries commute with it.

\begin{proposition}[The circuit-to-accelerator map]
\label{prop:circuit-to-accelerator}
There are integers \(C_1,v_1\), depending only on the fixed
weighted language and \(H\), for which the following explicit
construction works. Given \(v\ge v_1\), an integer \(a\ge0\)
with \((\lg v)^{C_1a}\le v\), and a circuit over a commutative
\(A\)-algebra \(R\) with at most \(v^a\) gates for
\(\mathrm{HC}_m\), where
\(m\ge v^{B_0}\), it produces an accelerator at scale \(v\)
of size \(v^{C_1(a+1)}\). Its coefficient ring is the ring of
the given circuit. The construction also applies to the permanent
over coefficient rings in which \(2\) is invertible.
\end{proposition}
\begin{proof}
The displayed variable/constant projection yields a circuit for
\(\Phi_{t,N}\) with no increase in gates. Allowing the harmless
larger bound \(5v^a\le v^{a+5}\), apply
Proposition~\ref{prop:bounded-degree-evaluation} with \(d=N\),
\(M=\lg(v^{a+6})\), and \(m'=\lg(v^H)\). Write
\(\ell=\lg v\). Then
\[
             M\le(a+6)\ell,\qquad m'\le H\ell.
\]
Let \(c=c_{\mathrm{ev}}+10000\). Choose \(v_1\) so large
that \(\ell\ge c+H+9\), \(c(H+7)\ell\le v\), and the
preceding projection bounds hold. Set \(C_1=H+35\). For \(a=0\),
the displayed threshold gives \(c(a+H+7)\ell\le v\).
For \(a\ge1\),
\[
 a+H+7\le\ell\,2^a\le\ell^{a+1},\qquad
 c(a+H+7)\ell\le\ell^{a+3}
                 \le\ell^{(H+35)a}\le v.
\]
Consequently each linear time factor in
\eqref{eq:low-degree-evaluator-time} is at most \(v\).
Moreover \(d\le v^{H-24}\), \(|z|\le v^{H-32}\), and
\(7v\le v^8\). Indeed, \(d+1\le 2v^{H-24}\),
\(|z|+2\le3v^{H-24}\), and \(10m'+100\le v\).
The total time is at most
\[
                  7v^{H-24}v\le v^{H-16}.
\]
All runs halt by the stack measure, for every short input,
without imposing its plainness. Since \(\deg\Phi_{t,N}\le N\),
the value is the whole polynomial, and
\eqref{eq:actual-universal-polynomial-value} gives the required
value on every plain input.

The bounds \(2^M\le2v^{a+6}\) and \(2^{m'}\le2v^H\),
together with \eqref{eq:low-degree-table-bounds}, bound
the number of trie nodes by
\(16v^{3a+18}+32v^{a+H+6}+3\).
For the code, \eqref{eq:low-degree-evaluator-size} and
\(c(a+H+7)\ell\le v\) give \(v+2(d+1)\).
Both bounds yield
\[
 |K|,|D|\le v^{3a+H+35}
                   \le v^{(H+35)(a+1)}.
\]
The height is at most \((3a+H+35)\ell\). Put
\(k=3a+H+35\) and \(\beta=\lg\max(v^H,v^k)\).
For \(v\ge4\),
\[
 \beta\ge k(\ell-1)+1,\qquad
 k\ell\le2\beta\le\beta^2.
\]
Increasing the reported size only increases \(\beta\).
The exponent bound is \(1\le\beta^3\). This verifies each
clause in the definition of accelerator, including the height
and exponent constraints.
\end{proof}

\subsection{The same map for Laurent approximation}

Let \(K\) be a nonzero commutative \(A\)-algebra, with
\(2\) invertible in the permanent case. Let the circuit over
\(K[\epsilon,\epsilon^{-1}]\) have
output \(G_m+\epsilon E\), with \(E\in K[\epsilon][X]\).
Here \(G_m\) denotes the appropriate complete polynomial.
Every substituted variable or constant is independent of
\(\epsilon\). The induced substitution homomorphism therefore sends
this output to
\[
                  \Phi_{t,N}+\epsilon E',
                       \qquad E'\in K[\epsilon][X].
\]
Taking its components of degree at most \(N\) is a coefficientwise
\(K[\epsilon,\epsilon^{-1}]\)-linear operation. It gives
\[
      \Phi_{t,N}+\epsilon\sum_{i=0}^{N}(E')^{[i]}.
\]
At the zero-one indicator of a plain input its value consequently
lies in \(\operatorname{sum}(z)+\epsilon K[\epsilon]\).
The constant dictionary of the evaluator consists of finite sums
and products of the given Laurent constants, so all its entries
are Laurent polynomials. Its time, code, trie, and power bounds
are exactly those just proved, regardless of the possibly larger
degree of \(E'\). This is the actual approximate accelerator to
which Theorem~\ref{thm:approximate-accelerator-exclusion} applies
for the fixed cut data.

\section{Coefficient descent and the contracting-case bound}
\label{sec:field-contracting-conclusions}

We derive the contracting bound of \cite[Theorem~K.7,
p.~59, Theorem~M.3 and Theorem~N.5]{Anthropic2026} for
Hamiltonian cycles in every characteristic and the permanent
in characteristic different from two. Two coefficient changes
serve different purposes. Truncation leaves us in the field that
supplies the contraction. Descent allows one fixed field to give
a lower bound for all fields of its characteristic.

\subsection{The coefficient maps}

Let \(P\) be the prime field of a field \(F\), and let \(K\)
be an algebraic closure of \(P\). A polynomial with integer
coefficients first maps to \(P[X]\) and then to either \(F[X]\)
or \(K[X]\). We give a proof of
\cite[Lemmas~M.1 and N.2]{Anthropic2026} using a linear
retraction \(K\to P\) to preserve proper ideals.

For a fixed circuit graph, the desired output is a finite system of
polynomial equations in its constant inputs. The Nullstellensatz
solves these equations over \(K\). For approximation, we first
truncate in the original coefficient field so that the system still
has only finitely many unknowns.

\begin{lemma}[Descent of the constants of a fixed circuit]
\label{lem:circuit-constant-descent}
An integer polynomial computed over \(F\) by a circuit with
\(L\) gates is computed over \(K\) with the same circuit graph
and at most \(L\) gates.
\end{lemma}
\begin{proof}
Assign one independent variable \(Y_i\) to each constant input
node, and use that same variable at every outgoing use of the
node. Keep every edge, addition, and multiplication. Its output
becomes a polynomial \(P_C(X,Y)\)
over the prime field. Let \(I\subseteq P[Y]\) be the ideal
generated by all coefficients in \(X\) of \(P_C-f\).
Evaluation at the original constants gives a homomorphism
\(P[Y]/I\to F\) sending one to one, so \(I\) is proper.

The extended ideal \(IK[Y]\) is proper as well. Indeed choose a
\(P\)-linear map \(\pi:K\to P\) with \(\pi(1)=1\), by
extending \(1\) to a vector-space basis. If a finite combination
\(\sum h_i g_i=1\), with \(h_i\in K[Y]\) and \(g_i\in I\),
existed, applying \(\pi\) coefficientwise would give
\(\sum\pi(h_i)g_i=1\) in \(P[Y]\), a contradiction.
Choose a maximal ideal above \(IK[Y]\). Its residue field is
a finite extension of \(K\) by the Hilbert Nullstellensatz
\cite[Theorem~10.34.1]{Stacks00FV00FY}, hence equals \(K\).
The images of the \(Y_i\) give the required constants.
Induction along the unchanged gate graph proves that its output
is \(f\), because every coefficient of \(P_C-f\) vanishes.
\end{proof}

\begin{lemma}[Finite Laurent truncation in the same field]
\label{lem:same-field-laurent-truncation}
Let \(f\in F[X]\). A circuit of \(L\) gates over
\(F((\epsilon))\) whose output
is \(f+\epsilon E\), with \(E\in F[[\epsilon]][X]\), has
a replacement on the same gate graph over
\(F[\epsilon,\epsilon^{-1}]\) whose output lies in
\(f+\epsilon F[\epsilon][X]\). The coefficient field and
the coefficients of \(f\) are unchanged.
\end{lemma}
\begin{proof}
Choose an integer \(\Delta\ge1\) such that every original
constant has valuation at least \(-\Delta\). In the universal
circuit polynomial \(P_C(X,Y)\), its degree in the constant
variables is at most \(2^L\): an input degree is at most one,
addition takes a maximum, and multiplication adds the two
predecessor bounds. Truncate each constant by retaining precisely
its terms of exponent at most \(2^L\Delta\).

For a monomial of constant degree \(r\le2^L\), telescope the
change in its product into \(r\) terms, each with one changed
factor. That factor has valuation at least \(2^L\Delta+1\);
the other \(r-1\) factors have valuation at least
\(-\Delta\). Every changed product therefore has valuation at
least
\[
                   2^L\Delta+1-(r-1)\Delta\ge\Delta+1>0.
\]
The truncated circuit has finite Laurent constants and unchanged
nonpositive output coefficients. Its output is a finite Laurent
polynomial with no negative exponent and constant coefficient
\(f\), which proves the assertion over the original field
\(F\).
\end{proof}

\begin{lemma}[Descent of finite Laurent constants]
\label{lem:laurent-circuit-constant-descent}
For the prime field \(P\) and its algebraic closure \(K\)
fixed above, a circuit of \(L\) gates over
\(F((\epsilon))\) approximating an integer polynomial
\(f\) has a replacement on the same gate graph over
\(K[\epsilon,\epsilon^{-1}]\) whose output lies in
\(f+\epsilon K[\epsilon][X]\).
\end{lemma}
\begin{proof}
First apply Lemma~\ref{lem:same-field-laurent-truncation} over
\(F\). For each constant input node, replace its finitely many
Laurent coefficients by independent variables \(Y\), using
the same coefficient variable at every outgoing use of that node.
Impose the finite coefficient
equations requiring the output coefficient at exponent zero to
be \(f\), and all negative-exponent coefficients to vanish.
The original truncated constants solve these equations over
\(F\). The same proper-ideal and coefficientwise-linear-map
argument as above supplies a solution over \(K\). The resulting
finite Laurent output has no negative exponent and constant
coefficient \(f\), as asserted. No gate or constant occurrence
is added.
\end{proof}

The coefficient-descent maps preserve circuit syntax and solve
the displayed finite coefficient equations for the replacement
constants. These equations preserve the output identities.
For the permanent and Hamiltonian cycle
polynomials, the maps from \(\mathbb Z[X]\) are exactly
\[
 \sum_{\sigma\in S_m}\prod_iX_{i,\sigma(i)},\qquad
 \sum_{\sigma\text{ an }m\text{-cycle}}\prod_iX_{i,\sigma(i)}.
\]
Both formulas commute with every unital coefficient-ring map.

\subsection{The lower bound supplied by contraction}

Fix one field \(K\) for which the contracting alternative holds.
The group and cut construction provides a finite-type
subring \(A\subseteq K\), finitely supported generating weights,
and fixed integers \(h,H\) with \(H=16h\). Keep this one
choice of cut data in all applications of the accelerator theorems.
Let \(C_2,v_2\) be their exact-exclusion constants and
\(C_1,v_1,B_0\) the constants of
Proposition~\ref{prop:circuit-to-accelerator}. Increase \(C_2\)
and the fixed threshold to include the approximate-exclusion
constants as well. Put
\[
                 E=C_1(C_2+1)+1,
        c_{\mathrm{con}}=\frac{1}{32E B_0^2}.
\]
The constant depends on this field and the chosen cut data.

\begin{theorem}[Circuit lower bound in the contracting alternative]
\label{thm:contracting-circuit-bound}
Fix the contracting field \(K\) and the data above. For all
sufficiently large \(m\), every circuit computing
\(\mathrm{HC}_m\) over \(K\), or having output in
\(\mathrm{HC}_m+\epsilon K[[\epsilon]][X]\) over
\(K((\epsilon))\), has more than
\[
             2^{c_{\mathrm{con}}(\log_2m)^2/
                                      \log_2\log_2m}
\]
gates. The same holds for \(\mathrm{PER}_m\) when the
characteristic is different from two.
\end{theorem}
\paragraph{Proof outline.}
We choose \(v\) so that the family projection fits at order \(m\),
then bound the least circuit-size exponent \(a\). The single
inequality \((\operatorname{lg}v)^{E(a+1)}\le v\) supplies both
the construction and exclusion hypotheses. Approximation uses
truncation in the fixed field, preserving the contracting data.

\begin{proof}
Write \(L=\log_2m\), and let
\(v=\lfloor m^{1/B_0}\rfloor\). For all sufficiently large
\(m\), this exceeds all the fixed thresholds and \(v\ge4\).
The root definition and \(v+1\le v^2\) give
\[
             v^{B_0}\le m<(v+1)^{B_0}\le v^{2B_0},
                       \qquad \log_2v\ge L/(2B_0).
\]
Suppose a circuit with \(s\) gates obeyed the opposite bound.
Take the least nonnegative integer \(a\) with \(s\le v^a\).
Then
\[
       a+1\le 2B_0 c_{\mathrm{con}}L/\log_2L+2,
       \qquad \log_2\lg v\le2\log_2L
\]
for sufficiently large \(L\). Choose the threshold so that
\(4E\log_2L\le L/(8B_0)\). It follows that
\[
 E(a+1)\log_2\lg v
 \le4EB_0c_{\mathrm{con}}L+4E\log_2L
 \le L/(4B_0)\le\log_2v.
\]
Hence \((\lg v)^{E(a+1)}\le v\).

For exact computation the circuit-to-accelerator map gives a
scale-\(v\) accelerator over the nonzero \(A\)-algebra \(K\),
of size \(v^{C_1(a+1)}\). Both the map's hypothesis and the
exact exclusion's hypothesis hold, since
\[
          C_1a\le E(a+1),\qquad
                  C_2C_1(a+1)\le E(a+1).
\]
This contradicts Theorem~\ref{thm:exact-accelerator-exclusion}.
For approximation, apply only the same-field truncation of
Lemma~\ref{lem:same-field-laurent-truncation}, with \(F=K\),
if the original constants are infinite Laurent series. Thus the
field remains this fixed contracting field \(K\), and the
inclusion \(A\hookrightarrow K\) and all its cut data are
unchanged. No descent to another field is used at this step.
The final subsection of
Section~\ref{sec:universal-polynomial-accelerators} constructs
an approximate accelerator, with the same size, time,
name, and trie bounds. It contradicts
Theorem~\ref{thm:approximate-accelerator-exclusion} instead.
The permanent construction uses its explicit \(1/2\) coupling;
the Hamiltonian construction has no characteristic restriction.
\end{proof}

The field hypothesis here is on \(K\). If the algebraic
closure of the prime field has contracting parameters, the same
bound, with its constants and threshold, holds over every field
of that characteristic. Indeed, apply
Lemma~\ref{lem:circuit-constant-descent} or
Lemma~\ref{lem:laurent-circuit-constant-descent} to the proposed
small circuit before invoking the theorem. No transfer of price
spaces or contraction data between fields is required.

\subsection{Comparison of the numerical exponents}

For \(L=\log_2m\), the logarithm in the contracting bound is
\(c_{\mathrm{con}}L^2/\log_2L\). The flat estimate of
Theorem~\ref{thm:complete-network-four-thirds} has exponent
\(L^{4/3}/1600^2\). The comparison giving a common exponent
for both alternatives is in
Corollary~\ref{cor:all-fields-original-four-thirds}.
The mean-width estimate has exponent of order
\(L^{3/2}/(\log_2L)^{1/4}\). For a fixed contracting field,
the ratio of the contracting exponent to this last scale is
\[
 c_{\mathrm{con}}\frac{L^{1/2}}{(\log_2L)^{3/4}}
       \longrightarrow\infty.
\]
The mean-width argument, with its separate field-uniform
constants, appears in
Section~\ref{sec:mean-width-circuit-bound}.

\section{The complete-network bound in the flat alternative}
\label{sec:complete-network-flat-bound}

In the complete graph, crossing edges have two useful features.
Their signed directions have a large sum across every balanced
cut, and their endpoints are midpoints of scaled facet centres.
Combining these facts makes the difference-vector placement of
\cite[Proposition~E.5]{Anthropic2026} uniform in the number of blocks.
We need only the flat alternative and the estimate for a cube in
\cite[Proposition~E.9]{Anthropic2026}. A finer estimate using
Gaussian width will follow in Chapter~\ref{chapter-7}.

The power grouping below has the same multiplicity map as the
type expansion in \cite[Proposition~3.15]{BugarVrana2023UpperRead}. Both send an ordered word to its vector of occurrence counts, and
its type class supplies the corresponding multinomial
multiplicity. Here that multiplicity is an actual diagonal tensor
on the exposed parties. We specify its local maps because its
price depends on those parties. The localization used to preserve
an anchor is the contextual quotient operation stated in
Section~\ref{sec:tensor-cover-duality}. The decreasing-gauge and
minimal-functional method is also present in
\cite[Proposition~3.21 and the first proof of
Theorem~3.23]{BugarVrana2023UpperRead}.

\subsection{Spectral extension with a prescribed anchor}

For a map \(\pi:I'\to I\), let \(\pi_*T\) denote grouping
the tensor indices in each fiber, with the reassociation and
permutation maps of Section~\ref{sec:cover-price-bridge}.
For a nonempty subset \(P\subseteq I\), let
\(\Delta_P(q)\) be the diagonal tensor of dimension \(q\)
on \(P\), with one-dimensional spaces elsewhere. Write
\[
 g_\phi(P)=\log_2\phi(\Delta_P(2)),\qquad
 d_\phi(x,y)=g_\phi(\{x,y\}).
\]
The normalization argument in
\eqref{eq:cover-diagonal-exponent} applies to every such
placement and gives
\(\phi(\Delta_P(q))=q^{g_\phi(P)}\) for \(q\ge1\).
For a singleton, projecting to one nonzero coordinate and
embedding the vector show that its diagonal tensor is mutually
restricted with the scalar tensor, so its exponent is zero.

\begin{proposition}[Anchored extension of a cover valuation]
\label{prop:anchored-cover-extension}
Let \(\iota:I\hookrightarrow I'\) be an injection of finite
nonempty sets, let \(\pi_r:I'\to I\) be finitely many
retractions of \(\iota\), and let
\(\theta_r\ge0\), \(\sum_r\theta_r=1\).
For every cover valuation \(\phi\) on \(I\) and every tensor
\(C\) on \(I\), there is a cover valuation \(\phi'\) on
\(I'\) such that
\[
 \phi'(\iota_*C)=\phi(C),\qquad
 \phi'(T)\le\prod_{r:\theta_r>0}
                   \phi((\pi_r)_*T)^{\theta_r}
 \quad\text{for every }T.
\]
\end{proposition}
This is \cite[Proposition~A.7, p.~21]{Anthropic2026},
whose spectral points are cover valuations in our terminology.
The geometric mean on the right, closed under covers, agrees
with the old valuation on the embedded tensors. Localization
at the anchor, as in Section~\ref{sec:tensor-cover-duality},
then preserves the stated equality in passing to a minimal
upper functional.

\begin{corollary}[Preserving all old tensor values]
\label{cor:all-anchors}
One can take a single \(\phi'\) in
Proposition~\ref{prop:anchored-cover-extension} that preserves
\(\phi\) on every old tensor. If \(\phi\) is an ordinary normalized
spectral point on at least two parties, so is \(\phi'\).
\end{corollary}
\begin{proof}
Use as anchor the product of any finite list of nonzero old tensors.
On each factor the stated upper bound is the old value. Those
values are positive, and equality of their product forces equality
on every factor. Cover valuations form a compact set: the cover
inequalities and multiplicative identities are closed, and each
coordinate is at most the ordinary tensor rank. Thus the closed
conditions of preserving all old coordinates and satisfying the
common upper bound hold simultaneously by compactness.
For normalized input the enlarged binary diagonal has value at
least two by deleting the new indices, and at most two by a cover
by two pure tensors. Proposition~\ref{prop:cover-normalization}
gives the last assertion.
\end{proof}

For example, after adjoining a center \(o\) one may add any finite
list of radial sites \(t_i A_i\), \(0\le t_i\le1\), in one operation.
A common uniform variable \(v\) sends site \(i\) to \(A_i\) if
\(v\le t_i\), and to \(o\) otherwise. This gives a finite law of
retractions. Its wire bounds to the two endpoints add up to their
distance and hence are tight. Uniqueness of geodesics identifies
the new points, and the bound on tensor values gives the common
threshold estimate of Section~\ref{sec:rank-radial}.

\subsection{Grouping a sum at its exposed parties}

\begin{lemma}[The diagonal cost of a finite sum]
\label{lem:boundary-type-sum}
Let \(P\) be a nonempty subset of a finite party set \(V\).
Let \(T_1,\ldots,T_J\), with \(J\ge1\), have common
spaces at the parties in \(P\). For each \(j\), apply local
linear functionals at \(V\setminus P\) and the identity at
\(P\). When the resulting tensors sum to \(t\), every
cover valuation on \(V\) obeys
\[
                  \phi(t)\le
             J^{g_\phi(P)}\max_{1\le j\le J}\phi(T_j).
\]
The same bound holds when the functionals have finite Laurent
coefficients over the base field and their sum is
\(t+\epsilon E\), with no negative powers of \(\epsilon\).
The tensors \(T_j\) themselves remain over the base field.
\end{lemma}
\paragraph{Proof outline.}
Grouping tensor powers by type keeps the number of groups polynomial
in the power. The multinomial multiplicity is carried by one
diagonal on the exposed parties, whose price supplies the exponent
\(g_\phi(P)\). Finite Laurent coefficient extraction contributes
only a further polynomial factor.

\begin{proof}
First use ordinary functionals and expand the \(n\)-fold
tensor power of their sum. An ordered word
\((j_1,\ldots,j_n)\) has type
\(\tau=(\tau_1,\ldots,\tau_J)\), where
\(\sum_j\tau_j=n\). There are at most \((n+1)^J\)
types. Let \(M_\tau\) be the number of words of a type.
Then \(1\le M_\tau\le J^n\).

The sum of all terms of type \(\tau\) is a restriction of
\begin{equation}\label{eq:boundary-type-tensor}
              \Delta_P(M_\tau)
                    \otimes\bigotimes_jT_j^{\otimes\tau_j}.
\end{equation}
Here is the actual restriction. Order the factors on the right
first by \(j\), then by occurrence within \(j\). A basis label
of the diagonal tensor names one word of the given type.
At each party in \(P\), send that labeled, sorted tensor
product to the tensor product in the order of its named word,
using the corresponding permutation of local factors. At a
party outside \(P\), apply the sorted product of its
functionals, with \(\tau_j\) copies of the \(j\)-th one.
The common diagonal label forces the same word at every
exposed party. Summing that label gives exactly the desired
type contribution. These maps also cover repeated letters.

Let \(A=\max_j\phi(T_j)\). The cover by the type
contributions and the restriction
\eqref{eq:boundary-type-tensor} yield
\[
 \phi(t)^n\le
           (n+1)^J J^{n g_\phi(P)} A^n.
\]
Taking \(n\)-th roots and letting \(n\to\infty\) proves
the assertion. If \(A=0\), the displayed finite inequality
already gives \(\phi(t)=0\).

For Laurent functionals, choose an integer \(\Delta\ge0\)
containing every exponent of every coefficient in
\([-\Delta,\Delta]\). For each type and each party outside
\(P\), the sorted product functional in
\eqref{eq:boundary-type-tensor} has
exponents in \([-n\Delta,n\Delta]\). Write it as the
sum of these coefficient functionals times their powers of
\(\epsilon\). Extracting exponent zero from the tensor
product of these functionals requires at most
\[
                     (2n\Delta+1)^{|V\setminus P|}
\]
tuples of exponents. Each tuple gives another restriction of
the same tensor \eqref{eq:boundary-type-tensor}. The complete
sum has no negative exponent, so the constant coefficient of its
\(n\)-th power is exactly \(t^{\otimes n}\).
The preceding bound for \(\phi(t)^n\) therefore gains only
the displayed polynomial factor. Its \(n\)-th root tends
to one. This proves the Laurent assertion as well.
\end{proof}

\subsection{Midpoints and the facet-centre selector}

\begin{lemma}[A midpoint bound for diagonal tensors]
\label{lem:diagonal-midpoint-bound}
Let \(V\subset\mathbb R^d\) be finite, and let
\(a,b,m:I\to V\), with \(I\) finite and nonempty, satisfy
\(m_i=(a_i+b_i)/2\). For every \(\varepsilon>0\)
there is \(\delta>0\) such that every cover valuation
\(\phi\) on \(V\) and scalar \(c\ge0\) satisfying
\[
 \left|c\,d_\phi(x,y)-\|x-y\|_2\right|\le\delta
                    \quad(x,y\in V)
\]
obey
\[
 c\,g_\phi(m(I))
 \le\frac{c\,g_\phi(a(I))+c\,g_\phi(b(I))}{2}
                                               +\varepsilon.
\]
Writing \(D=\operatorname{diam}V\) and \(r=|I|\), one
valid choice is
\[
 \delta=\min\left(1,\,
       \frac{\varepsilon^2}{r^2(3D/2+15/4)}\right).
\]
\end{lemma}
\begin{proof}
Use the extension of \cite[Lemma~E.8, pp.~35--36]{Anthropic2026}
with Corollary~\ref{cor:all-anchors}. Adjoin a set \(Q\) of new
parties \(i'\), sent simultaneously to \(a_i\) or simultaneously to
\(b_i\) with probabilities \(1/2,1/2\). The new exponent
\(g_{\phi'}(Q)\) is at most the average of the two old exponents.
Indeed, for \(h\) coincident labels use
\(e_j\mapsto e_j^{\otimes h}\) and its inverse on these vectors,
extended by zero on the other basis vectors.

In the realization of \(w=c\,d_{\phi'}\) of
Proposition~\ref{prop:cover-price-realization}, \(i'\) is the
midpoint of \(a_i,b_i\), since both distances are at most half
their distance \(\lambda\). This includes \(\lambda=0\) in the
metric quotient. The distances from \(m_i\) to those endpoints
are at most \(\lambda/2+3\delta/2\). Thus
Lemma~\ref{lem:geom-squared-midpoint} gives
\[
 w(i',m_i)^2\le(\lambda/2+3\delta/2)^2-\lambda^2/4
 \le 3D\delta/2+15\delta^2/4.
\]
Transport the common binary label from \(Q\) by a wire from
each \(i'\) to \(m_i\), checking equality at the sender and
extracting repeated labels at the receiver. The total additional
cost is at most \(r\sqrt{3D\delta/2+15\delta^2/4}\le\varepsilon\).
\end{proof}

\begin{proposition}[The facet-centre selector]
\label{prop:facet-centre-selector}
Let the base field have the flat property of
Theorem~\ref{thm:flat-contracting-alternative}. Let
\(V\subset\mathbb R^k\) be finite and contain a nonempty
set \(P\subseteq\{\pm e_i/2:1\le i\le k\}\).
For every \(\varepsilon>0\), there are a cover valuation
\(\phi\) on \(V\) and \(c\ge0\) such that
\[
 \left|c\,d_\phi(x,y)-\|x-y\|_2\right|\le\varepsilon
          \quad(x,y\in V),\qquad
                     c\,g_\phi(P)\le\sqrt{k}+\varepsilon.
\]
\end{proposition}

This is \cite[Proposition~E.9, p.~36]{Anthropic2026}.
In its averaging argument, for each sign vector
\(\sigma\in\{-1,1\}^k\) send \(\pm e_i/2\) to
\(\pm\sigma_i\sigma/2\). Only two antipodal values occur,
at distance \(\sqrt k\). The average over the \(2^k\)
maps fixes every point. Repeated midpoints therefore give
the assertion, with the finite set enlarged to contain all
intermediate sites before applying flatness.

\subsection{The complete-network polynomial and balanced gates}

For integers \(k\ge2\) and \(\ell\ge1\), put \(q=2^\ell\).
Give every edge \(\{a,b\}\) of the complete graph on
\(\{1,\ldots,k\}\) a colour in \(\{1,\ldots,q\}\).
At vertex \(a\), a local colour tuple is
\(\rho\in\{1,\ldots,q\}^{\{1,\ldots,k\}\setminus\{a\}}\).
Use a separate variable \(X_{a,\rho}\) for each such tuple
and define
\begin{equation}\label{eq:complete-network-polynomial}
 f_{k,\ell}(X)=
       \sum_{\gamma:\binom{[k]}2\to[q]}
                     \prod_{a=1}^k X_{a,\gamma|_a}.
\end{equation}
This has \(kq^{k-1}\) variables, in \(k\) blocks, and
degree one in each block. Its coefficient tensor, with one
party for each ordered edge end \((a,b)\), \(a\ne b\),
is exactly the product of dimension-\(q\) wires on paired
ends. Indeed its coefficient at chosen end colours is one
when the two ends of every edge agree, and zero otherwise.
This is the product of the wire coefficients. Grouping the
ends at each vertex gives precisely the block coefficient
tensor of \eqref{eq:complete-network-polynomial}.

The following balanced decomposition is the block-degree
version of the gate decomposition in
\cite[Lemma~E.4]{Anthropic2026}. Its use of homogeneous
components is related by the component map below to the
circuit methods of
\cite[Fact~1 and Lemma~1]{VSBR1983Read}.
The component map records one degree for every variable
block. For the component \(p_\alpha\) of multidegree
\(\alpha\in\mathbb N^k\), its exact relation to the
ordinary homogeneous component is
\[
                         p^{[d]}=\sum_{|\alpha|=d}p_\alpha.
\]
The components used below are \(p_{\mathbf1_A}\).
The proof here keeps this finer vector, so it
establishes the exact support restrictions required by the
network tensor.

\begin{lemma}[Balanced products with one term per gate and oriented cut]
\label{lem:complete-network-balanced-gates}
For a circuit over a commutative ring, with \(L\) gates and
\(k\ge2\) variable blocks, let \(f\) be the output component
of degree one in every block. Then
\[
 f=\sum_{\substack{S\subseteq[k]\\ k/3\le |S|\le2k/3}}
                         \sum_{\delta=1}^L g_{S,\delta}
                                                   h_{S,\delta},
\]
where \(g_{S,\delta}\) has degree one in the blocks of
\(S\) and no other variables, and \(h_{S,\delta}\) has
degree one in the complementary blocks and no other variables.
Zero terms are permitted.
If \(k\ge4\), one may take \(L\) to count only the binary
operation gates, allowing subtraction as well as addition and
multiplication.
\end{lemma}
\paragraph{Proof outline.}
We descend through the larger block support until its size is
balanced. Collecting all contributions ending at the same gate
gives one coefficient for each pair \((\delta,S)\), so repeated
uses of a circuit gate preserve the stated number of terms.

\begin{proof}
For a gate polynomial \(p_\gamma\) and a subset \(A\),
write \(p_{\gamma,A}\) for its component with degree one
in the blocks in \(A\) and zero in the remaining blocks.
We prove by induction on the ordered gate graph that, whenever
\(|A|>2k/3\), this component is a sum
\[
 p_{\gamma,A}=
 \sum_{\substack{S\subseteq A\\ k/3\le|S|\le2k/3}}
                      \sum_{\delta=1}^L
                           p_{\delta,S}H_{\gamma,A;\delta,S},
\]
where each \(H_{\gamma,A;\delta,S}\) has degree one
in \(A\setminus S\) and no variables outside those
blocks. This also specifies how all repeated uses of a
gate are gathered into a single coefficient \(H\).

At an input gate the left side is zero, because
\(|A|\ge2\). At an addition gate, add the two displayed
expansions. At a multiplication gate with predecessors
\(\gamma_1,\gamma_2\), the component is
\[
           \sum_{B\sqcup C=A}
                         p_{\gamma_1,B}p_{\gamma_2,C}.
\]
For each ordered partition choose its larger part, breaking
ties by choosing \(B\). Its size is greater than \(k/3\).
If it is at most \(2k/3\), use the corresponding predecessor
gate as \(\delta\) and the other factor as \(H\).
If it is larger than \(2k/3\), substitute the induction
formula for that predecessor and multiply its coefficient
\(H\) by the other factor. Their block sets are disjoint,
so the stated degree and variable-support conditions persist.
After collecting by \((\delta,S)\), there is one term
for every such pair. The induction is on the gate order,
including when the larger part is all of \(A\), so no
recursive step returns to its current gate. Apply this to
the output and \(A=[k]\). For subtraction take the signed
difference of the expansions. For \(k\ge4\), every eligible
\(S\) has at least two elements, so \(p_{\delta,S}=0\) at
each input gate. Dropping all these terms proves the last
assertion. We index the cuts by \(S\) throughout. Combining
the two orientations could double the bound for a single cut.
\end{proof}

For \(f_{k,\ell}\), each sum over \(\delta\) for a fixed
\(S\) has the following tensor realization. Introduce two
hub parties. Connect every end belonging to a vertex in
\(S\) to the first hub, and every other end to the second,
using dimension-\(q\) wires. Connect the two hubs by a
dimension-\(L\) wire. At the first hub use the functional
whose coefficient at the end-colour tuple and central label
\(\delta\) is the corresponding coefficient of
\(g_{S,\delta}\). Use the coefficient of
\(h_{S,\delta}\) at the other hub. The central label
contracts to \(\sum_{\delta=1}^L\), and every boundary
party uses the identity map. Thus the product of these
wires, denoted \(T_S\), gives exactly the \(S\)-summand.
All inactive hub spaces are one-dimensional.

The same construction works for a circuit approximating
\(f_{k,\ell}\). Apply the same-field finite Laurent
truncation of Lemma~\ref{lem:same-field-laurent-truncation}
first. Taking the component of degree one in each block
commutes with coefficient extraction in \(\epsilon\).
Consequently the finite Laurent sum of the hub contractions
has constant coefficient equal to the complete-network
tensor and no negative coefficients. This is precisely the
Laurent case of Lemma~\ref{lem:boundary-type-sum}. The
wire tensors \(T_S\) remain over the original field.

\subsection{One displacement for fixed and growing block counts}
\label{sec:complete-network-fixed-blocks}

\begin{proposition}[A uniform lower bound from facet centres]
\label{prop:complete-network-flat-lower-bound}
\label{prop:complete-network-fixed-blocks}
Suppose \(F\) has the flat property of
Theorem~\ref{thm:flat-contracting-alternative}. Let \(k\ge2\),
\(\ell\ge1\), \(N=\binom{k}{2}\), and \(s_0=\lceil k/3\rceil\).
A circuit of size \(L\) computing \(f_{k,\ell}\), or approximating
it by same-field Laurent polynomials, satisfies
\[
 \log_2 L\ \ge\
 \ell\sqrt{k s_0(k-s_0)/2}-
        \sqrt{2N\ell\, k\sqrt{2k}}
 \ \ge\ \ell k^{3/2}
 \left(\frac13-2^{1/4}\frac{k^{1/4}}{\sqrt\ell}\right).
\]
In particular \(\log_2 L\ge \ell k^{3/2}/5\) for
\(\ell\ge100\sqrt k\). For \(k\ge4\), \(L\) may count only
binary operations.
\end{proposition}

\paragraph{Proof outline.}
A cut puts one supplier on each side. Moving the two suppliers
apart saves a linear amount on the wires that reach the terminals,
at a quadratic loss. The cost of indicating the cut is independent
of that displacement. We bound it at the very same terminals and
then optimize the displacement.

\begin{proof}
Place the ordered ends at
\(r_{ab}=(e_a-e_b)/(2\sqrt2)\), \(a\ne b\), and write \(P\)
for their set. Each end has norm \(1/2\) and its mate is its
negative. For any prescribed finite set of additional sites and
any \(\delta>0\), there is a scaled cover valuation with all
distances accurate to \(\delta\) and
\begin{equation}\label{eq:root-diagonal}
                       c\,g_\phi(P)\le\sqrt{2k}+\delta .
\end{equation}
Indeed, adjoin the sites \(\pm e_i/\sqrt2\). Apply
Proposition~\ref{prop:facet-centre-selector} after dividing the
whole configuration by \(\sqrt2\), then multiply the scale back.
The diagonal on these \(2k\) sites costs at most
\(\sqrt{2k}+\delta/2\), with wire tolerance made arbitrarily small.
Each \(r_{ab}\) is the midpoint of \(e_a/\sqrt2,-e_b/\sqrt2\).
Use Lemma~\ref{lem:diagonal-midpoint-bound} with error \(\delta/2\).
Both image diagonals are restrictions of the one just bounded,
by deleting unused copies of the common label.

Let \(S\) be balanced, \(s=|S|\). Internal pairs cancel in
\[
 w_S=2\sum_{a\in S,\,b\ne a}r_{ab}
   =\frac{(k-s)\mathbf1_S-s\mathbf1_{S^c}}{\sqrt2},
 \qquad
 \|w_S\|_2^2=\frac{k s(k-s)}2 .
\]
Thus \(\|w_S\|_2\ge W=\sqrt{k s_0(k-s_0)/2}\).
Fix \(\eta>0\) different from \(1/2\) and use as additional
sites all the pairs \(\pm o_S\) with \(o_S=\eta w_S/\|w_S\|_2\).
They are disjoint from \(P\). Join the ends of \(S\) to \(o_S\)
and those of its complement to \(-o_S\). Concavity of the square
root at \(1/4\) gives
\(\|r-o\|_2\le 1/2-2\langle r,o\rangle+\eta^2\)
for \(\|r\|_2=1/2\), \(\|o\|_2=\eta\). The sum of the \(2N\)
lengths is at most
\begin{equation}\label{eq:complete-network-hub-saving}
                       N-2\eta W+2N\eta^2 .
\end{equation}

For this cut put a \(2^\ell\)-dimensional wire on each of
the \(2N\) links and an \(L\)-dimensional wire between the hubs.
The hub functionals for the two factors in
Lemma~\ref{lem:complete-network-balanced-gates} read the incident
colours and the common gate index. Their values are the corresponding
coefficients of the two factors. Summing that index therefore gives
the term for \(S\). Fill unused entries with zero. When different cuts
use the same sites the functionals may still be chosen separately
in every summand. In the Laurent case extraction of the indicated
multidegree preserves the constant term and vanishing of the negative
part of the sum.

Apply Lemma~\ref{lem:boundary-type-sum} with at most \(2^k\)
cuts. The target consists of \(N\) wires of length one, and
the two hubs have distance \(2\eta\). Taking logarithms and
multiplying by \(c\), we obtain
\begin{align*}
 \ell N(1-\delta)
 &\le k(\sqrt{2k}+\delta)
 +\ell(N-2\eta W+2N\eta^2+2N\delta)\\
 &\hspace{20mm} +(2\eta+\delta)\log_2 L.
\end{align*}
The valuation may change with \(\delta\), but every other quantity
in this inequality is fixed. Letting \(\delta\downarrow0\) gives
\begin{equation}\label{eq:complete-network-price-comparison}
           \log_2 L\ge\ell W-N\ell\eta-\frac{k\sqrt{2k}}{2\eta}.
\end{equation}
By continuity this holds even at \(\eta=1/2\).
Choose \(\eta=\sqrt{k\sqrt{2k}/(2N\ell)}\). Now
\(s_0(k-s_0)\ge 2k^2/9\), \(2N\le k^2\), and
\(1/3-2^{1/4}/10>1/5\).
\end{proof}

The comparison with \cite[Propositions~E.5 and E.10,
Appendix~N]{Anthropic2026} concerns the uniformity of the first
placement. With the cut index charged at the unrestricted scale
\(c\), its coefficient \(1/6\) requires a threshold depending
on \(F,k\). With terminals directly at opposite facet centres,
the uniform bound uses coefficient \(1/16\). In
\eqref{eq:root-diagonal} we pay for the difference vectors by
one more midpoint, so the same calculation gives both conclusions.

\subsection{The explicit polynomial projections}

\begin{lemma}[An incidence sum as a permanent]
\label{lem:incidence-sum-permanent}
Let \(R\) be a commutative ring with \(2\) invertible.
Let \(v:B\to U\) and \(w:B\to C\) be surjections of
finite sets, and let \(W_n(x,r)\in R\) for
\(n\in B\) and \(x,r\in\{0,1\}\).
The polynomial expression
\[
        \sum_{x:U\to\{0,1\}}\sum_{r:C\to\{0,1\}}
                 \prod_{n\in B} W_n(x_{v(n)},r_{w(n)})
\]
is the permanent of a matrix of order \(3|B|\).
Its entries are \(0,\pm1,\pm1/2\), or sums of values
\(W_n(x,r)\) having the same \(w(n)\).
\end{lemma}
Use the matrix of \cite[Proposition~E.1, pp.~31--32]{Anthropic2026}.
Choose a permutation \(\sigma\) which is one cycle on
each fiber of \(v\), and a permutation \(\rho\) which
is one cycle on each fiber of \(w\). For each \(n\in B\)
use three column variables \(A_n,B_n,C_n\) and the
three row forms
\[
 \begin{split}
 &\frac12(A_n+B_n+A_{\sigma n}-C_n),\\
 &A_n+B_n-A_{\sigma n}+C_n,\\
 &W_n(1,1)C_n+W_n(0,1)B_n\\
 &\hspace{35mm}
       +W_{\rho n}(1,0)C_{\rho n}
       +W_{\rho n}(0,0)B_{\rho n}.
 \end{split}
\]
In extracting \(\prod_n A_nB_nC_n\) the first two forms
contribute \(A_nB_n+A_{\sigma n}C_n\) modulo squares.
Calling the first choice \(x_n=1\), the exponent of \(A_n\)
is \(x_n+1-x_{\sigma^{-1}n}\), which forces constancy along
each cycle. This leaves \(C_n\) for bit one and \(B_n\)
for bit zero. Calling the local choice in the third row
\(r_n=1\) gives the same condition with \(r,\rho\). The resulting
weight is exactly the product in the sum. Coincident choices
are expanded separately, including on singleton cycles.

A Boolean clause with literals on bits \(y_i\) and weight
\(z\) contributes \(z\) when all its literals hold and
contributes one otherwise. Introduce a bit \(r\) for
that clause. At an incidence \(n\) set the factor for
\(r=0\) equal to one. For \(r=1\), set it equal to
the indicator of the literal, multiplied by \(z-1\)
at one designated first incidence. Summing \(r\) gives
\[
               1+(z-1)\prod_{\text{literals }i}
                         \mathbf1_{\text{literal }i}.
\]
When every clause is nonempty and every bit occurs,
the incidence maps to bits and clauses are surjective.
If clause weights are variables or constants, each
entry of the matrix in
Lemma~\ref{lem:incidence-sum-permanent} is affine in
one clause-weight variable because
all the terms entering an entry come from one clause,
and each is constant or a scalar multiple of \(z-1\).

\begin{proposition}[Complete-network projections with sizes]
\label{prop:complete-network-projections}
For \(k\ge2,\ell\ge1\), the polynomial \(f_{k,\ell}\)
is an affine projection of \(\mathrm{PER}_m\) whenever
\[
                   m\ge3k^3\ell\,2^{k\ell}
\]
over every field of characteristic different from two.
It is a variable/constant projection of
\(\mathrm{HC}_m\) whenever
\[
                   m\ge400k^3\ell\,2^{k\ell}
\]
over every field. In the circuit convention counting all
input, addition, and multiplication gates, either projection
takes a size-\(s\) circuit to a circuit of size at most
\(5s\). The same statement holds for approximating circuits,
over the same coefficient field.
\end{proposition}
\paragraph{Proof outline.}
Encode each edge colour by bits and select one satisfied local-colour
clause at every vertex. Its weighted Boolean sum has exactly the
complete-network monomials. The incidence lemma and the
formula-to-Hamiltonian map then give the two projections, and
forced-edge padding supplies every larger order.

\begin{proof}
Represent each edge colour by \(\ell\) bits. For each
vertex \(a\) and local bit assignment \(\rho\), use
a clause whose \((k-1)\ell\) literals prescribe
that assignment, and whose weight is \(X_{a,\rho}\).
For a fixed global bit assignment there is exactly one
satisfied clause at each vertex. The product of clause
weights is therefore the corresponding monomial of
\eqref{eq:complete-network-polynomial}, and its Boolean
sum is \(f_{k,\ell}\). Every bit occurs, and every
clause is nonempty. The total number of literal incidences is
\[
       b=k(k-1)\ell\,2^{(k-1)\ell}
                                  \le k^3\ell\,2^{k\ell}.
\]
The preceding incidence construction gives a permanent
matrix of order \(3b\) with entries affine in one variable.
Pad with an identity block to obtain every larger order.
The permanent then factors as the old permanent times one,
which proves the stated permanent projection.

For comparison, the incidence construction of
\cite[Proposition~M.2]{Anthropic2026}, given in
Proposition~\ref{prop:hamiltonian-grid-projection}, has order
\(40b\) when the local weights themselves are allowed as entries.
Here we require each entry to be a variable or a constant. Use
the formula
\[
       Q(X;y)=\prod_{\text{clauses }c}
          \left(1+(X_c-1)
                    \prod_{i\text{ in }c}\lambda_i(y)\right),
\]
where a positive literal is \(y_i\) and a negative one is
\(1+(-1)y_i\). A clause of length \(h\) uses at most
\(2h\) operations for its literals, \(h-1\) for their
product, and three for subtracting one from its weight,
multiplying, and adding one. Multiplying the clause
factors uses one fewer operation than the number of clauses.
Since each clause has at least one literal, the total
number \(s_Q\) of additions and multiplications satisfies
\[
                        s_Q\le7b.
\]
Each bit occurs syntactically. Proposition
~\ref{prop:all-fields-hc-formula-sum} gives
\(\sum_yQ(X;y)=f_{k,\ell}\) as a projection of
\(\mathrm{HC}_n\) with
\[
                    n\le50(s_Q+1)\le400b.
\]
This construction uses the constants of \(Q\), zero,
and one, so it works in every characteristic.

For completeness, the padding map for Hamiltonian cycles
can be given without choosing a special edge of the
constructed graph. For \(m=n\), use the identity
substitution. For \(m>n\), in the complete
\(n\)-vertex polynomial replace vertex \(1\) by the
directed chain \(1\to n+1\to\cdots\to m\), of unit weights.
Keep old incoming weights into vertex \(1\). Put its old
outgoing weights on edges from vertex \(m\). Retain all
old edges between the other vertices and set every other
edge to zero. A nonzero Hamiltonian cycle traverses the
whole chain consecutively and contracts uniquely to an old
Hamiltonian cycle, with the same weight. This establishes
the projection at every order \(m\ge n\).

An affine substitution \(aX+b\) can be supplied at an
old variable input by one variable, two constants, a
multiplication, and an addition. Replacing every input
this way and keeping the old operation graph uses at
most \(5s\) gates. The Hamiltonian projection has only
variables and constants and satisfies this bound as well.
All substitution coefficients lie in the original field
and are independent of \(\epsilon\). Substituting in
\(G+\epsilon E\) therefore gives
\(f_{k,\ell}+\epsilon E'\) with regular error \(E'\).
No negative power is introduced. This proves the
approximation assertion.
\end{proof}

\subsection{The four-thirds exponent without a mean-width estimate}

The following consequence of
\cite[Theorem~E.11, Appendices~M and~N]{Anthropic2026}
also follows with the variable and constant projections above.

\begin{theorem}[Four-thirds bound in the flat alternative]
\label{thm:complete-network-four-thirds}
There is an absolute integer \(m_0\) such that, over every
field with the flat property, every circuit computing or
approximating \(\mathrm{HC}_m\), for \(m\ge m_0\),
has more than
\[
                2^{(\log_2m)^{4/3}/1600^2}
\]
gates. The same holds for \(\mathrm{PER}_m\) in
characteristic different from two.
\end{theorem}
\begin{proof}
Take \(r=\lfloor((\log_2 m)/200)^{1/3}\rfloor\), \(k=r^2\)
and \(\ell=100r\). For \(r\ge400\) the larger projection size in
Proposition~\ref{prop:complete-network-projections} is
\(40000r^7\,2^{100r^3}\le 2^{200r^3}\).
A size-\(s\) circuit therefore gives
\(\log_2(5s)\ge20r^4\) by
Proposition~\ref{prop:complete-network-flat-lower-bound}.
Now \(\log_2s>r^4\) and
\(\log_2m<200(r+1)^3\le1600r^3\).
\end{proof}

\begin{corollary}[A four-thirds bound in every characteristic]
\label{cor:all-fields-original-four-thirds}
For each field characteristic there is an integer threshold
\(m_0\) such that, over every field \(F\) of that
characteristic, circuits computing or approximating
\(\mathrm{HC}_m\), for \(m\ge m_0\), have more than
\[
                        2^{(\log_2m)^{4/3}/1600^2}
\]
gates. The same holds for the permanent in every
characteristic different from two.
\end{corollary}
\begin{proof}
Fix one algebraic closure of the prime field. Apply
Theorem~\ref{thm:flat-contracting-alternative} there.
In the flat case use Theorem~\ref{thm:complete-network-four-thirds}.
In the contracting case Theorem~\ref{thm:contracting-circuit-bound}
suffices since \(u^2/\log_2u\) grows faster than \(u^{4/3}\).
The cut data and hence the threshold may depend on the chosen
characteristic. Lemmas~\ref{lem:circuit-constant-descent}
and~\ref{lem:laurent-circuit-constant-descent} send any smaller
circuit to that fixed field without changing its gate graph.
\end{proof}

\section{Euclidean spectral placements in every finite dimension}
\label{sec:finite-flat-proof}

\begin{theorem}[OpenAI, Euclidean placements]\label{thm:finite-dimensional-flats-reconstructed}
For every field and every positive integer \(d\), there is a
complete spectral space containing an isometric copy of
\(\mathbb R^d\), with joint spectral tensor prices on every finite
placement. A bit wire joining two of its sites has price equal
to their Euclidean distance.
\end{theorem}

This is \cite[Theorem~1.2, Sections~7--16]{OpenAIEuclidean2026}.
There are two different uses of the hypothesis of a largest
realized dimension in its proof. We distinguish them because
only one of their consequences is needed to compress a network.

\begin{enumerate}
\item By Section~\ref{sec:geometric-cube-exclusion} the hypothesis
would exclude one cube uniformly over a finite field.
OpenAI \cite[Proposition~11.2, pp.~55--58]{OpenAIEuclidean2026}
deduces the existence of the graphs defined below. Their role
is to restore bounded degree after several changes of layout.
All the compression identities through
Theorem~\ref{thm:iterated-compressor} use just these graphs.
\item In a finite field with hypothetical maximal flat dimension \(k\),
the parallel-set theorem of Ballmann
(Theorem~\ref{thm:geom-parallel-splitting}) enters the local tests
in \cite[Lemma~9.5, pp.~42--43]{OpenAIEuclidean2026}.
For every \(\delta>0\) and sufficiently large \(h\) the resulting
protocol gives a trivalent approximation of size \(O(2^hh^{1+\delta})\)
for the permutation test on \(2^h\) records with \(h\) payload bits.
Both tags and payloads stay exposed. The error has a spectral price
deficit of at least \(2^{h-O((\log h)^2)}\) relative to the auxiliary
identity wires \cite[Theorem~10.1, pp.~47--54]{OpenAIEuclidean2026}.

More precisely, suppose such an approximation has size \(S\) and
deficit \(D\ge4k(\log_2 h+3)\). Fix \(C'>0\). For all sufficiently
large \(h\) and \(s\ge1\) with \(\log_2 s\le h^{C'}\), sparse exact
corrections give an approximation to \(s\) copies of the test with
deficit at least \(sD/(2h)\) and size \(O(sS)\)
\cite[Lemma~10.3, pp.~48--49]{OpenAIEuclidean2026}.
\end{enumerate}

In the final contradiction, exact compression reduces the cost
of the interior up to calls to the test. The second estimate makes
those calls cheap, and a grid of copies shares the auxiliary
boundary. For \(g\) cells on each of \(k\) axes, the number of
boundary faces grows as \(g^{k-1}\), while the volume is \(g^k\).
The original open bits remain separate.
OpenAI \cite[Theorem~15.1 and Section~16, pp.~74--84]{OpenAIEuclidean2026}
then chooses the controller of a universal computation \emph{after}
choosing the approximation. Keeping each prescribed pair of input
bits in one part of the exact expansion lets the controller compute
the discrepancy of that very approximation. The approximation
error becomes an identity tensor priced strictly below its own
wire cost. The exact test and the change of record length needed
independently of this contradiction are given in
Sections~\ref{sec:width-reconstruction} and~\ref{sec:descent-reconstruction}.

\section{Expanding graphs for spectral distances}
\label{sec:ports-reconstruction}

Let \(G\) be the normalized adjacency of a symmetric regular
multigraph on \(V\), allowing holding arcs. Write
\[
 \mathcal E_G(x)=\frac1{|V|}\sum_{i,j}G_{ij}d(x_i,x_j)^2,\qquad
 \mathcal V(x)=\frac1{|V|^2}\sum_{i,j}d(x_i,x_j)^2.
\]
A field has \emph{ports} if it admits such graphs of unbounded
order and bounded degree with a common constant \(\gamma\) in
\(\mathcal V\le\gamma\mathcal E_G\) on every placement in every
complete spectral space over the field
\cite[Definition~11.1, p.~54]{OpenAIEuclidean2026}.
This condition depends only on the characteristic by
Lemma~\ref{lem:spectral-field-comparison}. Each graph is connected,
as a two-point placement constant on components shows.

The implication from cube exclusion in the preceding section uses
the balanced replacement product of Reingold, Vadhan and Wigderson
\cite[Definition~6.6 and Theorem~6.7, p.~184]{RVW2002} and nonlinear
spectral calculus in the sense of Mendel and Naor
\cite[Sections~8.2--8.3, pp.~79--83]{MendelNaor2014}.
For the cost of one product with two maps see
\cite[Theorem~1]{HexagonReplacement2026}. The uniform bound on the
iteration in \cite[Section~11.1]{OpenAIEuclidean2026} uses in
addition a strict Grassmannian estimate from the excluded cube.
The one-map walk estimate there has the following form.

\begin{lemma}[OpenAI, Section~11.1.3, p.~58]\label{lem:ports-cesaro}
If \(G\) has bound \(\gamma\ge1\), let \(A=(I+G)/2\) and
\(S=t^{-1}\sum_{h=1}^t A^h\) for even \(t\ge2\). Then
\(\mathcal V\le\max(12,48\gamma/t)\mathcal E_S\).
\end{lemma}

The stationary construction, including nonuniform marginals, is
given in Lemma~\ref{lem:entropy-smoothing}. For improvements in
the one-map constants see \cite[Section~4]{ErikssonSix2026}.

\begin{proposition}[Normalization of port graphs]\label{prop:uniform-ports}
If a field has ports of bound \(\gamma\), it has loopless ports
of unbounded power-of-two order, one fixed power-of-two degree,
and bound \(4(1+4\gamma)\).
\end{proposition}

\begin{proof}
We give a quotient and midpoint construction for the normalization
in \cite[pp.~54--55]{OpenAIEuclidean2026}.
Pass to a subsequence of constant degree \(d\). For order \(n\) put
\(N=2^{\lfloor\log_2 n\rfloor}\) and partition the vertices onto
\(N\) labels with fibers of size at most two. Sum the arcs between
fibers and add holding arcs for degree \(2d\). A placement on the
labels and its pullback satisfy
\[
 \mathcal E_{\rm quot}=\frac n{2N}\mathcal E_{\rm old},\qquad
 \mathcal V_{\rm quot}\le(n/N)^2\mathcal V_{\rm old}.
\]
Thus the quotient has bound \(\gamma'\le4\gamma\).

Take two copies of the quotient. Lift each arc \(u\to v\) to
the two arcs \((u,i)\to(v,1-i)\), and add \(2d\) parallel
vertical arcs from each \((u,i)\) to its mate. Write \(E_1,E_2\)
for the normalized energies on the lifted and vertical arcs
separately. The new energy is \((E_1+E_2)/2\). For the midpoint
\(y_u\) of each vertical pair, joint convexity and the inequality
between the two means give \(\mathcal E_{\rm quot}(y)\le E_1\).
Each copy is at root mean square distance \(\sqrt{E_2}/2\)
from its midpoint. Comparing through the two midpoints yields
\[
 \sqrt{\mathcal V_{\rm new}}\le\sqrt{E_2}+\sqrt{\gamma'E_1}
 \le\sqrt{(1+\gamma')(E_1+E_2)} .
\]
Finally pad to the next power-of-two degree with vertical arcs,
at cost at most a factor two. The order \(2N\) is unchanged.
\end{proof}

\section{From squared-distance inequalities to exact compression}
\label{sec:compressor-reconstruction}

We work over any field. We need ports only when we restore
the degree. The local identities, the rule for moving whole factors
and the construction of the records are due to OpenAI
\cite[Sections~12--13, Theorems~12.1 and~13.1]{OpenAIEuclidean2026}.
Spectral comparison first gives finite local identities. A six-party
inequality supplies a strict saving. We change the allocation
of masses and the packing of the old factors to obtain
Proposition~\ref{prop:packed-six}. We then restore the degree and iterate. Scalar
parameters, selectors, and integer rounding determine the evaluation
cost throughout.

\subsection{The metric-to-tensor conversion}

On at least two parties take demand edges \(D\) and a connected
spanning supply multigraph \(S\), with positive rational masses
\(p_e,q_e\). Every edge joins distinct parties.
For integer widths \(b_e\ge0\), let \(W_D(b)\) be the tensor product
of dimension-\(2^{b_e}\) wires. Write
\[
 \|b\|_p^2=\sum_{e\in D}\frac{b_e^2}{p_e},\qquad
 \|c\|_q^2=\sum_{e\in S}\frac{c_e^2}{q_e}.
\]

\begin{lemma}[Exact conversion of a fixed metric inequality]
\label{lem:metric-wire-conversion}
For the fixed graphs and masses, suppose their established spectral
inequality is
\(\sum_Dp_ed_e^2\le H\sum_Sq_ed_e^2\).
For every \(H'>H\) there are exact identities
\begin{equation}\label{eq:conversion-original}
 W_D(b)=\sum_\alpha\left(\bigotimes_vL_{v,\alpha}\right)W_S(c_\alpha),
 \qquad \|c_\alpha\|_q^2\le H'\|b\|_p^2+O(1).
\end{equation}
All scalar entries come from a fixed finite parameter tuple satisfying
fixed integer polynomial equations soluble in the coefficient field.
The identities hold in every commutative ring satisfying those equations.
Each outer index consists of a fixed number of integers of magnitude
\(O(M+1)\), where \(M=\max_e b_e\). Admissibility and output widths
are computable in \(\operatorname{poly}(\log(2+M))\) bit operations.
A local entry is zero or a parameter monomial of degree \(O(M+1)\),
whose description is computable in \(\operatorname{poly}(M+2)\) time
with an absolute exponent.
\end{lemma}
\paragraph{Proof outline.}
Approximate the possible demand directions by a fixed finite grid and
apply strict spectral comparison to each direction. Repeating these
base identities handles every width. Their shared selector words are
then grouped by total supply payload, which keeps the outer description
short while preserving the exact sum.

\begin{proof}
For \(b=0\), use a single unit term. Henceforth \(b\ne0\).
Choose a rational \(R\) strictly between \(\sqrt H\) and
\(\sqrt{H'}\). Round each nonzero direction \(b/\|b\|_p\) upwards
to a sufficiently fine fixed rational grid. Its finitely many possible
rounded values \(z\) satisfy \(\|z\|_p\le1+\varepsilon\), with
\((1+\varepsilon)\sqrt H<R\). Weighted Cauchy--Schwarz gives
\[
 \sum_Dz_ed_e<R\Bigl(\sum_Sq_ed_e^2\Bigr)^{1/2}
       =\max_{w\ge0,\ \|w\|_q\le R}\sum_Sw_ed_e.
\]
The supply norm is positive since its vanishing would make all edges of a
spanning tree have value one, although their product restricts to the
two-copy diagonal of spectral value two. Compactness of the spectrum
and rational approximation inside the supply ball select one finite
rational list \(\mathcal W\) that realizes strict domination for
all rounded \(z\) and all spectral points.

Take a large common denominator multiple \(B\). Strict comparison,
Lemma~\ref{lem:spectral-comparison}, gives a fixed \(K_z\) such that
\(W_D(hBz)\) is a restriction of \(K_z\) copies of
\(\bigl(\bigoplus_{w\in\mathcal W}W_S(Bw)\bigr)^{\otimes h}\)
for every positive integer \(h\). Expansion gives a finite base
identity with supply norm at most \(hBR\) in each term. A base
selector needs at most
\[
 s=\left\lceil\log_2\max_zK_z+h\log_2|\mathcal W|\right\rceil
\]
bits. First enlarge \(B\), then \(h\), to make \(s/(hB)\) as
small as needed. Fix these choices permanently. Introduce a parameter
for each base-map entry and impose the base identities entry by entry
as integer polynomial equations. These have the supplied maps as a
solution over the coefficient field.

For the input \(b\), let \(u=\lceil\|b\|_p/(hB)\rceil\). The
\(u\)-fold base identity at its rounded direction dominates every
demand width. Fix surplus demand bits to zero at both endpoints.
Group its base-selector sequences by their total supply payload
\(v=(v_e)_{e\in S}\). For one outer term use width \(v_e+us\)
on supply edge \(e\). The allowed outer indices are all integer
vectors \(v\ge0\) with \(\|v\|_q\le uhBR\), including vectors
realized by no selector sequence. Their local entries are zero.
Thus outer admission needs only the stated norm test. Each party reads
the complete selector list
on every incident supply edge and requires these lists to agree,
checks every selector and the total payload on all supply edges,
splits the incident payload into its selected base fields, and
multiplies the corresponding base entries. Supply connectedness
forces one common selector sequence throughout the graph. Every
sequence is counted exactly once in its payload-vector term, including
the value zero for an inadmissible sequence. This proves the identity
over the stated parameter ring.

The supply norm obeys
\[
 \|c\|_q\le uhB\left(R+\frac{s}{hB}\|\mathbf1\|_q\right).
\]
Make the parenthesized constant smaller than \(\sqrt{H'}\).
Since \(uhB\le\|b\|_p+hB\), its strict quadratic margin absorbs
the linear rounding term into an absolute constant after squaring.
The outer vector has fixed dimension and coordinates \(O(M+1)\).
All norm and grid tests become integer comparisons of
\(O(\log(2+M))\)-bit numbers after clearing fixed denominators
and squaring nonnegative quantities. For an entry, scanning the
\(O(M+1)\) selectors multiplies only fixed base parameters. Even
repeated scans to find variable field boundaries take
\(O((M+2)^2\operatorname{polylog}(M+2))\) bit operations.
\end{proof}

\subsection{The cost of one change of layout}

In OpenAI's construction
\cite[Lemma~12.2 and Section~13.2, pp.~61--66]{OpenAIEuclidean2026}
a pair of layouts makes it possible to discard at least half the
supply energy. For the demand ratio \(1/3\), the estimate there
gives \(31/32\) before rounding. Eriksson
\cite[Section~2]{ErikssonSix2026} determined the optimal metric
constant for every ratio. There is a further issue for tensor
compression. The masses must be implemented with integer slots,
the same layout must work at all positions, and an old tensor
with several incident wires has to move as a unit. We realize
the infimum allowed by the metric estimate, up to arbitrary
loss, with a polynomial number of slots in one step.

Write \(XY=d(X,Y)\). Use demand edges \(AB,CD\) of masses
\(r,1\) and supply groups
\[
 G_1=\{AC,AM,CM,DN\},\qquad G_2=\{BC,BN,CN,DM\}.
\]
In each group the supply masses sum to \(1+r\).
For \(r>0\) the least \(H\) for which one can choose the masses
so that every \(\mathrm{CAT}(0)\) placement satisfies
\begin{equation}\label{eq:six-party-saving-original}
 r AB^2+CD^2\le H\sum_{e\in G_1\cup G_2}q_e d_e^2
\end{equation}
is
\[
 H_*(r)=1+\frac{\sqrt{1+r+r^2}}{1+r}.
\]
We give the coefficient choices from Eriksson in the normalization
needed in Lemma~\ref{lem:metric-wire-conversion}, together with a
planar certificate for the lower bound.

Take \(s\) close to \(s_*=(1+r+\sqrt{1+r+r^2})^{-1}\), and put
\(L=2r/(1-rs^2)\). Give \(AC,AM,CM,DN\), respectively, the
effective coefficients
\[
 L(1-s),\quad Ls,\quad 1-Ls(1-s),\quad 1,
\]
and use the same list in the indicated order for \(G_2\).
They are positive at \(s_*\), since \(2rs_*<1\). Divide by
\[
 H(r,s)=\frac{2+L(1-s+s^2)}{1+r}
       =H_*(r)+\frac{rH_*(r)(s-s_*)^2}{1-rs^2}
\]
to obtain the \(q_e\). Indeed, put \(U=[C,M]_s\), \(V=[C,N]_s\).
Squared-distance convexity first at \(U,V\), then at the midpoint
of \(MN\), bounds the effective sum below by
\[
 L(AU^2+BV^2)+CM^2+CN^2+DM^2+DN^2
 \ \ge\ L(AU^2+BV^2)+CD^2+MN^2 .
\]
Use \(UV\le sMN\), the triangle inequality and
\(2/L+s^2=1/r\) to get \eqref{eq:six-party-saving-original}.

For a matching lower bound let \(x,y>0\), \(x^2+y^2=1\).
In the Euclidean plane place
\[
 C=0,\quad D=(0,2y),\quad M=(x,y),\quad N=(-x,y),\quad
 A=\tfrac12(x+\sqrt3\,y,y-\sqrt3\,x)
\]
and reflect \(A\) in the vertical axis to obtain \(B\).
All eight supply lengths are one. Thus \emph{every} allocation
of the masses has to pay at least
\[
 \max_{x^2+y^2=1}\frac{r(x+\sqrt3\,y)^2+4y^2}{2(1+r)}
       =H_*(r).
\]
The last equality follows from the larger eigenvalue of
\(\left(\begin{smallmatrix}r&\sqrt3\,r\\\sqrt3\,r&3r+4\end{smallmatrix}\right)\);
a maximizing vector has positive entries. This also witnesses
the bound on spectral placements by
Theorem~\ref{thm:finite-dimensional-flats-reconstructed}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.44cm,y=1.44cm,font=\small]
\def\xx{.2588190451}\def\yy{.9659258263}
\coordinate (C) at (0,0);\coordinate (D) at (0,1.931851653);
\coordinate (A) at (\yy,\xx);\coordinate (B) at (-\yy,\xx);
\coordinate (M) at (\xx,\yy);\coordinate (N) at (-\xx,\yy);
\draw[ink,thin,dotted] (A)--(B) (C)--(D);
\draw[teal,line width=1pt] (C)--(A)--(M)--(C) (D)--(N);
\draw[rust,line width=1pt,dashed] (C)--(B)--(N)--(C) (D)--(M);
\foreach \p/\where in {C/below,D/above,A/right,B/left,M/right,N/left}
 {\fill[ink] (\p) circle(1.5pt) node[\where] {\(\p\)};}
\begin{scope}[xshift=4.75cm]
\draw[->,ink] (-.05,0)--(2.42,0) node[right] {\(t^2\)};
\draw[->,ink] (0,-.05)--(0,2.1);
\draw[teal,thick,domain=0:1,samples=61,variable=\u]
 plot ({2.2*\u},{12*(sqrt(.75+(\u-.5)^2)-.84)});
\draw[dotted] (0,.312305)--(1.1,.312305)--(1.1,0) (0,1.92)--(2.2,1.92);
\fill[rust] (1.1,.312305) circle(1.6pt);
\node[left] at (0,.312305) {\(1+\sqrt3/2\)};
\node[left] at (0,1.92) {\(2\)};
\node[below] at (1.1,0) {\(\tfrac12\)};
\node[below] at (2.2,0) {\(1\)};
\node[ink] at (1.1,1.24) {\(H_*(r)\)};
\end{scope}
\end{tikzpicture}
\caption{At \(r=1\) the maximizing unit vector is
\((\sin 15^\circ,\cos 15^\circ)\). Solid edges form \(G_1\),
dashed edges \(G_2\), and dotted segments the demands. The
right plot gives the best metric constant before taking the cheaper
layout, as a function of the fraction of thick--thick wires.
See \eqref{eq:six-party-saving-original} and
Proposition~\ref{prop:packed-six}.}
\label{fig:packed-six}
\end{figure}

In the first layout identify the sites within \(ACM\) and within
\(DN\). In the second do so within \(BCN\) and within \(DM\).
Exactly one group survives each time. Taking the cheaper layout
on the \emph{total} makes \(H_*(r)/2\) the leading coefficient
in this estimate before rounding. Its infimum over \(r>0\) is
\[
 \rho_*=\frac12+\frac{\sqrt3}{4}.
\]
This is a limit of the indicated energy argument. It gives no
lower bound on arbitrary tensor identities.

\subsection{Packing a prescribed proportion of thick positions}

A network has a loopless directed base with \(d\) incoming and
\(d\) outgoing slots at every base vertex, where \(d\) is a power
of two. Each base arc has a displacement in a binary lane space.
Its actual arcs are \((x,g)\to(y,g+\tau_e)\). With \(P\) positions,
give each actual arc mass \(p=1/(Pd)\) and define
\[
 \mathcal L=\sum_e\frac{b_e^2}{p}.
\]
Then \(\sum_e b_e\le\sqrt{\mathcal L}\). Concatenating widths
while adding their masses cannot increase the energy.

\begin{proposition}[Compression with a prescribed loss]\label{prop:packed-six}
For \(0<\varepsilon<1/20\) a step with
\(O(\log(2d/\varepsilon))\) available lane bits can send every
old factor to a single new position and give, in every summand,
\[
 \mathcal L_{\rm new}\le(\rho_*+\varepsilon)\mathcal L+
 O_{d,d',\varepsilon}(P^2).
\]
The new base is loopless and admits any power-of-two degree \(d'\)
above a threshold \(O(d^3/\varepsilon^2)\). All assignments
commute with translations of the unused lanes. Only the arithmetic
and local maps of Lemma~\ref{lem:metric-wire-conversion} are needed.
\end{proposition}

\paragraph{Proof outline.}
The ratio of demand masses is forced by the number of thick--thick
wires. Mark a proportion \(t\) of the positions thick, independently
at each pair of adjacent colors. This gives
\(r=t^2/(1-t^2)\). A finite family of pairwise independent forms
suffices, so no separate block of random bits per color is needed.
The remaining work is to check equal loads in each role after
either layout, including for displaced endpoints.

\begin{proof}
Choose \(t\) on the grid of denominator \(B\), a power of two,
near \(1/\sqrt2\). Since
\[
 H_*(r)=1+\sqrt{3/4+(t^2-1/2)^2},
\]
a choice \(B=O(\varepsilon^{-1/2})\) suffices to have
\(H_*(r)\le2\rho_*+\varepsilon/4\). Take a rational \(s\)
sufficiently near \(s_*\) and a rational
\(H'>H(r,s)\) with \(H'\le2\rho_*+\varepsilon/2\).
The masses are rational and bounded away from zero uniformly,
by taking \(t,s\) in a fixed small neighborhood of their limiting
values. Set \(\delta_0=\varepsilon/4\). Then
\(\rho=H'/(2(1-\delta_0))\le\rho_*+\varepsilon<1\).

Color the base greedily with \(2d+1\) colors. Split a lane into
\((U,h,j,g)\), where \(h\) indexes the \(d\) outgoing slots,
\(j\) is a tag in a binary group of order \(J\), and \(g\) is
the remaining lane. For the color tests we use the elementary
pairwise independence principle of
\cite[Lemma~4.2 and proof of Theorem~1.2, pp.~15--16]{AustrinMosselPairs}.
Set \(L_0=\max(B,2d)\), take a surjective binary linear map
\(T:\mathbb F_{L_0}\to\mathbb F_B\), and let
\(U=(u,v)\in\mathbb F_B\times\mathbb F_{L_0}\).
Use distinct forms from the list
\[
 u+T(zv)\quad(z\in\mathbb F_{L_0}),\qquad T(v).
\]
Any two are jointly uniform. For two finite parameters their
difference is onto in \(v\), and \(u\) is free. The last form
works by the same free choice of \(u\). Translating either input
by any fixed displacement preserves this joint law.

A position is thick when its color's form belongs to a fixed
subset of size \(tB\). Put \(K=dBL_0=O(d^2/\varepsilon)\).
For fixed tag and remaining lane, the \(K\) pairs \((U,h)\) on
a base arc have the four endpoint patterns in proportions
\(t^2,t(1-t),t(1-t),(1-t)^2\), also conditionally on any \(h\).
Pack all thick positions of a fixed \((x,j,g)\) into one new
position. There are \(P'=P/K\) new positions. Each base-arc
bundle supplies \(Kt^2\) wires between its packed endpoints \(A,B\).

Every other wire has a thin endpoint called \(C\), with its other
endpoint called \(D\). For a thin--thin wire retain its old direction.
Choose tag offsets \(\phi_x\). Assign a thin position
\((x,U,h,j,g)\), with every incidence at which it plays \(C\), to
the outgoing-slot-\(h\) bundle from \((x,j+\phi_x,g)\). Each
bundle receives \(K(1-t)\) outgoing thin incidences and \(Kt(1-t)\)
incoming mixed incidences. Indeed for each of the \(d\) old slots
the assigned \(h\) leaves \(K/d\) choices with the specified
pattern proportions. Thus there are \(Q=K(1-t^2)\) demands \(CD\)
per bundle.

The offsets prevent coincident bases in the three surviving roles.
Let \(L_x\) consist of zero and the outgoing tag displacements at
\(x\). For each incidence of an old arc \(e\) between \(x,y\),
require
\[
 \phi_x\notin\tau_e^{\mathrm{tag}}+L_x,
 \qquad
 \phi_x+\phi_y\notin\tau_e^{\mathrm{tag}}+L_x+L_y.
\]
There are at most \(2d((d+1)+(d+1)^2)\) forbidden values at each
greedy step, so a larger power-of-two \(J\) suffices. The two
possible bundle endpoint tags lie in \(j+\phi_x+L_x\). A thick
\(D\) retains tag \(j+\tau_e^{\mathrm{tag}}\). A thin \(D\)'s
possible images lie in
\(j+\tau_e^{\mathrm{tag}}+\phi_y+L_y\). The displayed exclusions
therefore make \(A,B,D^*\) distinct in both layouts.

Every new position appears \(dQ\) times as \(A\) and as \(B\).
Its thick endpoints contribute \(2dKt(1-t)\) occurrences as \(D^*\),
and destinations of thin--thin arcs contribute \(dK(1-t)^2\). In the
first layout the tag shift permutes these incidences. In the second,
each of the \(d\) incoming base arcs supplies \(K(1-t)^2\) of them,
with uniquely determined source tag and remaining lane. Thus each
of the three roles occurs exactly \(dQ\) times in either layout.
All assignments commute with translation of the remaining lane.

\smallskip\noindent\emph{Energy and incidence accounting.}

Divide the total payload of each thick--thick bundle into \(Q\)
integer pieces as evenly as possible, and pair each piece \(AB\)
with one assigned demand \(CD\). Give their actual masses \(pr,p\).
Since \(Qr=Kt^2\), ideal equal splitting preserves the bundle's
mass. Splitting an integer \(b\) into \(q\) consecutive-size
pieces raises their sum of squares above \(b^2/q\) by at most
\(q/4\), since the variance of the two consecutive integer values is
at most \(1/4\). Hence all demand energy is at most
\(\mathcal L+O_d(P^2)\). Exact conversion adds \(O(1/p)\) per
motif, with only \(O_d(P)\) motifs, giving total supply energy at
most \(H'\mathcal L+O_d(P^2)\).

Choose the common cheaper layout after choosing all motif terms,
with a deterministic tie rule. A thick old position goes to its
packed site. A thin old position goes to the first, respectively
second, endpoint of its single assigned bundle. Every motif's
\(D\)-map goes to that same predetermined image \(D^*\), even
when its old factor has roles in other motifs. Put the fresh
\(M,N\) at the points prescribed by the selected layout and sum
all local wires there. This is the exact map that preserves whole
old factors. No occurrence is assigned a second, incompatible image.

For a sufficiently large
power-of-two output degree \(d'\), the new arc mass is
\(p'=1/(P'd')=pKd/d'\). Allocate
\(m_e=\lfloor pq_e/p'\rfloor\) slots to each surviving supply
type. Choose \(d'\) so large that these are positive and
\(m_ep'\ge(1-\delta_0)pq_e\). It suffices that
\(d'\ge Kd/(\delta_0\min_e q_e)\), a threshold of order
\(O(d^3/\varepsilon^2)\). The role counts imply that the incoming
and outgoing counts are uniform when each supply type is oriented by one fixed
order of its two roles. With that orientation, both
the incoming and outgoing counts at every position are at most
\[
 dQ\sum_e m_e\le dQp(1+r)/p'=d'.
\]
Pad the common deficit with zero-width arcs to the next tag at the
same old base. Splitting a surviving payload evenly among its slots
costs at most \(b^2/(m_ep')+m_e/(4p')\). The accumulated rounding
cost is again \(O_{d,d'}(P^2)\). We have proved
\begin{equation}\label{eq:compress-shrink-original}
 \mathcal L_{\mathrm{new}}
       \le\rho\mathcal L+O_{d,d'}(P^2).
\end{equation}

For clarity, the exact identity implemented by a step is
\begin{equation}\label{eq:compress-kernel-original}
 W((a_u)_u)=\sum_\iota\sum_z
       \prod_vK_{v,\iota}\bigl((a_u)_{\pi_\iota(u)=v},z|_v\bigr).
\end{equation}
Here \(a_u\) lists the old incident half-wire strings, \(z\) lists
the new shared wire strings, and \(\iota\) lists the motif terms.
Concatenation and common slicing first replace the old wire equalities
by joint \(AB,CD\) demands. Substitute the exact identities, place
their maps by the selected layout, and sum each absorbed wire once.
The remaining fields are precisely the new slots. This proves
\eqref{eq:compress-kernel-original} even though the layout depends
on the full term list. Multiplying by arbitrary old factors and
summing the \(a_u\) moves every such factor wholly to \(\pi_\iota(u)\).
Choose \(J\) to be the least allowed power of two. Then
\(\log_2(KJ)=O(\log(2d/\varepsilon))\) lane bits suffice.
\end{proof}

\subsection{Restoring the original degree}

Let the port graphs of Proposition~\ref{prop:uniform-ports} have
degree \(d_H\) and bound \(\gamma_H\). Fix a power of two
\(d_0\ge\max\{4,d_H+1\}\). A refresh step starts at degree
\(D\), where \(D\) is an order in that family, and keeps the
same number \(P\) of positions. Consume \(\log_2D\) lane
coordinates as port labels. For each old base arc and a block of
\(D\) source ports, concatenate its \(D\) actual wires, preserving
their source-port order at both ends. Place the resulting external
wire at the port labeled by that arc's outgoing slot and the port
labeled by its incoming slot. Every port then has one external
arc in each direction.

With \(p=1/(PD)\) and \(p'=1/(Pd_0)=Dp/d_0\), the external
energy is at most \(d_0\mathcal L\). Internally, tie each old
half-wire to its segment in the concatenated external wire. The
nonlocal ties are two copies of the ordered pairs of distinct ports, each
of mass \(p\), with total demand energy at most \(2\mathcal L\).
For every spectral port placement, the Poincare bound proves
\[
 2p\sum_{u,v}d(u,v)^2
 \le\frac{2\gamma_Hd_0}{d_H}
              \sum_{e\text{ a port arc}}p'd_e^2.
\]
Use exact conversion for this fixed port motif with
\(H'=2\gamma_Hd_0/d_H+1\). The internal supply has degree
\(d_H\), and its energy is at most
\(2H'\mathcal L+O_D(P^2)\). Add zero-width cyclic port arcs
to bring the total degree to \(d_0\). Thus
\begin{equation}\label{eq:compress-refresh-original}
 \mathcal L_{\mathrm{new}}\le C_*\mathcal L+O_D(P^2),
 \qquad C_*=d_0+2H'.
\end{equation}
Crucially, \(C_*\) is independent of the order \(D\).
All endpoints are distinct, since external arcs retain distinct old bases,
and internal and padding arcs have distinct port labels. The
segment ties followed by the port identities prove
\eqref{eq:compress-kernel-original} for the refresh as well.

\subsection{Iteration and executable records}

\begin{theorem}[Exact iterated compressor]\label{thm:iterated-compressor}
Over any field with ports there are fixed
\(d_0,b_0,C_2\), and finitely many parameterized identities, such
that for \(T\ge1\) a degree-\(d_0\) network with \(P_0\) positions, maximum
width \(W_0\), and at least \(Tb_0\) lane coordinates has an
exact expansion ending at degree \(d_0\) in which every term obeys
\[
 \sum_e b_e^{\mathrm{final}}
 \le\sqrt{\mathcal L_T}
 \le2^{-T}\bigl(\sqrt{\mathcal L_0}+O(P_0)\bigr).
\]
Every intermediate field length and every fixed-argument parameter
degree is at most \(C_2^T(W_0+1)\). A final local contraction has
at most \(C_2^T\) occurrences of old factors, maps, and fields,
counting an operation once before its hidden indices are summed.
\end{theorem}
\paragraph{Proof outline.}
Fix a block of shrinking steps followed by one degree refresh with net
energy factor at most one quarter. Its position count decreases faster
than the square root of that factor, so the accumulated rounding errors
form a bounded geometric series.

\begin{proof}
Fix \(0<\varepsilon<1/20\). By Proposition~\ref{prop:packed-six},
one may use \(\rho=\rho_*+\varepsilon<1\) throughout.
Choose \(s_0=\lceil\log(4C_*)/\log(1/\rho)\rceil\).
Starting at \(d_0\), choose the \(s_0\) output degrees in order,
each large enough for its shrinking step, and choose the last one
to be an available port order \(D\). Refresh to \(d_0\).
This order of choices works because \(\rho\) and \(C_*\) do
not depend on those output degrees. All templates and their finite
equation systems are now fixed. Use disjoint parameter names and
take their union.

One block consumes a fixed number \(b_0\) of lane coordinates and
divides its position count by a fixed \(\kappa_0>2\). Combining
\eqref{eq:compress-shrink-original} and
\eqref{eq:compress-refresh-original} gives
\[
 \mathcal L_{i+1}\le\tfrac14\mathcal L_i+c(P_0/\kappa_0^i)^2.
\]
Iteration yields
\[
 \mathcal L_T\le4^{-T}
 \left(\mathcal L_0+4cP_0^2
       \sum_{i<T}(4/\kappa_0^2)^i\right).
\]
The geometric series is bounded. The field-length recurrence is
\(W\mapsto C(W+1)\), and the number of immediate old positions,
maps, and field descriptions at one new position is bounded by a
fixed constant at each substep. Their iteration gives the stated
\(C_2\) bounds. Whole-factor placement ensures that, after final
wire bits and terms are fixed, each final vertex sums only its own
hidden indices.
\end{proof}

\begin{lemma}[Records without evaluating wire strings]
\label{lem:compressor-records}
For \(P_0\le n\), \(W_0\le n^{O(1)}\), and
\(T=O(\log n)\), a nondeterministic RAM with
\(O(\log n)\)-bit words constructs all compressor records in
\(O(P_0\operatorname{polylog}n)\) operations. Its successful
paths are in bijection with admitted term sequences. Each record
specifies both endpoint slots, widths, local map arguments, field
slices, immediate old positions, and the chosen layout.
\end{lemma}
\paragraph{Proof outline.}
Three scans determine the motif incidences, choose admissible terms and
the cheaper layout, and then assign all endpoint slots. Fields are
represented by source intervals, so these scans never evaluate the
wire strings whose lengths they record.

\begin{proof}
Use arrays indexed by level, position, and slot, in disjoint address
ranges. Record a field by its source, offset, and length. Intersecting
two bounded lists of intervals records all slices when concatenations
are repartitioned. No value of a field is needed.

At a shrink step, a first scan computes the base colors and offsets,
lists bundles and their demands, and records the two possible images
of each thin position. Sort its bounded lists by identifiers whose
remaining lanes are expressed relative to the bundle source. This
makes the order translation invariant. A second scan guesses each
term in a fixed binary encoding, rejects inadmissible indices, and
accumulates the two possible surviving energies. After clearing
fixed denominators, these are sums of polynomially many squared
integers of polynomial magnitude and fit in a bounded number of
words. Choose the cheaper layout by the prescribed tie rule.

A third scan appends every old position exactly once to its chosen
preimage list, and records all role incidences at that same image.
Generate the surviving parallel slots and dummy slots. Their sorting
keys consist of the motif identifier relative to the current lane,
the supply type, and the subdivision number, with no width-dependent
part. Both endpoints retain the arc's absolute address. After sorting
the bounded slot lists, write the two local slot numbers back to that
arc record. The records at lane zero now give every base displacement,
and their relative ordering gives the other lanes. Store the widths
and term choices only in the actual-arc records.

For refresh, each port block has a fixed size. Listing each external
bundle in source-port order determines the common destination order,
and one admitted internal term supplies the remaining maps and ties.
Thus a scan again visits only boundedly many records per position.
There are \(O(\log n)\) substeps and position counts never increase.
All arithmetic and admission tests have polylogarithmic cost. Fixed
binary encodings with range rejection count each term once, proving
the claimed bijection as well as the running time.
\end{proof}

\section{Exact tests for tagged permutations}
\label{sec:width-reconstruction}

The tensor \(\operatorname{Tag}(h,w)\), with \(n=2^h\), has
open lists \((p_a)_{a<n}\) and \((a_i,q_i)_{i<n}\). Its entry
is one exactly when the \(a_i\) form a permutation and
\(q_i=p_{a_i}\). A bit network has binary edges, equality on
each wire, and sums over internal bits. Size includes local tensors,
wires, and open ports. Boolean gates and copied bits have bounded
trivalent implementations. A deterministic accepting computation
has one history, so its Boolean verification gives the indicator
tensor over every field with exactly the intended multiplicity.

Here \(h,w\ge1\), the tags have \(h\) bits and the payloads
\(p_a,q_i\) have \(w\) bits. We use the tagged permutation of
\cite[Section~10.2, p.~48]{OpenAIEuclidean2026}.
A fixed sorting network on \(2^h\) inputs with \(O(2^h h)\)
comparators exists by Ajtai, Koml\'os and Szemer\'edi, in the
form of Paterson \cite[Sections~3--8 and Appendix,
pp.~3--21]{Paterson1987Read}. Replacing each comparator by a
Boolean circuit of size \(O(h+w)\) and checking the output gives
size \(O(2^h(h+w)h)\). For applications where a gate's partner must
be computable directly from its address we use Batcher's network
\cite[pp.~309--310 and Appendix~B, pp.~313--314]{Batcher1968Author}.

\begin{lemma}[Bitonic tagged verification]\label{lem:bitonic-tag}
For \(w\ge h\), an exact trivalent network for
\(\operatorname{Tag}(h,w)\) has size \(O(2^hwh^2)\).
\end{lemma}

\paragraph{Proof outline.}
Thresholding reduces the bitonic merge property to binary cyclic
intervals. Recursively sorting two halves and merging them bounds the
number of comparators. Implementing each comparator on a tag and payload
gives the network size. Fixed tie rules force a unique internal assignment.

\begin{proof}
A cyclic bitonic sequence is an increasing sequence followed by a
decreasing one, with any cyclic starting point. On \(2m\)
positions compare each opposite pair and put its minimum in the
first half and maximum in the second. Both halves remain bitonic,
and every first-half value is at most every second-half value.
It suffices to prove this on binary inputs because every threshold map
commutes with comparisons and preserves bitonicity, and a violated
output ordering would survive a threshold between the two values.
In a binary bitonic cycle the ones form a cyclic interval. If it
has length at most \(m\), no opposite pair is all ones, so the
minimum half is zero and the maximum half is a cyclic interval.
If its length is at least \(m\), apply the same statement to
zeros. Then the maximum half is all ones and the minimum half is a
cyclic interval. This proves the claimed half separation and
bitonicity, and recursive comparison sorts a bitonic input in
\(h\) levels on \(2^h\) positions.

Sort two halves in opposite directions and merge them by this
bitonic procedure. The depth obeys
\(D_h=D_{h-1}+h=h(h+1)/2\), and the comparator count is
\(2^{h-2}h(h+1)\). A comparator on an \(h\)-bit tag and a
\(w\)-bit payload has Boolean size \(O(h+w)=O(w)\), including
copied control bits. Sorting by tag and checking the output tags
and payloads against the prescribed list proves the bound. Fix
tie conventions and every internal bit is uniquely determined.
\end{proof}

A stable sort of \(2^d\) records of \(v\) bits can also be
implemented by one \(\operatorname{Tag}(d,v)\) call and
\(O(2^d(d+v))\) additional size. To implement it, guess each output record's
input position, verify the payload permutation, and check sorted
keys with increasing original positions at ties. This witness
is unique. The construction provides the exact relation used below.

\section{Sorting long lists with one fixed gate length}
\label{sec:descent-reconstruction}

The following explicit form of length lifting in
\cite[Lemma~14.2, p.~71]{OpenAIEuclidean2026} uses Leighton's
columnsort \cite[Section~2, pp.~7--11]{Leighton1985MIT}.

\begin{lemma}[Length lifting]\label{lem:descent-length-lifting}
For power-of-two \(b\ge16\), a sort of length \(l\ge b\) uses
at most \(Cu^C\) layers and \(C(l/b)u^C\) independent sorts
of length \(b\), interspersed with fixed permutations and padding,
where \(u=1+\log l/\log b\) and \(C\) is absolute.
\end{lemma}
\paragraph{Proof outline.}
Columnsort replaces one long sort by four passes of shorter sorts.
Choose the successive short lengths so their logarithms grow by a fixed
factor. Reversing this recurrence gives only logarithmically many
levels and hence a polynomial overhead in \(u\).

\begin{proof}
Pad \(l\) to a power of two \(L<2l\). First let \(L=kb'\)
with powers of two \(k,b'\) and \(k^2\le b'/2\). Arrange
\(k\) columns of height \(b'\) and sort each. Deal every
column cyclically into \(k\) new columns, concatenate the
contributions, and sort these new columns. For any cut in the
total order, the below-cut counts of two new columns differ by
at most \(k\), since each source column contributes counts differing
by at most one. Reading in row-major order leaves an ordered
binary prefix and suffix with a mixed window of at most \(k^2\)
positions. Sort aligned consecutive blocks of length \(b'\),
then such blocks shifted by \(b'/2\), padding the two end
half-blocks. A window contained in an aligned block is resolved
in the first pass. A crossing window is contained in the shifted
block centered at its boundary. Sorting preserves the known
prefix and suffix outside the window. Thus the second pass
resolves every cut, proving that these four passes sort the list.
Each uses at most \(2L/b'\) short sorts.

In Leighton's eight steps we use
height \(r=b'\) and column count \(s=k\). With zero-based
indices, the entry \((i,j)\) after the second sort has linear
index \(ki+j\).
His column-to-row permutation is our cyclic dealing, and his
inverse permutation is our row-major read into aligned blocks.
His half-column shift, fourth column sort, and inverse shift are
our shifted-block pass with sentinel halves. Our bound
\(b'\ge2k^2\) implies his sufficient condition
\(r\ge2(s-1)^2\). Powers of two give \(s\mid r\).
Thus the proof uses the same fixed permutation/sort network,
with a stronger parameter inequality.

Starting at \(b_0=b\), put
\(b_{i+1}=2^{\lfloor(5/4)\log_2b_i\rfloor}\).
For an integer \(q\ge4\), \(\lfloor q/4\rfloor\ge q/7\),
so the logarithms grow by a factor at least \(8/7\). Stop at
length \(b\). For any larger current power-of-two length \(L'\),
take the largest \(b_i<L'\). Then
\(k=L'/b_i\le b_i^{1/4}\), so \(k^2\le\sqrt{b_i}\le b_i/2\),
as required. There are \(O(1+\log u)\)
levels. Sequential pass count grows by at most four per level,
and padded record volume by at most eight. This gives both
polynomial bounds. Carry original positions to make genuine
records distinct, and use sentinel flags with fixed ordering.
All padding deletions are then deterministic.
\end{proof}

With \(b=N=2^h\), a short stable sort on \(O(h)\)-bit records
uses a bounded number of \(\operatorname{Tag}(h,h)\) calls
and \(O(Nh)\) additional size, by the stable-sort relation in
Section~\ref{sec:width-reconstruction}. Split each payload into
\(h\)-bit pieces and use the same guessed permutation in every call.
Charging a tagged gate by its incident bits, length lifting for
\(N\le l\le N^{O(1)}\) therefore costs \(O((l+N)h)\).
This count leaves the tagged gates unexpanded. Simultaneous dictionary lookup has the same
bound by the following procedure. Sort requests and the unique dictionary record for each
key, place that record first, scan answers, and sort requests
back to their original order. This relation has one witness.

Combining this exact test with the compressor yields the
descent of \cite[Proposition~14.1, pp.~71--74]{OpenAIEuclidean2026}
over finite fields with ports. The proof with the sizes of
the keys, the replication count and the cost of the exterior
streams is given in Chapter~V, Lemma~\ref{lem:matrix-ports-descent}.

\section{Expander tensors and arithmetic circuit lower bounds}
\label{sec:separation-from-flats}

We construct a polynomial whose
coefficient tensor is a product of identity tensors along expander
edges. The Euclidean functionals of
Theorem~\ref{thm:finite-dimensional-flats-reconstructed} then give
the lower bound \eqref{eq:graph-circuit-bound-original} for the
degree-component border size of the graph polynomial defined below.
The sharper universal-machine
bound will use the Gaussian mean-width selector in
Section~\ref{sec:mean-width-circuit-bound}. This argument follows \cite[Section~2.1]{OpenAI2026}.
All logarithms in this section have base two.

\subsection{Polynomial closure and the cost of the diameter tensor}

\begin{lemma}[Closed price bounds in a fixed tensor format]
\label{lem:price-zariski-closure-reconstructed}
In a fixed tensor format at finitely many sites over an algebraically
closed field, the tensors of price at most any real \(b\) form a
Zariski-closed set.
\end{lemma}
\begin{proof}
Let \(A\) be that sublevel set and let \(U\) belong to its Zariski
closure. Write \(v\) for the dimension of the ambient tensor vector
space. For each positive integer \(h\), the map
\(T\mapsto T^{\otimes h}\) is polynomial. The linear span of its
values on \(A\) is Zariski closed, so it contains \(U^{\otimes h}\).
Expanding this polynomial map in the \(v\) entries of \(T\) shows
that the span has dimension at most
\(\binom{v+h-1}{v-1}\), since one vector coefficient suffices for each
degree-\(h\) monomial in those entries. Thus \(U^{\otimes h}\)
is a linear combination of at most that many powers of tensors
in \(A\).

Nonzero scalar multiplication is an invertible local map and
preserves price. The ordinary-sum inequality at the occupied sites
\(S\), followed by additivity on tensor powers, gives
\[
 hH(U)\le hb+\delta(S)\log_2\binom{v+h-1}{v-1}.
\]
The last logarithm is \(O_v(\log h)\). Divide by \(h\) and take
the limit. The result is \(H(U)\le b\). Zero is already in every
finite sublevel because its price is \(-\infty\).
\end{proof}

This is the symmetric-power span argument of
\cite[Lemma~2.1]{OpenAIEuclidean2026} and
\cite[Lemma~2.1]{OpenAICircuit2026}. The bound counts monomials
in a polynomial map. In particular it uses no division by a
factorial in the coefficient field.

For integers \(D,m\ge1\), let \(C_{D,m}\) have one \(m\)-bit
index at each of the \(2D\) sites \(\{-e_i,e_i:1\le i\le D\}\)
and entries
\[
 C_{D,m}\bigl((u_i^-,u_i^+)_{i=1}^D\bigr)
                  =\prod_{i=1}^D {\bf1}_{u_i^-=u_i^+}.
\]
Theorem~\ref{thm:finite-dimensional-flats-reconstructed} places
these sites, and every internal network site in their Euclidean
ball, in one spectral space. Each diameter has length two.
Consequently
\begin{equation}\label{eq:diameter-price-original}
                  H(C_{D,m})=2Dm.
\end{equation}
A network of geometric wire cost \(w\) supplies its output from
the product of its wire tensors by a local contraction at each
site, so its output has price at most \(w\). A common selector
with \(A\) values can be sent from the origin to every terminal
along a star of length \(2D\), giving
\(\delta(S)\le2D\). It follows that every sum of \(A\) such
networks has price at most \(w+2D\log_2A\). The same statement
holds for the closure of that set of tensors by
Lemma~\ref{lem:price-zariski-closure-reconstructed}. Thus the
exact relation between the finite-flat theorem and the original
shortening definition is
\begin{equation}\label{eq:nonshortening-from-flats}
 C_{D,m}\in\overline{\{\text{sums of \(A\) cost-\(\le w\) networks}\}}
       \quad\Longrightarrow\quad
                    2Dm\le w+2D\log_2A .
\end{equation}
The closure is taken at the fixed exterior tensor format.
Arbitrary local coefficient tables are allowed.

\subsection{The cost of extracting all row components}

\begin{lemma}[Balanced cuts with an explicit row-component map]
\label{lem:balanced-cut-reconstructed}
Partition the variables into \(d\ge4\) rows. The coefficient tensor
of the monomials using one variable from every row in the output
of a circuit with \(s\) binary operations is a sum of at most
\(2^d\) tensors indexed by balanced subsets \(A\). Each has
flattening rank at most \(s\) on \(A\mid A^c\). Each side
of a balanced cut has at least \(d/3\) rows. For degree-\(d\)
component border size \(s\), the coefficient tensor belongs to
the closure of these sums.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:complete-network-balanced-gates} to the
original gates. Each product contributes rank at most one to
its oriented cut. Since \(d/3>1\), input gates contribute zero
at the stopping set and the bound is \(s\) for a fixed subset.
The two orientations are counted separately. Extraction of the
coefficient tensor is linear on the degree-\(d\) space and hence
takes its coefficient closure into the indicated closure.

For comparison, the full component circuit used in
\cite[Lemma~3.3, p.~11]{OpenAICircuit2026} can be counted directly.
Set all other variables to zero. At each gate, retain its component
of row multidegree \({\bf1}_I\) for each \(I\subseteq[d]\).
Additions and subtractions act componentwise. For a multiplication,
the \(I\)-component is
\[
                   \sum_{J\subseteq I} P_JQ_{I\setminus J}.
\]
A monomial with degree at least two in some row cannot later
contribute to a component retained by this construction, since
multiplication only adds nonnegative row degrees. The displayed
recurrences therefore compute the required components exactly.
There are \(2^d\) components and \(3^d\) ordered disjoint
decompositions across all \(I\). Each binary product gate
therefore contributes at most \(3^d\) products and \(3^d\)
additions. A sum or difference costs at most \(2^d\) operations.
A connected binary operand graph with \(s\) operations has at
most \(s+1\) input vertices by counting edges. Even including
inputs and padding by zero, \(8\,3^d(s+1)\) bounds the size
of this expanded circuit.
Every gate now carries its fixed row set, including the empty
set for a scalar gate.
This larger size need not be paid on any one cut.
\end{proof}

\subsection{A uniformly specified graph tensor}

We use the random-permutation model described by
Hoory--Linial--Wigderson
\cite[Section~7.2.1, pp.~496--497]{HLW2006Read}.
Only balanced cuts are needed, so the following elementary
union bound gives the precise construction and search cost.

\begin{lemma}[Graphs with every balanced cut large]
\label{lem:balanced-expander-reconstructed}
For every sufficiently large \(d\), there is a multigraph
\(G_d\) on \([d]\), with \(8d\) individually labelled edges,
degree \(16\) counting a loop twice, and at least \(d/300\)
edges across every balanced cut. The lexicographically first
such graph in the eight-permutation model can be found in
time \(2^{O(d\log d)}\).
\end{lemma}
\begin{proof}
Choose eight independent uniform permutations of \([d]\).
For each permutation and each vertex \(v\), put one edge
between \(v\) and its image, retaining this occurrence as an
individual edge even when endpoints repeat. Fix the smaller
side \(A\) of a balanced cut and put \(s=|A|\in[d/3,d/2]\).
If a permutation sends at most \(s/100\) members of \(A\)
outside \(A\), some specified \(s-\lfloor s/100\rfloor\)
members all map inside \(A\). For any chosen \(j\) members,
sampling without replacement gives probability
\[
 \frac{(s)_j}{(d)_j}\le(s/d)^j\le2^{-j}.
\]
The number of possible omitted members is at most
\(\binom{s}{\lfloor s/100\rfloor}\le(100e)^{s/100}
<2^{0.09s}\), with the zero-omission case interpreted as one.
Thus the event has probability at most \(2^{-0.9s}\).
If the multigraph has fewer than \(d/300\) crossing edges,
every one of the eight permutations has this event, because
\(d/300\le s/100\). Its probability is at most
\(2^{-7.2s}\le2^{-2.4d}\). A union bound over the at most
\(2^d\) cuts is strictly below one.

There are \((d!)^8=2^{O(d\log d)}\) permutation tuples.
Test a tuple by enumerating the \(2^d\) vertex subsets and
counting its crossing edge occurrences. This gives the stated
deterministic search and fixes an unambiguous graph.
\end{proof}

Give every edge of \(G_d\) an independent \(m\)-bit label.
For each vertex \(v\) and each assignment \(\alpha\) of
\(m\)-bit strings to its sixteen labelled incidences, introduce
a variable \(X_{v,\alpha}\). Define the partition polynomial
\[
 g_{d,m}(X)=
 \sum_{(u_e)\in(\{0,1\}^m)^{E(G_d)}}
                  \prod_{v\in[d]} X_{v,(u_e)_{e\ni v}}.
\]
At a loop both of its incidences receive the same \(u_e\).
This is a set-multilinear polynomial of degree \(d\), on
\(d\,2^{16m}\) variables, with coefficients in \(\{0,1\}\).
In fact the complete incidence assignment determines all
edge labels, so each consistent monomial occurs once.

Its coefficient tensor has one vector space of dimension
\(2^{16m}\) per vertex. The basis map
\[
 e_\alpha\longmapsto
             \bigotimes_{\text{incidences }(v,e)}e_{\alpha(v,e)}
\]
is an explicit isomorphism from that space to its sixteen
incidence spaces. On applying these isomorphisms and reordering
tensor factors by edge, the coefficient tensor becomes
\(C_{D,m}\), where \(D=8d\), since each edge contributes exactly
the equality tensor on its two independently named ends.
This includes loops and repeated edges.

\subsection{Moving the supplier for one side of a cut}

Set \(\gamma=1/300\), \(r=8\), and
\[
 b=\frac{\sqrt\gamma}{4r},\qquad
                   \kappa=\frac{\gamma}{16r}.
\]
Apply Lemma~\ref{lem:balanced-cut-reconstructed} to a circuit
for the degree-\(d\) component of \(g_{d,m}\).
For one summand let its cut be \(A\sqcup A^c\), naming
\(A\) the smaller side after the decomposition, so that
\(d/3\le |A|\le d/2\). Retain separate summands even when
their smaller sides agree. Let \(R_A\) be the rank of the
summand on its cut. Zero summands may be discarded.
A rank factorization is implemented by two local tensors joined
by a wire of width
\[
 h_A=\lceil\log_2R_A\rceil
        \le \lceil\log_2 s\rceil
        \le \log_2(s+1)+d\log_2 3+4.
\]
Padding the rank label with zero entries makes this a bit wire
without changing the output. Each side's local tensor initially
receives all of its incidence indices at the origin.

Assign the two ends of edge \(e\) to \(+e_e\) and \(-e_e\)
in \(\mathbb R^D\), according to one fixed orientation of that
labelled edge. Let \(P_A\) be the terminal position vectors
belonging to the incidences on side \(A\). Internal edges and
loops contribute cancelling pairs to their sum, while each
crossing edge contributes one coordinate unit vector of either
sign. Orthogonality therefore gives the exact identity
\[
 \left\|\sum_{p\in P_A}p\right\|^2
                         =|\partial A|\ge\gamma d .
\]
Write \(\xi_A\) for the normalized sum. Move the supplier for
\(A\) from the origin to \(u\xi_A\), with \(u=b/\sqrt d\).
Leave the other supplier at the origin. Both hubs lie in the
unit ball. For any unit terminal \(p\),
\[
 \|p-u\xi_A\|
  =\sqrt{1-2u\langle p,\xi_A\rangle+u^2}
  \le1-u\langle p,\xi_A\rangle+\frac{u^2}{2}.
\]
Thus the full cost of the term is at most
\[
 2Dm-mu\sqrt{\gamma d}+Dm u^2+h_Au .
\]
When \(h_A\le m\sqrt{\gamma d}/2\), the amount saved is at
least
\[
 m\left(\frac{b\sqrt\gamma}{2}-rb^2\right)=\kappa m.
\]
All \(2^d\) cut terms obey this same estimate at the one
fixed exterior placement. Consequently their sum, and its
closure, have price at most
\[
                    2Dm-\kappa m+2Dd.
\]
By \eqref{eq:diameter-price-original}, this is impossible
whenever \(\kappa m>2Dd=16d^2\).
The graph tensor is nonzero, so \(s\ge1\). We obtain
\(\lceil\log_2s\rceil>m\sqrt{\gamma d}/2\) in this range,
and in particular the inequality from the full component count
\begin{equation}\label{eq:graph-circuit-bound-original}
 \log_2(s+1)+d\log_2 3+4
                   >\frac12m\sqrt{\gamma d}
       \qquad(\kappa m>16d^2).
\end{equation}
The inequality uses only degree-component border size, since
the coefficient-extraction map and the closed-price argument
already passed to the relevant closure.

\section{The common-label price is normalized Gaussian mean width}
\label{sec:mean-width-reconstructed}

Write \(\delta(S)=H(\Delta_S(2))\) for the price of a single
bit shared by every site in a nonempty finite set \(S\).
The next estimate holds in any spectral space. The subtraction
is important when some of the sites already carry the common index.

\begin{proposition}[The exact common-label copying inequality]
\label{prop:common-label-copying-reconstructed}
Let \(T\) be a nonzero tensor with a marked \(q\)-valued basis
index at every site of a finite nonempty set \(I\). Suppose its
coefficient is zero unless these marked indices agree. Let \(T'\)
be obtained by appending a copy of that common index at a new site
\(z\), with no change to the unmarked indices. Then
\[
 H(T')\le H(T)+
 \bigl(\delta(I\cup\{z\})-\delta(I)\bigr)\log_2q.
\]
In particular, for finite nonempty intersecting sets \(A,B\),
\[
 \delta(A\cup B)+\delta(A\cap B)\le\delta(A)+\delta(B).
\]
\end{proposition}

This is \cite[Proposition~5.2, pp.~23--24]{OpenAIEuclidean2026}.
A site already in \(I\) needs only a local copy. To see the
submodular form, start with the diagonal on \(A\), use \(I=A\cap B\)
and add the sites in \(B\setminus A\) one by one. Include each
new site in the next \(I\) so the increments telescope.

For a nonempty compact convex set \(K\subset\mathbb R^D\), define
\begin{equation}
 \label{eq:mean-width-definition-reconstructed}
 W(K)=\sqrt{2\pi}\,\mathbb E\,s_K(G),\qquad
 s_K(u)=\max_{x\in K}\langle u,x\rangle ,
\end{equation}
where \(G\) is standard Gaussian. Translating \(K\) adds
\(\langle G,a\rangle\) to the support function, whose expectation
is zero. Orthogonal projection of \(G\) onto the linear span of
a translate of \(K\) proves ambient-dimension independence.
For a segment, \(W([0,v])=\|v\|\), because
\(\mathbb E(G_1)_+=1/\sqrt{2\pi}\).

We record the exact conversion to the usual spherical convention.
If \(U\) is uniform on the sphere and
\[
 b_D(K)=2\mathbb E\,s_K(U),
\]
the convention in Schneider--Schuster,
\cite{SchneiderSchuster2007Read}, p.~5, then radial independence
of the Gaussian gives
\[
 W(K)=\frac{\sqrt{2\pi}}2\,\mathbb E\|G\|\,b_D(K).
\]
Thus every change of normalization used here has an explicit
multiplicative factor.

\begin{theorem}[The Gaussian mean-width law on a flat]
\label{thm:mean-width-law-reconstructed}
For every finite nonempty subset \(S\) of a spectral Euclidean
flat and every integer \(q\ge1\),
\[
 \delta(S)=W(\operatorname{conv}S),\qquad
 H(\Delta_S(q))=W(\operatorname{conv}S)\log_2q.
\]
A singleton has both values zero.
\end{theorem}

For the proof see OpenAI
\cite[Theorem~5.3 and Lemma~5.4, pp.~24--27]{OpenAIEuclidean2026}.
The arithmetic input is a restriction on a triangle using
progression-free sets \cite[pp.~331--332]{Behrend1946Read}.
The convex-geometric input is density of the span of triangle
support functions, for which see also
\cite[pp.~2--3]{SchneiderSchuster2007Read}. This theorem
applies to any spectral prices on a whole Euclidean flat.
In particular copying the common index to
\(z\in\operatorname{conv}I\) costs zero: the bound of
Proposition~\ref{prop:common-label-copying-reconstructed}
gives one direction and deleting the extra index gives the other.

\section{One compatible price system on every real Hilbert space}
\label{sec:hilbert-reconstructed}

For use on many placements at once, we need the compatibility
in OpenAI's price theorem
\cite[Theorem~1.1, p.~2, and Section~6, pp.~27--29]{OpenAIEuclidean2026}.

\begin{theorem}[Compatible Hilbert prices]
\label{thm:hilbert-prices-reconstructed}
For every field \(\mathbb F\) and every real Hilbert space
\(\mathcal K\), there is a compatible spectral price system
\(H\) on \(\mathcal K\) whose binary-wire distance is
\[
 d(u,v)=\|u-v\|.
\]
For every fixed nonzero tensor \(T\), its price is jointly convex
in the ordered leg positions, invariant under congruences of
labeled finite configurations, and positively homogeneous, so
\[
 H(T;tx)=tH(T;x)\qquad(t\ge0).
\]
For a finite nonempty site set \(S\) and any \(a\in S\), put
\[
 W(S)=\sqrt{2\pi}\,
   \mathbb E\max_{x\in S}\langle G,x-a\rangle ,
\]
where \(G\) is standard Gaussian in
\(\operatorname{span}(S-a)\). Then
\[
 H(\Delta_S(q))=W(S)\log_2q\qquad(q\ge1).
\]
For every \(S\) of positive diameter there is an ordinary
normalized spectral point \(F_S\) such that
\begin{equation}
 \label{eq:hilbert-normalization-reconstructed}
 H(T;x)=W(S)\log_2F_S(G_xT).
\end{equation}
Here \(G_x\) groups legs at equal sites and inserts trivial
factors at the unused sites of \(S\).
All nonzero tensors on a singleton have price zero. The zero
tensor has price \(-\infty\).
\end{theorem}

We spell out the grouping map in
\eqref{eq:hilbert-normalization-reconstructed}. For an ordered
list \(x=(x_1,\ldots,x_r)\) with entries in \(S\), it is the
canonical tensor reassociation and permutation
\[
 \begin{split}
 G_x:\bigotimes_{i=1}^r V_i
 &\longrightarrow
 \bigotimes_{s\in S}
       \left(\bigotimes_{i:x_i=s}V_i\right),\\
 \bigotimes_i v_i
 &\longmapsto
 \bigotimes_{s\in S}
       \left(\bigotimes_{i:x_i=s}v_i\right).
 \end{split}
\]
An empty inner product is \(\mathbb F\). Within each site the
indices retain their original order. Inserting a fixed order
of \(S\) makes the displayed map an explicit linear
isomorphism. A tensor product of local leg maps becomes the
tensor product, at each grouped site, of exactly those maps.
Thus restrictions and the stated contractions are preserved
by the exhibited map.

For finite \(S\subset S'\) of positive diameter, let
\(\iota\) insert the trivial factors at \(S'\setminus S\).
Compatibility is the precise identity
\[
 W(S)\log_2F_S(T)
   =W(S')\log_2F_{S'}(\iota T),
\]
or equivalently, for nonzero \(T\),
\[
 F_{S'}(\iota T)
   =F_S(T)^{W(S)/W(S')}.
\]
The logarithmic price is unchanged under enlargement, and the
normalized spectral evaluations are related by this explicit
power. A singleton has the separate price-zero rule already
stated, so no division by its zero width is made.

\begin{corollary}[Placement seminorm and bounded linear maps]
\label{cor:hilbert-seminorm-reconstructed}
For a fixed nonzero \(T\), the function \(x\mapsto H(T;x)\)
is a seminorm on the vector space of placements modulo common
translations. Every bounded linear operator
\(L:\mathcal K\to\mathcal K\) satisfies
\[
 H(T;Lx)\le\|L\|\,H(T;x).
\]
\end{corollary}

This is \cite[pp.~28--29]{OpenAIEuclidean2026}.
Joint convexity, homogeneity and reflection give the seminorm.
On the span of the given tuple and its image, a contraction
of the tuple is realized by a convex combination of orthogonal
maps: extend the operator by zero on the orthogonal complement of
the input span and average sign changes in singular coordinates.

\begin{corollary}[The exact selector coefficient]
\label{cor:mean-width-selector-reconstructed}
Let \(A\ge1\) be an integer. A sum of \(A\) tensor networks with
finite nonempty terminal site set \(S\), each having total Euclidean wire cost at most
\(w\), has price at most
\[
 w+W(S)\log_2 A.
\]
Over an algebraically closed coefficient field the same
bound holds on the Zariski closure of that set of tensors
in a fixed terminal format.

Every such representation of the tensor consisting of
\(m\)-bit wires on the \(D\) opposite pairs
\[
 S_D=\{\pm e_1,\ldots,\pm e_D\}
\]
obeys
\[
 2Dm\le w+W(S_D)\log_2 A,\qquad
 W(S_D)=\sqrt{2\pi}\,
           \mathbb E\max_{1\le i\le D}|G_i|.
\]
\end{corollary}

\begin{proof}
A network is a local contraction of the product of its
wire tensors. Price additivity on that product and
restriction monotonicity bound its price by its wire cost.
Equation~\eqref{eq:spectral-sum}, with diagonal price
\(W(S)\), then bounds the sum by the maximum summand price
plus \(W(S)\log_2 A\). The fixed-format closure assertion is
Lemma~\ref{lem:price-zariski-closure-reconstructed}.
Each opposite-pair \(m\)-bit wire has price \(2m\), so their
product has price \(2Dm\). Finally the support function of
\(S_D\) is \(u\mapsto\max_i|u_i|\), proving the displayed
Gaussian coefficient.
\end{proof}

\subsection{Rank bounds for individual transversal cuts}
\label{sec:directional-crossing}

Let \(I_{\boldsymbol d}\) be the tensor product of \(k\)
identity wires of dimensions \(d_i\ge1\). A transversal cut
chooses one end of each wire on each side. Index the cuts by
\(\sigma\in\{1,-1\}^k\) with \(\sigma_1=1\), putting end
\(\sigma_i\) of wire \(i\) on the first side. In a grouped
decomposition \(I_{\boldsymbol d}=\sum_\sigma T_\sigma\)
the flattening rank on cut \(\sigma\) of \(T_\sigma\) is at
most \(R_\sigma\). A zero bound omits that cut. A border
decomposition means membership of the identity in the Zariski
closure of these \emph{sums}, with the bounds fixed, over the
algebraic closure.

OpenAI \cite[Corollary~6.2, p.~29]{OpenAIEuclidean2026}
determines the common rank exponent for two wires.
Sra \cite[Theorems~1.1 and~3.2, pp.~2, 5--6]{SraComposition}
treats any fixed number, with a common displacement parameter
in the finite estimate. Eriksson
\cite[Section~3]{ErikssonSix2026} gives the two-wire obstruction
as a function of angle and the three-wire Gram test.
We allow a separate displacement for each cut, then turn the
Gram matrix used to test a lower bound into instructions for
an integral construction.

\begin{proposition}[A finite test for a list of ranks]
\label{prop:crossing-deficits}
Write \(x_i=\log_2 d_i\) and \(L=\sum_i x_i>0\). For any unit
vectors \(v_i\) in a real Euclidean space put
\[
 A_\sigma=\left\|\sum_i\sigma_i x_i v_i\right\|,\qquad
 W=W(\{\pm v_i:1\le i\le k\}).
\]
Every exact or border decomposition satisfies
\begin{equation}\label{eq:crossing-deficits}
 \sum_{\sigma:R_\sigma>0}
  2^{-(A_\sigma-\log_2 R_\sigma)_+^2/(WL)}\ge1 .
\end{equation}
\end{proposition}

\begin{proof}
Place the ends at \(\pm v_i\), and use the Hilbert prices of
Theorem~\ref{thm:hilbert-prices-reconstructed}. If \(A_\sigma>0\)
let \(z_\sigma\) be the unit vector in the direction of its
defining sum. A rank factorization puts the two factors at
\(\pm t z_\sigma\) and joins them by a dimension-\(R_\sigma\)
wire. Writing \(h=\log_2 R_\sigma\), we have
\[
 \tfrac12 H(T_\sigma)
 \le\sum_i x_i\|\sigma_i v_i-tz_\sigma\|+th
 \le L-t(A_\sigma-h)+Lt^2/2
\]
by \(\sqrt{1+y}\le1+y/2\). Choose \(t=(A_\sigma-h)_+/L\),
using the origin for \(A_\sigma=0\). After contraction all terms
have only terminal indices. Apply the first bound of
\eqref{eq:spectral-sum} with diagonal price \(W\) to their sum
of price \(2L\). This gives \eqref{eq:crossing-deficits}.
Lemma~\ref{lem:price-zariski-closure-reconstructed} passes the
same inequality to the closure of the sums.
\end{proof}

For two orthogonal directions \(W=2\sqrt2\), since
\(\max(|u|,|v|)=(|u+v|+|u-v|)/2\).
Thus for two wires of arbitrary dimensions a common bound \(R\)
satisfies
\[
 \log_2 R\ \ge\sqrt{x_1^2+x_2^2}-\sqrt{2\sqrt2\,L}.
\]
For the exact geometric cost at equal widths see
Chapter~VII, Proposition~\ref{prop:hub-crossing-cost}.
For a sum charged on \emph{both} ranks of each individual tensor,
Chapter~VIII, Theorem~\ref{thm:weighted-swap}, will remove the
square-root error by taking powers.

\begin{lemma}[One integral decomposition for all shifts]
\label{lem:crossing-all-shifts}
For any positive integer dimensions \(m,l\) put \(x=\log_2 m\),
\(y=\log_2 l\), \(W=2+x+y\). There is a sum of \(O(W)\)
integral tensors equal to the product of the two wires. Each
term has simultaneous integer factorizations on the two cuts
with positive rank bounds \(r_j,s_j\) satisfying, for some
\(c_j\in[-1,1]\),
\begin{equation}\label{eq:crossing-ellipse}
\begin{aligned}
 \log_2 r_j&\le\sqrt{x^2+y^2+2xyc_j}+O(\log_2 W),\\
 \log_2 s_j&\le\sqrt{x^2+y^2-2xyc_j}+O(\log_2 W).
\end{aligned}
\end{equation}
For a prescribed \(c\in[-1,1]\) there is a grouped two-term
decomposition with these bounds at \(c\), the first on the first
cut and the second on the second cut.

More precisely, set
\[
 X=x+\tfrac12\log_2 W+C,\quad Y=y+\tfrac12\log_2 W+C,\quad
 R=\sqrt{2(X^2+Y^2)},\qquad u=(X-Y)^2/R^2
\]
for a sufficiently large absolute constant \(C\).
There are parameters \(q_j\in[u,1-u]\), with \(O(1)\) of them
in any interval of length \(1/W\), such that
\begin{equation}\label{eq:crossing-arc}
 r_j\ll \sqrt W\,2^{R\sqrt{q_j}},\qquad
 s_j\ll \sqrt W\,2^{R\sqrt{1-q_j}}.
\end{equation}
At any \(q\in[u,1-u]\) the first bound at \(q\) also holds for
the sum of the terms with \(q_j\le q\), and the second for the
sum with \(q_j>q\). All constants are absolute.
\end{lemma}

\begin{proof}
Put \(\lambda=\kappa/\ln 2\). For the first family in
Theorem~\ref{thm:crossing-intervals} take the least integer
\(E\) with \(Q(E)\ge16m\). A class modulo four in each of
the two cardinalities contains at least \(m\) pairs. Keep any
\(m\) of them, using the same list at opposite ends.
Take \(E_1=E\) or \(E+1\) according to parity. By
Lemma~\ref{lem:charged-count},
\[
 E=O((1+x)^2),\qquad
 \lambda\sqrt{E_1}\le x+\tfrac12\log_2(2+x)+O(1).
\]
Indeed \(Q(E-1)<16m\) bounds \(\lambda\sqrt{E-1}\)
by \(x+\tfrac14\log_2 E+O(1)\). Do the same for \(l\).
The correction \(H\) in the theorem is at most \(\sqrt{2E_2}\),
since \(e(I,J)\ge |I|^2+|J|^2\).

Divide \(0,\ldots,M\) into consecutive intervals of length
\(b=\lceil W\rceil\), except possibly the last. We have
\(M+b=O(W^2)\) and \(\lambda^2(M+b)\le R^2\), since increasing
\(C\) adds an arbitrarily large constant multiple of \(W\) to
the squared budget. For the interval starting at \(ib\) use the
parameter
\[
 q_i=\frac{(i+1)b}{M+b}.
\]
It lies in \([0,1]\), and the spacing is \(\gg 1/W\).
The sum on this interval has rank bounds
\(A((i+1)b)\) and \(A(M-ib)\) by
Theorem~\ref{thm:crossing-intervals}. These give
\eqref{eq:crossing-arc} by Lemma~\ref{lem:charged-count}.
They also bound the whole prefix ending with that interval
and the whole suffix starting there, respectively.

Combine all intervals with \(q_i\le u\) into one term at \(u\),
if present. The first estimate still holds by the prefix bound.
For the second use the trivial integer factorization of size
\(ml\), since \(R\sqrt{1-u}=X+Y\). Treat \(q_i\ge1-u\) in
the reverse way. This keeps the prefix and suffix bounds,
including at the endpoints. Every resulting pair of exponents
in \eqref{eq:crossing-arc} has the form
\(\sqrt{X^2+Y^2\pm2XYc_j}\), with
\(c_j=(R^2q_j-X^2-Y^2)/(2XY)\).
Replacing \(X,Y\) by \(x,y\) changes each length by at most
\(\log_2 W+2C\), by the triangle inequality for two vectors
at fixed angle. This proves \eqref{eq:crossing-ellipse}.
Splitting at \(q=(X^2+Y^2+2XYc)/R^2\) gives the grouped
assertion.
\end{proof}

\begin{theorem}[Integral decompositions from a Gram matrix]
\label{thm:gram-crossing}
Fix \(k\) and real vectors \(w_i\) of positive lengths \(a_i\).
Take wire dimensions \(2^{\lfloor na_i\rfloor}\) and put
\(b_\sigma=\|\sum_i\sigma_i w_i\|\). There is an integral
grouped decomposition with
\[
 R_\sigma\le 2^{n b_\sigma+O(\log(2+n))}
 \quad\text{for all }\sigma.
\]
Conversely, no exact or border decomposition over any field can
decrease all the \(b_\sigma\) by a fixed positive amount in the
exponent. Here a cut of negative allowed exponent must be absent.
\end{theorem}

\paragraph{Proof outline.}
Sra's composition joins the two internal indices of two child
factorizations by a two-wire crossing. We make the choice of shift
depend on the signs already present. The two possible parent
widths then track the length of the sum and the length of the
difference of the two child vectors.

\begin{proof}
Use a binary tree on the labels, as in the composition of
\cite[Section~4]{SraComposition}. For balanced trees and equal
alphabets see also \cite[Theorem~2]{PokuttaEnergy2026}.
Orient every subtree with its first sign positive, ordering the
children with the first leaf on the left. A leaf has its identity
factorization. At a node fix one term from each child, of
respective signed vector sums \(u,v\). The product of their two
rank factorizations is a local image of a product of two identity
wires of the respective rank sizes: at the four ends put the
matrices of those factorizations. A two-cut split of the wires
therefore gives two parent terms, one preserving the right
orientation and one reversing it. The left signs, right signs
and relative sign are recovered uniquely from the parent signs.
Thus there is at most one term for each cut.

One must allow for an upper bound on a child rank that is not
attained. Pad its factorization by zero columns and rows to
dimension \(\lceil 2^{n\|u\|+C_1\log_2(2+n)}\rceil\), and
similarly for \(v\), with constants from the preceding level.
Apply Lemma~\ref{lem:crossing-all-shifts} with
\(c=\langle u,v\rangle/(\|u\|\|v\|)\), using zero when either
vector vanishes. The two expressions in \eqref{eq:crossing-ellipse}
are norms of a sum and a difference at these padded lengths,
so their errors from \(n\|u\pm v\|\) are \(O(\log(2+n))\).
This also handles exact cancellation. Induction over the fixed
tree proves the upper bound. For the converse use
\(v_i=w_i/a_i\) in \eqref{eq:crossing-deficits}.
Every nonempty term would have a positive linear deficit, and
the finite sum would tend to zero.
\end{proof}

\begin{corollary}[Two wires and three wires]\label{cor:crossing-sharp-reconstructed}
Call a nonnegative vector \(h\) feasible if the ranks can be
bounded by \(2^{nh_\sigma+o(n)}\) simultaneously as \(n\to\infty\).
For two wires of rates \(a,b>0\), exact and border feasibility
over every field are equivalent to
\[
 \max(h_+,h_-)\ge a+b
 \qquad\text{or}\qquad h_+^2+h_-^2\ge 2(a^2+b^2).
\]
In particular the least common exponent is \(\sqrt{a^2+b^2}\).

For three wires let \(S=\sum_i a_i^2\) and
\(M=\tfrac14\sum_{\sigma}h_\sigma^2\). Form the symmetric matrix
\[
 G_{ii}=a_i^2,\qquad
 G_{ij}=\tfrac18\sum_{\sigma}\sigma_i\sigma_j h_\sigma^2
       \quad(i\ne j).
\]
Whenever \(G\succeq0\), exact and border feasibility are both
equivalent to \(M\ge S\). This includes a neighborhood of equal
positive rates \(h_\sigma\) for fixed \(a_i>0\).
\end{corollary}
\begin{proof}
If one bound covers the full two-wire dimension, use that cut
alone. Otherwise compare the two coordinates with
\(\sqrt{a^2+b^2\pm2abc}\), \(-1\le c\le1\).
If the sum of squares is at least \(2(a^2+b^2)\), some such
pair is dominated by the bounds, since each bound is below
\(a+b\). If it is smaller, some such pair strictly dominates
both bounds. In each case use Theorem~\ref{thm:gram-crossing}.

For three wires the constant and the three functions
\(\sigma_i\sigma_j\), \(i<j\), are an orthogonal basis on the
four cuts. Hence
\(\sigma^{\mathsf T}G\sigma=h_\sigma^2+S-M\).
Realize \(G\) by vectors and apply the same theorem.
\end{proof}

The last criterion does not decide all four-tuples when
\(G\) is indefinite. The construction and the obstruction agree
on the stated positive semidefinite region.

\section{Transfers to the permanent and Hamiltonian cycle}
\label{sec:complete-polynomial-transfers}

An accepting path gives one summand in a Boolean sum. A cycle cover
must reproduce its multiplicity even when a monomial omits some of
the summed variables. We first do this with the permanent, using
Valiant's formula paths \cite[Theorem~1, p.~251]{Valiant1979Primary}
and the rosette and coupling of
\cite[Lemma~5.1 and Theorem~5.4, pp.~158--165]{vonZurGathen1987}.
We then realize the permanent by Hamiltonian tours with one vertex
per row and one per allowed matrix entry. For the direct reduction of
Boolean sums in characteristic two we will instead use the marked
cycle covers of Section~\ref{sec:all-fields-hamiltonian-repair}.

For an \(m\)-by-\(m\) matrix of variables, write
\[
 \PER_m(X)=\sum_{\sigma\in S_m}\prod_{i=1}^{m}X_{i,\sigma(i)},
 \qquad
 \HC_m(X)=\sum_{\substack{\sigma\in S_m\\\sigma\text{ is an }m\text{-cycle}}}
                         \prod_{i=1}^{m}X_{i,\sigma(i)}.
\]
The sum defining \(\HC_m\) counts each directed Hamiltonian cycle
once, as its successor permutation. These definitions are the
conventions used by every graph substitution below.

\subsection{A Boolean-sum formula for the universal-machine polynomial}

For clarity, \(f_n(Z)=\sum_{x\in\{0,1\}^n}U_n(x)\prod_iZ_{i,x_i}\),
where \(U_n(x)\) counts the accepting paths of the fixed binary
nondeterministic universal machine within its \(n^{1000}\) clock
\cite[Section~1, p.~2]{OpenAI2026}. A malformed program or timeout
rejects. Each requested binary choice has two continuations and
interpreter administration is deterministic.

A valid Boolean table will encode one computation path. Forcing unused
choices ensures that the sum over tables preserves multiplicity.
Set \(T=n^{1000}\). Encode a clocked path by a space--time
table with \(T+1\) rows and \(O(T+n)\) tape positions,
over a fixed finite alphabet that also records the head
and state. Use a constant number of Boolean bits per symbol
and one choice bit per time step. A halted computation has
a unique absorbing continuation, and choice bits that are
not consulted are forced to zero. A local transition test
at a tape position reads the previous symbol there and at its
two neighbors, the choice bit for that time, and the proposed
new symbol. Boundary cells have fixed outside neighbors. At a
cell bearing the head the test also checks whether the choice
bit is permitted. Starting with the specified initial row,
these tests determine the next row uniquely for every legal
choice, including its single head. The tape interval extends
at least \(T+1\) places beyond the input in each direction,
so the head cannot escape it.

For every fixed local relation
\(\mathcal R\subseteq\{0,1\}^b\), use the integral formula
\[
 I_{\mathcal R}(u)=
 \sum_{a\in\mathcal R}
    \prod_{j:a_j=1}u_j
    \prod_{j:a_j=0}(1-u_j).
\]
On a Boolean input it is exactly the zero-one indicator of
that relation in every field. The local alphabet and \(b\)
are fixed. The product of all local transition, initial-row,
acceptance, and padding indicators has formula size
\(O(T^2)\). The final acceptance test can be expressed as
\(1-\prod_j(1-A_j)\), where \(A_j\) indicates the accepting
head symbol at the \(j\)-th tape position. A valid table
has one head.

Multiply this formula by
\[
       \prod_{i=1}^n((1-x_i)Z_{i,0}+x_iZ_{i,1}).
\]
The result is a formula \(Q_n(Z;x,y)\), where \(y\)
contains the table and padded choice bits. Its formula
size and its number of Boolean variables are bounded by
\(C_0T^2\), for one absolute constant depending only on
the fixed machine convention. Every accepting path has
exactly one consistent table and padded choice string.
Therefore, as an identity over the integers,
\begin{equation}\label{eq:formula-sum-for-clocked-family}
          f_n(Z)=\sum_{x,y}Q_n(Z;x,y).
\end{equation}
This identity specializes to every field.

To match Valiant's original recording-variable definition,
introduce one fresh \(V_j\) for each Boolean variable \(u_j\).
The recorded expression is
\[
             \sum_u Q_n(Z;u)\prod_{j:u_j=1}V_j.
\]
Substitution \(V_j=1\) sends it exactly to the displayed
Boolean sum. This specialization is the map from the recording-variable
presentation to the Boolean sum used here.

\subsection{The cost of a path representation}

\begin{lemma}\label{prop:valiant-parallel-repair}
For a binary addition and multiplication formula with \(s\)
operations there is a directed acyclic graph on \(4s+2\) vertices
whose path sum between two distinguished endpoints is the formula.
Each edge has a variable or a scalar as label, with no parallel
edges.
\end{lemma}
\begin{proof}
Use the path construction of Valiant
\cite[Theorem~1, p.~251]{Valiant1979Primary} with fresh
endpoints, so even \(x+y\) uses two distinct leaf edges.
A leaf is a single edge. Keep the two children disjoint and
give their parent its own source and sink. For addition join
the source to both child sources and both child sinks to the
sink. For multiplication put the children in series using one
edge between them and an edge at each outer end. These new
edges all have label one. Thus a path chooses one child or
a path in each child, respectively. There are two vertices
for each of the \(2s+1\) formula nodes.
\end{proof}

Close the graph with one unit sink-to-source edge and put
unit self-loops at every other vertex. Every cycle cover
consists of one closed source-to-sink path and loops at
the unused vertices, so its cycle-cover sum is the same
polynomial. This construction keeps distinct leaf edges
separate. The linear order bound is sufficient for the projections below.

\subsection{The permanent coupling and the Boolean-sum identity}

We use the construction of von zur Gathen, credited in
\cite[Section~2.2, p.~16]{Burgisser2000Completeness}.
A monomial may use
\emph{any} subset of the occurrences. The empty subset has
multiplicity two, and each other subset has multiplicity one.
For the rosette and the three-vertex coupling see
\cite[Lemma~5.1 and Theorem~5.4, Figures~8--14]{vonZurGathen1987}
and \cite[Proposition~2.30 and Lemma~2.31, pp.~13--15]{Burgisser2024}.
We keep separate endpoints throughout, including for a variable
with just one occurrence.

\begin{proposition}[Boolean formula sums as permanent projections]
\label{prop:formula-sum-permanent}
For the explicit formula \(Q_n\) above, over any field of
characteristic different from two, there is a variable/constant
projection from a permanent of order at most \(C_1n^{2000}\)
to \(f_n\), with an absolute constant \(C_1\).
\end{proposition}
\paragraph{Proof outline.}
Each coupling identifies an occurrence edge with the choice of its
rosette connector. A used variable contributes one compatible
rosette cover and an unused variable contributes two. Multiplying
these counts gives the coefficient in the Boolean sum.

\begin{proof}

For two distinguished edges \(c=(u,v)\) and
\(c'=(u',v')\), with four distinct endpoints, replace them
by three new vertices \(p_1,p_2,p_3\).
Use external edges
\[
 u\to p_1,\quad p_2\to v,\quad
 u'\to p_3,\quad p_3\to v',
\]
with the first and third carrying the old edge weights,
and the other two weight one. On the new vertices use
the internal matrix
\[
 K=
 \begin{pmatrix}
 -1&1&1/2\\
 1&1&-1/2\\
 1&1&-1/2
 \end{pmatrix}.
\]
It is defined in every field of characteristic different
from two. Direct multiplication gives
\[
 \operatorname{per}K=1,\qquad
 \operatorname{per}K[2,3\mid1,3]=1,
\]
and
\[
 \operatorname{per}K[2\mid1]
 =\operatorname{per}K[2\mid3]
 =\operatorname{per}K[3\mid1]
 =\operatorname{per}K[3\mid3]=0.
\]
Here \(K[A\mid B]\) deletes the rows in \(A\) and columns in
\(B\). Once the external edges are prescribed, delete the rows of
the vertices with an external successor and the columns of the
vertices with an external predecessor. Unequal deletion counts
give no completion. For equal counts the six displayed permanents
exhaust the possibilities. The internal sum is one when both old
edges are selected or neither is selected, and zero for every
one-sided or crossed selection. External weights occur once, on
the entering edges.

Consider all summed bits, including the input
bits \(x\) in \eqref{eq:formula-sum-for-clocked-family}. For each
bit, denoted here by \(y_i\), with \(\mu_i\ge1\) occurrence
edges in the formula graph, form a rosette with
vertices \(u_1,\ldots,u_{\mu_i}\), connector edges
\(c_j:u_j\to u_{j+1}\) cyclically, additional vertices
\(v_j\), detours \(u_j\to v_j\to u_{j+1}\), and loops
at all vertices. All weights are one.
For any nonempty selected connector subset \(S\), there
is exactly one cycle cover with precisely those
connectors, since the other advances use their detours.
For \(S=\varnothing\), there are two covers, the
all-detour cycle and all loops.
For \(\mu_i>1\), a loop at any \(u_j\) forces all \(u_j\)
to use loops, while any advance forces the entire cyclic route.
For \(\mu_i=1\), regard the distinguished connector and the
ordinary loop as separate choices. The three possibilities
are the connector and the loop at \(v_1\), both ordinary loops,
or the two-edge detour.

Before forming an adjacency matrix, subdivide each connector with a fresh
vertex having a unit loop. The two-edge path represents
the selected connector and the fresh loop represents
its absence. This is a cycle-cover bijection.
Couple the first edge of each such connector path to the
corresponding occurrence edge of \(y_i\) in the formula
graph, and replace that occurrence weight by one.
The four endpoints for every coupling are now distinct.
All extra vertices are linear in the total occurrence
count.

Fix a cycle cover of the original formula graph.
If it uses \(k_i>0\) occurrences of \(y_i\), the compatible
rosette contribution is one. If it uses none, the
contribution is two. These are exactly
\[
        \sum_{e_i\in\{0,1\}} e_i^{k_i}
        =
        \begin{cases}
           1,&k_i>0,\\
           2,&k_i=0.
        \end{cases}
\]
The convention in the second line is the value of the
constant monomial \(1\), so no \(0^0\) ambiguity enters.
Multiplying over the Boolean variables and summing the
original cycle-cover weights proves the Boolean-sum
identity coefficient by coefficient.
A summed bit absent from the formula contributes the scalar two.
One isolated vertex with loop weight two supplies this factor.
Alternatively one may retain every encoded bit syntactically in
its local indicator.

Applied to \(Q_n\), this supplies a variable/constant
projection
\[
            \mathrm{PER}_{N_{\mathrm P}(n)}\longmapsto f_n,
            \qquad N_{\mathrm P}(n)\le C_1n^{2000},
\]
over every field of characteristic different from two.
The constants \(1/2\) in the gadget are the exact field
restriction of this construction.

The recording variables \(V_i\) can be kept at the same linear
cost. At \(u_1\) put \(V_i\) on the first edge of each of the two
advances, the subdivided connector and the detour. The connector
weight moves to its external entering edge in the coupling.
Every cover using an advance passes through exactly one of these
two edges, even when \(\mu_i=1\). Thus a nonempty occurrence set
contributes \(V_i\) and the empty set contributes \(1+V_i\).
For an absent bit the same factor is the permanent of
\(\left(\begin{smallmatrix}1&V_i\\1&1\end{smallmatrix}\right)\).
The weights therefore realize the recorded Boolean sum before
specialization.
\end{proof}

\subsection{An explicit permanent-to-Hamiltonian projection}

The construction of A.~M\"obus in
\cite[Theorem~5.6, (10.1)--(10.3), Figures~15--17, pp.~166--168]{vonZurGathen1987}
uses four vertices per matrix position and one for each row and
column. With no edge couples it gives a projection of order
\(4r^2+2r\) using each variable once. We can dispense with the
two alternative traversals of each position by visiting an entire
column at a time.
\begin{proposition}[A permanent-to-Hamiltonian projection]
\label{prop:per-to-hc-explicit}
For every positive integer \(r\), the permanent
\(\mathrm{PER}_r\) is a variable/constant projection of
\(\mathrm{HC}_{r(r+1)}\), using only zero and one as constants.
\end{proposition}
\paragraph{Proof outline.}
A tour must enter each column cycle exactly once. Its forced exit
advances to the next row, so the column choices form one permutation
and preserve its monomial weight.

\begin{proof}

For \(r\ge2\), take row vertices \(a_1,\ldots,a_r\).
For each column \(j\), take a disjoint directed cycle
\[
          v_{1j}\to v_{2j}\to\cdots\to v_{rj}\to v_{1j},
\]
all of whose edge weights are one.
Add edges
\[
          a_i\to v_{ij}\quad\text{of weight }X_{ij},
          \qquad
          v_{i-1,j}\to a_{i+1}\quad\text{of weight }1,
\]
with row indices interpreted cyclically.
All unlisted adjacency entries are zero.

A Hamiltonian tour must enter each column cycle from
some row vertex. It cannot cover a column cycle internally
as a separate closed component. There are exactly \(r\)
row departures and \(r\) column cycles, so every column
cycle is entered exactly once.
After entry \(a_i\to v_{ij}\), the tour must visit the
whole column cycle before leaving it. Otherwise its
remaining vertices could not be reached.
It exits at \(v_{i-1,j}\), and the specified exit edge
goes to \(a_{i+1}\). Thus the row vertices occur in their
fixed cyclic order, and the chosen columns form a
permutation \(\pi\).
Conversely, any permutation prescribes one Hamiltonian
tour by these rules. Its weight is
\(\prod_iX_{i,\pi(i)}\).
The graph has \(r(r+1)\) vertices. Hence
\[
                 \mathrm{HC}_{r(r+1)}
                       \longmapsto\mathrm{PER}_r
\]
is an exact variable/constant projection over the integers
and every field. For \(r\ge2\), the \(r^2\) column edges, \(r^2\) row entries
and \(r^2\) exits give \(3r^2\) distinct arcs.
The inverse map reads the unique column reached from each \(a_i\),
and is inverse to the tour construction on every permutation.
For \(r=1\), use \(a_1,v_{11}\), edges
\(a_1\to v_{11}\) of weight \(X_{11}\) and
\(v_{11}\to a_1\) of weight one. Omit the unused column loop.
The single tour has weight \(X_{11}\).
No division or interpolation is used.
\end{proof}

\paragraph{Sparse matrices and the face of the tour polytope.}
Let \(E\subseteq\{1,\ldots,r\}^2\) be the allowed entries and
suppose each column has at least one. Write \(X_E\) for the matrix
with variables on \(E\) and zeros elsewhere. Then
\[
                    \HC_{r+|E|}\longmapsto\PER_r(X_E).
\]
In each column \(j\) cycle only through the allowed rows, in
increasing cyclic order. Write \(p_j(i)\) for the predecessor of
\(i\) in that order. Keep the entry \(a_i\to v_{ij}\), and use
the exit \(v_{p_j(i),j}\to a_{i+1}\) for each \((i,j)\in E\).
The successor \(i+1\) is taken in the full row order. For a singleton
column use its one vertex with no loop. The \(r\) departures still
give exactly one entry per column. A tour entering at \(i\) must
exhaust the column and hence leave from \(p_j(i)\). The same
inverse proves the identity, including when there is no perfect
matching and both sides vanish. In particular a matrix supported
on at most \(d\) entries per column needs at most \((d+1)r\)
vertices.

Suppose now that a perfect matching exists. Let \(P_E\) be the
convex hull of the permutation matrices supported on \(E\), in
coordinates indexed by \(E\). The asymmetric traveling salesman
polytope on \(r+|E|\) vertices is the convex hull of all directed
tour incidence vectors on these vertices. Minimizing the sum of
the coordinates of the unlisted arcs gives a nonempty face, since
the minimum is zero. On this face the complete coordinate map
from \(x\in P_E\) is
\[
 \begin{array}{c|c}
   \text{arc}&\text{coordinate}\\ \hline
   a_i\to v_{ij} & x_{ij}\\
   v_{p_j(i),j}\to a_{i+1} & x_{ij}\\
   v_{p_j(i),j}\to v_{ij}\quad(p_j(i)\ne i) & 1-x_{ij}\\
   \text{all others} &0 .
 \end{array}
\]
Indeed, entry at \(i\) determines the exit and, in a nonsingleton
column, breaks precisely the incoming column arc at \(i\). This verifies the table on all
permutations and hence on their convex hull. Conversely, every
vertex of the face comes from such a permutation, and projection
to the entry arcs recovers \(x\). Both affine maps have integer
coefficients. The map multiplies Euclidean distances by
\(\sqrt3\), since a coordinate in a singleton column is fixed and
every other difference occurs three times up to sign. For the
full matrix this realizes the Birkhoff polytope on a face using
\(r(r+1)\) vertices of the directed graph. For the general
realization of zero-one polytopes as faces of tour polytopes see
\cite[pp.~1--2, Section~3]{BilleraSarangarajan1994}.
\subsection{Exact padding identities}

For the permanent, embed an \(a\)-by-\(a\) matrix as the
upper left block of a \(b\)-by-\(b\) matrix, put an
identity matrix in the remaining block, and set the
off-diagonal blocks to zero. The surviving permutations
are precisely the original permutations with forced
fixed points.

For Hamiltonian cycles, let \(2\le a<b\). Keep old
vertices \(1,\ldots,a\), and add \(a+1,\ldots,b\).
Keep the old arcs from \(i\ne1\) to old vertices.
Replace every original outgoing arc \(1\to j\) by
\[
 1\to a+1\to a+2\to\cdots\to b\to j.
\]
Every internal path arc has weight one and the final
arc has weight \(X_{1j}\). Set all other unused arcs to
zero. Every surviving Hamiltonian cycle must use the
forced path. Contracting it gives a unique old cycle
with the same monomial. These identities are
\[
           \mathrm{HC}_b\longmapsto\mathrm{HC}_a,
           \qquad
           \mathrm{PER}_b\longmapsto\mathrm{PER}_a.
\]
Use the identity map when \(a=b\).

\section{Boolean formula sums as Hamiltonian cycles over every field}
\label{sec:all-fields-hamiltonian-repair}

The linear order of the reduction can already be seen in
Malod's proof of constant-free completeness
\cite[Chapter~2, Lemma~8, p.~28, and Chapter~3, Theorem~7,
pp.~40--41]{Malod2003Polynomes}. His summation graph for
\(\mu\) occurrences has \(O(\mu+1)\) vertices. Its designated
edges are coupled by exclusive-or to the occurrences, so it
uses their complementary subset. Exactly one path realizes
each proper subset of the designated edges and two realize the
full set. Thus the empty occurrence set again has multiplicity
two. Weights on the unsummed variables pass through unchanged.

We give an alternative construction in which the same rosettes as
for the permanent work in every characteristic. The main point is
to mark edges \emph{before} choosing a cycle cover so that each
cycle of every admissible cover has exactly one mark. We can then
join all the cycles without a factor depending on their number.
We use the variable rosette of
\cite[Lemma~5.1]{vonZurGathen1987} and
\cite[Proposition~2.30, pp.~13--15]{Burgisser2024}
with Valiant's three-vertex junction and threading method
\cite[Theorem~3, pp.~255--256]{Valiant1979Primary}.

\begin{proposition}[Boolean formula sums as Hamiltonian projections]
\label{prop:all-fields-hc-formula-sum}
Every arithmetic formula \(Q(X;y_1,\ldots,y_r)\) with \(s\)
binary additions and multiplications, and at least one syntactic occurrence of
each \(y_i\) has Boolean sum
\[
                        P(X)=\sum_{y\in\{0,1\}^r}Q(X;y)
\]
equal to a variable/constant projection of
\(\mathrm{HC}_N\) for an explicit \(N\le50(s+1)\).
Only the constants of \(Q\), together with zero and one,
are used.
\end{proposition}
\paragraph{Proof outline.}
Two three-vertex junctions enforce each occurrence equality without
cancellation. Once the rosettes have supplied the Boolean
multiplicities, threading the marked edges gives a unique
Hamiltonian cycle of the same weight.

\begin{proof}
The size \(s\) counts additions and multiplications.
A subtraction can first be replaced by addition and multiplication
by \(-1\). A formula with \(s_0\) original operations then has
at most \(2s_0\) operations in this convention.

\paragraph{The formula graph.}
The fresh-endpoint construction in
Lemma~\ref{prop:valiant-parallel-repair} gives an
acyclic graph with at most \(4s+2\) vertices and
source-to-sink path polynomial \(Q\).
Close it with one unit sink-to-source edge and put a unit
loop at each other vertex. Call this graph \(G\).
Its cycle covers are closed source-to-sink paths with
loops at unused vertices, with the corresponding formula
monomial weights. Let \(\mu_i\) be the number of leaf
edges labelled \(y_i\), and put
\(\mu=\sum_i\mu_i\le s+1\). Then \(r\le\mu\).

\paragraph{The variable rosettes.}
For each \(y_i\), take a rosette with vertices
\(u_1,\ldots,u_{\mu_i}\), connector edges
\(u_j\to u_{j+1}\) cyclically, detours
\(u_j\to v_j\to u_{j+1}\), and unit loops at all
\(u_j,v_j\).
Split \(u_1\) into vertices \(a_i,b_i\), redirecting every
nonloop incoming edge to \(a_i\) and every nonloop outgoing
edge from \(b_i\). Add the edge \(a_i\to b_i\), and put
unit loops at both new vertices.
Here only the ordinary unit loop at \(u_1\) becomes these two loops.
When \(\mu_i=1\), its distinguished connector is also originally
a loop. In that case redirect the connector explicitly to \(b_i\to a_i\).
A selected connector then gives the cycle \(a_i\to b_i\to a_i\).
The all-detour main cycle is \(a_i\to b_i\to v_1\to a_i\).
For a nonloop visit, use \(a_i\to b_i\).
This is a cycle-cover bijection.
Every nontrivial rosette cycle now has the common edge
\(a_i\to b_i\). Even for \(\mu_i=1\), every connector
has distinct endpoints after the split.

For a prescribed nonempty connector subset \(S\), there
is one compatible cover, obtained by traversing the cyclic route using
detours at the absent connectors. For \(S=\varnothing\),
there are two covers, all loops or the all-detour main
cycle. A loop at any \(u_j\) forces all \(u_j\) to use
loops, while a nonloop choice forces a full cyclic route.
The split vertex preserves these counts.

\paragraph{A combinatorial equality coordinator.}
Pair a connector \(c=(u,v)\) with its occurrence edge
\(e=(a,b)\) in \(G\), and remove both.
Introduce two disjoint bidirected three-vertex paths,
written from top to bottom,
\[
 L_+\longleftrightarrow L_0\longleftrightarrow L_-,
 \qquad
 R_+\longleftrightarrow R_0\longleftrightarrow R_- .
\]
Add external edges
\[
 u\to L_+,\quad L_-\to v,\quad
 a\to R_-,\quad R_+\to b,
\]
and cross edges \(L_+\to R_+\), \(R_-\to L_-\).
All weights are one. The old occurrence weight \(y_i\)
has thereby been removed.

A cycle cover without an internal two-cycle in either
three-vertex path must traverse each entire path in one
orientation. Its middle vertex has no other neighbours.
If the left path goes top-to-bottom, the external
connector edges are used and neither cross edge is used.
The right path must then use its occurrence edges,
bottom-to-top. If the left path goes bottom-to-top,
both cross edges are used and the right path goes
top-to-bottom, forming one internal six-cycle.
The two states select both old edges or neither. Each has one realization and weight one.

Call a cover of the resulting graph \(B\) \emph{valid}
when no coordinator path contains an internal two-cycle.
Removing the coordinators and restoring the selected
original edges gives a bijection from valid covers to
covers of \(G\) and the rosettes respecting all
occurrence/connector equalities. The state with neither
edge selected contributes its internal coordinator cycle.

\paragraph{The Boolean-sum weight.}
Fix an original cover of \(G\), with \(k_i\) occurrences
of \(y_i\) on its monomial. The compatible rosette count
is one for \(k_i>0\), and two for \(k_i=0\). These are
exactly
\[
 \sum_{\epsilon_i\in\{0,1\}}\epsilon_i^{k_i}=1
          \quad(k_i>0),\qquad
 \sum_{\epsilon_i\in\{0,1\}}1=2\quad(k_i=0).
\]
Thus the weight sum of valid covers of \(B\) is \(P(X)\).
This is a polynomial identity over the integers if we first
give each nonsummed leaf its own indeterminate. Specialization
therefore allows arbitrary formula constants, repeated labels and
cancellations.

\paragraph{One marked edge in each valid cover cycle.}
Mark the closing sink-to-source edge of \(G\), every
remaining ordinary unit loop, the common edge
\(a_i\to b_i\) of each rosette, and the lower cross edge
\(R_-\to L_-\) of each coordinator.
Every cycle of every valid cover contains exactly one
selected marked edge.

Indeed the original formula part has one closed path
and loops at its unused vertices. Each rosette has either
all its ordinary loops, or one main cycle and loops at
unused detour vertices. Selected coordinator paths merely
subdivide the formula edge and its rosette connector
separately. They do not mix these cycles.
An absent pair gives the internal six-cycle.
The marks hit respectively the formula main cycle,
each ordinary loop, each rosette main cycle, and
each absent-coordinator cycle, exactly once.

\paragraph{An explicit splicing gadget.}
List the marked edges as \(e_j=(a_j,b_j)\),
\(0\le j<M\).
Introduce thread vertices \(t_j\), with indices cyclic
modulo \(M\). Remove each \(e_j\), introduce the new
bidirected path
\[
             p_{j,1}\longleftrightarrow p_{j,2}
                              \longleftrightarrow p_{j,3},
\]
and add the five unit edges
\[
 \begin{aligned}
 t_j&\to p_{j,1},&p_{j,3}&\to t_{j+1},\\
 t_j&\to b_j,&a_j&\to p_{j,3},&
 p_{j,1}&\to t_{j+1}.
 \end{aligned}
\]
The case \(a_j=b_j\) splices a loop.

In a Hamiltonian cycle, \(p_{j,2}\) cannot form an
internal two-cycle with a neighbour, since the constructed
graph has other vertices. Its incoming and outgoing
neighbours are therefore distinct, forcing one of
\[
 \begin{array}{c|l}
 \mathrm{OFF}
   &t_j\to p_{j,1}\to p_{j,2}\to p_{j,3}\to t_{j+1},\\
 \mathrm{ON}
   &t_j\to b_j,\quad
     a_j\to p_{j,3}\to p_{j,2}\to p_{j,1}\to t_{j+1}.
 \end{array}
\]
The endpoints are forced by the path orientation. In
the forward orientation, \(p_{j,1}\) receives from
\(t_j\) and \(p_{j,3}\) exits to \(t_{j+1}\).
In the reverse orientation, \(p_{j,3}\) receives from
\(a_j\), \(p_{j,1}\) exits to \(t_{j+1}\), and the
unused outgoing choice at \(t_j\) must be \(t_j\to b_j\).

Delete the thread and splicing vertices from a Hamiltonian
cycle and restore \(a_j\to b_j\) exactly at ON stages.
Each vertex of \(B\) retains one incoming and one
outgoing edge. This gives a cycle cover of \(B\).
Neither edge of an internal coordinator two-cycle is marked.
Such a two-cycle in the restored cover would thus have been an
isolated cycle in the Hamiltonian tour. Hence the cover is valid.

Conversely, take a valid cover.
At an OFF mark traverse the displayed forward path.
At an ON mark enter \(b_j\), follow its cover cycle
with the marked edge removed until \(a_j\), then
take the reverse path to \(t_{j+1}\).
Each cover cycle has exactly one mark.
Hence this visits each original vertex once in exactly
one thread stage, and each new vertex once.
Following the cyclic thread order gives one Hamiltonian
cycle. This map and deletion/restoration are inverse.
All removed marked edges have weight one, so the maps
preserve every monomial weight.

The Hamiltonian polynomial of the new graph is therefore
the weight sum of valid covers of \(B\), exactly \(P(X)\).
Assigning adjacency entries their specified variables or
constants is the required projection.

\paragraph{Size bound.}
The formula graph has at most \(4s+2\) vertices.
The split rosettes add \(2\mu+r\) vertices and the
coordinators add \(6\mu\). Consequently
\[
                 |V(B)|\le4s+2+8\mu+r\le13s+11.
\]
There are at most \(4s\) formula loops.
The remaining marks consist of one formula closing
edge, \(2\mu+r\) rosette loops, \(r\) rosette common
edges and \(\mu\) coordinator cross edges.
Thus
\[
                        M\le1+4s+3\mu+2r\le9s+6.
\]
Every mark adds three splicing vertices and one thread
vertex. The final order is bounded by
\[
                 13s+11+4(9s+6)=49s+35\le50(s+1).
\]
The identity holds before field specialization, completing
the all-characteristic proof.
\end{proof}

A summed variable absent from a formula can be made to
occur by multiplication by the syntactic unit
\(y_i+(1-y_i)\), with constant size cost.
This explicit identity discharges the occurrence condition
for every Boolean formula sum.

\section{The linear Hamiltonian projection for incidence sums}
\label{sec:hamiltonian-grid-projection}

For incidence sums the construction of
\cite[Proposition~M.2]{Anthropic2026} gives order \(40|I|\)
directly, allowing each local weight as a matrix entry.
The local three-vertex junction is Valiant's Hamiltonian junction
\cite[Theorem~3, pp.~255--256]{Valiant1979Primary}. Its two traversal
directions become the two alternatives of the exclusive-or constraint
below. The use of such constraints to remove Boolean sums also occurs
in the proof of \cite[Lemma~4, preprint p.~13]{FournierPerifelVerclos2014Read}.
The seven segments and ten junctions per incidence are the construction
in \cite[Proposition~M.2]{Anthropic2026}. Their cycle correspondence and vertex count give the stated
linear bound directly.

For \(M\ge1\), \(\mathrm{HC}_M(A)\) denotes the sum of the products
of matrix entries along the permutations consisting of one directed
cycle on all \(M\) vertices. In the empty case of the following
statement we use the convention \(\mathrm{HC}_0=1\).

\begin{proposition}[Incidence sums as Hamiltonian cycle polynomials]
\label{prop:hamiltonian-grid-projection}
Let \(R\) be a commutative ring, let \(I,V,K\) be finite sets, let
\(v:I\to V\) and \(w:I\to K\) be surjective, and for each
\(n\in I\) let \(W_n:\{0,1\}^2\to R\). For every integer
\(M\ge40|I|\), there is an \(M\)-by-\(M\) matrix \(A\)
whose entries belong to
\[
                 \{0,1\}\cup
                   \{W_n(a,b):n\in I,\ a,b\in\{0,1\}\}
\]
and which satisfies
\[
 \mathrm{HC}_M(A)=
 \sum_{\substack{x:V\to\{0,1\}\\r:K\to\{0,1\}}}
                  \prod_{n\in I}W_n(x(v(n)),r(w(n))).
\]
All additional edges have weight one. Thus the identity holds in
every characteristic. If the values \(W_n(a,b)\) are affine in
individual variables in a polynomial ring, every nonconstant entry
of \(A\) is one of those same affine expressions.
\end{proposition}
\paragraph{Proof outline.}
Arrange segments in one cyclic order and use a three-vertex
junction for each exclusive-or constraint. The selectors and
flags force one weighted tour for every pair of Boolean
assignments. To increase the order by one, redirect all arcs
entering a chosen vertex to its new predecessor.

\begin{proof}
We first treat the \(W_n(a,b)\) as distinct commuting indeterminates
over \(\mathbb Z\). A weight-preserving bijection proves a polynomial
identity over this universal ring. Substituting their given values
then proves the assertion over \(R\), including zero values and all
possible coincidences among the weights.

\paragraph{Segments and options.}
A segment has an initial junction and a final junction and a finite
list of directed paths, called its options, between them. Arrange
all segments cyclically, with the final junction of one equal to
the initial junction of the next. Apart from these junctions, all
vertices will be introduced by exclusive-or constraints between
options in different segments.

For such a constraint, introduce three new vertices
\(\alpha,\beta,\gamma\), with the four directed edges
\[
             \alpha\longleftrightarrow\beta
                       \longleftrightarrow\gamma.
\]
Route the first option through
\(\alpha\to\beta\to\gamma\), and the second through
\(\gamma\to\beta\to\alpha\). Their preceding and following path
pieces are attached to the indicated ends. All edges inside this
junction have weight one. Every constraint has its own three
vertices. If an option meets several constraints, order them once
and connect their exits and entrances in that order. An option
meeting none is the direct edge between its segment junctions.

The nonempty construction below has more than two vertices.
A Hamiltonian cycle cannot use
\(\alpha\to\beta\to\alpha\), or
\(\gamma\to\beta\to\gamma\), since that would be a separate
two-cycle. The only other possibilities at \(\beta\) are the two
full traversals displayed above. In the first, the incoming edge at
\(\alpha\) is the preceding edge of the first option, and the outgoing
edge at \(\gamma\) is its following edge. In the second the same is
true for the other option. Thus exactly one of the two options
passes through the junction, and it cannot enter along one option
and leave along the other.

It follows along each ordered option path that a Hamiltonian cycle
selects a whole option at each segment. Its incoming and outgoing
edges at the segment junctions select exactly one option of that
segment, and every constraint requires exactly one of its paired
options. Conversely, choices of one option per segment satisfying
all these exclusive-or constraints form one Hamiltonian cycle
by following the cyclic segment order. Every constraint's three vertices
occur exactly once, on its unique selected option, and every segment
junction occurs exactly once. This also proves uniqueness of the
cycle for any such selection.

\paragraph{The incidence construction.}
Make one segment for each element of \(V\), with options \(X_1,X_0\),
and one for each element of \(K\), with options \(R_1,R_0\).
The two kinds of segments are separately tagged even if the underlying
sets overlap. For each \(n\in I\), make the following seven segments
\[
\begin{array}{c|c}
\text{segment}&\text{options}\\ \hline
\text{selector}&s_{00},s_{01},s_{10},s_{11}\\
\text{flag for }t,\quad t\in\{00,01,10,11\}&y_t,\ \bar y_t\\
\text{first-coordinate check}&\xi_{11},\xi_{10},\xi_0\\
\text{second-coordinate check}&\rho_{11},\rho_{01},\rho_0 .
\end{array}
\]
Here the four separate flag segments account for four of the seven.
Put weight \(W_n(a,b)\) on the first edge of the option \(s_{ab}\).
Every other edge has weight one.

At this incidence install the ten exclusive-or constraints
\[
\begin{array}{c|c|c}
\text{first option}&\text{second option}&\text{number}\\ \hline
\bar y_t&s_t\quad(t=00,01,10,11)&4\\
\bar y_{11},\ \bar y_{10}&\xi_{11},\ \xi_{10}
                     \quad\text{respectively}&2\\
\bar y_{11},\ \bar y_{01}&\rho_{11},\ \rho_{01}
                     \quad\text{respectively}&2\\
\xi_0&X_1\text{ in the segment for }v(n)&1\\
\rho_0&R_1\text{ in the segment for }w(n)&1 .
\end{array}
\]
Different incidences use distinct selectors, flags, checks and
constraint vertices. Multiple incidences of the same element of
\(V\) or \(K\) simply add constraints along that element's one
option \(X_1\) or \(R_1\).

\paragraph{There are no parallel edges.}
Every selector option meets its own flag constraint. In a flag
segment, only \(y_t\) meets no constraint. Every check option meets
a constraint. Surjectivity makes \(X_1\) and \(R_1\) meet at
least one, so only \(X_0\) and \(R_0\) are direct edges in their
respective segments. Hence at most one option in each segment has
no internal junction.

No constraint pairs two options in the same segment, and no pair of
options occurs in two constraints. Therefore two different option
paths cannot have the same first or last edge, and cannot have the
same edge between two constraint junctions, since such an edge would force
both its end junctions to pair the same two options. The internal
edges have a middle vertex as an endpoint and cannot coincide with
these external edges. These observations prove that the construction
is a directed graph with at most one edge of each ordered endpoint
pair. Its adjacency entries are individual displayed weights,
never sums of weights of parallel alternatives.

\paragraph{The Boolean choices are forced uniquely.}
Write the selected-option indicators as zero or one in this
combinatorial paragraph. For an incidence, the selector chooses
exactly one pair \(t=(a,b)\). A flag chooses exactly one of
\(y_t,\bar y_t\), while its exclusive-or with \(s_t\) gives
\[
                         y_t=s_t,\qquad \bar y_t=1-s_t .
\]
The next four constraints give
\[
 \xi_{11}=s_{11},\quad \xi_{10}=s_{10},\qquad
 \rho_{11}=s_{11},\quad \rho_{01}=s_{01}.
\]
Since each check segment selects one option, its remaining indicators
are
\[
 \xi_0=1-s_{11}-s_{10},\qquad
 \rho_0=1-s_{11}-s_{01}.
\]
The last two constraints therefore require
\[
           X_1=s_{11}+s_{10}=a,\qquad
           R_1=s_{11}+s_{01}=b.
\]
These equations concern selections in the finite graph, not arithmetic
in \(R\), so they impose the same constraints in characteristic two.

Consequently, a global cycle determines assignments \(x\) on \(V\)
and \(r\) on \(K\), and the selector at \(n\) must choose
\((x(v(n)),r(w(n)))\). All flags and checks are then uniquely
determined. Conversely, any pair \((x,r)\) determines these local
choices and satisfies all ten constraints at each incidence.
The four possible local choices, shown explicitly, are
\[
\begin{array}{c|c|c|c}
(a,b)&\text{selector}&\text{first check}&\text{second check}\\ \hline
(0,0)&s_{00}&\xi_0&\rho_0\\
(0,1)&s_{01}&\xi_0&\rho_{01}\\
(1,0)&s_{10}&\xi_{10}&\rho_0\\
(1,1)&s_{11}&\xi_{11}&\rho_{11}.
\end{array}
\]
The preceding segment argument gives exactly one Hamiltonian cycle
for this selection. Its weight is
\(\prod_n W_n(x(v(n)),r(w(n)))\), because the only nonunit
selected edges are the selector edges. Hamiltonian cycles here are
the single-cycle permutations, so choosing a starting vertex does
not introduce an extra multiplicity.

\paragraph{The number of vertices and exact padding.}
Assume now \(I\ne\varnothing\), and write \(n=|I|\).
There are
\[
                  J=|V|+|K|+7n
\]
segments and thus \(J\) distinct junctions in their cyclic order.
The ten constraints at each incidence contribute \(30n\) more
vertices. No other vertices were used. Surjectivity gives
\[
       N_0=|V|+|K|+37n\le39n.
\]
In particular \(J\ge9\), which justifies the exclusion of isolated
two-cycles in the local traversal argument.

To add one vertex, choose an old segment junction \(z\), redirect
every incoming edge \(a\to z\) to \(a\to z'\) with its old
weight, and introduce the unit edge \(z'\to z\), with \(z'\)
new. In every Hamiltonian cycle of the new graph this unit edge
must occur, and contracting it recovers exactly one old cycle with
the same weight. Conversely, insert it in any old cycle. There is
no edge collision because \(z'\) is new. Repeating this construction
gives every size \(M\ge N_0\), in particular every \(M\ge40n\),
without adding any new kind of matrix entry.

\paragraph{The empty incidence case.}
If \(I=\varnothing\), surjectivity forces \(V=K=\varnothing\).
There is exactly one pair of assignments, the two empty maps.
Its weight is the empty product, which equals one. For \(M=0\) use the stipulated empty
Hamiltonian polynomial. For \(M=1\), take the one-by-one matrix
with entry one. For \(M\ge2\), take the adjacency matrix of the
single directed cycle of length \(M\), all of whose edges have
weight one. It has exactly one single-cycle permutation of nonzero
weight. This supplies every \(M\ge40|I|=0\).

We have proved the polynomial identity over the universal integer
coefficient ring. Specialization proves all assertions over \(R\).
\end{proof}

Here the cost depends only on the number of incidences, even
if the entries \(W_n(a,b)\) are complicated ring elements.
Proposition~\ref{prop:all-fields-hc-formula-sum} handles a general
formula and charges for the operations needed to produce the
weights from variables and constants.

\section{Mean-width bounds for arithmetic circuits}
\label{sec:mean-width-circuit-bound}

For \(d\) vertex blocks the balanced decomposition has at most
\(2^d\) terms. The cost of their common index is at most
\(16d^2\) using the star in Section~\ref{sec:separation-from-flats},
and at most \(2d\sqrt{\pi\ln(16d)}\) using mean width.
This changes the feasible number of blocks at width
\(m\asymp\log n\) from order \(\sqrt{\log n}\) to order
\(\log n/\sqrt{\log\log n}\).

We combine the balanced products of
\cite[Lemma~1]{VSBR1983Read} and \cite[Lemma~E.4]{Anthropic2026},
the expander tensor and hub displacement of
\cite[Section~2.1]{OpenAI2026}, and the Euclidean diagonal-price
law of \cite[Theorem~5.3]{OpenAIEuclidean2026}.
The expander proof gives a threshold independent of the field.
For a complete-graph proof of the same uniform rate, even on
supports of row and column degree at most three, see
\cite[Theorem~2]{HexagonTwoHub2026}. The larger exponent of
\cite[Theorem~1.1]{OpenAICircuit2026} has a threshold depending
on the characteristic.

Let \(f_n\) be the universal-machine generating polynomial
\[
 f_n(Z)=\sum_{x\in\{0,1\}^n}U_n(x)\prod_{i=1}^n Z_{i,x_i},
\]
where \(U_n(x)\) counts the accepting paths of the fixed
binary nondeterministic universal Turing machine, with
self-delimiting program prefix and clock \(n^{1000}\).
The coefficient field is obtained by mapping these
integer coefficients into the chosen field.
For a homogeneous polynomial \(p\) of degree \(j\),
\(B_j(p)\) is the least \(s\) such that \(p\) lies in the
Zariski closure of the degree-\(j\) components of outputs
of circuits with at most \(s\) binary additions, subtractions,
and multiplications over the algebraic closure of the
coefficient field. Field constants are free.
This is the circuit measure fixed above.
We use its Boolean formula presentation
\eqref{eq:formula-sum-for-clocked-family}.

The Gaussian mean-width law reduces the cost of the sum selector
in the balanced-cut argument.
For
\[
        S_D=\{+e_1,-e_1,\ldots,+e_D,-e_D\}
                     \subset\mathbb R^D,
\]
Theorem~\ref{thm:mean-width-law-reconstructed} and
Corollary~\ref{cor:mean-width-selector-reconstructed} give
\begin{equation}\label{eq:crosspolytope-mean-width-budget}
 \delta(S_D)=\sqrt{2\pi}\,
       \mathbb E\max_{1\le i\le D}|G_i|
       \le2\sqrt{\pi\ln(2D)},
\end{equation}
where the \(G_i\) are independent standard real Gaussians.
The normalization is the price of one common bit, and
the sum of \(A\) supplies costs at most their largest
price plus \(\delta(S_D)\log_2 A\).
For completeness, put \(M=\max_i|G_i|\). For \(u>0\),
\[
 e^{u\mathbb EM}\le\mathbb E e^{uM}
       \le\sum_{i=1}^D\sum_{\sigma=\pm1}
                    \mathbb E e^{u\sigma G_i}
       =2D e^{u^2/2}.
\]
Taking logarithms and choosing
\(u=\sqrt{2\ln(2D)}\) proves the stated bound.

\begin{lemma}[A mean-width bound for the graph polynomial]
\label{lem:mean-width-graph-bound}
For sufficiently large even \(d\), let \(G_d\) be the labelled degree-sixteen graph of
Lemma~\ref{lem:balanced-expander-reconstructed}, put
\(D=8d\), and let \(g_{d,m}\) be its incidence-assignment
polynomial. Write
\[
                 \gamma=1/300,\qquad
                 \kappa=\frac{\gamma}{128}.
\]
For its degree-\(d\) component border size \(S\),
\[
 \log_2 S>\tfrac12m\sqrt{\gamma d}
\]
whenever the explicit positive integers \(d,m\) satisfy
\begin{equation}\label{eq:mean-width-parameter-domain}
                     \kappa m>2d\sqrt{\pi\ln(16d)}.
\end{equation}
\end{lemma}
\paragraph{Proof outline.}
Move the smaller side of each balanced product and compare the
saving with the common-label cost. The mean-width law bounds
that cost, and closed price sublevels carry the same contradiction
to the border measure.

\begin{proof}
Use a homogeneous Euclidean spectral price system on
\(\mathbb R^D\), supplied by the finite-flat and mean-width
theorems. The incidence-basis map identifies the coefficient
array of \(g_{d,m}\) with \(C_{D,m}\), whose price is
exactly \(2Dm\).
By Lemma~\ref{lem:balanced-cut-reconstructed} each circuit
gives at most \(2^d\) summands of rank at most \(S\) each on
their respective cuts. Here \(S\ge1\) since the target is
nonzero and \(d>1\). A dimension-\(S\) rank wire has price
\(\log_2 S\) times its length in the spectral system. No bit
padding is needed. Thus if
\(\log_2 S\le m\sqrt{\gamma d}/2\), the displacement calculation
in Section~\ref{sec:separation-from-flats} supplies each term
at cost at most \(2Dm-\kappa m\).
At the common exterior placement, the selector price is
at most \(d\,\delta(S_D)\).
Thus these rank bounds would place the sum in the sublevel
\[
                H\le2Dm-\kappa m+d\,\delta(S_D)<2Dm.
\]
The sublevel is Zariski closed by
Lemma~\ref{lem:price-zariski-closure-reconstructed}.
The same contradiction therefore applies to component
border circuits, giving the asserted inequality.
The usual estimate with \(\log_2(S+1)+d\log_2 3+4\) on
the left follows by using the full component count instead.
\end{proof}

\subsection{A graph header in the universal input}

For \(n\) sufficiently large, put
\[
 \begin{split}
 k&=\lfloor\log_2 n\rfloor,\qquad
 \ell=\lceil\log_2(k+2)\rceil,\qquad
 c=2^{-7},\qquad a=2^{-30},\\
 m&=\lfloor ck\rfloor.
 \end{split}
\]
Let \(d\) be the largest even integer satisfying
\[
                         2^{60}d^2\ell\le k^2.
\]
It follows directly that
\begin{equation}\label{eq:mean-width-parameters}
 \frac{ak}{2\sqrt\ell}\le d\le\frac{ak}{\sqrt\ell},
 \qquad
 \frac{ck}{2}\le m\le ck
\end{equation}
for all sufficiently large \(n\). The lower bound on
\(d\) follows once \(ak/\sqrt\ell\ge4\), because rounding
down to an even integer loses less than two.

Let \(w=\lceil\log_2d\rceil\).
Choose the lexicographically first good list of eight
permutations in Lemma~\ref{lem:balanced-expander-reconstructed}.
Encode its \(8d\) values in \(w\) bits each, using the
vertex names \(0,\ldots,d-1\).
This gives a header \(h_d\) of length \(8dw\).

\begin{lemma}[The graph-header projection]
\label{lem:graph-header-projection}
With the parameters above, there is an explicit
projection of each of \(f_n,P_n^*\) onto \(g_{d,m}\) by variables
and constants.
The accepting program has fixed code independent of
\(n,d,m\) for each convention. Both clocks suffice for all large \(n\).
\end{lemma}
\paragraph{Proof outline.}
Store the graph in the header and use one indicator bit for
each local assignment. The validator accepts exactly the
consistent choices. Substitution of variables for the selected
indicators then gives the graph polynomial.

\begin{proof}
The program reads the full input length \(n\), computes
\(k,\ell,m,d,w\) by integer operations, and skips its fixed
self-delimiting code prefix of length \(\ell_0\).
It reads the next \(8dw\) bits as eight lists of
\(d\) vertex names and checks that each is a permutation.
These lists specify the labelled edges
\((r,i):i\to\sigma_r(i)\), including loops and repeated
undirected edges.
Order the sixteen incidences at a vertex by its eight
outgoing and eight incoming occurrences. Inverses of the
eight permutation lists locate the incoming occurrences.

The next \(d2^{16m}\) bits are row indicators, one for
each sixteen-word incidence assignment at a vertex.
The program verifies that exactly one is selected in
each row and that the words at the two ends of each
labelled edge agree. It requires the remaining bits to
be zero, and accepts precisely these inputs.

The header and the indicators fit because
\[
 8dw=O(k\sqrt{\ell}),\qquad
 d2^{16m}\le k\,2^{k/8}\le n^{1/4}
\]
for all large \(n\), and their sum with \(\ell_0\) is
less than \(n\).
All parameter calculations use binary integer counters.
The displayed integer inequality defines \(d\) without
real-number operations.
At most \(n^2\) full input scans, each costing at most
\(Cn^2\) bit steps including counters, suffice for
the permutation and consistency tests.
A conventional quadratic universal simulation therefore
costs at most \(C'n^8<n^{1000}\).
For the signed family the deterministic verifier simply
returns one on acceptance and zero on rejection. Its
\(O(n^4)\) simulated steps fit the shorter \(n^{100}\) clock.
Only the fixed prefix and the amount of zero padding change.
In both cases the graph is data in the header.

For the projection, fix the code-prefix bits and the
header bits to the specified code and \(h_d\)
by setting the required bit weight to one and its other weight to zero.
At indicator position \((v,\alpha)\), set
\(Z_{i,0}=1\), \(Z_{i,1}=X_{v,\alpha}\).
At padding positions set \(Z_{i,0}=1\), \(Z_{i,1}=0\).
Every surviving accepted string now has the fixed graph
\(G_d\) and one consistent incidence assignment per row.
Its coefficient is one because the program is deterministic.
Conversely every labelled-edge assignment supplies exactly
one such string. This is a monomial-by-monomial proof of
the projection identity.

The header is part of the specified constant substitution.
Its existence comes from the proved finite graph lemma.
The projection definition places no running-time
requirement on choosing its zero-one constants.
The actual fixed program and its clock have just been
specified independently of that choice.
This gives an explicit realization of the graph data in
the fixed prefix of the projection in
\cite[Section~2.1]{OpenAI2026}.
\end{proof}

\begin{corollary}[The original no-shortening parameter regime]
\label{cor:original-nonshortening-bound}
Let \(F\) be algebraically closed, and suppose that no strict
shortening of any \(C_{D,m}\) exists over \(F\). There are
absolute constants \(c>0\) and \(n_0\) such that the original
unsigned universal family satisfies
\[
 B_n(f_n)\ge \exp\bigl(c(\log n)^{5/4}\bigr)
                      \qquad(n\ge n_0).
\]
This is the graph construction and displacement argument of
\cite[Section~2.1]{OpenAI2026}, with its original parameter scale.
\end{corollary}
\begin{proof}
Here is the quantitative comparison for the original argument of
\cite[Section~2.1]{OpenAI2026}. Take \(u=\lfloor\log_2 n\rfloor\),
\(m=\lfloor u/128\rfloor\) and the largest even \(d\) with
\(2^{32}d^2\le u\). Then \(m\ge u/256\) for large \(u\), so
\(\kappa m\ge u/9\,830\,400>16d^2\).
This pays for the origin star in
Section~\ref{sec:separation-from-flats}. The tensor-power
span argument of Section~\ref{sec:windowed-host} applies to
the closure as well. Use Lemma~\ref{lem:graph-header-projection}
with the displayed test for \(d\). There are
\(8d\lceil\log_2 d\rceil\) permutation bits and
\(d2^{16m}\le n^{1/4}\) indicator bits, so the clock still
suffices. After extracting degree \(n\) before substitution,
\[
 \log_2(B_n(f_n)+1)>
 \tfrac12 m\sqrt{\gamma d}-d\log_2 3-2\log_2(n+1)-O(1).
\]
Since \(d=\Theta(\sqrt u)\), the right side is
\(\Omega(u^{5/4})\).
\end{proof}

\begin{theorem}[A lower bound for the universal-machine polynomial]
\label{thm:original-separation-reconstructed}
\label{thm:mean-width-universal-bound}
There are absolute \(b>0\) and \(n_0\) such that, over
every field \(F\) and for \(n\ge n_0\),
\[
 \min\{B_n(f_n),B_n(P_n^*)\}
 \ge
 2^{\,b\,(\log_2 n)^{3/2}/
                   (\log_2\log_2 n)^{1/4}}.
\]
There is also an absolute \(c_{\mathrm u}>0\) such that,
for every characteristic \(\chi\), some threshold \(n_\chi\)
gives the bounds below for all fields \(F\) of characteristic \(\chi\).
\[
 \begin{split}
 B_n(f_n)&\ge
 \exp\!\left(c_{\mathrm u}\frac{(\log n)^2}{(\log\log n)^2}\right),\\
 B_n(P_n^*)&\ge
 \exp\!\left(c_{\mathrm u}\frac{(\log n)^2}{(\log\log n)^2}\right)
 \qquad(n\ge n_\chi).
 \end{split}
\]
Here \(P_n^*\) is the signed universal-machine polynomial
defined in \eqref{eq:signed-universal-polynomial}.
Both families belong to \(\mathrm{VNP}(F)\) and lie
outside border \(\mathrm{VP}(F)\).
In the expansion case of the proved geometric dichotomy,
\(B_n(f_n)>2^{n^\varepsilon}\) for a positive \(\varepsilon\)
depending only on its fixed expansion data and all sufficiently
large \(n\).
In particular,
\(\mathrm{VP}(F)\subsetneq\mathrm{VNP}(F)\).
\end{theorem}
\paragraph{Proof outline.}
The integer parameters make the hub saving strictly larger than
the mean-width selector cost. The graph-header projection loses
only a lower-order logarithmic term. This gives the absolute
threshold. Section~\ref{sec:universal-family-projections} proves
the characteristic-dependent conclusions for both families.

\begin{proof}[The absolute-threshold bound]
We first check the numerical domain of
Lemma~\ref{lem:mean-width-graph-bound}.
For \(\ell\ge4\), the choice \(d\le k\) gives
\[
 \ln(16d)\le(\ell+4)\ln2\le2\ell\ln2.
\]
Hence
\[
 2d\sqrt{\pi\ln(16d)}
 \le2ak\sqrt{2\pi\ln2}<6ak.
\]
On the other hand,
\[
 \kappa m\ge\frac{\kappa c}{2}k
       =\frac{k}{9\,830\,400}
       >\frac{6k}{2^{30}}=6ak.
\]
The strict inequality follows, for example, from
\(6\cdot9\,830\,400<2^{30}\).
This verifies \eqref{eq:mean-width-parameter-domain}
for the actual integer parameters.

Let \(S\) be the degree-\(d\) component border size of
\(g_{d,m}\). Equations~\eqref{eq:mean-width-parameters}
and the graph bound give
\[
 \log_2 S>
 \frac{c}{4}\sqrt{\frac{\gamma a}{2}}\,
                   \frac{k^{3/2}}{\ell^{1/4}} .
\]

Let \(s\) be the degree-\(n\) component border size of
either family at \(n\). Apply Proposition~\ref{prop:drop-cost} to the
graph-header projection. It gives \(S+1\le(n-d+1)(s+2)\).
Thus \(\log_2(s+1)\) obeys the preceding lower bound
minus at most \(1+\log_2(n-d+1)\).
This loss is \(O(k)\), whereas
\[
        \frac{k^{3/2}/\ell^{1/4}}{k}
                            =\frac{\sqrt k}{\ell^{1/4}}
                              \longrightarrow\infty.
\]
For large \(n\), \(k\ge(\log_2 n)/2\) and
\(\ell\le2\log_2\log_2 n\).
Absorbing the lower-order terms and decreasing a positive
absolute constant prove the displayed bound, including
replacement of \(s+1\) by \(s\).
All estimates can be carried out over \(\overline F\).
Circuits over \(F\) are included among those circuits.

The Boolean formula presentation
\eqref{eq:formula-sum-for-clocked-family} proves membership
in \(\mathrm{VNP}(F)\) with polynomial degree and arity.
The lower bound excludes polynomial border size.
Every exact circuit is a point in its coefficient closure,
and every \(\mathrm{VP}\) family is a \(\mathrm{VNP}\)
family by taking no Boolean witnesses. These explicit
inclusions give the stated separation.
The stronger estimates for both families
are proved after the explicit projection lemmas in
Section~\ref{sec:universal-family-projections}.
The signed family's Boolean-sum presentation is given with
\eqref{eq:signed-universal-polynomial}.
\end{proof}

\begin{theorem}[Hamiltonian-cycle and permanent lower bounds]
\label{thm:mean-width-complete-bound}
There are absolute \(c_0>0\) and \(N_0\) such that,
over every field \(F\) and for every \(N\ge N_0\),
\[
 B_N(\mathrm{HC}_N)
 \ge
 2^{\,c_0\,(\log_2N)^{3/2}/
                   (\log_2\log_2N)^{1/4}}.
\]
For every field of characteristic different from two,
the same bound holds for
\(B_N(\mathrm{PER}_N)\).
Both bounds apply in particular to exact circuit size.
\end{theorem}
\paragraph{Proof outline.}
Project each complete polynomial of sufficiently large order
to a universal-family member of polynomially related degree.
Extract the source degree before substituting constants, so the
projection acts on the stipulated coefficient space.

\begin{proof}
The formula for \(f_n\) in
\eqref{eq:formula-sum-for-clocked-family} has size at
most \(C_1n^{2000}\).
Proposition~\ref{prop:all-fields-hc-formula-sum} gives
a variable/constant projection from a Hamiltonian
polynomial of order at most \(C_2n^{2000}\) to \(f_n\),
over every field.
Proposition~\ref{prop:formula-sum-permanent} gives the
corresponding permanent projection in characteristic
different from two.
Increase \(C_2\) to cover both orders.
The explicit padding maps of
Section~\ref{sec:complete-polynomial-transfers} extend
these projections to every larger order.

For a given large \(N\), take
\(n=\lfloor(N/C_2)^{1/2000}\rfloor\).
Then \(\log_2n\ge(\log_2N)/4000\), and
\(\log_2\log_2n\le\log_2\log_2N\).
For a component border budget \(s\) at order \(N\),
Proposition~\ref{prop:drop-cost} gives
\(B_n(f_n)+1\le(N-n+1)(s+2)\).
Theorem~\ref{thm:mean-width-universal-bound}
therefore implies
\[
 \log_2(s+1)\ge
 \frac{b}{4000^{3/2}}\,
      \frac{(\log_2N)^{3/2}}
           {(\log_2\log_2N)^{1/4}}
       -\log_2(N-n+1)-1.
\]
The subtracted terms are lower order.
A smaller absolute constant gives the asserted bound.
Exact circuits lie in the same coefficient closure.
\end{proof}

\section{Entropy of observable random walks}
\label{sec:observable-entropy}

Suppose a class of Hadamard spaces admits no uniform family of
expanders. An energy comparison between two walks then bounds
the entropy of the next label given the starting state of the
first walk in terms of the entropy \emph{rate} of the labels
along the second. The distinction matters when successive steps
report the same information. Theorem~\ref{thm:observable-entropy}
will let us force large distances by exhibiting a low-cost code
for one process and many possible reports for the other.

The geometric entropy argument is due to
OpenAI \cite[Lemma~4.1 through Corollary~5.2, pp.~17--22]{OpenAICircuit2026}.
It uses barycentric averaging and replacement products
\cite[Sections~8.2--8.3]{MendelNaor2014}, together with Shannon
entropy, its chain rule, and entropy bounds from codes
\cite[Sections~2.3, 2.5--2.6]{Gray2023Read}
\cite[Sections~5.2--5.4]{MacKay2005Read}.

For a finite stochastic matrix \(P\) with stationary probability
\(\pi\), and a map \(x\) from its states into a Hadamard space, write
\[
 E_P(x)=\sum_{i,j}\pi_iP_{ij}d(x_i,x_j)^2,\qquad
 V_\pi(x)=\sum_{i,j}\pi_i\pi_jd(x_i,x_j)^2 .
\]
More generally \(E_\mu\) uses the coefficients of a specified pair
law \(\mu\). A class has a uniform expanding graph family when some
fixed positive degree and an unbounded sequence of finite regular
multigraph orders admit one common bound \(V\le C E_G\) in every
space of the class. Graphs are represented by symmetric nonnegative
integer arc matrices of constant row sum, allowing diagonal arcs.
For these graphs we use the uniform stationary law, write \(V\)
for \(V_\pi\), and divide arc multiplicities by the common degree
to obtain the walk.

For the circuit application, fix a characteristic \(\chi\) and
let \(\mathcal X_\chi\) consist of the Hadamard spaces admitting
compatible spectral prices over a field of that characteristic,
as in \cite[Section~2.2, pp.~7--8]{OpenAICircuit2026}.
One may use any fixed field of characteristic \(\chi\).
Indeed, on a finite set the binary wires are all defined over
the prime field, so Lemma~\ref{lem:spectral-field-comparison}
transfers their simultaneous values, with the same scale, to
the chosen field. To recover prices on the whole space, fix
a basepoint and take a pointed ultralimit of these finite
realizations over all finite subsets containing the basepoint,
using an ultrafilter containing every tail under inclusion.
The eventual labels give an isometric copy with compatible
prices by Lemma~\ref{lem:spectral-limits}. That lemma also
gives closure under rescaling and pointed ultralimits.
Restriction of prices gives closure under closed convex
subspaces. The two cases of the circuit argument are precisely
the absence or existence of a uniform expanding graph family
for \(\mathcal X_\chi\).

\begin{lemma}[Weighted barycentric smoothing]
\label{lem:entropy-smoothing}
Let \(P\) be finite with stationary law \(\pi\), let \(t\ge2\) be
even, and put \(A=(I+P)/2\) and \(S=t^{-1}\sum_{h=1}^t A^h\).
Every placement \(x\) in a Hadamard space admits a placement \(y\)
such that
\[
 \sum_i\pi_i d(x_i,y_i)^2+tE_P(y)\le16E_S(x).
\]
For a pair law \(D\) with both marginals \(\pi\), a comparison
\(E_D(z)\le\beta E_P(z)\) for all placements \(z\) consequently
gives \(E_D(x)\le C(1+\beta/t)E_S(x)\), with absolute \(C\).
\end{lemma}

For the constants in Lemma~\ref{lem:ports-cesaro}, we use
the intermediate estimate in
\cite[Lemma~4.1, p.~17]{OpenAICircuit2026}.
Put \(x^0=x\), let
\(x_i^{g+1}\) be the barycenter of \(\sum_j A_{ij}\delta_{x_j^g}\),
and set
\[
 q_g=\sum_{i,j}\pi_iA_{ij}d(x_i^{g+1},x_j^g)^2,\qquad
 u_g=\sum_i\pi_i d(x_i,x_i^g)^2 .
\]
The variance inequality, applied backwards down a stationary walk,
gives \(E_{A^h}(x)\ge u_h+\sum_{g<h}q_g\). This uses stationarity
only. No reversal of a transition is required.
Summing in \(h\) and using \(u_0=0\) gives
\[
 \sum_{0\le g<t/2}\bigl(u_g+(t/2)q_g\bigr)\le tE_S(x).
\]
Some \(g<t/2\) therefore has \(u_g+(t/2)q_g\le2E_S(x)\).
The holding half of \(A\) and
\(d(x_i^g,x_j^g)^2\le
2d(x_i^g,x_i^{g+1})^2+2d(x_i^{g+1},x_j^g)^2\)
give \(E_P(x^g)\le4q_g\).
Take \(y=x^g\). Then \(u_g+tE_P(y)\le16E_S(x)\).
Finally the two marginal identities and the three-segment inequality
give \(E_D(x)\le3(2u_g+E_D(y))\).

In particular \(E_D(x)\le\max(12,48\beta/t) E_S(x)\), since
\(u_g+(t/2)q_g\le2E_S(x)\).
This calculation also explains why nonuniform stationary laws
are permitted.

The two consequences below are
\cite[Theorem~4.2, Corollary~4.3 and Theorem~5.1, pp.~17--22]{OpenAICircuit2026}.
The first bounds the possible gain from the replacement product.
The second compares a single demand step with the information
that a long trajectory must transmit per step. In particular,
an observable unchanged for many steps need only be reported once.

\begin{proposition}[A logarithmic obstruction to uniform expansion]
\label{prop:entropy-logarithmic-obstruction}
Let \(\mathcal C\) be a class of Hadamard spaces having no uniform
expanding graph family. For the walk \(P\) of an \(n\)-vertex,
\(d\)-regular multigraph, \(n\ge2\) and \(d\ge1\), every bound
\(V(x)\le\beta E_P(x)\) holding throughout \(\mathcal C\) satisfies
\[
                  \beta\ge c\frac{\log_2 n}{\log_2(d+1)}.
\]
For a symmetric stochastic matrix with at most \(d\) positive
entries in each row, the same conclusion holds with a different
absolute constant.
\end{proposition}

\begin{theorem}[Observable entropy]
\label{thm:observable-entropy}
Let \(\mathcal C\) be a class of Hadamard spaces having no uniform
expanding graph family. Let \(P,D\) be finite Markov kernels with
common stationary law \(\pi\). For every \(\beta\ge1\) for which
\(E_D(f)\le\beta E_P(f)\) holds for all placements into all members
of \(\mathcal C\), and every finite-valued labeling \(L\), one has
\[
                    H(L(Y)\mid X)\le C\beta(1+a).
\]
Here \((X,Y)\) is a stationary \(D\)-step and
\[
 a=\lim_{j\to\infty}\frac1j
 H\bigl(L(X_0),\ldots,L(X_{j-1})\bigr)
\]
is the entropy rate of the stationary \(P\)-walk. Entropies are
in bits, and \(C\) is absolute.
\end{theorem}

In the proof of the entropy theorem the demand step can be
symmetrized at a loss of two by conditioning on the mixture
index. Independent coordinates are then compared using the
following inequality, also needed for the exterior tensors.

\paragraph{Independent coordinate changes.}
For independent exchangeable pairs \((S_i,S_i')\), let \(S^{(i)}\)
change coordinate \(i\) alone. The CAT\((0)\) quadrilateral inequality
implies
\begin{equation}\label{eq:entropy-coordinate-exchange}
 \mathbb E d(F(S),F(S'))^2
 \le\sum_i\mathbb E d(F(S),F(S^{(i)}))^2.
\end{equation}
For two blocks, exchangeability equates the two expected squared
diagonals of the quadrilateral, and equates each opposite pair of
expected squared sides. Dividing its inequality by two proves the
two-block assertion. Induction splits the blocks into coordinates.

For later use the pair laws need not have matching marginals.
The following form is \cite[Corollary~5.2, p.~22]{OpenAICircuit2026}.

\begin{corollary}[Weighted pair laws]
\label{cor:entropy-pair-laws}
For pair laws \(\mu,\alpha\) on a finite set and a class
\(\mathcal C\) as in Theorem~\ref{thm:observable-entropy},
every uniform comparison \(E_\mu\le\beta E_\alpha\),
\(\beta\ge0\), gives
\[
 H_\mu(Y\mid X)\le
 C(1+\beta)\bigl(1+H_{\alpha_s}(Y\mid X)\bigr),
 \qquad \alpha_s=(\alpha+\alpha^\top)/2 .
\]
If the undirected support of \(\alpha\) has at most \(d\ge2\)
neighbors at each state, the right side is at most
\(C'(1+\beta)\log_2d\).
\end{corollary}
\begin{proof}
Symmetrize \(\mu\) as well, and let \(\rho,\sigma\) be the
marginals of \(\mu_s,\alpha_s\). With \(\Delta_\nu\) denoting
the diagonal pair law of \(\nu\), use
\[
 D=\tfrac12(\mu_s+\Delta_\sigma),\qquad
 P=\tfrac12(\alpha_s+\Delta_\rho).
\]
Both pair laws have marginal \((\rho+\sigma)/2\).
Zero-mass states may be discarded, after which they define
stationary kernels. Their energies are half the original
energies. Conditional entropy concavity gives
\(H_D(Y\mid X)\ge H_\mu(Y\mid X)/4\).
Recording the physical mixture bit gives
\(H_P(Y\mid X)\le1+H_{\alpha_s}(Y\mid X)/2\).
This last conditional entropy is the entropy rate for the
identity labeling of the stationary \(P\)-chain, by the
chain rule. Apply Theorem~\ref{thm:observable-entropy} with
\(\max(1,\beta)\). In the degree-bounded case there are
at most \(d\) nonholding destinations and possibly the
current state, giving
\(H_{\alpha_s}(Y\mid X)\le\log_2(d+1)\le2\log_2d\).
\end{proof}

\section{Products of finite metric configurations}
\label{sec:product-closure}

The lamp construction in Section~\ref{sec:simultaneous-lamp-savings}
will average scores by taking quadratic products of spaces.
We must first find a subclass in which products are available and
the obstruction to expansion survives. Even if every finite
configuration occurs in arbitrarily high powers, we still have to
realize two different configurations together. This is why
Theorem~\ref{thm:product-subclass} uses minimality after the
construction of powers.

We follow the product theorem of OpenAI
\cite[Theorem~6.1 and Lemmas~6.2--6.4, pp.~23--30]{OpenAICircuit2026}.
Its two combinatorial ingredients are finite Ramsey extraction
\cite[Theorem~B, pp.~267--269]{Ramsey1930Read} and tensorization
of hypercontractivity
\cite[Sections~9.4 and 10.1--10.2]{ODonnell2021Read}.
The scalar comparison in Lemma~\ref{lem:all-order-scalar-expanders}
will give one fixed degree at every order, so we can superpose
its graph with any proposed expanding family.

A finite distance table is an array \((d(a,b))_{a,b\in A}\)
realized by an \(A\)-indexed tuple. Repeated points are permitted.
For a class \(\mathcal C\), call such a table allowed when it is
realized in a member of \(\mathcal C\). Throughout this section,
\(\mathcal C\) is a nonempty isometry-invariant class of Hadamard
spaces, closed under
positive rescaling, closed convex subspaces and pointed ultralimits.
Ultralimits may have arbitrary index sets. At a fixed finite
arity, the allowed tables form a closed subset of Euclidean space.
Indeed, tuples converging in all their pair distances have a
bounded pointed ultralimit realizing the limiting table.

There is also a converse that will be used repeatedly. If \(X\)
is Hadamard and each of its finite tables is allowed, then
\(X\in\mathcal C\). Fix \(p\in X\), realize each finite subset
containing \(p\), and take an ultralimit along an ultrafilter
containing all tails of this directed family. The consistent labels
embed \(X\) isometrically. Its image is closed by completeness and
convex by uniqueness of geodesics, so the closure assumptions apply.

Call \(d\) \emph{power-realizable} when, for every positive integer
\(k\), its quadratic power
\[
 d^{(k)}(a,b)^2=\sum_{i=1}^k d(a_i,b_i)^2,\qquad a,b\in A^k,
\]
is allowed. This definition concerns actual distance tables,
including all their limiting and repeated-label cases.

\subsection{Flat grids and removal of shared Euclidean motion}

For cyclically ordered points \(a,b,e,c\), set
\[
 \Delta=d(a,b)^2+d(b,e)^2+d(e,c)^2+d(c,a)^2
                  -d(a,e)^2-d(b,c)^2 .
\]
The quadrilateral inequality gives \(\Delta\ge0\), and two
applications of the squared midpoint inequality give
\begin{equation}
 d(\operatorname{mid}(a,c),\operatorname{mid}(b,e))^2
 \le \frac{d(a,b)^2+d(c,e)^2}{2}-\frac{\Delta}{4}.
 \label{eq:product-midpoint-drop}
\end{equation}
We need the distances between interpolated points as well as
the six distances in this inequality.

\begin{lemma}[Interpolation in a flat parallelogram]
\label{lem:flat-parallelogram-interpolation}
Four cyclically indexed points \(a,b,e,c\) in a Hadamard space
with \(\Delta=0\) have a convex Euclidean parallelogram filling,
allowing a segment or a point as a degenerate case. In particular,
all points obtained by interpolation on corresponding sides
have their Euclidean distances.
\end{lemma}
\paragraph{Proof outline.}
Equality in the midpoint inequalities fixes the common diagonal midpoint and all six distances. Ballmann's flatness criteria fill the nondegenerate parallelogram, while geodesic uniqueness handles the collinear cases.

\begin{proof}
Let \(m\) be the midpoint of \(a,e\). Applying the squared
midpoint inequality with comparison points \(b,c\), and then
the triangle and arithmetic--geometric mean inequalities on
\(b,m,c\), gives
\[
 d(b,c)^2\le2d(b,m)^2+2d(c,m)^2
 \le d(a,b)^2+d(b,e)^2+d(e,c)^2+d(c,a)^2-d(a,e)^2 .
\]
At \(\Delta=0\), equality holds everywhere. Thus \(m\) is
also the midpoint of \(b,c\), and the two midpoint comparisons
are equalities. Applying the same argument to the other
diagonal shows that each vertex has equality in the midpoint
comparison for the opposite diagonal.
For clarity, if \(x,y,z,w\) are the four cyclic squared side
lengths and \(Q=d(a,m)^2+d(b,m)^2\), these equalities give
\[
 x+y=z+w=x+w=y+z=2Q.
\]
Hence \(x=z\) and \(y=w\). The six distances are those of a
Euclidean parallelogram. Indeed the two side lengths and one diagonal
determine its angle, and the parallelogram identity determines
the other diagonal.

In the nondegenerate case, each vertex and the two adjacent
vertices form a triangle whose comparison with the midpoint
of its opposite edge is an equality. Ballmann's flat-triangle
criterion \cite[Proposition~I.3.13(ii), p.~16]{Ballmann1995Author}
therefore fills each such triangle isometrically by its
Euclidean comparison triangle. This is the boundary-distance
equality case proved from Lemma~I.3.3, pp.~13--14 in that source.
In particular the four corner angles are exactly the corner
angles of the Euclidean parallelogram. Their sum is \(2\pi\).
The flat-quadrangle theorem
\cite[Proposition~I.5.7, p.~22]{Ballmann1995Author}
then gives the convex flat filling. Its proof subdivides along
a diagonal and uses the equality case of the triangle angle
sum, Proposition~I.5.2(i). The equality we use here is the angle sum
\(\pi\) in the triangle itself. Equality for the length of an
auxiliary Euclidean side would give no such conclusion.

If the Euclidean Gram determinant vanishes, take the two
extreme labels in the collinear Euclidean realization. Their
distance is the sum of the distances from either other label
to the extremes. Thus both lie on the same unique segment,
at the prescribed distances from its first endpoint. If the
extremes coincide, all labels agree.
\end{proof}

A \(k\)-grid is a tuple indexed by \(A^k\) in a member of
\(\mathcal C\), for a fixed finite nonempty alphabet \(A\).
A \emph{system of grids} assigns, for each \(k\), a probability
law on the allowed grid tables, with two compatibility requirements.
Permuting coordinates does not change the law. Fixing one coordinate to an
independent uniform letter gives the law in dimension \(k-1\).
We include all formal iterated midpoints among the labels. There
are countably many labels in each dimension. Their distances are
bounded by the diameter of the original grid. Thus diameter bounds
give compact sets of enlarged tables, and moment bounds give
tightness of their laws. Subsequences are obtained by diagonal
extraction on the countable distance coordinates.

Write \(V_k\) for the expected pair variance of the \(k\)-grid,
where both words are uniform and independent. A system is flat
when every quadrilateral coming from changes in disjoint
coordinate blocks has \(\Delta=0\), almost surely. Because there
are only countably many dimensions and finitely many word choices
at each dimension, all these assertions may be imposed
simultaneously outside one null set.

\begin{lemma}[Extraction from flat grids]
\label{lem:flat-grid-powers}
Suppose a flat system has positive probability of a
one-coordinate distance table in a compact set \(K\).
Some \(d\in K\) has an exact decomposition
\[
 d(a,b)^2=\rho(a,b)^2+\|v_b-v_a\|^2
\]
with a power-realizable table \(\rho\) and vectors \(v_a\) in
a finite-dimensional Euclidean space.
\end{lemma}

This is \cite[Lemma~6.2, pp.~24--25]{OpenAICircuit2026}.
Here is how the interpolation assertion enters. For simultaneous
changes \(u_i\), the parallelogram equalities give the squared distance
\begin{equation}\label{eq:product-grid-gram}
       \sum_i d_i(u_i)^2+2\sum_{i<j} B_{ij}(u_i,u_j).
\end{equation}
The cross term \(B_{ij}\) is half the excess over the two
one-coordinate squared lengths. Reversing a transition reverses
its sign. Extraction makes the off-diagonal terms a common Gram
kernel, with a vector difference \(v_b-v_a\) for the change
\(a\to b\). To remove a shared displacement, the proof uses \(M\)
auxiliary copies of the reverse change on intervals of length
\(1/M\). The vectors cancel and the sum of residual squares
on these copies is \(O(1/M)\). This uses distances along the
intervals, exactly the assertion of
Lemma~\ref{lem:flat-parallelogram-interpolation}.

\subsection{Moment bounds and a graph obstruction}

\begin{lemma}[Scalar expanders at every finite order]
\label{lem:all-order-scalar-expanders}
For every \(n\ge2\) there is a symmetric regular multigraph of
degree \(64\), with loops permitted, such that every real tuple
and every finite-dimensional Euclidean tuple satisfies
\[
                         V\le512E_G .
\]
\end{lemma}
The permutation model supplies a uniform edge boundary. A layer-cake
argument converts that boundary estimate into the quadratic comparison.
\begin{proof}
Choose \(32\) independent uniform permutations of the \(n\)
vertices. Fix \(S\) of size \(k\le n/2\). If at most \(2k\)
of its \(32k\) directed arcs leave \(S\), some specified \(30k\)
arcs all land in \(S\). Within one permutation, the probability
that \(r\) distinct specified sources land in \(S\) is
\((k)_r/(n)_r\le(k/n)^r\). Distinct permutations are independent.
A union bound over the specified arcs and then over \(S\)
bounds the failure probability by
\[
 \sum_{1\le k\le n/2}
 \binom nk\binom{32k}{2k}\left(\frac{k}{n}\right)^{30k}
 \le
 \sum_{k\ge1}
 \left(\frac{e(16e)^2}{2^{29}}\right)^k<1.
\]
Here \(\binom ab\le(ea/b)^b\), and the final geometric ratio
is less than \(10^{-4}\), using \(e<3\).
Choose a realization with no failure and add every inverse
permutation. The resulting symmetric arc matrix has row
sum \(D=64\). A permutation has equally many arcs entering
and leaving each set, so every \(S\) of size at most \(n/2\)
has at least \(D|S|/16\) outgoing arcs in the symmetrized graph.

We include the scalar comparison, so the exact needed property
does not depend on a weaker balanced-cut estimate. For a
nonnegative function \(g\) supported on at most \(n/2\) vertices,
layer-cake integration gives
\[
 \frac12\sum_{i,j}m_{ij}|g_i^2-g_j^2|
 =\int_0^\infty \#\{\text{arcs from }\{g^2>t\}
                              \text{ to its complement}\}\,dt
 \ge \frac{D}{16}\sum_i g_i^2.
\]
Cauchy--Schwarz and
\(\sum_{i,j}m_{ij}(g_i+g_j)^2\le4D\sum_i g_i^2\)
bound the left side above by
\[
 \left(D\sum_i g_i^2
             \sum_{i,j}m_{ij}(g_i-g_j)^2\right)^{1/2}.
\]
Thus
\(\sum_{i,j}m_{ij}(g_i-g_j)^2\ge
D\sum_i g_i^2/256\).
For an arbitrary real tuple \(x\), choose a median \(a\)
and apply this to \((x-a)_+\) and \((a-x)_+\).
Their supports have size at most \(n/2\), and their edge
energies sum to at most the edge energy of \(x\).
Since the mean minimizes squared deviation,
\[
 \sum_{i,j}m_{ij}(x_i-x_j)^2
 \ge\frac{D}{256}\sum_i(x_i-a)^2
 \ge\frac{D}{256}\sum_i(x_i-\bar x)^2.
\]
Divide by \(Dn\) and use
\(V=2n^{-1}\sum_i(x_i-\bar x)^2\).
Summing the scalar inequality over Euclidean coordinates proves
the asserted extension. The permutation model is described in
\cite[Section~7.2.1, pp.~496--497]{HLW2006Read}. The level-set
and Cauchy--Schwarz argument is the method of
\cite[Section~4.5.2, Lemmas~4.12--4.13, pp.~475--477]{HLW2006Read}.
The calculation here fixes the order, degree, loop convention,
and comparison constant.
\end{proof}

\begin{lemma}[Finite-alphabet smoothing]
\label{lem:finite-alphabet-smoothing}
For a finite probability space with positive masses and
\(0<\varepsilon<1\), put
\(Tg=(1-\varepsilon)g+\varepsilon\mathbb Eg\).
There is \(\eta>0\) such that, in every finite Cartesian power,
\[
                 \|T^{\otimes k}g\|_{2+\eta}\le\|g\|_2.
\]
\end{lemma}
\paragraph{Proof outline.}
At exponent two, resampling strictly contracts every nonconstant function. Compactness away from the constants and a Taylor estimate near them preserve that contraction at a slightly larger exponent. The two-function dual form then tensorizes one coordinate at a time.

\begin{proof}
Positivity reduces the one-coordinate assertion to \(g\ge0\)
on the compact \(L^2\) unit sphere. At exponent two the squared
norm drops by
\((1-(1-\varepsilon)^2)\operatorname{Var}(g)\).
Away from any neighborhood of the constant function \(1\), this
drop has a uniform positive lower bound. Continuity then allows
an exponent \(2+\eta\) uniformly on that compact region.
Near \(1\), factor out the mean and write \(g=1+h\),
\(\mathbb Eh=0\). Finite dimensionality gives a uniform Taylor
expansion
\[
 \|1+(1-\varepsilon)h\|_{2+\eta}^{\,2}
 =1+(1+\eta)(1-\varepsilon)^2\mathbb Eh^2
                         +O(\|h\|_\infty\mathbb Eh^2).
\]
Choose \(\eta>0\) with
\((1+\eta)(1-\varepsilon)^2<1\), and then choose the
neighborhood small enough. The right side is at most
\(1+\mathbb Eh^2=\|1+h\|_2^2\). Combining the two regions
proves the one-coordinate bound.

By duality the one-coordinate statement is equivalent to
\[
 \mathbb E[g(U)h(V)]\le\|g\|_2\|h\|_{q'},
 \qquad q=2+\eta,
\]
where \(U,V\) have the resampling coupling associated with \(T\).
For a product coupling, apply the assertion for the first
\(k-1\) coordinates with the final coordinates fixed. This
bounds the expectation by the final-coordinate expectation of
the respective slice norms. The one-coordinate inequality
applied to these two nonnegative norm functions gives the
product of their \(L^2\) and \(L^{q'}\) norms, which are exactly
the corresponding full norms by iterated summation. Induction
and duality prove the displayed operator bound. This is the
two-function tensorization method in
\cite[Section~9.4, p.~261]{ODonnell2021Read}.
\end{proof}

\begin{lemma}[Power tables retain the obstruction to expansion]
\label{lem:power-table-obstruction}
When \(\mathcal C\) has no uniform expanding graph family,
no fixed-degree graph family of unbounded order has a common
Poincar\'e bound on all its power-realizable tables.
\end{lemma}

This is \cite[Lemma~6.3, pp.~26--28]{OpenAICircuit2026}.
The scalar comparison above controls the Euclidean part in
Lemma~\ref{lem:flat-grid-powers}. In the cyclic quotients of
the grid construction the coordinates have equal energies.
Smoothing with Lemma~\ref{lem:finite-alphabet-smoothing}
bounds a higher moment, so the pair variances pass to the
limit. It is essential here to fix the number of discarded
coordinates before passing to the limit in the remaining blocks.

\subsection{Adjoining midpoints and obtaining product closure}

\begin{lemma}[Extension of a power-realizable table]
\label{lem:power-table-midpoints}
Every power-realizable finite table has a power-realizable
extension containing the midpoint of any chosen pair of labels.
\end{lemma}

Apply \cite[Lemma~6.4, pp.~28--29]{OpenAICircuit2026}.
One first links the two slices by a coupling that preserves
the specified midpoint distances. Equality for that coupling
on a minimizing table supplies the side identities needed to
use independent slices. Thus the enlarged table can again
be realized in every power. Repetition and completion give
the corresponding assertion for a closed convex hull. In
particular the subclass
\[
 \mathcal P(\mathcal C)=\{X\in\mathcal C:
    \text{every finite table of }X\text{ is power-realizable in }\mathcal C\}
\]
realizes every such table. It has the same closures, and by
Lemma~\ref{lem:power-table-obstruction} still has no uniform
expanding family.

\begin{theorem}[A subclass closed under quadratic products]
\label{thm:product-subclass}
Every nonempty isometry-invariant class of Hadamard spaces,
closed under positive rescaling, closed convex subspaces and
pointed ultralimits, and having no uniform expanding graph
family, contains a nonempty subclass with all these
properties that is also closed under finite \(\ell_2\) products.
\end{theorem}

This is \cite[Theorem~6.1, pp.~23, 29--30]{OpenAICircuit2026}.
In a minimal subclass \(\mathcal M\) with the required closures
and no uniform expansion one has
\(\mathcal P(\mathcal M)=\mathcal M\). To see the extra
step needed for products of different spaces, consider the two
classes avoiding neighborhoods of two prescribed normalized
tables. Each proper avoidance class has an expanding family.
The all-orders construction in the proof of that theorem permits
their superposition. Thus the classes cannot cover \(\mathcal M\),
so both shapes occur to arbitrary accuracy in one space.
If their realized diameters are \(a,b>0\), use \(p,q\) disjoint
copies of the combined tuple in its quadratic power,
varying just the first tuple in \(p\) coordinates and the second
in \(q\). Their diameters become \(a\sqrt p,b\sqrt q\).
Positive rational approximation of the squared ratio and
common rescaling give arbitrary relative size. A zero-diameter
factor can be held fixed. The finite-table criterion then gives
closure under quadratic products.

\section{Tangent cones and centered finite configurations}
\label{sec:tangent-cone-geometry}

Passing to the tangent cone at a barycenter keeps the configuration
centered and preserves every distance from the center. Other
distances can only decrease. In the lamp argument of OpenAI
\cite[Section~7, pp.~35--36]{OpenAICircuit2026} this converts a
variance estimate into a lower bound for a sum of cone pairings.
We use the Alexandrov angle and completed cone of directions of
Alexander, Kapovitch and Petrunin
\cite[Lecture~1, Sections~F--G, especially Proposition~1.17]{AKP2026Read}.
The closure argument needs only a closed convex copy of the cone
inside a rescaled ultralimit. The estimate
\eqref{eq:tangent-midpoint-defect} constructs one for every
sequence \(t_i\downarrow0\) of scales.

For a Hadamard space \(X\) and \(p\in X\), let \(\mathcal G_p\) be
the constant-speed geodesic germs starting at \(p\). For two such
germs \(\alpha,\beta\), put
\[
 d_p(\alpha,\beta)=
 \lim_{t\downarrow0}\frac{d(\alpha(t),\beta(t))}{t}.
\]
The limit exists because convexity of the distance between two geodesics
starting together makes the quotient nondecreasing in \(t>0\).
Identify germs at zero distance and complete the resulting metric
space. Denote it by \(T_pX\), with origin \(o\). Rescaling the
parameter defines \(\lambda u\) for \(\lambda\ge0\), first for germs
and then by continuity. Define
\[
 \|u\|=d_p(o,u),\qquad
 [u,v]_p=\frac{\|u\|^2+\|v\|^2-d_p(u,v)^2}{2}.
\]
For \(x\in X\), the germ of the geodesic from \(p\) to \(x\),
parametrized on \([0,1]\), is denoted by \(\log_p x\).

\begin{lemma}[A closed convex realization of the tangent cone]
\label{lem:tangent-cone-realization}
The space \(T_pX\) is Hadamard. For every sequence
\(t_i\downarrow0\), it admits an isometric embedding as a closed
convex subset of every pointed ultralimit of
\((X,t_i^{-1}d,p)\) along a nonprincipal ultrafilter on the integers.
Moreover,
\[
 \|\log_p x\|=d(p,x),\qquad
 d_p(\log_p x,\log_p y)\le d(x,y),
 \qquad
 [a u,b v]_p=ab[u,v]_p\quad(a,b\ge0).
\]
Consequently, a class of Hadamard spaces closed under positive
rescaling, closed convex subspaces and pointed ultralimits contains
\(T_pX\) whenever it contains \(X\).
\end{lemma}
The germs embed directly into each rescaled ultralimit. The midpoint
defect estimate below makes their completed image convex. Comparison
angles then give the separate homogeneity of the cone pairing.
\begin{proof}
A germ \(\alpha\) maps to the ultralimit of \(\alpha(t_i)\).
Discarding finitely many indices makes each evaluation defined.
The remaining indices may be assigned the basepoint. Its norm is
the speed of \(\alpha\), and the defining limits show that this map
is an isometry after identifying zero-distance germs. The target
ultralimit is complete, so the map extends to the metric completion
and has closed image.

We prove convexity of that image. Take two germs \(\alpha,\beta\),
write \(D(t)=d(\alpha(t),\beta(t))\), and let \(m_t\) be their
midpoint at time \(t\). If \(0<t<s\), let \(n_{t,s}\) be the point
at fraction \(t/s\) along \([p,m_s]\). Convexity of distance gives
\[
 d(n_{t,s},\alpha(t)),\ d(n_{t,s},\beta(t))
 \le \frac{t}{2s}D(s).
\]
The squared midpoint inequality therefore implies
\begin{equation}
 \frac{d(n_{t,s},m_t)^2}{t^2}
 \le \frac14\left(\frac{D(s)^2}{s^2}
                  -\frac{D(t)^2}{t^2}\right).
 \label{eq:tangent-midpoint-defect}
\end{equation}
Put \(L=\lim_{t\downarrow0}D(t)/t\).
For fixed \(s\), the points \(n_{t_i,s}\) represent the germ
\(s^{-1}\log_p m_s\), and the ultralimit of \(m_{t_i}\) is the
midpoint of the images of \(\alpha,\beta\). Its distance from that
germ is at most
\(\frac12(D(s)^2/s^2-L^2)^{1/2}\), which tends to zero as
\(s\downarrow0\). Closedness of the image puts this midpoint in it.
Continuity of midpoints extends the conclusion from germs to their
completion. Iterated midpoints and completeness then put the
whole geodesic between any two image points in the image.
The squared midpoint inequality passes to the ultralimit and to
this closed convex subset, so the recognition theorem for Hadamard
spaces applies.

The norm identity is the constant-speed parametrization. The
contraction follows by applying convexity of distance to
\([p,x]\) and \([p,y]\), dividing by their common parameter, and
taking the limit.

For completeness, consider two nonzero germs. Zero-speed germs
already satisfy the asserted formula by the norm identities.
For positive \(s,t\), the Euclidean comparison angle between
\(\alpha(s)\) and \(\beta(t)\) at \(p\) is nondecreasing in each
variable. To verify this in \(s\), compare the point \(\alpha(s_1)\)
with \(\beta(t)\) inside the comparison triangle for
\(p,\alpha(s_2),\beta(t)\), where \(s_1<s_2\), and use the cosine
law. The argument for \(t\) is identical. Thus these angles have a
joint limit \(\theta\) as both parameters decrease to zero.
The cosine law gives, for the two germ speeds \(r,q\),
\[
 d_p(a\alpha,b\beta)^2
   =a^2r^2+b^2q^2-2ab\,rq\cos\theta.
\]
It follows that \([a\alpha,b\beta]_p=ab[\alpha,\beta]_p\).
Continuity proves the identity on the completion, including
zero radii. The last assertion now follows through the displayed
isometric embedding and the three stated closure operations.
\end{proof}

\begin{lemma}[First variation and preservation of the barycenter]
\label{lem:tangent-barycenter}
Let \(w_i\ge0\), \(\sum_iw_i=1\), and suppose \(p\) is the
barycenter of a finite tuple \(x_i\in X\). Then \(o\) is the
barycenter of the tuple \(u_i=\log_p x_i\) in \(T_pX\).
More explicitly,
\begin{equation}
 \sum_iw_i[v,u_i]_p\le0\qquad(v\in T_pX).
 \label{eq:tangent-first-variation}
\end{equation}
For an arbitrary finite weighted tuple \(u_i\) in a metric cone
satisfying the cone identity of
Lemma~\ref{lem:tangent-cone-realization}, this inequality for every
\(v\) is equivalent to the origin being its barycenter.
\end{lemma}
\paragraph{Proof outline.}
First variation turns the barycenter minimum into a nonpositive average cone pairing. The exact cone norm identity proves the converse, after scaling the test direction toward zero.

\begin{proof}
We first give the needed first-variation calculation.
Let \(\gamma\) be a unit-speed germ from \(p\), let
\(r=d(p,x)>0\), and let \(\theta\) be its angle with \([p,x]\).
Fix \(\varepsilon>0\). On \([p,x]\), let \(z_t\) have distance
\(t/\varepsilon\) from \(p\). This is defined for small \(t\).
The definition of the angle and the cosine law give
\[
 d(z_t,\gamma(t))
 =\frac{t}{\varepsilon}
     \sqrt{1+\varepsilon^2-2\varepsilon\cos\theta}
       +o(t).
\]
For \(0<\varepsilon<1/2\), the square root is at most
\(1-\varepsilon\cos\theta+C\varepsilon^2\), with an absolute
constant \(C\). The triangle inequality consequently yields
\[
 \limsup_{t\downarrow0}
 \frac{d(x,\gamma(t))-r}{t}
 \le-\cos\theta+C\varepsilon.
\]
Letting \(\varepsilon\downarrow0\) gives the first-variation
upper bound in \cite[Proposition~1.17]{AKP2026Read}. After
squaring,
\[
 \limsup_{t\downarrow0}
 \frac{d(x,\gamma(t))^2-r^2}{t}
 \le-2r\cos\theta.
\]
The formula also holds with zero right-hand side when \(x=p\).
Apply it to each member of the finite tuple. The barycenter
minimum makes every difference quotient of the sum nonnegative,
so
\(\sum_iw_i r_i\cos\theta_i\le0\).
The cone formula identifies this with
\eqref{eq:tangent-first-variation} for a unit geodesic direction.
Positive scaling and density extend it to every \(v\in T_pX\).

Finally the cone identity gives the exact difference
\[
 \sum_iw_i d_p(v,u_i)^2-\sum_iw_i\|u_i\|^2
       =\|v\|^2-2\sum_iw_i[v,u_i]_p.
\]
The asserted inequalities make this nonnegative, so \(o\) is the
barycenter. Conversely, if \(o\) is the barycenter, replace \(v\)
by \(t v\) in the same equality, divide by \(2t\), and let
\(t\downarrow0\). This proves the equivalence.
\end{proof}

\section{Simultaneous savings for balanced cuts}
\label{sec:simultaneous-lamp-savings}

We seek a single placement of \(n\) rows for which \emph{every}
balanced cut admits two nearby suppliers giving a total score
of order at least \(n/\sqrt{\log_2 n}\). The suppliers may depend
on the cut. In Section~\ref{sec:no-expansion-circuit-estimate} the
cut will itself depend on the circuit. For even \(n\), centered
unit rows on a Euclidean flat can guarantee at most
\(n/(2\sqrt{n-1})\) over all half-sets, as
we show in Section~\ref{sec:lamp-flat-obstruction}.

Use the no-expansion subclass \(\mathcal M\) of
Theorem~\ref{thm:product-subclass}. Thus
\(\mathcal M\) is nonempty, consists of Hadamard spaces, has
no uniform expanding graph family, and is closed under
isometry, positive rescaling, closed convex subspaces,
pointed ultralimits and finite quadratic products.
The construction is the binary-lamp argument of OpenAI
\cite[Theorem~7.1 and Lemmas~7.2--7.3, pp.~30--36]{OpenAICircuit2026}.
For information identities and prefix codes we use the finite forms in
\cite[Sections~2.3, 2.5--2.6]{Gray2023Read} and
\cite[Sections~5.2--5.4]{MacKay2005Read}. For barycenters we use
Sturm's inequalities
\cite[Propositions~4.3--4.4 and Theorem~6.3]{Sturm2003Read}
in the finite forms proved in Section~\ref{sec:anthropic-cat0-toolkit}.

Put \(X=[n]\), \(n\ge2\), and \(m=\log_2 n\).
A balanced layout is a map \(b:X\to\{0,1\}\) for which both
fibers have size at least \(n/4\). All logarithms in this
section have base two. On a metric cone write
\[
 \langle x,z\rangle
       =\frac{\|x\|^2+\|z\|^2-d(x,z)^2}{2}.
\]
The tangent cones of Lemma~\ref{lem:tangent-cone-realization}
have this pairing homogeneous under nonnegative dilation
of each argument. The pairing adds in quadratic products.

\begin{theorem}[A binary-lamp certificate]
\label{thm:binary-lamp-certificate}
For any nonempty finite list \(b_1,\ldots,b_L\) of balanced
layouts, there is a Hadamard metric cone in \(\mathcal M\)
with unit points \(x_1,\ldots,x_n\), having barycenter zero,
and points \(Z_{\ell,0},Z_{\ell,1}\) such that, for every
\(\ell\),
\[
 d(Z_{\ell,0},Z_{\ell,1})\le1,\qquad
 \|Z_{\ell,v}\|\le C\sqrt{m+\log_2L},\qquad
 \sum_{i=1}^n\langle x_i,Z_{\ell,b_\ell(i)}\rangle
                    \ge\frac{cn}{\sqrt m}.
\]
Here \(c,C>0\) are absolute constants.
\end{theorem}

A point \(\tau Z\) in this cone has
\[
 d(x,\tau Z)^2
    =1-2\tau\langle x,Z\rangle+\tau^2\|Z\|^2
       \quad\text{when }\|x\|=1.
\]
Thus the certificate gives a common placement of the row sites
and a pair of suppliers for every layout, with an explicit
linear saving and a controlled quadratic error.

We first choose an arbitrary distribution on the layouts. Under
this distribution each row selects a random supplier. The main
step is to force the barycenters of these \(n\) distributions
apart. We encode the rows by reports of their layout bits and
use observable entropy to find a placement with large variance.
Replacing one batch of reports at a time bounds how much of that
variance could survive if all the barycenters were close. Passing
to a tangent cone then gives an average score, and minimax and
quadratic products give the simultaneous bound.

\begin{lemma}[Separation after layout barycenters]
\label{lem:lamp-barycentric-separation}
For any probability law \(q\) on the layouts, some space of
\(\mathcal M\) has points \(z_{\ell,0},z_{\ell,1}\) with
\[
 d(z_{\ell,0},z_{\ell,1})\le1,\qquad
 \operatorname{diam}\{z_{\ell,v}\}\le C\sqrt{m+\log_2L}
\]
such that, on putting
\(u_i=\operatorname{bar}_{\ell\sim q}z_{\ell,b_\ell(i)}\),
\[
 \left(\frac1{n^2}\sum_{i,j}d(u_i,u_j)^2\right)^{1/2}
                     \ge\frac c{\sqrt m}.
\]
\end{lemma}

\subsection{Reports and a deterministic chain of hashes}

Choose a small absolute number \(0<\delta<1/100\), to be fixed
after the absolute constants below. Set
\[
 r=\lceil K_\delta(m+\log_2L)\rceil,\quad S=rm,\quad r_1=r,
 \qquad
 r_{a+1}=\left\lfloor
       \left(1-\frac{1/2+\delta}{m}\right)r_a\right\rfloor.
\]
Stop before the next value would be less than \(\delta r\).
Let \(P\) be the final index and \(R=\sum_{a=1}^P r_a\).
Taking \(K_\delta\) sufficiently large gives
\begin{equation}
 \delta r\le r_P\le3\delta r,\quad
 P=O_\delta(m),\quad R\le2rm,\quad
 \sum_a\sqrt{r_a}\le C m\sqrt r,\quad
 P(m+1)\le\delta S,\quad P\log_2L\le S.
 \label{eq:lamp-batch-sizes}
\end{equation}
For example, the unrounded lengths decay with ratio
\(q_0=1-(1/2+\delta)/m\). Sums of the resulting geometric
series bound \(R\) and \(\sum\sqrt{r_a}\).
Rounding only shortens the sequence, and the last-step
inequality bounds \(r_P\). The two final inequalities
follow by increasing \(K_\delta\), because \(P=O_\delta(m)\)
and \(r\ge K_\delta(m+\log_2L)\).

Let \(H_\ell\) be the entropy of \(b_\ell(I)\) for uniform
\(I\in X\). Balance gives \(H_\ell>1/2\), and each bit
probability is between \(1/4\) and \(3/4\).
The report \(F_{a,\ell}(y)\) reads these bits on the first
\(\lfloor r_a/(2H_\ell)\rfloor\) letters of \(y\in X^{r_a}\),
then pads with zeros to length \(r_a\).
A positive-probability report of probability \(p\) is
typical when
\[
             |-\log_2p-r_a/2|\le\delta r_a/4.
\]

\begin{lemma}[Uniform hashes and short report lists]
\label{lem:lamp-hash-chain}
There are maps \(\sigma_a:X^{r_a}\to X^{r_{a+1}}\),
\(1\le a<P\), with the following properties.
For any chart \(\theta=(\ell_1,\ldots,\ell_P)\), start with
uniform \(X_1\in X^r\) and put \(X_{a+1}=\sigma_a(X_a)\).
The joint law of \(X_a\) and its preceding reports is within
\(\exp(-c_\delta r)\) in total variation of a fresh uniform
batch independent of reports drawn from independent uniform
earlier batches. The probability of any atypical report is
bounded by the same expression. Given any collection of
typical reports, at most \(2^{8\delta S}\) initial words
produce them. These estimates are uniform over all charts.
\end{lemma}

These are the report estimates of
\cite[Section~7.1, pp.~31--32]{OpenAICircuit2026}.
The near-independence is joint with the preceding reports,
which will be held fixed when this batch is replaced. The
cardinality estimate works in reverse order, starting with
the last batch.

\subsection{An entropy argument with individual edge constraints}

Identify \(X^r\) with the cyclic group \(A=\mathbb Z/(n^r)\)
by any fixed bijection. Thus a uniform group element has
entropy \(S\). A state consists of an array \(g\in A^M\),
a chart \(\theta\), and an arbitrary report string
\(h\in\{0,1\}^R\). For each chart and report let its list
be the initial words producing that report chain.
Use the following reversible moves. Their listed costs
bound squared lengths.
\[
\begin{array}{c|c}
\text{move}&\text{cost}\\ \hline
\text{flip one report bit}&\lambda=\log_2(1/\delta)\\
\text{reset one batch's layout and report}&r\\
\text{reset the whole chart and report}&S\\
\text{add an arbitrary increment to one lamp}&S\\
\text{add or subtract a word on a typical report list}&\delta S .
\end{array}
\]
Choose \(K_\delta\) so that \(\delta S\ge1+\log_2M\).
All these costs then lie in \([1,S]\).
The graph is finite and connected. Different moves with
the same endpoints may be retained as different edges.

Fix one reference chart and report. The demand law \(\nu\)
joins reference states of independent uniform arrays.
Its two marginals agree, and the conditional entropy
of the destination array given the starting state is \(MS\).

\begin{lemma}[Entropy forces a large demand distance]
\label{lem:lamp-entropy-placement}
Suppose every padded physical walk associated with a symmetric
edge law \(\alpha\) has array entropy rate at most
\(C_0 E_\alpha\), where \(E_\alpha\) is its mean edge cost.
For a sufficiently large absolute \(M\), depending only on
\(C_0\), there is a placement in \(\mathcal M\) satisfying
every edge's squared-length constraint and
\[
                         \mathcal E_\nu\ge c_0MS .
\]
\end{lemma}
\paragraph{Proof outline.}
Separate the convex cone of admissible distance tables from an overly small demand bound. The separating coefficients give one edge law whose comparison constant is controlled by that bound. Observable entropy then contradicts a small demand distance once the fixed number of lamps is large enough.

\begin{proof}
The allowed squared distance tables form a closed convex
cone, since scaling multiplies their entries by a positive scalar,
and weighted quadratic products realize their convex
combinations. Let \(B\) be the maximum demand energy subject
to all edge bounds. Connectedness bounds all distances
under these constraints, so compactness gives the maximum.
Also \(B>0\) because the class contains a nontrivial segment,
and a sufficiently small two-point placement of the states
has positive demand energy and satisfies all positive
edge bounds.

For a table with demand energy one, put
\(r_e=d_e^2/c_e\), with \(c_e\) the cost of edge \(e\).
The least possible \(\max_e r_e\) is \(1/B\), by rescaling.
The set of such vectors plus the nonnegative orthant is
closed and convex. Closedness follows because a convergent
upper bound on the \(r_e\)'s bounds all table entries
by connectedness. A supporting hyperplane at its first
intersection with the diagonal gives nonnegative weights
\(w_e\), \(\sum_e w_e=1\), such that
\[
                   \sum_e w_e d_e^2/c_e\ge1/B.
\]
One may obtain the hyperplane by projecting points just
below that diagonal point onto the closed convex set and
taking a limit of the unit separating normals.
Adding the positive orthant makes every normal coordinate
nonnegative.

Give edge \(e\) weight proportional to \(w_e/c_e\),
and orient it uniformly to form the symmetric law \(\alpha\).
If \(Z=\sum_e w_e/c_e\), then \(E_\alpha=1/Z\).
Homogeneity of the preceding inequality gives, for every
placement in \(\mathcal M\),
\[
        \mathcal E_\nu\le (B/E_\alpha)\mathcal E_\alpha .
\]
Pad each pair law by half the other's marginal diagonal.
Both padded laws have the same stationary marginal and
their geometric energies are halved. The padded demand
has conditional destination-array entropy at least \(MS/2\), since
conditioning also on the demand-versus-diagonal coin gives
that lower bound.

Apply Theorem~\ref{thm:observable-entropy} with comparison
constant \(1+B/E_\alpha\) and the array as observable to obtain
\[
 MS/2\le C(1+B/E_\alpha)(1+C_0E_\alpha)
                  \le C'(S+B),
\]
since \(1\le E_\alpha\le S\). Choosing \(M\ge4C'\) gives
\(B\ge MS/(4C')\), as required.
\end{proof}

\begin{lemma}[Coding the physical array process]
\label{lem:lamp-array-coding}
The graph just defined satisfies the entropy-rate premise
of Lemma~\ref{lem:lamp-entropy-placement} with an absolute
constant \(C_0\), independent of \(\delta\).
\end{lemma}

Use the prefix code in \cite[Section~7.2, p.~33]{OpenAICircuit2026}.
Its uniformity in \(\delta\) is important here. The positions
of individual flips are withheld until the next increment.
A correction string of weight \(D\) then has length at most
\[
 1-D\log_2\delta-(R-D)\log_2(1-\delta)
 \ \le\ C(1+\delta R+D\log_2(1/\delta)).
\]
These are Shannon lengths for independent bits of bias \(\delta\).
The weight is charged to unreported flips, and \(R\le2S\)
allows the increment to pay the rest, even for an increment
of cost \(\delta S\). The corrected list costs at most
\(8\delta S\) bits to index. A one-batch reset sends its address,
layout and report at cost \(O(r)\), a full reset costs \(O(S)\).
Even when move labels coincide at their endpoints, a label
can be sampled conditionally on the transition, so the mean
cost used is the specified edge-law cost. The bounded type code
is absorbed since \(E_\alpha\ge1\). Hence \(M\) can be fixed
before \(\delta\).

\subsection{Why the row score is simultaneous}

For the conclusion of Lemma~\ref{lem:lamp-barycentric-separation}
we use \cite[Lemma~7.2 and Section~7.3, pp.~31, 33--35]{OpenAICircuit2026}.
Here are the scales in that argument. Let \(J\) be the supremum
of the root mean square on the left of the separation bound over
configurations satisfying the distance constraints there.
Average the constrained lamp placement in the order
\(\ell_P,\ldots,\ell_1\) by successive barycenters.
The full reset changes distances from the reference points
by at most \(\sqrt S\) at each end. By
\eqref{eq:entropy-coordinate-exchange}, a uniform one-lamp
increment consequently has root mean square at least
\(c_1\sqrt S\) with an absolute \(c_1>0\) for large \(M\).
Preparing its reports, adding it, and undoing the preparation
give the three terms of the estimate
\[
 c_1\sqrt S\le
  2J\sqrt\lambda\sum_{a=1}^P\sqrt{r_a}
       +\sqrt{\delta S+S e^{-c_\delta r}}
       +2P e^{-c'_\delta r}.
\]
In each batch the preceding reports are the conditioning data
in Lemma~\ref{lem:lamp-hash-chain}. Translation of the independent
uniform array leaves it uniform conditional on all batches,
so the return has the same cost as the preparation.
Choose \(\delta\) small compared with \(c_1^2\), then take
\(K_\delta\) large. Equation~\eqref{eq:lamp-batch-sizes} yields
\(J\ge c/\sqrt m\), and a configuration with at least half
this bound suffices.

The conversion to unit rows in
\cite[Section~7.4, pp.~35--36]{OpenAICircuit2026} uses both
tangent-cone statements above. With
\(p=\operatorname{bar}_{i\in X}u_i\) and
\(\sigma^2=n^{-1}\sum_i d(p,u_i)^2\) one has
\(\sigma\ge c/(2\sqrt m)\).
Set \(x_i=\sigma^{-1}\log_p u_i\) and
\(Z_{\ell,v}=\log_p z_{\ell,v}\).
The rows are centered and have mean squared norm one. The
variance inequality at \(p\) for the law with barycenter
\(u_i\), followed by contraction of the logarithm, gives
\[
 \mathbb E_{\ell\sim q}\langle x_i,Z_{\ell,b_\ell(i)}\rangle
       \ge d(p,u_i)^2/\sigma .
\]
Thus for every \(q\) some score vector has mean at least
\(n\sigma\). Open neighborhoods at half the common lower
bound cover the simplex, so finite minimax suffices.
Realize the resulting convex combination of configurations
by scaling each factor of a quadratic product by the square
root of its weight. Write \(s_\ell\) for the simultaneous scores.

Finally include every cyclic translate of every layout by putting
\[
                b_{\ell,t}(i)=b_\ell(i+t),
                  \qquad i,t\in\mathbb Z/n .
\]
Apply the preceding construction to this enlarged list,
which has at most \(nL\) members.
In the product of \(n\) copies of the resulting cone put
\[
 \widehat x_i=n^{-1/2}(x_{i+t})_{t\in\mathbb Z/n},\qquad
 \widehat Z_{\ell,v}
      =n^{-1/2}(Z_{(\ell,-t),v})_{t\in\mathbb Z/n}.
\]
Every row now has squared norm
\(n^{-1}\sum_j\|x_j\|^2=1\).
Each factor sees a cyclic permutation of a centered
uniform row tuple, so the product rows remain centered.
At coordinate \(t\), the layout \((\ell,-t)\) reads
\(b_\ell(i)\) at row \(i+t\). Consequently
\[
 \sum_i\langle\widehat x_i,\widehat Z_{\ell,b_\ell(i)}\rangle
   =\frac1n\sum_t s_{(\ell,-t)}
   \ge\frac{cn}{2\sqrt m}.
\]
The center-pair bound is preserved by averaging its
squared distances. The radius estimate only changes
by an absolute factor, since
\(m+\log_2(nL)\le2(m+\log_2L)\).
This proves Theorem~\ref{thm:binary-lamp-certificate}.

\subsection{The sharp cut score for rows on a flat}
\label{sec:lamp-flat-obstruction}

Let \(x_1,\ldots,x_n\) be unit points with barycenter the tip of
a Hadamard metric cone. Suppose they lie in a convex Euclidean
patch. Allow the two suppliers to range over the \emph{entire}
cone. For a subset \(S\) of the rows write
\[
 \Lambda(S)=\sup_{d(z_0,z_1)\le1}
 \left(\sum_{i\in S}\langle x_i,z_1\rangle+
       \sum_{i\notin S}\langle x_i,z_0\rangle\right).
\]
Then in Euclidean coordinates centered at the tip,
\[
 \Lambda(S)=\left\|\sum_{i\in S}x_i\right\|,\qquad
 \min_{|S|=k}\Lambda(S)\le\sqrt{\frac{k(n-k)}{n-1}}
 \quad(1\le k<n).
\]
The regular simplex attains the bound for every \(k\).

\begin{proof}
The convex hull of these finitely many points is compact and
convex. Projection onto it decreases distances to its points
by \eqref{eq:toolkit-projection-pythagoras}, so it contains the
barycenter. Thus \(\sum_i x_i=0\) in its Euclidean coordinates.
The hull generates a whole Euclidean flat \(E\) in the cone.
Indeed every vector in its linear span is a nonnegative linear
combination of the \(x_i\), since we may add the same constant
to all coefficients. It is therefore \(t x\) for \(t\ge0\) and
\(x\) in the hull. Map it to the cone dilation \(t x\).
Separate homogeneity of the cone pairing gives exactly the
Euclidean distance between any two such images. This proves
independence of the representations and gives an isometry.
The image is closed by completeness and convex by uniqueness of
geodesics.

Let \(p=P_Ez\) be the nearest point to a supplier \(z\).
For \(x\in E\) and \(t>0\), the projection inequality gives
\[
 \|z\|^2-2t\langle x,z\rangle+t^2\|x\|^2
 \ge d(z,p)^2+\|p-tx\|^2.
\]
Cancel the quadratic terms, divide by \(2t\), and let
\(t\to\infty\). We obtain \(\langle x,z\rangle\le x\cdot p\).
Moreover \(d(p_0,p_1)\le d(z_0,z_1)\) for \(p_j=P_Ez_j\).
Indeed, applying \eqref{eq:toolkit-projection-pythagoras}
twice and then \eqref{eq:toolkit-reshetnyak} gives
\[
 \begin{aligned}
 2d(p_0,p_1)^2
 &\le \sum_{j=0}^1\bigl(d(z_j,p_{1-j})^2-d(z_j,p_j)^2\bigr)\\
 &\le 2d(z_0,z_1)d(p_0,p_1).
 \end{aligned}
\]
Hence projection can only improve the score and keeps the
suppliers admissible. In \(E\) the score is
\((p_1-p_0)\cdot\sum_{i\in S}x_i\). Maximizing over the unit
ball of differences gives the asserted equality.

For a uniform \(k\)-set the one- and two-index inclusion
probabilities give
\[
 \mathbb E \Lambda(S)^2
 =k+\frac{k(k-1)}{n(n-1)}\sum_{i\ne j}x_i\cdot x_j
 =\frac{k(n-k)}{n-1},
\]
since the off-diagonal sum is \(-n\). This proves the bound.
The vectors \(\sqrt{n/(n-1)}(e_i-\mathbf 1/n)\) in
\(\mathbb R^n\) have every off-diagonal pairing equal to
\(-1/(n-1)\), so equality holds for all subsets of each size.
\end{proof}

In particular, for even \(n\) some half-set has score at most
\(n/(2\sqrt{n-1})\). This is \(o(n/\sqrt{\log_2 n})\), even
without a bound on the supplier radii. Thus the simultaneous
estimate of Theorem~\ref{thm:binary-lamp-certificate} for all
half-sets requires rows outside any common convex Euclidean
patch once \(n\) is large.

\section{Exterior values and a dimension function}
\label{sec:exterior-dimension}

Theorem~\ref{thm:binary-lamp-certificate} makes every balanced
cut cheap at one placement. To exploit it we need a tensor
whose price there is close to the cost of sending every input
separately from the cone tip. We use exterior products. A
variable bias on an extra input at the tip lets us measure
how many dimensions the other inputs can supply above a given
threshold. The central issue is that these dimensions must
still satisfy rank--nullity after we impose arbitrary systems of
linear constraints. Proposition~\ref{prop:subspace-dimension}
proves this by comparing presentations in a free vector space.

Work in a Hadamard cone with compatible spectral prices. The
coefficient field is an algebraically closed field \(K\).
Given prices over a subfield, Lemma~\ref{lem:spectral-field-comparison}
permits this extension while preserving all old tensor prices.
For infinitely many sites, use the finite-subset ultralimit in
Section~\ref{sec:observable-entropy}, prescribing on each subset
the evaluations of all tensors over the subfield. Throughout this section and the
next two sections we write
\[
 {\cal H}(T;x)=(\ln2)H(T;x),
 \qquad
 \delta(A)=\frac{{\cal H}(\Delta_A(2))}{\ln2}.
\]
Thus \(\delta(\{x,y\})=d(x,y)\) exactly, as only the logarithmic
unit of price has changed. A wire with \(q\) states costs
\(d(x,y)\ln q\). Ordinary sums at the sites \(A\) satisfy
\[
 {\cal H}\left(\sum_{\nu=1}^L T_\nu\right)
 \le\max_\nu{\cal H}(T_\nu)+\delta(A)\ln L.
\]
At fixed format the price sublevels remain Zariski closed by
Lemma~\ref{lem:price-zariski-closure-reconstructed}.
These statements follow by multiplying the previously
proved identities and inequalities by \(\ln2\).

On a cone we use homogeneous prices. To obtain them from
any compatible price system, set
\[
 {\cal H}_0(T;x)=\lim_{a\downarrow0}\frac{{\cal H}(T;ax)}a
       \quad(T\ne0).
\]
The ratio is nondecreasing in \(a\), by convexity and the
zero price at the collocated configuration. Transport to
the tip bounds it by \(\sum_i\|x_i\|\ln\dim T_i\), and it
is nonnegative. Hence the limit exists. For a finite
configuration \(A\) of positive diameter, put
\[
 c_a=\frac{{\cal H}(\Delta_A(2);ax)}{a\ln2}.
\]
The coefficient \(c_a\) lies between the diameter and a fixed
tree length. The normalized spectral point is
\(F_a(T)=\exp({\cal H}(T;ax)/(ac_a))\) for \(T\ne0\),
with \(F_a(0)=0\). The coefficient has a positive limit,
so these points converge pointwise. Addition, multiplication and
restriction pass to the limit. This is the same finite-format argument as
in Lemma~\ref{lem:spectral-limits}. Binary-wire prices
are unchanged because \(d(ax,ay)/a=d(x,y)\).
Replacing \(a\) by \(ab\) proves
\({\cal H}_0(T;bx)=b{\cal H}_0(T;x)\).
We henceforth use this homogeneous system and write
\({\cal H}\) for it.

We follow the exterior value, threshold rank and dimension
construction of OpenAI
\cite[Sections~8--9, especially Lemma~9.1 and
Proposition~9.2, pp.~37--42]{OpenAICircuit2026}.

\subsection{Exterior products with biased inputs}

Let \(E\) be a finite-dimensional \(K\)-space, of dimension
\(e\). A supplier is a triple \((A_i,y_i,\theta_i)\), with
\(A_i\subseteq E\), a site \(y_i\) and a real bias
\(\theta_i\). For a spanning list \(L\) of suppliers and
an integer \(\ell\ge1\), wedge the inputs from
\(\bigwedge^*(A_i\otimes K^\ell)\) in a fixed order and
apply a volume form on \(E\otimes K^\ell\) to their
top-degree component. Denote the resulting multilinear
form by \(\Omega_\ell(L)\). Its degree sector
\(\Omega_{\ell,p}(L)\) has degree \(p_i\) at supplier \(i\).
A nonzero sector has \(\sum_i p_i=\ell e\).
Set
\begin{equation}
 \label{eq:exterior-value-definition}
 \lambda_E(L)=\sup_{\ell\ge1}\frac1\ell
   \max_p\left({\cal H}(\Omega_{\ell,p}(L);y)
                  +\sum_i\theta_i p_i\right).
\end{equation}
Zero sectors have price \(-\infty\).

A linear map \(V_i\to E\) may replace an inclusion.
Factor it as a surjection to its image followed by the
image inclusion. Exterior powers of the surjection give
one local restriction, and a linear section gives the
reverse restriction. Thus every corresponding sector
has exactly the same price as the image supplier.
In particular, one column \(K\to E\) of a matrix gives
one two-state input in one copy.

Define
\[
 A(r,t)=
 \begin{cases}
 r\ln(1+e^{t/r}),&r>0,\\
 \max(0,t),&r=0.
 \end{cases}
\]
For a column at distance \(r\) from the tip, its
degree-\(p\) input in \(\ell\) copies has dimension
\(\binom{\ell}{p}\). Sending that input from the tip
bounds its biased price per copy by
\[
 r\,h(p/\ell)+t\,p/\ell,
 \qquad h(u)=-u\ln u-(1-u)\ln(1-u).
\]
The maximum over \(0\le u\le1\) is \(A(r,t)\). Indeed,
for \(r>0\) the maximizing value is
\(u=(1+e^{-t/r})^{-1}\), and the endpoint calculation
gives the formula for \(r=0\). Consequently
\begin{equation}
 \label{eq:exterior-star-upper}
 \lambda(C;y,\theta)\le\sum_i A(\|y_i\|,\theta_i)
\end{equation}
for a column matrix \(C\).

\begin{lemma}[Exterior-value rules]
\label{lem:exterior-value-rules}
The supremum in \eqref{eq:exterior-value-definition}
is the limit of its displayed sequence as
\(\ell\to\infty\). The value is invariant under ambient
isomorphisms and permutations of the supplier list.
It is continuous in the sites and biases, jointly
convex in those labels, and homogeneous under their
common positive dilation. Adding or enlarging suppliers,
or raising a bias, cannot decrease it. A common bias
shift \(t\) adds \(te\).

Suppliers with the same site and bias merge by taking
the sum of their subspaces. Complementary ambient
direct sums add values. For named supplier lists
\(L_1,L_2\) whose intersection spans \(E\),
\begin{equation}
 \label{eq:exterior-value-submodular}
 \lambda_E(L_1\cup L_2)+\lambda_E(L_1\cap L_2)
 \le\lambda_E(L_1)+\lambda_E(L_2).
\end{equation}
\end{lemma}

These rules are \cite[Section~8.1, pp.~37--38]{OpenAICircuit2026}.
In splitting colors between blocks, the sign introduced by
regrouping wedge products is constant only after one has fixed
the degrees going to the two blocks. Below we will also need
a comparison before this split is fixed. For the submodular
inequality the map \((u,v)\mapsto (u+v,tv)\) on \(E\oplus E\)
leaves each common supplier \(A_i\oplus A_i\) invariant for
\(t\ne0\). Keep its basis fixed and transform only the
exclusive suppliers. Specialization to zero puts all exclusive
suppliers in the first copy. The two summands then give the
union and intersection, respectively.

\subsection{Marginal ranks}

For an arbitrary list \(L\), not necessarily spanning,
append the root supplier \((E,0,s)\), and call the
resulting value \(\lambda_L(s)\). Convexity gives
a right derivative at every real \(s\). Define
\begin{equation}
 \label{eq:threshold-rank-definition}
 r_E(L)=e-\lambda'_{L,+}(0).
\end{equation}
If \(L-s\) subtracts \(s\) from every ordinary bias,
the common-shift identity gives
\[
       r_E(L-s)=e-\lambda'_{L,+}(s).
\]
The derivative is between \(0\) and \(e\), since increasing
only the root bias is monotone, and is bounded above
by increasing all biases.

\begin{lemma}[The threshold rank]
\label{lem:threshold-rank}
The function \(r_E\) lies in \([0,e]\), is additive
on ambient direct sums, and is unchanged by unused
ambient dimensions, equal-label merging, or independent
positive dilation of any supplier label
\((y,\theta)\mapsto(ty,t\theta)\).
It is monotone under addition or enlargement of
suppliers and under bias increases. Moreover, for
\(L\subseteq L'\) and an additional supplier \(u\),
\begin{equation}
 \label{eq:threshold-diminishing}
 r_E(L\cup\{u\})-r_E(L)
 \ge r_E(L'\cup\{u\})-r_E(L').
\end{equation}
At the tip it equals the ordinary rank, namely
\begin{equation}
 \label{eq:threshold-tip}
 r_E(L-s)=\dim\sum_{\theta_i>s}A_i
             \qquad\text{when all }y_i=0.
\end{equation}
\end{lemma}

This is \cite[Lemma~9.1 and the tip formula, pp.~39--40]{OpenAICircuit2026}.
The one-sided convention matters. For an added supplier
\(u=(A,y,\theta)\), shorten it to \(u_t=(A,ty,t\theta)\).
At nonnegative root bias, adjoining \(u_t\) when \(u\) is
already present is redundant for \(0\le t\le1\), by convexity
between the redundant endpoints. Replacing \(u\) by \(u_t\)
can therefore only lower rank. Dilation of the entire shortened
list by \(1/t\), followed by shortening all other labels, gives
the reverse inequality for \(t>0\).

In the derivative argument for \eqref{eq:threshold-diminishing}
one takes the partial derivative in the actual coordinate
\(t\theta\), before letting \(t\downarrow0\). At differentiability
points the old partial derivatives converge by the two secant
bounds for convex functions. Their sum together with the new
derivative is the unchanged augmented rank. The new derivative
therefore tends to the rank increment. Submodularity applies
to a bias increase by adding the improved supplier. One may
take \(t=1/k\) and perturb to simultaneous differentiability
off a countable union of null sets. Approach the given biases
from below. The ranks are then bounded between the target
rank and the rank with a common decrease \(\varepsilon\), which
converges to it by right continuity of \(\lambda'_{L,+}\).
This explains the strict inequality in \eqref{eq:threshold-tip}.

\subsection{Dimensions of linear subspace expressions}

Introduce a symbol \(X\) for a space of normalized
dimension one and symbols \(U_j\subseteq X\), one
for each supplier label. The label \((0,1)\) denotes
the unrestricted space \(X\). To present an expression in \(X^a\),
choose matrices \(P,Q\) with the same number of columns, assign
one label to each column, and put
\begin{equation}
 \label{eq:linear-subspace-expression}
 T=\{Pv:Qv=0,\ v_i\in U_{j_i}\}.
\end{equation}
Finite sums, intersections, scalar linear images,
and direct sums have presentations of this form. To construct them,
use separate input variables, equate outputs for
an intersection, and impose the indicated linear
equations.

This is the positive primitive formalism of
\cite[Section~1.1, especially Example~1.1.3 and
Lemma~1.1.13]{Prest2009Read}.
The precise realization is a star quiver with a
central vector space \(X\), one space \(U_j\) on
each other vertex, and the inclusion \(U_j\to X\)
on its arrow. Formula \eqref{eq:linear-subspace-expression}
is an existential linear formula in these arrows.
The free-model argument below supplies the whole
universal comparison needed here.

For a scalar matrix \(B\) with labeled columns,
\(r(B)\) means the threshold rank of its output
space, grouping the columns of each label into
their span. Put
\begin{equation}
 \label{eq:subspace-dimension}
 \dim_*T=r\binom PQ-r(Q).
\end{equation}
An inclusion is universal when it holds under
every substitution of a vector space for \(X\)
and subspaces for its symbols, with the
unrestricted symbol equal to the full space.

\begin{proposition}[A presentation-independent dimension]
\label{prop:subspace-dimension}
Formula \eqref{eq:subspace-dimension} is nonnegative,
at most \(a\), respects universal inclusion, and
is independent of the presentation of \(T\).
It adds on direct sums and satisfies
\[
 \dim_*T=\dim_*M(T)+\dim_*(T\cap\ker M)
\]
for every scalar linear map \(M\).
In particular,
\[
 \dim_*(U+V)+\dim_*(U\cap V)=\dim_*U+\dim_*V .
\]
\end{proposition}

We use \cite[Proposition~9.2, equations (9.2)--(9.3), pp.~40--42]{OpenAICircuit2026}.
The comparison has two steps. Adding unrestricted columns
spanning \(D\) to \(B\) gives rank
\begin{equation}\label{eq:unrestricted-quotient}
                  \dim D+r(B\bmod D).
\end{equation}
One can copy those columns into every label at zero incremental
rank, then clear the components in \(D\).
In \(\binom PQ\), the rank gain from filling the output space
by unrestricted columns is \(a-\dim_*T\). Diminishing increments
therefore give monotonicity under enlargement of the input
spans. Dropping a constraint is equivalent, by
\eqref{eq:unrestricted-quotient}, to adding an unrestricted
column in that constraint coordinate.

For a universal inclusion \(T\subseteq T'\), substitute the
free model \(X=K^s/\operatorname{rowspan}Q\) for \(s\) inputs.
Use the classes of the standard basis vectors for \(v_i\),
and span each restricted symbol by the classes with that label.
Express the witnesses for \(T'\) as \(Cv\). Each restricted
row uses only its own label, and the relations are exactly
\begin{equation}\label{eq:free-subspace-comparison}
               P'C-P=JQ,\qquad Q'C=J'Q
\end{equation}
for scalar matrices \(J,J'\). Hence replace \(P\) by \(P'C\),
adjoin the redundant constraints \(Q'C\), then drop \(Q\).
Each column of the result is in the corresponding label span
of \(\binom{P'}{Q'}\) after copying the unrestricted columns.
This proves the comparison. For rank--nullity, the two expressions
\((MP,Q)\) and \((P,\binom Q{MP})\) give the image and the
kernel intersection. The differences in \eqref{eq:subspace-dimension}
telescope. Apply this to addition on \(U\oplus V\) for modularity.

We identify two expressions \(U,V\) when their
intersection and sum have the same dimension.
This identification respects all subsequent
linear constructions. For example, if
\(U\subseteq V\) with equal dimension, modularity
shows that both \(U+W\subseteq V+W\) and
\(U\cap W\subseteq V\cap W\) have equal dimension, since
their two nonnegative dimension increments sum
to \(\dim_*V-\dim_*U=0\).
For images use rank--nullity, and for general
equivalent pairs pass through \(U+V\).
The same observation proves transitivity.

For labels at one site, \(\theta\le\theta'\)
makes the lower-bias supplier redundant in the
presence of the other. Thus
\(U_{y,\theta}+U_{y,\theta'}\) is equivalent to
\(U_{y,\theta'}\). On any finite list of thresholds,
cumulative sums give genuinely nested representatives.
Independent dilation likewise identifies
\(U_{ty,t\theta}\) with \(U_{y,\theta}\).
The quotient therefore gives a dimension lattice
on which the subsequent filtration operations
are unambiguous.

\section{Filtrations and Vandermonde insertion}
\label{sec:filtration-insertion}

The dimension function of
Proposition~\ref{prop:subspace-dimension} permits a
probabilistic notation for one or two filtrations.
All expectations below specify one of these laws.
The construction does not require a joint law for
three or more filtrations. For instance, three
different lines in a two-dimensional space, with
ordinary dimension divided by two, each have
dimension \(1/2\), and every pair has intersection
dimension zero. Three classical events with these
data would have total union probability \(3/2\).

The way around this obstruction is to insert events one
at a time. At each step a two-filtration law suffices to
update the partial sum. The cost is that the order of
insertion matters. We follow OpenAI
\cite[Proposition~9.3 and Lemma~9.4, pp.~43--46]{OpenAICircuit2026}.
In Cornut's filtration metric
\cite[Sections~2.2--2.3, especially Lemma~2.5 and
Proposition~2.6]{Cornut2018Read}, the rank of a doubly
graded piece is a successive difference of four intersection
ranks. Here that difference is a cell mass of the joint law.
Both pairings therefore take the form \(\mathbb E(FG)\).
The finite-grid proof works directly with \(\dim_*\), without
a finite-length hypothesis on the ambient lattice.

\subsection{The metric and its pairing}

An event is a subspace expression in \(X\).
A finite filtration \(F\) is a decreasing sequence
of such expressions with finitely many real
levels, written \(F_{\ge a}\), equal to \(X\)
below all its levels and to zero above them.
Choose universally nested representatives,
as permitted at the end of the preceding section.
The upper-tail values
\(\dim_*F_{\ge a}\) define a probability law.
For two filtrations define their joint law by
\begin{equation}
 \label{eq:filtration-pair-law}
 \Pr(F\ge a,G\ge b)
       =\dim_*(F_{\ge a}\cap G_{\ge b}).
\end{equation}
Each cell mass is nonnegative. Indeed, the
intersection at two weaker thresholds contains
the sum of the intersections obtained by
strengthening one threshold at a time. The
intersection of those two summands is the
intersection at the two stronger thresholds.
Modularity gives precisely nonnegativity of
the four-term difference. Marginalization
telescopes, and the total mass is \(\dim_*X=1\).

For an upper set \(S\) of the grid of levels of
\(F,G\), let \(U_S\) be the sum of the
intersections corresponding to its minimal
grid points. Then
\[
 U_{S\cup T}=U_S+U_T,\quad
 U_{S\cap T}=U_S\cap U_T,\quad
 \dim_*U_S=\Pr((F,G)\in S).
\]
Here the first two identities are universal.
To see this, make any actual vector-space
substitution. Starting with the deepest grid
intersection, choose bases upwards. At each
intersection extend the union of the bases
already chosen for the two immediately deeper
intersections. Their common part is the basis
of the doubly deeper intersection. Their union
is independent because the intersection of
their spans is exactly that space.
The resulting common adapted basis makes
every \(U_S\) a coordinate subspace and proves
both identities. The dimension identity then
follows by modularity and the cell masses.

A coordinatewise nondecreasing function \(f\)
on this grid consequently defines a filtration
\(f(F,G)\) through its upper-level sets.
Its law is the pushforward of the joint law.
Two such functions have their joint law on
the same grid. Define
\[
 \langle F,G\rangle=\mathbb E(FG),\qquad
 \|F\|^2=\mathbb E F^2,\qquad
 d(F,G)^2=\mathbb E(F-G)^2 .
\]

\begin{proposition}[The filtration metric]
\label{prop:filtration-metric}
After identifying pairs at distance zero, the
finite filtrations form a geodesic
\(\operatorname{CAT}(0)\) space.
Their completion is Hadamard, and the geodesic
from \(F\) to \(G\) is
\[
       F_t=((1-t)F+tG),\qquad 0\le t\le1,
\]
defined on their joint grid.
Positive dilation is a homothety.
For every \(Q\),
\begin{equation}
 \label{eq:filtration-pairing-lipschitz}
 |\langle F,Q\rangle-\langle G,Q\rangle|
                 \le\|Q\|d(F,G).
\end{equation}
\end{proposition}
The two-filtration grid has a common adapted basis. Supermodularity of
intersection dimension gives a minimum formula for pairing with an
indicator, and hence concavity of pairing along the proposed geodesics.
Expanding squared distance gives the \(\operatorname{CAT}(0)\) inequality without requiring
a joint law for three filtrations.
\begin{proof}
First take \(Q=1_A\), the indicator of an event.
For upper sets of the \(F,G\) grid put
\(w(S)=\dim_*(A\cap U_S)\).
The inclusion
\[
 (A\cap U_S)+(A\cap U_T)
       \subseteq A\cap(U_S+U_T)
\]
and modularity give the supermodular inequality
\[
       w(S)+w(T)\le w(S\cup T)+w(S\cap T).
\]
Order the grid points \(p_1,\ldots,p_k\) so that
every initial set \(S_i\) is upper. For any
coordinatewise nondecreasing \(f\),
\begin{equation}
 \label{eq:filtration-minimum-formula}
 \langle1_A,f(F,G)\rangle
  =\min_{(p_i)}
       \sum_i f(p_i)\bigl(w(S_i)-w(S_{i-1})\bigr).
\end{equation}
A decreasing order of \(f\), breaking ties by
an upper order, gives equality by the joint
law. In an arbitrary admissible order, an
adjacent inversion \(f(p)<f(q)\) has
incomparable \(p,q\), so they may be exchanged.
If \(S\) precedes them, the old sum minus the
new sum is
\[
 (f(q)-f(p))
 \bigl(w(S\cup\{p,q\})+w(S)
       -w(S\cup\{p\})-w(S\cup\{q\})\bigr)\ge0.
\]
Exchanging inversions proves the minimum formula.
A minimum of linear functions is concave in \(f\).

Every finite \(Q\) is a constant plus a
nonnegative linear combination of its
threshold indicators. Pairing has that same
decomposition. The constant term pairs
linearly with \(f(F,G)\), because its pairing
is the constant times the mean of \(f\).
It follows that
\[
 \langle Q,F_t\rangle
       \ge(1-t)\langle Q,F\rangle+t\langle Q,G\rangle.
\]
The norm of \(F_t\) is computed on its two-variable
law, so expansion gives
\begin{equation}
 \label{eq:filtration-cn}
 d(Q,F_t)^2
 \le(1-t)d(Q,F)^2+t d(Q,G)^2
                       -t(1-t)d(F,G)^2.
\end{equation}

Write \(a=d(Q,F)\), \(b=d(Q,G)\), \(c=d(F,G)\).
One must allow a single zero side here, since the quotient
by distance zero has yet to be constructed. In the argument
of \cite[proof of Proposition~9.3, p.~44]{OpenAICircuit2026},
the choice \(t=a/(a+b)\) then gives only \(0\le0\).
If \(a,b>0\), use \(t=a/(a+b)\) and nonnegativity
of the left side to obtain
\[
 0\le ab-\frac{ab}{(a+b)^2}c^2,
\]
hence \(c\le a+b\). If \(a=0<b\), use an
arbitrary \(0<t<1\), divide by \(t\), and
let \(t\downarrow0\), giving \(c\le b\).
The case \(b=0<a\) follows with \(t\uparrow1\).
If both vanish, \(t=1/2\) gives \(c=0\).
Thus the triangle inequality holds also at
all zero-distance endpoints, and the metric
quotient is well defined.

The shared grid gives
\(d(F_t,F_u)=|t-u|d(F,G)\).
The squared-distance inequality
\eqref{eq:filtration-cn}, with these geodesics,
gives the comparison-triangle condition by the
two-edge calculation in the proof of
Theorem~\ref{thm:geom-catzero}.
It also gives convexity of distance along
geodesics. Geodesics and this inequality pass
to the completion, which is therefore
Hadamard. Dilation is a homothety directly
from the joint laws.

For \(a>0\), the triangle inequality gives
\[
 |d(F,aQ)-d(G,aQ)|\le d(F,G).
\]
Multiply by the sum of the two distances
and divide by \(2a\). The difference of their
squares is
\(\|F\|^2-\|G\|^2-2a(\langle F,Q\rangle-
\langle G,Q\rangle)\), while each distance
divided by \(a\) tends to \(\|Q\|\).
Letting \(a\to\infty\) proves
\eqref{eq:filtration-pairing-lipschitz}.
The same estimate extends the pairing
continuously to the completion.
\end{proof}

There is also a precise extension to unbounded
filtrations. Let the decreasing family
\(F_{>a}\) have tail dimensions of a real
probability law with finite second moment.
Truncate its levels and replace them by a
finite grid. Any two such approximations
belong to their combined chain, so their
metric distance is exactly the ordinary
\(L^2\) distance between the two truncation
and discretization functions of that one
real random variable. They form a Cauchy
sequence and define an element of the
completion.

For two such families, intersections of
strict thresholds still give the joint
upper tails. To justify this without assuming
a joint realization beforehand, use the
finite discretizations, whose laws are
probability measures on \(\mathbb R^2\).
Their marginals are tight. Passing to limits
on bounded grids gives a probability measure.
Modularity bounds a change of an intersection
dimension by the corresponding change of
one marginal tail. This gives right continuity
at every strict threshold and identifies
all the limiting rectangle masses.
These masses uniquely determine the law.
The finite second moments, or equivalently
the \(L^2\) convergence of the two
discretizations, identify its product
integral with the continuous pairing.

For a site \(y\), put \(F(y)_{>a}=U_{y,-a}\).
The marginal laws will be computed explicitly
below and have finite second moments.
The tip formula gives \(F(0)=0\), and the
equivalence of dilated labels gives
\(F(ty)=tF(y)\).

\subsection{Insertion of indicators}

Write \(F+G\) for twice their metric midpoint.
On their joint grid this is the function
\((f,g)\mapsto f+g\). Associativity can fail already for the
three lines \(A,B,C\) with normalized ordinary dimension
above. The sum of any two of their indicators is the constant
\(1\), so the two bracketings of the ordered triple give
\(1+1_C\) and \(1+1_A\), at distance one. The operation is
\(1\)-Lipschitz in each argument, because
midpoint interpolation is \(1/2\)-Lipschitz
in each argument and dilation doubles distance.
Constant shifts add as ordinary constants.

Given events \(H_1,\ldots,H_N\) in a prescribed
order, define
\[
       V_0=0,\qquad V_i=V_{i-1}+1_{H_i}.
\]
The final \(V_N\) is a nonnegative integer-valued
filtration. If \(D_j\) is the old threshold
at integer level \(j\ge1\), with \(D_0=X\),
the update is the exact universal identity
\begin{equation}
 \label{eq:filtration-threshold-update}
        D_j^{\rm new}=D_j+(H_i\cap D_{j-1}).
\end{equation}
Indeed, on the two-filtration grid the
inequality \(v+1_H\ge j\) holds either on
the old threshold or on the preceding
threshold intersected with \(H\).
In particular,
\[
        \sum_{j=1}^b\dim_*D_j
                  =\mathbb E\min(b,V_N).
\]

\begin{lemma}[Specializing a matrix of subspace expressions]
\label{lem:subspace-specialization}
Let \(B(t)\) be a polynomial scalar matrix of
degree at most an integer \(\beta\ge0\), and let \(T\) be
a fixed subspace expression. For any distinct
\(a_1,\ldots,a_q\in K\), \(q>\beta\),
\begin{equation}
 \label{eq:subspace-specialization}
 \sum_{i=1}^q\dim_*B(a_i)T
             \ge(q-\beta)\dim_*B(0)T .
\end{equation}
Consequently, for every \(\eta>0\), all but
finitely many \(a\) have
\(\dim_*B(a)T\ge\dim_*B(0)T-\eta\).
The latter conclusion also holds for a
rational matrix regular at zero.
\end{lemma}
\paragraph{Proof outline.}
Evaluate a polynomial vector with coefficients in the fixed subspace at the chosen parameters. Interpolation identifies its coefficient image, whose initial blocks form a triangular map with the required diagonal image. Rank--nullity gives the dimension estimate and bounds the number of exceptional specializations.

\begin{proof}
Take \(q-\beta\) independent inputs from \(T\)
as the coefficients of a vector polynomial
\(p(t)\) of degree less than \(q-\beta\).
The output polynomial \(B(t)p(t)\) has degree
less than \(q\). Evaluation at the \(a_i\)
has image contained in
\(\bigoplus_i B(a_i)T\). Scalar interpolation
recovers every coefficient of this polynomial,
so the evaluation image has the same
dimension as its coefficient image.

The first \(q-\beta\) coefficients form a
lower triangular block map with diagonal
block \(B(0)\). Its image has dimension at
least \((q-\beta)\dim_*B(0)T\).
For a proof by induction, project that image
onto its first coefficient, obtaining
\(B(0)T\). The kernel contains the image
formed with the first input zero, which is
a shifted lower triangular map with one
fewer input. Rank--nullity and induction
give the assertion. Projecting the full
coefficient image onto these first
coefficients cannot increase dimension,
so \eqref{eq:subspace-specialization} follows.

Put \(R=\dim_*B(0)T\). If \(q>\beta\)
distinct parameters each have dimension
less than \(R-\eta\), the inequality gives
\(q(R-\eta)>(q-\beta)R\), hence
\(q<\beta R/\eta\).
An infinite bad set would permit arbitrarily
large \(q\), a contradiction. For a rational
matrix regular at zero, multiply by a
common denominator nonzero at zero.
At every parameter where it is nonzero
this scalar multiplication leaves the
image unchanged. Exclude its finitely
many zeros and apply the polynomial result.
\end{proof}

\begin{lemma}[Insertion along a spanning column curve]
\label{lem:filtration-curve-insertion}
Let \(v(t)\in K(t)^b\) be regular at zero,
with Taylor coefficients spanning \(K^b\).
In order of their exponents, retain those
coefficients which increase the span.
Call the resulting basis \(e_1,\ldots,e_b\).
For events \(H_1,\ldots,H_N\), let \(D_j\)
be the thresholds after inserting them
in that order. For every fixed subspace
expression \(U\subseteq X^b\) and every
\(\varepsilon>0\), there exist parameters
\(t_1,\ldots,t_N\) such that
\begin{equation}
 \label{eq:filtration-curve-bound}
 \dim_*\left(U+\sum_i v(t_i)H_i\right)
 \ge
 \dim_*\left(U+\sum_{j=1}^b e_jD_j\right)
       -\varepsilon.
\end{equation}
One tuple meets any finite list of these
tests, with the same curve and insertion
order, and may be required to lie in any
specified nonempty principal open subset
of \(K^N\). Poles and equal parameters
can be excluded there.
For \(v(t)=(1,t,\ldots,t^{b-1})^{\mathsf T}\)
and \(U=0\), the lower bound is
\(\mathbb E\min(b,V_N)-\varepsilon\).
\end{lemma}
For the last event, subtract successive Taylor prefixes from the column
curve. Their normalized remainders specialize to the retained basis
vectors and insert exactly the updated thresholds. Specialization
chooses the last parameter, and induction chooses the others while
avoiding the prescribed polynomial exclusions.
\begin{proof}
Proceed by induction on \(N\). The case
\(N=0\) is immediate.
Let \(L_j\) be the thresholds before the
last insertion and \(L_0=X\).
Write
\[
      v(t)=\sum_{h\ge0}c_h t^h,\qquad e_j=c_{h_j}.
\]
For the last event \(H=H_N\), start with
\[
       U+v(t)H+\sum_j e_jL_j.
\]
To this presentation add, for every \(j\),
an independent input from \(H\cap L_{j-1}\)
along the rational column
\[
 w_j(t)=t^{-h_j}
          \left(v(t)-\sum_{h<h_j}c_h t^h\right).
\]
It is regular at zero and satisfies
\(w_j(0)=e_j\).
Every coefficient in the subtracted prefix
is in \(\operatorname{span}(e_1,\ldots,e_{j-1})\).
Since \(L_{j-1}\subseteq L_i\) for \(i<j\),
the added column image is already contained
in the old image for every nonzero regular
\(t\). Indeed, use \(v(t)H\) and cancel its prefix
using the \(e_iL_i\). Conversely, the original
presentation is part of the enlarged one.
Thus their images agree away from finitely
many excluded parameters.

At zero the added inputs give
\(e_j(H\cap L_{j-1})\). Together with
\(e_jL_j\), they contain every updated
threshold in
\eqref{eq:filtration-threshold-update}.
Apply Lemma~\ref{lem:subspace-specialization}
to the direct sum of all the fixed input
expressions, including the added inputs.
All but finitely many choices of \(t_N\)
give the desired comparison between
\[
 U+v(t_N)H_N+\sum_j e_jL_j
       \quad\text{and}\quad
 U+\sum_j e_jD_j
\]
with error \(\varepsilon/N\).
Choose \(t_N\) simultaneously good for all
the finitely many tests.

If a nonzero polynomial specifies the
required principal open, regard it as
a polynomial in the remaining \(N-1\)
variables. At least one of its coefficients
is a nonzero polynomial in \(t_N\).
Avoid its finitely many roots, so the
remaining slice is nonempty.
The field \(K\) is infinite, and hence a
choice avoiding every finite exclusion
exists. Use induction on the first
\(N-1\) events, with fixed part
\(U+v(t_N)H_N\), the sliced principal
open, and error \((N-1)\varepsilon/N\).
The inequalities add to
\eqref{eq:filtration-curve-bound}.
Distinctness and denominator factors
may be included in the original defining
polynomial of the principal open.

For the Vandermonde curve the retained
basis is the standard basis of \(K^b\).
The spaces \(e_jD_j\) occupy complementary
coordinates, so their dimensions add.
The asserted truncated-mean formula now
follows from the preceding insertion identity.
\end{proof}

\section{An exterior tensor close to its star bound}
\label{sec:exterior-near-star}

For \(d\) centered unit sites and \(q\) midpoint biases per
site the loss in \cite[Theorem~8.1, p.~37]{OpenAICircuit2026}
is \(O(M(1+d/q)\ln(dq))\). We reduce it to \(O(M(1+d/q))\)
without a joint law of three filtrations. A single replacement
in the insertion order will control the fourth moment of the
final filtration.

\begin{lemma}[Recovering value and comparing site filtrations]
\label{lem:exterior-recovery-logistic}
For a spanning supplier list \(L\) in an
\(e\)-dimensional space, write
\(r_s=r_E(L-s)\). Then
\begin{equation}
 \label{eq:exterior-value-recovery}
 \lambda_E(L)=\int_0^\infty r_s\,ds
                  -\int_{-\infty}^0(e-r_s)\,ds .
\end{equation}
The site filtration \(F(y)\) has mean zero and,
for \(\|y\|>0\), strict tail
\[
       \Pr(F(y)>a)=\frac1{1+e^{a/\|y\|}}.
\]
At the tip it is the constant zero filtration.
For two sites the difference in their joint law
is logistic with scale \(d(y,z)\), and is zero
almost surely when \(y=z\). In particular,
\[
 d(F(y),F(z))=\sigma\,d(y,z),\qquad
 \sigma^2=\int_{\mathbb R}
             t^2\frac{e^t}{(1+e^t)^2}\,dt\in(0,\infty).
\]
If unit sites \(y_1,\ldots,y_d\) have uniform
barycenter at zero, then for every filtration \(Q\)
in the completed space,
\begin{equation}
 \label{eq:site-filtration-center}
           \sum_{i=1}^d\langle Q,F(y_i)\rangle\le0 .
\end{equation}
\end{lemma}

These are the recovery and two-point formulas of
\cite[Sections~10.1--10.2, pp.~46--47]{OpenAICircuit2026}.
For the integral, \(\lambda'_{L,+}(s)=e-r_s\).
At low bias send the selected root vectors to ordinary
suppliers containing them, using a basis chosen from their
union. With \(T=\max_i|\theta_i|\) and \(D\) the diagonal
rate including the tip, the \(\binom{\ell e}{p}\) choices at
root degree \(p\) give
\(0\le\lambda_L(s)-\lambda_E(L)\le eA(D,s+T)\to0\)
as \(s\to-\infty\). At high bias the star estimate gives
\(0\le\lambda_L(s)-es\le\sum_i(\dim A_i)A(\|y_i\|,\theta_i-s)\to0\).
Integrating the derivative on each side of zero proves the formula.

Take \(E=K\). At \(y,z\) with biases \(t,s\), complementary
degrees \(p,\ell-p\) give a perfect pairing of dimension
\(\binom{\ell}{p}\). Maximizing its entropy limit gives the
value \(s+A(d(y,z),t-s)\). With \(z=0\) and \(t=-a\),
one minus the right derivative in \(s\) at zero is the stated
strict tail of \(F(y)\). This gives finite second moments and
mean zero before we use the completed space.

Now take biases \(t,0\) at arbitrary \(y,z\). At each threshold
the rank is the dimension of the sum of the two threshold spaces.
By modularity this is the upper tail of
\(\max(F(y)+t,F(z))\) in the pair law. Integrating gives its
expectation. Subtracting \(\mathbb E F(z)=0\) yields
\[
 \mathbb E(F(y)-F(z)+t)_+=A(d(y,z),t).
\]
Its right derivative is \(\Pr(F(y)-F(z)\ge-t)\), accounting
also for the coincident case. Thus the image of the complete
cone is closed and convex in the completed filtration space,
since a scaled isometry takes geodesics to geodesics.
Projection onto it preserves the barycenter. Comparing squared
distances to \(aQ\) and to zero, dividing by \(2a\) and
letting \(a\downarrow0\) gives \eqref{eq:site-filtration-center}.

\begin{theorem}[Exterior loss on a cone without the logarithmic factor]
\label{thm:exterior-near-star}
Let \(d,q\) be positive integers, \(N=dq\) even,
\(M\ge100\ln N\), and \(x_1,\ldots,x_d\) unit points
with uniform barycenter zero in a Hadamard cone with
homogeneous spectral prices over an algebraically closed field.
Give each site \(q\) columns, with biases
\(\theta_j=-M+(2j-1)M/q\), \(1\le j\le q\).
There is an \((N/2)\times N\) Vandermonde matrix \(C\)
with distinct parameters such that
\begin{equation}
 \label{eq:exterior-near-star}
 0\le d\sum_{j=1}^q A(1,\theta_j)-\lambda(C;x,\theta)
      \le C_0 M(1+N/q^2),
\end{equation}
where \(C_0\) is absolute.
\end{theorem}

\paragraph{Proof outline.}
In \cite[Section~10.3, pp.~48--49]{OpenAICircuit2026} the
second moment pays the same bound on each dyadic interval.
We use the fourth moment instead. Exchanging a single earlier
slot moves every insertion threshold by at most one. This
lets us compare the \emph{cubes} of the old and new insertions
using only the two-filtration laws. Their fourth moments
then give a summable bound over the intervals.

\begin{proof}
Put \(b=N/2\), and for this proof index slots by \(i\in[N]\),
repeating the sites and biases accordingly. At threshold \(s\)
let
\[
  H_i(s)=\{F(x_i)>s-\theta_i\},\qquad
  p_i(s)=\dim_*H_i(s)=1/(1+e^{s-\theta_i}).
\]
Write \(r_s(C)\) for the dimension of the image of
\(\bigoplus_i H_i(s)\) under the column map. By
\eqref{eq:subspace-dimension} this is the threshold rank.
Since \(\int_0^\infty p_i(s)\,ds=A(1,\theta_i)\), the loss
in \eqref{eq:exterior-near-star} is
\begin{equation}\label{eq:near-star-deficit}
 \int_0^\infty K_+(s)\,ds+\int_{-\infty}^0 K_-(s)\,ds,
 \quad
 K_+(s)=\sum_i p_i(s)-r_s(C),\quad K_-(s)=b-r_s(C).
\end{equation}
On the positive side \(K_+\) is the kernel dimension on a
decreasing domain. On the negative side \(K_-\) is the codimension
of the image. Both are nonnegative and decrease away from zero.

\smallskip\noindent\emph{Testing the mean.}
Fix \(|s|\le M/2\). Put \(c_s=1/2-s/(2M)\) and
\(X_i=1_{H_i(s)}-c_s\). For any finite filtration \(Q\)
and a uniform slot \(I\),
\begin{equation}\label{eq:near-star-indicator-mean}
 \mathbb E_I\langle Q,X_I\rangle
 \ \le\ \frac{1}{2q}\mathbb E|Q|+O(N^{-10})\|Q\|.
\end{equation}
In the pair law of \(Q\) and a site value \(f=F(x)\), average
first over the \(q\) biases at that site. The centered step
average differs from
\([c_s+f/(2M)]_{[0,1]}-c_s\) by at most \(1/(2q)\),
including at a tied midpoint. Clipping changes \(f/(2M)\)
only for \(|f|>M/2\), with error at most \(|f|/(2M)\).
The logistic tail \(2/(1+e^t)\) for \(|f|>t\) bounds the
\(L^2\) error by \(O(e^{-M/4})\). Apply Cauchy--Schwarz
to this error, and \eqref{eq:site-filtration-center} to the
remaining linear term averaged over sites. Keeping the
\(L^1\) norm in the midpoint term will avoid a sixth moment.

\smallskip\noindent\emph{A single replacement.}
In any given order, let \(V_j\) be the insertion of the first
\(j\) uncentered indicators and \(Z_j=V_j-jc_s\). Replacing
one of those \(j\) events by any other gives \(V'_j\) with
\[
                |V_j-V'_j|\le1
        \quad\text{in their two-filtration law}.
\]
Indeed, at the changed step both filtrations lie between the
same old filtration and its translate by one, in the order of
inclusion of upper thresholds. The update
\eqref{eq:filtration-threshold-update} is monotone for this
order and commutes with integer translation. It preserves
both inequalities \(V\le V'+1\), \(V'\le V+1\) at each
subsequent step. In the pair law the inequalities hold almost
surely, by \eqref{eq:filtration-pair-law}. They also hold
after subtracting \(jc_s\) from both sides.

Cubing is increasing, so \(Z_j^3\) is a filtration. For a
fixed pair of such histories we obtain
\begin{equation}\label{eq:cube-distance}
 d(Z_j^3,(Z'_j)^3)^2
 \le \frac92\big(\mathbb E Z_j^4+\mathbb E (Z'_j)^4\big).
\end{equation}
This follows from \(|u^3-v^3|\le(3/2)|u-v|(u^2+v^2)\).
Here and below ordinary moments refer to laws of real values.
No filtration with levels \(u^4\) is needed.

\smallskip\noindent\emph{Exchange and fourth moment.}
Take a uniform permutation \(\pi\) and let
\(a_j=(\mathbb E_\pi\mathbb E Z_j^4)^{1/4}\).
At step \(j\) draw a uniform slot \(I\) independently of \(\pi\)
and interchange it with the slot at \(j\). The new permutation
is uniform, and its prefix of length \(j-1\) has at most one
replacement. Use primes for this prefix. Then
\begin{align*}
 \mathbb E_\pi\langle Z_{j-1}^3,X_{\pi(j)}\rangle
 &=\mathbb E_{\pi,I}\langle (Z'_{j-1})^3,X_I\rangle\\
 &\le \mathbb E_{\pi,I}\langle Z_{j-1}^3,X_I\rangle+3a_{j-1}^2\\
 &\le \frac{a_{j-1}^3}{2q}+3a_{j-1}^2+O(N^{-7}).
\end{align*}
For the first inequality use
\eqref{eq:filtration-pairing-lipschitz},
\(\|X_I\|\le1\) and \eqref{eq:cube-distance}.
For the second use independence for the old prefix,
\eqref{eq:near-star-indicator-mean}, H\"older's inequality and
\(|Z_{j-1}|\le N\). In the law of \(Z_{j-1},X_{\pi(j)}\)
expand the fourth power of their sum. Its linear term in
\(X_{\pi(j)}\) is four times the pairing just bounded. Since
\(|X_{\pi(j)}|\le1\), the remaining increment is at most
\(6 Z_{j-1}^2+4|Z_{j-1}|+1\). Thus
\[
 a_j^4\le a_{j-1}^4+C(1+a_{j-1}^2+a_{j-1}^3/q).
\]
Summing to a maximizing index, the maximum \(A_*\) satisfies
\(A_*^4\le CN(1+A_*^2+A_*^3/q)\). Taking the largest term
on the right gives
\begin{equation}\label{eq:fourth-insertion}
             A_*\le C'(\sqrt N+N/q)=C'R .
\end{equation}

\smallskip\noindent\emph{One matrix for all thresholds.}
For each permutation choose a single Vandermonde matrix
\(C_\pi\) by Lemma~\ref{lem:filtration-curve-insertion},
with error one, distinct parameters, and tests at
\(s=0,\ \pm M2^{-j}\), \(1\le j\le\lceil\log_2N\rceil\).
At these points \(r_s(C_\pi)\ge\mathbb E\min(b,V_N)-1\).
Since \(\mathbb EV_N=\sum_i p_i(s)\) and \(V_N=Z_N+Nc_s\),
the appropriate deficit at a nonzero test is bounded by
\[
 1+\mathbb E\big(\operatorname{sgn}(s)Z_N-N|s|/(2M)\big)_+ .
\]
The two deficits at zero are bounded by \(1+\mathbb E|Z_N|\).
Use \((z-v)_+\le \min(|z|,|z|^4/v^3)\) for \(v>0\).
Averaging over the permutation gives at every nonzero test
\[
    \mathbb E_\pi K_\pm(s)
     \le 1+C\min\left(R,\frac{R^4 M^3}{N^3 |s|^3}\right).
\]
On each dyadic interval the nearer endpoint bounds the
integrand, and its distance to zero is at least half the
distance of any point of that interval. Between zero and
the first test use the zero bound, since the first test has
distance at most \(M/N\). From \(M/2\) to \(2M\) use the
\(M/2\) test. Hence the expected integral on \([-2M,2M]\)
is at most a constant times
\[
  M+R\int_0^\infty \min\{1,(RM/(Ns))^3\}\,ds
     = M+\frac{3MR^2}{2N}=O\big(M(1+N/q^2)\big).
\]
Beyond \(2M\) bound the kernel by \(\sum_i p_i(s)\).
Below \(-2M\) the images on any column basis form a direct
sum, so the codimension is at most
\(\sum_{i\text{ in basis}}(1-p_i(s))\).
The remaining integrals are \(O(Ne^{-M})\).
Some permutation attains at most the average deficit, proving
\eqref{eq:exterior-near-star}.
\end{proof}

\section{Scored exterior tensors on a Euclidean flat}
\label{sec:scored-exterior-flat}

On a whole Euclidean spectral flat the midpoint construction
at \(d\) centered unit sites with \(dq\) even and
\(M>0\) has loss at most \(dM/(8q)+4dq\ln(1+e^{-M})\) for
\emph{every} choice of distinct Vandermonde parameters.
Only the uniformity of the column matroid is needed. A single
random linear functional supplies the shifts at all sites.
For centered sites they sum to zero in every realization,
before taking expectations.

For the scored-exterior formula and its finite-length
estimate we use OpenAI
\cite[Theorem~B.1, Lemma~B.2 and Sections~B.1--B.5, pp.~97--103]{OpenAIArithmeticTensorGeometry2026}.
The weighted-basis step is Edmonds's greedy theorem
\cite[(17)--(28), pp.~130--131]{Edmonds1971Read}.
The supporting-measure step adapts the method of
Bryant and Tupper
\cite[Theorems~5 and~7]{BryantTupper2026Read}.
The whole Euclidean systems used here exist over every field
by Theorem~\ref{thm:finite-dimensional-flats-reconstructed}.
Theorem~\ref{thm:hilbert-prices-reconstructed} also supplies
a homogeneous compatible system on every \(\mathbb R^D\).

The probability law appearing below is the spherical logistic law.
Andrews--Mallows \cite[Section~4.3, pp.~101--102]{AndrewsMallows1974Read}
give the scalar normal-mixture representation. Arnold
\cite[equations~(1.20)--(1.21) and~(3.12)--(3.14), pp.~18--20]{Arnold1996LogisticRead}
constructs the joint law in every dimension. In that construction,
\(Z_D=2VG_D\), where \(G_D\) is a standard Gaussian vector and the
independent common scalar \(V\) has the Kolmogorov distribution.
Volodin \cite[pp.~202--205]{Volodin1999LogisticRead} studies the
corresponding spherical densities. The supporting-measure argument
of that appendix identifies the measure supplied by spectral prices with this law.

Let \(K\) be a field and let
\(v_1,\ldots,v_s\) span \(E=K^r\), with \(s\ge1\).
At input \(i\) use \(\bigwedge K^n\), whose basis is indexed
by subsets \(S_i\subseteq[n]\).  Write
\(\Omega_n(C;\mathbf k)\) for the tensor with coefficient
\[
 \det(v_i\otimes e_j:\ 1\le i\le s,\ j\in S_i)
\]
in the order \((i,j)\), restricted to \(|S_i|=k_i\).
The coefficient is zero unless \(\sum_i k_i=rn\).
Here \(C\) is the matrix with columns \(v_i\). This is the
exterior tensor of Section~\ref{sec:exterior-dimension} with the
supplier map \(K\to E\), \(1\mapsto v_i\), at input \(i\).
It sends the generator of color \(j\) to \(v_i\otimes e_j\),
so a zero column can only occur with degree zero in a nonzero sector.
The determinant retains the sign of this ordered substitution.

Place the inputs at \(x_i\in\mathbb R^D\) in a whole
Euclidean spectral flat.  Use natural-log price
\[
 \mathcal H_x(T)=(\ln2)H_x(T),\qquad
 \Delta_x=W(\operatorname{conv}\{x_1,\ldots,x_s\}).
\]
Thus a wire of dimension \(a\) and length \(l\) has price
\(l\ln a\).  The ordinary sum of \(m\) tensors has price at
most their largest price plus \(\Delta_x\ln m\), by the
local map identifying the blocks of their direct sum.
For scores \(\theta_i\in\mathbb R\), put
\[
 M_n(C;x,\theta)=
 \max_{\Omega_n(C;\mathbf k)\ne0}
 \left(\mathcal H_x(\Omega_n(C;\mathbf k))
                  +\sum_i\theta_i k_i\right).
\]
As for the supplier value, put
\[
 \lambda(C;x,\theta)=\sup_{n\ge1}\frac{M_n(C;x,\theta)}n.
\]
The determinant map above identifies this definition with
\eqref{eq:exterior-value-definition} on its homogeneous domain.
Here it also defines the value for every ordinary flat system
over the stated coefficient field.

\begin{theorem}[The weighted-basis formula]
\label{thm:scored-exterior-flat}
For every \(D\ge1\) there is a rotationally invariant Borel
probability law on \(\mathbb R^D\), represented by \(Z_D\),
such that
\[
 \Pr(\langle u,Z_D\rangle>a)=\frac1{1+e^a}
 \quad\text{for every unit vector }u.
\]
This law is unique and has finite first moment.
For \(D=0\), put \(Z_0=0\).
For every spanning column list, every placement in the flat,
and every score list,
\begin{equation}
 \label{eq:scored-basis-value}
 \lambda(C;x,\theta)
 =\lim_{n\to\infty}\frac{M_n(C;x,\theta)}n
 =\mathbb E\max_{B\text{ a column basis}}
       \sum_{i\in B}\bigl(\theta_i+\langle x_i,Z_D\rangle\bigr).
\end{equation}
The same \(Z_D\) is used for every column in the maximum.
For every integer \(n\ge1\),
\begin{equation}
 \label{eq:scored-basis-finite-error}
 0\le n\lambda(C;x,\theta)-M_n(C;x,\theta)
                \le s\Delta_x\ln(n+1).
\end{equation}
The formula holds over every coefficient field \(K\).
\end{theorem}

This is \cite[Theorem~B.1, equations (B.1)--(B.2), p.~97]{OpenAIArithmeticTensorGeometry2026}.
The shared functional is crucial. A separate logistic variable
at each site would reproduce the one-site values and would
lose the centering identity. The finite cost arises because
there are at most \((n+1)^s\) degree vectors per block. The
hemisphere representation and the common zonotope in
\cite[Lemmas~B.2--B.5 and Proposition~B.6, pp.~98--103]{OpenAIArithmeticTensorGeometry2026}
identify the limiting value for the whole column list.

For the threshold version used below, fix one realization of
\(Z_D\), put \(h_i=\theta_i+\langle x_i,Z_D\rangle\) and let
\(h_*=\min_i h_i\). Then the maximum basis weight is
\begin{equation}\label{eq:scored-rank-integral}
    r h_*+\int_{h_*}^{\max_i h_i}
      \dim\operatorname{span}\{v_i:h_i\ge a\}\,da .
\end{equation}
Indeed, scan the columns in decreasing order, keeping exactly
those that increase rank. At each threshold the selected
columns above it span all columns above it. This simultaneously
maximizes every count, and the term \(r h_*\) covers negative
weights.

\subsection{Rounding the column counts on a flat}

\begin{corollary}[Midpoint biases on a flat]
\label{cor:flat-vandermonde-star}
Let \(x_1,\ldots,x_d\) be unit vectors in \(\mathbb R^D\)
with \(\sum_i x_i=0\). Let \(N=dq\ge2\) be even, \(M>0\),
and \(\theta_j=-M+(2j-1)M/q\), \(1\le j\le q\).
Over any field let \(C\) be an \((N/2)\times N\) matrix such
that every \(N/2\) columns form a basis, with \(q\) columns
at each site. This includes all Vandermonde matrices with
distinct parameters over fields with at least \(N\) elements.
Then
\begin{equation}\label{eq:flat-vandermonde-star}
 0\le \sum_{i,j}\ln(1+e^{\theta_j})-\lambda(C;x,\theta)
 \le \frac{dM}{8q}+4N\ln(1+e^{-M}).
\end{equation}
For the unnormalized maximum at length \(n\), multiply the
right side by \(n\) and add \(N W(\{x_i\})\ln(n+1)\).
When \(q\) is even the right side of
\eqref{eq:flat-vandermonde-star} can also be replaced by
\(d/\sinh(M/q)\), even without the centering hypothesis.
\end{corollary}

\paragraph{Proof outline.}
The common random linear functional gives one shift to all
columns at a site. With a fixed number of columns selected
there, the best possible score is a quadratic in that number.
Centering makes the real maximizers add up to exactly the
required basis size. We round them jointly and charge only
the difference from independent integer rounding.

\begin{proof}
Put \(b=N/2\), \(u_i=\langle x_i,Z_D\rangle\) and
\(w_{ij}=u_i+\theta_j\).
Theorem~\ref{thm:scored-exterior-flat} takes the largest \(b\)
weights, since all \(b\)-subsets are bases. Each \(u_i\) is
standard logistic, so
\(\mathbb E(w_{ij})_+=\ln(1+e^{\theta_j})\).
The pointwise loss is therefore
\[
 D(u)=\sum_{i,j}(w_{ij})_+-\max_{|B|=b}\sum_{(i,j)\in B}w_{ij}
     =\min_{|B|=b}
     \left(\sum_{(i,j)\notin B}(w_{ij})_+
                     +\sum_{(i,j)\in B}(-w_{ij})_+\right).
\]
In particular it is nonnegative and \(q\)-Lipschitz in the
\(\ell_1\) norm of the shifts.

Suppose first \(|u_i|\le M\) for all \(i\) and \(\sum_i u_i=0\).
The largest \(h\) entries at site \(i\) have sum
\[
 h(M+u_i)-Mh^2/q
      =\frac{M}{q}\big(a_i^2-(h-a_i)^2\big),
 \qquad a_i=\frac q2+\frac{qu_i}{2M}.
\]
Thus \(0\le a_i\le q\), \(\sum_i a_i=b\).
Without the size condition we round each \(a_i\) to a nearest
integer. With the condition, let \(f_i\) be its fractional part.
There is a random vector of zeros and ones of fixed sum
\(\sum_i f_i\) and mean \(f\). Indeed, intersect the unit cube
with that sum hyperplane. Each vertex is integral, since two
fractional coordinates could be varied oppositely and one
fractional coordinate is impossible. Take a convex combination
of the vertices. Adding the integer parts gives counts \(h_i\)
with total \(b\) and mean squared errors \(f_i(1-f_i)\).
The best admissible choice is at least as good as this average.
Consequently
\[
 D(u)\le\frac Mq\sum_i
 \left(f_i(1-f_i)-\min(f_i,1-f_i)^2\right)
 \le \frac{dM}{8q},
\]
since \(t-2t^2\le1/8\) on \(0\le t\le1/2\).
This also handles exact ties.

The constant \(1/8\) is attained for the pointwise estimate.
Take \(d=4,\ q=3\) and let the \(x_i\) be the unit vertices of
a centered regular tetrahedron. At the functional
\((M/2)x_4\), the shifts are \((-1,-1,-1,3)M/6\).
There are five positive entries and the best sixth entry is
\(-M/6\), giving exactly \(dM/(8q)\). This is a fixed
functional, so it makes no sharpness assertion about the
expectation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=0.56cm,font=\small]
\draw[->,ink] (-5.85,0)--(7.7,0) node[right] {\(6w/M\)};
\foreach \t in {-5,-1,0,3,7}{
 \draw[ink] (\t,0.10)--(\t,-.1) node[below] {\(\t\)};}
\draw[dashed,ink!65] (0,.25)--(0,4.7);
\foreach \j in {1,2,3,4}{
 \pgfmathtruncatemacro{\row}{5-\j}
 \node[left,ink] at (-5.86,\row){\(x_{\j}\)};
 \draw[ink!18](-5.65,\row)--(7.5,\row);}
\foreach \y in {2,3,4}{
 \draw[ink,thick] (-5,\y) circle[radius=2.3pt];
 \draw[rust,thick] (-1,\y) circle[radius=2.3pt];
 \fill[teal] (3,\y) circle[radius=2.5pt];}
\draw[rust,thick] (-1,1) circle[radius=2.3pt];
\foreach \t in {3,7}{\fill[teal] (\t,1) circle[radius=2.5pt];}
\end{tikzpicture}
\caption{The twelve weights in the tetrahedral example.
The five filled points are selected. Any one of the four
points at \(-1\) completes the basis. Its cost accounts for
the entire loss in Corollary~\ref{cor:flat-vandermonde-star}
at this functional.}\label{fig:rounding-columns}
\end{figure}

In general \(\sum_i u_i=0\) holds in every realization.
Clip each shift to \([-M,M]\). The absolute value of the sum
after clipping is at most \(E=\sum_i(|u_i|-M)_+\). Move entries of the
sign of that sum toward zero until it vanishes. The total
\(\ell_1\) movement including clipping is at most \(2E\).
As \(\mathbb E(|u_i|-M)_+=2\ln(1+e^{-M})\), the Lipschitz
bound proves \eqref{eq:flat-vandermonde-star}. The finite
estimate follows from \eqref{eq:scored-basis-finite-error}.

If \(q\) is even, selecting the \(q/2\) positive biases at
each site gives a basis without using the shifts. Its expected
loss is
\[
 2d\sum_{j=1}^{q/2}\ln(1+e^{-(2j-1)M/q})
 \le 2d\sum_{j\ge1}e^{-(2j-1)M/q}=d/\sinh(M/q).
\]
\end{proof}

For the binary exterior construction put \(m=\lceil\log_2d\rceil\) and take
\(B=m^3\), \(M=500m\), \(q=\lceil w/m^2\rceil\) and
\(dm\le w\le d^2\). The flat loss multiplied by \(B\)
is at most \((125/2)m^5+o(1)\), since \(d/q\le m\)
and \(N\) grows at most cubically in \(d\).
Theorem~\ref{thm:exterior-near-star} gives \(O(m^5)\)
on a general cone, with the matrix chosen after the sites.
The conversion to ordinary powers in
Section~\ref{sec:binary-exterior-packing} allows a further
\(d\ln2\) for the sign in \eqref{eq:binary-batch-sign}.
In characteristic two the sign is identically one.

Section~\ref{sec:lamp-flat-obstruction} explains why the
general estimate is necessary. For large \(d\) a common
flat cannot carry the simultaneous scores in
\eqref{eq:no-expansion-cut-score}, even with the suppliers
outside that flat. Adding a Hilbert factor for the diagonal
estimate does not change this obstruction.

\section{Diagonal prices on bounded configurations}
\label{sec:bounded-diagonal-prices}

Selecting a summand among \(2^d\) possibilities costs at most
\(d(\ln2)\delta(A)\) at the \(d\) row sites \(A\). For sites
in the unit ball this charge will be \(O(d\sqrt{\ln d})\),
even for the simultaneous lamp placement, whose rows cannot
all lie in a convex Euclidean patch for large \(d\) by
Section~\ref{sec:lamp-flat-obstruction}.
It suffices to compare one row at a time with the same set of
auxiliary sites in an orthogonal Hilbert factor.

Suppose \(\mathcal X_\chi\) admits no uniform expanding
graph family. Its subclass \(\mathcal M\) from
Theorem~\ref{thm:product-subclass} contains a nontrivial
segment, since every regular connected graph satisfies
the required inequality in a one-point space.
Rescale that segment and take pointed limits to obtain
a line. Finite quadratic products give all Euclidean
spaces. Their coordinate embeddings into a pointed
ultralimit, followed by completion of their convex union,
give an isometric copy of \(\ell_2\).
Consequently \(Y\times\ell_2\in\mathcal M\) for every
\(Y\in\mathcal M\).
All finite configurations in this product admit
compatible spectral prices.

We continue to use
\({\cal H}=(\ln2)H\) and
\(\delta(A)={\cal H}(\Delta_A(2))/\ln2\).
We use the estimate of OpenAI
\cite[Lemma~2.2, pp.~8--9]{OpenAICircuit2026}.

\begin{lemma}[The diagonal rate on a convex Euclidean patch]
\label{lem:euclidean-patch-diagonal}
For any spectral prices on a convex Euclidean
patch and any finite nonempty subset \(V\)
of that patch,
\[
 \delta(V)=W(V),\qquad
 W(V)=\sqrt{2\pi}\,\mathbb E\max_{v\in V}\langle G,v\rangle,
\]
where we choose an origin in \(\operatorname{aff}V\)
and \(G\) is standard Gaussian in its finite-dimensional
translation space.
\end{lemma}

For this restriction of the full-space formula, see the proof of
\cite[Lemma~2.2, pp.~8--9]{OpenAICircuit2026}.
Work in the finite-dimensional affine hull of the tuple.
At an interior point of its convex hull the rescaled prices
have full Euclidean limits, so the infinitesimal value is fixed
by Theorem~\ref{thm:mean-width-law-reconstructed}. As the tuple
expands from this point, the increment charged to one vertex
is bounded by its Gaussian contribution on the event that
it maximizes the functional. These events partition the measure
after repeated vertices are identified. Their sum gives the
same bound along the expansion.

\begin{lemma}[The diagonal rate in a ball]
\label{lem:ball-diagonal-rate}
Let \(A\) consist of \(n\ge2\) sites in a
ball of radius \(r\) in a geodesic space
\(Y\), and equip \(Y\times\ell_2\) with
spectral prices. Place the sites at
Hilbert coordinate zero. Then
\begin{equation}
 \label{eq:ball-diagonal-rate}
 \delta(A)\le
 \sqrt{2\pi}\,rn\,
       \phi\!\left(\Phi^{-1}(1-1/n)\right)
           \le C r\sqrt{\ln n},
\end{equation}
where \(\phi,\Phi\) are the standard
normal density and distribution.
\end{lemma}

The calculation in \cite[Lemma~2.2, pp.~8--9]{OpenAICircuit2026}
uses only the patch formula on the product of a radial
segment with a finite-dimensional Hilbert space.
For radius one, a net in an auxiliary ball of radius
\(t/\sqrt j\) in \(j\) orthogonal directions has Gaussian
maximum tending, as the mesh vanishes, to \(t\|G_j\|/\sqrt j\).
This tends in \(L^1\) to \(t\). By submodularity, adding the sites
one at a time costs at most their individual increments over
that net. Thus for \(G\) a scalar standard normal and \(t\ge0\),
\[
 \delta(A)\le\sqrt{2\pi}\left(t+n\mathbb E(G-t)_+\right).
\]
At \(t=\Phi^{-1}(1-1/n)\), the identity
\(\mathbb E(G-t)_+=\phi(t)-t(1-\Phi(t))\)
gives the first bound. Testing \(t=\sqrt{2\ln n}\)
gives the second. Restore the radius by scaling, with the
zero radius case immediate.

\section{Diagonal and exterior tests on the space of flags}
\label{sec:flag-width}

Does the criterion in Theorem~\ref{thm:flag-test} yield a
contradiction by comparing mean widths on different apartments?
The following result gives a limitation of that strategy. We use
the actual filtration on a vector space, without assuming any
spectral prices. The order of the flag weights in the construction
matters, even though its two-site law depends only on distance.

\begin{theorem}[A common extension of the mean widths]
\label{thm:flag-width}
Let \(V\) have dimension \(n\ge1\) over an arbitrary field \(K\).
On all finite nonempty subsets of the real weighted flags on \(V\)
there is a function \(w\) satisfying the following conditions.
\begin{enumerate}
\item On every convex Euclidean patch \(w\) is the normalized
Gaussian mean width of Lemma~\ref{lem:euclidean-patch-diagonal}.
In particular \(w(\{F,G\})=D(F,G)\).
\item It is monotone, homogeneous in the levels, zero on
singletons and submodular on intersecting sets. Adjoining points
of the geodesic convex hull costs zero.
\item It satisfies the full coupled convexity inequality of
Proposition~\ref{prop:spectral-joint-convexity} for diagonal
indices. Moving the sites \(F_i\) to \(G_i\) changes \(w\) by
at most \(\sum_i D(F_i,G_i)\).
\end{enumerate}
Thus these conditions together, even tested throughout the
building, cannot exclude the square root of rank. The function
has a simultaneous extension to the weighted-basis tests of
Theorem~\ref{thm:scored-exterior-flat} over \(K\), specified
in Proposition~\ref{prop:flag-suppliers} below.
\end{theorem}

\paragraph{Proof outline.}
A random coordinate of a weighted flag has the wrong second
moment for \eqref{eq:ordinary-flag-metric} if one simply centers
its levels. We store the missing mean on a second copy, with
opposite sign. Tensor powers then give the Gaussian limit on
each apartment. For flags outside any common apartment, take the
dimension of the sum of the upper spaces, replacing the number
of coordinates in their union. The greedy basis rule makes
this operation compatible with moving many flags at once.

\begin{proof}
For a flag \(F\) represented by levels \(x\) on a basis \(b_i\),
let \(\bar x=n^{-1}\sum_i x_i\). On two copies of \(V\) give the
vectors in that basis the levels
\begin{equation}\label{eq:flag-sign-doubling}
        X_F(i,\epsilon)=\sqrt n\,\bigl(x_i-\bar x+
                              \epsilon\bar x\bigr),
       \qquad 1\le i\le n,\quad \epsilon\in\{1,-1\}.
\end{equation}
The sign indexes two distinct copies in every characteristic.
It changes a real weight. The resulting filtration is intrinsic:
on each copy the levels are increased by a common constant
after positive rescaling. With the uniform law on \(2n\) indices,
\[
 \mathbb E X_F=0,\qquad
 \mathbb E X_F X_G
       =\sum_i x_i y_i
\]
when the basis is adapted to both flags. The two summands in
the last identity before cancellation are
\(\sum_i(x_i-\bar x)(y_i-\bar y)\) and \(n\bar x\bar y\).
In particular \(\mathbb E(X_F-X_G)^2=D(F,G)^2\).

On \(W_N=(V\oplus V)^{\otimes N}\), of dimension \(b_N=(2n)^N\),
assign the product basis the levels of
\[
             X_{F,N}=N^{-1/2}\sum_{\nu=1}^N X_F^{(\nu)} .
\]
Under uniform counting the terms use independent coordinates.
The upper space at a threshold is the sum of tensor products
of upper spaces whose levels have normalized sum at least the
threshold, as is seen on a product basis. Thus the new filtration
is basis independent. For a finite nonempty list \(S\) put
\[
       r_{S,N}(t)=b_N^{-1}
           \dim\sum_{F\in S}\{X_{F,N}>t\},
\]
where braces denote a strict upper subspace. Define
\begin{equation}\label{eq:flag-width-raw}
 \frac{w_N(S)}{\sqrt{2\pi}}=
        \int_{\mathbb R}
             \bigl(r_{S,N}(t)-\mathbf1_{\{t<0\}}\bigr)\,dt .
\end{equation}
These integrals have bounded support for fixed data. The right
side is the maximum total weight of a basis chosen from the
listed weighted bases, divided by \(b_N\). Indeed, select in
descending order, skipping dependent vectors. The selected
vectors above each threshold span all those available above
it, proving optimality by integration, also for negative weights.
This is the greedy rule used in \eqref{eq:scored-rank-integral}.

Increasing the list increases every rank. Submodularity follows
by applying the dimension formula at each \(t\), since the
sum for the common list lies in the intersection of the sums.
Duplicates have no effect. A singleton has value zero by centering,
and common positive dilation scales the integral. For geodesic
interpolation choose, separately for each moving index, a
basis adapted to its two endpoint flags. Its product basis
then works all along the segment, with each weight affine in
the segment parameter. Take a maximizing basis for the
interpolated list. Under any coupled law of endpoint choices
it remains a basis, with expected weight equal to its interpolated
weight. Allowing reoptimization at each outcome proves coupled
convexity. In particular any point obtained by successive
geodesic interpolation of old sites can be added for free.

For a pair the common basis gives
\[
 w_N(\{F,G\})=\sqrt{\pi/2}\,\mathbb E|X_{F,N}-X_{G,N}|
                \le\sqrt{\pi/2}\,D(F,G).
\]
By repeatedly adding a pair meeting the current set, submodularity
bounds \(w_N\) by the sum of these pair bounds along any spanning
tree. Take a simultaneous cluster value \(w\) for all finite
lists as \(N\to\infty\), for instance along one free ultrafilter.
All the preceding inequalities pass to this choice.

\smallskip\noindent\textit{The limit on an apartment.}
In one basis the right side of \eqref{eq:flag-width-raw}
is the expectation of the maximum of the \(X_{F,N}\).
The joint law there is that of a normalized sum of bounded
centered vectors with covariance the Gram matrix of the level
vectors. Its expected maximum tends to that of the corresponding
Gaussian vector. We give the replacement argument since it
also applies to the weighted-basis maximum below. This is the
vector form of the Lindeberg method, compare Chatterjee
\cite[Theorem~1.1 and its proof, pp.~2, 10--11]{Chatterjee2005}.
For a Lipschitz test \(f\) on the fixed coordinate space, convolve
it with a Gaussian of standard deviation \(\varepsilon\), at
uniform error at most
\(\varepsilon\operatorname{Lip}(f)\mathbb E\|Z\|\) for standard
\(Z\). Its third derivatives are bounded by a constant times
\(\operatorname{Lip}(f)/\varepsilon^2\), by differentiating the
density and subtracting the constant \(f(x)\) under that integral.
Replace one summand \(X\) at a time by an independent centered
Gaussian \(Y\) with matching covariance. In Taylor expansion about
the sum of the remaining terms, the first two moments cancel.
The summed error is bounded by a fixed constant times
\[
   \frac{\operatorname{Lip}(f)}
        {\varepsilon^2\sqrt N}
   \big(\mathbb E\|X\|^3+\mathbb E\|Y\|^3\big).
\]
Let \(N\to\infty\), then \(\varepsilon\downarrow0\).
No invertibility of the covariance was used.
This proves the Gaussian formula on an apartment. It gives the
exact pair value since any two flags admit a common basis.
Adding pairs and then deleting sites now gives the claimed
transport estimate and continuity.

\smallskip\noindent\textit{Convex Euclidean patches.}
The flag space with \eqref{eq:ordinary-flag-metric} is the
vectorial building of \(\operatorname{GL}(V)\) with the metric
from its defining representation
\cite[Section~4.2, especially Remark~93, p.~88]{CornutBuildings}.
This is a complete Euclidean building, including the line of
constant levels. Completeness can be seen directly. The ordered
level vectors of a Cauchy sequence are Cauchy, since sorting
minimizes squared matching cost. Across any positive gap in
their limiting vector, the corresponding step subspace is
eventually constant: a mismatch in a common adapted basis
would cost at least half the gap in distance. The limiting
weights on these stabilized steps give the limit flag.

By Appenzeller, H\'ebert and Lytchak
\cite[Theorem~1.1, p.~1, and Section~2, p.~3]{AHL2026} the
patch is contained in an apartment of the maximal system,
that is, a full isometric copy of \(\mathbb R^n\). To check
the basis convention, consider such a copy \(A\). A point with
a maximal number of levels in \(A\) has all levels distinct:
in a ball smaller than one third of the least gap, old blocks
cannot meet and no block can split by maximality. Thus all flags
there have the same chain of subspaces. If the number of blocks
were less than \(n\), this ball would embed in a lower-dimensional
Euclidean space, impossible by the rank of the Gram matrix of
\(n\) orthogonal displacements. In the case of one block the
same argument uses any ball.

Let \(F\) be such a regular point, with levels
\(x_1>\cdots>x_n\). Locally \(A\) therefore contains all small
changes of these weights on the given chain, since a Euclidean
isometry of a ball of full dimension is the restriction of
a rigid motion. Extend the initial motion with velocity \(-x\)
to time two in \(A\). In a basis adapted to the two endpoints
the entire segment is linear, so its midpoint is the zero flag
and the other endpoint \(F'\) has weights \(-x\) on this basis.
The case \(n=1\) is immediate. Write \(P_i\) for the first \(i\)
basis directions and \(Q_i\) for the last \(n-i\), taking spans.
For any subspace \(U\), the pairing obtained by polarizing
squared distances at zero gives
\[
 \langle1_U,F\rangle+\langle1_U,F'\rangle
  =\sum_{i<n}(x_i-x_{i+1})\big(
       \dim(U\cap P_i)+\dim(U\cap Q_i)-\dim U\big)\le0 .
\]
This follows by writing \(F\) as its bottom level plus the
successive gaps times its step indicators, and likewise for
\(F'\). Equality forces \(U\) to split at every cut, so it
is a coordinate subspace. Every flag of \(A\) pairs to zero
in sum with \(F,F'\) by Euclidean polarity. Decompose that
flag too into a constant and its positive gaps. The constant
contributes zero and every step must therefore be coordinate.
Hence the entire patch admits a single adapted basis. This
proves the asserted mean width on the patch.
\end{proof}

\begin{corollary}[Ball and generation bounds]\label{cor:flag-generated}
For an arbitrary center \(F_0\), a finite nonempty list \(S\)
and a real \(t\),
\[
 \frac{w(S)}{\sqrt{2\pi}}\le
   t+\sum_{F\in S}\mathbb E(D(F,F_0)Z-t)_+,\qquad
 Z\sim N(0,1).
\]
In particular, \(h\ge2\) flags in a ball of radius \(r\)
cannot generate by geodesic interpolation the corners of a
Euclidean \(m\)-cube of circumradius \(\rho\) unless
\[
 2\rho\sqrt m\le
 \sqrt{2\pi}\,rh\,\phi(\Phi^{-1}(1-1/h)).
\]
\end{corollary}
\begin{proof}
In \eqref{eq:flag-width-raw} add the filtration of \(F_0\)
with all its final weights increased by \(t\). Its single value
before the factor \(\sqrt{2\pi}\) is \(t\). By submodularity
each further increment is at most the two-flag increment
\(\mathbb E(X_{F,N}-X_{F_0,N}-t)_+\), using a common basis
for this pair. Take limits by the Lipschitz comparison in the
proof above. For \(r>0\) put \(t=r\Phi^{-1}(1-1/h)\) and use
the tail integral in Lemma~\ref{lem:ball-diagonal-rate}.
The cube fills isometrically by
Corollary~\ref{cor:exact-forced-flat}, so its width is
\(2\rho\sqrt m\) by the cube calculation in
Proposition~\ref{prop:rank-radii}. Generation and monotonicity
give the conclusion. For \(r=0\) the hull is a singleton.
\end{proof}

The proof of \cite[Theorem~1]{NonStrassen2026} uses a large cube
generated by a few short radii in a different \(\mathrm{CAT}(0)\)
space. The last corollary explains why that obstruction does
not extend directly to spaces of weighted flags.

\begin{proposition}[A dimension model for exterior tests]
\label{prop:flag-suppliers}
Take a space \(E\) of dimension \(e\) over the flag field \(K\)
and a list of subspaces \(A_i\) spanning \(E\), with flag sites
\(F_i\) and biases \(\theta_i\). There is a function
\(\Lambda_E((A_i,F_i,\theta_i)_i)\) satisfying the monotonicity,
continuity, convexity, homogeneity, shift, merging, direct sum
and submodularity rules of Lemma~\ref{lem:exterior-value-rules}.
For \(E=K\), \(A_i=K\) and zero biases its value is
\((\ln2)w(\{F_i\})\). Whenever the sites have a common adapted
basis it is exactly
\begin{equation}\label{eq:flag-logistic-basis}
       \mathbb E\max_{B}\sum_{(i,j)\in B}
                          (\theta_i+\langle x_i,Z_n\rangle),
\end{equation}
where \(x_i\) denotes the levels of \(F_i\), the pairs \((i,j)\)
label vectors of a basis of \(A_i\), \(B\) ranges over bases of
\(E\) drawn from this list, and \(Z_n\) is the spherical logistic
vector of Theorem~\ref{thm:scored-exterior-flat}. The same formula
holds on any convex Euclidean patch, in its Euclidean coordinates.

Moreover the associated threshold ranks of finite lists, even
nonspanning ones, are simultaneous limits of normalized ordinary
linear ranks over \(K\). Concretely, for any finite collection
of tests with scalar matrices \(B=(b_1,\ldots,b_s)\) and column
labels \(j(i)\), the limiting ranks are approximated to arbitrary
accuracy by
\[
             \frac1{\dim X}\dim\sum_i b_i\otimes U_{j(i)}
\]
for a single finite-dimensional \(X\) and actual subspaces
\(U_j\subseteq X\). The root of bias one at the zero flag gives
the full space.
\end{proposition}

\paragraph{Proof outline.}
Replace the scalar sums of upper subspaces by sums with coefficients
in \(A_i\). A common random positive multiplier changes the
Gaussian law of each pair into the required logistic law. The
right derivative at the root then counts precisely those columns
with positive weight. We keep the same multiplier for all tests
in a finite collection.

\begin{proof}
Use an independent common positive \(R\) for which \(RZ\) is
standard logistic when \(Z\) is standard normal. The representation
is the one in Section~\ref{sec:scored-exterior-flat},
\(R=2V_0\) for the Kolmogorov variable \(V_0\)
\cite[equations~(3.12)--(3.14), pp.~18--20]{Arnold1996LogisticRead}.
Since \(\mathbb E(RZ)_+=\ln2\), we have
\(\mathbb E R=\sqrt{2\pi}\ln2\).
Use the same \(W_N\) and the same limiting choice as for \(w\).
At level \(t\) take the space
\[
 L_N(t)=\sum_i A_i\otimes\{R X_{F_i,N}+\theta_i>t\}
                  \subseteq E\otimes W_N .
\]
Define
\[
 \Lambda_{E,N}=\mathbb E_R\int_{\mathbb R}
    \left(\frac{\dim L_N(t)}{b_N}-e\mathbf1_{\{t<0\}}\right)dt .
\]
For fixed \(R\) the integral is again a maximum weight of a basis,
divided by \(b_N\). Use a basis of each \(A_i\) tensored with a
product basis adapted to its flag. This proves convexity along
simultaneous geodesics with linear bias interpolation, exactly
as for \(w_N\). Dilation, bias shift, invariance, merging, direct
sums and monotonicity follow from the formula, as does submodularity
for named lists with spanning intersection.

To bound a change in one supplier use a common basis for the
two flags. At each product coordinate at most \(\dim A_i\)
columns can be selected from that supplier. Thus the increase
in the normalized optimum is at most
\[
 (\dim A_i)\left(|\theta_i'-\theta_i|
   +\mathbb E R\,\mathbb E(X_{F_i',N}-X_{F_i,N})_+\right).
\]
This is uniformly bounded by the second moment calculation,
and the last product tends to \((\ln2)D(F_i',F_i)\).
Comparison to zero labels bounds every value, so the common
ultralimit \(\Lambda_E\) exists and is continuous. At one-dimensional
zero-bias supply it gives \((\mathbb E R)w/\sqrt{2\pi}\) as claimed.

In one apartment, at each product coordinate separately the
weighted optimization takes an ordinary basis of \(E\).
Consequently the normalized integral is the expectation, over
a uniform product coordinate, of the maximum of the basis
sums with scores \(R X_{F_i,N}+\theta_i\). This is a Lipschitz
test of the weight vector for fixed \(R\). Its expectation in
absolute value is bounded by a constant times \(1+R\), by the
second moment bound. Gaussian replacement and dominated convergence
give \eqref{eq:flag-logistic-basis} with \(Z_n=RZ'\) for standard
normal \(Z'\) on \(\mathbb R^n\).

The apartment argument for Theorem~\ref{thm:flag-width} applies
also to these scores. An isometric identification of the patch
with its coordinate image preserves the formula: a translation
adds one centered random term per selected vector, hence changes
the expectation by zero, and orthogonal projection of the
standard Gaussian to a subspace is standard there.

\smallskip\noindent\textit{Finite-dimensional ranks at the root.}
Adjoin the root \(E\) at the zero flag with bias \(s\). Denote
the resulting function by \(\lambda_N(s)\), and let
\(\lambda(s)\) be its common limiting value. The original list
may now be nonspanning. For \(h>0\), the change of the integral
between root biases zero and \(h\) occurs only on \(0<t<h\).
Consequently
\[
 e-\frac{\lambda_N(h)-\lambda_N(0)}h
     =\frac1h\int_0^h\mathbb E_R
                 \frac{\dim L_N(t)}{b_N}\,dt ,
\]
where \(L_N\) uses only the original suppliers.
The difference between this average and
\(\mathbb E_R\dim L_N(0)/b_N\) is bounded in absolute value by
\[
 \sum_i\dim A_i\,
        \Pr(0<R X_{F_i,N}+\theta_i\le h).
\]
Here the probability averages also over the product coordinates
of a basis for that supplier. Indeed the dimension drop of a
sum is bounded by the sum of the individual drops.
For a nonzero flag the variable converges in law to a logistic
variable of scale \(D(F_i,0)>0\) shifted by \(\theta_i\).
This follows from the same replacement with Lipschitz tests,
approximating interval indicators at continuity points. For a
zero flag the variable is exactly the constant bias and the
interval excludes zero. Thus the limiting error goes to zero
as \(h\downarrow0\). Convexity yields
\[
        e-\lambda'_+(0)=
        \lim_{\mathcal U}\mathbb E_R
             \frac{\dim\sum_i A_i\otimes U_{i,N,R}}{b_N},
  \qquad U_{i,N,R}=\{R X_{F_i,N}+\theta_i>0\},
\]
where \(\mathcal U\) denotes the chosen ultrafilter. For finitely
many tests take one \(N\) making all the errors small. As \(R\)
varies, the indicated tuple of subspaces takes only finitely many
values. Approximate their probabilities by rationals of a common
denominator. A direct sum with these multiplicities, using the
same decomposition for every label, gives the asserted \(X\)
and \(U_i\). The root of bias one is unrestricted at every stage.
\end{proof}

The field in the dimension model is important. One may use
different fields for the flags and the linear tests if both
embed into a common field and ranks are taken there. The proof
does not transfer those subspaces across characteristics.
Neither the dimension model nor the diagonal construction gives
a multiplicative evaluation on arbitrary tensors. In particular
Theorem~\ref{thm:flag-test} still requires actual spectral prices.

\section{A uniform binary tensor from the exterior construction}
\label{sec:binary-exterior-packing}

The columns in Theorem~\ref{thm:exterior-near-star} depend
on the sites and their prices. We need one binary tensor,
chosen before either is known, whose entries can be computed
efficiently. We encode the coefficients of a symbolic
Vandermonde determinant. Each row then interpolates its own
parameters, so only the local restriction maps depend on
the placement. To keep the side length within the circuit
budget we first discard letters of large negative weight.

We follow the weighted-price and packing arguments of OpenAI
\cite[Lemma~11.1 and Theorem~11.2, pp.~49--53]{OpenAICircuit2026}.
With the priced cone given, countable algebraically closed
fields are allowed here. The specialization and interpolation
steps each avoid finitely many roots at a time.

\subsection{Weighted ordinary powers}

Give the basis letters \(v\) of each leg \(i\)
of a tensor \(T\) real weights \(t_i(v)\).
The weight of a word in the grouped tensor
power \(T^{\otimes\ell}\) is the sum of its
letter weights. For a vector \(a=(a_i)\),
write \([T^{\otimes\ell}]_a\) for the sector
projecting each leg to words of weight \(a_i\).
Define
\begin{equation}
 \label{eq:weighted-price}
 {\cal B}_x(T)=\lim_{\ell\to\infty}\frac1\ell
       \max_a\left(
       {\cal H}([T^{\otimes\ell}]_a;x)+\sum_i a_i
       \right).
\end{equation}
For a nonzero \(T\), this limit exists and
equals the supremum. Indeed, separating two
consecutive blocks of prescribed weights
restricts a sector to the product of those
two sectors, giving superadditivity.
Each sector is a restriction of the full
power, and its weight is bounded linearly
in \(\ell\). A nonzero entry supplies a
linear lower bound. Fekete's lemma now applies. Put \({\cal B}_x(0)=-\infty\).

\begin{lemma}[Weighted-sector inequalities]
\label{lem:weighted-price-rules}
At fixed weights and placement, the
sublevels of \({\cal B}\) are Zariski closed.
Weight-preserving local maps cannot increase
it. It adds on grouped tensor products
when letter weights add.
For tensors \(T_1,\ldots,T_L\) in the same
weighted format, with \(D_x=\delta(\{x_i\})\),
\begin{equation}
 \label{eq:weighted-sum}
 {\cal B}_x\left(\sum_{\nu=1}^L T_\nu\right)
       \le\max_\nu{\cal B}_x(T_\nu)+D_x\ln L .
\end{equation}
If \({\cal H}(T;y)\le Q\), and
\(r_i=d(x_i,y_i)\), then for any nonempty
supporting alphabets \(V_i\),
\begin{equation}
 \label{eq:weighted-transport}
 {\cal B}_x(T)\le Q+
       \sum_i r_i\ln\sum_{v\in V_i}e^{t_i(v)/r_i}.
\end{equation}
At \(r_i=0\) the corresponding summand
means \(\max_{v\in V_i}t_i(v)\).
\end{lemma}
This is \cite[Lemma~11.1, pp.~49--51]{OpenAICircuit2026}.
In a product, refining one weight into separate factor weights
requires only polynomially many types in the tensor power, so the
extra cost per copy tends to zero. For transport at positive
distance, a word of weight \(a_i\) contributes \(e^{a_i/r_i}\)
to the \(\ell\)-th power of the displayed partition sum.
Dividing by this contribution bounds the number of such words,
so its logarithm times \(r_i\) cancels the credit \(a_i\).
At zero distance transmission is free and the maximal letter
weight is the upper bound per copy.

\begin{theorem}[Uniform binary exterior tensor]
\label{thm:binary-exterior-tensor}
For all sufficiently large even integers
\(d\), put \(m=\lceil\log_2d\rceil\).
For every integer \(w\) with
\(dm\le w\le d^2\), there is a \(d\)-leg
binary tensor \(T_{d,w}\) of common side
\(q_0\), with
\[
        w\le\ln q_0\le Cw,
\]
whose entries are computable in time
polynomial in \(w\). The alphabet,
the tensor and its entry algorithm
depend only on \(d,w\).

There is also a finite alphabet \(V\)
with nonpositive weights \(t(v)\)
and a twice differentiable function
\({\cal F}:(0,\infty)\to\mathbb R\),
depending only on \(d,w\), with the
following property. At any unit
barycenter-zero placement of the
\(d\) legs in a Hadamard cone with
homogeneous spectral prices over
an algebraically closed field,
and with a spare Hilbert factor,
put \(D_\chi=d(\ln2)\mathbf1_{\chi\ne2}+C m^5\)
in characteristic \(\chi\). There is a local linear restriction
\(T_{d,w}\to\widehat U\) on alphabet
\(V\), such that
\begin{align}
 d{\cal F}(1)-D_\chi
       &\le{\cal B}_x(\widehat U)
                       \le d{\cal F}(1), \label{eq:binary-high-price}\\
 r\ln\sum_{v\in V}e^{t(v)/r}
       &\le{\cal F}(r), \quad r>0, \label{eq:binary-partition}\\
 {\cal F}(1)&\le Cw,\quad
 cw\le{\cal F}'(1)\le Cw,\quad
 \sup_{1/2\le r\le2}|{\cal F}''(r)|\le Cw .
                    \label{eq:binary-derivatives}
\end{align}
All constants are absolute. The restriction
may depend on the placement and its prices.
\end{theorem}
\paragraph{Proof outline.}
Choose the midpoint biases and the number of exterior copies so
that their partition function has the required derivative bounds.
An explicit parity tensor converts exterior products to ordinary
powers. Removing letters with large negative weight leaves a
finite alphabet and loses only a bounded amount per row.
To make one tensor work for every column specialization, record
coefficients of the symbolic Vandermonde determinant and recover
each specialization by local interpolation maps. A sign-and-bit
encoding turns this fixed integer tensor into a binary tensor.
The final counting recurrences give its uniform entry algorithm.

\begin{proof}
Set
\[
 q=\lceil w/m^2\rceil,\quad N=dq,\quad
 B=m^3,\quad M=500m.
\]
Then \(N\) is even and
\(M\ge100\ln N\) for all sufficiently
large \(d\), since \(q\le2d^2/m^2\)
and \(\ln N\le\ln2+3\ln d\).
At each row use \(q\) biases
\(\theta_j=-M+(2j-1)M/q\).
Choose the Vandermonde matrix \(C\)
from Theorem~\ref{thm:exterior-near-star},
and let \(U=\Omega_B(C)\), with all
slot inputs at each row grouped there.
Grouping is the identity on the
multilinear coefficient array under
the canonical tensor-product basis,
and does not change price.

A row letter \(v\in\{0,1\}^{q\times B}\)
records occupancy of every slot and
copy. Give it weight
\begin{equation}
 \label{eq:binary-row-weight}
 t(v)=\sum_{j=1}^q\sum_{e=1}^B
       \bigl(\theta_jv_{je}-\max(\theta_j,0)\bigr).
\end{equation}
Every summand is nonpositive.
Its favored bit has weight zero.
Its other bit has penalty \(|\theta_j|\).
At zero bias both bits have weight zero.
For the full alphabet the partition
function factors, giving
\begin{equation}
 \label{eq:binary-free-energy}
 {\cal F}(r)=B\sum_{j=1}^q
                  r\ln(1+e^{-|\theta_j|/r}).
\end{equation}

For \(z\ge0\), the first derivative
of \(r\ln(1+e^{-z/r})\) is
\[
 \ln(1+e^{-z/r})+\frac{z/r}{1+e^{z/r}},
\]
and its second derivative is
\[
       \frac{z^2}{r^3}
             \frac{e^{z/r}}{(1+e^{z/r})^2}.
\]
On \(1/2\le r\le2\), the function and
both derivatives are bounded by
\(C e^{-z/4}\).
At \(r=1\) the first derivative is
bounded below by a positive constant
when \(z\le1\).
The grid spacing is \(2M/q\), so a
geometric-series bound gives
\[
 \sum_j e^{-|\theta_j|/4}=O(1+q/M),
\]
and there are \(\Omega(q/M)\) biases
with \(|\theta_j|\le1\).
Here \(q/M\to\infty\), uniformly for
\(w\ge dm\), and \(Bq/M=\Theta(w)\).
These facts prove
\eqref{eq:binary-derivatives}, and
also \({\cal F}(2)=O(w)\).

We next compare exterior copies with
ordinary powers of \(U\).
Use \(\ell\) batches of \(B\) copies. Order the ambient basis
first by copy, then by the coordinate in \(K^{N/2}\).
Use the concatenation of the batch orders for the volume form.
Both \(\Omega_{B\ell}(C)\) and
\(U^{\otimes\ell}\) vanish unless
each copy has exactly \(N/2\)
occupied slots. On other entries
both are the product of the same
minors, with the appropriate wedge
permutation signs.
Inside each row, a signed basis
permutation reorders its occupied
bits by batch. The remaining
crossings occur between different
rows and batches. If \(p_{ia}\)
is the parity of the number of
occupied bits in row \(i\), batch
\(a\), their exact sign ratio is
\begin{equation}
 \label{eq:binary-batch-sign}
        (-1)^{\sum_{i<j}\sum_{a>c}p_{ia}p_{jc}}.
\end{equation}
Each term of the exponent counts
an occupied pair whose row order
and batch order are reversed.
These are exactly the remaining
inversions.

Construct the sign tensor on the
\(d\) parity words of length \(\ell\)
at the cone tip. Send one parity
word to each unit row, at total
cost \(d\ell\ln2\).
A local map retains the unique
parity word matching the row
letters. Contracting then multiplies
each coefficient by
\eqref{eq:binary-batch-sign}.
In characteristic two the multiplier
is one and this step can be omitted.

At a fixed exterior sector, its
slot degrees prescribe the total
weight of every row. Starting from
the corresponding weighted sector
of \(U^{\otimes\ell}\), apply this
sign tensor and then project to
the prescribed slot degrees.
The result is the exterior sector.
The bias shift in
\eqref{eq:binary-row-weight} therefore
gives, after maximizing, division
by \(\ell\), and passage to the
limit along \(B\ell\),
\[
 B\left(\lambda(C)-d\sum_j\max(\theta_j,0)\right)
             \le{\cal B}_x(U)+d\ln2.
\]
The star estimate bounds the left
side below by
\[
       d{\cal F}(1)
                  -O\bigl(BM(1+d/q)\bigr).
\]
Since \(d/q\le m\), this error is
\(O(m^5)=o(d)\). Thus
\begin{equation}
 \label{eq:binary-before-truncation}
          {\cal B}_x(U)\ge d{\cal F}(1)
          -d(\ln2)\mathbf1_{\chi\ne2}-O(m^5).
\end{equation}

Choose a sufficiently large absolute
integer \(A\), and retain
\[
        V=\{v:t(v)\ge-Aw\}.
\]
Since each retained letter contributes
at least \(e^{-Aw}\) to the partition
function at \(r=1\),
\[
             |V|\le e^{Aw+{\cal F}(1)}=e^{O(w)}.
\]
Restricting the partition sum gives
\eqref{eq:binary-partition}.
Project every row of \(U\) to \(V\).
Call the result \(\widehat U\).
In the original format decompose \(U\)
as \(\widehat U\) plus \(d\) tensors
classified by their first excluded
row. On an excluded row,
\[
 \sum_{t(v)<-Aw}e^{t(v)}
 \le e^{-Aw/2}\sum_v e^{t(v)/2}
 =\exp\bigl(-Aw/2+{\cal F}(2)/2\bigr).
\]
Choose \(A\) large enough that this
logarithm is at most
\({\cal F}(1)-w\).
Transport from the tip and
\eqref{eq:weighted-transport} show
that every discarded tensor has
weighted price at most
\(d{\cal F}(1)-w\).
The cost of summing these \(d+1\)
tensors is
\[
 \delta(\{x_i\})\ln(d+1)=O(m^{3/2}),
\]
by Lemma~\ref{lem:ball-diagonal-rate}.
As \(w\ge dm\), this is too small
for any discarded term to account
for \eqref{eq:binary-before-truncation}.
The sum inequality therefore forces
\[
        {\cal B}_x(\widehat U)
                     \ge d{\cal F}(1)-D_\chi
\]
after absorbing the \(O(m^{3/2})\) sum cost into \(Cm^5\).
Removing the zero coordinates outside
\(V\) and inserting them back are
mutual local restrictions of every
weighted sector. This removal
preserves the weighted price.
Transport from the tip gives the
upper bound in
\eqref{eq:binary-high-price}.

It remains to encode all the choices
of \(C\). In fixed slot order replace
its parameters by
\(z_1,\ldots,z_N\).
For a tuple of retained row letters,
let \(S_e\) be the occupied slots
of copy \(e\). If some
\(|S_e|\ne N/2\), its symbolic entry
is zero. Otherwise the entry is
the integer polynomial
\begin{equation}
 \label{eq:binary-symbolic-entry}
      P(z)=\epsilon_v
       \prod_{e=1}^B
       \prod_{\substack{i,j\in S_e\\i<j}}(z_j-z_i),
             \qquad\epsilon_v\in\{-1,1\}.
\end{equation}
The sign \(\epsilon_v\) is the sign
of the permutation from slot order
with copy index innermost to copy
order with slots increasing.
It is computable by counting its
occupied-pair inversions.
Let \(D=BN^2\), an integer upper
bound on the total degree.

Attach an address
\(a_j\in\{0,\ldots,D\}\) to each
slot \(j\), carried on its row,
and a coefficient index
\(0\le s\le D^2\) to the last row.
Define the integer tensor \(T_0\)
at these labels to be
\begin{equation}
 \label{eq:binary-integer-tensor}
            [u^s]P(u^{a_1},\ldots,u^{a_N}).
\end{equation}
For every choice of parameters
\(\xi_1,\ldots,\xi_N\in K\),
there are exact rowwise maps
\(T_0\to P(\xi_1,\ldots,\xi_N)\).
Choose \(u_0\in K^\times\) such
that \(1,u_0,\ldots,u_0^D\)
are distinct. Only zero and the
roots of finitely many nonzero
polynomials \(u^k-1\), \(1\le k\le D\),
are forbidden, so an infinite
field permits this choice.
Let \(L_a(z)\) be the Lagrange
basis polynomial for node \(u_0^a\)
on this list. Map each row label
to its retained letter, with
multiplier
\[
       \prod_{j\text{ on that row}}L_{a_j}(\xi_j),
\]
and on the last row multiply also
by \(u_0^s\).
Summing over \(s\) evaluates the
polynomial of degree at most \(D^2\)
in \eqref{eq:binary-integer-tensor}
at \(u_0\). Summing separately
over the addresses interpolates
each variable of the original
polynomial, whose degree in that
variable is at most \(D\).
The resulting coefficient is
exactly \(P(\xi_1,\ldots,\xi_N)\).
The polynomial and coefficient extraction in
\eqref{eq:binary-integer-tensor} are defined over
\(\mathbb Z\) and commute with \(\mathbb Z\to K\).
Interpolation takes place in \(K\), where all
the differences of the chosen nodes are invertible.
Thus the same integer tensor works in every characteristic.

The row labels use at most
\[
 \ln|V|+q\ln(D+1)+\ln(D^2+1)=O(w)
\]
units of information, since
\(\ln D=O(m)\).
Here are explicit algorithms for
those labels and entries.
The nonnegative penalty \(-q\,t(v)\)
is the sum of integer costs of
the \(Bq\) bits, with budget
\(Aqw\), since
\(q\theta_j=M(2j-1-q)\) is integral.
Write \(c_i(b)\) for the penalty of bit \(i\) at
value \(b\in\{0,1\}\) in these integer units.
The number \(N_i(a)\) of completions of the suffix
starting at \(i\), with remaining budget \(a\), obeys
\[
 N_i(a)=N_{i+1}(a-c_i(0))+N_{i+1}(a-c_i(1)).
\]
Use \(N_{Bq+1}(a)=1\) for \(a\ge0\), and set every
count with negative budget to zero.
Both zero-cost choices are
counted at zero bias. Each count
is at most \(2^{Bq}\), so uses
at most \(Bq+1\) bits.
To unrank a zero-based address, compare it with
\(N_{i+1}(a-c_i(0))\). Below that count choose zero.
Otherwise subtract the count and choose one.
Reduce the budget by the chosen penalty and proceed.
Summing the skipped counts gives the inverse ranking.

For recovered row letters and
addresses, multiply the at most
\(D\) binomials in
\eqref{eq:binary-symbolic-entry}
after substitution, keeping
coefficients of degree at most
\(D^2\), and apply its permutation
sign. Every intermediate coefficient
has absolute value at most \(2^D\).
This computes \eqref{eq:binary-integer-tensor}
exactly. All parameters are polynomial
in \(w\). In fact
\(Bq\le2wm\le2w^2\),
\(N\le2dw/m^2\), and
\(D\le4w^4\).
The dynamic-programming table,
integer bit lengths and this
direct coefficient algorithm
therefore have polynomial size
and running time. For example
\(O(w^{20})\) bit operations with
an absolute multiplicative
constant is a safe upper bound
for these elementary algorithms.

Finally attach to the last leg
a sign \(\varepsilon\in\{-1,1\}\)
and bit position \(0\le j\le D\).
The binary entry is one precisely
when the integer coefficient has
sign \(\varepsilon\) and its
absolute value has bit \(j\) set.
For a zero coefficient all these
entries are zero. The last-leg
linear map with coefficient
\(\varepsilon2^j\) recovers \(T_0\)
exactly, including after reduction
in characteristic two.
The added labels have \(O(\ln D)\)
bits. Pad all legs by zero
coordinates to a common side
\[
           q_0=2^{\lceil C_1w\rceil},
\]
with absolute integer \(C_1\)
large enough for every encoding
and for \(\ln q_0\ge w\).
Together with the interpolation
maps, this proves the required
restriction \(T_{d,w}\to\widehat U\),
the size bounds and the uniform
binary entry algorithm.
\end{proof}

\section{The circuit estimate in the no-expansion case}
\label{sec:no-expansion-circuit-estimate}

Suppose the class \(\mathcal X_\chi\) of
Section~\ref{sec:observable-entropy} has no uniform
expanding graph family. We keep the alphabet width and the number of copies
independent in the grouped-power lower bound of OpenAI
\cite[Theorem~3.1 and Corollary~3.2, pp.~10--13]{OpenAICircuit2026}.
One cut selector suffices for all \(h\) copies, whereas
the price saving grows linearly with \(h\). This gives
both the large-variable bound and a bound at each
sufficiently large fixed even degree.

Use the subclass \(\mathcal M\subseteq\mathcal X_\chi\)
of Theorem~\ref{thm:product-subclass}.

For a \(d\)-leg tensor \(T\) of common side
\(q\), define its set-multilinear polynomial
\[
 g_T(X)=\sum_{j_1,\ldots,j_d=1}^q
            T_{j_1\cdots j_d}
              X_{1,j_1}\cdots X_{d,j_d}.
\]
The grouped power \(T^{\otimes h}\) has
one length-\(h\) word as each row index.
Thus \(g_{T^{\otimes h}}\) has degree \(d\)
and \(dq^h\) variables, with coefficients
\(\prod_{a=1}^hT_{j_{1a}\cdots j_{da}}\).
This equality is an identity of coefficient
arrays under the indicated basis bijection.

Throughout this section \(B_d\) is exactly
the degree-\(d\) component border size
defined in Section~\ref{sec:homogenization}.
Binary arithmetic operations are counted.
We will obtain absolute constants
\(a,c,C>0\) such that, for sufficiently
large even \(d\), on setting
\[
 m=\lceil\log_2d\rceil,\qquad
 w=\lceil a d m^{3/2}\rceil,\qquad
 T_d=T_{d,w},
\]
the conclusion of this case is
\begin{equation}
 \label{eq:no-expansion-grouped-bound}
 B_d(g_{T_d^{\otimes h}})
        \ge\exp(c h d w/\sqrt m),
                         \qquad h\ge1 .
\end{equation}
The tensor is binary, has side \(q_0\)
with \(w\le\ln q_0\le Cw\), and has
the uniform entry algorithm of
Theorem~\ref{thm:binary-exterior-tensor}.

More generally,
\begin{equation}\label{eq:no-expansion-width-tradeoff}
 \ln B_d(g_{T_{d,w}^{\otimes h}})\ge c h d w/\sqrt m
 \quad\text{if}\quad
 A\big(mD_\chi+d m^{3/2}/h\big)\le w,\quad dm\le w\le d^2,
\end{equation}
for an absolute \(A\). Thus with \(h\ge\sqrt m\) a sufficiently
large constant multiple of \(dm\) suffices for the alphabet
parameter. The two error terms have different origins.
The individual tensor loss is paid in each copy. The cost of
choosing the cut is paid only once.

We need one placement that works for every balanced cut, since
the circuit decomposition chooses its cut after that placement
is fixed. The lamp construction makes all these cuts admit short
two-supplier descriptions, while the uniform exterior tensor
retains nearly its full star price. Increasing the alphabet
parameter pays for both the loss from truncation and the common
selector used to sum the cut terms.

\subsection{The common placement and the two suppliers}

List all balanced bipartitions of the
\(d\) rows, with both sides of size
at least \(d/3\), and encode each as
a binary layout. There are at most
\(2^d\) layouts, each satisfying the
\(d/4\) balance condition of
Theorem~\ref{thm:binary-lamp-certificate}.
That theorem gives one collection of
unit sites \(x_1,\ldots,x_d\), with
barycenter zero, and points
\(Z_{\ell,0},Z_{\ell,1}\) for every
cut \(\ell\), such that
\begin{equation}
 \label{eq:no-expansion-cut-score}
 \begin{split}
 d(Z_{\ell,0},Z_{\ell,1})&\le1,\\
 \|Z_{\ell,b}\|&\le C\sqrt d,\\
 \sum_i\langle x_i,Z_{\ell,b_\ell(i)}\rangle
                                  &\ge c_0d/\sqrt m .
 \end{split}
\end{equation}
Take a product with \(\ell_2\), place
these points at Hilbert coordinate zero,
and choose the homogeneous prices
constructed in Section~\ref{sec:exterior-dimension}.
The metric and all displayed pairings
are unchanged by this isometric embedding.
Lemma~\ref{lem:ball-diagonal-rate} gives
\[
                 \delta(\{x_i\})\le C\sqrt m .
\]

Let \(s=B_d(g_{T_{d,w}^{\otimes h}})\).
By Lemma~\ref{lem:balanced-cut-reconstructed},
the coefficient tensor belongs to the
closure of sums of at most \(2^d\)
tensors, with rank at most
\[
                 R_0=s
\]
on the cut assigned to that summand.
The algebraic closure of the coefficient field
suffices for the spectral realization by
Section~\ref{sec:observable-entropy}. Passing
to a larger algebraically closed extension
also preserves the upper bound supplied by
a size-\(s\) component border circuit.
Indeed, for each fixed circuit
architecture the coefficient map is
polynomial in its constants, and the
kernel of its pullback commutes with
field extension. There are finitely
many architectures at a fixed size
and input format, so the same is true
for their union and its closure.
Equivalently, every polynomial identity
vanishing on the coefficient image
after extension is obtained by scalar
extension of its ideal.

Apply the fixed rowwise map from
Theorem~\ref{thm:binary-exterior-tensor},
in each of the \(h\) copies, to obtain
\(\widehat U^{\otimes h}\).
The map on coefficient arrays is linear.
It maps the closure into the closure
of the images, and it cannot increase
a matrix rank on any row cut, because
across that cut it is a tensor product
of one linear map on each side.
Only this rank upper bound is needed. The
restriction may lower rank, and the weights
on \(V\) are imposed after the restriction.

Consider a nonzero summand of rank
\(R\le R_0\) across cut \(\ell\).
Put its two suppliers at
\[
                  y_b=\tau Z_{\ell,b}.
\]
A matrix rank factorization
\(\sum_{\nu=1}^R A_\nu B_\nu\)
supplies this tensor from a single
\(R\)-state wire between these two
sites. Its ends are arbitrary local
coefficient tables. The wire costs
at most \(\tau\ln R\), by
\eqref{eq:no-expansion-cut-score}.
Send every row word from its
supplier to the site \(x_i\).

Write \(r_i=d(x_i,y_{b_\ell(i)})\).
The exponential-weight sum on a
word of \(h\) letters is
\[
 \sum_{v_1,\ldots,v_h\in V}
       e^{(t(v_1)+\cdots+t(v_h))/r_i}
         =\left(\sum_{v\in V}e^{t(v)/r_i}\right)^h .
\]
Weighted transport and the partition
bound therefore give this summand
price at most
\begin{equation}
 \label{eq:no-expansion-summand-price}
 \tau\ln s
                         +h\sum_i{\cal F}(r_i).
\end{equation}
Zero summands have price \(-\infty\)
and may be omitted.

Set \(\tau=\eta/(d\sqrt m)\), where
\(\eta>0\) is a sufficiently small
absolute constant.
The exact cone distance formula gives
\[
 r_i^2=1-2\tau
       \langle x_i,Z_{\ell,b_\ell(i)}\rangle
                   +\tau^2\|Z_{\ell,b_\ell(i)}\|^2.
\]
The cone pairing obeys
\(|\langle x,z\rangle|\le\|x\|\|z\|\),
by the two triangle bounds on
\(d(x,z)\). Hence
\[
 |r_i-1|\le C\tau\sqrt d,\qquad
 r_i=1-\tau\langle x_i,Z_{\ell,b_\ell(i)}\rangle
                                  +O(\tau^2d).
\]
For our \(\tau\), all \(r_i\in[1/2,2]\).
Taylor's formula, the derivative
bounds \eqref{eq:binary-derivatives},
and \eqref{eq:no-expansion-cut-score}
give, uniformly for every cut,
\[
 \begin{split}
 \sum_i{\cal F}(r_i)
 &\le d{\cal F}(1)
       -c_0{\cal F}'(1)\tau d/\sqrt m
                              +Cw\tau^2d^2\\
 &\le d{\cal F}(1)-c_1w/m .
 \end{split}
\]
Indeed, the negative term is at
least a positive constant times
\(\eta w/m\), and the quadratic
error is at most \(C\eta^2w/m\).
Choose \(\eta\) once to make the
latter at most half the former.

\subsection{The quantitative cancellation}

Sum the at most \(2^d\) tensors
at these same \(d\) sites.
By \eqref{eq:weighted-sum}, choosing
the summand costs at most
\[
        \delta(\{x_i\})\ln(2^d)=O(d\sqrt m).
\]
This charge is independent of \(h\), since
the grouped powers have the same
site set and only enlarge each
local alphabet. Closed weighted
sublevels preserve the bound after
taking the coefficient closure.
On the other hand, weighted
product additivity and
\eqref{eq:binary-high-price} give
\[
 {\cal B}_x(\widehat U^{\otimes h})
              \ge h(d{\cal F}(1)-D_\chi).
\]
Combining with
\eqref{eq:no-expansion-summand-price}
and cancelling \(hd{\cal F}(1)\)
yields
\begin{equation}
 \label{eq:no-expansion-price-cancellation}
 \tau\ln s+hD_\chi+C_3d\sqrt m
                         \ge c_1hw/m .
\end{equation}
The first condition of \eqref{eq:no-expansion-width-tradeoff}
makes the right side at least twice the sum of the two error
terms. Substitute \(\tau=\eta/(d\sqrt m)\) to obtain the
claimed logarithmic bound. In particular take
\(w=\lceil a d m^{3/2}\rceil\) for a sufficiently large
absolute integer \(a\). This is in \([dm,d^2]\) for large
even \(d\), and gives \eqref{eq:no-expansion-grouped-bound}
for every \(h\ge1\).
Every map used after extension
was a valid local map over that
extension, so the same lower
bound holds over the original
field of characteristic \(\chi\).

\subsection{Variable budgets and complete polynomials}

Fix the padding convention
\(q_0(d)=2^{C_1w(d)}\), where \(C_1\)
is an absolute integer chosen in
Theorem~\ref{thm:binary-exterior-tensor}.
For a sufficiently large variable
budget \(n\), choose the largest
even \(d\) with \(dq_0(d)\le n\),
and use \(g_{T_d}\), with unused
variables added if desired.
Then
\[
 n<(d+2)q_0(d+2).
\]
Increasing \(d\) to \(d+2\) changes
\(w(d)\) by at most an absolute
factor, including when
\(\lceil\log_2d\rceil\) increases.
The two inequalities therefore
give \(w(d)=\Theta(\ln n)\).
Since \(w(d)=\Theta(d(\ln d)^{3/2})\),
we obtain
\[
 d=\Theta\!\left(
           \frac{\ln n}{(\ln\ln n)^{3/2}}\right),
 \qquad m=\Theta(\ln\ln n).
\]
Thus \eqref{eq:no-expansion-grouped-bound},
with \(h=1\), gives
\begin{equation}
 \label{eq:no-expansion-variable-bound}
 \ln B_d(g_{T_d})
       \ge c\frac{(\ln n)^2}{(\ln\ln n)^2}.
\end{equation}

There is also a fixed-degree statement
within this case. Fix a sufficiently
large even \(d\), and, for
\(n\ge d q_0(d)\), use the largest
\(h\) with \(d q_0(d)^h\le n\).
Writing \(u=\ln(n/d)/\ln q_0(d)\ge1\)
gives \(h=\lfloor u\rfloor\ge u/2\).
Also \(n\ge d^2\) for the chosen
range of \(d\). Consequently
\eqref{eq:no-expansion-grouped-bound}
gives
\[
            B_d(g_{T_d^{\otimes h}})
                       \ge n^{c d/\sqrt{\ln d}}.
\]

We give an explicit Boolean-sum
formula for membership in uniform
\(\mathsf{VNP}\) and for the complete
polynomial projection.
Number the row variables from \(0\) to \(q_0^h-1\)
by the binary representations of their words.
Guess one such address in each row. Compute the
binary tensor entry by the algorithm
of Theorem~\ref{thm:binary-exterior-tensor}.
For a grouped power, compute the
\(h\) individual bits and their
product. Use a Boolean circuit for
this deterministic computation,
and guess one bit for every gate.
For each gate multiply a truth-table
indicator given by the sum, over its
finitely many valid local patterns,
of the product of the corresponding
literals \(z\) and \(1-z\).
On Boolean assignments it is one
exactly for a valid gate.
Multiply also the computed output bit.

For each row, multiply by
\[
 \sum_{j=0}^{q_0^h-1}
       X_{i,j}
       \prod_{a}
       \begin{cases}
          z_{i,a},&\text{bit \(a\) of \(j\) is one},\\
          1-z_{i,a},&\text{bit \(a\) of \(j\) is zero}.
       \end{cases}
\]
On a Boolean address this selects
exactly its row variable.
The product of all gate tests and
row selectors is an arithmetic
formula of size polynomial in \(n\)
with absolute bounds. The row
selectors cost \(O(n\log n)\).
The entry computation and its
bit-operation simulation also
have polynomial size. The degree
is polynomial in \(n\).
Every address has a unique
consistent assignment of gate
values. Summing over the guessed
bits therefore gives exactly
\(g_{T_d^{\otimes h}}\), with
coefficient one for each accepted
address. All indicators take
values zero or one in every
characteristic. No count of
auxiliary witnesses is introduced.

Proposition~\ref{prop:all-fields-hc-formula-sum}
now gives an explicit variable/constant
projection from a Hamiltonian-cycle
polynomial of order at most \(An^b\),
for absolute \(A,b\), to this formula
sum. Every guessed bit occurs
syntactically in a gate test or
selector, as required there.
For the permanent in characteristic
different from two, the same general
formula graph and rosette construction
used in
Proposition~\ref{prop:formula-sum-permanent}
gives the identical formula-sum map.
Its dependence on the formula is
explicit. Indeed a formula of \(s\) binary
addition and multiplication gates
has at most \(s+1\) leaves and a
fresh-endpoint formula graph of
at most \(4s+2\) vertices. If \(M\)
leaves are Boolean-variable
occurrences, their rosettes and
connector subdivisions use \(3M\)
vertices and their three-vertex
couplings use another \(3M\).
The permanent order is therefore
at most \(4s+2+6M\le10(s+1)\).
The proof's local equality-coupling
identities and its exact contribution
one or two per rosette apply to this
formula without change. Subtractions
are first expanded by multiplication
by \(-1\), costing at most twice
the original formula size.

The projection to every larger
order is also exact. For padding, extend a
Hamiltonian vertex by a forced
directed path, or append an identity
block to a permanent matrix.
Given a degree-\(N\) component border
circuit of operation size \(s\)
for such a complete polynomial,
Proposition~\ref{prop:drop-cost} gives a degree-\(d\)
component border budget at most \((N-d+1)(s+2)-1\)
for its projection.

For each sufficiently large \(N\),
choose \(n=\lfloor(N/A)^{1/b}\rfloor\)
and pad the resulting instance
to order \(N\). Formula
\eqref{eq:no-expansion-variable-bound}
therefore gives, in the present
case of the characteristic dichotomy,
\begin{equation}
 \label{eq:no-expansion-complete-bound}
 \begin{split}
 B_N(\mathrm{HC}_N)&\ge
          \exp\!\left(c\frac{(\ln N)^2}
                              {(\ln\ln N)^2}\right),\\
 B_N(\mathrm{PER}_N)&\ge
          \exp\!\left(c\frac{(\ln N)^2}
                              {(\ln\ln N)^2}\right)
                 \quad\text{when }\chi\ne2.
 \end{split}
\end{equation}
Here the logarithm of the homogenization
cost is \(O(\ln N)\), which is absorbed
by the displayed lower-bound exponent.
The constants can be absolute in this
case. The initial admissible order
is allowed to depend on the
characteristic when the two cases
are combined.

\section{Compression and two counting clocks}
\label{sec:expansion-clocks}

Now suppose the class \(\mathcal X_\chi\) of
Section~\ref{sec:observable-entropy} admits a uniform expanding
graph family. Fix the degree, the family and its squared-distance
Poincar\'e bound. Constants may depend on these data.
We prove the clock comparison of OpenAI
\cite[Sections~13--14, especially Theorem~14.1, pp.~56--64]{OpenAICircuit2026}.
One contraction counts the successful computations of a public
machine that can issue private jobs. In the other direction,
compression lets that machine count paths of a longer computation
with less public time, now with monomial weights.

Two features of the proof will matter when we pass to border
complexity. Each initial factor must reach just one private job,
so that its description is charged only once. Also, the identities
must remain valid over any ring in which the finitely many
parameter equations have a solution.

\subsection{The geometric input to the compressor}

For a symmetric arc matrix \(A=(a_{uv})\) of order \(N\) and row sum
\(d\), use
\[
 V(x)=N^{-2}\sum_{u,v}d(x_u,x_v)^2,\qquad
 E_A(x)=(Nd)^{-1}\sum_{u,v}a_{uv}d(x_u,x_v)^2.
\]
Loops contribute zero to \(E_A\).
The chosen family satisfies \(V\le\gamma E_A\) on every space in
\(\mathcal X_\chi\).

Use Proposition~\ref{prop:uniform-ports} to take the graphs
loopless, of one power-of-two degree and unbounded power-of-two
orders. The proof there applies to the present class since
midpoints and two-point placements are available.

Networks below use the base-and-lane representation of
Section~\ref{sec:compressor-reconstruction}.  The directed base is loop-free, with
\(d_0\) incoming and \(d_0\) outgoing slots at each vertex.
For a fixed base arc \(e:u\to v\) and fixed mask
\(\tau_e\in\mathbb F_2^h\), the actual arc in lane \(x\) is
\((u,x)\to(v,x+\tau_e)\). Its bit width may depend on \(x\).
In \((\dagger)\) the base vertex is \(j\), the two masks are
\(0,e_j\), and parallel zero-width copies give exactly the
required incoming and outgoing slot counts.

\begin{lemma}[Compression over the prime field and its parameter ring]
\label{lem:port-compression-extension}
The fixed graph family gives integers \(d_0\ge4\), \(b_0>0\), with
\(d_0\) a power of two, a constant \(C>1\), and a finite tuple
\(\symbf{\alpha}\) in the prime field of characteristic \(\chi\)
with this property.  A degree-\(d_0\) network with \(P\) positions,
maximum bit width \(D\), and at least \(b_0t\) lane coordinates
for an integer \(t\ge1\)
has an exact expansion
\begin{equation}\label{eq:port-parameter-expansion}
 A=\sum_\lambda\sum_z\prod_v
          \left(\sum_{y_v}K_{\lambda,v}(z|_v,y_v)\right).
\end{equation}
Here \(\lambda\) ranges over canonically encoded admitted histories,
\(z\) contains the final shared bits, and \(y_v\) contains only
indices private to the final position \(v\).
Every original factor occurs intact at exactly one final position.
The quantitative bounds are
\[
 \begin{gathered}
 |z|=O(2^{-t}P(D+1)),\qquad
 \#\{\text{local occurrences at }v\}\le C^t,\\
 \text{field length and map degree}\le C^t(D+1).
 \end{gathered}
 \tag{\(\ast\)}
\]
An occurrence means an old factor, field, or map before its hidden
indices are summed.
A map entry is zero or a parameter monomial.  With maximum field
length \(m\), its admission and exponents can be found in
\(O((m+2)^2\operatorname{polylog}(m+2))\) bit operations.

The parameters satisfy finitely many integer polynomial equations,
and \eqref{eq:port-parameter-expansion} holds over every commutative
unital ring containing a solution to them.
For \(P,D\le V\) and \(t=O(\log V)\), the history records take
\(O(P\operatorname{polylog}(2V))\) bit operations and guessed bits.
Successful record-generating paths are in bijection with admitted
histories.
\end{lemma}
\paragraph{Proof outline.}
The spectral comparison is carried out over the prime field,
producing finite maps there. Record their identities as polynomial
equations in the scalar parameters. Every subsequent tensor
operation then respects specialization to a solution of those
equations. The Poincar\'e inequality controls the cost of restoring
the fixed degree after several shrinking steps.
\begin{proof}
We apply the construction in the proof of
Theorem~\ref{thm:iterated-compressor}. Its use here in arbitrary
characteristic requires two checks, one for the coefficient
field of the local maps and one for the graph used to restore
the degree.

The six-party inequality \eqref{eq:six-party-saving-original}
uses the CAT(0) midpoint inequality and joint convexity, valid on
every member of \(\mathcal X_\chi\).
Let \(k\) be the prime field and \(K\) the algebraically closed
field of the chosen characteristic used to realize the spectral
spaces.
Base extension sends a tensor \(T\) over \(k\) to \(T\otimes_kK\).
Restriction of a spectral point sends \(\varphi_K\) to
\(T\mapsto\varphi_K(T\otimes_kK)\).
Lemma~\ref{lem:spectral-field-comparison} identifies the simultaneous
spectral values of every finite collection of \(k\)-tensors under
this map.
Apply it to all binary wires and the full diagonal on the fixed
party set.  Keeping the same positive scale gives exactly the
same normalized wire-distance table.
The Hadamard extension of that table therefore belongs to
\(\mathcal X_\chi\), so the geometric inequalities hold for
every spectral point over \(k\).
The conversion in Lemma~\ref{lem:metric-wire-conversion} can now
be carried out in the tensor semiring over \(k\) itself.
Its strict spectral comparison supplies finite base maps over
\(k\). This constructs the maps there, without descending
individual matrices chosen over \(K\).
Introduce their entries as parameters and impose their
identities entry by entry as integer polynomial equations.
Tensor powers, selector sums, contractions, and padding maps are
polynomial consequences of those equations.  This proves the
ring assertion, with rational parameters when \(\chi=0\).

Refresh uses only the Poincar\'e inequality at one fixed port order
\(D_*\) in the power-of-two family above.
Its bound is
\[
 \mathcal L_{\rm new}\le C_*\mathcal L+O_{D_*}(P^2),\qquad
 C_*=d_0+2(2\gamma_Hd_0/d_H+1).
\]
Here \(d_H,\gamma_H\) are the degree and bound of the fixed family,
so \(C_*\) is independent of \(D_*\).
Choose sufficiently many strict shrinking steps before choosing
the final large port order, making one block's leading energy
coefficient at most \(1/4\).  These are exactly the choices in
the proof of Theorem~\ref{thm:iterated-compressor}.

Its packing, role counts, tie rule, and whole-factor map
\(\pi_\lambda\) prove the kernel identity
\eqref{eq:compress-kernel-original} with these inputs.
For arc mass \(1/(Pd_0)\), initially
\(\sqrt{\mathcal L_0}\le Pd_0D\).
The block recurrence and bounded geometric series yield
\[
 \sum b_e^{\rm final}\le
 2^{-t}(\sqrt{\mathcal L_0}+O(P))
          =O(2^{-t}P(D+1)).
\]
The field-length and occurrence recurrences give the other bounds
in \((\ast)\).
The selector algorithm of
Lemma~\ref{lem:metric-wire-conversion}, including its zero-width
unit case, proves the entry bound.
Finally Lemma~\ref{lem:compressor-records}, with size parameter
\(V\), constructs both endpoint slots, slices, immediate
preimages, and deterministic layout choices.
Its fixed encodings and range rejection give exactly one successful
path per history.  No such algorithm evaluates a scalar parameter.
\end{proof}

\subsection{A signed universal generating polynomial}

Use self-delimiting binary codes of multitape Turing programs,
with a fixed alphabet and explicit tapes and transition tables
as in \cite[\S12.1, p.~54]{OpenAICircuit2026}.
An input \(x\in\{0,1\}^n\) begins with a program code. The program
has read access to all of \(x\).
Each branch may request fresh binary guesses and has \(n^{100}\)
simulated steps.  A valid halt returns \(1,-1,\) or \(0\).
An invalid code, an error, or a timeout contributes zero.
Let \(U_n^*(x)\) be the sum of those outputs in \(\mathbb Z\), and
define
\begin{equation}\label{eq:signed-universal-polynomial}
 P_n^*(Z)=\sum_{x\in\{0,1\}^n}U_n^*(x)
                        \prod_{i=1}^nZ_{i,x_i}.
\end{equation}
This specifies both the coefficient tensor and the clock below.
Over any field the coefficients are the images of these integers.

The family is uniformly in \(\mathrm{VNP}\) over every field.
Use \(n^{100}\) potential guess bits and require all bits after
the last requested guess to be zero.
Each computation branch has exactly one padded encoding.
A polynomial-time deterministic verifier computes its signed
output.  Replace its bounded-fan-in Boolean gates by their
truth-table polynomials and introduce one Boolean summation
variable for each gate value.
The product of gate predicates has exactly one consistent gate
assignment for fixed input and guesses.
Multiply by the positive-output indicator minus the
negative-output indicator, and by
\[
 \prod_i\big((1-x_i)Z_{i,0}+x_iZ_{i,1}\big).
\]
Its Boolean sum equals \eqref{eq:signed-universal-polynomial}
over \(\mathbb Z\), hence in every characteristic.
The verifier formula has polynomial size and degree, and
\(|U_n^*(x)|\le2^{n^{100}}\).

\subsection{The public and private machines}

For fixed small positive rationals \(b,\rho\), chosen below, put
\[
 n^\rho\le\log_2R\le3n^\rho,\qquad
 w=\lceil20\log_2(nR)\rceil,\qquad
 T_-=\lfloor Rn^{1-b}\rfloor,\quad
 T_+=\lceil Rn^{1+b}\rceil.
\]
The public machine is a fixed universal RAM on \(w\)-bit words,
with Boolean operations, addition, comparison, shifts, indirect
memory access, and at most one binary guess per tick.
Other word arithmetic is implemented in
\(\operatorname{poly}(w)\) ticks.
Its description has at most \(R\) words, including program, input,
and advice, padded with zeros. Other memory starts at zero.
The arrays below have size \(Rn^{O(1)}\) with exponent less than
\(20\), or length \(o(R)\), so addresses fit in a bounded number
of words.

At cap \(T_-\), the public machine may issue a private job of at
most \(\lfloor n^{1/2}\rfloor\) bits to one fixed multitape
machine.  Its branch cap is \(n^{20}\), and its only input is the
issued string.
A job costs one public tick plus one per input bit.
A completed path includes one private path for each issued job
and succeeds precisely when the public and all private paths
accept.  A value to be checked privately must be guessed publicly
and supplied as a claim in the job.

\begin{theorem}[Integer realization and compressed counting]
\label{thm:two-clock-realization}
For sufficiently small \(b>0\), followed by sufficiently small
\(\rho>0\), the following constructions hold for all sufficiently
large \(n\).
\begin{enumerate}
\item For each fixed private machine, a contraction of \(R\)
copies of \(U_n^*\), with literal pins and paired remaining bit
indices, equals the number of completed successes at cap \(T_-\)
over \(\mathbb Z\).
The pairing depends only on the size parameters.
All pins and pairs are generated from the public description in
\(Rn\operatorname{poly}(w)\) ticks.
\item A public computation of cap \(T_+\) without private jobs
has a simulation using \(o(T_-)\) public ticks and one fixed
private machine.
Every completed success has a monomial weight in the compressor
parameters, whose exponents are recorded publicly in \(O(w)\)
bits per coordinate.
In every ring satisfying the fixed parameter equations, the sum
of these weights equals the simulated acceptance count.
The simulated description may be supplied in public memory.
Private jobs use scalar names and never require their numeric
values.
\end{enumerate}
\end{theorem}

\paragraph{Proof outline.}
Sorted memory records give one Boolean trace for each computation
path. For the smaller clock, pack that trace and its private jobs
into universal processors. For the larger clock, place the trace
on a lamp network and compress its shared wires. Private validators
check the remaining local factors and their exponent tallies.
Summing these tallies recovers the weighted count.
\begin{proof}
For a cap \(U\), list initialization writes, memory probes, and
requested final reads.
Split a tick into a bounded number of microsteps having at most
one probe, including instruction fetches.
Guess read values and genuinely requested guess bits, check the
register transition, and record each probe.
Sort by address, chronological time, and an occurrence label
breaking ties.
Within one address start at value zero. Process the records in order. A write replaces the
value, and a read must return it.  Check these relations on
consecutive sorted records.
Pin initial literals and acceptance, force unused guesses to
zero, and pad a halted path in one prescribed way.

This is a bijection.
An accepting RAM path fixes all probes, registers, sorting
outcomes, current-value fields, and padding bits.
Conversely the chronological transition checks and sorted memory
checks reconstruct an accepting path with exactly the prescribed
requested guesses.
A fixed network, with no guesses for the sorting permutation,
sorts the completely ordered keys.
This is the sorting-based trace method of
Gurevich and Shelah \cite[Theorem~2, p.~113]{GurevichShelah1989}.
The occurrence labels and unique padding preserve the counting
multiplicities.

Replace gates by Boolean relations, distributing repeated bits
with equality tensors of degree at most three.
There are \(O(U)\) rows padded to a power of two and
\(\operatorname{poly}(w)\) gates per row.
In Batcher's bitonic sorting construction
\cite[pp.~309--310 and Appendix~B, pp.~313--314]{Batcher1968Author},
a comparator's partner row is obtained
by XOR with a fixed mask.
Consecutive rows differ by one of the suffix-of-ones masks.
Thus cross-row links have \(\operatorname{poly}(w)\) types.
The bitonic recursion in Lemma~\ref{lem:bitonic-tag} gives the
comparator direction and partner from the layer and row indices.
Index a gate by row, phase, local operation, and bit position.
Every row is then generated in \(\operatorname{poly}(w)\) time
and the full trivalent network in
\(O(U\operatorname{poly}(w))\) time.
The wiring is fixed before any address or value is guessed.

For the first construction, augment the public trace with a
private-job stream in protected memory, divided into
\(J=\lfloor n/8\rfloor\)-bit chunks.
In the verification trace, give original addresses keys
\((0,\text{address})\) and stream cells keys
\((1,\text{offset})\).  This one extra key bit prevents aliasing
even when the original program can use any \(w\)-bit address.
A literal RAM implementation stores these tagged keys in a
binary trie.  Each access walks \(w+1\) key bits and creates
at most \(w+1\) nodes, deterministically in chronological order.
At an augmented cap \(U=T_-\operatorname{poly}(w)\), there are
\(O(Uw)\le Rn^3<2^w\) nodes for all sufficiently large \(n\),
after the fixed choice of small \(\rho\), so their physical
addresses fit in \(w\) bits.
The \(O(w)\) lookup overhead is absorbed by that polynomial
factor.  Hence the protection changes neither path multiplicity
nor the allowed address range of the original program.
A record has a start bit, fixed-width length, and data.
Open a new chunk before a job if its maximum-size record would
not fit.  For large \(n\), the maximum record has fewer than
\(J/2\) bits.  Every completed chunk, apart from the last, is
at least half full, and no job crosses a boundary.
Write zero padding, reserve the worst-case stream length, and
read every reserved bit in address order on halt.
Charging jobs and their bits bounds this augmented trace by
\(T_-\operatorname{poly}(w)\) ticks.  Malformed records reject.

Feed each chunk to one \(U_n^*\) with a fixed program executing
its jobs successively and accepting when all accept.
There are at most \(n\) jobs per chunk.
Tape scans simulating their \(n^{20}\) steps, with fixed universal
interpretation, fit within \(n^{100}\) simulated steps.
The processor has exactly one branch for every tuple of private
branches and introduces no extra guesses.
Its program, chunk, size header, and padding occupy at most
\(n\) input bits.

Pack the trivalent vertices into further processors with a fixed
deterministic checker.
One vertex needs its truth table and at most three incident bits,
a constant-length record.  A list of \(c n\) such records fits
in one input for fixed small \(c>0\).
Pair both slots of every network edge, also when they belong to
one processor.  Pins, chunk outputs, and equality predicates are
included in this packing.
All checkers contribute zero or one.
The number of processors is
\[
 O(1+T_-\operatorname{poly}(w)/n)<R
\]
for sufficiently small \(\rho\) after \(b\).
Pin unused processors to a fixed program returning one.
Unique trace extension and the independent private branches
prove the equality over \(\mathbb Z\).
The generator lists at most \(Rn\) slots and their literals in
the asserted time.  Padding descriptions to \(R\) words fixes
one common topology.

For the second construction set \(U=T_+\), fix \(a=1/20\), and
group the rows into buckets of
\[
 S=2^{\lfloor a\log_2n\rfloor}.
\]
The low row bits specify the offset inside a bucket. The high
bits specify a lane \(x\in\{0,1\}^h\).
Put each bucket at cursor zero in the network with positions
\((j,x)\), \(j\in\mathbb Z/h\mathbb Z\), and arcs
\[
 (j,x)\longrightarrow(j+1,x),\qquad
 (j,x)\longrightarrow(j+1,x+e_j).
 \tag{\(\dagger\)}
\]
Add parallel zero-width slots to reach degree \(d_0\).
For a prescribed cross-bucket XOR mask, traverse one cursor cycle,
flipping its coordinates when active.
At each stage the lane map is a permutation. The already flipped
coordinates recover the source lane from a relay lane.
Reserve slots by mask, link type, low source offset, and bit
position.
Equality constraints along a used route have a unique extension.
Unused slots are pinned to zero.  The bounds are
\begin{equation}\label{eq:clock-bucket-bounds}
 P=O((U/S)\operatorname{poly}(w)),\qquad
 D=O(S\operatorname{poly}(w)).
\end{equation}
Slot ranges, masks, and bucket intervals are generated in
\(P\operatorname{poly}(w)\) public ticks, without scanning the
\(S\) offsets of every bucket.
On specified arguments a bucket checks its \(S\) rows and a relay
checks its equalities and padding, in
\(O(S\operatorname{poly}(w))\) local RAM steps.
Initialization literals are the only dependence on the supplied
description.

Choose rational \(z>0\) small enough that, with
\(t=\lceil z\log_2n\rceil\), one has \(C^t\le S^{1/4}\) for all
large \(n\).
The \(h=\log_2(U/S)+O(1)\) lane coordinates satisfy \(b_0t\le h\),
because \(h\) has order \(n^\rho\).
Generate one admitted history of
Lemma~\ref{lem:port-compression-extension} and guess every final
arc string once.
History work is \(P\operatorname{poly}(w)\).
The number of shared guessed bits is at most
\[
 O(2^{-t}P(D+1))\le Un^{-z}\operatorname{poly}(w).
\]

For each final position, follow its recorded immediate preimages
and issue the recursive local records, final arguments, slices,
ties, and field identifiers as one private job.
Give identifiers local to that job.
Include the literal description words in the initialization range
of each old bucket, visiting actual words and skipping padding.
Every original bucket moves intact to exactly one final position,
so those literals cost \(O(R)\) words globally.
For the aggregate communication bound, send a final shared string
only to its two incident final jobs.
A recursive occurrence contributes an identifier, interval, and
map or tie description of \(\operatorname{poly}(w)\) bits.
The histories and these descriptors therefore cost at most
\(C^tP\operatorname{poly}(w)\) bits in total.
An old bucket is sent by its row range and size parameters.
Its row predicates and tables are generated inside the private
checker from those indices.
Hidden fields are guessed privately, and expanded row tables
are not transmitted.
Thus the only value strings sent publicly are the final shared
arguments and the actual initialization literals.
This distinguishes the following coarse per-job size bound
from the sharper aggregate bound
\eqref{eq:clock-public-cost}.
For each of the fixed number of scalar parameters, publicly guess
a local exponent, include it as a claim, and add it to the public
total. Use one fixed-width binary encoding of each exponent,
so that an accepted local path can validate only one encoding.
The number of map factors and their degrees are polynomial in the
displayed parameters, so each local exponent and its total have
\(O(w)\) bits.

A job has length at most
\[
 (C^t)^2(D+S+1)\operatorname{poly}(w)<n^{1/4}
 \tag{\(\ddagger\)}
\]
after decreasing \(\rho\).
Let \(B=(C^t)^2(D+S+1)w^q\), with one fixed sufficiently large
\(q\).  It bounds the expanded local records and fields.
The private RAM guesses the hidden fields, verifies map patterns
and ties, evaluates the moved Boolean factors, and checks the
exponent claims.
Charge \(B^2\operatorname{poly}(w)\) per map occurrence and
\(S\operatorname{poly}(w)\) per old bucket.
The resulting work is
\[
 C^t(B^2+S)\operatorname{poly}(w)
       \le n^{13a/4}\operatorname{poly}(w)<n^2.
\]
A tape simulation by scans and a fixed universal interpretation
fit within \(n^{20}\) steps.
One fixed private program implements these checks and rejects
malformed records within the cap.
It receives no scalar value or unsupplied external memory.

Including rejected histories and every transmitted bit, the
public cost is
\begin{equation}\label{eq:clock-public-cost}
 (C^tP+R+Un^{-z})\operatorname{poly}(w)
 =O\left(U(n^{-3a/4}+n^{-z}+n^{-1-b})
                         \operatorname{poly}(w)\right).
\end{equation}
Choose \(b>0\) so that \(4b<\min\{a/2,z\}\), then choose
\(\rho>0\) smaller than all finitely many positive margins in
\eqref{eq:clock-public-cost}, \((\ddagger)\), and the earlier
processor and private-time estimates.
Since \(w=\Theta(n^\rho)\), the public cost is \(o(T_-)\).
All exponents on \(w\) were fixed before this choice.
The clock and layout parameters require only integer
comparisons on \(O(w)\)-bit integers. For example, if
\(z=u/v\) with \(u,v\) positive integers, \(t\) is the
least integer with \(2^{tv}\ge n^u\). Similarly, for
\(b=p/q\), compare \(T^q\) with \(R^q n^{q\pm p}\)
to compute the two integer caps by binary search.

Fix a history and its shared bits.
If \(N_v(e)\) is the number of successful private paths with
exponent claim \(e\), its exact local contraction is
\(\sum_eN_v(e)\boldsymbol\alpha^e\).
A tuple of public claims \((e_v)_v\) has
\(\prod_vN_v(e_v)\) completions, all with weight
\(\boldsymbol\alpha^{\sum_ve_v}\).
Summing claims gives the product of local contractions.
Summing shared bits and histories gives
\eqref{eq:port-parameter-expansion}.
This proves the ring-valued equality with its time and
multiplicity statements.
\end{proof}

\section{Enumerating a contraction formula}
\label{sec:enumerable-contraction}

For a characteristic admitting expansion, the topology of a
closed bit network of volume \(s\) and maximum degree at most
\(s^{1/20}\) determines a contraction formula that can be
\emph{listed} in \(2^{O(s^{1-\eta})}\) bit operations for some
\(\eta>0\). In the proof of OpenAI's enumerable contraction theorem
\cite[Theorem~13.1, pp.~57--58]{OpenAICircuit2026}, the decisive
feature of \eqref{eq:port-parameter-expansion} is that once
the shared bits are fixed, the costs of enumerating the local
sums add. A joint enumeration of all private bits could still
cost exponential time.

We route the demands using the binary rearrangeable networks
of Bene\v{s} \cite[Theorem~1 and Section~IV, pp.~1646--1649]{Benes1964Read}.
The coordinate description below gives a unique extension of
each wire assignment, so the routing preserves the contraction
in every characteristic.

A closed bit network has a finite vertex set and a finite list
of wires, each wire joining two designated tensor arguments.
Loops and parallel wires are allowed.  A loop contributes two
arguments to its vertex.  At a vertex \(v\) the local tensor is
a function
\[
 T_v:\{0,1\}^{\deg(v)}\longrightarrow F.
\]
Its volume is \(|V|+|E|\), and its contraction is
\[
 A(T)=\sum_{\omega:E\to\{0,1\}}
           \prod_{v\in V}T_v(\omega|_v).
\]
A query leaf names a vertex and one complete bit string for
its arguments.  Thus an arithmetic formula with query leaves
is a tree of binary additions and multiplications, fixed
prime-field constants, and such tensor-entry queries.  Its
construction has access to the topology but does not inspect
the values returned by the queries.

\begin{lemma}[Permutation routes in the binary cursor network]
\label{lem:binary-cursor-permutations}
For every \(h\ge1\), every permutation of \(\{0,1\}^h\)
has routes using the bit-coordinate stages
\[
 0,1,\ldots,h-1,h-1,\ldots,1,0,
\]
such that every stage is a permutation of the lanes.
At a stage for coordinate \(j\), a route either keeps its
lane or changes its \(j\)-th bit.  The routes are computable
in time polynomial in \(2^h\).
\end{lemma}

This is the binary stage form of
\cite[Theorem~1 and Section~IV, pp.~1646--1649]{Benes1964Read}
used in \cite[Section~13.2, p.~58]{OpenAICircuit2026}.
Pair the lanes differing in bit zero on both sides. The
demand graph on these pairs is bipartite and two-regular.
Alternate the two colors on each cycle, including parallel
pairs. The first and last switches put each color onto its
own half and restore the destination bit. Recurse on the
other bits. At the middle two consecutive switches in
coordinate \(h-1\) compose to one, and a single switch can
be extended by an identity there. Hence the doubled middle
stage has exactly the same routing power. Fixing the routes
then gives one internal assignment per original assignment.

\begin{theorem}[Enumerable contraction in the expansion class]
\label{thm:enumerable-contraction}
For the characteristic and compression data of
Lemma~\ref{lem:port-compression-extension}, there is
\(\eta>0\) with the following property.
A closed bit network of volume at most \(s\) and maximum
degree at most \(s^{1/20}\), over any field of that
characteristic, has a contraction formula with
\[
                    2^{O(s^{1-\eta})}
\]
arithmetic operations and local-entry queries.
The topology determines the formula.  A deterministic
algorithm lists it in the same bound of bit operations,
using only the fixed constants in the prime field.

In characteristic zero, when every queried entry is an
integer of at most \(s^{O(1)}\) bits, evaluating the formula
uses \(2^{O(s^{1-\eta})}\) bit operations in addition to
the time spent answering the entry queries.
\end{theorem}

\paragraph{Proof outline.}
Place the local tensors in a moderate number of lanes,
balancing their argument counts.  Split the resulting
wire demands into permutations and route each permutation
through the binary cursor network.  This gives the
bounded-degree format required by the compressor, with
an explicit equality-preserving map of bit assignments.
A logarithmic number of compression blocks leaves few
shared bits and few private bits at each final position.
We enumerate the shared assignments once and the private
assignments separately at each position.  The same
enumeration lists a formula tree.  Finally, fixed rational
denominators control all intermediate bit lengths.

\begin{proof}
All constants below depend only on the fixed compression
data, and on the fixed polynomial entry-bit bound in the
last assertion.  Finitely many small volumes are handled
by direct summation.  We therefore take \(s\) large enough
for the displayed estimates, and put \(L=\log_2s\).

\paragraph{Balancing the input tensors.}
Choose the least positive integer \(h\) such that
\[
 P=h2^h\ge s^{9/10}.
\]
Minimality gives \(P<4s^{9/10}\) for \(h\ge2\).
The test is the integer comparison \(P^{10}\ge s^9\).
Also
\[
 h\le\lceil(9/10)L\rceil,\qquad
 h\ge(9/10)L-\log_2h.
\]
Thus \(h=\Theta(L)\), and \(h\ge(4/5)L\) for all
sufficiently large \(s\).

Use positions \((j,x)\), with
\(j\in\mathbb Z/h\mathbb Z\) and \(x\in\{0,1\}^h\).
There are base arcs with masks \(0\) and \(e_j\)
from \(j\) to \(j+1\).  Their actual arcs are
\[
 (j,x)\longrightarrow(j+1,x),\qquad
 (j,x)\longrightarrow(j+1,x+e_j).
\]
The base is loop-free because \(h\ge2\).  Add
parallel zero-width slots to make its incoming and
outgoing degrees equal to the fixed \(d_0\).

Place all original tensors at the positions \((0,x)\).
Give a tensor weight \(1+\deg(v)\), and place each
successive tensor in a lane of least current weight,
breaking ties by the lane order.  The total weight is
\[
 |V|+2|E|\le2s.
\]
Immediately before its last addition, any lane has
weight at most the then-current average.  Its final
weight is therefore at most
\[
 q:=\left\lceil\frac{2s}{2^h}+1+s^{1/20}\right\rceil
       =O(s^{1/10}L).
\]
In particular, at most \(q\) arguments and at most
\(q\) local factors are assigned to a lane.
One can compute \(q\) by integer comparisons as well.
For a candidate \(q\), test that \((q-1)2^h-2s\) is
nonnegative and its twentieth power is at least \(s2^{20h}\).

\paragraph{Routing every original wire.}
Orient each original wire by a fixed rule, retaining
the two distinct argument slots of a loop.  Form a
bipartite multigraph on two copies of the lanes.
Each wire joins the lane of its source argument to
the lane of its destination argument.  Both degrees
are at most \(q\).  Complete this graph to a
\(q\)-regular bipartite multigraph by pairing unused
source and destination slots.  The two numbers of
unused slots agree.

At each positive remaining degree \(r\), the multigraph
satisfies Hall's condition. Counting edges incident to a set
\(S\) of left vertices gives \(r|S|\le r|N(S)|\).
To find a perfect matching, start with the empty matching.
From an unmatched left vertex \(u\), search along unmatched
edges from left to right and matched edges from right to left.
If the search reaches an unmatched right vertex, reverse the
matching status along the resulting simple path. This increases
the matching size by one.

Otherwise let \(S\) and \(T\) be the reached left and right
vertices. Every neighbor of \(S\) belongs to \(T\), since the
matched edge at any reached left vertex other than \(u\) is
the one by which it was reached. Thus \(N(S)=T\), and the
matching pairs \(T\) bijectively with \(S\setminus\{u\}\).
This contradicts Hall's condition. Hence the search always
augments until the two equal sides are perfectly matched.
Removing the matching leaves a regular multigraph of degree
\(r-1\). Repetition gives \(q\) permutations. With fixed
orders on vertices and edges all searches are deterministic,
and their total time is polynomial in the graph size.

Route each permutation by
Lemma~\ref{lem:binary-cursor-permutations}.
The stages \(0,\ldots,h-1\) are one forward trip
around the cursor.  The stages \(h-1,\ldots,0\)
are one reverse trip along the same actual arcs.
Reverse traversal is allowed because a bit equality
does not orient its two arguments.  Give the forward
and reverse passes different slots.  A permutation
uses each actual arc at most once per pass, since
there is one item per lane at every stage.
Consequently the maximum actual width is at most
\(2q\).  Delete all padding demands.

Name every routed bit slot by its original wire,
its pass and its position along the route.
A route can visit the same position twice. These
names keep its two visits separate.  Insert an
equality at every consecutive pair of its slots.
Every original bit assignment extends uniquely
to all routed slots by copying that wire's bit,
and every assignment satisfying the inserted
equalities is obtained in this way.  The original
tensor arguments keep their original ordering.
This is a weight-preserving bijection and proves
equality of contractions, including loops,
parallel wires, and disconnected input networks.

At a position multiply the original tensors
placed there and the routing equality factors.
The number of these factors and argument slots
is \(O(q)\).  Thus the initial network has
\(P\) positions, maximum width
\[
                         D=O(q),
\]
and its local factors can be expanded into
\(O(q)\) original-entry queries and elementary
equality tests.  All this preprocessing is
polynomial in \(s\) and depends only on topology.

\paragraph{A definite number of compression blocks.}
Let \(C>1\) and \(b_0\) be the constants in
Lemma~\ref{lem:port-compression-extension}, increasing \(C\)
to a fixed power of two if necessary. Put
\[
 c=\max\{1,\log_2 C\},\qquad
 a=\min\{(4b_0)^{-1},(40c)^{-1}\},\qquad
 t=\lfloor aL\rfloor,\qquad \eta=a/2.
\]
Thus \(c\) and \(1/a\) are integers, and \(t\) is the
largest integer with \(2^{t/a}\le s\). This choice avoids
rounding real logarithms in the listing algorithm.
For large \(s\), \(t\ge1\), and
\[
 b_0t\le L/4\le h,\qquad
 C^t\le s^{1/40},\qquad C^{2t}\le s^{1/20}.
\]
The lemma therefore applies to this exact
base-and-lane network.

Its final shared bit string has length
\[
 Z=O(2^{-t}P(D+1))
   =O(s^{1-a}L).
\]
At a final position there are at most \(C^t\)
private field occurrences, each of length at
most \(C^t(D+1)\).  Expanding an old local
factor into its original tensors and routing
ties contributes at most \(O(C^t q)\)
factors.  In particular the private-bit count
and the additional local description size
are bounded by
\[
 U=O\bigl((C^{2t}(D+1)+C^tq)L\bigr)
   =O(s^{3/20}L^2)\le s^{1/4}
\]
for sufficiently large \(s\). The extra \(L\) allows for the
addresses of the original queries, fields and factors.
The work and the number of arithmetic leaves
needed for one specified private assignment
are polynomial in \(s\), since the map tests and
monomial exponents have the explicit bound
of the compression lemma.  A monomial in the
fixed scalar parameters can be written as
a product tree of its indicated degree.

\paragraph{Listing the exact formula.}
The history generator takes at most
\[
                G=O(P\operatorname{polylog}s)
\]
bit operations and guesses on every path.
Enumerate binary tapes of this maximum length.
Simulate the generator in its fixed order.
After its last requested guess, require every
unused tape bit to be zero.  Its successful
paths are then represented exactly once.
The bijection with valid histories is the
one in the compression lemma.  Neither the
generator nor this padding test queries an
original tensor value.

For each history \(\lambda\), enumerate the
actual final shared string \(z\).  At each
position enumerate exactly its private fields
\(y_v\), insert the indicated original query
leaves and the scalar monomials, and form
\[
 \sum_\lambda\sum_z\prod_v
       \left(\sum_{y_v}K_{\lambda,v}(z|_v,y_v)\right).
\]
This is the proved compression identity.
Use binary expression trees for its sums and
products.  A fresh copy of each local sum is
written for each outer assignment, so the
result is a formula and uses no shared
subexpression convention.

There are at most \(2^G\) histories, at most
\(2^Z\) shared assignments per history, and
at most \(P\) local sums of at most \(2^U\)
terms each.  Both the number of formula nodes
and the time to write them are at most
\[
        2^{G+Z+U}P\,s^{O(1)}.
\]
Since \(P=O(s^{9/10})\), \(\eta=a/2\le1/80\),
and a fixed power of \(\log s\) is dominated
by every fixed positive power of \(s\), we have
\[
 \begin{split}
 G+Z+U+O(\log s)
 &=
 O\bigl(s^{9/10}\operatorname{polylog}s
           +s^{1-a}\log s+s^{1/4}\bigr)\\
 &=O(s^{1-\eta}).
 \end{split}
\]
This proves the operation, query, and listing bounds.

The parameters of the compression lemma lie
in the prime field.  The inclusion of that
prime field into \(F\), together with the
original-entry query symbols, sends every
coefficient and every finite tensor identity
to its value over \(F\).  Thus the same
topology-generated formula works over every
field of the specified characteristic.

\paragraph{Integer bit complexity.}
In characteristic zero the fixed parameters
are rational.  Choose a positive integer \(m\)
clearing all their denominators.  Every local
term has a denominator dividing a polynomial
power of \(m\), and its total degree in the
input entries and fixed numerators is polynomial
in \(s\).  These bounds remain polynomial when
multiplying the at most \(P\) local sums.
The logarithm of the number of resulting
monomials is at most
\[
          G+Z+\sum_v |y_v|=s^{O(1)}.
\]
Hence a common denominator for every intermediate
value is a polynomial power of \(m\), and the
numerator has polynomial bit length when each
input entry does.  The triangle inequality
bounds the absolute numerator even in the
presence of negative coefficients and cancellation.
Exact addition and multiplication of these
rational representations use polynomially many
bit operations per formula node.  That factor
is absorbed in \(2^{O(s^{1-\eta})}\).
Concretely, store a rational value as a pair
\((a,e)\) representing \(a/m^e\).
For addition use the denominator exponent
\(\max(e_1,e_2)\) and multiply each numerator
by the corresponding nonnegative power of \(m\).
For multiplication multiply the numerators
and add the exponents.  These operations need
no factorization or cancellation of denominators.
The polynomial exponent and bit-length bounds
just proved apply to every resulting pair.
The time for the original-entry queries is
added separately, as asserted.
\end{proof}

\section{Iterating a local wire identity on a windowed host}
\label{sec:windowed-host}

OpenAI's proof of the stretch theorem
\cite[Theorem~3.1 and \S\S6--9]{OpenAI2026} asks how to turn a
saving on one orthogonal crossing into a saving on many copies
of a computation.  The copies have different internal connections,
and the procedure that finds the saving must itself run within
the reduced time budget.  We give the geometric part of that
argument here.  The transformation leaves the open indices intact,
so it can be used inside any larger contraction.

There is an important distinction between this implication and
the expansion argument in Section~\ref{sec:expansion-clocks}.
The original proof treats the existence of a strict Euclidean
shortening as one side of a dichotomy.  The Euclidean price
theorem~\cite[Theorem~1.1]{OpenAIEuclidean2026}, already in the finite-dimensional form of Theorem~\ref{thm:finite-dimensional-flats-reconstructed},
rules out that side.  Indeed \eqref{eq:nonshortening-from-flats}
gives \(2Dm\le w+2D\log_2 A\) even for a limit of sums.
An identity over a smaller field would still hold over its
algebraic closure.  We give the original implication independently
of this obstruction, through
Theorem~\ref{thm:original-shortening-stretch}.
The placement of transcripts, the distribution of exterior
links and the counting compiler also apply on their own.
Section~\ref{sec:boundary-counting-contradiction} will use the
distinct hypothesis of expansion for the class \(\mathcal X_\chi\).

\subsection{The local data and their grouped use}

A local datum consists of integers \(D\geq2\), \(m\geq1\),
\(A\geq1\), and an exact identity for \(D\) independent bundles
of \(m\) binary wires between the terminal pairs \(-e_j,e_j\).
We write the identity as
\begin{equation}\label{eq:window-local-identity}
 C_{D,m}=\sum_{a=1}^A N_a.
\end{equation}
Each \(N_a\) is a finite bit tensor network in the unit ball,
with the same external spaces.  Write \(w\) for the largest
wire-length cost of a summand, including cables to the terminals.
For the shortening implication we assume rational positions
and an integer
\(b\geq\lceil\log_2 A\rceil\) with
\begin{equation}\label{eq:window-saving}
 w+2Db\leq(1-\nu)\,2Dm,
 \qquad \nu>0.
\end{equation}
Fix a coefficient field \(k\).  All tensor entries, actual sums,
coefficient closures and linear spans in this section are taken over
that same field.  If the local datum is obtained from a coefficient
closure over an algebraic closure, we take \(k\) to be that algebraic
closure.  Descent to a smaller field requires a separate argument.

We explain why the strict inequality
\(w+2D\log_2 A<2Dm\) of \cite[\S2]{OpenAI2026} would suffice
for this normalization.  Suppose the left side of
\eqref{eq:window-local-identity} is initially given in the coefficient
closure of the sums for fixed finite layouts.  For any integer
\(t\geq1\), its \(t\)-th tensor power lies in the \(k\)-linear
span of the \(t\)-th powers of actual sums over \(k\).
Indeed, a \(k\)-linear functional annihilating the latter span pulls back to
a polynomial over \(k\) annihilating the original image, and hence
its coefficient closure over \(k\).  The annihilating linear
functionals characterize the span in the finite-dimensional tensor
power space, so this gives membership in that same \(k\)-linear
span.  If the original tensor coefficient space has
dimension \(d_0\), this span has dimension at most
\(\binom{t+d_0-1}{d_0-1}\), by the monomials of degree \(t\).
Choose a spanning subset from actual sums and express the required
power in that subset.  Expanding those sums gives at most
\(\binom{t+d_0-1}{d_0-1}A^t\) networks, each of cost at most
\(tw\).  Absorb each scalar coefficient in one local tensor.
The extra selector cost is \(O(\log t)\).  A strict linear saving
in \(t\) absorbs this cost and the rounding of the selector length
to an integer.  Move internal sites slightly towards the origin
before approximating them by rational points.  The sites then
remain in the unit ball, and continuity of the finitely many
costs preserves the strict inequality.

For \(j\) copies of \eqref{eq:window-local-identity}, group the
\(A^j\) choices by their multiplicities
\((j_1,\ldots,j_A)\), with \(\sum_a j_a=j\).
In the term with this fixed profile, send one word of \(j\)
selectors, of \(b\) bits each, from the origin to every terminal.
Encode \(a\in\{1,\ldots,A\}\) by the binary expansion of \(a-1\)
in exactly \(b\) bits, using the empty word if \(A=1,\ b=0\).
Reject invalid selectors and words with the wrong profile.
At each terminal, reorder its \(j\) consecutive
blocks by selector and order of occurrence, apply \(j_a\) copies
of \(N_a\), and undo the reordering.  Summing the selector words
and then the profiles gives the original tensor-power expansion,
with each word occurring once.  The cost per profile is at most
\(j(w+2Db)\).  Its number of cable descriptions is bounded
independently of \(j\), since a cable of width \(s\) in \(N_a\)
becomes one cable of width \(sj_a\).  New expanded local loads
are \(O(j)\).  The public profile-counter and cable-interval
operations take polynomial time in \(\log(j+2)\) and the number
of input cable records, without listing the bits in a cable.
Checking a selector word and performing its terminal permutation
are local tensor operations.  We count their \(O(j)\) input
width in the expanded load and account for their evaluation time
separately.

\subsection{Sites, costs and records}

Put \(q=2^D\).  A site at integer radius \(a\) has a height
\(h\in(\mathbb Z/\ell\mathbb Z)^q\) and, on each of the \(q\)
cycles, a binary lamp label specified outside the interval
\([h_i-a,h_i+a]\).  Endpoints and intervals are cyclic.
For \(2a+1<\ell\), the number of sites is
\begin{equation}\label{eq:window-site-count}
 V_a=\ell^q2^{q(\ell-1-2a)}.
\end{equation}
Two neighboring heights differ by one on one axis.  Their labels
must agree wherever both are specified.  During one transformation
we also allow heights on a fixed rational grid.  Their omitted windows
are centered at the coordinatewise floors.  A charged cable has a
short cyclic displacement \(v\) with \(\|v\|\leq1\), and its
endpoint labels agree on their common domain.  Its cost is its bit
width times \(\|v\|\).  Zero-length cables cost zero.

Let \(W\) be the total charged cost.  If \(z_x\) is the number
of incident bits of positive-length charged cables at site \(x\), put
\begin{equation}\label{eq:window-concentration}
 Z=\sqrt{V_a}\left(\sum_xz_x^2\right)^{1/2}.
\end{equation}
For a rational grid use its actual sites in the sum.  Its fixed
denominator changes the site-count comparison only by a constant.
Uncharged cables and external ports retain their index names and
are carried with their endpoint boxes.  They are not counted in
\(W,Z\).

A public record names a local box, a cable interval or one of its
ends by constantly many indices.  The expanded load also counts
all incident widths, including uncharged widths, all local slot and
input bits, and the number of elementary factors represented by a
bundled description.  A fixed table or a validator counts as a box
with its input width.  Its private running time is separate.  Several
boxes at the same site keep distinct factors and index names.
Co-location therefore never identifies indices that were previously
independent.

\begin{lemma}[One epoch on the windowed host]
\label{lem:windowed-epoch}
Every fixed local datum \eqref{eq:window-local-identity}--%
\eqref{eq:window-saving} determines constants
\(K_0\geq2\), \(C_*\geq2\), \(\lambda>0\), \(c\geq1\)
and the following exact transformation.  Take \(K_0\) networks
at radius \(a\), with integer heights and charged neighbor steps,
and take \(\ell\) large enough that \(a+c\leq\ell/4\).
Their tensor product is an ordinary sum of networks at radius
\(a+c\), again with integer heights and charged neighbor steps.
Every term satisfies
\begin{equation}\label{eq:window-epoch-bound}
 W_{\rm out}+\lambda Z_{\rm out}
 \leq K_0\left(\frac12\max_i(W_i+\lambda Z_i)+C V_a\right),
\end{equation}
where \(C\) depends only on the datum.  The largest per-site
public record count and expanded load, each measured with one added,
grow by factors at most \(C_*\).

The terms have canonical successive profile indices.  Given those
indices as they are reached, the public construction of one term
takes \(\widetilde O(P+V_a)\) work, where \(P\) is its input
public record count.  The hidden factors are fixed powers of the
logarithms of total sizes, expanded loads and names.  This bound
does not expand a cable of width \(s\) into \(s\) public records.
External contractions may be applied before or after this identity.
\end{lemma}
\paragraph{Proof outline.}
Random motions balance the cable counts in orthogonal bins.
Disjoint requests then apply the local saving without reusing a cable.
A quadratic conditional-expectation objective controls the unserved
width and the new incidence norm together. After a fixed number of
steps, a common rounding of heights restores the integer host while
preserving a contraction of the combined potential.
\begin{proof}
We first combine \(K\) networks in a single step and then perform
\(b_0\) such steps on a \(K\)-ary tree.  The fixed integer
\(b_0\) is chosen before \(K\).  All displacement types and grid
denominators appearing in these \(b_0\) steps can consequently be
fixed independently of \(K\).

\paragraph{Motions and bin vectors.}
For each incoming network independently choose a uniform signed
permutation of the \(q\) axes, a uniform height translation on a
fixed rational grid of the torus, and a uniform full binary XOR
pattern on its \(q\) lamp cycles.  At each step take as translation
grid a product of identical cyclic subgroups containing every
possible incoming endpoint and midpoint, including their signed
permutations.  We can refine this grid from one step to the next.
Apply the same permutation, reflections and integer parts of
translations to the lamp indices.
Under reflection or fractional translation, the transported omitted
interval and the interval centered at the new floor differ at their
ends by at most two sites.  Increasing the radius by two makes
every new known lamp bit an old known bit.  Thus each motion carries
valid cables to valid cables of the same Euclidean length.

Only a bounded number of known lamp bits is forgotten.  Each motion
therefore has bounded fibers, uniformly in \(a,\ell\) and the
payload widths.  The heights themselves undergo an isometry.  Only
these forgotten label bits can cause two sites to coincide.  The
number of possible preimages is at most \(2^{Cq}\) for a fixed
constant \(C\).

Orient charged cables in advance.  Bin each positive-length cable by
its midpoint height, its oriented displacement vector, and the
midpoint lamp label at a radius another two larger.  All lamp bits
requested by this midpoint label are known at both ends, because
the displacement length is at most one.  A fixed common rational
grid contains all endpoint heights and midpoints.  Initially the
displacements are coordinate unit vectors.  Subsequent gadget
positions are rational linear combinations of earlier vectors, as
shown below.  There are therefore only finitely many displacement
types through the prescribed \(b_0\) steps.  Include their signed
permutations and all empty bins.  The total number of bins is
\(O(V_a)\), and their nonzero lengths have a fixed positive minimum.

Let \(Y_i\) be the vector of bit counts in the bins after the
motion of network \(i\).  For each cable, conditional on the
signed permutation, translation sends the midpoint uniformly
over the whole grid.  Independently, the XOR pattern makes the
known bits at this midpoint independent uniform bits.  Signed
permutations are themselves uniform.
Consequently \(\mu_i=\mathbb E Y_i\) is invariant under every
signed permutation of the displacement alone, while the midpoint
and its label are kept fixed.  Each bin receives contributions from
only boundedly many nearby sites.  Each site can affect only boundedly
many bins.  Bounded fibers of the motion give
\begin{equation}\label{eq:window-bin-norm}
 \|Y_i\|_2\leq C Z_i/\sqrt{V_a}.
\end{equation}
This is the elementary inequality
\((\sum_{j=1}^s b_j)^2\leq s\sum_j b_j^2\), applied to the
bounded incidence relation between old sites and bins.  Uniformity
over \(\Theta(V_a)\) positions for each displacement type gives
\begin{equation}\label{eq:window-mean-norm}
 \sqrt{V_a}\,\|\mu_i\|_2\leq C W_i.
\end{equation}
Here the positive minimum length bounds total positive-length bit
width by a fixed multiple of \(W_i\).

\paragraph{Disjoint orthogonal requests.}
Index the \(q\) axes by \(x\in\{0,1\}^D\).
Write \(x^{(j)}\) for the word with bit \(j\) flipped.
For \(1\leq j\leq D\), define the signed permutation by
\[
 A_j e_x=(-1)^{x_1+\cdots+x_{j-1}}e_{x^{(j)}}.
\]
These are the real signed matrices in the Clifford representation
\cite[\S3, (3), p.~4, and \S6, (24)--(25), p.~11]{BravyiKitaev2002Read}.
With tensor factors ordered as \((x_1,\ldots,x_D)\),
\(A_j=Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(D-j)}\),
where \(Xe_b=e_{1-b}\) and \(Ze_b=(-1)^b e_b\) for
\(b\in\{0,1\}\).  These real matrices act on positions,
independently of the tensor coefficient field.
Each \(A_j\) is symmetric and satisfies \(A_j^2=I\).
For \(i<j\), flipping bit \(i\) changes the sign in \(A_j\)
and flipping bit \(j\) does not change the sign in \(A_i\).
Therefore \(A_iA_j=-A_jA_i\).  Hence
\(\langle A_i v,A_jv\rangle=0\) for \(i\ne j\), and all
\(A_jv\) have length \(\|v\|\).

Write \(y=\sum_iY_i\), \(\mu=\sum_i\mu_i\).  In each bin,
divide its count into \(D\) equally sized integer pools, leaving
the remainder unserved.  For every seed bin with vector \(v\),
request pool \(j\) of the bin with vector \(A_jv\), at the
same midpoint and label.  Requests never overlap because each pool
\(j\) has the unique seed obtained by applying \(A_j\) again.
Serve the minimum requested pool size, rounded down to a multiple
of \(m\), in all \(D\) directions.

The served cables form an orthogonal crossing.  Apply the grouped
local identity in the frame \((A_1v/2,\ldots,A_Dv/2)\), centered
at the common midpoint.  This is a similarity of scale
\(\|v\|/2\), so it saves at least the fraction \(\nu\) of
the served length.  Its new positions are rational linear
combinations of \(v\), requiring no division by \(\|v\|\).
All new positions lie in the ball of radius \(\|v\|/2\) about
the midpoint.  A further fixed radius enlargement lets every new
site inherit its known label from the midpoint and agree with the
old endpoint.  All new segments have length at most one.
Unserved cables remain present.

Because \(\mu\) is invariant under the \(A_j\), ideal counts
would serve every bin except for a bounded rounding loss.  The
minimum function is Lipschitz in the sum norm.  Summing the pool
deficits over seeds, and using the uniqueness of each pool request,
shows that the unserved length is at most
\begin{equation}\label{eq:window-unserved}
 C\bigl(V_a+\|y-\mu\|_1\bigr)
 \leq C\bigl(V_a+\sqrt{V_a}\|y-\mu\|_2\bigr).
\end{equation}
This bound accounts separately for the remainders modulo \(D\)
and the rounding down to multiples of \(m\).

\paragraph{Concentration and its deterministic choice.}
Independence gives
\[
 \mathbb E\|y-\mu\|_2^2
  =\sum_i\mathbb E\|Y_i-\mu_i\|_2^2
  \leq \frac{C K}{V_a}\max_i Z_i^2.
\]
Choose motions for which this squared deviation is no larger than
its expectation.  Below we give the algorithm for making that
choice.  The new incidence vector has bounded local dependence on
the bin counts, including the selector cables, whose width is
linear in served width.  No gadget is inserted at a zero served
width.  Equations~\eqref{eq:window-bin-norm}--%
\eqref{eq:window-unserved} yield
\begin{equation}\label{eq:window-step-pair}
\begin{aligned}
 W'/K&\leq(1-\nu)\max_iW_i
       +C K^{-1/2}\max_iZ_i+C V_a,\\
 Z'/K&\leq C\max_iW_i+C K^{-1/2}\max_iZ_i.
\end{aligned}
\end{equation}
The comparison between the old and new site counts in the definition
of \(Z'\) changes these constants only by a fixed factor.

We use the conditional-expectation decision-tree method, in the
form explained by Raghavan
\cite[\S6.3, equations~(6.7)--(6.10), pp.~47--49]{Raghavan1986ThesisRead}.
For the present finite random variables the objective is
\(\Psi=\|\sum_iY_i-\mu\|_2^2\), and all its conditional
expectations are computed exactly.  At each choice, select the
first option whose conditional expectation is no larger than the
current one.  Such an option exists because the current value is
the probability-weighted average of the next values.

Here are the operations needed to calculate those values.  For
each network, enumerate its signed permutations and grid translations,
then fix its \(q\ell\) XOR bits in order.  There are only
\(O(\ell^C)\) spatial choices, because \(q\) and the grid are
fixed.  With the spatial motion fixed, changing the remaining XOR
bits permutes bins and leaves \(\|Y_i\|_2^2\) unchanged.
The conditional mean is obtained by grouping bins with the same
midpoint, displacement and unaffected known lamp bits, and dividing
the total count in each group by its number of possible labels.
Sorting and prefix sums perform this averaging over the complete
bin list and cable-record list.  The identity
\[
 \mathbb E(\Psi\mid\mathcal D)
 =\left\|\sum_i\mathbb E(Y_i\mid\mathcal D)-\mu\right\|_2^2
   +\sum_i\left(\mathbb E(\|Y_i\|_2^2\mid\mathcal D)
              -\|\mathbb E(Y_i\mid\mathcal D)\|_2^2\right)
\]
uses independence of the still-unfixed motions.  It reduces every
comparison to these means and second moments.  Remaining spatial
choices are averaged by their explicit enumeration.  Denominators
are products of fixed finite choice counts and powers of two with
\(O(\ell)\) exponents.  Their bit lengths are logarithmic in the
host size and recorded widths.  As \(a+c\leq\ell/4\), we have
\(\ell=O(\log(V_a+2))\).  Thus all choices together take
\(\widetilde O(P+V_a)\) work.  No payload assignment is examined.

\paragraph{Local loads and integral rounding.}
Every bin and every new gadget is within bounded height distance
of its old sites.  Only boundedly many lamp positions can be lost
or filled in this neighborhood.  Hence only boundedly many old
sites can feed a fixed new site, and the converse bound also holds.
Pool intervals are formed in a fixed order of cable records.  Interval
intersections have total number linear in the two lists.  Grouping
copies of each fixed gadget type leaves a constant number of records
per incident old record.  The same statements hold for expanded
load, including identities and reblocking factors.  A one-step
growth factor may depend on \(K\), but not on the host size or
the widths.

After \(b_0\) steps choose a common offset in the unit cube,
round every height down after adding that offset, and route each
segment by successive coordinate steps.  For one coordinate,
the expected number of crossed integer levels is exactly its
absolute displacement.  Therefore the expected routed length is
at most \(\sqrt q\) times the previous Euclidean length.
The rational grid partitions the offset cube into only a fixed
number of cells on which all routed lengths are constant.  Enumerate
one offset in each cell and choose the first minimizing the total
length.  A fixed additional radius enlargement, for example six,
lets every label along the short route be inherited from the common
known bits of its endpoints.  Bounded local geometry again gives
constant factors for incidence norm and site loads.  Zero-length
local cables remain local because the offset is common.

Choose \(b_0\) so that
\(\sqrt q(1-\nu)^{b_0}<1/8\).  Iterate
\eqref{eq:window-step-pair}, dividing at each level by the number
of original networks below it.  Since \(b_0\) is fixed, the final
normalized length is at most
\[
 \frac18\max_iW_i
   +C_{b_0}K^{-1/2}\bigl(\max_iW_i+\max_iZ_i\bigr)
   +C_{b_0}V_a.
\]
The normalized final incidence norm has a fixed constant in place
of \(1/8\), and the same small coefficient on \(\max_iZ_i\).
First choose \(\lambda>0\) small enough to make its contribution
from \(\max_iW_i\) less than \(1/8\).  Then choose \(K\)
large enough that all remaining coefficients of
\(\max_iW_i\) and \(\max_iZ_i\) are less than
\(1/8\) and \(\lambda/8\), respectively.  Bounding both
\(\max_iW_i\) and \(\lambda\max_iZ_i\) by
\(\max_i(W_i+\lambda Z_i)\) gives
\eqref{eq:window-epoch-bound}, with \(K_0=K^{b_0}\).

All constants, the total radius increment and the maximum local
growth factor are now fixed.  Denote the latter by \(C_*\).
Every replacement was an exact identity with open indices.  Its
profile indexing was explicit and unique.  Composition on the tree
therefore gives the asserted ordinary sum, and multilinearity
permits any subsequent gluing of external ports.
\end{proof}

\begin{lemma}[Placing the transcript topology]
\label{lem:windowed-transcript-placement}
Let a network have \(t\) buckets, where \(t\) is a power of two,
with \(\widetilde O(1)\) cable descriptions and
\(\widetilde O(B)\) expanded load per bucket.  Its internal
cables join either consecutive bucket indices or indices differing
in one binary bit.  It has an exact placement with charged neighbor
steps at radius zero on a host satisfying
\[
 V_0=\widetilde O(t),\qquad
 W+\lambda Z=\widetilde O(tB),
\]
with the same local record and load bounds up to fixed powers of
\(\log(t+2)\).  The placement and all inserted identity records
are generated in \(\widetilde O(t)\) public work from the original
records and their regular index descriptions.
\end{lemma}
\paragraph{Proof outline.}
The reflected Gray map turns each permitted bucket adjacency into
at most two lamp changes. Cursor excursions implement these changes
with identity tensors, so each old cable has a unique extension.
The visible lamps determine its source bucket up to only
polylogarithmically many possibilities, which bounds the local load.
\begin{proof}
Choose the least integer \(\ell\geq2\) with
\(2^{q(\ell-1)}\geq t\).  In particular the radius-zero host
satisfies \(2a+1<\ell\), including when \(t=1\).
At height zero, identify the known lamp positions with
\(q(\ell-1)\) binary coordinates, padding unused coordinates
with zero.  Place bucket \(i\) at the binary-reflected Gray word
\(g(i)=i\mathbin{\mathrm{xor}}(i\!\gg\!1)\).
This is the binary-reflected Gray map given in
\cite[\S1.16, p.~41]{Arndt2010Read}.  In passing from \(i\)
to \(i+1\), a nonempty suffix of bits is flipped.  Taking
the XOR with the right shift cancels all but its highest bit.
For an XOR neighbor,
\(g(i\mathbin{\mathrm{xor}}2^j)=g(i)\mathbin{\mathrm{xor}}
(2^j\mathbin{\mathrm{xor}}2^{j-1})\), omitting the second term
when \(j=0\).  Thus at most two lamp bits change.

To change one lamp bit, move its cycle height from zero to that
position and back.  The bit is omitted at the turning point, so
the return path can have its new value.  All other passing bits
retain their original values.  Whenever a height-zero omitted bit
must be specified along the route, use zero.  This gives a
deterministic path of \(O(\ell)\) neighbor steps.  Changing two
bits concatenates two such paths.  Insert an identity tensor on
each internal point of the path.  Contracting these identities
returns exactly the old cable, with one internal assignment for
each fixed endpoint value.

At an intermediate site, the visible lamps determine the
original Gray word except at the positions being changed
and the one omitted on each cycle.  The number of these
exceptions is bounded in terms of \(q\) alone.  The cycle positions,
route phases and the two possible changed-bit locations contribute
only a polynomial in \(\ell\) possibilities.  Thus a site lies
on routes from only \(\widetilde O(1)\) original buckets.
This proves the local bounds.  The minimal choice of \(\ell\)
gives \(V_0=\ell^q2^{q(\ell-1)}=\widetilde O(t)\).
There are \(\widetilde O(tB)\) routed charged bits and each site
has \(z_x=\widetilde O(B)\).  Consequently
\(W=\widetilde O(tB)\) and
\(Z\leq V_0\max_xz_x=\widetilde O(tB)\), proving the claim.
\end{proof}

\begin{proposition}[The bulk replay capacity]
\label{prop:windowed-bulk-capacity}
Fix the constants of Lemma~\ref{lem:windowed-epoch}.  Set
\[
 T=\lfloor\tau\log_2 n\rfloor,\qquad
 R=K_0^T,\qquad \xi=\tau/3,\qquad
 r=2^{\lceil n^\rho\rceil},\qquad X_0=rn^{1-\xi}.
\]
Choose the positive constants first \(\tau\), then \(\rho\),
small enough that
\(R,C_*^T,2^T\leq n^{10^{-7}}\) and all fixed polylogarithmic
overheads below are \(O(n^{\xi/100})\).
For \(R\) transcript networks with
\(t=\widetilde O(rn^{.8})\), \(B=\lfloor n^{.2}\rfloor\)
and the topology of Lemma~\ref{lem:windowed-transcript-placement},
successive epochs give an exact sum whose charged intercell width
is \(o(RX_0)\) in every term.  There are
\(\widetilde O(rn^{.8})\) final cells, each with
\(O(n^{.001})\) public records and \(O(n^{.25})\) expanded load.
Constructing one complete term from its profiles takes
\(O(rn^{.82})\) public work.
\end{proposition}
\paragraph{Proof outline.}
Empty buckets ensure a cycle long enough for every epoch.
After dividing by the number of merged networks, the epoch bound
becomes a halving recurrence with a bounded additive term.
The chosen exponents make both terms smaller than the available
capacity, while the fixed local growth factors leave the required
record and load margins.
\begin{proof}
First add empty buckets, if necessary, so that the indexed list has
\(t'=\max(t,r)\) buckets.  Both numbers are powers of two, so
the placement lemma applies.  The old indices and every old cable
are unchanged.  Each new bucket has the empty tensor, whose value is
one, and no incident cable.  Consequently this padding changes
neither the tensor nor any old local load.  It ensures
\(r\leq t'=\widetilde O(rn^{.8})\), so the least allowed cycle
length satisfies \(\ell=\Theta(\log t')=\Theta(n^\rho)\).
The placement lemma gives
\(V_0=\widetilde O(rn^{.8})\) and
\(W+\lambda Z=\widetilde O(rn)\) for each input network.
At epoch \(j\), divide the potential of a merged network by
\(K_0^j\).  Equation~\eqref{eq:window-epoch-bound} gives the
recurrence
\(E_{j+1}\leq E_j/2+C V_{a_j}/K_0^j\).
Since \(V_{a_j}\leq V_0\), it follows that
\[
 E_T\leq2^{-T}\widetilde O(rn)+O(V_0)=o(X_0).
\]
For the first term the exponent saving is
\(\tau-\xi=2\xi\), larger than the stipulated overhead.  For
the second the saving is \(.2-\xi\), also positive.
The final heights are integral and all charged cables are neighbor
steps, so their total width equals their length.  Multiplication
by \(R\) proves the width claim.

The radius increase is \(O(T)=O(\log n)\), whereas
\(\ell=\Theta(n^\rho)\) after the empty-bucket padding.  Hence all epochs have
the required window room for sufficiently large \(n\).
Multiplying the initial local bounds by \(C_*^T\) gives the
two stated cell bounds.  There are \(O(RT)\) epoch applications.
Their site counts never exceed a fixed multiple of \(V_0\),
their local record counts stay below \(O(n^{.001})\), and their
remaining overheads have the stipulated fixed logarithmic degrees.
Thus \(O(rn^{.82})\) bounds their total public work, including
the initial regular lists and paths.  Profiles are recorded as
bounded integers in this same deterministic order.  Malformed values
and nonzero padding are rejected.  Their bit length fits the same
bound.  None of these operations expands internal payload bits.
\end{proof}

\section{Distributing exterior links with pairwise capacity bounds}
\label{sec:windowed-exterior-squeeze}

The bulk estimate controls the charged cables.  The uncharged
links can still join arbitrary cells, and a bound on total width
would allow a single pair of teams to receive more bits than it
can store.  We now bound the width for \emph{each} pair.
This argument applies to any collection of cells satisfying
the stated size bounds, independently of strict shortening.

We follow \cite[\S8]{OpenAI2026}.  The two groupings of a
square and the saving of one twelfth come from
\cite[\S\S2.4--2.6, pp.~9--13]{AnthropicETH2026}.
The integral factorization uses creation and contraction on an
exterior algebra, as in the Clifford pairing of Kac and Wang
\cite[\S4, pp.~37--38]{KacWang1993v1}.  See also Khoruzhii's
construction \cite[\S3]{Khoruzhii2026Assisted}.
We make the balancing choices by conditional expectation
\cite[\S6.3, pp.~47--49]{Raghavan1986ThesisRead}.

\begin{lemma}[Integral four-corner packet]\label{lem:integral-exterior-packet}
There are four fixed integer arrays such that, for indices
\(x,y,i,j\in[8]\),
\begin{equation}\label{eq:integral-exterior-packet}
 \delta_{xy}\delta_{ij}
 =\sum_{z=1}^{8} A(x,i,z)B(y,j,z)
  +\sum_{z=1}^{8} C(y,i,z)D(x,j,z).
\end{equation}
The first summand has rank at most eight across
\((x,i)\mid(y,j)\), and the second has rank at most eight across
\((y,i)\mid(x,j)\).  Across the other cut each has the trivial
rank bound sixty-four, with a fixed integral factorization.
These assertions hold after base change to every field.
\end{lemma}

\paragraph{Proof outline.}
Creation and contraction on the exterior algebra satisfy an
integral anticommutation identity. Restrict its input and output to
even degrees and factor through the odd degrees. Both parity
spaces have dimension eight, giving the two required factorizations
without division.
\begin{proof}
Use the ordered basis \(e_S\), \(S\subseteq[4]\), of
\(\Lambda_{\mathbb Z}(\mathbb Z^4)\).  Define
\[
 L_a e_S=\begin{cases}
 (-1)^{|S\cap[a-1]|}e_{S\cup\{a\}},&a\notin S,\\
 0,&a\in S,
 \end{cases}
 \qquad C_a=L_a^{\mathsf T}.
\]
Directly checking whether \(a,b\) belong to \(S\) gives
\(L_aL_b+L_bL_a=C_aC_b+C_bC_a=0\) and
\(C_aL_b+L_bC_a=\delta_{ab}I\).
Put \(P=(L_1,\ldots,L_4,C_1,\ldots,C_4)\) and
\(Q=(C_1,\ldots,C_4,L_1,\ldots,L_4)\).  Consequently
\(Q_yP_x+P_xQ_y=\delta_{xy}I\).
There are eight even basis states and eight odd basis states.
Taking its \((j,i)\) entry between even states and inserting
the odd states proves \eqref{eq:integral-exterior-packet}, with
\[
 A(x,i,z)=P_x(z,i),\quad B(y,j,z)=Q_y(j,z),\qquad
 C(y,i,z)=Q_y(z,i),\quad D(x,j,z)=P_x(j,z).
\]
The displayed sums are integral rank-eight factorizations.  For
the other cut, regard the summand as a \(64\)-by-\(64\) integer
matrix and use its factorization as itself times the identity.
These factorizations use integers throughout, so reduction in
characteristic two is allowed.
\end{proof}

\subsection{The cost of choosing between two groupings}
\label{sec:packet-grid}

The packet in Lemma~\ref{lem:integral-exterior-packet} uses three
bits on each diagonal of a rectangle. Its selector costs one bit,
and its two ranks cost three and six bits. Averaging over the two
groupings gives \(1+(3+6)/2=11/2\) shared bits per six input bits,
as in \cite[Sections~2.4--2.6]{AnthropicETH2026} and
\cite[Section~8]{OpenAI2026}. We now allow longer packets.
The larger construction of \cite[Section~2.7 and Appendices~A--B]{AnthropicETH2026}
already attains the limiting fraction \(1/\sqrt2\) and uses
recursive grouping for counting. See also
\cite[Proposition~3.2 and Section~4]{Majdoddin2026} for schedules
and lower bounds in the rewrite-and-merge model.
Here the output must still be a tensor with all its external
indices, with a bound on every pair of teams and a reconstruction
algorithm working on records. We first specify exactly what is
optimal about the local operation.

Put an \(h\)-bit wire on each diagonal. A fixed decomposition of
their product has \(J\) terms, with factorizations of widths
\(r_j,s_j\) on the row and column cuts. Here the widths count
rank indices, before taking logarithms. For \(H\) such rectangles
choose the cheaper grouping for the entire collection. The
grouping may depend on the word \(w\in[J]^H\) of term indices.
A common string for this word and the associated rank indices
needs at most
\[
  H\lceil\log_2 J\rceil+
  \min\left(\sum_i\lceil\log_2 r_{w_i}\rceil,
            \sum_i\lceil\log_2 s_{w_i}\rceil\right)
\]
bits, distributed over the corresponding pairs. The term
indices may be sent separately to those pairs. Each pair
checks the counts for its rectangles and uses the resulting
ordered indices to split the remaining bits into rank fields.
Invalid encodings have weight zero.

\begin{proposition}[The limiting fraction for a row or column cut]
\label{prop:packet-sharp}
The fraction \(1/\sqrt2\) of the \(2hH\) input bits is optimal
in the following sense. The worst-case cost is at least
\(\sqrt2 hH-\sqrt{4\sqrt2 hH}\), even allowing a single
fixed-length joint encoding of all words and their rank indices.
Integral tables attain \(\sqrt2 hH+O(H\log(2+h))\) uniformly
in \(H\), including the term indices. With joint encoding the
upper bound is
\[
 H\left(\sqrt2 h+(1+1/\sqrt2)\log_2(2+h)+O(1)\right).
\]
\end{proposition}
\begin{proof}
With \(x=y=h\) in Lemma~\ref{lem:crossing-all-shifts}
there are \(J=O(2+h)\) terms and
\[
 \frac{\log_2 r_j+\log_2 s_j}{2}
    \le \frac h2\big(\sqrt{2+2c_j}+\sqrt{2-2c_j}\big)
               +O(\log(2+h))
    \le \sqrt2 h+O(\log(2+h)).
\]
Average the two total costs. The integral factorization
includes the two local maps for each choice.
For joint encoding the number of states is at most
\[
 \sum_{w\in[J]^H}\min\left\{\prod_i r_{w_i},\prod_i s_{w_i}\right\}
 \le\left(\sum_j\sqrt{r_js_j}\right)^H .
\]
Use the bound for these very integer factorizations proved in
Theorem~\ref{thm:weighted-swap} at equal weights. This numerical
bound on a single code does not require the separate pairs to
decode it locally. The distributed construction uses the
separate fields above.

Conversely, sum the chosen terms on each of the two cuts.
Their two ranks together are at most the number of encoded
states, since a fixed word and rank tuple gives an outer
product across its chosen cut. The target is two wires of
dimension \(2^{hH}\) after grouping the corresponding corners.
For orthogonal directions in
Proposition~\ref{prop:crossing-deficits} both critical logarithms
are \(\sqrt2 hH\), \(W=2\sqrt2\), and \(L=2hH\).
At least one summand in \eqref{eq:crossing-deficits} is at least
\(1/2\), which gives the lower bound. This argument tests only
the two global cuts. It imposes no bound on further mergers of
the groups.
\end{proof}

\subsection{External indices and the capacities of individual pairs}
\label{sec:iterated-packets}

\begin{theorem}[Pairwise exterior capacity]\label{thm:windowed-exterior-squeeze}
Let \(R\to\infty\), \(R\le n^{10^{-7}}\),
\(r=2^{\lceil n^\rho\rceil}\), \(X_0=rn^{1-\xi}\),
where \(0<\xi<1\) is fixed and \(\rho>0\) is sufficiently
small. As in Proposition~\ref{prop:windowed-bulk-capacity},
the powers in the logarithmic overheads are fixed before
\(\rho\) is chosen. Suppose \(\widetilde O(rn^{.8})\) cells
have \(O(n^{.001})\) cable records each, with expanded
incident width \(O(n^{.25})\) and total intercell bit width
\(I\le RX_0/2+o(RX_0)\).

Fix \(0<\beta<1/2\). There is an exact sum of integral networks
with the same external indices and the original cells intact,
in which each unordered pair of distinct teams among \(R\)
teams shares at most
\begin{equation}\label{eq:exterior-pair-loss}
          O_\beta\left(\frac{X_0}{R}
                \left(\frac{\log n}{\log r}\right)^\beta\right)
\end{equation}
bits. Each team processes \(O_\beta(X_0)\) bit and packet
positions, including those internal to the team. The local
packet tables are fixed independently of \(n\). The public
description of a term, including all its histograms, and
its reconstruction take \(O(rn^{.82})\) bit operations on
records of length polynomial in \(\log(rn)\).
One may take \(\beta=1/2\) if the local tables may depend
on \(n\), with entries of bit length polynomial in \(\log n\).
The equalities are over \(\mathbb Z\), so any coefficient ring
is allowed.
\end{theorem}

\paragraph{Proof outline.}
One grouping suffices for the estimate \(11/12+o(1)\) of
\cite[Section~8]{OpenAI2026}. We apply the square-root schedule
of \cite[Section~2.7 and Appendix~A]{AnthropicETH2026} to an
open tensor. First collect the sparse records into a much
smaller graph. Thereafter we can afford polynomial work in
the order of this graph, even though its order is much larger
than any power of \(n\). We balance the \emph{sum} of the
width discrepancies and transmit the unmatched bits directly.
This allows the same argument to control the cumulative local
work and the width of every final wire.

\begin{proof}
Set \(T=RX_0\). Orient cables once, combining parallel
records with the same orientation by concatenation. An edge
of weight \(a\) is an equality on a string of \(a\) bits.
When its two ends become local it is summed there once.
The weights are counts of bit positions, not logarithms of
the entries in any local table. All choices of equalities
and of packet factorizations below hold as identities of
tensors at the original ports.

\smallskip\noindent\emph{Collecting the sparse records.}
Take \(D_0=2^{\lfloor(\log_2r)/1024\rfloor}\) buckets.
Put each cell into a least loaded bucket, using its original
weighted incidence as its load. The largest bucket load is
at most \(2I/D_0+O(n^{.25})=O(T/D_0)\). Combine cables
between buckets and treat internal cables locally.
Now give each bucket an independent uniform label in
\([D]\), with \(D=2^{\lfloor(\log_2 D_0)/8\rfloor}\).
Let \(L_\alpha\) be the total width at the ordered pair of
labels \(\alpha\), including equal labels, and \(I_0\) the
remaining interbucket width. Then
\begin{equation}\label{eq:exterior-label-variance}
 \mathbb E\sum_\alpha(L_\alpha-I_0/D^2)^2
 \le \sum_v\deg_w(v)^2=O(T^2/D_0).
\end{equation}
Indeed, disjoint edges are independent and the sum over label
pairs of the indicator covariances of two incident edges is
at most one. Count self-pairs too. If \(G_i\) is the original
load collected at label \(i\), then also
\(\mathbb E\sum_i(G_i-2I/D)^2=O(T^2/D_0)\).
Minimize the sum of these objectives by conditional expectation,
in the sense of choosing the first label that does not
increase the conditional mean. Thus all individual errors are
\(O(T/\sqrt{D_0})\). Treat each label as a vertex. The resulting
graph on \(D\) vertices has weight \(O(T/D^2)\) on each
ordered pair, and local work \(O(T/D)\) per vertex,
counting all original bit ends. Keep the original cells as
separate factors within their groups.

\smallskip\noindent\emph{A dense step.}
Write \(u=\log_2D\), \(p=\lceil80\log_2 n\rceil\). While
\(u\ge3p+2\), put
\[
 v=\lfloor(u-p)/2\rfloor,\quad d=2^v,\quad Z=d^2,\quad B=D/Z .
\]
Thus \(d\ge2^p\), \(B\ge n^{80}\). We will pass to \(d\)
vertices. Let \(S\le T\) be the current intervertex width.
Assume individual ordered pairs carry at most \(H/D^2\)
and each vertex carries at most \(H/D\) local positions,
including all earlier work. Initially \(H=C T\) suffices.
We may keep \(H\ge T\).

Assign the vertices uniformly to the \(Z\) places of a
\(d\)-by-\(d\) array, exactly \(B\) per place. For distinct
places \(i,j\), the width \(L_{ij}\) from \(i\) to \(j\) has mean
\(\mu=S B^2/(D(D-1))\), and
\begin{equation}\label{eq:packet-balanced-variance}
 \operatorname{Var}L_{ij}\le C H^2
  \left(\frac1{D Z^4}+\frac1{D Z^3}+\frac1{D^2 Z^2}\right).
\end{equation}
For two disjoint oriented edges the probability of both
landing on \(i,j\) is \((B)_2^2/(D)_4\), where
\((a)_k=a(a-1)\cdots(a-k+1)\).
Relative to \((B^2/(D)_2)^2\) this is at most \(1+O(1/D)\).
Two edges with one common vertex have joint probability at
most \(C/Z^3\), and the sum of their weight products is at
most the sum of squared incident widths, \(O(H^2/D)\).
For edges with the same two endpoints use \(C/Z^2\) and
the sum of squared pair widths \(O(H^2/D^2)\), allowing
both orientations. This proves the variance bound.

Choose a balanced assignment by revealing a random permutation
one position at a time, keeping the conditional mean of
\(\sum_{i\ne j}(L_{ij}-\mu)^2\) nonincreasing. By
Cauchy--Schwarz and \eqref{eq:packet-balanced-variance},
\begin{equation}\label{eq:exterior-padding-bound}
          \sum_{i\ne j}|L_{ij}-\mu|\le C H/\sqrt B .
\end{equation}
Every \(L_{ij}\) is also at most \(B^2H/D^2=H/Z^2\).
Consequently at most \(2H/d\) bits join places agreeing
in one or both coordinates, including internal edges.

On every rectangle pair the two oriented diagonals in the
direction of increasing row, then in the reverse direction.
Each ordered pair differing in both coordinates is used once.
For widths \(a,b\) pair \(\lfloor\min(a,b)/h\rfloor\) blocks
of \(h\) bits on each diagonal. The unused width is less
than \(|a-b|+2h\), with
\(|a-b|\le |a-\mu|+|b-\mu|\). Carry all unused bits directly.
The total width outside packets is at most
\(C(H/d+H/\sqrt B+hZ^2)\).

Use a table from Proposition~\ref{prop:packet-sharp} with
\(\lceil\log_2 J\rceil\le h\) and both rank costs at most
\(2h\), using the identity factorization on either cut if
necessary. For each rectangle and orientation record the
number of occurrences of each term. Choose the cheaper of
grouping by row or by column for the entire grid using these
counts. Resolve ties in a fixed order. With
\(\gamma_h=1/\sqrt2+O(\log(2+h)/h)\), the new total width is
\begin{equation}\label{eq:exterior-symbol-width}
              S'\le\gamma_h S+C(H/d+H/\sqrt B+hZ^2).
\end{equation}
Choose the constant in \(\gamma_h\) to give an upper bound
and take \(h\) large enough for \(\gamma_h<1\).

A group contains \(D/d\) old vertices. Between two groups
the raw weight in both directions together is at most
\(2H/d^2\). Both diagonals of any packet go between its
two current groups. Its new shared string uses at most
\(3h\) bits for \(2h\) raw bits. The new width between two
groups is therefore at most \(3H/d^2\). The previous local
work at one group is at most \(H/d\). Its new work consists
of the raw ends, the rank and selector positions and the
local tests on them, at most a constant times \(H/d\).
Counting bit and packet positions, \(H'=128H\) suffices
for both invariants. Summed over the entire graph, the new
local work is \(O(S)\), since only the current edges are
processed.

\smallskip\noindent\emph{Iteration and distribution.}
Replace \(D\) by \(d\) after every step. Since
\(2(v+p)\le u+p\le2(v+p)+1\), the number \(t\) of steps
satisfies
\[
  2^t=\Theta(\log r/\log n),\qquad
  p\le\log_2D_{\rm final}<3p+2,\qquad
  H=O(128^t T)=O(nT)
\]
for sufficiently small \(\rho\). Throughout, \(Z^2\le D_0^2\).
For \(h\) fixed or \(h=\lceil\log_2 n\rceil^2\) the error in
\eqref{eq:exterior-symbol-width} is \(O(n^{-38}T)\).
Since \(I\le(1/2+o(1))T\), induction gives \(S\le T\) at
each step. The final width \(S_f\) and the accumulated work
satisfy
\[
 S_f\le \gamma_h^t I+O_\beta(n^{-38}T),\qquad
 \sum_{j=0}^{t-1} S_j=O_\beta(T).
\]
Choose fixed \(h\) with \(\gamma_h\le2^{-\beta}\).
For the variable choice of \(h\), the extra factor over
\(2^{-t/2}\) is bounded because \(t\log(2+h)/h=O(1)\).
This proves the required saving in total width.

Assign final vertices independently and uniformly to the
\(R\) teams. For a pair \(a<b\) its width \(C_{ab}\) has
mean \(2S_f/R^2\). The local position total \(U_a\) at one
team has mean \(O_\beta(T/R)\). By the same incident-pair
calculation as in \eqref{eq:exterior-label-variance}, the
sum of all these variances is \(O_\beta(nT^2/D_{\rm final})\).
Use conditional expectation on the sum of squared
discrepancies. Each error is \(O_\beta(n^{-39}T)\), negligible
even compared with \(T n^{-1}/R^2\). Within-team strings
are now guessed locally once. Each is charged to its ends.
This proves the individual bounds.

\smallskip\noindent\emph{Exactness and public time.}
For a fixed histogram each pair reads selectors first and
checks the specified counts at both endpoints. It then
reads the corresponding fixed total number of rank bits.
Invalid rank indices and padding give zero. Each selector word
passes exactly one histogram test. Summing the rank indices
gives its term on the chosen grouping, and summing the words
gives the original equalities. A subsequent round may rewrite
even these selector and rank wires. Its identity holds on
their open indices before multiplication by the old local
tests. Contract the rounds in reverse order to recover the
original tensor. No uniqueness of a rank expansion or of an
individual nonzero contribution is presumed.

The first sparse pass uses sorting, prefix sums and a priority
queue on \(\widetilde O(rn^{.801})\) records.
Thereafter all choices depend on aggregate widths and on
histograms. To compute the conditional objectives exactly,
expand the squares, including products of means for disjoint
edges. Each term mentions at most four vertices. For sampling
without replacement use the falling factorials of the remaining
capacities, divided by the corresponding falling factorial
of the number of unassigned vertices. Thus a common denominator
uses only a bounded power of the order in bit-size estimates.
Even enumerating the choices, label pairs, pairs of edges and
the images of their endpoints takes at most \(O(D_0^{20})\)
arithmetic operations per round. Histograms have one counter
per term per oriented rectangle. Concatenations, splits and
assignments are lists of intervals with prefix sums, so this
description never loops over all payload positions.
The splitting into rank fields using the actual selector
prefixes is local, with one scan per string.
A local address can then be translated by binary searches
through the successive lists.

For variable \(h\) the tables themselves are constructible in
\(2^{\operatorname{poly}(h)}=r^{o(1)}\) work. Use
Theorem~\ref{thm:crossing-intervals}. Enumerate pairs up to the
first energy \(E\) with \(Q(E)\ge16\cdot 2^h\), selecting a
largest residue class, breaking ties lexicographically.
Lemma~\ref{lem:charged-count} gives \(E=O(h^2)\).
Use the same label list on both wires, hence \(X=Y\) in
Lemma~\ref{lem:crossing-all-shifts}. Its intervals have integer
length \(2+2h\), without any endpoint grouping. Enumerate the
two auxiliary sets in the minor expansion, truncating all
series beyond the degree bound \(M\), including the powers of
\(1-X^2\) in the reciprocal expansion. The binomial sums have
polynomial degree and polynomial bit length in \(h\).
Determinants of polynomial order preserve a polynomial bit
bound on their coefficients, by expanding the permutations
and multiplying coefficient lists. This also bounds the
record lengths of all table entries. For fixed \(h\) the
finite tables are part of the fixed algorithm.

All integer record operations have cost polynomial in
\(\log(rn)\). With \(\rho\) chosen as in the statement, the
sparse pass costs \(O(rn^{.82})\) and the remaining work,
including \(O(\log n)\) rounds and all counters, fits this
bound as well.
\end{proof}

This is an external-width estimate. The local load still counts
the original bit ends. In particular it does not supply the
bulk reduction in Proposition~\ref{prop:windowed-bulk-capacity},
whose premise is ruled out by \eqref{eq:nonshortening-from-flats}.
For a replay with a fixed set of coefficient names choose any
fixed \(0<\beta<1/2\). Only the resulting \(o(X_0/R)\)
shared width will be needed.

\section{Parse coefficients and reduction to a finite field}
\label{sec:parse-prime-descent}

We return to the expansion hypothesis and the two clocks of
Theorem~\ref{thm:two-clock-realization}.
The construction of Lemma~\ref{lem:full-parse-table} and the
argument for reducing coefficient relations modulo a prime
also serve the unsigned polynomial in
Section~\ref{sec:original-boundary-stretch}.
For a positive constant \(\sigma<\rho\), to be chosen after all
fixed algorithmic exponents, set
\[
 m_0=\lfloor2^{n^\sigma}\rfloor,\qquad
 R=2^{\lceil n^\rho\rceil},\qquad M=m_0+n+w.
\]
Then \(M^C=o(R)\) for every fixed \(C\).
To obtain a contradiction, take an \(n\) for which
\(B_n(P_n^*)\le m_0\).
A border bound controls only the degree-\(n\) component.
We put all these components in a single polynomial image,
keep every coefficient and count the contributions to a
specified parameter monomial.  The table, the coefficient
counter and the specialization of the row space follow
\cite[Lemmas~16.1, 16.2 and 17.1]{OpenAICircuit2026}.
An elementary lower bound for the product of the primes up to
\(x\) will suffice for the specialization.

\begin{lemma}[One parse table for the full homogeneous component]
\label{lem:full-parse-table}
For \(n,s\ge1\), there is an integral polynomial map
\[
 Y:\mathbb A^h\longrightarrow
       \mathbb A^{\{\nu\in\mathbb Z_{\ge0}^{2n}:|\nu|=n\}},
 \qquad h=(n+s)^{O(1)},
\]
whose image in every field contains the degree-\(n\) components
of all circuits of at most \(s\) binary operations.
Its coordinates have parameter degree \(2n-1\).
For a nonzero coordinate the logarithm of its coefficient
\(\ell^1\)-norm is \(O(n\log(n+s+2))\).
\end{lemma}
\paragraph{Proof outline.}
Keep the degree-one linear forms. At higher degrees, eliminate
the linear dependencies arising from additions and degree-zero
factors, leaving products of two positive-degree components.
A table indexed by degree and gate slot represents these products.
Its formal terms are ordered binary trees, whose node counts
give the parameter degree and coefficient-height bound.
\begin{proof}
Reserve \(G=O(n+s)\) slots, including the input slots and an
output.  Take \(G\ge 2n-1\).
For each slot \(g\) use independent parameters in
\[
 T_{g,1}=\sum_{\nu=1}^{2n}X_{g,1,\nu}Z_\nu,
\]
and, recursively by degree, put
\[
 T_{g,d}=\sum_{e=1}^{d-1}\sum_{a,b=1}^G
        X_{g,d,e,a,b}\,T_{a,e}T_{b,d-e}\quad(2\le d\le n).
\]
Only smaller degrees appear on the right, so arbitrary slot
labels do not introduce cycles.  Take all coefficients of
\(T_{{\rm out},n}\) as \(Y\).
There are \(O(nG+n^2G^3)\) parameters.

For a particular circuit, evaluate its degree-zero components.
At each positive degree \(d\), additions, subtractions and
products with a degree-zero component give linear dependencies on earlier
degree-\(d\) components.  Expand them in the original circuit's
topological order.  At degree one the results are linear forms
in the variables.  At degree \(d\ge2\) they are linear
combinations of products of two positive-degree components,
whose degrees sum to \(d\).
Set the corresponding parameters to these coefficients.
Induction on \(d\) makes every table slot equal to the appropriate
homogeneous circuit component.
This procedure permits arbitrary constants and uses the original
binary-operation count.

Before specializing, a term is an ordered full binary tree with
\(n\) leaves.  Each internal node chooses a split and two child
slots, and each leaf chooses one variable.
The \(n-1\) internal nodes and \(n\) leaves contribute exactly
\(2n-1\) parameters.  There are fewer than \(4^n\) shapes and
\((n+s+2)^{O(n)}\) labelings.
All formal coefficients are nonnegative integers.
Collecting equal monomials proves the norm bound, retaining their
full parse multiplicity.  To see that the parameter degree is
exact in every characteristic, prescribe any output monomial
of degree \(n\), fix an ordered tree with those leaf labels and
give its \(2n-1\) nodes distinct slots, starting with the output
slot.  The parameters record the two ordered children at every
internal node, so their product determines that parse uniquely.
Its coefficient is one.
\end{proof}

Write \(c\) for the full degree-\(n\) coefficient vector of
\(P_n^*\), and take \(s=m_0\).
The assumed border bound gives \(c\in\overline{Y(\mathbb A^h)}\)
over the algebraic closure of the given field.
This inclusion descends to the algebraic closure of the prime
field.  Indeed, on polynomials of any fixed degree, substitution
in \(Y\) is a linear map of vector spaces over the prime field.
Tensoring with a field extension preserves its kernel.
Every relation over the extension is therefore a linear
combination of prime-field relations, all of which vanish at
the prime-field point \(c\).  Taking the union over degrees
proves the asserted closure map.

\subsection{Integer counts of substituted coefficients}

Fix the private machine in Theorem~\ref{thm:two-clock-realization}(2)
and the \(R\)-processor wiring in its first part.
The public description \(D\), including code, has at most \(R/10\)
active words.  All its other reserved words are zero.
Let \(F_D(y)\) be that wiring's contraction when a processor with
input \(x\) uses the coordinate \(y_{\nu(x)}\), where
\[
 Z^{\nu(x)}=\prod_iZ_{i,x_i}.
 \]
This is a homogeneous polynomial of degree \(R\) in the selected
coordinates of \(y\), with nonnegative integral coefficients.
Although \(F_D\) uses only the indicated slots, our closure
hypothesis concerns the full coefficient vector.  We apply
\(F_D\) only after imposing all those coefficient relations.
At the genuine tensor \(c\), it has value \(Z(D)\), the integer
number of completed successes.
Put
\[
 A_D(X)=F_D(Y(X)),\qquad L=R(2n-1).
\]
The polynomial \(A_D\) has degree at most \(L\) and nonnegative
integral coefficients.

\begin{lemma}[Simultaneous parse-coefficient counts]
\label{lem:parse-coefficient-count}
Given \(D\) and a canonically encoded vector
\(\mu\in\mathbb Z_{\ge0}^h\), \(|\mu|\le L\), one binary-guess
RAM program without private jobs has exactly
\([X^\mu]A_D\) accepting paths within cap \(T_+\).
The input besides the active words of \(D\) has \(M^{O(1)}\)
bits, and the assertion holds after the fixed choice of
sufficiently small \(\rho\).
\end{lemma}
\paragraph{Proof outline.}
Choose the linked wire bits once and an ordered parse at each
processor. A canonical preorder encoding gives one record for each
formal contribution, including contributions with equal monomials.
A shared counter checks the total parameter exponent, while the
fixed record intervals give the required running bound.
\begin{proof}
Generate the processor pins and pairs from \(D\) and guess one
bit for each paired index.
This determines all processor inputs \(x\).
At each of the \(R\) processors guess a labeled ordered parse
tree for \(T_{{\rm out},n}\) in preorder.
Use \(2n-1\) fixed-size records, check all ranges, and require
unused fields to be zero.
A degree-\(d\) node at position \(u\) occupies
\([u,u+2d-2]\).
For split \(e+(d-e)\), the child positions are \(u+1\) and
\(u+2e\), and their intervals partition the parent's remaining
interval.  Induction verifies every record exactly once.
The root is the output slot of degree \(n\).
At leaves count the variable labels and require the monomial
to be exactly \(\prod_iZ_{i,x_i}\).
Across all trees count every use of a parameter in one common
random-access array and compare the totals with \(\mu\).

A successful path now determines exactly one linked-bit
assignment and one formal parse at every processor.
These are precisely the contributions to \([X^\mu]A_D\).
In particular,
distinct parses with the same monomial remain distinct paths,
as their integral multiplicity requires.

The tree checks and wiring generation take
\(O(Rn\operatorname{poly}(w))\) ticks.
Parameter totals and the vector \(\mu\) use
\(h\lceil\log_2(L+1)\rceil=M^{O(1)}\) bits, with
\(\log_2(L+1)=O(w)\).
Initialization and comparison of that array take \(M^{O(1)}=o(R)\).
Every count and ordinary address fits in \(O(w)\) bits.
Decrease \(\rho\) so the fixed power of \(w\) in the first
bound is less than \(n^b\).
Both costs then fit \(T_+\).
\end{proof}

\subsection{One prime for a whole list of border comparisons}
\label{sec:good-reduction}

For both clocks one needs a prime preserving membership in a closed
image. The substitution matrix in \cite[Lemma~4.1, p.~8]{OpenAI2026}
and \cite[Lemma~17.1, p.~68]{OpenAICircuit2026} also tests
\emph{nonmembership}. We give both estimates because together they
let us preserve the values of the border budgets themselves. For
membership the exceptional integer can even be chosen independently
of the point.

\begin{lemma}[Minors for a closed image]\label{lem:parse-prime-descent}
Let \(Y\) have finitely many integral polynomial coordinates on
\(\mathbb A^h\), each of degree at most \(d\ge1\) and coefficient
\(\ell^1\)-norm at most \(2^a\), \(a\ge1\). Put
\[
 D=d^h,\qquad r=\binom{h+dD}{h},\qquad
 b(H)=(r+1)\bigl(\log_2(r+1)+D(a+H)\bigr).
\]
There is a positive integer \(\Delta_Y\), with
\(\log_2\Delta_Y\le b(0)\), such that for every prime
\(p\nmid\Delta_Y\), \emph{every} integral point of the image
closure in characteristic zero reduces to a point of the image
closure in characteristic \(p\).

If an integral \(c\) with \(\|c\|_\infty\le 2^H\), \(H\ge0\), is
outside the first closure, there is a positive integer \(\Delta_{Y,c}\)
with \(\log_2\Delta_{Y,c}\le b(H)\) such that it stays outside the
second for every \(p\nmid\Delta_{Y,c}\). All closures are geometric.
\end{lemma}
\begin{proof}
In either characteristic the image closure has degree at most \(D\)
and a point outside it is separated by an equation of degree at most
\(D\), by the degree estimates preceding
Proposition~\ref{prop:effective-boundary-curve}. In the integer
matrix \(A\) of substitution, let column \(\eta\), \(|\eta|\le D\),
list the coefficients of \(Y^\eta\) through degree \(dD\). Put
\(u_c=(c^\eta)_{|\eta|\le D}\). Separating equations belong to
the kernel of \(A\). Thus in either prime field
\[
 c\in\overline{\operatorname{im}Y}
 \quad\Longleftrightarrow\quad
 \operatorname{rank}\begin{pmatrix}A\\u_c\end{pmatrix}
       =\operatorname{rank}A .
\]
Extension to the algebraic closure preserves both ranks.

Let \(q\) be the rational rank of \(A\). Take \(\Delta_Y\) to be
the absolute value of any nonzero \(q\)-minor. Away from its
divisors the rank is still \(q\), and all vanishing augmented
minors remain zero. For nonmembership take the absolute value
of one nonzero augmented \((q+1)\)-minor as \(\Delta_{Y,c}\).
Its survival suffices since the rank of \(A\) cannot increase.
There are at most \(r\) rows before augmentation. Each entry
is bounded in absolute value by \(2^{Da}\), by the norm bound,
or \(2^{DH}\) in the last row. The determinant expansion gives
both estimates without a factor for the number of columns.
\end{proof}

\begin{lemma}[Avoiding a prescribed integer]\label{lem:small-prime-avoidance}
For every nonzero integer \(z\) there is a prime \(p\nmid z\)
with \(\log_2p\le O(1)+\log_2(1+\log_2(|z|+1))\).
\end{lemma}
\begin{proof}
For even \(x\), Legendre's formula as in Erd\H{o}s
\cite[section~3, p.~196]{Erdos1932Read} gives
\(v_p\binom{x}{x/2}\le\lfloor\log_p x\rfloor\), since each
difference of floors is zero or one. Thus \(\operatorname{lcm}(1,\ldots,x)
\ge 2^x/(x+1)\). Removing the repeated prime factors costs at
most \(\sqrt{x}\log x\) in its logarithm, so
\(\sum_{p\le x}\log p\ge x/4\) for large \(x\). Take such an
even \(x>4\log|z|\) of order \(1+\log(|z|+1)\).
\end{proof}

\subsection{Specialization by projecting the image to a hypersurface}
\label{sec:image-hypersurface}

The preceding matrix can have \(d^{\Theta(h^2)}\) rows. For
comparing many circuit sizes at once we give a different test,
with a bound singly exponential in the number of parameters at
fixed degree. It allows intermediate scalar computations. We
will use these to keep the degree low even for circuits whose
constant terms are squared repeatedly.

For a polynomial map, the question concerns the closure of the
image \emph{after} reduction. For comparison, Elliott and Schost
\cite[Theorem~1.1, pp.~2--3]{ESBadPrimes} bound bad primes for
the Chow forms of the components of a zero set. We use an
implicit equation with variable projection coefficients, as in
the parametric Perron theorem of D'Andrea, Krick and Sombra
\cite[Theorem~3.15, p.~56]{DKSHeights}. We give a determinant
argument for the height estimate to make the treatment of the
intermediate computations explicit.

\begin{theorem}[Specialization of a polynomial image]\label{thm:image-primes}
Take \(h\ge1\) free variables \(x\) and \(b\ge0\) further
coordinates given in sequence by
\[
 z_i=P_i(x,z_1,\ldots,z_{i-1})\qquad (1\le i\le b).
\]
Use any finite number of outputs \(Q_j(x,z)\). The displayed
polynomials \(P_i,Q_j\) have integer coefficients, degree at
most \(d\ge2\) and coefficient \(\ell^1\)-norm at most \(2^a\),
with \(a\ge1\). Write \(V_\chi\) for the geometric image closure
in characteristic \(\chi\). Let \(I\) index the outputs. There is an integer \(D_0\ge1\) such that
\[
 c\in V_0\cap\mathbb Z^I\quad\Longrightarrow\quad
 c\bmod p\in V_p\qquad(p\nmid D_0).
\]
For each integral \(c\notin V_0\) with \(\|c\|_\infty\le 2^H\),
\(H\ge0\), there is an integer \(D_c\ge1\) such that
\(c\bmod p\notin V_p\) for \(p\nmid D_c\). With absolute constants,
\[
 \log_2 D_0\le a(2d)^{O(h+b)},\qquad
 \log_2 D_c\le(a+H)(2d)^{O(h+b)} .
\]
In particular the number of output coordinates does not occur.
\end{theorem}

\paragraph{Proof outline.}
A generic projection to one more coordinate than the image
dimension tests membership. The projected image has just one
equation. We preserve a Jacobian minor and the irreducibility of
that equation, so it remains the equation of the projected image
in positive characteristic. To exclude a point only one coefficient
of a nonvanishing evaluation is needed.

\begin{proof}
Put \(k=h+b\) and write \(B\) for bounds of the form
\((2d)^{Ck}\), increasing the absolute \(C\) when necessary.
Products of a fixed number of such bounds are still of this form.

\emph{Removing redundant outputs.}
Choose a rational basis from the list \(Q_j\), before substituting
for \(z\). Its size \(s\) is at most \(\binom{k+d}k\le B\).
By a nonzero \(s\)-minor of the coefficient matrix and Cramer's
rule, the remaining outputs are linear combinations of these
with a common denominator. The denominator and each numerator
have at most \(O(s(a+\log_2(s+1)))\) bits. Exclude divisors of
the denominator. In either field the image closure is the graph
of these linear functions over the closure for the basis outputs.
If a point violates a graph equation, preserve one nonzero
cleared value, of bit length at most \((a+H)B\). Otherwise
we need test only the \(s\) basis coordinates. This also handles
the empty basis.

\emph{An equation with variable projection.}
Write \(Y\) for the resulting map on \(x\), and let \(r\) be
the dimension of its image closure in characteristic zero.
If \(r=0\) the map is constant as an integer polynomial. Its
value has bit length at most \(aB\) per coordinate, by successive
substitution. One nonzero difference suffices for exclusion.
Suppose \(r\ge1\). A Jacobian minor of order \(r\) is nonzero
by the characteristic-zero differential criterion for algebraic
independence. Indeed differentials of a transcendence basis stay
independent in a separably generated extension, and the remaining
coordinates are separable algebraic over that basis. Each \(Y_j\)
has degree at most \(d^{b+1}\) and log norm at most
\(a(1+d+\cdots+d^b)\). Thus we can evaluate the minor nontrivially
at an integer point with coordinates between zero and \(r d^{b+1}\)
by interpolation. Its value has at most \(aB\) bits by the
determinant expansion. Preserve it and fix all but the \(r\)
indicated input coordinates at these same integers. The restricted
map still has image dimension \(r\) in characteristic zero,
hence the same closure by irreducibility. In the retained
characteristics its image dimension is at least \(r\), since the
indicated \(r\) outputs have a formal local inverse at the point.

Let \(L\) be a matrix of \((r+1)\times s\) indeterminates. Over
\(\mathbb Q(L)\) the closure of \(LY\) has dimension \(r\), by
the same minor, taking a coordinate projection for the first
\(r\) rows as a test. Its equation in \(y\) has a primitive
representative \(F(L,y)\) over the integers. More precisely,
\(F\) generates the height-one prime of the closure of
\((L,x)\mapsto(L,LY(x))\) over \(\mathbb Q\). This polynomial
is absolutely irreducible since the substitution kernel commutes
with field extension and remains prime. The equation vanishes
on the \emph{original} map, giving an integral polynomial identity.

\emph{Size of the equation.}
On the restricted source there are \(m=r+b\) variables. Use the
\(b\) equations for the \(z_i\) and the \(r+1\) equations
\(y=LQ(x,z)\). Homogenize in the source variables to degree \(d\),
writing \(X_0,\ldots,X_m\) for the homogeneous coordinates.
Number the resulting forms \(G_0,\ldots,G_m\). Use a Macaulay
matrix at degree \(t=(m+1)(d-1)+1\), as in
\cite[pp.~1--2]{DDResultant}. For each monomial \(X^\alpha\)
of degree \(t\), choose the first \(i\) with \(\alpha_i\ge d\).
Its row lists the coefficients of
\[
 (X^\alpha/X_i^d)(G_i+uX_i^d).
\]
The determinant is monic in \(u\) of degree
\(M=\binom{m+t}{m}\le B\). Take its lowest nonzero coefficient
\(A(L,y)\) in \(u\).

The determinant vanishes whenever the perturbed forms have a
common nonzero root, by evaluating the column monomials there.
In the chart \(X_0=1\), keep the free coordinates fixed and lift
the \(z_i\) to formal series in \(u\) solving the perturbed graph
equations. At each order the linear system has the same triangular
Jacobian with unit diagonal at \(u=0\). Set the \(y_i\) by the
remaining perturbed equations. Their constant terms are precisely
\(LQ(x,z)\). Taking the lowest coefficient of the vanishing
determinant proves \(A(L,LY(x))=0\) on the restricted source.
Thus \(F\mid A\) over the integers by primitivity.

We have \(\deg A\le M\) in \(L,y\) and
\(\log_2\|A\|_1\le aB\) by the determinant expansion, since
each entry has log norm at most \(aB\) after the integer
specialization. For clarity, write \(A=FJ\). Choose an integer
tuple \(e\) from \(\{0,\ldots,M\}\) with \(J(e)\ne0\).
For a tuple \(v\) in the complex unit polydisc restrict to
\(e+T(v-e)\). On the unit circle the restricted \(A\) has
absolute value at most \(\|A\|_1(2M+1)^M\). The mean logarithm
of the restricted \(J\) is at least \(\ln|J(e)|\ge0\).
Factoring a univariate polynomial into linear factors shows
that its value in modulus at \(1\) is at most \(2^M\) times
the exponential of its mean logarithm when its degree is at
most \(M\), since the mean of \(\ln|e^{it}-w|\) is
\(\ln\max(1,|w|)\). The identically zero restriction of \(F\)
needs no estimate. Hence
\[
 |F(v)|\le 2^M\|A\|_1(2M+1)^M.
\]
Coefficient extraction on the unit torus bounds all coefficients
likewise. There are at most \(B\) variables and degree at most
\(B\), so the logarithm of the number of monomials is also at
most \(B\), enlarging the constant. Thus \(\log_2\|F\|_1\le aB\).

\emph{Keeping the equation irreducible.}
For total degree \(D\ge2\) in \(v\ge2\) variables use the
Noether forms of Ruppert in the version of Bus\'e, Ch\`eze and
Najib \cite[Theorem~1, p.~3]{BCNNoether}. The forms have degree
at most \(D^2-1\) and log norm \(O(D^3\log(2v+2D))\).
Over an algebraically closed field of characteristic zero
they detect reducibility or a degree drop by simultaneous
vanishing. Choose one nonzero value on \(F\), with at most
\(aB\) bits. Exclude its prime divisors. Only the necessary
direction for reducibility is needed after reduction. Indeed,
on substituting a product of two generic polynomials of positive
degrees adding to \(D\), each Noether form vanishes identically
over the integers, and hence modulo every prime. The same holds
on substituting a polynomial of degree less than \(D\).
For \(D=1\) preserve one linear coefficient. In all cases keep
also one nonzero integer coefficient of a term involving \(y\).
This gives absolute irreducibility in \(L,y\), and irreducibility
over \(\overline{\mathbb F}_p(L)\) by Gauss's lemma.
The restricted image has dimension at least \(r\) after the
generic projection by the preserved Jacobian minor. Thus its
closure, and that of the full projected image, must equal this
irreducible hypersurface.

\emph{Testing a point.}
Over either algebraically closed field the original image closure
\(V\) has dimension \(r\). Indeed its generic projection has
dimension \(r\), and a higher-dimensional \(V\) has \(r+1\)
algebraically independent coordinates. This would give a
dominant generic projection, since a polynomial relation in the
generic rows can be tested after perturbing the coordinate rows
by independent indeterminates and taking its lowest nonzero term.
Now
\[
                 c\in V\quad\Longleftrightarrow\quad
                 F(L,Lc)=0\text{ identically in }L .
\]
Only the reverse implication needs proof. If \(c\notin V\), the
directions \([v-c]\) for \(v\in V\) have projective closure of
dimension at most \(r\). The kernel of a generic \(L\) misses these
directions, since a fixed direction imposes \(r+1\) independent
conditions on \(L\). The map \([t:v]\mapsto[t:Lv]\) therefore has
no center on the projective closure of \(V\), even at infinity.
Its image is closed and omits \([1:Lc]\). This proves the test.

The fixed integers preserved above have product of log size
at most \(aB\) and suffice for every membership. For exclusion
of an integral point, preserve one nonzero coefficient of
\(F(L,Lc)\). Its bit length is at most \((a+H)B\) by the norm
and degree bounds. This proves both estimates.
\end{proof}

\paragraph{Why preserve both the dimension and the equation?}
Fix a prime \(p\). The image of
\(x\mapsto (px,p^2x^2)\) has equation \(v=u^2\) in
characteristic zero. The equation stays irreducible modulo \(p\),
but the map becomes constant. In the other direction, take
\[
           (u,v)=\bigl(px,x(px-1)\bigr).
\]
Here \(dv/dx=-1\) modulo \(p\). The primitive equation
\(u(u-1)=pv\) acquires two components there. Only \(u=0\)
is traced by the reduced map. The integral point \((1,0)\),
attained at \(x=1/p\) in characteristic zero, is lost.

For a polynomial \(f\), an integer \(s\ge0\) and a characteristic
\(\chi\), consider the list
\[
 {\cal B}^{\chi}_s(f)=
 \left(\min\{s+1,B_{\rm all}(f)\},
   \ \bigl(\min\{s+1,B_j(f_{[j]})\}\bigr)_{0\le j\le 2^s}\right)
\]
computed over the algebraic closure of the prime field. Here \(s+1\)
records that the budget \(s\) is exceeded. In positive characteristic
we reduce integral inputs first.

\begin{theorem}[Simultaneous specialization of circuit budgets]
\label{thm:budget-specialization}
Write \(u=s+1\). Outside a set of at most \(2^{O(u^2)}\) primes
depending only on \(s\),
\[
 {\cal B}^{p}_s(f)\le {\cal B}^{0}_s(f)
 \quad\text{entrywise for every integral polynomial }f .
\]
For a given list of \(l\ge1\) integral polynomials with coefficients
of absolute value at most \(2^H\), \(H\ge0\), equality holds
simultaneously outside at most \(l(1+H)2^{O(u^2)}\) primes.
In particular one prime of bit length
\[
 O\bigl(u^2+\log_2(l+1)+\log_2(1+H)\bigr)
\]
preserves all these comparisons. The constants are absolute.
Neither the number of variables nor the number of monomials enters
the estimates.

If only the component costs through degree \(J\), \(1\le J\le2^s\),
are requested, one can replace \(u^2\) throughout by
\(u\log_2(2uJ)\). This latter assertion does not test the higher
terms of the approximants.
\end{theorem}

\paragraph{Proof outline.}
Work with each circuit graph itself. The larger parse table would
only preserve an upper bound in a different model. A small graph uses
few variables, so up to renaming we can handle every graph with the
same finite list of projected equations. For a lower bound it
suffices to preserve either a separating equation or a short witness that
the target requires too many variables or too high a degree.

\begin{proof}
A circuit with at most \(s\) operations has at most \(u\) distinct
inputs among the ancestors of its output, by the edge count in
Proposition~\ref{prop:gate-maps}. Keep \(u\) variable
names and \(u\) scalar slots. Each gate chooses one of three
operations and two sources among at most \(3u\) possibilities.
Including circuits with no operations, there are
\(2^{O(u\log(2u))}\) layouts. Use every layout of cost at most
\(s\), recording its cost. On a given finite variable set the
closure of a finite union of images is the union of their closures.
Any unused variables may be set to zero even in a component test,
so adding unused names leaves the answer unchanged.

For each layout take its full coefficient map and its projections
to each \(0\le j\le2^s\), viewed as integral maps in the scalar
slots. For each of these maps one can take
\[
 h=u,\qquad b=0,\qquad d=\max(2,2^s),\qquad a=2^s
\]
in Theorem~\ref{thm:image-primes}. Indeed total degree in
variables and slots at most doubles per step. The logarithm of
the maximum of two and the coefficient norms seen so far also
at most doubles, by subadditivity and submultiplicativity.
The exceptional integers have log size at most
\((1+H)2^{O(u^2)}\).
Multiplying the membership integers over all layouts and tests gives
an integer with logarithm \(2^{O(u^2)}\). Its prime divisors
account for every possible increase, since a target in a given
layout closure uses only variables of that layout.

For the converse consider each target \(g=f\) or \(g=f_{[j]}\)
separately. If its degree exceeds \(2^s\), preserve one nonzero
coefficient above that degree. If more than \(u\) variables occur,
preserve at most \(u+1\) nonzero coefficients whose monomials
together involve more than \(u\) variables. Such a list is obtained
by choosing a monomial for each of \(u+1\) distinct variables.
Either obstruction rules out the entire budget, also in closure,
whenever the selected coefficients stay nonzero. Otherwise rename
the variables of \(g\) into the \(u\) names. For each failed layout
test include the nonmembership integer of
Theorem~\ref{thm:image-primes}. This covers even layouts using
fewer variables after reduction. The logarithm of the absolute product
of all required integers, including the first product, is at most
\(l(1+H)2^{O(u^2)}\). This bounds its number of prime divisors.
Lemma~\ref{lem:small-prime-avoidance} gives the bit length.

For the component assertion introduce one variable \(z_g\) per
operation for the value at zero in the polynomial variables.
Its equation is the same operation on the preceding constant
terms. These are triangular equations of degree at most two.
For an input variable use constant term zero and for a scalar
input use the slot itself. Write \(R_g\) for the part of positive
degree, keeping these new coordinates as indeterminates. At an
addition or subtraction take the same operation on the two
positive parts. At a multiplication of \(i,j\) use
\[
 R_g=R_iR_j+z_iR_j+z_jR_i .
\]
This recursion works modulo terms of degree greater than \(J\)
in the polynomial variables. At depth \(t\), a degree-\(e\)
coefficient for \(1\le e\le J\) has degree at most \(te\)
in the slots and new coordinates. In the first product the two
positive degrees add to \(e\), and the other terms add just one
scalar factor. The log norm stays \(O(2^s)\) by the same norm
recursion with three terms. The constant component is already
a coordinate or an input. Thus we may use \(h=u,\ b\le s\)
and \(d=\max(2,uJ)\). The same products over layouts and tests
give the asserted replacement.
\end{proof}

For example, take all directed Hamiltonian cycle polynomials and
all bipartite permanent polynomials on supports in an \(N\times N\)
array, including all smaller arrays. The list has length at most
\(2^{O(N^2)}\) and coefficients in \(\{0,1\}\). A single prime of
\(O((s+1)^2+N^2)\) bits preserves their border costs through
budget \(s\). The prime need not work at unbounded orders.
The dependence on the coefficient bound in the reverse direction
cannot simply be omitted. For a product \(z\) of any prescribed
primes, \(zX^2\) costs more than zero in characteristic zero
and reduces to the zero polynomial at all of those primes.

\section{Replaying the coefficients of a computation}
\label{sec:original-windowed-replay}

One and the same wiring will be evaluated twice.  Its processors
first count paths of the unsigned machine \(U_n\) with clock
\(n^{1000}\).  When their tables are replaced by slots of the
parse map, the wiring instead computes a polynomial in the
parse parameters.  The problem is to reproduce the coefficients
of this polynomial inside the first computation, with enough
room for an extra accepting path.  This is the replay argument
of \cite[Lemma~3.2 and \S\S6--9]{OpenAI2026}.

We write \(c\) for the full degree-\(n\) coefficient vector of
\(f_n\).  In this section and the next, \(r=2^{\lceil n^\rho\rceil}\)
is the number of processors per team, \(R\) counts teams and
\(L=r^2\) is the degree cap.  The compiler below works for any
admissible program.  The subsequent replay theorem studies the
strict-shortening implication of Section~\ref{sec:windowed-host}.

\subsection{A counting-preserving memory compiler}

We use words of \(w=O(\log(nr))\) bits, a constant number of
registers, and at most one memory probe and one binary choice
per elementary tick.  Arithmetic on longer integers is charged
for its word operations.  The address space has polynomial
size in \(nr\), with a fixed polynomial chosen large enough
for the arrays below.  Initial memory consists of supplied bits
at distinct regularly indexed addresses.  All other words are zero.
A private call reads \(b\le n^{1/2}\) consecutive words,
where its address and length are already determined by the
register state.  It costs \(b+1\) ticks and runs one fixed
nondeterministic multitape subroutine for at most \(n^{50}\)
steps.  The subroutine only validates the supplied words,
including any declared outputs, and leaves public memory unchanged.

\begin{lemma}[Exact bucket compiler]\label{lem:windowed-counting-compiler}
Let \(t\) be a power of two, polynomial in \(nr\), and
\(1\le B\le n\).  Suppose at most \(O(B)\) initial bits
are assigned to each bucket.  An ordinary program of cap
\(tB\), or a program with private calls of cap \(tB/2\)
when \(B/(n^{1/2}+1)\to\infty\), has a bit-network
compiler on buckets \(0,\ldots,t-1\) with the following properties.
Its contraction is exactly the number of accepting computation
paths, as an integer.  Each bucket has
\(\widetilde O(B)\) incident internal bits in polylogarithmically
many records.  Every interbucket cable joins consecutive indices
or indices differing in one bit.  The records at a given bucket
are generated in polylogarithmic time from its index and sizes.
Local validators without private calls run in \(n^{15}\)
multitape time, and those with private calls in \(n^{80}\),
after choosing \(\rho\) sufficiently small.
\end{lemma}

\paragraph{Proof outline.}
Split the computation into buckets and record every memory probe.
A deterministic sorting network puts probes of one address in
chronological order, where adjacent records check memory consistency.
Canonical padding and explicit choice bits then make the extension
unique for each computation path. The comparator topology supplies
the stated neighbor relations and local resource bounds.
\begin{proof}
Give a bucket \(B\) consecutive ticks and pass the register
state, elapsed clock, and halt status to its successor.  In the
private case, if and only if the next call does not fit in the
remaining ticks, pass the state before that call and use a
canonical idle suffix.  At most \(n^{1/2}+1\) ticks are lost
at each such boundary.  Hence all computations within the
halved cap fit for large \(n\).  Ordinary instructions are
split into the stipulated elementary ticks.  Accepting halts
have one fixed idle continuation.  Timeouts and malformed data
reject.  A binary choice is explicitly part of the trace even
if its two successor states happen to coincide.

At every probe guess the preceding memory word.  Record its
address, timestamp, old word and new word.  A read has equal
old and new words.  For a private call record each of its
\(b\) reads and validate one private path on exactly those
words.  Include the given initialization records, with time
zero and preceding word zero, and use distinct addresses for
these records.  Pad each bucket to the same power-of-two
number \(q_B=O(B)\) of records.  Dummy records have a fixed
encoding.  Their final key includes their original ordinal.

Sort the entire array of \(tq_B\) records by the key
``dummy flag, address, timestamp, original ordinal'' using
Batcher's deterministic bitonic comparator network
\cite[pp.~309--310 and Appendix~B, pp.~313--314]{Batcher1968Author}.
For the split in (A9)--(A10) use \(i\le k-n\)
and \(i\ge k-n+1\), respectively. The comparison at \(k-n\)
is already assigned by (A9).  For \(2^s\) positions the merge of
two halves uses \(s\) layers, first comparing across the halves
and then recursively within each half.  The full sort thus has
\(s(s+1)/2\) layers with partners differing in one index bit.
The low index bits name a position inside a bucket, and the high
bits name its bucket.  A comparator in a low bit is local.
In a high-bit layer, partners exchange entire record arrays with
their XOR neighbor buckets.  All comparison and exchange decisions are
deterministic functions of the records.  Sorted adjacent
records are compared locally, except for one boundary-record
exchange between consecutive buckets.  At each address require
the first preceding word to be zero and every later preceding
word to equal the previous resulting word.  Initialization
values and their order are checked against the given inputs.

For a genuine computation path all probe values, records,
comparator outputs and boundary states are now uniquely
determined.  Conversely, the sorted adjacent-record tests
inductively reconstruct the actual value at every address and
time.  Together with the register-transition tests they give a
genuine computation path.  The explicit nondeterministic
choices, and the paths of the private calls, retain exactly
their original multiplicities.  No choice of a sorting route
or a padding representation remains.  This proves both inverse
maps and the integer counting assertion.

Each sorting layer contributes \(O(Bw)\) incident bits and
one bundled exchange record per bucket, and there are
\(O(\log^2(tB))\) layers.  Register and boundary exchanges
are smaller.  The layer names and XOR partners have explicit
binary formulas, giving the public description bound.
For the sorted-memory check in a satisfiability reduction, see
Ben-Sasson, Chiesa, Genkin, Tromer and Virza
\cite[\S2.3.2, pp.~14--16]{BenSassonEtAl2013Read}.
Here the deterministic comparisons and the canonical padding
also force a unique routing witness.

A local validator may generate all its arrays, scan them for
each lookup, and do school arithmetic on their bounded words.
For \(B\le n\) and all fixed polylogarithms at most
\(n^{.01}\), this is below \(n^{15}\) time.  There are at most
\(B\) private calls.  The private machine is fixed, so the validator
can use dedicated work tapes for it, clearing the visited intervals
after each call.  This takes \(O(Bn^{50})\) further steps, well
within \(n^{80}\).  Even the quadratic simulation of a fixed
validator on the universal machine fits \(n^{1000}\).
\end{proof}

\subsection{Statement, scales and the symbolic board}

\begin{theorem}[Replay with a degree bound]
\label{thm:original-windowed-replay}
Fix the layouts, widths and saving of a local shortening
\eqref{eq:window-local-identity}--\eqref{eq:window-saving}.
Suppose the identity is realized over a finite extension \(E\)
of a prime field \(\mathbb F_p\).  Allow \(p\), \(E\) and the
entries to vary with \(n\), with field presentations, arithmetic
and the encoding of these data of bit complexity
\(\operatorname{poly}(M)\).  For sufficiently small fixed
\(\rho>0\), set
\[
 \sigma=\rho/2,\qquad M=2^{\lceil n^\sigma\rceil},\qquad
 r=2^{\lceil n^\rho\rceil},\qquad L=r^2.
\]
Use the full parse map \(Y(X)\) for size \(M\) from
Lemma~\ref{lem:full-parse-table}.  For every \(|\mu|\le L\),
let \(W_\mu\) be a matrix over \(\mathbb F_p\), indexed
by binary strings of length \(\operatorname{poly}(M)\).
Assume one common counting machine, on input \((\mu,I,H)\),
computes its entry modulo \(p\), with
\(\operatorname{poly}(M)\) cost per path and one
\(\operatorname{poly}(M)\)-bit advice string common to all
\(\mu,I,H\).  Mark an index \(\ast\).
For all sufficiently large \(n\) there is a row vector of
polynomials \(F(y)\) over \(\mathbb F_p\), in the full
degree-\(n\) coefficient slots, with
\(\deg F\le L/(2n)\), such that
\begin{equation}\label{eq:original-windowed-replay}
 F(c)=e_\ast+\sum_{|\mu|\le L}
                       \bigl([X^\mu]F(Y(X))\bigr)W_\mu.
\end{equation}
The assertion also holds along unbounded sets of \(n\),
with fixed polynomial resource bounds and varying primes.
\end{theorem}

\paragraph{Proof outline.}
The live processor board defines the polynomial vector and its
degree. Parse counting describes its substituted coefficients.
Host shortening and the exterior distribution fit their replay into
that same board. A common ledger determines each replay layout.
One branch contributes the distinguished unit vector, and the other
uses a prime-field linear projection to realize the weighted
coefficient sum with its exact multiplicities.
\begin{proof}
The local datum fixes \(K_0,C_*\) and all algorithmic
exponents in the host construction.  Choose a positive rational
\(\tau\) sufficiently small, and put
\[
 T=\lfloor\tau\log_2 n\rfloor,\quad R=K_0^T,\quad
 \xi=\tau/3,\quad X_0=rn^{1-\xi}.
\]
Require \(R,C_*^T,2^T\le n^{10^{-7}}\).
Then choose \(\rho\) so small that every fixed logarithmic
overhead, including products of overheads below, is at most
\(O(n^{\xi/100})\).  This is possible because
\(\log(nr)=O(n^\rho)\), and the list of exponents is fixed
before \(\rho\).  Also \(M^C=o(rn^{-C'})\) for every fixed
\(C,C'>0\).  Integer size parameters, not real computations,
are supplied in the fixed headers.

There are \(R\) teams of \(r\) processors.  Each processor
has \(n\) bit ports and uses the table \(U_n\) in the live
execution.  Reserve \(\lfloor n^{.2}\rfloor\) literal bits
and the same number of pin bits.  Distribute the pin over team
one and put zero in the other pin fields.  For each other team
reserve \(\lfloor n^{1-\xi}/R\rfloor\) exterior bits per
processor, paired between equal processor ordinals.  Thus an
unordered pair of teams has exactly
\begin{equation}\label{eq:original-physical-pair}
 C_{\rm pair}=r\lfloor n^{1-\xi}/R\rfloor
                         =X_0/R-o(X_0/R)
\end{equation}
bits of physical capacity.  Independently of the host estimate,
the total number of these exterior bits is
\begin{equation}\label{eq:original-exterior-count}
 \binom R2 r\lfloor n^{1-\xi}/R\rfloor\le RX_0/2.
\end{equation}

Within each live team use Lemma~\ref{lem:windowed-counting-compiler}
with \(t=r\), \(B=\lfloor n^{1-\xi/2}\rfloor\), and
private calls.  The literal, pin and exterior fields are its
initial memory.  They use \(O(n^{1-\xi}+n^{.2})=O(B)\)
bits per bucket.  The compiler uses
\(\widetilde O(B)=o(n)\) additional ports per processor.
All fields together fit in \(n\) ports.  Unused ports are zero.
Its validator code, sizes and processor name fit the literal
header.  Longer advice is distributed across literal fields.
A fixed interpreter reads these literal bits.  This lets a
program copy its own instructions directly from the input.

For live pin \(H\), let \(F_H(y)\) be the contraction of
this board after replacing every processor table value at input
\(x\) by the coefficient coordinate \(y_{\nu(x)}\), where
\(Z^{\nu(x)}=\prod_{i=1}^nZ_{i,x_i}\).  All literal bits
are held fixed.  Each term contains exactly one coordinate for
each of the \(Rr\) processors, so \(F\) is homogeneous of
degree \(Rr\).  For large \(n\),
\begin{equation}\label{eq:original-replay-degrees}
          Rr\le r^2/(2n),\qquad Rr(2n-1)\le r^2=L.
\end{equation}
At \(y=c\), this is the live acceptance count.  At
\(y=Y(X)\), it is the primed execution of exactly the same
board.  All assignments to primed interior wires are summed.
The live RAM transition tests impose no constraints on them.

\paragraph{The batch coefficient network.}
Fix the literals, pin and exterior bits at one primed team,
and propose its parameter exponent vector.  Guess each primed
interior wire once, obtaining its \(r\) processor inputs.
At each processor guess a labeled ordered full parse for its
coordinate of \(Y\).  Use the preorder interval encoding
in the proof of Lemma~\ref{lem:parse-coefficient-count}.
A degree-\(d\) subtree occupies \(2d-1\) consecutive records,
and a split \(e+(d-e)\) gives child offsets \(1\) and \(2e\).
Check every leaf variable and require the leaf monomial to be
\(\prod_iZ_{i,x_i}\).  Sum the parameter uses in a random-access
counter array and compare the result to the proposal.
All unused fields of a parse record are zero.

This procedure has exactly the coefficient's integral number
of paths.  Linked bits and ordered parses are precisely the
formal contributions, including repeated parses of the same
monomial.  It takes
\(\widetilde O(rn)+M^{O(1)}=\widetilde O(rn)\) ticks.
Indeed one parse has \(2n-1\) nodes, parameter names have
polylogarithmic length in \(M\), and initialization and final
checking of the polynomial-size parameter array cost \(M^{O(1)}\).
This reuses the parse encoding, not the different clocks of the
port-compression coefficient-count statement.

Compile this ordinary RAM with \(B=\lfloor n^{.2}\rfloor\)
and a sufficiently large power-of-two number
\(t=\widetilde O(rn^{.8})\) of buckets.  Partition each
initial exterior list separately into chunks of at most \(B\)
bits, with one initialization bucket per chunk.  Order the
list by processor and bit ordinal at both of its teams, so
the paired chunks match.  Chunk the literal, pin and exponent
lists as well.  Give all chunks their regular distinct memory
addresses.  Add enough execution buckets and pad the remaining
initializations by zeros.  Each bucket has only polylogarithmically
many descriptors and \(\widetilde O(n^{.2})\) expanded load.

Place and shorten the \(R\) batch networks by
Lemma~\ref{lem:windowed-transcript-placement} and
Proposition~\ref{prop:windowed-bulk-capacity}.  As specified
there, first pad the bucket count to \(\max(t,r)\), preserving
old names and inserting only scalar-unit empty buckets.  The
cycle length is then \(\Theta(n^\rho)\).
Charge compiler cables only.  The original exterior cables
keep their endpoint names and are carried with their boxes.
The final cells have \(O(n^{.001})\) records and
\(O(n^{.25})\) expanded load.  Their charged intercell width
is \(o(RX_0)\), whereas \eqref{eq:original-exterior-count}
bounds their remaining original exterior width by \(RX_0/2\).
Thus all the hypotheses of
Theorem~\ref{thm:windowed-exterior-squeeze} hold.

\paragraph{The common ledger.}
Reserve \(K_{\rm led}=\lceil rn^{.90}\rceil\) bits of the
physical bundle of every distinct pair of live teams for the
same ledger.  First each team compares its incident copies
of the branch bit and dispatches on that common bit.  In the
replay branch only, it compares the complete incident ledger
copies.  Connectedness of the team graph makes them globally
equal.  The replay ledger contains the branch bit, copies of every
literal field, a primed pin \(I\), one exponent proposal for
each primed team, the host profiles in reconstruction order,
the exterior histograms, and one color subtotal vector per
live team.  In that branch, literal owners compare the copied
fields with their actual input.  Each exponent proposal must
be nonnegative with sum \(r(2n-1)\), the parameter degree
of one primed team.  All encodings have fixed length, checked
ranges and zero padding.  Color names denote a fixed finite
list of entries of the shortening and packet tables.

The host profiles and public cable arrays use \(O(rn^{.82})\)
record operations and fixed polylogarithmic-size counters.
For \(\beta=1/4\) the packet tables are fixed.
The iterated grouping uses \(O(rn^{.82})\) public bits in total,
including its histogram counters.  The literal volume is \(O(Rrn^{.2})\).  The pins,
exponent arrays, field presentations and matrix-entry advice
use \(R M^{O(1)}\) bits.  Thus the whole active ledger has
\(O(rn^{.83})+O(Rrn^{.2}+RM^{O(1)})=o(rn^{.90})\) bits.
The presentations and fixed data needed for scalar arithmetic
are available to team one through these literal copies.

Since \(K_{\rm led}=o(X_0/R)\), the squeeze capacity
\(o(X_0/R)\), together with the ledger, is strictly
below \eqref{eq:original-physical-pair}.  Lay out its shared
strings canonically after the ledger prefix and force all
unused physical bits to zero.  Reconstructing schedules costs
\(O(rn^{.82})\), and reading and comparing all \(R-1\)
ledger copies costs at most \(O(Rrn^{.90})\).  Both fit
\(O(rn^{.95})\) ticks, allowing the fixed word overheads.

\paragraph{The unit branch.}
After the branch-consistency check, require every exterior bit
other than the common branch indicator to be zero.  The checks of
copied literals, profiles, histograms and color subtotals take
place only on the replay branch.  In particular the zero payload
need never agree with the nonzero program header.  Team one compares
its live pin \(H\) with \(\ast\), and every other team accepts
deterministically.
Use no private guesses.  Lemma~\ref{lem:windowed-counting-compiler}
provides one canonical transcript, so this branch contributes
exactly \(\delta_{H,\ast}\).

\paragraph{The replay branch inside one team.}
A fixed ledger determines the sequence of groupings and
the lengths of all strings. A team reads the final interteam
strings and guesses each internal contracted index once.
At a rewritten wire its two old endpoint indices enter the
respective packet factors. The team tests its local selectors,
histograms, rank ranges and dummy zeros. It checks equality
on the surviving identity wires only. Equality on a rewritten
wire is recovered by the sum of weighted terms, so imposing
it again on each term would change the expansion.
Theorem~\ref{thm:windowed-exterior-squeeze} bounds the number
of bit and packet positions, over all rounds, by \(O(X_0)\)
per team. Sorting and scanning the local selector prefixes
and translating addresses through the interval lists costs
\(\widetilde O(X_0)\) ticks.

For each assigned cell make one private call supplying its
descriptors, intercell slot bits, initial fields and declared
color subtotals.  Its \(O(n^{.25})\) expanded load and
\(O(n^{.001})\) records make this at most \(n^{1/2}\) words.
The routine privately guesses all indices inside the cell,
checks the shortening and reblocking factors, and executes
one local batch validator per hosted bucket.  Distinct factors
and their ports retain their names.  Consequently their local
path multiplicities are the intended tensor entries.  It
tallies color names and checks the declared subtotals, without
performing arithmetic in the potentially large field \(E\).
Explicit arrays, repeated scans, selector-prefix ranks and
bounded-word arithmetic take less than \(n^{10}\) time apart
from the \(n^{15}\) work of each ordinary bucket validator.
There are at most \(O(n^{.25})\) such boxes per cell, so a
fixed implementation fits the \(n^{50}\) private cap.

Placement and folding move each initial box once at each step,
without copying it.  Thus the initial fields other than primed
exterior fields total \(O(Rrn^{.2}+RM^{O(1)})\) over all cells.
Public descriptors occupy \(O(rn^{.82})\) records.  Of the cable
slots, only those joining distinct cells have to be supplied
as public call arguments.  Each team's charged call inputs and
outer preparation therefore cost
\[
             O(rn^{.95})+\widetilde O(X_0).
\]
In particular no estimate multiplies the number of cells by
their maximum expanded load.  Actual intercell incidence is
controlled by the squeeze, and the remaining initial data and
descriptors are bounded by their actual totals.
Since \(B=\lfloor n^{1-\xi/2}\rfloor\), this work is
\(o(rB)\) and hence below the halved live cap for large \(n\).

Each team adds its local color counts, including those of the
packet factors, and checks its ledger subtotal.  Let
\(\lambda=\prod_j\alpha_j^{v_j}\in E\) be the resulting
product of all table entries.  Team one computes it by binary
powering.  Choose an \(\mathbb F_p\)-basis of \(E\) containing
\(1\).  Projection onto that coordinate gives a linear map
\(\pi:E\to\mathbb F_p\) with \(\pi(1)=1\), included in the advice.
Let \(\mu\) be the sum of the exponent proposals.
Team one inserts the scalar multiplicity
\[
                    \pi(\lambda)(W_\mu)_{I,H}
\]
modulo \(p\) by guessing \(\lceil\log_2p\rceil\) bits,
requiring the encoded integer to be smaller than the standard
representative of \(\pi(\lambda)\), then running the matrix-entry
procedure.  For \(\pi(\lambda)=0\) the range test always fails.
The resulting path count modulo \(p\) is the displayed product.
Binary powering and the entry procedure
use \(M^{O(1)}\) work and advice, still \(o(r)\).

\paragraph{Exact accounting.}
Fix \(I\) and the primed-team exponent proposals.  Sum all
expanded contraction terms with their color products in \(E\).
The packet identities, then the host identities in reverse
order, recover precisely the batch coefficient with those
initial values.  Every complete expanded term determines its
host profiles, selector histograms and color subtotals
uniquely.  It therefore has one compatible ledger, one
deterministic layout, one assignment to each physical shared
bit, and one compiler transcript for each specified local
computation path.  Conversely every accepting live replay
path specifies such a term, with exactly those local path
multiplicities before the final scalar test.  Changing layouts
preserves the contracted tensor for each fixed selector word, as
proved in Theorem~\ref{thm:windowed-exterior-squeeze}.

The projection \(\pi\) commutes with the finite sum of
weights.  The recovered batch coefficient already lies in
\(\mathbb F_p\), where \(\pi\) is the identity.  Hence
summing the proposals with total \(\mu\) and inserting the
matrix entry gives
\[
                    ([X^\mu]F_I(Y(X)))(W_\mu)_{I,H}.
\]
The degree bounds \eqref{eq:original-replay-degrees} put every
exponent in range.  Sum over \(I,\mu\) and add the unit
branch to obtain \eqref{eq:original-windowed-replay}, in its
stated row-vector orientation.  All code and data have fixed
polynomial bounds, so the same proof applies to unbounded
subsequences and varying allowed primes.
\end{proof}

\section{Boundary matrices for both counting arguments}
\label{sec:original-boundary-stretch}

The two counting arguments have different clocks and different
degrees. They use the same coefficient map. We apply the boundary
calculation of \cite[Lemma~3.3 and Sections~4--5]{OpenAI2026}
and \cite[Sections~17--18]{OpenAICircuit2026} with the fixed
space of Theorem~\ref{thm:residue-matrix}. We first choose a prime
and then a branch. The prime can be shared by all integral boundary
points of the table. The branch and the residue test are for a
specified point, but are independent of the degree of the test
polynomial.

\begin{lemma}[One matrix family for all polynomial tests]
\label{lem:original-windowed-boundary}
Let \(Y\) be the full degree-\(n\) parse map of
Lemma~\ref{lem:full-parse-table} for size \(s\), with \(n+s\)
polynomial in \(M\). Suppose an integral coefficient vector \(c\)
belongs to its image closure in fixed characteristic \(\chi\).
Fix also finitely many polynomial identities over the integers
with a common solution in that characteristic, such as the scalar
equations of a tensor layout. We may prescribe a fixed solution in
the prime field when one is given.

There is a prime \(p\) of bit length polynomial in \(M\), equal to
\(\chi\) when \(\chi>0\), for which the reduced point is in the
image closure. The identities hold over an extension of \(\mathbb F_p\)
of bounded degree, or over \(\mathbb F_p\) itself for a prescribed
prime-field solution. In characteristic zero one may exclude any
fixed finite list of primes.

For \emph{all} parameter multi-indices \(\mu\) there are matrices
\(W_\mu\) over \(\mathbb F_p\) on binary strings of a common length
\(b=M^{O(1)}\), and a common nonzero vector \(\Omega\), such that
for every polynomial \(G\) over \(\mathbb F_p\) in the output slots,
\begin{equation}\label{eq:original-windowed-boundary}
 \left(\sum_{\mu}[X^\mu]G(Y(X))\, W_\mu\right)\Omega
                  = G(\bar c)\Omega,\qquad \bar c=c\bmod p .
\end{equation}
One binary counting machine on \((\mu,I,H)\) gives the entry
\((W_\mu)_{I,H}\) modulo \(p\) in time polynomial in
\(M+\log_2(2+|\mu|)\) per path. Its advice has \(M^{O(1)}\)
bits independent of all three inputs. No bound on the height of
\(c\) is required.
\end{lemma}

\paragraph{Proof outline.}
Specialize the tensor equations and the substitution matrix at the
same prime. A positional encoding of output monomials evaluates
the linear forms needed for the curve using just one run of the
parse table. The degree of the test enters only through the number
of digits read by the residue calculation.

\begin{proof}
A finite system with a solution over an extension has a solution
over a finite extension of the prime field. Take a maximal ideal
of the nonzero coordinate algebra and apply the Nullstellensatz
\cite[Theorem~10.34.1(1), Tag~00FV]{Stacks00FV00FY}. Required
nonvanishings are imposed by adjoining inverses. In positive
characteristic keep that finite field and the original prime.

In characteristic zero the resulting entries lie in a fixed number
field \(K_0\). By \cite[Proposition~2.6, p.~28]{MilneANT2020Read}
they belong to \(\mathcal O_{K_0}[1/a_0]\) for a fixed positive
integer \(a_0\). For \(p\nmid a_0\), take a maximal quotient of
\(\mathcal O_{K_0}/p\mathcal O_{K_0}\). This algebra has dimension
\([K_0:\mathbb Q]\) over \(\mathbb F_p\) by
\cite[Proposition~2.29, p.~35]{MilneANT2020Read}, so the quotient
has at most that degree. The quotient map extends over \(1/a_0\).
For a prescribed rational solution use \(K_0=\mathbb Q\).
Multiply \(a_0\) by any fixed primes to be excluded.

In Lemma~\ref{lem:parse-prime-descent} take \(d=2n-1\).
The number \(h\) of parameters and the norm exponent \(a\) are
polynomial in \(M\) by Lemma~\ref{lem:full-parse-table}. Thus
\(\log_2 D,\log_2 r,\log_2 b(0)\) in that lemma are polynomial
in \(M\). Choose \(p\nmid a_0\Delta_Y\) by
Lemma~\ref{lem:small-prime-avoidance}. This proves the simultaneous
specialization in characteristic zero. In either case let \(E_0\)
be the resulting finite field containing the tensor entries.
An irreducible polynomial and a power basis suffice to specify its
arithmetic in \(M^{O(1)}\) bits.

For each output exponent \(\nu\) put
\[
 e_\nu=\sum_{i=1}^{2n}\nu_i(n+1)^{i-1},\qquad B=(n+1)^{2n}.
\]
These integers are distinct and below \(B\). For \(z\) in a
specified finite extension of \(E_0\),
\[
 \sum_\nu z^{e_\nu}Y_\nu(X)
   =T_{{\rm out},n}\bigl(X;z,z^{n+1},\ldots,z^{(n+1)^{2n-1}}\bigr).
\]
The exponents have \(O(n\log(n+1))\) bits. Binary powering and
the polynomial-size parse table give the short evaluator of
Proposition~\ref{prop:effective-boundary-curve}. In particular
the constants needed from \(c\) in that proposition are stored
values of finitely many linear forms, one per slicing equation.
The algorithm need never list \(c\).

We obtain an extension \(E/E_0\) of polynomial bit length and
equations \(g_i\) of degree at most \(2n\) defining a curve
component of degree at most \((2n)^h\). Its function field is
separable over \(E(t)\) with nonzero Jacobian in the \(X_i\).
At the chosen place over zero all \(Y_\nu(x)\) are regular with
residue \(\bar c_\nu\). Put \(S=\sum_i\deg g_i\le2hn\).
Theorem~\ref{thm:residue-matrix} gives \(W_\mu=W_{1,\mu}\) of order
\[
 q=[E:\mathbb F_p]\binom{S+1}{h+1},\qquad
 b=\lceil\log_2 q\rceil=M^{O(1)} .
\]
Pad the matrices and the common column by zeros to order \(2^b\).
Rejecting indices outside the original range implements the
padding. The entry procedure uses neither a description of the
place nor \(\Omega\). Since \(W_{a,\mu}=aW_\mu\) for \(a\in\mathbb F_p\),
applying the theorem to the \emph{whole} polynomial \(G(Y(X))\)
proves \eqref{eq:original-windowed-boundary}. The separate
\(X^\mu\) may have poles.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\node (g) at (0,0) {\(G\)};
\node (a) at (5.0,0) {\(A=G(Y(X))\)};
\node (m) at (11,0) {\(\displaystyle\sum_\mu [X^\mu]A\,W_\mu\)};
\node (z) at (5.0,-1.7) {\(G(\bar c)\)};
\node (o) at (11,-1.7) {\(G(\bar c)\Omega\)};
\draw[->,thick,ink] (g)--node[above]{substitution}(a);
\draw[->,thick,ink] (a)--node[above]{entry counts}(m);
\draw[->,thick,teal] (g) to[bend right=16] node[below,sloped]
 {evaluation} (z);
\draw[->,thick,teal] (a)--node[right]{residue of \(A\)}(z);
\draw[->,thick,teal] (z)--node[above]{multiply by \(\Omega\)}(o);
\draw[->,thick,ink] (m)--node[right]{act on \(\Omega\)}(o);
\end{tikzpicture}
\caption{The two evaluations in \eqref{eq:original-windowed-boundary}.
Only the operations along the top row enter the counting program.
The lower row proves the equality on a common line. The middle arrow
is defined on the regular sum even when it is undefined on some
of its monomials.}
\label{fig:both-clocks}
\end{figure}

\subsection{The unsigned polynomial under strict shortening}

Take \(f_n=\sum_x U_n(x)\prod_i Z_{i,x_i}\) with its \(n^{1000}\)
clock. The layout in Theorem~\ref{thm:original-windowed-replay}
has a fixed list of scalar equations. The preceding specialization
keeps all port sizes and hence the saving. For the parse map of
size \(M=2^{\lceil n^{\rho/2}\rceil}\), the replay degree bound
and \(L=r^2\), \(r=2^{\lceil n^\rho\rceil}\), give
\[
 \deg G\le L/(2n)
 \quad\Longrightarrow\quad
 \deg G(Y)\le (2n-1)\lfloor L/(2n)\rfloor\le L.
\]
Thus only entries with \(|\mu|\le L\) are needed, at
\(M^{O(1)}\) cost per path since \(\log_2 L=2\lceil n^\rho\rceil\).
The unsigned path count has at most \(n^{1000}+1\) bits by the
binary tree bound, though the prime choice works for arbitrary
integral coefficients.

The following is the implication proved in
\cite[Theorem~3.1]{OpenAI2026}.  We give its proof without
invoking the Euclidean obstruction
\eqref{eq:nonshortening-from-flats}.

\begin{theorem}[The stretch implication for strict shortening]
\label{thm:original-shortening-stretch}
If a strict shortening exists in characteristic \(\chi\),
there are constants \(\sigma_\chi>0\) and \(n_\chi\)
such that for every field \(F\) of that characteristic and
all \(n\ge n_\chi\),
\[
             B_n(f_n)>2^{n^{\sigma_\chi}}.
\]
Here \(B_n\) measures the border budget in the full degree-\(n\)
component, for the original unsigned \(n^{1000}\)-clock
family above.  The constants depend only on the fixed strict
shortening datum in that characteristic.
\end{theorem}

\paragraph{Proof outline.}
A small border budget would supply the boundary matrices and their
nonzero common column. Apply replay at a nonzero coordinate of that
column. The boundary identity evaluates each scalar coordinate of
the replay polynomial, so summing those identities cancels the
replay term and leaves that nonzero coordinate equal to zero.
\begin{proof}
Normalize a fixed strict shortening to
\eqref{eq:window-local-identity}--\eqref{eq:window-saving},
as proved in Section~\ref{sec:windowed-host}.  Fix all
algorithmic exponents in the boundary construction and replay,
then choose their common sufficiently small \(\rho>0\) and
put \(\sigma_\chi=\rho/2\).  The boundary algorithms have
fixed polynomial bounds in \(n,M,\log L\).  For \(0<\rho<1\)
these are bounded by
fixed powers of \(M\) for sufficiently large \(n\), whereas
\(M^C=o(rn^{-C'})\) for every fixed \(C,C'>0\).

Suppose \(B_n(f_n)\le M=2^{\lceil n^{\sigma_\chi}\rceil}\)
for arbitrarily large \(n\).  The full parse map contains
all actual degree-\(n\) components of this budget, so their
coefficient closure contains \(c\).  This implication is
valid over the algebraic closure of every given \(F\).
Lemma~\ref{lem:original-windowed-boundary} yields the
matrices and a nonzero \(\Omega\) at the same prime as the
specialized shortening datum.  Pick \(\ast\) with
\(\Omega_\ast\ne0\).  Theorem~\ref{thm:original-windowed-replay}
then yields its row vector \(F(y)\), with
\(\deg F\le L/(2n)\), and
\[
 F(\bar c)=e_\ast+
       \sum_{|\mu|\le L}([X^\mu]F(Y(X)))W_\mu.
\]
To verify the orientation of the cancellation explicitly, apply
\eqref{eq:original-windowed-boundary} to each scalar coordinate
\(G=F_I\), then take coordinate \(I\) of the resulting
column identity.  This gives
\[
 \sum_\mu [X^\mu]F_I(Y(X))\,(W_\mu\Omega)_I
                    =F_I(\bar c)\Omega_I.
\]
Summing over \(I\) shows that the replay sum, multiplied
on the right by \(\Omega\), equals \(F(\bar c)\Omega\).
Thus the replay identity implies
\[
 F(\bar c)\Omega=\Omega_\ast+F(\bar c)\Omega,
\]
contradicting \(\Omega_\ast\ne0\) in \(\mathbb F_p\).

All hypotheses of replay have fixed polynomial resource bounds.
In characteristic zero the prime can vary with \(n\).
Hence the contradiction applies to every unbounded set of such
indices.  It proves the stronger eventual assertion
\(B_n(f_n)>2^{\lceil n^{\sigma_\chi}\rceil}\), which implies
the displayed bound.  Descent of the coefficient relation kernel
to the prime field makes the threshold independent of the
particular field \(F\) within the fixed characteristic.
\end{proof}

\section{Boundary matrices and the counting contradiction}
\label{sec:boundary-counting-contradiction}

Return to the expansion hypothesis and the fixed port compressor
of Section~\ref{sec:expansion-clocks}.  The universal polynomial
is now the signed \(P_n^*\) with clock \(n^{100}\).  We use
\(R=2^{\lceil n^\rho\rceil}\) processors and the residue cap
\(L=R(2n-1)\).  These parameters come from
Theorem~\ref{thm:two-clock-realization}.  This argument uses no
strict shortening of the Euclidean layout.
We follow the column-sum argument of
\cite[Theorem~12.2 and \S19]{OpenAICircuit2026}.

Suppose at a sufficiently large \(n\) that
\(B_n(P_n^*)\le m_0=\lfloor2^{n^\sigma}\rfloor\), with
\(0<\sigma<\rho\) and \(M=m_0+n+w\) as in
Section~\ref{sec:expansion-clocks}.
The full parse table and coefficient vector are \(Y(X)\) and \(c\).
Apply Lemma~\ref{lem:original-windowed-boundary} with the
prime-field solution of Lemma~\ref{lem:port-compression-extension}.
The identities still hold in \(\mathbb F_p\). In characteristic
zero this uses the reduction of the rational compressor itself.
It requires no expanding graph assertion in the new characteristic.

For every description \(D\) the contraction \(F_D(y)\) has
degree \(R\). Thus \(A_D=F_D(Y(X))\) has degree at most
\(R(2n-1)=L\), and \(\log_2(L+2)=O(w)\). This uses the
exact parameter degree \(2n-1\). The smaller output cutoff
\(L/(2n)\) used for the unsigned clock would exclude \(F_D\)
here. The matrix entries still cost \(M^{O(1)}\) per path.
Since \(F_D(c)=Z(D)\) over the integers,
\eqref{eq:original-windowed-boundary} gives
\begin{equation}\label{eq:parse-residue-action}
 \left(\sum_{|\mu|\le L}[X^\mu]A_D\, W_\mu\right)\Omega
                  =(Z(D)\bmod p)\Omega .
\end{equation}
The same matrix family works for all \(D\).

\subsection{The description whose count is a column sum}

Choose an index \(H_*\) with \(\Omega(H_*)\ne0\).
Its \(M^{O(1)}\)-bit encoding is allowed as advice.  No algorithm
for finding \(\Omega\) is required.
Let \(D(H)\) consist of a fixed public program, the size parameters,
the matrix-entry advice, the prime and compressor scalars, the
index \(H_*\), and one variable index field \(H\).
All of these, apart from the fixed program, use \(M^{O(1)}=o(R)\)
bits.  For large \(n\) they occupy at most \(R/10\) active words.
The rest are zero.
An index may span many \(w\)-bit words, but it is manipulated as
a string and is never used to allocate a matrix-sized array.

For every choice of the public program, define
\[
 Z(H)=Z(D(H))\bmod p,\qquad
 A_H=A_{D(H)},\qquad
 W(H)=\sum_{|\mu|\le L}[X^\mu]A_H\,W_\mu .
\]
The fixed private machine and the wiring generator were chosen
before this public program.  Equation~\eqref{eq:parse-residue-action}
therefore gives, simultaneously for all its descriptions,
\begin{equation}\label{eq:common-boundary-eigenvector}
              W(H)\Omega=Z(H)\Omega .
\end{equation}

Choose the public program to count, modulo \(p\),
\begin{equation}\label{eq:column-sum-program}
 \mathbf1_{\{H=H_*\}}
       +\sum_{I,\ |\mu|\le L}
              ([X^\mu]A_{D(I)})(W_\mu)_{I,H}.
\end{equation}
We specify its actual nonnegative path count.
One binary branch accepts exactly when \(H=H_*\).
On the other branch, guess \(I\) and \(\mu\) in fixed canonical
binary encodings, rejecting invalid ranges and \(|\mu|>L\).
Copy the stored description and replace only the field \(H\)
by \(I\).
The active words of this copy, together with \(\mu\), fit in a
description of at most \(R\) words for
Lemma~\ref{lem:parse-coefficient-count}.
The coefficient program enumerates the finite wiring determined
by those data and its parses.  It does not run the public program
described by them.

Run that coefficient counter through
Theorem~\ref{thm:two-clock-realization}(2).
Each of its completed successes has a recorded compressor
monomial.  Evaluate it in \(\mathbb F_p\), choose the representative
\(a\in\{0,\ldots,p-1\}\), and request an extra canonical binary
integer less than \(a\).
This produces exactly \(a\) continuations and hence the desired
weight modulo \(p\).
Independently run the entry-counting algorithm of
Theorem~\ref{thm:residue-matrix} at \((\mu,I,H)\), and require it
to accept as well.
Independent choices multiply the two counts.
The compressed coefficient count is exact in \(\mathbb F_p\).
The entry count is congruent to \((W_\mu)_{I,H}\) there.
Summing canonical guesses gives exactly
\eqref{eq:column-sum-program} modulo \(p\).

This program fits the smaller public clock with the already fixed
private machine.
The compressed coefficient computation takes \(o(T_-)\).
Copying the padded description costs \(O(R)\) word operations.
The matrix indices, exponent vector, entry computation, and
prime-field arithmetic cost \(M^{O(1)}=o(R)\).
The latter arithmetic can use multiple words even when
\(\log_2p>w\).
The private jobs receive only the fixed scalar names and claimed
exponents, as specified by the clock theorem.
Their size and time caps are therefore unchanged.
All extra path encodings have prescribed lengths and range
rejection, so they contribute their stated multiplicities.

The use of the program's own description involves no recursive
execution.
Its instructions are ordinary input words of \(D(H)\).
It copies those words as data, changes one index field, and
passes the result to the coefficient counter for the fixed wiring.
That counter's code and the private code were already fixed.
Consequently one finite public program implements this procedure
for every \(H\).

Theorem~\ref{thm:two-clock-realization}(1) now identifies the
genuine contraction \(Z(H)\) with this program's completed
success count modulo \(p\).
Multiply \eqref{eq:column-sum-program} by \(\Omega(H)\) and sum
over \(H\).  All sums are finite, so changing their order and
using row \(I\) of \eqref{eq:common-boundary-eigenvector} gives
\[
 \begin{aligned}
 \sum_H Z(H)\Omega(H)
   &=\Omega(H_*)+
          \sum_I\left(\sum_\mu[X^\mu]A_{D(I)}
                                     W_\mu\Omega\right)_I\\
   &=\Omega(H_*)+\sum_I Z(I)\Omega(I).
 \end{aligned}
\]
Cancellation says \(\Omega(H_*)=0\), contradicting its choice.
Thus in this expansion case, for one \(\sigma>0\) depending
only on the characteristic's fixed expansion data,
\begin{equation}\label{eq:expansion-signed-border-bound}
             B_n(P_n^*)>2^{n^\sigma}
             \qquad(n\text{ sufficiently large}).
\end{equation}
Here the parse map of size \(\lfloor 2^{n^\sigma}\rfloor\)
was excluded, so integrality of the operation count gives the strict
inequality even when \(2^{n^\sigma}\) is nonintegral.
The field-extension argument preceding
Lemma~\ref{lem:parse-coefficient-count} makes this bound valid
over every field of that characteristic, with the same threshold.

\subsection{Complete polynomials and the characteristic dichotomy}

OpenAI uses the sparse verifier projection in this step
\cite[Lemma~3.4 and \S19]{OpenAICircuit2026}.
Here we give a proof through arithmetic formulas.
It needs no restriction on the degrees of the two graphs.

Write \(x\) for the \(n\) input bits, \(a\) for all potential
binary choices, and \(y\) for the gate values of the bounded
fan-in simulation of the signed machine.  Let \(T(x,a,y)\)
be the product of the gate tests and the tests forcing every
unused choice to zero.  Each local test is its integral
truth-table polynomial, the sum of the literal products of its
satisfying rows.  Use two output gates \(y_+\) and \(y_-\) for
positive and negative halts.  The identity
\[
 P_n^*(Z)=\sum_{x,a,y} T(x,a,y)(y_+-y_-)
     \prod_{i=1}^n\bigl((1-x_i)Z_{i,0}+x_i Z_{i,1}\bigr)
\]
holds over \(\mathbb Z\), where all three strings range over
Boolean assignments.  Each path has just one extension to
unused choices and consistent gate values.  The sign factor
vanishes on all zero outputs.  Thus reduction in characteristic
two also counts every path with the required coefficient.

For any summation bit \(z\) absent from the formula, include a
factor \(z+(1-z)\) and retain it syntactically.  Expand each
subtraction into addition and multiplication by \(-1\).  The
number \(s\) of binary operations is \(n^{O(1)}\), since each
test has bounded size and the gate values are separate variables.
Proposition~\ref{prop:all-fields-hc-formula-sum} gives a projection
of \(\operatorname{HC}_{N(n)}\) to this sum with
\(N(n)\le50(s+1)\).

In characteristic different from two, apply the construction of
Proposition~\ref{prop:formula-sum-permanent} as in
Section~\ref{sec:no-expansion-circuit-estimate}.  The graph
with fresh endpoints has at most \(4s+2\) vertices.  If \(J\)
leaves are occurrences of summation bits, their rosettes and
connector subdivisions use \(3J\) vertices and their couplings
use \(3J\) more.  The same local equality tables and rosette
multiplicities apply because every bit occurs.  Since \(J\le s+1\),
the permanent has order at most \(10(s+1)\).  Both projections
use only constants and individual variables.  For either one
write \(N(n)\le A n^B\), with common absolute constants \(A,B\).

For arbitrary large \(N\), choose
\(n=\lfloor(N/A)^{1/B}\rfloor\) and pad the resulting graph to
order \(N\).
For Hamiltonian cycle, replace one vertex \(v\) by a directed
chain of \(N-N(n)+1\) vertices with unit internal edges.
Redirect every old incoming edge to the first vertex and every
old outgoing edge from the last.
At the relevant orders \(N(n)\ge2\), a Hamiltonian cycle traverses
this chain consecutively and contracts uniquely to an old
Hamiltonian cycle.  Expansion is the weight-preserving inverse.
This also covers \(N=N(n)\), when the chain has one vertex.
For the permanent, add an identity block.  Each new vertex has
its unit loop as its only available incident edge, so the block
has a unique cycle cover.
Both maps preserve the required projection.

Take a size-\(s\) degree-\(N\) border approximant of the complete
polynomial.
Proposition~\ref{prop:drop-cost} applied to the
constant-and-variable substitution gives
\[
 B_n(P_n^*)+1\le (N-n+1)(s+2).
\]
By \eqref{eq:expansion-signed-border-bound}, for every fixed
\(0<\varepsilon<\sigma/B\), this implies
\[
 B_N(\operatorname{HC}_N)>2^{N^\varepsilon},
 \qquad
 B_N(\operatorname{PER}_N)>2^{N^\varepsilon}\quad(\chi\ne2)
\]
for all sufficiently large \(N\) in this expansion case.
The threshold may depend on \(\chi\).  The constants \(A,B\)
in the projection are absolute.

Combining the two geometric cases proves the bound of
\cite[Theorem~1.1]{OpenAICircuit2026} in the degree-component
convention.

\begin{theorem}[Quasipolynomial border bounds with an absolute exponent constant]
\label{thm:complete-polynomial-border-bound}
There is an absolute \(c>0\) such that, over every field \(F\),
\[
 B_N(\operatorname{HC}_N)
       \ge\exp\!\left(c\frac{(\log N)^2}{(\log\log N)^2}\right)
\]
for all sufficiently large \(N\), with threshold allowed to
depend on \(\operatorname{char}F\).
The same bound holds for
\(B_N(\operatorname{PER}_N)\) in every characteristic other
than two.
Both bounds use full degree-\(N\) coefficient closure and count
binary arithmetic operations.
\end{theorem}
\begin{proof}
For each characteristic, its class \(\mathcal X_\chi\) either
has a fixed-degree family of unbounded orders with a uniform
squared-distance Poincar\'e bound or has no such family.
The first alternative is the case just proved.
The second is exactly the case treated in
Section~\ref{sec:no-expansion-circuit-estimate}, whose
\eqref{eq:no-expansion-complete-bound} gives the displayed
estimate with one absolute positive constant.
In the first case \(N^\varepsilon\) eventually exceeds every
fixed multiple of \((\log N)^2/(\log\log N)^2\).
Thus the same absolute constant, decreased once if necessary,
works there after a characteristic-dependent threshold.
These two proved cases exhaust every characteristic, including
zero, and the field-extension maps in each case give the stated
scope over \(F\).
\end{proof}

\subsection{How far one compressor works across characteristics}
\label{sec:changing-field}

For a fixed choice of the code, port sizes and maps in
Lemma~\ref{lem:port-compression-extension}, keep the scalar
entries as unknowns. The resulting finite list of integer
polynomial equations expresses the local tensor identities.
All combinatorial and time bounds for these choices must hold
as in the lemma. We call this a fixed compressor and ask where
its scalar equations have a solution. In particular a compressor
provided by expansion in characteristic zero has a rational solution.

\begin{proposition}[A uniform range of primes]\label{prop:one-compressor}
Suppose the equations of one fixed compressor are soluble
over fields of infinitely many prime characteristics, or over
one field of characteristic zero. There are \(\eta>0\), \(N_0\)
and a finite set \(S\) of primes such that, for every \(N\ge N_0\),
\[
 B_N(P_N^*),\quad B_N(f_N),\quad
 B_N(\operatorname{HC}_N),\quad
 B_N(\operatorname{PER}_N)\quad >\quad 2^{N^\eta}
\]
in characteristic zero and in all characteristics \(p\notin S\)
with \(\log_2p\le 2^{N^\eta}\). Omit the permanent in
characteristic two. The limit on the bit length does not apply
to the coefficients of a proposed approximating circuit.
\end{proposition}
\begin{proof}
If the equations have no common zero over \(\overline{\mathbb Q}\),
the Nullstellensatz expresses \(1\) as a polynomial combination
over \(\mathbb Q\). Indeed, for any fixed degrees of the multipliers
the coefficient comparison is a rational linear system.
Clearing denominators excludes solutions outside finitely many
prime characteristics. Thus in either case take a number field
solution. The reduction in the proof of
Lemma~\ref{lem:original-windowed-boundary} gives, away from a
fixed finite set \(S\), solutions over extensions \(E_0/\mathbb F_p\)
of bounded degree.

Use the signed proof with \(0<\sigma<\rho\) and its original
\(M=\lfloor2^{n^\sigma}\rfloor+n+w\).
For a proposed counterexample in characteristic zero, choose the
prime as in that lemma. In positive characteristic use the given
\(p\) for \(\log_2p\le 2^{n^\sigma}\). In this case the lemma's
proof needs no specialization of the target. Its estimates are
uniform because field elements use polynomially many bits in
\(M\), the evaluation extension has polynomial bit length as well,
and field arithmetic in a power basis costs \(M^{O(1)}\) per
operation. The irreducible polynomial and the finitely many
scalar entries are advice. The private checks process only
exponents and scalar names.

For an extension solution, in \eqref{eq:column-sum-program}
apply the \(\mathbb F_p\)-linear map \(E_0\to\mathbb F_p\)
taking the constant coordinate in a power basis to each
\emph{complete} compressor monomial. Use its representative for
the extra integer guess. The sum of monomials for a coefficient
equals the original integral count in \(E_0\), so belongs to
\(\mathbb F_p\) and is unchanged by that linear map. The matrix
entry counts are in the prime field. Hence the same cancellation
proves \(B_n(P_n^*)>2^{n^\sigma}\) with a common threshold.

For the other universal family use
Lemma~\ref{lem:signed-to-original-universal} below, with
\(n=N-O(1)\). For the two complete polynomials take
\(n=\lfloor(N/A)^{1/B}\rfloor\) as above. Any
\(0<\eta<\min(\sigma,\sigma/B)\) makes \(N^\eta=o(n^\sigma)\)
in all cases, keeping the bit length in range and absorbing
the polynomial loss in the projection.
\end{proof}

Under the hypothesis of Proposition~\ref{prop:one-compressor},
the quasipolynomial bounds of
Theorem~\ref{thm:complete-polynomial-border-bound} consequently
have a common threshold throughout this range of bit lengths,
including the primes of \(S\). Take the maximum of the finitely
many additional thresholds. We have not deduced such a compressor
from the existence of different compressors at different primes.

\paragraph{Exceptional characteristics at a prescribed order.}
Fix \(N\) large enough for the characteristic-zero conclusion
and set \(s=\lceil\exp(c(\log N)^2/(\log\log N)^2)\rceil-1\).
By Theorem~\ref{thm:budget-specialization}, at this very order
\emph{both} inequalities hold outside a set of at most
\(2^{O((s+1)\log_2(2s+2))}\) primes, with an absolute implied constant.
Use only the component tests with \(J=N\).
The two integral targets have height exponent zero, their
degree \(N\) is at most \(s\) for large \(N\), and both characteristic-zero
costs exceed \(s\). The exceptional set can vary with \(N\).
This does not make the threshold uniform over all characteristics.

\subsection{The exact cost of a finite-field batch}
\label{sec:exact-batch-cost}

The clocks also give the exact batch bound of
\cite[Theorem~12.1 and \S15]{OpenAICircuit2026}.
Fix a finite field \(F\) of characteristic \(p\) satisfying
the expansion hypothesis of Lemma~\ref{lem:port-compression-extension}.
A trivalent bit network has a tensor of at most three bit indices
at every vertex, and every exterior bit is counted among those
indices.
Its volume is the number of vertices plus wires, with one wire
for every exterior index.  Loops and parallel wires are allowed.
A network realizing \((U_n^*)^{\otimes k}\) may couple the
\(k\) copies internally.

\begin{proposition}[Exact batch cost in the expansion case]
\label{prop:exact-batch-expansion}
For this finite field \(F\), there are \(\sigma,\delta>0\) such
that, for all sufficiently large \(n\) and every
\(1\le k\le2^{n^\sigma}\), every trivalent bit network over \(F\)
realizing \((U_n^*)^{\otimes k}\) has volume greater than
\(k n^{1+\delta}\).
\end{proposition}

This is \cite[Theorem~12.1 and Section~15]{OpenAICircuit2026}.
The match with the two clocks above is as follows. Choose
\(0<\delta<b/2\), \(0<\sigma<\rho\) and
\(R=k2^{\lceil n^\rho\rceil}\). Then \(k\mid R\) and
\(n^\rho\le\log_2R\le3n^\rho\). A batch of the excluded
size occupies \(O(kn^{1+\delta})=o(R)\) description words.
Replace consecutive groups of \(k\) processor tensors in
Theorem~\ref{thm:two-clock-realization}(1) by this network
in the specified order of the \(kn\) ports. No condition on
its internal separation into copies is used.

The larger-clock evaluator of the fixed wiring guesses the
new wire bits once and applies an \(\mathbb F_p\)-linear map
\(F\to\mathbb F_p\) fixing \(1\) to each complete entry product.
The sum is the actual success count \(Z(D)\) modulo \(p\),
since that count belongs to the prime field. A canonical
integer guess below a representative realizes its multiplicity.
The \(R/k\) networks cost
\(O(Rn^{1+\delta}\operatorname{poly}(w))\) ticks, within
\(T_+\) for small \(\rho\). The smaller-clock program on its
own description \(D\) accepts once or uses part~(2) of the
clock theorem on this evaluator, realizing its monomial weights
by the same integer rule. This forces \(Z(D)=1+Z(D)\) modulo
\(p\). The evaluator reads \(D\) as literal pins. The processor
wiring was fixed before choosing the program.

\section{Universal polynomials and Hamiltonian cycles}
\label{sec:universal-family-projections}

The degree loss in a projection matters twice here. A fixed
program and one sign bit suffice to transfer the signed bound to
the unsigned family. For the reverse comparison with Hamiltonian
cycles, we can use almost the entire input as an adjacency matrix.
Its square-root order costs a factor of four in the exponent
constant of Theorem~\ref{thm:complete-polynomial-border-bound}.

Recall the two clocks. For \(f_N\) the coefficient of
\(\prod_jY_{j,y_j}\) counts accepting paths within \(N^{1000}\)
bit steps \cite[\S1, p.~2]{OpenAI2026}. For \(P_n^*\) it sums
outputs \(1,-1,0\) within \(n^{100}\) simulated steps
\cite[\S12.1, pp.~54--55]{OpenAICircuit2026}.
In both cases the program has access to its entire input, including
its self-delimiting prefix. We fix the efficient conventions of
Lemma~\ref{lem:graph-header-projection}. For a fixed multitape
program running for \(t\) steps on \(N\) bits, store the tapes with
marked heads in a delimited record of length \(O(t+N+1)\). A bounded
number of scans per step suffices to read the marked symbols and
update the record. The simulation costs \(O((t+N+1)^2)\) bit steps.
Its only guesses are the requested binary choices, with no guesses
after a halt.

\begin{lemma}[Encoding the sign in one input bit]
\label{lem:signed-to-original-universal}
For some fixed \(c_{\mathrm s}\), take \(N=n+c_{\mathrm s}+1\).
For all sufficiently large \(n\), over the integers and hence
every field, there is a projection
\[
 f_N\longmapsto P_n^*
 \qquad\text{using only variables and }0,1,-1.
\]
It gives
\(B_n(P_n^*)+1\le(c_{\mathrm s}+2)(B_N(f_N)+2)\).
\end{lemma}
\begin{proof}
Use the difference of two accepting counts
\cite[Lemma~3.3 and Proposition~3.5, pp.~5--6]{FennerFortnowKurtz1994Read}.
An outer program with code \(\beta\) of length \(c_{\mathrm s}\)
decodes its own prefix in \(y=\beta\,\varepsilon\,x\).
It takes the bit \(\varepsilon\) as a sign and runs the signed
interpreter on the remaining \(n\) bits \(x\), including the
program prefix of \(x\) in its input. It accepts precisely a
halt with output \((-1)^\varepsilon\). A halt is tested even
after the last permitted transition. Malformed inputs, errors,
zero outputs and timeouts reject.

To check the clock, put \(T=n^{100}\). There are at most \(n\)
explicit tracks and each symbol or state name uses at most \(n\)
bits. A record of length \(O(n^2(n+T+1))\) suffices for all tracks,
their heads and the \(n+T+1\) possible cells per track. A fixed
multitape interpreter collects the marked symbols in track order,
looks up the transition in the input table and updates the record,
buffering one cell for a left move. Even with \(O(n^3)\) steps
for the lookup and clock, this costs \(O((n+T+1)^3)\) per step.
Parsing and initialization fit the same bound. The total cost
\(O((n+T+1)^4)\) becomes \(O(n^{800})\) under the preceding
fixed-program simulation, within the unsigned clock for large \(n\).

Pin \(\beta\) by setting the matching weights to one and the
others to zero. Set the two sign weights to \(1,-1\), and set
\(Y_{c_{\mathrm s}+1+i,b}=Z_{i,b}\).
Deleting deterministic steps bijects the accepting paths for
each sign with the paths of \(x\) returning that sign. Thus the
coefficient for \(x\) is the difference of the two counts, even
before base change. Apply Proposition~\ref{prop:drop-cost} with
degree loss \(c_{\mathrm s}+1\).
\end{proof}

\begin{lemma}[A Hamiltonian-cycle verifier in the input]
\label{lem:hc-to-universal-projections}
For each \(A_N\in\{f_N,P_N^*\}\) there is a fixed code length \(c\)
such that, for all large \(N\), writing
\(m=\lfloor\sqrt{N-c}\rfloor\), we have
\[
 A_N\longmapsto\operatorname{HC}_m,\qquad
 B_m(\operatorname{HC}_m)+1\le (N-m+1)(B_N(A_N)+2).
\]
Only variables, zero and one occur in the integer projection.
\end{lemma}
\begin{proof}
After decoding its own prefix the program computes \(m\) by
successive odd subtractions from the remaining length. Read
\(m^2\) bits in row order as an adjacency matrix and require
the remaining \(0\) to \(2m\) bits to be zero. Require a single
one per row and per column. Starting at \(1\), follow the
successor map \(m\) times, requiring \(m\) distinct vertices
before the last return to \(1\). These are exactly the permutations
consisting of one cycle. This deterministic test outputs acceptance
or, for the signed clock, \(1\) on success and \(0\) otherwise.
Even allowing \(O(N^2)\) input scans of \(O(N^2)\) bit steps each
for all tests and counters, both clocks suffice.

Pin the program and padding. At \(j=c+(u-1)m+v\) give the two
bits weights \(1,X_{uv}\), respectively. Each directed cycle gives
one accepted matrix with coefficient one, since the traversal
starts at a specified vertex. The monomial is the product over
its edges. Apply Proposition~\ref{prop:drop-cost}.
\end{proof}

\begin{proof}[The stronger bounds in Theorem~\ref{thm:original-separation-reconstructed}]
Write \(c_0\) for the constant in
Theorem~\ref{thm:complete-polynomial-border-bound}, and set
\(L=\log N,\ \ell=\log L\). For either program length above,
\(\log m=L/2+O(N^{-1/2})\), so
\[
 \frac{(\log m)^2}{(\log\log m)^2}
 =\frac{L^2}{4\ell^2}
   \left(1+\frac{2\log 2}{\ell}+O(\ell^{-2})\right).
\]
The positive second term dominates the \(O(L)\) loss in
\(\log(B_N(A_N)+2)\) from
Lemma~\ref{lem:hc-to-universal-projections}, including the cost
of removing the additive two. Thus one may take
\(c_{\mathrm u}=c_0/4\) for both families, with a threshold
depending on the characteristic.

In the expansion case apply Lemma~\ref{lem:signed-to-original-universal}
to \(B_n(P_n^*)>2^{n^\sigma}\). For every sufficiently large
\(N\), with \(n=N-c_{\mathrm s}-1\),
\[
 B_N(f_N)+2>\frac{2^{n^\sigma}}{c_{\mathrm s}+2}.
\]
This gives the claimed bound for any fixed \(0<\varepsilon<\sigma\).
\end{proof}

\section{Sparse graphs for weighted Boolean verifiers}
\label{sec:sparse-verifier-projections}

A single sequence of directed graphs of maximum indegree and
outdegree three suffices over all fields.  A single sequence
of bipartite graphs of maximum degree three works in all
characteristics other than two.  To obtain the same graphs in
both geometric cases, we use the Hamiltonian-cycle verifier
throughout.  The sparse bounds of
\cite[Lemma~3.4 and Corollary~3.5, pp.~14--16]{OpenAICircuit2026}
use the corresponding verifier in each case.

Valiant's completeness constructions use Boolean choices, weighted
local matching constraints, and vertices of bounded degree
\cite[Theorems~2--3 and the first part of Proposition~8,
pp.~254--257]{Valiant1979Primary}.
The projections below implement the variable placement of
\cite[Lemma~3.4]{OpenAICircuit2026}.
The matching constraint tests equality of connector indicators,
as in \cite[Figure~1, pp.~254--255]{Valiant1979Primary}.
Each test couples just one pair of indicators. A variable with
several occurrences is handled by the Boolean constraints.
The three-vertex bidirectional junction in the Hamiltonian construction
is the junction of \cite[Theorem~3, p.~255]{Valiant1979Primary}.
The vertex map \((1,2,3)\mapsto(u,w,v)\) identifies its directed
edges with the ordinary segment \(u\leftrightarrow w\leftrightarrow v\).
Its two allowed through routes are the two directions of this path.
The proofs below specify how these local maps are joined and how
each accepted guess is counted.

Fix a finite Boolean gate basis with maximum fan-in \(r\geq2\).
Constants are nullary gates.  A \emph{weighted Boolean verifier}
consists of an acyclic Boolean circuit on a finite list of guess bits,
one acceptance bit, and a list of computed bits with weights.
A weight is a field constant or an indeterminate, and each
indeterminate occurs at most once in this list.
Its value is
\[
 V(X)=\sum_{\substack{a\in\{0,1\}^{q}\\\mathrm{accept}(a)=1}}
          \prod_{\nu:\,b_\nu(a)=1} w_\nu .
\]
An empty product is \(1\).
Its length \(s\) counts the guess bits, gates, wires, and listed bits.
The description stores an arbitrary field weight as a named token.
The construction copies that token without testing its value.
Thus its polynomial running time concerns the finite topology and
these names, and includes the time to copy an actual representation
when one is supplied.

\begin{lemma}[Unique exactly-one descriptions]
\label{lem:verifier-exactly-one}
A weighted Boolean verifier of length \(s\) has an exactly-one
constraint description with \(B\) Boolean bits and \(L\) literal
occurrences, every clause having at most three literals, such that
accepted guesses correspond bijectively to satisfying assignments.
The assigned weight is preserved.
Each listed weight is placed on its own private Boolean bit.
With
\[
 C_r=(r+3)2^{r+1}+r+5,
\]
the construction can be chosen to satisfy
\[
             B\leq3C_r(s+1),\qquad L\leq4C_r(s+1).
\]
It is deterministic and takes polynomial time in \(s+1\).
\end{lemma}

\paragraph{Proof outline.}
A truth-table row indicator gives each deterministic gate a unique
local witness. Private copies carry the listed weights. Replace
each long exactly-one clause by Boolean prefix sums.  Their
increments determine every new bit uniquely. These maps preserve
accepted guesses before the linear size bounds are counted.
\begin{proof}
Introduce one Boolean bit for every circuit value.
For a gate, introduce an indicator for each row of its truth table
and require exactly one of these indicators to hold.
For each input or output bit \(x\) of the gate, add the clause
consisting of \(\neg x\) and the indicators of those truth-table
rows in which this incident bit equals one.
Exactly one selected row makes this clause equivalent to agreement
between that row and \(x\).
Repeated use of the same input bit at different gate positions
is allowed.  Each position receives its own agreement clause.
Unit clauses fix constants and require the acceptance bit to be true.

For a listed output bit \(x\), introduce a distinct private bit \(b\)
and the clause \((\neg x,b)\).  Its exactly-one condition says
\(b=x\).  Put the listed weight on \(b\).
For a fixed accepted guess the deterministic circuit values,
the selected truth-table rows and all private copies are unique.
Conversely any satisfying assignment gives those circuit values
and an accepted guess.  The true private bits are exactly the
original true listed bits, which proves weight preservation.

Replace a clause \((\ell_1,\ldots,\ell_t)\) of length \(t>3\)
by fresh bits \(a_0,\ldots,a_t\), the clauses
\[
          (a_{j-1},\ell_j,\neg a_j)\quad(1\leq j\leq t),
\]
and the unit constraints \(a_0=0\), \(a_t=1\).
For Boolean values the exactly-one equations are the integer equations
\[
                         a_j=a_{j-1}+\ell_j.
\]
Thus all prefix sums must be Boolean and the final sum must be one.
The old clause holds precisely when these equations have a solution,
and that solution is unique.
Finally add a fresh bit pinned true.  This changes no satisfying
assignment count and ensures a nonempty construction even for
an empty verifier.

Before replacing long clauses, the number of literal occurrences
is at most \(C_r(s+1)\).
Indeed, a gate has at most \(2^r\) row indicators, and its row-selection
clause and at most \(r+1\) agreement clauses contribute at most
\[
               2^r+(r+1)(1+2^r)
\]
literal occurrences.  The output copies contribute two each,
and the acceptance and additional pinned bit contribute at most two.
The number of bits at this stage is at most
\((2^r+2)s+1\).
Replacing a clause of length \(t>3\) creates \(3t+2\leq4t\)
literal occurrences and at most \(t+1\leq2t\) new bits.
The stated bounds follow.
All truth tables have constant size because the basis is fixed.
\end{proof}

\begin{theorem}[Sparse verifier projections]
\label{thm:sparse-verifier-projections}
Over every field \(F\), the value of a weighted Boolean verifier
of length \(s\) is a variable-and-constant projection of
\(\operatorname{HC}_M\), where
\[
                         M\leq44C_r(s+1).
\]
The graph used by the projection is simple, has maximum indegree
and outdegree at most three, and each listed indeterminate
labels a single arc.  The arcs carrying indeterminates
have pairwise disjoint endpoints.

Over every field of characteristic different from two, the same
value is a projection of \(\operatorname{PER}_{M'}\), where
\[
                         M'\leq44C_r(s+1).
\]
Its simple bipartite graph has maximum degree three,
and the edges carrying the listed indeterminates form a matching.
Both graphs and all their variable-and-constant substitutions
are computable in polynomial time.
\end{theorem}

\paragraph{Proof outline.}
The Hamiltonian proof replaces each Boolean bit by a path with two
possible orientations.  A clause vertex is forced to be used by
exactly one true literal.
The permanent proof replaces the bit by a bipartite cycle with two
alternating matchings.  A finite boundary-table identity synchronizes
an occurrence edge with its clause edge.
We prove the assignment maps before counting vertices or changing degrees.

\begin{proof}
Use Lemma~\ref{lem:verifier-exactly-one}.
Write \(D\) for the number of private weighted bits and \(C\)
for the number of clauses, so \(D\leq s\) and \(C\leq L\).

\paragraph{The directed graph.}
Make one bidirectional path for every Boolean bit.
For a bit with \(g\) literal occurrences, reserve \(g\) gap edges.
Put an ordinary segment of exactly two edges before the first gap,
between consecutive gaps, and after the last gap.
The resulting path has \(3g+2\) edges and \(3g+3\) vertices.
A bit with no occurrences therefore still has a path of two edges.
Forward orientation represents a true bit.

Arrange the bit paths in a fixed cyclic order.
Between successive paths insert a new connector vertex,
with incoming arcs from either endpoint of the earlier path
and outgoing arcs to either endpoint of the next path.
For a literal occurrence in clause \(C_0\), name the corresponding
gap endpoints \(u,v\) in the direction that makes that literal true.
Retain the reverse arc \(v\to u\), remove \(u\to v\), and add
\[
                              u\to C_0\to v .
\]
Here \(C_0\) is one new vertex shared by all occurrences of its clause.
For each private weighted bit, put its weight on one ordinary
forward arc of its path.  Such an arc is available even when
the path has no gaps.
All other permitted arcs have weight one, and all missing arcs
of the complete directed matrix receive zero.

We verify that a Hamiltonian cycle must use the intended paths.
The graph has at least four vertices, by the additional pinned bit.
An interior vertex of an ordinary segment has just its two path
neighbors.  Using the same neighbor as predecessor and successor
would form a directed cycle of length two, which cannot be the
Hamiltonian cycle.  Thus it uses both neighbors, and the segment
has a consistent direction.

Consider a gap with true direction \(u\to v\).
If the ordinary segment edge at \(u\) is outgoing, its incoming
arc must be \(v\to u\).
This also fills the outgoing position at \(v\), whose ordinary
segment edge is consequently incoming.
If the ordinary segment edge at \(u\) is incoming, its outgoing
arc must be \(u\to C_0\).
The ordinary segment edge at \(v\) cannot be incoming.
That would force \(v\to u\), giving \(u\) two incoming arcs.
It is therefore outgoing, and the incoming arc at \(v\)
must be \(C_0\to v\).
In this case both arcs of the detour through \(C_0\) are forced.

This argument also forbids entering a clause vertex at one gap
and leaving at another.  A selected entry at \(u\) already forces
the exit to its own \(v\).
Across every gap the two adjacent ordinary segments have
a common path orientation.
A bit path thus has one orientation throughout.
A literal is true precisely when its gap uses the clause detour.
The clause vertex is visited once precisely when one literal
in its clause is true.

Given a satisfying assignment, orient all bit paths accordingly
and replace each true literal's gap by its clause detour.
The connector vertices then join these directed paths into
one cycle in the prescribed cyclic order.
Every graph vertex is visited exactly once.
Conversely the preceding local argument recovers the satisfying
assignment from any Hamiltonian cycle.
These are inverse maps.
A cycle is counted as a successor permutation in
\(\operatorname{HC}_M\), so there is no choice of a starting vertex
and no rotation factor.
The weight on a private path is included exactly when that bit is true.
This proves the asserted polynomial identity, including multiplicities
when several guesses have the same weight monomial.

The clause vertex has at most three incoming and three outgoing arcs.
Each connector has at most two of either kind.
Every path vertex has at most two of either kind.
Gap endpoints are distinct between occurrences, so no parallel arcs
are introduced.
Every indeterminate occurs on one ordinary arc of its private bit path,
and these paths have disjoint vertex sets.
The total order is
\[
             M=3L+4B+C\leq4L+4B
                     \leq28C_r(s+1).
\]

\paragraph{The bipartite graph.}
Assume the characteristic is different from two.
For a bit \(b\), let \(g_b^+\) and \(g_b^-\) count its positive
and negative occurrences, and let \(\delta_b\in\{0,1\}\)
indicate that it is a private weighted bit.
Choose
\[
                    r_b=\max(g_b^++\delta_b,g_b^-,2).
\]
Make a simple bipartite cycle on \(2r_b\) vertices.
Its two alternating perfect matchings represent the true and false
values of \(b\).
Reserve one distinct edge for each occurrence in the matching
that makes the corresponding literal true.
For a private weighted bit, reserve one additional true-matching
edge and put its weight there.
All these reservations are possible by the choice of \(r_b\).

For each clause create a row vertex and a column vertex,
with one prospective connecting edge for each of its literals.
We couple that prospective edge to its reserved bit-cycle edge.
These are only names at this stage.  After the coupling construction
there will be no parallel edges.

Delete the two prospective edges and introduce three private rows
and three private columns with the matrix
\[
 A=\begin{pmatrix}
 \tfrac12&\tfrac12&-\tfrac12\\
 -1&-1&1\\
 1&1&1
 \end{pmatrix}.
\]
For the bit edge, join its old row to private column one
and private row one to its old column.
For the clause edge, use private column two and private row two.
The four connecting edges have weight one.

Fix a subset of these four connecting edges.
Let \(R\subseteq\{1,2\}\) be the private rows already matched
externally, and \(S\subseteq\{1,2\}\) the private columns
already matched externally.
Unequal cardinalities leave different numbers of internal
rows and columns, so their internal completion weight is zero.
The remaining balanced cases are
\[
 \operatorname{per}A=1,\qquad
 \operatorname{per}A[\widehat i\mid\widehat j]=0
          \quad(i,j\in\{1,2\}),\qquad
 A_{33}=1.
\]
For the four minors, the two expressions are
\(-1+1=0\) and \(\tfrac12-\tfrac12=0\).
Expanding the full permanent along its first row gives
\[
 \operatorname{per}A
 =\tfrac12(-1+1)+\tfrac12(-1+1)
             -\tfrac12(-1-1)=1.
\]
Thus the full boundary table is
\[
 \begin{array}{c|c}
 (R,S)&\text{total internal weight}\\ \hline
 (\varnothing,\varnothing)&1\\
 (\{1,2\},\{1,2\})&1\\
 \text{every other pair}&0 .
 \end{array}
\]
It enforces that the two deleted edges are both selected or both
unselected, with unit total weight.
This is a finite polynomial identity over \(\mathbb Z[1/2]\)
and consequently remains valid over every field in the stated scope.

Sum first over the private vertices of every coupling matrix.
All sums are finite, so this order of summation is valid.
The boundary table then leaves precisely one selected edge
for every clause and one alternating matching for every bit cycle,
with agreement between a selected literal and its bit value.
These data are exactly the satisfying assignments of the
exactly-one constraints.
Their weights are the products of the true private-bit weights.
The identity is an equality of weighted sums.
Individual internal matchings in a zero boundary state may cancel.
The retained boundary states have the unit weights calculated above.

The bit-cycle vertices have degree two and the clause vertices
have degree at most three.
Only the private rows and columns numbered one and two can have
degree four.
For such a row, partition its four old incident edges into two pairs,
replace it by two rows carrying those pairs, and add one new column
joined to both new rows with unit weights.
An old perfect matching selects one of the four old edges.
Its unique extension uses that edge at its assigned new row
and matches the other new row to the new column.
Conversely every new matching must use the new column at one row
and exactly one old edge at the other, giving the inverse map.
This preserves the product of edge weights.
Use the transposed operation for a degree-four column.

Row splitting creates no new degree-four row, and its new column
has degree two.  It leaves the degrees of old columns unchanged.
Column splitting has the corresponding property.
After both operations every vertex has degree at most three.
No indeterminate edge is incident to one of these private vertices.
It remains an ordinary edge on its own bit cycle.
The indeterminate edges therefore still form a matching.
All new vertices have private names, so the final graph is simple.

The bit cycles have at most
\[
                 \sum_b r_b\leq L+D+2B
\]
vertices on either side.
The clause pairs add \(C\leq L\) vertices per side,
and the coupling matrices add \(3L\).
There are at most \(2L\) row splits and \(2L\) column splits,
each adding one vertex on either side.
Consequently
\[
 M'\leq9L+D+2B
       \leq43C_r(s+1)\leq44C_r(s+1).
\]
All graph operations have linear output size and use deterministic
finite lists, proving the polynomial construction time.
\end{proof}

\begin{lemma}[A verifier for a single Hamiltonian permutation]
\label{lem:hamiltonian-boolean-verifier}
For every \(m\geq2\), there is a verifier of length at most
\(100m^3\) over the fan-in-two Boolean basis
whose value is \(\operatorname{HC}_m\).
Its listed bits have the distinct weights
\(X_{uv}\), \(1\leq u,v\leq m\).
\end{lemma}

\paragraph{Proof outline.}
Row and column tests first make the guessed matrix a permutation.
A unary simulation follows the orbit of vertex one and requires
its first return after exactly \(m\) steps. This singles out
Hamiltonian permutations without a choice of starting vertex.
\begin{proof}
Guess an \(m\)-by-\(m\) Boolean adjacency matrix \(a\).
For each row and column, verify that exactly one bit is true.
A scan maintains bits \(\mathrm{seen}\) and \(\mathrm{bad}\).
For a new bit \(b\), the updates are
\[
 \mathrm{bad}'=\mathrm{bad}\vee(\mathrm{seen}\wedge b),
 \qquad
 \mathrm{seen}'=\mathrm{seen}\vee b.
\]
Require \(\mathrm{seen}\wedge\neg\mathrm{bad}\) at the end.
The accepted matrix is a permutation matrix.

Start with the unary vector \(c^{(0)}=(1,0,\ldots,0)\), and compute
\[
 c_v^{(t+1)}
       =\bigvee_{u=1}^{m}\bigl(c_u^{(t)}\wedge a_{uv}\bigr),
       \qquad 0\leq t<m.
\]
Under the row and column conditions this vector marks the unique
vertex reached after \(t+1\) steps from vertex one.
Require \(c_1^{(t)}=0\) for \(1\leq t<m\) and
\(c_1^{(m)}=1\).
The cycle of the permutation through vertex one then has length \(m\),
so it is the entire permutation.
Conversely a Hamiltonian successor permutation satisfies
all these conditions.

List each guess bit \(a_{uv}\) once with weight \(X_{uv}\).
There is exactly one accepted guess for each Hamiltonian permutation.
The circuit values are deterministic.
Its product is precisely the cycle monomial.
This proves the value identity with no rotation multiplicity.

The row and column scans use at most \(6m^2+4m\) gates.
The unary recurrence uses \(m^2(2m-1)\) gates.
Combining the tests uses at most \(4m\) further gates,
and two constant gates suffice.
Thus at most \(20m^3\) gates and \(40m^3\) wires suffice.
There are \(m^2\) guesses and \(m^2\) listed bits.
The bound \(100m^3\) follows.
\end{proof}

\begin{corollary}[Lower bounds on graphs of degree three]
\label{cor:sparse-graph-border-lower-bound}
There are deterministic constructions of \(G_N,H_N\), independent
of the field and polynomial in the output order \(N\), with the
following properties.
The directed graph \(G_N\) has \(N\) vertices and maximum
indegree and outdegree at most three.
The bipartite graph \(H_N\) has \(N\) vertices on either side
and maximum degree three.
Give every permitted arc or edge its own independent variable,
and denote their Hamiltonian and perfect-matching polynomials by
\(Q_{G_N}\) and \(Q_{H_N}\), respectively.

There is an absolute \(c>0\) such that, over every field \(F\),
\[
 B_N(Q_{G_N})\geq
 \exp\!\left(c\frac{(\log N)^2}{(\log\log N)^2}\right)
\]
for all sufficiently large \(N\), with threshold allowed to depend
on the characteristic.
The same bound holds for \(B_N(Q_{H_N})\) in every
characteristic different from two.

For each characteristic in the expansion class of
Lemma~\ref{lem:port-compression-extension}, there is also
\(\varepsilon>0\), depending only on its fixed compression data,
such that for all sufficiently large \(N\)
\[
                 B_N(Q_{G_N})>2^{N^\varepsilon},
\]
over every field of that characteristic.
The corresponding inequality for \(Q_{H_N}\) holds in that class
in characteristics different from two.

The number \(a_N\) of variables actually occurring in either polynomial
satisfies \(N\le a_N\le3N\).  Thus the bounds also hold with active
arity as the asymptotic parameter, after changing the absolute constant
or decreasing the positive exponent.  The degree selected in \(B_N\)
remains the polynomial's actual degree \(N\).
\end{corollary}

\paragraph{Proof outline.}
Apply the verifier projection at a cube-root graph order, then
pad by forced paths or matching edges to reach every larger order.
The drop in degree controls the border comparison. The complete-polynomial bounds absorb its
polynomial cost, and a surviving degree-\(N\) monomial bounds
the active arity from below.
\begin{proof}
For fan-in two, the displayed constant is \(C_2=47\).
Apply Theorem~\ref{thm:sparse-verifier-projections} to
Lemma~\ref{lem:hamiltonian-boolean-verifier}.
For each \(m\geq2\), it produces the two weighted graph projections
to \(\operatorname{HC}_m\), of respective orders at most
\[
                  44\cdot47(100m^3+1)\leq2^{18}m^3.
\]
Their topologies are independent of the field.
Only the permanent substitution uses the constant \(1/2\).

Put \(A=2^{18}\) and, for sufficiently large \(N\), choose
\[
                        m=\left\lfloor(N/A)^{1/3}\right\rfloor.
\]
The constructed order \(M\) is at most \(N\).
For the directed graph, use the identity when \(M=N\).
When \(M<N\), replace one vertex by a directed path
of \(N-M+1\) vertices.  Attach every old incoming arc to its first
vertex and every old outgoing arc from its last vertex.
Give the internal path arcs weight one.
The directed graph constructed above has no loops.
Every Hamiltonian cycle must traverse this path consecutively.
Its first vertex has only the prescribed outgoing path arc,
its last vertex has only the prescribed incoming path arc,
and all intermediate vertices have their two path neighbors.
Contracting the path gives a unique old cycle, and expanding it
is the inverse.  The in- and out-degree bounds are preserved.
For the bipartite graph, add \(N-M\) disjoint row-column edges
of weight one.  They have a unique matching and preserve
the degree bound.

Now place independent variables on every permitted edge of
each padded graph.  The previously specified weights define
a variable-and-constant substitution sending its polynomial
to \(\operatorname{HC}_m\).
The indeterminate-edge matching in the projection theorem describes
the distinguished edges carrying the verifier's original variables.
In \(Q_{G_N}\) and \(Q_{H_N}\) all permitted edges have independent
variables, as asserted in the corollary.

Proposition~\ref{prop:drop-cost} gives, for either graph polynomial \(Q\),
\begin{equation}\label{eq:sparse-border-transfer}
 B_m(\operatorname{HC}_m)+1\le(N-m+1)(B_N(Q)+2).
\end{equation}
As \(Q\ne0\) has degree \(N\ge2\), \(B_N(Q)\ge1\).
We may therefore use \(B_N(Q)+2\le3B_N(Q)\).

For all sufficiently large \(N\),
\[
 m\geq\tfrac12(N/A)^{1/3},
 \qquad
 \log m\geq\tfrac14\log N,
 \qquad
 0<\log\log m\leq\log\log N.
\]
For example the middle inequality holds once \(N\geq2^{84}\).
Therefore, with \(H(x)=(\log x)^2/(\log\log x)^2\),
\[
                              H(m)\geq\tfrac1{16}H(N).
\]
Theorem~\ref{thm:complete-polynomial-border-bound} gives
\[
 \log B_N(Q)
   \geq \frac{c_0}{16}H(N)-\log(3(N+1))
   \geq \frac{c_0}{32}H(N)
\]
for all sufficiently large \(N\).
Choosing, for example, \(c=c_0/64\) proves the stated uniform
bound with the inherited characteristic-dependent threshold.

In the expansion class, the complete Hamiltonian-cycle bound
proved after \eqref{eq:expansion-signed-border-bound} supplies
some \(\sigma_0>0\) such that
\(B_m(\operatorname{HC}_m)>2^{m^{\sigma_0}}\)
for all sufficiently large \(m\).
Here \(\sigma_0\) depends only on the fixed expansion data.
Using \eqref{eq:sparse-border-transfer} and
\(m\geq\tfrac12(N/A)^{1/3}\) gives the claimed stronger inequality
for any fixed \(0<\varepsilon<\sigma_0/3\), after increasing
the threshold, since \(N^\varepsilon+\log_2(3(N+1))\)
is eventually smaller than \(m^{\sigma_0}\).
This argument uses the proved Hamiltonian bound in the same
characteristic and the explicit verifier projection above.
It imposes no additional class membership assumption.

The number \(a_N\) of variables that occur in either graph polynomial satisfies
\[
                           N\le a_N\le3N.
\]
Indeed, the projection to the nonzero polynomial \(\operatorname{HC}_m\)
shows that the graph polynomial is nonzero. Any one of its monomials
uses \(N\) distinct edges, whereas the degree bound allows at most
\(3N\) edges in total. Permitted edges need not all be active.
For instance, the reverse ordinary arcs of the additional true bit
occur in no Hamiltonian cycle. This does not affect the bounds.
Specializing every inactive variable to zero and including the smaller
variable set give inverse comparisons of the relevant circuit budgets.
Thus the same lower bounds hold in terms of \(a_N\), with an adjusted
absolute constant and, in the expansion case, a possibly smaller
positive exponent.

\end{proof}

\section{Ordinary clique polynomials of small degree}
\label{sec:ordinary-clique-consequences}

For \(2\le K\le N\), write
\[
 \operatorname{CL}_{N,K}(X)
    =\sum_{\substack{S\subseteq[N]\\|S|=K}}
                         \prod_{\{u,v\}\subseteq S}X_{uv},
 \qquad D_K=\binom K2.
\]
This ordinary edge-variable polynomial has degree \(D_K\)
and \(\binom N2\) active variables.  Each edge belongs to a
\(K\)-subset and the monomial determines that subset by its
endpoints.  We allow unrestricted arithmetic circuits and take
the closure of their degree-\(D_K\) components.

Theorem~\ref{thm:mean-width-clique-bound} gives a lower bound
of \(2^{\Omega((\log N)^{3/2}/(\log\log N)^{1/4})}\) from
\(K=d+1\) up to \(N/2\), with
\(d=\Theta(\log N/\sqrt{\log\log N})\).  Both the constant
and the threshold are absolute.  Its proof uses a graph of
degree sixteen.  Chapter~VII treats the full range of growing
\(K\) by using complete graphs instead.  The finite bound for
the latter incidence polynomial
\cite[Appendix~E.2, p.~32]{Anthropic2026} appears in
\cite[equation~(12)]{HexagonTwoHub2026}.

For a sufficiently large fixed power of \(\log N\),
Theorem~\ref{thm:quasipolynomial-clique-bound} raises the
exponent to \(\Omega((\log N)^2/(\log\log N)^2)\).
The implicit constant is absolute.  Both the required power
and the threshold may depend on the characteristic.  This
second proof encodes either a deterministic tensor-entry test
or a signed computation, according to the expansion dichotomy.

The anchor and singleton padding below are the projection in
\cite[\S9, p.~26]{OpenAI2026}, which gives exponent \(5/4\)
on \(\log N\) for sufficiently large fixed clique powers in
each characteristic.  Two related results have different
hypotheses.  Bl\"aser and Engels use both vertex and edge
variables and prove parameterized completeness under fpt
oracle-circuit reductions
\cite[Example~4.4, Definition~4.16 and \S7]{BlaeserEngels2019Read}.
Komarath, Pandey and Rahul study fixed patterns in the monotone
model over the rationals, where there is no cancellation
\cite[Theorem~1 and Remark~4, pp.~83:4--83:6]{KomarathPandeyRahul2022Read}.

\begin{lemma}[Exact compatibility projection]
\label{lem:compatibility-to-ordinary-clique}
Let \(A_1,\ldots,A_k\) be finite alphabets, with unary
weights \(w_{i,a}\) that are variables or field constants,
and pair predicates \(C_{ij}:A_i\times A_j\to\{0,1\}\).
Put
\[
 Q=\sum_{a\in A_1\times\cdots\times A_k}
             \prod_iw_{i,a_i}\prod_{i<j}C_{ij}(a_i,a_j).
\]
If \(K\ge\max\{k+1,2\}\) and
\[
                    N\ge\sum_i|A_i|+(K-k),
\]
then \(Q\) is a variable-and-constant projection of
\(\operatorname{CL}_{N,K}\), with coefficients and
multiplicities preserved over every field.
If \(Q\) is homogeneous of degree \(0\le e\le D_K\), then
\begin{equation}\label{eq:clique-component-transfer}
 B_e(Q)+1\le(D_K-e+1)\bigl(B_{D_K}(\operatorname{CL}_{N,K})+2\bigr).
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
Use one vertex part for each choice site and a singleton anchor
whose incident edges carry the unary weights. Zero edges within
parts force a clique to choose one vertex from every part.
Singleton padding reaches the prescribed clique size. The degree drop is \(D_K-e\).
\begin{proof}
Use one vertex part \(\{(i,a):a\in A_i\}\) for each site.
Add a singleton anchor part \(\{\ast\}\), and
\(K-k-1\) further singleton parts.  These are exactly \(K\)
parts.  An edge inside one part is zero.  An edge between
\((i,a)\) and \((j,b)\) has weight \(C_{ij}(a,b)\),
and the edge from \(\ast\) to \((i,a)\) has weight
\(w_{i,a}\).  All other interpart edges have weight one.
Add isolated zero-edge vertices to reach \(N\).

A nonzero \(K\)-clique uses no isolated vertex and at most
one vertex from each part.  It therefore uses exactly one
from every part, including the anchor and all padding parts.
Its vertex set determines one tuple \((a_1,\ldots,a_k)\),
and its edge product is exactly that tuple's contribution.
Conversely every compatible tuple gives that one vertex set.
No ordering of the chosen vertices is recorded, so no factor
\(K!\) arises.  The anchor supplies each unary weight once.
This is an integer combinatorial identity before mapping its
constants to a field.  It uses no divisions.

Apply Proposition~\ref{prop:drop-cost} to these edge
substitutions for \eqref{eq:clique-component-transfer}.
\end{proof}

The tableau method goes back to Cook's proof of
\cite[Theorem~1, pp.~152--153]{Cook1971Read}.
That theorem concerns recognition.  Here the choice bits and the unique
completion of each deterministic local check supply the additional
counting statement, including paths with equal successor configurations.

\begin{lemma}[Deterministic and signed trace encodings]
\label{lem:clique-trace-compatibility}
Suppose a Boolean predicate on \(k\) alphabet choices, of
total binary input length \(u\), is computed deterministically
in time \(T\ge u\).  With a fixed machine, its weighted
accepted-choice sum has a compatibility presentation with
\(k+T^{O(1)}\) sites and
\(\sum_i|A_i|+T^{O(1)}\) vertices.  Its only nonconstant
unary weights are the original choice weights.
For a fixed clocked binary nondeterministic machine with
outputs in \(\{0,1,-1\}\), the same conclusion holds for
the signed sum of its paths, with polynomially many sites and
vertices in its clock and input length.  Each actual path has
one compatible encoding.  Its output sign is an additional
constant unary weight.
\end{lemma}

\paragraph{Proof outline.}
Encode each deterministic gate by a site listing its valid local
tuples, with pairwise compatibility enforcing agreement on shared
bits. Fixing the original choices then determines all auxiliary
sites uniquely. For signed computations, retain the requested
choice bits and the final output sign so that the same construction
preserves each path's contribution.
\begin{proof}
A deterministic \(T\)-step multitape computation can be
checked by a Boolean circuit of size polynomial in \(T\).
Store the bounded tape interval and head state at each time,
apply the fixed transition table, and pad a halted computation
by its prescribed halt state.  One may use the direct
\(O(T^2)\) tableau and its constant-size local constraints.
Introduce a binary site for each input or intermediate Boolean
value.  A large-alphabet row-choice site is compatible with
its input-bit sites precisely when they equal its binary code.
Use fixed-length canonical codes and reject out-of-range ones.
For each bounded-arity Boolean gate or tableau constraint,
introduce one site whose alphabet is its finite list of valid
local tuples.  Compatibility edges identify each tuple's
coordinates with the corresponding value sites.  Repeated
arguments are required to agree.  Pin constants and the
acceptance value by singleton alphabets.

Fixed input choices determine all gate values, hence all
constraint tuples.  The pinned acceptance bit permits this
unique extension exactly on accepting inputs.  Conversely the
value sites of a compatible tuple give an accepting computation.
These are the two inverse maps, with the stated size bound.

For a nondeterministic computation, include one choice bit per
step.  Force it to zero whenever no choice is requested,
including all steps after a halt.  On a branching step the
two bit values distinguish the two paths even when they lead
to the same next configuration.  Use the deterministic tests
just described to validate this trace and compute its final
sign.  With no acceptance pin, the output site can carry the
weight \(0,+1\) or \(-1\) according to the final sign.  This
gives exactly one encoding of every path and preserves the
integral signed sum.  Equivalently, one can reject zero outputs
and keep just the two nonzero weights, as we do below.  Both
forms commute with reduction in characteristic two.
\end{proof}

\begin{theorem}[An absolute-threshold clique bound]
\label{thm:mean-width-clique-bound}
There are absolute \(b>0\) and \(N_0\) with the following
property.  Put
\[
 u=\lfloor\log_2N\rfloor,\quad
 v=\lceil\log_2(u+2)\rceil,\quad m=\lfloor u/128\rfloor,
\]
and let \(d\) be the largest even integer satisfying
\(2^{60}d^2v\le u^2\).  For every field, \(N\ge N_0\),
and every integer \(d+1\le K\le\lfloor N/2\rfloor\),
\begin{equation}\label{eq:mean-width-clique-bound}
 B_{D_K}(\operatorname{CL}_{N,K})
 \ge 2^{\,b(\log_2N)^{3/2}/(\log_2\log_2N)^{1/4}}.
\end{equation}
In particular one may take \(K=\lceil\log_2N\rceil\),
or the smaller \(K=d+1=\Theta(\log N/\sqrt{\log\log N})\).
The latter family has degree
\(\Theta((\log N)^2/\log\log N)\).
\end{theorem}

\paragraph{Proof outline.}
Regard an incidence assignment at each graph vertex as one alphabet
choice. Local loop consistency and pairwise agreement recover the
original edge labels, with parallel edges kept distinct. The chosen
parameters fit these alphabets inside the clique's vertex budget.
The mean-width lower bound then dominates the logarithmic loss
from homogeneous extraction.
\begin{proof}
Use the incidence polynomial \(g_{d,m}\) of
Lemma~\ref{lem:mean-width-graph-bound}.  Its vertex-site
alphabet consists of the \(2^{16m}\) incidence assignments,
omitting those inconsistent at a loop.  Between distinct
vertices require agreement along every labelled edge joining
them.  Parallel edges impose distinct tests.
Give a choice its variable \(X_{i,\alpha}\).
This gives exactly \(g_{d,m}\), since the consistent incidence tuple
and the assignment of one \(m\)-bit label to each original
edge determine one another, including loops.

There are \(d\) sites and at most \(d2^{16m}\) alphabet
vertices.  Since \(16m\le u/8\),
\[
                 d2^{16m}+K-d\le dN^{1/8}+N/2<N
\]
for all sufficiently large \(N\).  Lemma~\ref{lem:compatibility-to-ordinary-clique}
therefore gives the exact projection for every stated \(K\).
The projection is nonuniform, so no search algorithm for the
auxiliary expander is needed.  The lexicographically first graph of
Lemma~\ref{lem:balanced-expander-reconstructed} specifies it.

These are precisely the integer parameters in
\eqref{eq:mean-width-parameters}, with family index \(N\).
The numerical check in the proof of
Theorem~\ref{thm:mean-width-universal-bound} gives
\(\kappa m>2d\sqrt{\pi\ln(16d)}\) and hence
\[
 \log_2\bigl(B_d(g_{d,m})+1\bigr)
 \ge c_1 u^{3/2}/v^{1/4}-O(u/\sqrt v)
\]
for an absolute \(c_1>0\).  The loss in
\eqref{eq:clique-component-transfer} is at most
\(\log_2(D_K-d+1)+O(1)=O(\log N)\), even for
\(K\le N/2\).  It is smaller than the leading term.
Absorb this loss and the harmless additions of one to obtain
\eqref{eq:mean-width-clique-bound}.  Every input theorem in
this argument has an absolute threshold and holds over every
field, so the same is true here.
\end{proof}

\begin{corollary}\label{cor:original-low-degree-clique}
For every fixed integer \(A\ge1\) and
\(K=\lceil(\log_2N)^A\rceil\) the ordinary clique family belongs
to \(\mathrm{VNP}\) and satisfies \eqref{eq:mean-width-clique-bound}
over all fields, beyond a threshold depending only on \(A\).
\end{corollary}
\begin{proof}
Eventually \(d+1\le K\le N/2\). The Boolean-sum identity at the
end of the next proof works for every \(K\).
\end{proof}

\begin{theorem}[Polylogarithmic clique in each characteristic]
\label{thm:quasipolynomial-clique-bound}
There is an absolute \(c>0\) such that, for every
characteristic \(\chi\), there are an integer
\(A_\chi\ge1\) and a threshold \(N_\chi\) for which
\[
 K(N)=\lceil(\log_2N)^{A_\chi}\rceil,
 \qquad
 B_{\binom{K(N)}2}(\operatorname{CL}_{N,K(N)})
 \ge\exp\!\left(c\frac{(\log N)^2}{(\log\log N)^2}\right)
\]
over every field of characteristic \(\chi\), for
\(N\ge N_\chi\).  The same conclusion holds for any fixed
larger integer exponent, after changing the threshold.
All these clique families belong to \(\mathrm{VNP}\).
No uniform exponent \(A_\chi\) across characteristics is asserted.
\end{theorem}

\paragraph{Proof outline.}
In the no-expansion case, encode the binary exterior tensor by
compatibility constraints at parameters giving the desired
logarithmic exponent. In the expansion case, encode the signed
universal computation at a polylogarithmic input length large
enough for its stretched exponential bound. The anchor projection
handles both cases, and an exact-cardinality Boolean sum proves
membership in \(\mathrm{VNP}\).
\begin{proof}
We keep the two branches of the proved characteristic
dichotomy separate.  In the no-expansion branch use
\eqref{eq:no-expansion-grouped-bound} with one copy.  Let
\(u=\log_2N\), \(v=\lceil\log_2(u+2)\rceil\), and
choose a sufficiently small absolute constant \(\eta>0\).
Take \(d\) to be the largest even integer at most
\(\eta u/v^{3/2}\), put \(m=\lceil\log_2d\rceil\),
and set \(w=\lceil a d m^{3/2}\rceil\), where \(a\)
is the fixed constant in that bound.  For large \(N\),
\[
 d=\Theta(u/v^{3/2}),\quad m=\Theta(v),\quad
 w=\Theta(u),\quad dm\le w\le d^2.
\]
Decrease \(\eta\), using the absolute alphabet constant
in Theorem~\ref{thm:binary-exterior-tensor}, so that
\(q_0\le e^{Cw}\le N^{1/4}\).  That theorem supplies a
binary tensor \(T_{d,w}\) whose entry predicate has a fixed
deterministic algorithm of cost \(w^{O(1)}\).  Give row
\(i\) the alphabet \([q_0]\) and weight \(X_{i,j}\).
Apply Lemma~\ref{lem:clique-trace-compatibility} to this
entry predicate.  The resulting compatible sum is exactly
\(g_{T_{d,w}}\), with \(w^{O(1)}\) sites and at most
\(dq_0+w^{O(1)}\) vertices.

Choose one sufficiently large absolute integer \(A_0\) so
that \(K=\lceil u^{A_0}\rceil\) exceeds the site count
plus one.  The vertex count, including \(K\) singleton
padding vertices, is at most \(N\) for large \(N\).
The compatibility lemma therefore gives a projection from
\(\operatorname{CL}_{N,K}\) to \(g_{T_{d,w}}\).
Moreover,
\[
 \frac{dw}{\sqrt m}\ge a d^2m
                  =\Omega(u^2/v^2).
\]
The tensor bound and \eqref{eq:clique-component-transfer}
now give the desired lower bound with an absolute constant.
The logarithmic homogenization loss is only
\(O(A_0\log\log N)\).
This construction uses the binary tensor's deterministic
entry algorithm, so it has no hidden number of accepting
certificates or field-dependent tableau alphabet.

In the expansion branch, use the proved inequality
\eqref{eq:expansion-signed-border-bound}.  Its positive
exponent \(\sigma_\chi\) and threshold depend only on
the fixed expansion data.  The definition of \(P_n^*\)
in \eqref{eq:signed-universal-polynomial} and
Lemma~\ref{lem:clique-trace-compatibility} give an exact
compatibility presentation of \(P_n^*\) with at most
\(C_0n^{C_1}\) sites and vertices, for absolute constants
\(C_0,C_1\).  The \(n\) input-bit sites have unary weights
\(Z_{i,0},Z_{i,1}\), and the final-output site has weight
\(1\) or \(-1\).  All other weights are one.

Take \(n=\lceil u^B\rceil\), with a fixed
\(B\sigma_\chi>2\), and choose an integer
\(A_\chi>BC_1+2\).  Then
\(K=\lceil u^{A_\chi}\rceil\) exceeds the site count
plus one, while the total vertices after padding are
\(O(u^{BC_1})+O(u^{A_\chi})<N\).
The compatibility projection and \eqref{eq:clique-component-transfer} give
\[
 \log_2\bigl(B_{D_K}(\operatorname{CL}_{N,K})+1\bigr)
       >n^{\sigma_\chi}-O(A_\chi\log\log N).
\]
Since \(B\sigma_\chi>2\), this exceeds the same absolute
constant times \((\log N)^2/(\log\log N)^2\) used in
the no-expansion branch, once a characteristic-dependent
threshold is reached.  Larger fixed clique exponents are handled by additional
singleton parts, with the same logarithmic overhead estimate.

Finally, clique membership in \(\mathrm{VNP}\) is direct
and does not rely on a hardness theorem.  For Boolean
\(b_1,\ldots,b_N\), define the exact-cardinality polynomials
by
\[
 E^{(0)}_0=1,\quad E^{(0)}_{j>0}=0,\qquad
 E^{(t)}_j=(1-b_t)E^{(t-1)}_j+b_tE^{(t-1)}_{j-1},
\]
with out-of-range indices zero.  At a Boolean input,
\(E^{(N)}_K\) is one exactly when its Hamming weight is
\(K\), in every field.  Hence
\[
 \operatorname{CL}_{N,K}(X)=
 \sum_{b\in\{0,1\}^N}E^{(N)}_K(b)
       \prod_{i<j}(1-b_ib_j+b_ib_jX_{ij}).
\]
The summand has a circuit of \(O(NK+N^2)\) operations
and polynomial degree.  This proves the claimed membership.
The active arity is \(\binom N2\), so all lower-bound
rates can equivalently be expressed in that arity after an
absolute constant change.  The component degree remains
\(\binom K2\).
\end{proof}

If the Boolean sum is restricted to strings of Hamming weight
\(K\), one may omit \(E^{(N)}_K\).  The remaining product is
the weft-one summand of Bl\"aser and Engels
\cite[Definition~4.15 and the following display, p.~3:8]{BlaeserEngels2019Read}
with every vertex weight set to one.  Chapter~VII studies the
circuit bound as a function of \(K\).

\section{Determinantal representations and determinant orbit closures}
\label{sec:determinant-orbit-transfers}

For Hamiltonian cycle, and for the permanent outside characteristic
two, we obtain the order lower bound
\(\exp(\Omega((\log m)^2/(\log\log m)^2))\) even if an affine
determinant need approximate only the degree-\(m\) component.
The constant is absolute and the threshold may depend on the
characteristic.  We also exclude padded forms from determinant
orbit closures up to this order.  The two ways of removing
padding appear in \cite[Corollary~1.2 and its proof]{OpenAI2026},
where the orbit exclusion is stated for the permanent in
characteristic zero with exponent \(5/4\) on \(\log m\).
The implication for matrix order from the sharper circuit
exponent is given in
\cite[\S1.2, p.~3]{OpenAICircuit2026}.

We use the division-free construction of Mahajan and Vinay
\cite[Theorems~1--2 and \S3, pp.~4--12]{MahajanVinay1997Read},
counted in the convention of Section~\ref{sec:homogenization}.
For determinantal complexity see
\cite[Definition~2.35, p.~16]{Burgisser2024}.  For the padded
orbit formulation and its linear-substitution map see
\cite[\S7.2, equations~(7.4)--(7.5), pp.~36--37]{Burgisser2024}.
We give the coefficient maps over arbitrary algebraically closed
fields, including the case where the padding variable already
occurs in the polynomial.

Throughout this section, \(K=\overline F\).  For a homogeneous polynomial
\(f\in K[x_1,\ldots,x_v]\) of degree \(m\), let
\(\operatorname{dc}_{[m]}(f)\) be the least positive integer \(N\) such
that \(f\) belongs to the coefficientwise Zariski closure of
\[
 \bigl\{[\det A(x)]_m:
       A\in\operatorname{Mat}_N(K[x_1,\ldots,x_v]_{\leq1})\bigr\}.
\]
The value is \(+\infty\) when this set of orders is empty.
Here \([\ ]_m\) denotes the total degree-\(m\) component, exactly as
in the definition of \(B_m\).  Let
\(\underline{\operatorname{dc}}(f)\) be the least order when closure
is taken in all coefficients, and let \(\operatorname{dc}(f)\) be the
least order of an exact affine-linear determinant representation.
The coefficient projection gives
\begin{equation}\label{eq:determinantal-convention-map}
 \operatorname{dc}_{[m]}(f)
 \leq \underline{\operatorname{dc}}(f)
 \leq \operatorname{dc}(f).
\end{equation}
Indeed, an exact representation is already a point of its all-coefficient
closure.  The linear projection to degree \(m\) sends a closure
point \(f\) to \(f\).  These comparisons do not assume that the higher
components of a degree-component approximation vanish.

\begin{lemma}[A division-free determinant circuit]
\label{lem:determinant-clow-circuit}
For every \(N\geq1\) and every commutative ring, the determinant of an \(N\times N\) matrix
of inputs is computed using at most \(8N^4+1\) binary additions,
subtractions and multiplications.  With affine-linear entries in \(v\)
variables, the number is at most
\begin{equation}\label{eq:determinant-circuit-size}
 8N^4+2N^2v+1.
\end{equation}
The circuit uses only the integer constants \(0,1,-1\) besides the
coefficients of the affine entries.
\end{lemma}
\paragraph{Proof outline.}
The clow identity converts the determinant into a signed sum of walks.
Its layered realization lets us process each matrix edge once per state.
We keep the final parity change explicit, because it determines the
terminal signs and prevents double counting in the operation bound.

\begin{proof}
Give the complete directed graph on \(\{1,\ldots,N\}\), including
loops, edge weights \(a_{uv}\).  A clow is a nonempty closed walk
starting at its least vertex, called the head, and visiting that
vertex only at the start and the closing return.
A clow sequence has strictly increasing heads and a total of \(N\)
edges, counted with multiplicity.  A sequence with \(k\) clows has
sign \((-1)^{N+k}\) and weight the product of its edge weights.
Mahajan and Vinay's clow identity
\cite[Theorem~1 and its proof in \S2, pp.~5--8]{MahajanVinay1997Read} is
\begin{equation}\label{eq:determinant-clow-identity}
 \det A=\sum_{\mathcal C}
          (-1)^{N+|\mathcal C|}\prod_{e\in\mathcal C}a_e.
\end{equation}

The sign-reversing involution of Mahajan and Vinay splices a
later simple cycle into a clow or detaches it at the first
repetition. It preserves the edge multiset, so this is an identity
over \(\mathbb Z\) and remains valid after every base change.
A disjoint cycle cover with \(k\) cycles has the surviving
permutation sign \((-1)^{N-k}=(-1)^{N+k}\).

The sum has a small directed acyclic realization.  Its states are
\[
 (\ell,h,u,\epsilon),\qquad
 0\leq\ell<N,\quad 1\leq h\leq u\leq N,
 \quad\epsilon\in\{0,1\},
\]
and it has a source and two terminals \(t_+,t_-\).
Here \(\ell\) counts edges already used, \(h\) is the current
head, \(u\) the current endpoint, and \(\epsilon\) is the parity
of \(N\) plus the number of already closed clows.  The source
has a weight-one edge to each \((0,h,h,N\bmod2)\).
For \(\ell<N-1\), put in the edges
\[
\begin{aligned}
 (\ell,h,u,\epsilon)&\longrightarrow
       (\ell+1,h,v,\epsilon),
       &&v>h,\quad\text{weight }a_{uv},\\
 (\ell,h,u,\epsilon)&\longrightarrow
       (\ell+1,h',h',1-\epsilon),
       &&h'>h,\quad\text{weight }a_{uh}.
\end{aligned}
\]
The first continues the current clow.  The second closes it and starts
the next one.  A state \((N-1,h,u,1)\) has an edge of weight
\(a_{uh}\) to \(t_+\), and a state \((N-1,h,u,0)\) has that
edge to \(t_-\).  The last edge closes the last clow and toggles
the parity once.  Thus positive clow sequences go to \(t_+\) and
negative ones to \(t_-\).  In the accumulation of \cite[Table~1, p.~12]{MahajanVinay1997Read}
we take the two fixed-parity updates once each, so that each path
prefix is closed exactly once.

Reading successive heads and endpoints gives an inverse from paths to
clow sequences.  Every head change is a closure, every continuation
stays strictly above its head, and exactly \(N\) matrix edges are
traversed.  Hence this is a weight-preserving bijection.
The determinant is the weighted path
sum at \(t_+\) minus that at \(t_-\).

There are at most \(2N^3+3\) vertices.  With the displayed restricted
state set the number of edges is
\[
 4(N-1)\sum_{a=1}^N a(a-1)+N(N+1)+N\leq4N^4.
\]
The inequality holds directly for \(N=1\).  For \(N\geq2\), use
\(\sum_a a(a-1)=N(N+1)(N-1)/3\).
Processing the edges in layer order uses at most one multiplication
and one addition per edge, followed by one subtraction at the
terminals.  This proves the first bound.  Each affine entry in \(v\)
variables uses at most \(v\) multiplications by coefficients and
\(v\) additions, giving \eqref{eq:determinant-circuit-size}.
\end{proof}

\begin{proposition}[The degree-component determinant map]
\label{prop:determinant-degree-closure}
For every homogeneous degree-\(m\) polynomial \(f\) in \(v\)
variables and every finite \(N=\operatorname{dc}_{[m]}(f)\),
\begin{equation}\label{eq:determinant-degree-closure}
 B_m(f)\leq 8N^4+2N^2v+1.
\end{equation}
For a nonzero such polynomial, \(N\geq m\).  If also
\(v=m^2\), the right side is at most \(64(N+1)^4\).
\end{proposition}
\begin{proof}
The coefficients of the affine entries form a finite affine parameter
space.  The map sending these coefficients to \(\det A(x)\), and
then to \([\det A(x)]_m\), is polynomial.  Lemma~\ref{lem:determinant-clow-circuit}
places every point of the latter image among degree-\(m\) components
of circuits of the size in \eqref{eq:determinant-degree-closure}.
Taking Zariski closures preserves this inclusion, which is exactly
the asserted bound for \(B_m\).  If \(N<m\), every degree-\(m\)
component is zero and its closure is still \(\{0\}\).  Thus
\(f\ne0\) implies \(N\ge m\), giving the final estimate.
\end{proof}

\begin{lemma}[The determinant orbit coefficient map]
\label{lem:determinant-orbit-map}
Let \(N\geq1\) and let \(V^*\) have dimension \(r\geq N^2\).
Choose coordinates \(z_1,\ldots,z_r\), and regard \(\det_N\)
as the determinant on the first \(N^2\) coordinates.
In \(\operatorname{Sym}^N(V^*)\),
\begin{equation}\label{eq:determinant-orbit-map}
 \overline{\operatorname{GL}(V)\cdot\det_N}
 =\overline{\{\det L(z):
             L\in\operatorname{Mat}_N(V^*)\}}.
\end{equation}
The same closed set is obtained by taking the closure of the affine
cone over the orbit.
\end{lemma}
\paragraph{Proof outline.}
Independent linear forms extend to a change of coordinates, and their
coefficient matrices form a dense open set.  Pulling back equations
through the determinant map then compares the two closures without
requiring the polynomial image itself to be closed.

\begin{proof}
Define the polynomial coefficient map
\[
 \Phi:\operatorname{Mat}_{N^2\times r}(K)
       \longrightarrow\operatorname{Sym}^N(V^*),
 \qquad A\longmapsto\det( Az\text{ arranged as an }N\times N
       \text{ matrix}).
\]
The full row-rank matrices form a nonempty dense open set \(U\).
Each matrix in \(U\) can be completed by further rows to an
invertible \(r\times r\) matrix.  Conversely the first \(N^2\)
rows of an invertible matrix have full row rank.  Thus
\(\Phi(U)=\operatorname{GL}(V)\cdot\det_N\).  Choosing the
inverse convention for the group action gives the same set.

A polynomial in output coefficients vanishing on \(\Phi(U)\)
pulls back to a polynomial vanishing on the dense set \(U\), so
it vanishes on the whole parameter space.  This proves that
\(\overline{\Phi(U)}=\overline{\Phi(\operatorname{Mat}_{N^2\times r}(K))}\),
which is \eqref{eq:determinant-orbit-map}.  Finally multiplication of
the coordinates in one determinant row by \(\lambda\in K^\times\)
multiplies \(\det_N\) by \(\lambda\) and is an invertible change
of variables.  The orbit is therefore closed under nonzero scalar
multiplication.  Its closure also contains zero.  Adjoining the affine
cone before taking closure leaves the result unchanged.
\end{proof}

\begin{lemma}[Removing a power of an existing variable]
\label{lem:padding-shift-circuit}
For integers \(N\geq m\geq0\), put \(k=N-m\).  On polynomials
of degree at most \(N\) in variables \((z,x)\), define the linear map
\begin{equation}\label{eq:padding-shift-map}
 U_k^{(z)}G=\sum_{j=k}^{N} z^{j-k}[z^j]G.
\end{equation}
It satisfies \(U_k^{(z)}(z^k f)=f\) for every polynomial \(f\)
of degree at most \(m\), including polynomials depending on \(z\).
An \(S\)-operation circuit for \(G\) gives a circuit of at most
\begin{equation}\label{eq:padding-shift-size}
 (N+1)^2S+2N
\end{equation}
operations for \(U_k^{(z)}G\).  For homogeneous \(G\) of degree
\(N\), the output is homogeneous of degree \(m\).
\end{lemma}
\paragraph{Proof outline.}
We remove the prescribed power by a linear shift of coefficients.
This map remains defined on approximating polynomials that are not
divisible by that power.  Truncation in one variable and Horner evaluation
implement it without division in every characteristic.

\begin{proof}
At every gate retain the coefficients in \(z\) of orders
\(0,\ldots,N\).  The initial list for \(z\) is its coefficient
list truncated to these orders.  It has entry \(1\) at order one
when \(N\geq1\), and is zero when \(N=0\).  Other variables and
constants lie at order zero.  Addition and subtraction act componentwise.  At a product
gate the component of order \(j\) is the convolution
\(\sum_{i=0}^j a_i b_{j-i}\).  It costs \(2j+1\) operations,
so all retained orders cost at most \((N+1)^2\) per original gate.
Higher orders do not contribute to retained ones, even when
intermediate gates have degree larger than \(N\).  This is the
single-variable grading version of
Proposition~\ref{prop:homogeneous-components}.

At the output, Horner evaluation of
\(G_k+zG_{k+1}+\cdots+z^{N-k}G_N\), where \(G_j=[z^j]G\),
uses at most \(2(N-k)\leq2N\) further operations.  This proves
\eqref{eq:padding-shift-size}.  The identity on \(z^k f\) follows
by shifting its coefficient indices.  When \(G\) is homogeneous
of degree \(N\), each \(G_j\) is homogeneous of degree \(N-j\)
in the remaining variables, so every retained summand has degree
\(N-k=m\).
\end{proof}

\begin{proposition}[Removing padding inside a determinant]\label{prop:order-padding}
Let \(f\) be homogeneous of degree \(m\ge1\). Suppose
\(Hf\) belongs to the order-\(N\) determinant orbit closure,
where \(H\) is homogeneous of degree \(h=N-m\).
If some vector \(a\) satisfies \(H(a)\ne0\) and
\(\deg_T f(x+Ta)\le1\), then
\[
  \operatorname{dc}_{[m]}(f)\le
  \begin{cases}
     N &\text{if }(h+1)\cdot 1_K\ne0,\\
     N+1 &\text{in every characteristic}.
  \end{cases}
\]
The bound \(N\) also holds when \(f\) is constant along \(a\).
In particular, for a multiaffine form and any power of a nonzero
linear form as padding, some coordinate direction works.
\end{proposition}
\begin{proof}
For \(h=0\) apply Lemma~\ref{lem:determinant-orbit-map} directly.
Otherwise \(a\ne0\). In coordinates \((z,x)\)
with first direction \(a\), divide by \(H(a)\), absorbing the
scalar in one row. Write the normalized product as
\[
 P=(z^h+z^{h-1}L(x)+\cdots)(f_0(x)+zf_1(x)).
\]
Here \(L\) is linear, and \(f_0,f_1\) have respective degrees
\(m,m-1\). For any linear form \(W\) in \(z,x\),
\[
 [P(1+W,x)]_{[m]}=f_0+\bigl(L+(h+1)W\bigr)f_1.
\]
If \(h+1\) is invertible, take \(W=(z-L)/(h+1)\).
If \(f_1=0\), take \(W=0\). In all characteristics use
\[
 \bigl[(1+z-L(x))P(1,x)\bigr]_{[m]}=f_0+zf_1.
\]
The last formula adds one diagonal entry in a separate block.
These fixed linear maps on coefficients take determinants of linear
forms to degree components of affine determinants of the stated
orders. Consequently they preserve the relevant closure inclusions.
Undo the coordinates and set any unused variables to zero.
\end{proof}

For \(H=\ell^h\) and an arbitrary homogeneous \(f\), choose the
coordinate \(z=\ell\) and let \(r=\deg_z f\). The same method
gives order at most \(N+r\). Indeed
\[
 \left[(1+z+\cdots+z^r)(Hf)(1,x)\right]_{[m]}=f(z,x).
\]
The multiplier splits into \(r\) linear factors over \(K\), so
it costs \(r\) diagonal entries, even if some roots coincide.
On an arbitrary degree-\(N\) form, taking \(r=m\) gives exactly
the coefficient shift in Lemma~\ref{lem:padding-shift-circuit}.

\begin{theorem}[Determinantal and determinant-orbit lower bounds]
\label{thm:determinantal-orbit-lower-bound}
Let \(Q_m=\operatorname{HC}_m\) over any field, or
\(Q_m=\operatorname{PER}_m\) outside characteristic two.
For all sufficiently large \(m\) in each characteristic,
\begin{equation}\label{eq:determinantal-lower-bound}
 \operatorname{dc}_{[m]}(Q_m)
 \ge \exp\!\left(c\,\frac{(\log m)^2}{(\log\log m)^2}\right)
\end{equation}
with an absolute constant \(c>0\). This holds also for the
all-coefficient border and exact determinantal complexities.
For
\begin{equation}\label{eq:determinant-orbit-order-range}
 m\le N\le\exp\!\left(c\,\frac{(\log m)^2}{(\log\log m)^2}\right),
\end{equation}
\(H Q_m\) lies outside the order-\(N\) determinant orbit closure
in every ambient space containing its variables and at least \(N^2\)
independent coordinates, whenever \(H\) has degree \(N-m\) and
satisfies Proposition~\ref{prop:order-padding}. This includes every
power \(H=\ell^{N-m}\) with \(\ell\ne0\) linear, even in the original
variables.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:determinant-degree-closure} an order \(n\)
in the component model gives \(B_m(Q_m)\le64(n+1)^4\).
Theorem~\ref{thm:complete-polynomial-border-bound} gives the lower
bound \(\exp(c_0(\log m)^2/(\log\log m)^2)\) for \(B_m(Q_m)\).
In the orbit case one can take \(n\le N+1\) by
Proposition~\ref{prop:order-padding}. Both comparisons therefore
work for any fixed \(0<c<c_0/4\) after increasing the threshold.
Use \eqref{eq:determinantal-convention-map} for the other two
models.
\end{proof}

\subsection{Lower bounds for multiples of a hard form}

How much can a multiplier simplify a polynomial?
Proposition~\ref{prop:order-padding} treats linear padding powers
inside a determinant. For arbitrary multipliers we give both
a component estimate and a bound in all coefficients. The latter
also applies to inhomogeneous factors. Work over \(K=\overline F\).
Write \(\ell(u)=\lceil\log_2(u+1)\rceil\).

In characteristic zero, B\"urgisser \cite[Theorem~1.3 and
Remark~1.4]{Burgisser2004} bounds the approximative cost of a
factor polynomially in its degree and the cost of a multiple.
For a proof by diagonals see
\cite[Theorem~6.2, pp.~28--30]{FurstenbergFactors}.
In characteristic \(p>0\) the power of \(p\) in the multiplicity
appears in Dutta, Saxena and Sinhababu's estimates for formulas
and branching programs \cite[2022, \S6.3, Theorems~27--28]{DSSRoots}
and in the additive depth bound of Bhattacharjee et al.\
over sufficiently large finite fields
\cite[Theorems~22 and~28]{SmallCharGCD}. We allow unrestricted
depth and arbitrary degree of the multiple.

\begin{theorem}[Recovering a factor power]\label{thm:multiple-transfer}
Let \(f\) be irreducible of degree \(m>0\), occurring with
multiplicity \(e>0\) in \(G\ne0\), possibly in extra variables.
Write \(e=Qv\), where \(Q\) is the largest power of the
characteristic dividing \(e\), or one in characteristic zero.
Put \(s=B_{\rm all}(G)\). With an absolute constant \(C\),
\begin{equation}\label{eq:multiple-transfer}
 \begin{aligned}
 B_{mQ}(f^Q)&\le C m Q\,\ell(Q)\ell(m)(s+1)
                                   &&\text{if \(f\) is homogeneous},\\
 B_{\rm all}(f^Q)&\le C (mQ)^2\ell(Q)(s+1)
                                   &&\text{in general}.
 \end{aligned}
\end{equation}
For \(G\) homogeneous of degree \(D\) one may replace \(s\)
by \(D(2B_D(G)+3)\).
\end{theorem}

Thus in characteristic zero a divisor \(\prod_i f_i^{a_i}\)
of \(G\), with distinct irreducibles of degrees \(m_i\)
and \(a_i>0\), has full border cost
\(O((s+1)\sum_i m_i^2)\). Indeed recover each \(f_i\) once.
Binary powering costs \(O(s+1)\) per factor since
\(a_i\le\deg G\le2^s\). Products preserve full approximation.
In positive characteristic the same argument gives
\(O((s+1)\sum_i(m_i Q_i)^2\ell(Q_i))\) if \(Q_i\mid a_i\),
where \(Q_i\) is taken from the multiplicity in \(G\).
This does not extract a general \(p\)-th root.

\paragraph{Proof outline.}
A generic line gives \(m\) simple branches of \(f\). Separate
the line parameter into \(Q\) residue classes to make the
multiplicity invertible while retaining the powered branches.
Displace each multiple-root step of \cite[2017, pp.~8--9]{DSSRoots}
to make its divisions legal. For full approximation we double
the precision at each step, using Fourier evaluation to reuse
all previous work on a branch.

\begin{proof}
Take \(P(x,y)=G(x+yb)\), \(D(x,y)=f(x+yb)\), with
\(f_{[m]}(b)\ne0\) and \(D_y\ne0\). Such \(b\) exists since
\(K\) is infinite and a nonconstant polynomial with all partials zero
in positive characteristic is a \(p\)-th power over \(K\).
The change of variables is an automorphism after adjoining \(y\).
The prime \(D\) survives over \(K(x)[y]\) by its positive
\(y\)-degree. It is separable and \(P=D^{Qv}U\) with
\(D\nmid U\). At generic \(x=a\) the roots of \(D\) are
distinct and nonzero and \(U\) is nonzero at all of them,
by the discriminant and resultant tests. Each root lifts
uniquely to a root \(\rho_i(X)\) of \(D(a+X,y)\) over
\(K[[X]]\). At each degree divide the negative residual
by the nonzero initial derivative. The root differences are units,
so successive monic division gives the full factorization.

Put \(z=y^Q\), \(\Psi(x,y^Q)=D(x,y)^Q\). Write
\[
 P=\sum_{j<Q} y^jP_j(x,z),\qquad U=\sum_{j<Q} y^jU_j(x,z),
 \qquad P_j=\Psi^v U_j\quad(0\le j<Q).
\]
The translated \(\Psi\) has simple roots
\(\sigma_i(X)=\rho_i(X)^Q\). At \((a,\sigma_i(0))\) the vector
of \(U_j\)'s is nonzero by evaluation at \(\rho_i(0)\).
Choose \(\gamma\in K^Q\) avoiding the \(m\) resulting hyperplanes.
Then \(B=\sum_j\gamma_jP_j\) has exact multiplicity \(v\)
on every one of these branches, and
\begin{equation}\label{eq:root-product}
 f(a+X)^Q=f_{[m]}(b)^Q\prod_{i=1}^m(-\sigma_i(X)).
\end{equation}

Fix one \(\sigma=\sigma_i\). Locally \(B(a+X,z)=\Delta^v V\)
with \(\Delta=z-\sigma\) and \(V\) a unit. Introduce a scalar \(t\).
Starting at \(z_0=\sigma(0)+t\), substitute \(z=z_j\) in
\begin{equation}\label{eq:displaced-error}
 z_{\rm new}=z-v B/B_z+t,\qquad
 z_{\rm new}-\sigma=t+\Delta^2 V_z/(vV+\Delta V_z).
\end{equation}
The second denominator is a unit. Thus each iterate is regular
in \(X,t\), and \(z_j(0,t)=\sigma(0)+t+O(t^2)\). The actual
denominator \(B_z(a,z_j(0,t))\) has order \(v-1\) in \(t\),
so is nonzero at generic \(t\). At \(t=0\) the initial error
has order at least \(Q\) in \(X\) by the \(Q\)-th power map, and each step
at least doubles the order. Consequently \(\ell(m)\) steps
suffice through degree \(mQ\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\node[draw=ink,rounded corners] (a) at (0,0) {\(D^{Qv}U\)};
\node[draw=teal,rounded corners] (b) at (4.1,0) {\(\Psi^v\sum_j\gamma_jU_j\)};
\node[draw=ink,rounded corners] (c) at (9.5,0) {\(\displaystyle t+\frac{\Delta^2 V_z}{vV+\Delta V_z}\)};
\draw[->,ink] (a)--node[above]{\(z=y^Q\)}(b);
\draw[->,ink] (b)--node[above]{error in \(z\)}(c);
\node[teal] at (0,-.76) {\(\rho_i,\ Qv\)};
\node[teal] at (4.1,-.76) {\(\rho_i^Q,\ v\)};
\node[teal] at (9.5,-.76) {\(Q\longrightarrow2Q\longrightarrow4Q\quad(t=0)\)};
\end{tikzpicture}

\small The first two entries below the boxes give a root and its
multiplicity. The last gives lower bounds on the error orders
in \eqref{eq:displaced-error}. At \(X=0\) the added \(t\)
keeps the original quotient defined for generic \(t\).
\end{center}

\emph{One evaluation.}
We can restrict to the at most \(s+1\) active variables of \(G\).
An actual connected circuit uses at most this many, the union
of the corresponding coefficient subspaces is closed, and
degrees in each variable add under products. Set any other
variables to zero also in approximating circuits.
At fixed generic \(t\), simulate the input in the algebra
with basis \(1,y,\ldots,y^{Q-1}\) and relation \(y^Q=z\).
Feed in \(a_i+X_i+yb_i\), with \(y=z\) if \(Q=1\).
An ordinary convolution followed by \(y^{Q+j}\mapsto zy^j\)
multiplies two arrays. Carry the \(z\)-derivative alongside by
the product rule, differentiating the reduction factor \(z\)
too, before substituting the current iterate. This evaluates
\(B,B_z\) at cost \(O(Q\ell(Q)(s+1))\).
Indeed use Fourier evaluation of length the first power of two
at least \(2Q\), or of three in characteristic two. Over \(K\)
these roots of unity exist and the length is invertible.
Splitting by residue modulo the radix gives constant work
per entry per level in either direction
\cite[pp.~297--300]{CooleyTukey}.

For any reciprocal \(1/C_0(X)\) with \(C_0(0)\ne0\), start at
\(1/C_0(0)\) and repeat \(w\gets w(2-C_0 w)\) for
\(\ell(mQ)\le s+1\) steps. The residual \(1-C_0w\) squares in
every characteristic. For the component bound use no truncation
gates. The degree \(mQ\) of the product in \eqref{eq:root-product}
gives \(f(X)^Q\) for homogeneous \(f\). This proves the first
cost estimate subject to taking the limits below.

\emph{Full coefficient cost.}
After step \(j\ge1\) retain the homogeneous components through
\(h_j=\min(mQ,2^jQ-1)\) separately. At the true input the
truncated iterates remain regular in \(t\) by
\eqref{eq:displaced-error}, which holds for any substituted
iterate. At \(t=0\) the error has order at least \(h_j+1\)
by induction. Only the order at zero displacement has to double.

Here is the cost of one such step for \(h=h_j\).
Use \(L\) the first allowed radix power greater than \(h\),
with primitive root \(\omega\). Initially the iterate is constant. The previous components have a joint approximation
by \emph{one} circuit. Work first with their true values. Evaluate their sum at
\(X\mapsto\lambda\omega^i X\) for \(0\le i<L\) by a single
length-\(L\) transform of the components scaled by \(\lambda^d\)
in degree \(d\), padding by zeros. At all these points evaluate
the next step, using the reciprocal polynomial above. If its
unscaled output is \(A(X)\), the inverse transform, divided in
position \(d\) by \(\lambda^d\), gives
\[
 \sum_{j'\ge0}\lambda^{j'L} A_{[d+j'L]}(X)
      \ \longrightarrow\ A_{[d]}(X)\qquad(0\le d\le h)
\]
at \(\lambda=0\). This is simultaneous coalescence as in
Lemma~\ref{lem:collapse-samples}. The two transforms cost
\(O(L\log L)=O(L(s+1))\). Thus the additional cost in joint
border size is \(O((h+1)Q\ell(Q)(s+1))\). In particular the
previous circuit is used just once. The \(L\) input scalings
cost \(O(L(s+1))\) as well.
Since \(\sum_j(h_j+1)=O(mQ)\) over the indicated steps,
all \(m\) branches have the second cost in \eqref{eq:multiple-transfer}.
Form the product of the branch sums in \eqref{eq:root-product} and
retain degrees through \(mQ\) once more by the same evaluation
rule. For this last transform there are \(m\) lists of components,
costing \(O(m^2Q(s+1))\) in all. Undo the translation.

\emph{Order of limits.}
Joint border size means the closure of tuples computed by one
circuit with the stated total size. At fixed generic \(t\) keep
all data of \(G\) fixed, including the scalar seeds for
reciprocals. On nearby input circuits the reciprocal polynomials
need not compute inverses. All operations at fixed nonzero
\(\lambda\) are polynomial on the input coefficients and the
tuple of previous components. Hence the same budget in closure
applies at \(G\) and at that tuple, by taking the two approximations
together. Now let \(\lambda=0\) at this step, using closedness.
This proves the induction over steps. For the component estimate
only the input limit and the final degree projection are needed
at fixed \(t\). Finally specialize \(t=0\) at \(G\) itself
using regularity through degree \(mQ\). All coefficient spaces
can be taken of finite degree for each fixed budget. The
component-input assertion follows from
Proposition~\ref{prop:approximation-maps}.
\end{proof}

\begin{corollary}[Multiples and the determinant orbit]\label{cor:orbit-multiples}
Let \(Q_m\) be as in Theorem~\ref{thm:determinantal-orbit-lower-bound}.
Put \(u=\log_2 m\), \(v=\log_2 u\). For any nonzero polynomial \(G\)
in which \(Q_m\) has positive multiplicity invertible in \(K\),
\[
 \log_2 B_{\rm all}(G)\ge
 \begin{cases}
  c_1 u^2/v^2 & (m\ge m_\chi),\\
  c_2 u^{3/2}/v^{1/4} & (m\ge m_0).
 \end{cases}
\]
Both constants are absolute. The same two bounds, with adjusted
constants, hold for \(\log_2 N\) if \(G\) belongs to the order-\(N\)
determinant orbit closure in any ambient dimension.
In characteristic zero this excludes every nonzero multiple in
the corresponding ranges of orders.
\end{corollary}
\begin{proof}
For \(m\ge3\), \(Q_m\) is irreducible. A factorization must split
the row degrees and the column degrees, all one, between the
factors. Indeed the smallest and largest degrees in each block
add under products. Each active entry forces its row and column
into the same factor. The incidence graph is complete bipartite for
the permanent and complete bipartite minus a matching for the cycle
polynomial, since any off-diagonal arc extends to a cycle. Both are
connected. Thus one factor is constant. Theorem~\ref{thm:multiple-transfer}
now costs \(O(\log m)\) in logarithms, absorbed by either bound
in Section~\ref{sec:new-findings}.

For the orbit assertion, specialize all extra variables to generic
constants, preserving the multiplicity. Indeed after dividing off
\(Q_m^e\) some coefficient in a vector space basis of
\(K[X]/(Q_m)\) is a nonzero polynomial in the extra variables.
Keep it nonzero. The specialized multiple is in the full closure of
affine determinants on \(m^2\) variables by
Lemma~\ref{lem:determinant-orbit-map}. It has degree at least \(m\),
so \(N\ge m\). Lemma~\ref{lem:determinant-clow-circuit} bounds
its full border cost by \(8N^4+2N^2m^2+1\), which proves the claim.
\end{proof}

\section{Relations between the circuit bounds}
\label{sec:remaining}

For fixed characteristic the three exponents increase in
the order
\[
 u^{4/3}\ll u^{3/2}/v^{1/4}\ll u^2/v^2,\qquad
 u=\log_2 N,\quad v=\log_2 u .
\]
The successive ratios \(u^{1/6}/v^{1/4}\) and
\(u^{1/2}/v^{7/4}\) both tend to infinity. The strength of a
bound that holds for all fields at once also depends on the
order of quantifiers. The mean-width argument permits one to
choose \(N\ge N_0\) before choosing the characteristic.
Theorem~\ref{thm:complete-polynomial-border-bound} permits its
threshold to depend on the characteristic.

The circuit conventions are related by actual maps. A circuit over
\(F((\epsilon))\) whose output is coefficientwise regular at zero
extends coefficientwise to one over
\(\overline F((\epsilon))\). Its degree-\(N\) residue belongs to the
coefficient closure defining \(B_N\), by
Proposition~\ref{prop:approximation-maps}. Deleting input entries from
a straight-line list cannot increase its operation count, by
Proposition~\ref{prop:gate-maps}. Thus the complete-polynomial border
bound also bounds those approximating lists. Conversely,
Proposition~\ref{prop:approximation-maps} gives full approximation
over the algebraic closure at linear cost in the degree. A projection
from degree \(D\) to \(e\) instead needs just \(D-e+1\) evaluations
by Proposition~\ref{prop:drop-cost}.

Each computational proof uses explicit maps between its intermediate
objects. Sections
\ref{sec:universal-polynomial-accelerators} and
\ref{sec:field-contracting-conclusions} send a purported small arithmetic
circuit to a weighted evaluator using the same fixed coefficient data.
Sections~\ref{sec:parse-prime-descent} and
\ref{sec:boundary-counting-contradiction} send its full coefficient
boundary to an algebraic curve, then to finite matrices, and finally to
a concrete counting program. The finite-field batch statement of
Section~\ref{sec:exact-batch-cost} is proved by exact substitution of
whole network tensors into that program's computation graph.

\clearpage
\def\chaptermarktext{II\qquad Paths, trees and binary grids}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v2.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v2.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{II\quad Paths, trees and binary grids}
\refstepcounter{bookpart}\label{chapter-2}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter II\par\smallskip
\noindent\LARGE\bfseries\color{ink}Paths, trees and binary grids\par}
\medskip
{\small\noindent Square-grid state sums with just two states per edge have
superpolynomial degree-component border circuit size over every field.
A projection of the grid of side \(O(N^3)\) onto the directed
Hamiltonian-cycle polynomial of order \(N\) has multiplicity one,
even when the characteristic divides \(N\). For side \(n\), the
logarithm of the circuit size is at least of order
\((\log n)^{3/2}/(\log\log n)^{1/4}\) uniformly over all fields.
At fixed characteristic the lower bound rises to order
\((\log n)^2/(\log\log n)^2\).
For a growing alphabet, one finite inequality bounds the cut
decompositions for grids, binary trees and complete graphs.
The distinction between prescribed and balanced cuts explains
the different width conditions in OpenAI's classification.\par}
\medskip

Valiant's classes ask whether successive forms of reuse and Boolean
summation can be simulated with polynomial overhead
\cite[pp.~250--253]{Valiant1979Primary}.
OpenAI's \emph{Paths, trees and grids separate Valiant's hierarchy}
\cite{OpenAIHierarchy2026} answers all three questions by assigning
prices to tensors. The common geometric input, proved in Chapter~I, combines Strassen's tensor spectrum
\cite[Corollary~2.6, pp.~114--115]{Strassen1988Original} with
Fritz's strict comparison theorem
\cite[Corollary~2.18, pp.~9--10]{Fritz2020v6}.
Section~\ref{sec:hierarchy-cuts-grid} gives a finite
inequality for all the cuts at once. The arithmetic question is how much a small computation
would save in the price of a fixed coefficient tensor.

There are two reasons to study grids. A grid of \emph{fixed side}
tests a graph family with a growing edge alphabet. A grid with a
\emph{fixed binary alphabet} can already encode all the choices in a
Hamiltonian cycle. The first property detects unbounded treewidth.
The second transfers quantitative circuit lower bounds to a family
with just \(O(n^2)\) variables for a grid of side \(n\).

\section{The hierarchy and its three witnesses}
\label{sec:hierarchy-findings}

For a finite loopless multigraph \(G=(V,E)\), give each edge one of
\(q\) states. At a vertex \(v\), put an independent variable
\(X_{v,\alpha}\) for every tuple \(\alpha\in[q]^{E(v)}\), where
\(E(v)\) lists its incident edges separately, including parallel edges.
The state sum is
\begin{equation}
\label{eq:hierarchy-state-sum}
 Z_{G,q}(X)=\sum_{a\in[q]^E}\prod_{v\in V}X_{v,a|_{E(v)}}.
\end{equation}
It is homogeneous of degree \(|V|\), with one variable from each vertex
table in every monomial. The number of variables is
\(\sum_{v\in V}q^{\deg(v)}\), including one variable for each isolated
vertex. A path gives a row times a sequence of matrices times a column;
a tree permits reuse of subtree computations; a grid forces many edges
across every balanced vertex cut.

\begin{theorem}[The three quantitative separations]
\label{thm:hierarchy-main}
For every field \(F\),
\[
 \VF(F)\subsetneq\VBP(F)\subsetneq\VP(F)\subsetneq\VNP(F).
\]
The classes use polynomially bounded arity and output degree and
polynomial-size formulas, acyclic algebraic branching programs, circuits,
and Boolean sums of circuit families, respectively.
With \(n\) states per edge, the following state sums give the strict
inclusions. There are absolute positive constants in the lower bounds,
valid for all sufficiently large \(n\), independently of \(F\).
\begin{center}
\begin{tabular}{@{}p{.37\linewidth}p{.12\linewidth}p{.41\linewidth}@{}}
\toprule
Graph & Upper class & Degree-component border lower bound\\
\midrule
Square grid of side \(n\) & \(\VNP(F)\) & Circuit size
\(n^{\Omega((\log n)^{1/12})}\)\\[2pt]
Complete binary tree with \(\lfloor\log_2(2n)\rfloor\) levels
& \(\VP(F)\) & ABP size
\(n^{\Omega(\sqrt{\log\log n})}\)\\[2pt]
Path on \(n\) vertices & \(\VBP(F)\) & Formula size
\(n^{\Omega(\log\log n)}\)\\
\bottomrule
\end{tabular}
\end{center}
The determinant of an \(n\)-by-\(n\) matrix of independent variables
also has degree-component border formula size
\(n^{\Omega(\log\log n)}\).
The border convention takes the target-degree component before closure
over \(\overline F\), as defined in
Section~\ref{sec:hierarchy-models}.
\end{theorem}

These are OpenAI's bounds \cite[Theorem~1.1]{OpenAIHierarchy2026}.
The proof concludes in Section~\ref{sec:hierarchy-main-proof}.
For the grid there is a stronger estimate, uniform in every alphabet
\(q\ge2\), including \(q=2\). If its side is \(n\), the logarithm
of its border circuit size is
\[
 \begin{aligned}
 &\Omega\left(\frac{(\log n)^{3/2}}{(\log\log n)^{1/4}}\right)
 &&\text{uniformly over all fields,}\\[3pt]
 &\Omega\left(\frac{(\log n)^2}{(\log\log n)^2}\right)
 &&\text{at fixed characteristic.}
 \end{aligned}
\]
The projection proving
\eqref{eq:hierarchy-binary-grid-uniform} and
\eqref{eq:hierarchy-binary-grid-fixed} sends grid entries to
variables, zero or one and uses no division.
For \(q=2\) it gives a witness for \(\VP(F)\subsetneq\VNP(F)\)
whose vertex tables each have at most sixteen entries.

\paragraph{What a computation supplies.}
In the tensor of coefficients with one variable per vertex, each
edge enforces equality of two labels. A circuit of size \(s\)
supplies this tensor by summands of rank at most \(s\) on different
balanced cuts. In an ABP we can prescribe the size of one side.
In a formula we can charge a whole tree of nested cuts.
These are the three decompositions in
\cite[Lemmas~4.2, 5.2 and 6.2]{OpenAIHierarchy2026}.
For the first two we give the dependence of the cost on the number
of edges, the geometry of the chosen directions and the number of cuts.
This extends the ranges for the grid and the binary tree and gives
the finite estimate for the complete graph in Chapter~VII.
For the third we use the short-tree theorem directly.

\paragraph{Related lower bounds.}
Christandl, Lysikov, Steffan, Werner, and Witteveen already express the
same complex graph-state contraction polynomial and prove
\(\VNP\)-completeness of square-grid contractions with two states per
edge \cite[equation~(9), p.~19; Theorem~26, pp.~64--66]{ChristandlEtAl2024Read}.
Their construction uses weighted matchings.
Brand et al. \cite[Lemma~25, p.~20]{BrandGrid2026} project the
permanent of order \(n-2\) from a binary grid of side \(n\).
As Le Blanc observes \cite[\S1.2, p.~2]{LeBlancGrids}, this already
gives the fixed-characteristic estimate above outside characteristic
two. The directed-tour projection in
Section~\ref{sec:hierarchy-binary-grid} covers characteristic two
as well. It uses a larger grid.

For large alphabets, Le Blanc
\cite[Theorem~4.1, p.~7 and Corollary~5.2, p.~14]{LeBlancGrids}
obtains a bound \(q^{\Omega(n)}\) if the characteristic admits no
ports and \(q\ge q_0(n)\). The sufficient threshold in that proof
exceeds \(n\). For complex circuits with a bound on cancellation
there is also a binary exponential estimate
\cite[Theorem~6.2, p.~16]{LeBlancGrids}. Neither hypothesis enters
the two bounds above. Hrube\v{s}--Yehudayoff's tree-polynomial separation is for
monotone real computations
\cite[Theorem~1 and Proposition~13, pp.~89:2 and 89:10--89:11]{HrubesYehudayoff}.
Limaye--Srinivasan--Tavenas obtain all-depth lower bounds for
set-multilinear iterated-matrix-multiplication formulas
\cite[Theorem~1 and Corollary~2, pp.~3--4]{LimayeSrinivasanTavenas2021NonFPT};
the formulas here may have arbitrary, nonmultilinear intermediate
computations. Kalorkoti's classical determinant formula bound is cubic
over every field, even with division
\cite[published abstract]{Kalorkoti1985}
\cite[pp.~10--11]{Burgisser2024}.
Komarath--Pandey--Rahul's fixed-pattern homomorphism classification is
monotone and uses edge variables
\cite[Theorems~1--3, p.~83:5]{KomarathPandeyRahul2022Read}.
The independent vertex tables in \eqref{eq:hierarchy-state-sum} create
the separate maximum-degree obstruction needed below.

\paragraph{Two other ways to charge a product.}
For formulas linear in the separate vertex tables, a random
integer flow measures the cost of factoring a summand into
arbitrarily complicated pieces over different vertex partitions.
Theorem~\ref{thm:graph-flow-products} applies even when the
edge alphabet is fixed. For the colored embedding polynomial,
positivity lets one count the labels on a frontier directly.
Proposition~\ref{prop:hierarchy-kpr-tree-exponent} gives both
bounds for the ternary tree.

\section{Models, projections and coefficient tensors}
\label{sec:hierarchy-price-interface}

Fix a field \(F\) and put \(K=\overline F\). All closures are
Zariski closures over \(K\). We write \(\log\) for the base-two
logarithm and \(\ln\) for the natural logarithm.

\subsection{Exact models and degree-component borders}
\label{sec:hierarchy-models}

All polynomials are formal and commutative. A circuit has binary
addition, subtraction, and multiplication gates; its size is its
number of operation gates. A formula is a tree of gate occurrences
with the same operations and size convention. Each input may be an
arbitrary affine form, at no cost. An algebraic branching program
(ABP) is a finite directed acyclic graph with a source and sink and
affine labels on its edges. It computes the sum of the products of
the labels along source-to-sink paths; its size counts vertices and
edges. There is no restriction on intermediate circuit degrees.

For families of polynomially bounded arity, free affine inputs change
the usual arithmetic size conventions by at most a polynomial factor.
The classes \(\VF(F),\VBP(F),\VP(F)\) require polynomially bounded
arity, output degree, and size in the indicated model. Valiant's
Boolean-sum class consists of families
\[
 f_n(X)=\sum_{b\in\{0,1\}^{p(n)}}g_n(b,X),
 \qquad (g_n)\in\VP(F),
\]
where \(p(n)\) is polynomially bounded
\cite[pp.~250--253]{Valiant1979Primary}
\cite[Definitions~2.1, 2.9 and 2.25, pp.~4, 6 and 12]{Burgisser2024}.

For a homogeneous target \(f\) of degree \(D\), write
\(\bC(f),\bB(f),\bL(f)\) for its degree-component border circuit,
ABP, and formula sizes. For example, \(\bC(f)\le s\) means that its
degree-\(D\) coefficient vector belongs to the Zariski closure, over
\(K\), of the degree-\(D\) components of outputs of circuits of size
at most \(s\). The definition does not bound the other degrees of
these outputs. The analogous depth convention closes the degree-\(D\)
components of all binary circuits of depth at most \(h\).
An exact computation over \(F\) is among these computations over
\(K\), so each border lower bound implies the corresponding exact
lower bound without a field-descent assertion.

\begin{lemma}[Cost of a substitution at a prescribed output degree]
\label{lem:hierarchy-projection}
Let \(f\) be homogeneous of degree \(D\) and let \(g=[f(P)]_e\)
for a tuple \(P\) of polynomials of degrees at most \(b\ge1\).
Assume \(0\le e\le bD\). Put
\[
 j=\lceil e/b\rceil,\qquad q=D-j+1 .
\]
In each of the three models a degree-component approximation to
\(f\) gives one to \(g\) with \(q\) copies of the substituted
computation and \(O(q)\) additional operations or edges. More
precisely, if every substituted affine input can be realized at
cost at most \(C\) in the model, with two terminals for an ABP
edge, source size \(s\) gives target size \(O(q(s+1)(C+1))\).
For an affine substitution one can take \(q=D-e+1\) and the
size is \(O((D-e+1)(s+1))\). If \(e=D\) in this last case
there is no size loss.
\end{lemma}

\begin{proof}
Compare the homogenization and interpolation bounds in
\cite[Lemma~2.1, p.~5]{OpenAIHierarchy2026}. We only need one
coefficient after substitution. For any actual output \(R\),
\[
 A(T)=\bigl[R(TP)\bigr]_e
   =\sum_{i\ge j} T^i \bigl[R_{[i]}(P)\bigr]_e .
\]
Indeed \(i\) substituted variables can supply at most \(bi\)
degrees. Apply Lemma~\ref{lem:collapse-samples} to \(T^{-j}A(T)\)
at order \(D-j\), choosing \(q\) distinct nonzero nodes. The
powers \((ta_i)^{-j}\) are scalars for nonzero \(t\), and the
common factor \(ta_i\) is absorbed into the linear part of
each affine input before substitution. The resulting linear
combination of copies has degree-\(e\) component specializing to
\([R_{[D]}(P)]_e\). Other components need not be regular.
The map \(R_{[D]}\mapsto[R_{[D]}(P)]_e\) is linear, so closedness
gives the result also for \(f\).

There are at most \(s+1\) reachable inputs in a circuit or formula.
In an ABP replace each edge by its own two-terminal graph. Form
the linear combination by disjoint copies with weighted entrance
edges and unit exit edges. For affine \(P\) every new input or
edge label is again affine. When \(e=D\), substitute just the
linear parts, since the lower terms cannot contribute. For
formulas and ABPs computing nonzero targets we also have
\(D\le s+1\) by leaf count or path length, recovering the
quadratic-in-size comparison.
\end{proof}

\subsection{Subgraph projections and coefficient slots}

For a subgraph \(H\subseteq G\) and integers \(1\le q'\le q\), there
is an exact substitution by variables, zero, and one from \(Z_{G,q}\)
to \(Z_{H,q'}\). Pin each unused edge to state one. On retained edges
allow only the first \(q'\) states. Set an inconsistent table entry to
zero; send a consistent entry at a retained vertex to its table
variable, and a consistent entry at a deleted vertex to one.
Every labeling of \(H\) has exactly one surviving extension, so the
substitution preserves weights over every field. It is followed by
Lemma~\ref{lem:hierarchy-projection} when the initial computation is
only a degree-component border computation. A different construction
for minors appears in Lemma~\ref{lem:hierarchy-graph-minor}.

Call the variable table at a vertex a \emph{slot}. For a polynomial
\(f\) in \(d\) slots, let \(A(f)\) be the tensor of coefficients of
monomials containing exactly one variable from each slot. This is a
linear function of its degree-\(d\) component. A slot at \(v\) has
dimension \(q^{\deg(v)}\); its index may be written as \(\deg(v)\)
separate indices of dimension \(q\). The isolated-vertex slot has
dimension one.

The tensor \(A(Z_{G,q})\) has value one exactly when endpoint labels
agree on every edge, and is zero otherwise. Thus it is the tensor
product of one equality wire per edge. In particular, across a slot
cut \(C\mid V\setminus C\), its matrix rank is exactly
\(q^{|\partial C|}\): crossing wires give identity matrices, while
internal wires give nonzero vectors on one side. This exact rank does
not by itself bound a sum whose summands use different cuts. The price
argument in the next section provides that common comparison.

\section{Different cuts at common terminals and the grid bound}
\label{sec:hierarchy-cuts-grid}

Orient the \(e\ge1\) edges arbitrarily and place the two indices
of each edge \(a\) at \(u_a\) and \(-u_a\), where \(u_a\) is a real
unit vector. Parallel edges have individual indices. Let \(P\) be
the set of terminal positions and write
\[
 W(P)=\sqrt{2\pi}\,\mathbb E\max_{p\in P}\langle g,p\rangle
       \le 2\sqrt{\pi\ln |P|},\qquad g\sim N(0,I).
\]
Indeed the exponential moment of the maximum at \(\lambda>0\)
is at most \(|P|\exp(\lambda^2/2)\). Take logarithms, divide by
\(\lambda\) and minimize. For \(C\subset V\), write \(v_C\) for the
sum of all terminal vectors incident to the vertices of \(C\),
counting each incidence once. Only crossing edges contribute.

\begin{lemma}[One comparison for different cuts]
\label{lem:hierarchy-one-cut}
Put \(w=\log_2q\), \(q\ge2\). Suppose \(A(Z_{G,q})\) lies in the
closure of sums of at most \(L\) tensors. Each summand admits a
slot cut \(C\mid V\setminus C\) of rank at most \(R\) with
\(\|v_C\|\ge B\), where \(L,R\ge1\). Then
\begin{equation}\label{eq:common-terminal-cut}
 \log_2 R\ \ge\ wB-\sqrt{we\,W(P)\log_2 L}.
\end{equation}
For separate orthogonal axes \(u_a\), one may take \(B=\sqrt b\)
if all these cuts cross at least \(b\) edges.
\end{lemma}

\begin{proof}
This is the optimization in Zhou
\cite[Theorem~6.22, (44), p.~119]{HuanyiZhouSpectral2026},
applied before bounding the number of terms. Compare the orthogonal
placement in \cite[Lemma~3.2, pp.~7--8]{OpenAIHierarchy2026}.
Split each slot into its incident indices by the fixed basis
identification. The target consists of equality wires of price
\(2ew\). Use the same price on all sites, including the auxiliary
sites below, by Chapter~I, Theorem~\ref{thm:hilbert-prices-reconstructed}.

We can assume \(B>0\). For a term with cut \(C\), put its two
rank factors at \(x=t v_C/\|v_C\|\) and \(-x\), with \(t>0\).
The wire contracting the rank index costs \(2t\log_2 R\) at most.
Send each remaining index to its terminal. For a unit vector \(p\),
\(\|p-x\|\le1-\langle p,x\rangle+\|x\|^2/2\) by concavity of the
square root. The incidence sums on the two sides are opposites.
Thus the total price of this term is at most
\[
 2ew-2t(wB-\log_2 R)+we t^2 .
\]
An isolated vertex has a one-dimensional index and costs zero.
On returning to the common terminal set \(P\), adding the terms
costs at most \(W(P)\log_2 L\) by Chapter~I,
\eqref{eq:spectral-sum}. This bound passes to the closure by
Lemma~\ref{lem:price-zariski-closure-reconstructed} there. Comparing
with \(2ew\), dividing by \(2t\) and minimizing gives
\eqref{eq:common-terminal-cut}, with \(t\downarrow0\) if \(L=1\).
For orthogonal axes, \(\|v_C\|^2=|\partial C|\).
\end{proof}

\begin{lemma}[The gate count for a balanced cut]
\label{lem:hierarchy-balanced-products}
For \(d=|V|\ge4\), the lemma applies with \(L=2^d\),
\(R=\bC(Z_{G,q})\) and \(B\) the minimum of \(\|v_C\|\)
over \(d/3\le |C|\le 2d/3\).
\end{lemma}
\begin{proof}
Take the coefficient with degree one in each slot. This is a
linear extraction on the degree-\(d\) space. By Chapter~I,
Lemma~\ref{lem:complete-network-balanced-gates}, each oriented
balanced cut contributes at most one product per operation gate.
Free affine inputs work in the same proof since every selected
set of size at least \(d/3\) has at least two slots and its
component at an affine input vanishes. The products give rank-one
matrices on that cut. Taking closure proves the assertion.
For the earlier decompositions see
\cite[Fact~1 and proof of Lemma~1, pp.~642--643]{VSBR1983Read},
\cite[Lemma~2, p.~89:4]{HrubesYehudayoff} and
\cite[Lemma~4.2, pp.~8--9]{OpenAIHierarchy2026}.
\end{proof}

\begin{theorem}[The short square grid]\label{thm:hierarchy-grid}
For the grid \(G_r\) of side \(r\ge2\) over any field,
\[
 \log_2\bC(Z_{G_r,q})\ \ge\ \tfrac12 w\sqrt{r/3}
 \quad\text{if}\quad w=\log_2 q\ge144 r^3\sqrt{\ln(2r)}.
\]
\end{theorem}
\begin{proof}
Use the cut in \cite[Theorem~4.1, pp.~8--10]{OpenAIHierarchy2026}.
If \(r/3\) or more rows are mixed, each gives a crossing edge.
Otherwise these rows have fewer than \(r^2/3\) vertices in total,
so there is a whole row on either side and each column gives
a crossing edge. Use \(B=\sqrt{r/3}\) and orthogonal axes.
With \(d=r^2\), \(e\le2r^2\), the width is at most
\(2\sqrt{\pi\ln(4r^2)}\le6\sqrt{\ln(2r)}\). Hence
\(wedW(P)\le12wr^4\sqrt{\ln(2r)}\le w^2r/12\).
The two lemmas give the bound.
\end{proof}

The range contains \(r^2\le w^{1/3}\) for all sufficiently large
\(w\). In particular the \(n\)-by-\(n\) grid with \(q=n\) projects
onto the subgrid of side \(r=\lfloor(\log n)^{1/6}\rfloor\).
Theorem~\ref{thm:hierarchy-grid} then gives the first line of the
table in Theorem~\ref{thm:hierarchy-main} since
Lemma~\ref{lem:hierarchy-projection} costs only \(O(\log n)\)
in the logarithm.

\subsection{The Boolean-sum presentation of the grid}

For membership in \(\VNP(F)\), give each edge a block of
\(\lceil\log_2 n\rceil\) Boolean variables encoding its state.
For each allowed value \(a\in[n]\), the product of the appropriate
bits and their complements is its indicator on Boolean inputs. At a
vertex, multiply each table variable by the indicators for its incident
edge values, and sum over the table entries. Multiply these expressions
over all vertices. On a legal labeling this product is its exact
monomial in \eqref{eq:hierarchy-state-sum}; on an unused encoding it
is zero, since an incident table has no matching entry.
There are \(n^2\) vertices and at most \(n^4\) entries per table.
The number of witness bits, circuit size, and degree are polynomial in
\(n\); the latter is \(O(n^2\log n)\) before the Boolean sum.
The arity of the output is at most \(n^6\). Summing over the bits
therefore gives a valid \(\VNP(F)\) presentation over every field.
Each allowed state has a unique encoding, including in characteristic
two.

The complex contraction polynomial in
\cite[equation~(9), p.~19]{ChristandlEtAl2024Read} is exactly this
state sum when the edge tensors are unnormalized equality tensors and
the local dual-tensor coordinates are our table variables. In their
Theorem~26, pp.~64--66, Christandl, Lysikov, Steffan, Werner, and
Witteveen establish hardness on the square lattice with just two
states by encoding weighted matchings. The following projection
encodes directed Hamiltonian cycles directly. It lets us transfer
both circuit bounds of Chapter~I in every characteristic.

\subsection{Binary grids encode directed Hamiltonian cycles}
\label{sec:hierarchy-binary-grid}

Write \(G_n\) for the \(n\)-by-\(n\) grid, and
\[
 \operatorname{HC}_N(X)=
 \sum_{\substack{\pi\in\mathfrak S_N\\\pi\text{ is a single cycle}}}
             \prod_{i=1}^{N}X_{i,\pi(i)} .
\]
There is an absolute integer \(C\ge1\) such that, for every
\(N\ge2,\ n\ge CN^3,\ q\ge2\), the polynomial
\(\operatorname{HC}_N\) is a projection of \(Z_{G_n,q}\) using
only variables, zero and one. Over every field this gives
\begin{equation}
\label{eq:hierarchy-binary-grid-uniform}
 \log_2\bigl(\bC(Z_{G_n,q})+1\bigr)
 \ \ge\ c_1\frac{(\log_2 n)^{3/2}}{(\log_2\log_2 n)^{1/4}}
 \qquad(n\ge n_0)
\end{equation}
and
\begin{equation}
\label{eq:hierarchy-binary-grid-fixed}
 \log_2\bigl(\bC(Z_{G_n,q})+1\bigr)
 \ \ge\ c_2\frac{(\log_2 n)^2}{(\log_2\log_2 n)^2}
 \qquad(n\ge n_1(\operatorname{char}F)).
\end{equation}
Here \(c_1,c_2>0\) and \(n_0\) are absolute, and the second
threshold depends only on the characteristic. Both bounds are
uniform in the alphabet \(q\ge2\).

\paragraph{Proof outline.}
A Boolean circuit checks a proposed order of the vertices of a tour.
Fixing the first vertex removes cyclic multiplicity. Each bit can be
carried along a grid path. At a crossing a single four-index table
passes two unrelated bits straight through. This is the reason a
planar grid can encode the nonplanar constraint graph. We then apply
the degree-component projection lemma, with the grid degree as the
initial cutoff.

\begin{proof}
First construct a graph of local constraints with binary edge states.
Each assignment to its edges contributes the product of the
corresponding table entries. An AND or OR gate has two input edges
and one output edge, with table entry one for a correct output and
zero otherwise. At a copying vertex of degree three,
all three bits must agree. Pinning a bit or leaving it free uses a
unary table, of values \(0,1\) in the appropriate order for a pin
and \(1,1\) for a free bit. Thus any one bit can feed \(a\ge1\)
uses through a binary copying tree with \(a-1\) internal vertices.
Once its input is specified, all copies are forced. These are tables
of field elements defined by Boolean relations on the index set.
Their meaning is independent of the characteristic.

Take free input bits \(p_{t,i}\) for \(1\le t,i\le N\), with
\(p_{1,1}\) pinned to one. Require each row and column of this matrix
to have exactly one 1. For a list of \(N\) bits require their OR
to be one and the AND of each distinct pair to be zero. A binary
tree of OR gates and one AND gate per pair suffice, so the \(2N\)
tests use \(O(N^3)\) gates and input occurrences. The valid matrices
encode orderings \(i_1,\ldots,i_N\) of the vertices with \(i_1=1\),
by \(p_{t,i_t}=1\).

Read \(t+1\) cyclically and form the \(N^3\) bits
\[
             b_{t,i,j}=p_{t,i}\wedge p_{t+1,j}.
\]
Attach to the output of this AND gate the unary table with value
one at zero and \(X_{ij}\) at one. With the copies just described,
the resulting loopless constraint graph has maximum degree three
and \(O(N^3)\) vertices and edges. For any input matrix all gate
outputs and copies are uniquely determined in the evaluation order.
Invalid matrices receive weight zero. Each valid matrix gives weight
\(\prod_t X_{i_t,i_{t+1}}\). A single-cycle permutation gives
exactly one such matrix by following the cycle starting at 1.
Thus the state sum is \(\operatorname{HC}_N\). In particular there
is no multiplicity \(N\) to divide out.

We describe the grid layout for any loopless constraint graph with
\(v\) vertices, \(e\) edges and maximum degree three. Reserve three
consecutive columns for each vertex, with disjoint triples. Place
the vertex in the first row at the middle column of its triple and
assign distinct columns of the triple to its incident edges. To
start a path in an outside column, move one step along the first
row to that column and then descend. For the middle column descend
immediately. Give each edge a distinct row among rows \(2,\ldots,e+1\).
In that row join its two assigned columns by a horizontal segment,
using the vertical segments down to that row as the two ends of the
path. A rectangle of width \(3v\) and height \(e+1\) suffices.
All incidences have distinct vertical columns and all horizontal
segments below row one have distinct rows. Thus no grid edge is
used twice, and any meeting away from the original vertices and
bends is a crossing interior to both paths.

Figure~\ref{fig:hierarchy-binary-routes} shows three paths with
different edge rows. On a straight piece or a bend test equality
of the two active bits.
At a crossing set the local weight to
\[
             \mathbf 1_{\mathrm{left}=\mathrm{right}}\,
             \mathbf 1_{\mathrm{up}=\mathrm{down}}.
\]

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1.9em}
\begin{picture}(13.4,4.2)(-.3,-.4)
 \multiput(0,3)(1,0){12}{\circle*{.06}}
 \multiput(0,2)(1,0){12}{\circle*{.06}}
 \multiput(0,1)(1,0){12}{\circle*{.06}}
 \multiput(0,0)(1,0){12}{\circle*{.06}}
 \multiput(1,3)(3,0){4}{\circle*{.22}}
 \put(1,3.44){\makebox(0,0){\(A\)}}
 \put(4,3.44){\makebox(0,0){\(B\)}}
 \put(7,3.44){\makebox(0,0){\(C\)}}
 \put(10,3.44){\makebox(0,0){\(D\)}}
 \put(1,3){\line(0,-1){1}}
 \put(1,2){\line(1,0){6}}
 \put(7,2){\line(0,1){1}}
 \put(4,3){\line(0,-1){2}}
 \put(4,1){\line(1,0){6}}
 \put(10,1){\line(0,1){2}}
 \put(7,3){\line(1,0){1}}
 \put(8,3){\line(0,-1){3}}
 \put(8,0){\line(1,0){1}}
 \put(9,0){\line(0,1){3}}
 \put(9,3){\line(1,0){1}}
 \put(4,2){\circle{.34}}
 \put(8,1){\circle{.34}}
 \put(9,1){\circle{.34}}
 \put(12.1,2){\makebox(0,0){\(AC\)}}
 \put(12.1,1){\makebox(0,0){\(BD\)}}
 \put(12.1,0){\makebox(0,0){\(CD\)}}
\end{picture}
\caption{Routing three binary constraints in the proof of
\eqref{eq:hierarchy-binary-grid-uniform}. Solid dots on the top
row are the original vertices. Each edge has its own horizontal
row and a different column for each end. At each circled site
the horizontal and vertical bits pass independently. In particular
the two crossings of \(BD\) with \(CD\) impose no relation between
their bits. Undrawn grid edges are pinned.}
\label{fig:hierarchy-binary-routes}
\end{figure}
At each original vertex read the constraint table on its assigned
ports. Pin every unused grid edge to a single state, and assign
weight one at every unused site on the pinned input. Set every
entry that violates a pin or uses a state outside the chosen two
to zero. This also embeds the rectangle into any larger square.
Every assignment of the constraint graph has exactly one extension
obeying the path equalities and pins, with the same weight.
Conversely those equalities recover the bit on every original
edge. This proves the claimed projection with an absolute \(C\).

Finally take \(N=\lfloor(n/C)^{1/3}\rfloor\) and put
\(s=\bC(Z_{G_n,q})\). Lemma~\ref{lem:hierarchy-projection},
with degree drop \(n^2-N\), gives
a degree-component border circuit for \(\operatorname{HC}_N\)
of size \(O((s+1)(n^2-N+1))\) with affine inputs. To compare with
circuits using only variables and scalars as inputs, realize every
reachable affine form in the \(N^2\) output variables by
\(O(N^2+1)\) operations. The number of reachable forms is at most
twice the number of binary gates plus one. This conversion preserves
each exact polynomial before taking its degree component and closure.
In the notation of Chapter~I we obtain
\[
 B_N(\operatorname{HC}_N)
       \le C'(s+1)(n^2-N+1)(N^2+1)
\]
for an absolute \(C'\).
Use respectively the two Hamiltonian-cycle estimates of Chapter~I (Theorems~\ref{thm:mean-width-complete-bound} and~\ref{thm:complete-polynomial-border-bound}).
For the second see also
\cite[Theorem~1.1, pp.~1--2]{OpenAICircuit2026}.
Since \(\log N=\tfrac13\log n+O(1)\), the conversion costs only
\(O(\log n)\) in the logarithm, which is absorbed in either lower
bound. The indicated thresholds follow with no dependence on \(q\).
\end{proof}

The direct proof of Theorem~\ref{thm:hierarchy-grid} serves another
purpose. In the graph classification the side \(r\) of the grid
minor is fixed first and its alphabet then tends to infinity.
The short-grid bound grows with that alphabet, whereas
\eqref{eq:hierarchy-binary-grid-uniform} and
\eqref{eq:hierarchy-binary-grid-fixed} concern growth of the side.

\section{Prescribed prefixes and binary-tree branching programs}
\label{sec:hierarchy-binary-trees}

Let \(T_h\) be the complete binary tree with \(h\) levels, so that
\(d=2^h-1\). A nearly balanced cut in this tree can cross just one
edge. The circuit decomposition alone therefore cannot supply the
desired bound. An ABP allows us to prescribe the number of selected
slots before the cut, even when their identities vary. This is the
prefix method used in the monotone homogeneous setting by
Hrube\v{s}--Yehudayoff
\cite[Lemma~3, p.~89:4; proof, p.~89:11]{HrubesYehudayoff}.
The following coefficient version handles arbitrary affine edge labels,
arbitrary fields, and constant terms between selected variables.

\begin{lemma}[An ABP cut after a prescribed number of variables]
\label{lem:hierarchy-prefix}
Let an acyclic ABP of size at most \(s\) compute \(f\) on \(d\)
slots \(V\), and fix \(1\le k<d\). Then
\[
 A(f)=\sum_{\substack{U\subset V\\|U|=k}}T_U,
 \qquad
 \operatorname{rank}_{U\mid V\setminus U}T_U\le s.
\]
For a homogeneous degree-\(d\) target of border ABP size at most
\(s\), its slot tensor lies in the closure of these sums.
\end{lemma}

\begin{proof}
Use \cite[Lemma~5.2, pp.~10--11]{OpenAIHierarchy2026}. Expand the
affine labels on a path. Cut immediately after the edge carrying
the \(k\)-th selected variable, assigning all following constants to
the suffix. For given first \(k\) slots \(U\) and cut vertex \(v\),
every such prefix concatenates with every complementary suffix by
acyclicity. Their sums give one product. This counts each term once
and gives at most \(s\) products for \(U\). Extraction is linear.
\end{proof}

\begin{theorem}[The binary-tree ABP estimate]
\label{thm:hierarchy-binary-tree}
There are absolute constants \(c>0\) and \(q_0\) such that for
every field and all integers \(q\ge q_0\), \(h\ge2\) with
\(w=\log_2 q\ge144(2^h-1)^2/\sqrt h\),
\[
 \bB(Z_{T_h,q})\ge q^{c\sqrt h}.
\]
There is also an exact circuit of size \(O((2^h-1)q^3)\).
For \(H_n=\lfloor\log_2(2n)\rfloor\), the family
\((Z_{T_{H_n},n})_n\) belongs to \(\VP(F)\) and satisfies
\[
 \bB(Z_{T_{H_n},n})\ge
                 n^{\Omega(\sqrt{\log\log n})}.
\]
The same growth lower bound holds for the order of an affine
determinantal representation, including degree-component border
representations of this family.
\end{theorem}

\paragraph{Proof outline.}
We extend the range of \cite[Theorem~5.1, pp.~10--11]{OpenAIHierarchy2026}.
Binary-tree isoperimetry supplies one cardinality whose every
vertex set has many crossing edges. The prefix lemma forces all
summands to use that cardinality, so the common-price bound applies.
Subtree projection gives the growing family; the known polynomial-size
determinant ABP transfers its lower bound to determinantal order.

\begin{proof}
Bharadwaj--Chandran
prove the binary-tree bound by signed subtree sizes
\cite[Theorem~1 and Corollary~1, pp.~9--11]{BharadwajChandranV2}.
We use the explicit cardinality from Hrube\v{s}--Yehudayoff
\cite[Theorems~4--5 and Corollary~6, p.~89:5]{HrubesYehudayoff}.
In our convention the edge-depth is \(h-1\). Choose
\[
 k=\sigma_{h-1}=\sum_{j=0}^{\lfloor(h-1)/2\rfloor}2^{2j},
 \qquad 1\le k<2^h-1 .
\]
Here is a quantitative refinement at this specified cardinality.
For comparison, Bonato, Mandic, Marbach and Ritchie
\cite[Theorem~6]{BonatoTree2024} give a lower bound of order
\(h/2-O(\log h)\) for the maximum over cardinalities of the
minimum \emph{vertex} boundary.

For a \(k\)-set with \(r\) crossing edges take the side \(U\)
of the cut missing the root. Both \(k\) and its complement in
\(2^h-1\) have at least \(\lfloor h/2\rfloor\) runs of ones in
binary. Telescoping the indicator of \(U\) along root paths and
summing over their endpoints gives
\[
 |U|=\sum_{i=1}^r\epsilon_i(2^{j_i}-1),
 \qquad \epsilon_i=\pm1 ,
\]
since an edge entering or leaving \(U\) contributes its signed
subtree order. A set containing the root would have an additional
term \(2^h-1\). Adding or
subtracting one power of two changes the number of runs by at most
one, since a carry or borrow changes only a consecutive string
and its next bit. Start with \(-\sum_i\epsilon_i\), taking
absolute value when counting runs. For a step across zero
let \(0<x\le2^j\) be the preceding magnitude. The new one is
\(2^j-x\), the complement of \(x-1\) in \(j\) bits. For odd
\(x\), subtracting one cannot increase the run count and complementation
adds at most one. For even \(x\), subtracting one adds at most one
and the result ends in a one, so complementation cannot increase the
count. Thus each step increases the count by at most one.

A nonnegative integer at most \(r\) has at most
\(\lfloor\log_4(3r+1)\rfloor\) runs, since the least number with
\(a\) runs is \((4^a-1)/3\). Consequently we may use
\[
 b=\min\{r\in\mathbb Z_{\ge1}:\ r+\lfloor\log_4(3r+1)\rfloor
                     \ge\lfloor h/2\rfloor\}
      \ \ge\ \lceil(h-1)/4\rceil .
\]
The last step uses \(\log_4(3r+1)\le r\).

If the border ABP size is \(s\),
Lemma~\ref{lem:hierarchy-prefix} puts the target tensor in the closure
of at most \(\binom dk\le2^d\) summands, each of rank at most \(s\)
across a \(k\)-slot cut. Taking orthogonal axes gives \(B=\sqrt b\) and
\(W(P)\le2\sqrt{\pi\ln(2e)}\le4\sqrt h\), where \(e=d-1\).
Since \(b\ge h/8\), the hypothesis implies \(edW(P)\le wb/4\).
Lemma~\ref{lem:hierarchy-one-cut} gives
\[
 \log_2s\ge\frac12(\log_2q)\sqrt b.
\]
Since \(h\ge2\), this proves the asserted bound with an absolute
constant.

For the exact circuit, at a nonroot vertex store the subtree sum for
each possible state of its parent edge. For fixed parent state, sum
over the states of the at most two child edges, multiplying the local
table entry by the already computed child sums. There are at most
\(q^3\) local choices. Reuse the child sums in all their occurrences;
the root sums over its two child-edge states. Every legal edge labeling
appears once in this recursion, so the circuit computes the exact
polynomial using \(O(dq^3)\) operations. The case of a leaf has just
its parent-state table entry.

At \(q=n\), the height \(H_n\) gives at most \(2n-1\) vertices,
degree at most three, polynomial output degree, and \(O(n^4)\)
variables. The displayed circuit is polynomial in \(n\). For large
\(n\), the shorter tree with
\(h_0=\lfloor(\log_2\log_2n)/3\rfloor\) levels is a subtree and
satisfies \(2^{h_0}-1\le(\log_2n)^{1/3}\), hence
\(144(2^{h_0}-1)^2/\sqrt{h_0}\le\log_2 n\) eventually. A border ABP of size
\(s\) for the tall tree gives one of size \(O((s+1)^2)\) for the
short tree by Lemma~\ref{lem:hierarchy-projection}. In fact the loss factor is linear in
one plus the number of deleted vertices. The short-tree bound
absorbs even the displayed quadratic cost and proves the growing-family
estimate.

Finally, the order-\(m\) determinant has an exact ABP of size
polynomial in \(m\) over every field, by Mahajan--Vinay
\cite[Theorems~1--2, pp.~5--12]{MahajanVinay1997Read}.
Their construction is division-free and uses the usual signed
combinatorial determinant, so it also applies in characteristic two.
Substituting affine forms in its entries preserves the ABP convention.
An affine determinant of order \(m\) therefore has ABP size
\(m^{O(1)}\), with an absolute exponent. Taking degree components
and then closures preserves this containment. The lower bound for the
binary-tree family forces the same superpolynomial growth for \(m\),
with a changed absolute constant in the exponent.
\end{proof}

\paragraph{The exact relation to the monotone precursor.}
Hrube\v{s}--Yehudayoff's polynomial \(P_{h-1,q}\) has one variable
\(x_{v,a}\) for each vertex and \(a\in\mathbb Z/q\mathbb Z\).
It sums the assignments in which an internal vertex value is the sum
of its two child values
\cite[Section~3.2 and Proposition~13, pp.~89:10--89:11]{HrubesYehudayoff}.
For \(h\ge2\), it is an exact table projection of \(Z_{T_h,q}\):
the parent-edge label of a nonroot vertex is its value; a leaf table
entry becomes \(x_{v,a}\); an internal nonroot entry with labels
\((a,b,c)\) becomes \(x_{v,a}\) if \(a=b+c\) and zero otherwise;
and a root entry with child labels \((b,c)\) becomes \(x_{r,b+c}\).
Legal vertex assignments and surviving edge labelings are in bijection.
This modular addition is on the index set, independent of the
coefficient field.
Their lower bound is \(q^{(h-1)/16}\) for monotone ABPs in their
model. It is a stronger exponent under that restriction, not the
unrestricted all-field border statement proved here. In particular,
their homogeneous monotone decomposition does not replace the affine,
constant-sensitive prefix argument above.

\section{Tree formulas and the determinant}
\label{sec:hierarchy-formula-trees}

The path state sum is a row vector times \(d-2\) generic matrices
times a column vector, all with state dimension \(q\). It has a
layered ABP with one source, \(d-1\) layers of \(q\) vertices, and
one sink. Bisection gives formulas of size \(q^{O(\log d)}\): fix
the middle edge label, multiply the two shorter entries, and sum over
its \(q\) possible values. The lower bound below matches this exponent on paths
in the indicated range. It applies to every tree, without imposing
set-multilinear intermediate computations. The upper bound need not
extend to all trees. In a star, the coefficient flattening separating
the center from the leaves is a permutation matrix of order
\(q^{d-1}\), since the leaf labels determine the entire central
index. Even the span of necessary central linear forms has this
dimension, as in the degree obstruction of
Section~\ref{sec:hierarchy-graph-classification}.

The nearest all-depth iterated-matrix-multiplication comparison is the
set-multilinear formula bound of Limaye--Srinivasan--Tavenas
\cite[Theorem~1 and Corollary~2, pp.~3--4]{LimayeSrinivasanTavenas2021NonFPT}.
Their short-product estimate is
\((\log q)^{\Omega(\log d)}\); at \(d=q\), their corollary gives
\(q^{\Omega(\log\log q)}\) under that syntactic restriction.
The present estimate is \(q^{\Omega(\log d)}\) in the short-tree
range and holds for unrestricted formulas and degree-component borders.
The address and displacement argument is that of
\cite[Section~6]{OpenAIHierarchy2026}. The earlier monotone formula
comparison is recorded by Hrube\v{s}--Yehudayoff
\cite[p.~89:4]{HrubesYehudayoff}; it is not used as an unrestricted
lower-bound premise.

\begin{theorem}[Tree formula size and circuit depth]
\label{thm:hierarchy-tree-formulas}
There are absolute constants \(c,c'>0\) and \(q_0\) such that,
over every field, every tree \(G\) on \(d\) vertices satisfies
\[
 \bL(Z_{G,q})\ge q^{c\log_2d}
 \quad\text{if}\quad
 q\ge q_0,\qquad 2\le d\le(\log_2q)^{1/3}.
\]
If its degree-\(d\) coefficient vector lies in the closure over
\(K\) of outputs of depth-\(h\) binary circuits after degree
selection, then
\[
 h\ge c'(\log_2q)\log_2d.
\]
For every fixed \(B>1/3\), the formula bound extends to
\(2\le d\le(\log_2q)^B\), with constants and threshold allowed to
depend on \(B\). In particular,
\[
 \bL(Z_{P_n,n})\ge n^{\Omega(\log\log n)},
 \qquad
 \bL(\det_n)\ge n^{\Omega(\log\log n)}.
\]
The path family has polynomial-size exact ABPs. The determinant
conclusion follows by the explicit affine cofactor projection in the
proof and includes characteristic two.
\end{theorem}

\paragraph{Why the tree theorem uses depth.}
One cut can cost only one edge on a path. A formula encodes a
sequence of choices common to many leaves. OpenAI's placement
charges these choices once along each descent, while gaining from
connectivity at each of logarithmically many scales.

\begin{proof}
We use the short-tree theorem and its two inputs
\cite[Theorem~6.1 and Lemmas~6.2--6.3, pp.~12--16]{OpenAIHierarchy2026}.
Here is the quantitative comparison. Unfold a depth-\(h\) circuit,
preserving depth. Group the terms of its slot tensor by the ordered
binary shape of the product splits, the leaf labels and the lengths
of the addresses leading to splits. This gives at most
\(L=4^d d!(h+1)^{d-1}\) terms. Each term is a local linear image of
\[
 \bigotimes_{s\ {\rm internal}}\Delta_{B_s}(2^{\ell_s}),
 \qquad \sum_{s:\,v\in B_s}\ell_s\le h .
\]
Here \(B_s\) consists of the descendant slots and the diagonal
\(\Delta_{B_s}\) shares one address among them. In this grouping a
constant on a descent is assigned to just one descendant. Counting
it once at every leaf could change the coefficients. For the related
formula factorization see
\cite[Lemma~10, pp.~10--11]{LimayeSrinivasanTavenas2021NonFPT}
and the maximal-child expansion in the proof of
Theorem~\ref{thm:graph-flow-products} below.

Use the orthogonal terminals of Lemma~\ref{lem:hierarchy-one-cut}
and put \(a_v=v_{\{v\}}\). For each shape, the placement lemma
gives \(\|z_v\|\le1\) such that
\[
 \sum_v\langle a_v,z_v\rangle\ge c_0\log d,\qquad
 W(\{z_v:v\in B_s\})\le C_0 |B_s|/d
\]
with absolute \(c_0,C_0>0\). Make the local maps at \(t z_v\).
The addresses cost at most \(t C_0\sum_s\ell_s|B_s|/d\le t C_0 h\).
Sending the outputs to their terminals and summing therefore costs
at most
\[
 2ew-t(c_0w\log d-C_0h)+ewt^2+W(P)\log L ,
 \qquad e=d-1,\qquad w=\log_2q .
\]
If \(h\le c_0 w\log d/(2C_0)\), take \(t=c_0\log d/(4e)\).
The saving \(c_0^2 w(\log d)^2/(16e)\) dominates
\(W(P)\log L=O(d\sqrt{\log(2d)}\log w)\) uniformly for
\(2\le d\le w^{1/3}\). As in the single-cut proof, this gives a
closed bound strictly below the target price. Brent balancing
\cite[Theorem~2, p.~205]{Brent1974Read} takes an exact division-free
formula of size \(s\) to depth \(O(\log(s+2))\). Apply it to each
computation before closure. This proves the short-tree bounds.

For \(w^{1/3}<d\le w^B\), delete leaves down to
\(d_0=\lfloor w^{1/3}\rfloor\) vertices. Since
\(\log d_0=\Omega_B(\log d)\), the quadratic cost in
Lemma~\ref{lem:hierarchy-projection} changes only the constant.
For \(d=q=n\) project the path onto its first \(d_0\) vertices
to get \(n^{\Omega(\log\log n)}\). Its exact ABP has \(d-1\)
layers of \(q\) states between source and sink and \(O(dq^2)\)
edges.

For the determinant map, use a separate index \(N\), set
\(q=\lfloor\sqrt N\rfloor\), and put
\(d=\lfloor(\log_2q)^{1/3}\rfloor\). The short-path ABP has
\(M=(d-1)q+2\) vertices. Order them topologically with source first
and sink last, and let \(A\) be its weighted adjacency matrix.
Every entry is affine, and \(A\) is strictly upper triangular. Thus
\[
 \det(I-A)=1,
 \qquad
 (I-A)^{-1}=\sum_{j=0}^{M-1}A^j,
\]
whose \((1,M)\)-entry is exactly the path polynomial, by the sum
over directed paths. The adjugate identity gives
\[
 Z_{P_d,q}=(-1)^{M+1}
          \det\bigl((I-A)_{\widehat M,\widehat1}\bigr).
\]
This is a determinant of order \(M-1=(d-1)q+1\le N\) for all
sufficiently large \(N\). Multiply one row by its displayed sign
and append an identity block to obtain an affine projection of
\(\det_N\) onto \(Z_{P_d,q}\). This is the weighted-path and
cofactor method underlying Valiant's determinant constructions
\cite[pp.~251--252]{Valiant1979Primary}; the displayed map fixes the
degree, sign, and matrix order explicitly.

If \(\det_N\) had border formula size \(s\),
Lemma~\ref{lem:hierarchy-projection} would give border formula
size \(O((N-d+1)(s+1))\) for the path on \(d\) vertices.
Since \(\log q=\Theta(\log N)\) and
\(\log d=\Theta(\log\log N)\), the path lower bound implies
\(s\ge N^{\Omega(\log\log N)}\). The matrix inverse is the finite
nilpotent sum above; no division by a variable or characteristic
restriction is used. In characteristic two its sign is simply one.
\end{proof}

\subsection{A finite bound for sums of products on a connected graph}
\label{sec:graph-flow-products}

There is a second way to measure a path, useful when the factors
in a product are allowed arbitrary complexity. Suppose a summand
is a product over \(\ell\) nonempty parts of the vertex set.
A factor can use the whole collection of vertex tables in its
part. Require the factor to be linear in each of these tables,
with every monomial using one entry from each. The partitions
may change from summand to summand.

The starting point is relative rank and random prefix sums
\cite[Theorem~8 and Lemmas~10, 13, 14, pp.~9--13]{LimayeSrinivasanTavenas2021NonFPT}.
On a path the differences of successive prefix sums select the
row and column dimensions of a flattening. On a graph replace the
differences by the divergence of a flow. Averaging the rank itself
allows small imbalances to contribute and removes a choice of
cutoff. The bound applies at arbitrary length, including for
small fixed edge alphabets.

\begin{theorem}\label{thm:graph-flow-products}
Let \(G\) be connected on \(d\ge2\) vertices. Write
\(k=\lfloor\log_2 q\rfloor\) and \(a_k=1+2k(3-2\sqrt2)\).
If \(Z_{G,q}\) is in the coefficient closure of sums of \(s\)
products of the indicated kind with at least \(\ell\) parts each,
then, over every field,
\[
                         s\ge a_k^{\ell-1}.
\]
In particular a set-multilinear formula for \(Z_{G,q}\) has at least
\(a_k^{\lceil\log_2 d\rceil}\) leaves. At product depth at most
\(\Delta\ge1\) one may replace the exponent by
\[
           \left\lceil\max\{\log_2d,\ \Delta(d^{1/\Delta}-1)\}\right\rceil .
\]
These leaf bounds hold also for coefficient closure at fixed size.
For the product of \(d=q\) matrices with the outer indices fixed,
the first estimate gives \(q^{\log_2\log_2 q-O(1)}\) leaves.
\end{theorem}

\paragraph{Proof outline.}
A flow breaks the state sum into paths carrying single bits.
The path endpoints give a square permutation matrix. A factor
whose part has nonzero net flow wastes rank in that matrix.
A tree connecting the parts lets us average this loss, one part
at a time, even if a part is disconnected in \(G\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \pos/\name/\flow/\part in
  {0/a/+2/A,2.4/b/-1/B,4.8/c/+1/C,7.2/d/-2/A}{
 \node[draw=ink,rounded corners=1.5pt,fill=ink!4,
       minimum width=9mm,minimum height=12mm] (\name) at (\pos,0) {\(\name\)};
 \node[ink] at (\pos,1.02) {\(w_{\name}=\flow\)};
 \node[rust] at (\pos,-.96) {\(\part\)};
}
\draw[->,teal,thick] (.46,.30)--node[above]{\(x\)} (1.94,.30);
\draw[->,ink,thick] (.46,-.30)--node[below]{\(y\)}(1.94,-.30);
\draw[->,teal,thick] (2.86,.30)--node[above]{\(x\)}(4.34,.30);
\draw[->,teal,thick] (5.26,.30)--node[above]{\(x\)}(6.74,.30);
\draw[->,ink,thick] (5.26,-.30)--node[below]{\(z\)}(6.74,-.30);
\begin{scope}[xshift=11cm]
 \foreach \pos/\name in {(0,.9)/A,(-1,-.82)/B,(1,-.82)/C}{
  \node[draw=rust,text=rust,circle,inner sep=2pt] (q\name) at \pos {\(\name\)};
 }
 \draw[->,ink] (qA)--node[left]{\(2\)}(qB);
 \draw[->,ink,dashed] (qB)--node[above]{\(1\)}(qC);
 \draw[->,ink] (qC)--node[right]{\(2\)}(qA);
\end{scope}
\end{tikzpicture}
\caption{A flow in Theorem~\ref{thm:graph-flow-products} for
\(q\ge4\). The three bits \(x,y,z\) yield an \(8\)-by-\(8\)
permutation matrix from row labels \(((x,y),z)\) to column labels
\((y,(x,z))\). Contract \(A=\{a,d\}\), \(B=\{b\}\),
\(C=\{c\}\). The net flows \(0,-1,1\) limit one product to rank
\(4\). In the quotient on the right, fixing the dashed edge
leaves one independent edge for each of \(B,C\) with root \(A\).}
\label{fig:flow-quotient}
\end{figure}

\begin{proof}
Fix a spanning tree and orient its edges arbitrarily. Give an edge
an integer \(x_e\in[-k,k]\), interpreting a negative amount as
flow in the reverse direction. Let \(w_v\) be the outflow minus
inflow at \(v\). Restrict an edge to \(2^{|x_e|}\) labels indexed
by strings of \(|x_e|\) bits. Fix every other edge to one label.
These restrictions set inconsistent table entries to zero.

At each vertex pair incoming with outgoing bit positions until
one side is exhausted. Set a table entry to zero unless all pairs
agree. Otherwise map the entry to the variable indexed by the
remaining \(|w_v|\) bits, with one variable also when \(w_v=0\).
Each bit travels along a directed path in the tree. There is no
cycle, so every choice of the source bits gives a unique assignment
throughout and a permutation of the bits at the sinks. Consequently
the coefficient matrix with rows indexed by the positive vertices
and columns by the negative ones has rank
\(2^D\), where \(2D=\sum_v|w_v|\). Sites of zero divergence
can be placed on either side. Each row or column index specifies
one variable per site on that side.

For a partition \(\mathcal S\) let
\(\sigma_S=\sum_{v\in S}w_v\). In the same matrix the product
has rank at most
\[
           2^D\prod_{S\in\mathcal S}\rho^{|\sigma_S|},
                 \qquad \rho=2^{-1/2}.
\]
Indeed each factor has rank at most its smaller dimension and the
dimensions multiply. There are finitely many partition lists, so a
point in the closure belongs to the closure for one fixed list
\(\mathcal S_1,\ldots,\mathcal S_s\). Subadditivity of rank and
closedness of rank bounds then give, for every flow,
\begin{equation}\label{eq:graph-flow-avg}
        1\le\sum_{i=1}^s\prod_{S\in\mathcal S_i}\rho^{|\sigma_S|}.
\end{equation}
The list is fixed before the flow is chosen.

For \(k\ge1\), sample the edges independently. Give each endpoint
\(\pm k\) weight one and each interior integer weight \(1-\rho\),
normalizing by \(H=1+\rho+2k(1-\rho)\). For every integer \(u\),
\[
 \mathbb E \rho^{|x_e-u|}\le \frac{1+\rho}{H}=a_k^{-1}.
\]
On the interval this is an equality by summing two geometric
series, and outside it the expectation decreases geometrically.
This distribution minimizes the largest such expectation among all
laws on the interval. Indeed, averaging any competing law's
potential against this law gives exactly \((1+\rho)/H\) by symmetry
of the kernel.

For each summand contract its parts in the chosen spanning tree,
discard loops and select a tree in the connected quotient. Condition
on all variables except those of the selected edges. Drop the
factor for one root, which is at most one. Write the nonroot
divergences, ordered from the root outwards,
as a triangular system. Each divergence uses its own parent edge
and the edges leading to its children. Integrate first the parent
edges of the children of the root. Each occurs in just one remaining
factor, where the divergence is a fixed integer plus or minus that
edge variable conditional on the others. Continuing outwards
costs at most \(a_k^{-1}\) per edge.
Thus the expectation of the right side of \eqref{eq:graph-flow-avg}
is at most \(s a_k^{1-\ell}\). For \(k=0\) the conclusion is simply
nonvanishing.

For the formula assertion, use the maximal-child expansion of
\cite[Lemma~10]{LimayeSrinivasanTavenas2021NonFPT}.
A set-multilinear formula here may have weighted sums, scalar leaves
and arbitrary product arities. Each nonzero gate computes a
set-multilinear polynomial on some subset of the blocks. At a
nonzero addition expand over its children of the same block
multidegree, carrying the edge coefficients. All other multidegrees
sum to zero separately. At a nonzero product absorb scalar children
into the coefficient, keep all but a largest positive-degree child
as factors, and descend into that child. The positive-degree block
sets partition the current set because multidegrees add. At the
last variable absorb the coefficient into this factor. Distinct
summands end at different leaf occurrences, since they first
diverge at an addition in a formula tree.

If \(r_1,\ldots,r_p\) count the positive-degree children along
one such descent, the degree can decrease by a factor at most
\(r_i\) at step \(i\). Hence \(\prod r_i\ge d\), and the number
of factors is
\[
          1+\sum_i(r_i-1)
   \ \ge\ 1+\max\{\log_2 d,\ p(d^{1/p}-1)\}.
\]
Use \(r\le2^{r-1}\) for integral \(r\ge1\) and the arithmetic
and geometric means. The function \(x(d^{1/x}-1)\) is decreasing
for \(x>0\), by \(e^t(1-t)\le1\) for \(t\ge0\). Thus the same
counts hold with \(p\) replaced in the bound by \(\Delta\).
Apply the product assertion, also to limits. For ordered
noncommutative interval formulas the map forgetting the order
preserves the output coefficient array, hence the lower bound.
The final estimate follows by taking logarithms on a path.
\end{proof}

\paragraph{Comparison with the common terminal bound.}
For many parts there is a complementary estimate using the
orthogonal terminals of Lemma~\ref{lem:hierarchy-one-cut}. For
\(\operatorname{vol}(S)=\sum_{v\in S}\deg v\), it gives
\[
 W(P)\log_2 s\ \ge\
 \frac{\log_2 q}{2}\min_i\sum_{S\in\mathcal S_i}
           \frac{|\partial S|}{\operatorname{vol}(S)}
 \ \ge\ \frac{(\log_2q)\ell^2}{4|E|}\qquad(\ell\ge2).
\]
Indeed, place each arbitrary factor at
\(v_S/\operatorname{vol}(S)\). The same tangent inequality for
distances as in that lemma saves
\(\|v_S\|^2/(2\operatorname{vol}(S))\) in total length for its
incidences. Their savings add within a product. The price of
adding the products is at most \(W(P)\log_2 s\). Finally each
proper part has a crossing edge and the volumes sum to \(2|E|\),
so Cauchy--Schwarz gives the second inequality. One can first
restrict to a spanning tree to replace \(|E|\) by \(d-1\).
In contrast the flow estimate above has no loss depending on
the number of vertices at fixed \(\ell\).

\paragraph{The sharp lattice count for the path.}
The same elimination also gives the small-ball estimate with
the original uniform sampling
\cite[Lemma~14]{LimayeSrinivasanTavenas2021NonFPT}.
Put \(U_0=0\), take \(U_1,\ldots,U_d\) independent and uniform
on \([-k,k]\cap\mathbb Z\), and put \(w_i=U_i-U_{i-1}\).
Here the last endpoint is free. For any partition into \(\ell\)
nonempty parts and integer \(R\ge0\),
\begin{equation}\label{eq:hierarchy-lst-exact-count}
 \Pr\!\left\{\sum_{S\in\mathcal S}|\sigma_S|\le R\right\}
 \le\min\left\{1,\frac{\displaystyle
 \sum_{j=0}^{\min(\ell,R)}2^j\binom{\ell}{j}\binom Rj}
 {(2k+1)^\ell}\right\}.
\end{equation}
Order the parts by their maxima and condition on all \(U_i\)
except those maxima. The map to the part sums is triangular with
diagonal one. Every vector thus has probability at most
\((2k+1)^{-\ell}\). The numerator counts the lattice points of the
cross-polytope by nonzero coordinates, signs and positive magnitudes
\cite[Section~2.5]{BeckRobins2020Author}. For interval parts the
inverse map takes partial sums, so every vector in this ball occurs
when \(R\le k\), proving equality in that range. For
\(R=\lfloor\varepsilon k\ell\rfloor\) and
\(\varepsilon\ge1/(k+1)\), bounding the numerator by
\(2^\ell\binom{R+\ell}{\ell}\) gives
\[
    \Pr\!\left\{\sum_{S}|\sigma_S|\le R\right\}
       \le \min\{1,(2e\varepsilon)^\ell\},
       \qquad
       \frac{\varepsilon k+1}{2k+1}\le\varepsilon .
\]

\section{Which graph families admit polynomial-size state sums?}
\label{sec:hierarchy-graph-classification}

The three witnesses also give an exact classification of graph families.
The relevant size parameters are the vertex count \(d\) and the edge
alphabet size \(q\). The number of table variables may be much larger:
a vertex of degree \(t\) has \(q^t\) independent entries. This degree
dependence is essential even when affine inputs are free.

Write \(m(G)\) for the largest connected-component order and
\(\Delta(G)\) for the maximum degree. The \emph{cutwidth}
\(\cw(G)\) is the minimum, over vertex orders, of the largest number
of edges from a prefix to its complement. Parallel edges are counted
separately. A \emph{tree decomposition} is a finite tree of vertex sets,
called bags, such that each vertex occurs in a nonempty connected set
of bags and the ends of each edge occur together in some bag. Its width
is the largest bag size minus one; minimizing gives \(\tw(G)\).
Requiring the decomposition tree to be a path gives \(\pw(G)\).
Treewidth and pathwidth depend only on the underlying simple graph.

\begin{theorem}[Uniform polynomial-size classification]
\label{thm:hierarchy-graph-classification}
Fix a field \(F\) and a class \(\mathcal G\) of nonempty finite
loopless multigraphs. A single polynomial in \(d+q\) bounds the
indicated complexity of \(Z_{G,q}\), for every \(G\in\mathcal G\)
with \(d\) vertices and every integer \(q\ge2\), if and only if the
corresponding graph parameters are bounded on \(\mathcal G\):
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Arithmetic model & Bounded graph parameters\\
\midrule
Formula & \(m(G)\) and \(\Delta(G)\)\\
Algebraic branching program & \(\cw(G)\)\\
Circuit & \(\tw(G)\) and \(\Delta(G)\)\\
\bottomrule
\end{tabular}
\end{center}
For a sequence \((G_n)_{n\ge2}\) with
\(|V(G_n)|\le n^{O(1)}\), the same criteria, uniformly in \(n\),
characterize polynomial size for \(Z_{G_n,n}\).
The upper bounds hold for exact computation over \(F\); the necessary
conditions hold already for degree-component border size over
\(\overline F\).
\end{theorem}

\paragraph{Proof outline.}
A table of degree \(t\) has a flattening of rank \(q^t\), forcing
bounded degree in every model. Bounded components, bounded-width vertex
orders, and bounded-width tree decompositions give the three exact
algorithms. For necessity, unbounded component order, pathwidth, or
treewidth supplies arbitrarily large path, binary-tree, or grid minors.
A tuple-encoding projection transfers the appropriate short-witness
lower bound, with an alphabet loss depending only on the witness degree.
Choosing the witness before sending \(n\) to infinity preserves a
uniform contradiction to every polynomial upper bound.

This classification is due to OpenAI
\cite[Theorem~7.1, pp.~16--19]{OpenAIHierarchy2026}.
It concerns independent vertex tables. For independent \emph{edge}
tables Wang \cite[Theorems~4.5--4.6, p.~9]{WangWidth2026} obtains
treedepth, pathwidth and treewidth criteria on indices where isolated
vertices give a nonzero factor. For monotone computation with fixed
patterns see Komarath--Pandey--Rahul
\cite[Theorems~1--3, p.~83:5]{KomarathPandeyRahul2022Read}.

\subsection{The degree obstruction and the exact upper bounds}

The singleton flattening at a vertex of degree \(t\) has rank
\(q^t\). For any computation of size \(s\), the vectors on this
side lie in the span of the linear parts of its \(O(s+1)\) input
forms restricted to the vertex. Exactly one input occurrence
supplies that slot in each expanded product. The rank bound passes
to the closure by minors. Thus \(q^{\Delta(G)}=O(s+1)\). Even the
two-vertex graph with \(t\) parallel edges requires this test.
For a graph class let \(q\ge d\) tend to infinity for each fixed
graph. For a sequence use \(q=n\). Either polynomial bound forces
bounded degree.

The exact algorithms of
\cite[proof of Theorem~7.1, pp.~17--18]{OpenAIHierarchy2026}
give the following sizes, writing \(m=m(G)\) and \(\Delta=\Delta(G)\):
\[
 \begin{array}{ll}
 O((d+1)q^{m\Delta/2}) &\text{for formulas},\\
 O((d+1)q^{\cw(G)+\Delta}) &\text{for ABPs},\\
 O((d+1)q^{(\tw(G)+1)\Delta}) &\text{for circuits}.
 \end{array}
\]
Enumerate the edge labels separately in each component for the
formula. The ABP stores the labels crossing the current cut and
chooses the forward labels at the next vertex. Here
\(\Delta\le2\cw(G)\) by the cuts before and after each vertex.
For the circuit, replace each vertex in a bag by its incident
edges and sum over consistent assignments, multiplying each table
at just one bag. An edge occurs on a connected set of bags since
the subtrees of its endpoints intersect. Contracting redundant
bags leaves at most \(d+1\) bags. See also Markov--Shi
\cite[Proposition~3.6 and Lemma~4.4, pp.~10--11]{MarkovShi2009v7Read}.

\paragraph{Exact width in a prescribed order.}
An ordered ABP has one layer of transitions per vertex, with
entries linear in that vertex's variables only. For an order
\(\pi\), let \(w_\pi\) be the largest number of crossing edges
at a prefix. The minimum width, measured in states per layer,
satisfies
\begin{equation}\label{eq:ordered-exact-width}
 \operatorname{width}_{\pi}(Z_{G,q})
   =\underline{\operatorname{width}}_{\pi}(Z_{G,q})
   =q^{w_\pi}.
\end{equation}
Here the underline allows coefficient closure. Read each monomial
as a word in table order and use the prefix rank argument of Nisan
\cite[\S3, Theorem~1]{NisanOrdered1991}, also attributed to
Fliess in \cite[Theorem~1, p.~2]{OrderedRanks2019}.
At prefix \(A\), the program splits the coefficient matrix into
one outer product per state. Its target rank is \(q^{|\partial A|}\)
by Section~\ref{sec:hierarchy-price-interface}. Minors preserve
the bound on passage to the closure. Conversely, store just the
crossing labels. At each transition keep the unaffected labels,
read the incoming ones, choose the outgoing ones and use their
joint table entry as weight. Each global labeling gives one path.
There are finitely many orders at each fixed \(G\), so minimizing
also gives \(q^{\cw(G)}\) if the order can vary in a limit.
This determines the width used in Chapter~VII,
Theorem~\ref{thm:pairing-bias}. An unrestricted ABP can mix
the tables and need not admit such a splitting.

\subsection{A minor projection with a controlled edge alphabet}

The next map makes graph-minor use quantitative. A branch set gathers
the labels on its incident witness edges at one root, where a single
target table entry is read. The host alphabet stores tuples, rather
than introducing any sum over choices of a route.

\begin{lemma}[Unique-extension projection to a graph minor]
\label{lem:hierarchy-graph-minor}
Let \(H\) be a nonempty loopless minor of a finite loopless multigraph
\(G\), and set
\[
 b=\max\{1,\lfloor\Delta(H)/2\rfloor\}.
\]
For integers \(q\ge1\) and \(Q\ge q^b\), the polynomial
\(Z_{H,q}\) is a projection of \(Z_{G,Q}\) by variables, zero,
and one. Each target edge labeling has exactly one surviving host
labeling, with the same monomial weight. The assertion holds over
every field.
\end{lemma}

\begin{proof}
Use \cite[Lemma~7.2, p.~18]{OpenAIHierarchy2026}. Select one
distinct host edge for each target edge and weight each vertex
of a branch set by the number of selected incidences there. Root
a spanning tree in the branch set at a weighted centroid
\cite[p.~19:3]{BerendsohnGolinskyKaplanKozma2023}.
Below any tree edge at most \(\lfloor\Delta(H)/2\rfloor\)
incidences occur. Encode their ordered labels injectively in the
state of that edge. Require local agreement between incoming tuples,
local incidences and the outgoing tuple, fixing unused edges to state
one. Set inconsistent entries to zero and consistent entries to one
except at the root, which reads the entire target table index.
Fix entries off the branch sets by the same pins. Each selection of
the \(q\)-ary witness labels forces all tuples from the leaves up,
so no multiplicity arises.
\end{proof}

\subsection{Necessity and the order of parameter choices}

We recall the quantitative steps in
\cite[proof of Theorem~7.1, pp.~18--19]{OpenAIHierarchy2026}
because the same choice of witnesses applies to the homomorphism
polynomials of Chapter~VII. The degree obstruction leaves only
graphs of bounded maximum degree. In that case unbounded
component order forces arbitrarily long paths, since every ball
of fixed radius has bounded order. Unbounded cutwidth forces
unbounded pathwidth by
\begin{equation}\label{eq:hierarchy-path-cut-width}
 \pw(G)\le\cw(G)\le\Delta(G)(\pw(G)+1).
\end{equation}
For the first inequality form a bag from the next vertex and
the processed vertices with an unprocessed neighbour. For the
second order vertices by first occurrence in a path decomposition.
Every processed vertex with a future neighbour occurs in the
first bag of the next vertex, by the interval property.

Pathwidth at least \(|V(T)|-1\) forces any given forest \(T\)
as a minor
\cite[Theorem~1.1, p.~275]{BienstockRobertsonSeymourThomas1991Read}.
Large enough treewidth forces any given square grid
\cite[Theorem~1.1, p.~2]{ChekuriChuzhoy2016v5Read}.
Both statements apply to the underlying simple graph.
For unbounded component order, cutwidth or treewidth respectively,
the minor and degree-selection lemmas thus give
\[
\begin{array}{c|c|c}
 \text{fixed witness} & \text{alphabet from a host with }n
                    \text{ states} & \text{required size}\\ \hline
 \text{path on }d'\text{ vertices} & n & n^{\Omega(\log d')}\\
 \text{binary tree of }h\text{ levels} & n & n^{\Omega(\sqrt h)}\\
 r\text{-by-}r\text{ grid} &\lfloor\sqrt n\rfloor & n^{\Omega(\sqrt r)}
\end{array}
\]
by Theorems~\ref{thm:hierarchy-tree-formulas},
\ref{thm:hierarchy-binary-tree} and~\ref{thm:hierarchy-grid}.
Any polynomial bound on the hosts gives one exponent in \(n\)
for all projected witnesses by Lemma~\ref{lem:hierarchy-projection}.
Choose the witness first so that the last column exceeds this
exponent, then take \(n\) large on a subsequence containing
that minor. For a graph class, give the selected hosts distinct
indices at least their orders and fill the other indices with
one fixed member. A polynomial in \(d+q\) would give a polynomial
in \(n\) on this sequence.

\subsection{The cost of a frontier in the monotone model}

It is useful to compare the preceding obstruction with one for
vertex labels. Fix a connected simple graph \(H\) of order \(n\ge2\),
with an ordering of its vertices. Its colored embedding polynomial is
\[
  \operatorname{ColIso}_{H,q}
   =\sum_{a\in[q]^{V(H)}}\ \prod_{uv\in E(H),\,u<v}x_{uv,a_u,a_v}.
\]
Each variable records both endpoint labels. The following uniform
form of the path-decomposition argument in
\cite[Theorem~17, Definition~19 and Theorem~20, pp.~83:14--83:17]{KomarathPandeyRahul2022Read}
specifies the constants when the pattern grows. Use nonnegative
rational constants, single-variable or constant edge labels and
count edges in a monotone ABP.

\begin{proposition}\label{prop:hierarchy-kpr-tree-exponent}
With \(p=\pw(H)\), the minimum number of edges satisfies
\[
 q^{p+1}\le\operatorname{mABP}(\operatorname{ColIso}_{H,q})
          \le 2(n+|E(H)|)q^{p+1}.
\]
Let \(X_1\) be a rooted edge and form
\(X_p\) by joining a new root to the roots of three copies of
\(X_{p-1}\). At order \(n_p=(5\cdot3^p-3)/6\), one has
\[
 \pw(X_p)=p,\qquad q^{p+1}\le
 \operatorname{mABP}(\operatorname{ColIso}_{X_p,q})
 \le 2n_pq^{p+1}.
\]
There is a monotone circuit of size \(O(n_pq^2)\).
\end{proposition}

\paragraph{Proof outline.}
A positive path orders the pattern edges. One transition fixes
the labels of a whole bag, since any prefix can be joined to any
suffix there. On the stated trees a depth-first traversal needs
only a root-to-leaf frontier.

\begin{proof}
A positive path uses one variable for each edge of \(H\), since
every monomial it contributes must be legal. For this ordering
form one bag at each variable transition, keeping each vertex
from its first incident edge to its last, inclusive. These bags
are a path decomposition. Choose a transition with bag size
at least \(\pw(H)+1\). Every other positive path through the same
ABP edge fixes the same labels on this bag. Indeed swapping the
prefixes gives another positive path, so the two prefixes use the
same set of edge colors. A vertex represented on both sides
must take the same value in both paths, and the endpoints at
the transition are fixed by the variable itself.
Thus at most \(q^{n-\pw(H)-1}\) of the \(q^n\) distinct monomials
can use that transition. Assign each monomial to one such edge
to get the lower bound.

Conversely, process vertices by first occurrence in a path
decomposition of width \(p\). Immediately before a vertex occurs,
at most \(p\) processed vertices have future neighbours, since
all are in its first bag. Store their labels and choose the
new label. There are at most \(q^{p+1}\) such transitions per
vertex. Emit the variables of the edges to its earlier neighbours
in series, using a single edge of weight one if there are none.
Forget labels with no remaining use. Each assignment gives one
path. Subdividing to eliminate parallel edges costs at most a
factor of two, proving the upper bound.

The order follows from \(n_p=1+3n_{p-1}\). In preorder at most
\(p\) processed vertices have an unprocessed neighbor, by induction
on the three copies. Adding the next vertex to this frontier gives
bags of size at most \(p+1\). Conversely, in any path decomposition
take the tree path joining a vertex of the first nonempty bag to
one of the last. Its bag intervals cover every intermediate bag.
Deleting the path reduces the available bag size by at least one.
A path misses at least one copy altogether, so induction from the
single edge gives the reverse inequality.

In preorder each nonroot vertex has just its parent as an
earlier neighbour, so \(2n_pq^{p+1}\) edges suffice.
For a circuit, at each vertex \(v\) store the subtree
sum for each label \(a\). For each child \(w\) sum its table over
labels \(b\), weighting by the edge variable indexed by \(a,b\).
Multiply these sums and finally sum over the root label. This
uses \(O(q^2)\) operations per tree edge.
\end{proof}

At \(q=n_p=n\) the lower exponent is \(1+\log_3((6n+3)/5)\).
The upper bound is \(O(n^{p+2})=o(n^{\log_2(n+1)})\).
Thus the witness specified in \cite[Fact~2, p.~83:11 and
Theorem~20, p.~83:17]{KomarathPandeyRahul2022Read} gives the
superpolynomial separation with exponent \(\log_3 n+O(1)\).
The larger printed exponent \(\log_2(n+1)\) cannot hold for
this witness. Even the general upper bound applies to every
tree of that order and pathwidth. The lower bound uses positivity
to interchange paths. The common terminal argument for
unrestricted programs permits cancellation.

\section{The strict hierarchy and the formal statement's scope}
\label{sec:hierarchy-main-proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:hierarchy-main}]
Series and parallel composition of ABPs simulate products and
sums in a formula, with a factor \(-1\) on a subtracted branch.
Topological evaluation simulates an ABP by a circuit, and an empty
witness gives a Boolean sum. The exact constructions above have
polynomial arity, degree and size in their stated upper classes.
The path and determinant bounds of
Theorem~\ref{thm:hierarchy-tree-formulas}, the tree bound of
Theorem~\ref{thm:hierarchy-binary-tree} and the growing grid in
Section~\ref{sec:hierarchy-cuts-grid} already exclude the smaller
models on degree-component closure. Exact computations are included.
\end{proof}

\paragraph{Conversion of the input conventions.}
The class statement also agrees with the variable-and-scalar input
convention. In \(m\) variables, one affine form can be computed by
\(O(m+1)\) additions and scalar multiplications. A size-\(s\)
binary circuit or formula has \(O(s+1)\) reachable affine inputs,
so replacing them costs \(O((s+1)(m+1))\) gates. For a formula,
perform the replacement separately at each occurrence, preserving its
tree structure. If an ABP convention permits only variable or scalar
edge labels, replace each affine edge by parallel paths for its constant
term and its scalar-times-variable terms, using a private intermediate
vertex for each two-edge path. This has the same
\(O((s+1)(m+1))\) bound and preserves the path sum exactly.
The converse inclusions of models are immediate. Polynomial arity is
therefore what makes the conventions equivalent for the four classes;
these conversions do not identify their numerical sizes term by term.

\paragraph{Exact families and quantitative bounds.}
The formal arithmetic-hierarchy statement of
\cite[arithmetic-hierarchy target and scope section]{OpenAIHierarchyFormal2026}
concerns the three strict inclusions for exact polynomial families.
It uses free variables and scalars for formulas and circuits, and
affine edges with vertices plus edges counted for ABPs. The conversion
above gives precisely those class conventions. The explicit border
estimates of Theorem~\ref{thm:hierarchy-main} are stronger assertions.
In particular the cited scope note distinguishes the grid separation
from the unformalized bound \(n^{\Omega((\log n)^{1/12})}\).

For the exact inclusions the declaration
\texttt{strict\_inclusions} in \texttt{OAI.Hierarchy.Strict}
takes the formula and branching-program separations from
\texttt{separations\_of\_prime\_flats}. For the circuit
separation it uses \texttt{vp\_ssubset\_vnp}, which in
\texttt{OAI.Hierarchy.ValiantSeparation} invokes
\texttt{Standalone.vp\_ne\_vnp} and converts the family conventions.
Thus the third inclusion there can be obtained independently of the
grid exponent. Here the two grid proofs give quantitative witnesses
for that inclusion.

\clearpage
\def\chaptermarktext{III\qquad Fourier transforms and polynomial multiplication}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v3.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v3.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{III\quad Fourier transforms and polynomial multiplication}
\refstepcounter{bookpart}\label{chapter-3}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter III\par\smallskip
\noindent\LARGE\bfseries\color{ink}Fourier transforms and polynomial multiplication\par}
\medskip
{\small\noindent For a nonzero commutative ring \(R\), a split finite
Fourier transform of order \(N\ge2\) with pairwise unit differences
of the powers on each cyclic factor costs
\(N(\log N)^{1/2+o(1)}\) binary \(R\)-linear gates. The same cost
per transform holds for arbitrary batches with mixed gates. The
upper bound extends to grids of invertible geometric and triangular
Toeplitz matrices. We use OpenAI's field lower bound and give an
ordinary proof of its integral convolution theorem. The latter
construction works also for an arbitrary biadditive pairing of
abelian groups, with \(O(n(1+\ln\ln(3n))^\kappa)\) calls to the
pairing for an absolute \(\kappa\) and unit-cost integer scalings.\par}
\medskip

\section{The Fourier exponent and a single circuit over the integers}
\label{sec:fourier-findings}

For a character table of order \(N\), the logarithmic exponent
in the unrestricted binary linear model is \(1/2\), even if we
apply many independent tables at once and allow the circuit
to mix the inputs. OpenAI proved this both for forward and for
inverse transforms \cite[Theorem~1.1, pp.~1--2]{OpenAIFourier2026}. We will also see
how to choose a single integer circuit for the polynomial
multiplication used to reach arbitrary transform lengths
\cite{OpenAIIntegralFourier2026}.

A binary linear gate forms \(au+bv\) with prescribed field elements
\(a,b\). We allow arbitrary storage and reuse. An output may select
and scale one available value. Write \(C_K(T)\) for the least number
of such gates computing \(T\) over \(K\). Throughout, \(\log\)
has base two.

\begin{theorem}[The finite Fourier exponent]
\label{thm:fourier-main}
Let \(G_1,\ldots,G_J\) be finite abelian groups of common
order \(N\ge2\), where \(J\ge1\). Let \(K\) be a field. Suppose \(N\) is
invertible in \(K\), and \(K\) contains a primitive
root of order \(\exp(G_j)\) for every \(j\).
Let \(T\) be the direct sum of their Fourier transforms,
choosing the forward or inverse transform independently
in each block. There are an absolute \(c>0\) and,
for every \(\epsilon>0\), a constant \(C_\epsilon\)
depending only on \(\epsilon\), such that
\[
 cJN\sqrt{\log N}\le C_K(T)
 \le C_\epsilon JN(1+\log N)^{1/2+\epsilon}.
\]
\end{theorem}

The constants are independent even of the number of blocks.
The upper estimate holds for every fixed \(\epsilon>0\).
Whether one can take \(\epsilon=0\) remains open
\cite[Introduction]{OpenAIFourier2026}.

\paragraph{How a lower bound survives mixing.}
A character table saturates the price of a four-corner placement,
while a permutation matrix has a strictly smaller price at a
rectangle of positive height. A short circuit would let us
pay for the first placement with the second, up to two errors.
Unrolling the circuit for \(d\) steps leaves short paths with
few possible endpoints and a rank contribution from the states
crossing the time boundary. We take \(d\) of order
\(\sqrt{\log N}\). The sparse paths then fit the geometric
estimate, and the rank term can be charged against \(d\) copies
of the problem. A single quotient distributes any loss across
all the blocks. Charging the same rank loss in each block
would lose the factor \(J\).
Theorem~\ref{thm:fourier-robust} permits feedback and even a joint
Zariski limit of the circuit, a low-rank error and a sparse error.

\paragraph{What makes a short circuit possible.}
At each frequency a polynomial predicts the product of many
commuting operators on most of a batch. Precisely which rows
it misses can change with the frequency.
Theorem~\ref{thm:fourier-spectral-repair} corrects those rows by
two fixed linear maps and a small frequency-dependent table.
The remaining obstacle is the cost of applying all the queries
that occur in one stage of the polynomial evaluation.
Theorem~\ref{thm:fourier-prime-radix} makes them share Fourier
transforms on complementary coordinate spaces. A strict saving
at one fixed size can then be iterated. The binary version in
Proposition~\ref{prop:fourier-binary-template} specifies which
address bits may be left in place and bounds the operator-norm
error under per-gate perturbations.

\paragraph{Which constants may be inverted?}
The field algorithm in \cite[Sections~6--8]{OpenAIFourier2026}
allows a different circuit in each characteristic.
Section~\ref{sec:fourier-integral-convolution} gives an ordinary
proof of OpenAI's formal integral bound
\cite{OpenAIIntegralFourier2026}. For each \(\alpha>1/2\) and
length \(n\), a single division-free circuit of size
\(O_\alpha(n(1+\log n)^\alpha)\) over \(\mathbb Z\) specializes
to polynomial multiplication over every commutative ring.
The construction chooses three sets of allowed denominators and
combines three multiples of the product by B\'ezout's identity.
Because its two operands have the same linear encoder, the variable
products at the leaves can be replaced by an arbitrary biadditive
pairing. Corollary~\ref{cor:fourier-integral-pairing} counts
these pairings separately from the group operations.

This has a consequence for the transforms themselves. Even when
a general coefficient cannot be split into units over the ground
ring, one extension suffices for all the coefficients of a block.
Applying the integral estimates on its coordinates yields
Theorem~\ref{thm:fourier-geometric-grid} and
Corollary~\ref{cor:split-ring-fourier}. For split Fourier matrices
with unit differences the exponent \(1/2\) holds over every
nonzero commutative ring, including rings with torsion.

\paragraph{Operation counts and rank bounds.}
Two earlier results of OpenAI concern the complex Fourier transform.
One gives nonuniform exact circuits of size \(o(N\log N)\) along
an unbounded sequence of lengths \cite{FiniteFourier}. The other
gives a deterministic algorithm at every length with cost
\(O(N(\log N)^{1-10^{-13}})\), including scalar preparation and
logarithmic-word indexing with a specified Fourier root
\cite{ExplicitFourier}. The distinction between gate count and
the cost of organizing the calculation matters when moving from
these results to a uniform tape algorithm.

Alman and Rao's power-of-two algorithms have leading operation counts
\(\tfrac{23}{24}N\log N+O(N)\) for the Walsh--Hadamard transform
and \(\tfrac{15}{4}N\log N+O(N)\) real arithmetic operations for
the complex Fourier transform
\cite[Theorems~1.1--1.2, pp.~1--2]{AlmanRao2023Read}.
These are leading-constant improvements at logarithmic exponent one.
The constants count different operations from the binary linear
gates of Theorem~\ref{thm:fourier-main}. In the split-radix
comparison the three recursive lists use indices \(2j,4j+1,4j-1\)
modulo \(N\). The corresponding change of basis is a permutation,
with the output scales included in the terminal butterflies
\cite[pp.~15--21, 29]{AlmanRao2023Read}.

Dvir and Liu prove quasipolynomial nonrigidity of Fourier and circulant
matrices, including all complex Fourier lengths
\cite[Definitions~1.3--1.4, Theorem~1.11 and Theorem~5.5]{DvirLiu2020Read}.
Their approximations permit a fixed positive power of the dimension in
the number of changed entries per row and column. This is compatible
with this chapter's lower bound under a prescribed total support error.
Alman gives a bound in another range. For \(N=2^n\)
with \(n\ge2000\), changing at most \(N^2/100\) Walsh--Hadamard
entries cannot reduce the rank over \(\mathbb F_3\) to
\(\lfloor\log^2N/80\rfloor\)
\cite[Theorem~1]{Alman2026RigidityRead}.
This is a low-rank approximation bound over a single field. Alman's disclosure attributes
the original theorem proof to the author without AI, and credits
ChatGPT~5.6 with the small-output-set lemma and simplifying proof
changes incorporated in that version \cite{Alman2026RigidityRead}.

Alman and Li apply Strassen's asymptotic-spectrum method to rebalancing
synchronous depth-two circuits for powers of a fixed matrix
\cite[Sections~3.2 and 4.1]{AlmanLi2025Read}. Their asymptotic quantity
uses the sum of nonzero entries in a two-factor decomposition. This gives
a precedent for the spectral viewpoint. Proposition~\ref{prop:fourier-depth-two-spectrum-repair}
derives their field-case duality and the exact finite rank using
a normalized cost on monomials. The unrestricted circuit bound
also needs the geometry of the planar tensor price.

For formal convolution, Cantor and Kaltofen's division-free
algorithm already works over arbitrary distributive algebras, with
\(O(n\log n\log\log n)\) additions and
\(O(n\log n)\) multiplications
\cite[final Theorem, author p.~8]{CantorKaltofen}.
Their model implements integer scalings by additions and
subtractions. In our operation count, multiplication by a
prescribed integer has unit cost. Thus the bound in
Corollary~\ref{cor:fourier-integral-pairing} separates the number
of products of variable data from the cost of the linear maps,
without bounding the addition chains for our constants.

\section{Computational models and the common planar price}
\label{sec:fourier-models}

Use the gates of Section~\ref{sec:fourier-findings} and the same
definition over a ring \(R\), denoting the cost by \(C_R(T)\).
Zero readout is allowed. Description and construction of weights
are free unless a uniform algorithm is specified. We use \(\ln\)
for the natural logarithm.

A feedback system has \(s\) scalar states satisfying
\[
 v=Cv+Ax,
\]
with at most two nonzero coefficients in each row of the concatenated
matrix \([C\ A]\). Its solution must be unique for every input.
Equivalently, \(I-C\) is invertible. The same single-value readout
convention applies to its outputs. Write \(\mathcal C_s(h)\) for the
\(h\)-input, \(h\)-output matrices obtainable with at most \(s\)
states over \(k=\overline K\). All closures below are Zariski closures
in the stated finite matrix or tensor space over this one field \(k\).
The feedback coefficients and every correction matrix may vary together
before taking a closure.

For a finite abelian group \(G\), its forward Fourier matrix has entries
\[
 (F_G)_{\chi,g}=\chi(g).
\]
We require that \(|G|\) be invertible in \(K\) and that \(K\) contain
a primitive root of order \(\exp(G)\). There are then exactly
\(|G|\) characters over \(K\), and Fourier inversion is valid.
A decomposition into cyclic factors supplies a symmetric
nondegenerate bicharacter, hence an indexing in which
\(F_G^{\mathsf T}=F_G\) and
\(F_G^{\mathsf T}F_G=|G|P_G\), where \(P_G\) negates the group
element. Inverse transforms consequently differ from forward transforms
by permutations and nonzero scalings.

\subsection{Planar tensor prices}
\label{sec:fourier-price}

For a finite set \(S\) of planar sites, let \(\delta(S)\) be
half the perimeter of its convex hull. A segment has perimeter
twice its length. Chapter~I, Theorems~\ref{thm:mean-width-law-reconstructed}
and~\ref{thm:hilbert-prices-reconstructed}, gives the compatible
price \(H=\delta(S)\log\Phi_S\) when the diameter is positive,
where \(\Phi_S\) is the corresponding spectral point. Indeed
the normalized Gaussian width equals the semiperimeter by polar
integration. At one site the price is zero for a nonzero tensor.
A common label of dimension \(q\) costs \(\delta(S)\log q\).
In particular, copying an index to a point on the segment between
two existing occurrences costs zero by
Proposition~\ref{prop:common-label-copying-reconstructed} of
Chapter~I. A common intersection therefore permits arbitrary
invertible reweighting. The price sublevels in fixed format are
closed, and \(\Phi_S(\sum_jT_j)\le\sum_j\Phi_S(T_j)\) by restriction
from the direct sum. This is the planar specialization of the
comparison in \cite[Theorem~2.1, pp.~6--7]{OpenAIFourier2026}.

\subsection{The rectangle test}
\label{sec:fourier-rectangle}

For a nonzero matrix
\(M\in k^{N\times N}\), consider the diagonal operator
\[
 C_M(e_x\otimes e_y)=M_{xy}e_x\otimes e_y.
\]
Its input legs are at \(A,B\), its output legs at \(A',B'\), and
its price is denoted \(P_M(A,B,A',B')\). The two occurrences of
each index agree on its support. At a rectangle of height \(L\)
and width \(W\), put both row legs on the left and both column
legs on the right. Abbreviate the price to \(P_M(L,W)\).
Write \(m=\log N\) and \(D=\sqrt{L^2+W^2}\).

Collapsing the height exposes \(M\) across two sites. Collapsing
the width exposes the diagonal matrix of its entries. Therefore
\begin{equation}
\label{eq:fourier-rectangle-endpoints}
 P_M(0,W)=W\log\operatorname{rank}M,\qquad
 P_M(L,0)=L\log|\operatorname{supp}M|.
\end{equation}
For the full rectangle, supply the row label to its two corners
and the center, and do the same with the column label. Each
triangle has semiperimeter \((L+D)/2\). A functional at the center
inserts \(M_{xy}\). Consequently
\begin{equation}
\label{eq:fourier-rectangle-upper}
 P_M(L,W)\le (L+D)m.
\end{equation}

\begin{theorem}[Exact rectangle price]
\label{thm:fourier-rectangle-price}
For \(N\ge1\) and \(L,W\ge0\), every nonzero \(N\)-square matrix
has price at most \((L+\sqrt{L^2+W^2})\log N\). Equality holds
for every full character table of order \(N\) invertible in \(k\).
More generally, equality holds for the supremum over any
family meeting the weighted-swap condition below.
\end{theorem}

For the lower bound see
\cite[Theorem~2.2, Lemma~2.3 and Proposition~2.4, pp.~8--10]{OpenAIFourier2026}.
A weighted swap sends \(e_x\otimes e_y\) to
\(w_{xy}e_y\otimes e_x\), with all \(w_{xy}\ne0\).
Two phases are composed with separate linear maps on the registers
before, between and after them. If a fixed weighted swap belongs
to the closure of such compositions with first phase \(C_M\),
\(M\in\mathcal A\), and arbitrary second phase, then
\begin{equation}\label{eq:fourier-four-distances}
 \sup_{M\in\mathcal A}P_M(A,B,A',B')
 \ge \tfrac m2(|A-A'|+|B-B'|+|A-B'|+|B-A'|).
\end{equation}
This is a supremum bound. A maximizing matrix need not work at
different positions. Its proof lifts a supporting functional
through the two phases by Hahn--Banach
\cite[Exercise~18 and preceding extension argument]{Tao2009HahnBanachRead}.
The two meeting wires force the extremal directions.

A character table alone supplies both phases. In a Fourier basis
each implements a controlled translation, so the two and a negation
give \((x,y)\mapsto(x,x+y)\mapsto(-y,x+y)\mapsto(y,x+y)\).
The last output still contains a translation by \(y\). Diagonalize
that translation on the second output and undo the corresponding
basis change on the first input. What remains is a weighted swap.
Thus the singleton family attains the upper bound. The same
four-distance comparison for convex quadrilaterals appears in
\cite[Remark~2.5, p.~11]{OpenAIFourier2026}.

A permutation matrix has price \((L+W)m\), because its four-leg
tensor is a single common label after separate relabelings.
At unit width the excess for a character table is exactly
\begin{equation}
\label{eq:fourier-curvature-gap}
 \frac{L^2}{1+\sqrt{1+L^2}}\,m.
\end{equation}
Thus heights of order \(m^{-1/2}\) reveal a constant price gap
between two matrices of the same full rank.

\begin{remark}[Four sites in convex position]
\label{rem:fourier-convex-quadrilateral}
If the hull diagonals have lengths \(d_1,d_2\), then
\[
 P_{F_G}(A,B,A',B')
 =\frac m2\bigl(|A-A'|+|B-B'|+d_1+d_2\bigr).
\]
For the upper bound, supply each equal-index pair and the
intersection of the hull diagonals with a common label. The four
distances to that intersection sum to \(d_1+d_2\).
If the diagonals join unlike labels, exchange the two occurrences
of one label if necessary and apply
\eqref{eq:fourier-four-distances}. Such an exchange preserves
the tensor under the basis identification with its dual.
If the diagonals join like labels, their two equality wires
already carry the tensor up to nowhere-zero character weights.
Reweighting at their intersection preserves their full price.
These arguments give the matching lower bound in both cases.
\end{remark}

\subsection{Exact rank in the depth-two semiring}

Alman and Li encode the size of a synchronous depth-two circuit
by a rank in an ordered semiring
\cite[Sections~3.2 and~4, especially pp.~17--21]{AlmanLi2025Read}.
Two details of the field argument matter. Keeping the scalar
unit separate from the weight generators at one gives exact
rank at every positive power. For the asymptotic formula a
bound by power functions suffices, even when a spectral
functional takes different growth rates on different primes.

For a finite matrix \(A\) over a field consider all decompositions
\(A=\sum_i u_iv_i^{\mathsf T}\) with zero terms omitted.
Put \(p_i=\operatorname{nnz}(u_i)\), \(q_i=\operatorname{nnz}(v_i)\),
where \(\operatorname{nnz}\) counts nonzero entries. Define
\[
 S(A)=\min\sum_i(p_i+q_i),\qquad
 S_\alpha(A)=\inf\sum_i p_i^\alpha q_i^{1-\alpha}
 \quad(0\le\alpha\le1).
\]
Write \(\sigma(M)\), \(\sigma_\alpha(M)\) for the limits of the
\(k\)-th roots of these two costs on \(M^{\otimes k}\).
Tensoring decompositions multiplies the two support sizes
separately. Since \(pp'+qq'\le(p+q)(p'+q')\), both cost sequences
are submultiplicative. Thus the limits exist by subadditivity
of their logarithms when \(M\ne0\). For \(M=0\) the empty
decomposition gives zero for both costs and both limits.

Take the commutative monoid generated by \(X\) and two families
\(n^{(1)},n^{(2)}\) for \(n=1,2,\ldots\), subject only to
\[
 n^{(j)}m^{(j)}=(nm)^{(j)}\qquad(j=1,2).
\]
A monomial consists of \(X^k\), \(k\ge0\), and at most one
member of each family. In particular \(1^{(j)}\) is idempotent
and distinct from the empty monomial \(1=X^0\).
Take formal finite sums of monomials with nonnegative integer
coefficients. The preorder is the least one preserved by addition
and multiplication containing
\[
 \begin{gathered}
  0\le a\quad\text{for all }a,\qquad
  1\le X,\qquad 1\le n^{(1)},\qquad 1\le m^{(2)},\\
  X^k\le\sum_i p_i^{(1)}q_i^{(2)}
      \quad\text{for every decomposition of }M^{\otimes k},\\
  n^{(1)}m^{(2)}\le n+m .
 \end{gathered}
\]
Thus the cost relation pairs one generator of each kind
as in \cite[Lemma~4.1 and Theorem~4.1]{AlmanLi2025Read}.
No order on the weight generators
is imposed by the numerical order of their subscripts.

\begin{proposition}[Depth-two rank and asymptotic duality over a field]
\label{prop:fourier-depth-two-spectrum-repair}
For \(M\ne0\) this is a Strassen preorder. Its rank
\(R(a)=\min\{n\in\mathbb Z_{\ge0}:a\le n\}\) is additive
on formal sums and satisfies
\[
 R(X^k)=S(M^{\otimes k})\qquad(k\ge1).
\]
Every monotone unital semiring homomorphism
\(\phi\) to \(\mathbb R_{\ge0}\) admits an \(\alpha\in[0,1]\)
such that
\[
 \phi(n^{(1)})\phi(m^{(2)})
 \le n^\alpha m^{1-\alpha}\qquad(n,m\ge1).
\]
Consequently \(\sigma(M)=\sup_{\alpha\in[0,1]}\sigma_\alpha(M)\).
\end{proposition}

The case \(M=0\) of the last equality was settled above.
In that case the empty decomposition would give \(1\le X\le0\),
so we exclude it from the preorder argument.

\paragraph{Proof outline.}
A weighted support cost is monotone in every monomial context.
It charges two for the scalar unit. Changing just that value
to one preserves every comparison and gives the exact rank.
For a spectrum point, balancing powers of arbitrary \(n\) and
\(m\) bounds the sum of the two maximal growth exponents by one.

\begin{proof}
For positive integers \(a,b\), put
\[
 c_k(a,b)=\min_{M^{\otimes k}=\sum_i u_iv_i^{\mathsf T}}
 \sum_i\bigl(a\operatorname{nnz}(u_i)
             +b\operatorname{nnz}(v_i)\bigr),
 \qquad k\in\mathbb Z_{\ge0}.
\]
Here \(M^{\otimes0}=[1]\), zero summands are removed, and missing
weight families have numerical weight one. A matrix unit
decomposition gives a finite cost, and the possible costs are
positive integers. Assign \(c_k(a,b)\) to the monomial with
those weights and exponent \(k\), and extend additively.
This is the weighted cost \(r_M\) of
\cite[pp.~18--19]{AlmanLi2025Read}. Since \(c_0(a,b)=a+b\),
we have \(r_M(1)=2\) and \(r_M(n)=2n\).

We check monotonicity in every monomial context. Increasing either
positive integer weight increases the cost. A nonzero entry of \(M\)
gives a submatrix of \(M^{\otimes(k+1)}\) that is a nonzero scalar
multiple of \(M^{\otimes k}\). Restriction and rescaling do not
increase either support size. Thus \(c_k(a,b)\le c_{k+1}(a,b)\),
as required by \(1\le X\).

For a fixed decomposition \(M^{\otimes l}=\sum_i u_iv_i^{\mathsf T}\),
set \(p_i=\operatorname{nnz}(u_i)\) and
\(q_i=\operatorname{nnz}(v_i)\). For each \(i\), choose a minimizing
decomposition for \(c_k(ap_i,bq_i)\), tensor it with the \(i\)-th
summand, and concatenate all these decompositions. This gives
\[
 c_{k+l}(a,b)\le\sum_i c_k(ap_i,bq_i).
\]
Hence the decomposition relation is monotone even when each summand
uses its own minimizing decomposition. Finally, for positive
\(n,m\), a minimizing decomposition for \(c_k(a,b)\) gives
\[
 c_k(an,bm)\le(n+m)c_k(a,b).
\]
This proves monotonicity for the cross-family cost relation.
Additivity handles additive contexts and addition of nonnegative
elements. Every finite derivation of the generated preorder therefore
preserves \(r_M\).

The weighted cost alone would give only
\(S(M^{\otimes k})\le2R(X^k)\) for \(k\ge1\). To recover
the exact assertion of Lemma~4.3 of \cite{AlmanLi2025Read},
define an additive cost \(\widehat r\) on the same formal sums by
\[
 \widehat r(1)=1,\qquad
 \widehat r(s)=r_M(s)\quad\text{for every monomial }s\ne1.
\]
We check that the change preserves monotonicity. Multiplication
cannot erase a weight or a positive exponent of \(X\). Thus in
any monomial context the right side of a lower bound with left
side \(1\), or of a decomposition relation, has unchanged cost.
The left side can only get cheaper. Nonnegativity is automatic.
For the cross-family relation multiplied by a monomial \(s\ne1\),
both costs are unchanged. In the remaining context \(s=1\),
\[
 \widehat r(n^{(1)}m^{(2)})=c_0(n,m)=n+m=\widehat r(n+m).
\]
By additivity these checks cover general multipliers and
additive contexts, hence the whole preorder.

Every nonzero element dominates one. Every monomial \(s\)
satisfies \(s\le\widehat r(s)\). Indeed this is equality for
\(s=1\). For any other monomial, multiply a decomposition
relation minimizing \(c_k(a,b)\) by the weights present in
\(s\), then use the cross-family bound term by term. Adding
gives \(a\le\widehat r(a)\) for every formal sum \(a\). Hence
\(a\le\widehat r(a)b\) whenever \(b\ne0\). Natural constants
have their usual order since \(\widehat r\) fixes them and
adding a nonnegative constant can only increase an element.
This proves the Strassen preorder conditions. Finally
\(a\le n\) implies \(\widehat r(a)\le n\), so in fact
\(R(a)=\widehat r(a)\) for every element. This proves
additivity of rank on formal sums. For \(X^k\) with
\(k\ge1\) this is \(c_k(1,1)=S(M^{\otimes k})\).

Now let \(\phi\) be a spectral functional and set
\(f(n)=\phi(n^{(1)})\), \(g(m)=\phi(m^{(2)})\).
They are multiplicative and take values in \([1,\infty)\). Their values at one equal
one, since the corresponding generators are idempotent and their
positive images are idempotent real numbers. The cost relation says
\(f(n)g(m)\le n+m\). Applying this to \(n^j,1\) and letting
\(j\to\infty\) gives \(f(n)\le n\). Similarly \(g(m)\le m\).
Define
\[
 \alpha=\sup_{n\ge2}\frac{\ln f(n)}{\ln n},\qquad
 \beta =\sup_{m\ge2}\frac{\ln g(m)}{\ln m}.
\]
Both lie in \([0,1]\). For fixed \(n,m\ge2\), let
\(l_j=\lfloor j\ln n/\ln m\rfloor\). Then
\[
 f(n)^jg(m)^{l_j}\le n^j+m^{l_j}\le2n^j.
\]
Take natural logarithms, divide by \(j\ln n\), and let
\(j\to\infty\). The result is
\(\ln f(n)/\ln n+\ln g(m)/\ln m\le1\).
Taking the two independent suprema gives \(\alpha+\beta\le1\),
and hence the stated domination, including the cases \(n=1\) or
\(m=1\).

For every rank-one decomposition of \(M^{\otimes k}\), its defining
preorder relation now gives
\[
 \phi(X)^k\le\sum_i f(p_i)g(q_i)
 \le\sum_i p_i^\alpha q_i^{1-\alpha}.
\]
Taking the infimum over decompositions and then \(k\)-th roots and
limits yields \(\phi(X)\le\sigma_\alpha(M)\).
Strassen's spectral duality, in the exact form cited in
\cite[Theorem~3.6]{AlmanLi2025Read}, gives
\(\sigma(M)=\lim_kR(X^k)^{1/k}=\sup_\phi\phi(X)\).
Thus \(\sigma(M)\le\sup_\alpha\sigma_\alpha(M)\).
The reverse inequality follows directly from
\(p^\alpha q^{1-\alpha}\le\alpha p+(1-\alpha)q\le p+q\),
with the endpoints included. This finishes the field-case argument.
\end{proof}

The upper envelope by power functions need not describe the
individual points. For \(M=[1]\), the assignments
\[
 \phi(X)=1,\qquad \phi(n^{(1)})=2^{v_2(n)},
 \qquad \phi(m^{(2)})=1
\]
extend additively and multiplicatively to a spectral functional.
Indeed the lower bounds hold, every decomposition of \([1]\) has at least
one nonzero summand, and \(2^{v_2(n)}\le n\le n+m\).
A power \(n^\alpha\) taking value two at \(n=2\) would
take value three at \(n=3\). Our first family takes value one
there. This illustrates the difference between domination and
equality on a family of generators.

\section{A lower bound with feedback, rank errors and sparse errors}
\label{sec:fourier-lower}

The lower bound of \cite[Section~3]{OpenAIFourier2026} tests the
input and output lists together. Its two reductions serve different
purposes. A row quotient distributes a global rank loss among the
independent transforms, while a time expansion converts the number
of feedback states into such a rank loss.

\begin{theorem}[Joint-border robust lower bound]
\label{thm:fourier-robust}
Let \(G_1,\ldots,G_J\) be finite abelian groups of a common order
\(N\ge2\), split over \(K\), with \(N\) invertible in \(K\).
Choose the forward or inverse transform separately in each block,
and let \(T\) be their direct sum, of order \(h=JN\).
There are absolute constants \(c,\beta,\eta>0\) such that
\[
 T\in\overline{\left\{
 M+B+Z:\ M\in\mathcal C_s(h),\
 \operatorname{rank}B\le\beta h,\
 |\operatorname{supp}Z|\le
       \eta h\,2^{\sqrt{\log N}/8}\right\}}
 \quad\Longrightarrow\quad
 s\ge c h\sqrt{\log N}.
\]
The closure is taken over \(\overline K\) after forming the sums.
Both errors may couple all blocks.
\end{theorem}

This is \cite[Theorem~1.2, p.~2 and Section~3.4, pp.~14--15]{OpenAIFourier2026}.
The numerical comparison is useful because the factor \(J\)
depends on the order in which the losses are counted.

\paragraph{One rank loss for all blocks.}
For a matrix \(U\) with columns \(u_j\), place the first leg
of \(\sum_j u_j\otimes e_j\otimes e_j\) at the center of a
rectangle of width one and height \(L=3/\sqrt m\), \(m=\log N\).
Put the other two legs at the left corners. Denote the spectral
value on this triangle by \(V(U)\), and let
\(p=2L/(L+\sqrt{1+L^2})\). The three inputs from
\cite[Lemmas~3.1--3.3, pp.~11--14]{OpenAIFourier2026} are as follows.
\begin{enumerate}
\item For \(\varepsilon=2^{-100}\), every symmetric character
table \(H\) and square \(Q\) of rank at least \((1-\varepsilon)N\)
satisfy \(V(Q[I_N\ H])\ge1.8 N\) for all sufficiently large \(N\).
The test pairs two lists by ordinary transpose and uses the
character price of the off-diagonal blocks.
\item If a block sum \(\bigoplus_i U_i\) with \(h'\) rows lies
in the closure of sums of a matrix of rank at most \(r<h'\)
and one with at most \(T'\) nonzeros, there are square row maps
\(Q_i\) with total rank deficiency at most \(r\) and
\(\sum_i V(Q_i U_i)\le h'(T'/h')^p\). One annihilator removes
the global rank part. Projectivity of the Grassmannian
\cite[Appendix~A.75--A.76, p.~587]{Milne2022AlgebraicGroups}
preserves its existence on the border. Block elimination then
separates the lists.
\item For \(M\in\mathcal C_s(h)\) and \(d\ge1\),
\(I_d\otimes M\) lies in the closure of a rank-\(\le s\)
matrix plus one with at most \(d2^{d-1}\) nonzeros per row.
A rank-one change makes the time shift nilpotent, costing one
rank per state. For \(d=1\) the changed shift is zero, so state
readouts vanish and direct input readouts have at most one entry.
See also \cite[Sections~5--6]{FiniteFourier}.
\end{enumerate}

Apply the third statement, transpose and adjoin identity columns.
For \(d=\lceil\sqrt m/8\rceil\) the second statement now has
\[
 h'=dh,\quad r\le s+d\beta h,\qquad
 T'/h'\le 1+d2^{d-1}+\eta 2^{\sqrt m/8}.
\]
All three terms of the joint approximation are transformed together.
If \(\beta=\varepsilon/400\) and \(s\le\varepsilon h'/400\),
at least \(199/200\) of the \(Jd\) blocks lose at most
\(\varepsilon N\) dimensions. Thus the first two statements
would force \(1.8(199/200)\le(T'/h')^p\), whereas the limsup
is at most \(2^{3/4}\) since \(p\sqrt m\to6\). The two disjoint
Vandermonde column sets in
\cite[Section~3.4, p.~15]{OpenAIFourier2026} give the uniform linear
bound for bounded \(N\) after decreasing \(\eta\).
Taking both corrections zero gives the field lower bound in
Theorem~\ref{thm:fourier-main}.

For comparison, Tomar \cite[Lemma~5.3 and Theorem~5.4,
pp.~42--44]{TomarInnerV4} gives the same three budgets for
blocks that are Kronecker products of \(2\)-by-\(2\) matrices
with nonzero entries and determinant, under the spectral
hypothesis stated there. The factors may vary across and within
blocks. In that proof a diagonal rescaling makes each factor
symmetric, and a new estimate for the two lists replaces the
character-table input in the first step.

\section{Integral prediction and exact spectral repair}
\label{sec:fourier-repair}

The upper bound uses the following finite construction from
\cite[Section~4]{OpenAIFourier2026}. Fix a prime \(\ell\), a
primitive complex \(\ell\)-th root \(\zeta\), and
\(R_\ell=\mathbb Z[1/\ell,\zeta]\). Arrays take values in a
commutative \(R_\ell\)-algebra. Suppose one invertible map
\(\mathcal S\) simultaneously diagonalizes commuting operators
\(Q_1,\ldots,Q_m\). At frequency \(\nu\), their multipliers
are the known values \(\zeta^{k_j(\nu)}\). We wish to apply
\(F=\prod_jQ_j\) to independent arrays.

For a batch of \(W\) rows, a pencil stage has the form
\begin{equation}
\label{eq:fourier-pencil}
 A_0\otimes I+
 \sum_{j=1}^m\sum_{a=1}^{\ell-1}A_{ja}\otimes Q_j^a,
 \qquad A_0,A_{ja}\in\operatorname{Mat}_{W\times W}.
\end{equation}
Pointwise row maps act at one ordinary array index.
A spectral table on \(h\) rows makes \(h\) forward
\(\mathcal S\)-conversions, applies a prescribed \(h\)-square
matrix at each frequency, and makes \(h\) inverse conversions.
The table matrices may depend on the known exponent tuple.

\begin{theorem}[Simultaneous exact repair]
\label{thm:fourier-spectral-repair}
For every \(m\ge2\), there are a positive width \(W\) and a
finite free cyclotomic extension of \(R_\ell\), depending only
on \(\ell,m\), over which \(F\) on \(W\) independent rows is
computed with
\(O_\ell(\sqrt{m\log(2m)})\) pencil stages, pointwise maps,
and one spectral table on \(2s\) rows, where
\(s\le W/(2m^3)\).
There are at most \(4s\) full row conversions. The row maps
and finite list of spectral matrices are effectively
constructible from \(\ell,m\) and the exponent tuples.
The identities survive every base change from \(R_\ell\)
along the indicated finite free extension.
\end{theorem}

This is \cite[Theorem~4.1 and Lemmas~4.2--4.4, pp.~16--19]{OpenAIFourier2026}.
We give the identities underlying the use of this result over
coefficient rings and on tapes.

\paragraph{Integral prediction.}
Give equal numbers of rows all possible shifts
\(\gamma\in\mathbb F_\ell^m\). At a given frequency put
\(b_j=(k_j+\gamma_j)\bmod\ell\) in \(\{0,\ldots,\ell-1\}\)
and \(c=\sum_j b_j\). The desired multiplier is
\(z=\zeta^{c-\sum_j\gamma_j}\).
Hoeffding's inequality \cite[Theorem~2]{hoeffding} gives a window
\([u,v]\) of width \(D=O_\ell(\sqrt{m\log(2m)})\) missing at most
a fraction \(1/(2m^3)\) of the rows. On this window
\[
 z=\zeta^{u-\sum_j\gamma_j}\sum_{h=0}^D(\zeta-1)^h
 [T^h]\left((1+T)^{-u}\prod_j(1+T)^{b_j}\right).
\]
The coefficient of \(T^h\) uses at most \(h\) nonconstant factors.
Every function of \(b_j\) can be expanded in powers of the query
multiplier by Fourier inversion. Even when \(u<0\), the displayed
polynomial in those powers needs no factorial inverses.

\paragraph{Evaluating and repairing.}
For a power \(b\ge\max(2,D)\) of \(\ell\), the matrix identity
\(L^b=P I\) evaluates the predictor \(P\) using an affine pencil.
To see both the width and the scalar hypotheses, use the cyclic
construction of Childs \cite{childs} and the binomial identity
of Potter \cite{potter,HoltzMehrmannSchneider2004}. Compare
\cite[Theorem~2.1, pp.~133--136]{ulrichcomplexity}.
Expand \(P\) as a sum of \(r\) products of \(b\) affine forms
in the individual query powers, padding by ones. Take the least
allowed \(b\), so \(b=O_\ell(1+D)\). In the cyclotomic extension
adjoin a primitive \(b\)-th root \(\xi\). On coordinates
\(i\in\mathbb Z/b\) put \(A e_i=\xi^i e_i\) and
\(B_j e_i=f_{ji}e_{i+1}\) for the forms in product \(j\).
Then \(AB_j=\xi B_j A\), and
\[
  L=\sum_{j=1}^r A^{\otimes(j-1)}\otimes B_j
                          \otimes I^{\otimes(r-j)}
        \quad\text{has size }b^r .
\]
Later summands commute past earlier ones with multiplier \(\xi\).
Raising to the \(b\)-th power kills every mixed term by successive
application of the two-term identity, since the intermediate
Gaussian binomial coefficients vanish at \(\xi\). This polynomial
identity in the cyclotomic ring survives arbitrary base change.
Now \(A^b=I\) and \(B_j^b=(\prod_i f_{ji})I\), proving the claim.
Use equally many rows for each shift by padding to a common \(r\)
with zero products. The resulting block diagonal pencil acts on
all \(W\) independent rows in the same \(b\) stages.

For a fixed frequency let \(p_i\) be the predicted multipliers
and \(J\) the exceptional set. Choose a Reed--Solomon check matrix
\(H\) of \(s\) rows on \(W\) nodes with pairwise unit differences
\cite{reedsolomon}. One may adjoin a primitive \(\ell^t\)-th
root for sufficiently large \(t\), choosing \(W\) distinct powers.
The first \(|J|\) rows of \(H_J\) give an invertible Vandermonde
matrix. Thus \(H\widehat{PX}-zH\widehat X\) determines the error
\(e_i=(p_i-z)\widehat X_i\) on \(J\).
Set \(g(y)=y-\ell^{-1}y(y^\ell-1)\). Then
\(g(y)-z=(y-z)^2 D_z(y)\) since \(g(z)=z\) and \(g'(z)=0\).
Use the transpose of the same inverse to choose \(a\) with
\((H^{\mathsf T}a)_i=D_z(p_i)e_i\) for \(i\in J\).
The table returns \(a,za\). After inversion and the fixed lift
\(H^{\mathsf T}\), these give \(Z,FZ\) with
\(\widehat Z=H^{\mathsf T}a\). The output \(g(P)X-PZ+FZ\)
has error
\[
 (p_i-z)(D_z(p_i)e_i-\widehat Z_i)=0 .
\]
On \(J\) the second factor vanishes, and elsewhere the first
does. Thus the set \(J\) may vary with frequency while all
conversions use the same \(2s\) rows in each direction.

\begin{corollary}[Repairing disjoint address swaps]
\label{cor:fourier-swap-repair}
Fix an odd prime \(p\), a finite commutative ring \(K\)
of characteristic \(p\), and an integer \(m\ge1\).
Let \(Q_1,\ldots,Q_m\) swap
disjoint pairs of address fields, each pair having equal
lengths. For some fixed batch width \(W\), their product
on \(W\) independent arrays is computed with
\(O(\sqrt{m\log(2m)})\) stages
\(A_0\otimes I+\sum_jA_j\otimes Q_j\), and one
spectral table on \(2s\le W/m^3\) rows.
Each forward or inverse row conversion uses at most
\(m\) individual swaps and address-dependent pointwise maps.
\end{corollary}

\begin{proof}
For \(m\ge2\) this is \cite[Corollary~4.5, p.~19]{OpenAIFourier2026}.
For \(m=1\), take \(W=1\), \(s=0\), and apply \(Q_1\)
as one pencil stage. Assume henceforth that \(m\ge2\).
Use \(\ell=2\), \(\zeta=-1\).
On each two-point orbit of a swap, store sum and
difference in a fixed address-determined order. Keep
fixed points unchanged. The eigenvalues are \(1,-1\),
and the inverse uses \(1/2\). The changes commute
because the swapped pairs are disjoint, and one
swapped copy plus pointwise operations implements
each change. The eigenvalue tuple determines the table.

Base change in the theorem gives the finite free
\(K\)-algebra
\(K'=K[Y]/(Y^{2^{t-1}}+1)\), of rank \(d=2^{t-1}\).
Pack \(d\) independent base-ring rows into one row
over \(K'\). Every prescribed scalar becomes a fixed
\(K\)-linear map on its basis components, while
swaps and frequency conversions act componentwise.
Expanding the program multiplies both widths by \(d\),
preserves the number of stages, and returns the swap
product on every original row.
\end{proof}

\section{Sharing Fourier calls on a fixed prime radix}
\label{sec:fourier-prime-radix}

Let \(D_\ell=(\zeta^{xy})_{x,y\in\mathbb F_\ell}\), with
coefficient ring \(R_\ell=\mathbb Z[1/\ell,\zeta]\).
The construction of \cite[Section~5]{OpenAIFourier2026}
uses the repair theorem to replace a product of many commuting
queries by few stages. Without a separate routing construction
each stage would still pay for every query.
The intersection representations draw on Frankl and Wilson,
Alon and OpenAI \cite{FranklWilson1981,Alon1998,Tape}.
For related uses of low rank in index coding see
\cite{BarYossefBirkJayramKol2006,LubetzkyStav2009}.
Here a matrix over \(\mathbb F_\ell\) selects directions,
while another over \(\mathbb Z[1/\ell]\) weights rectangles.
The two matrices have to work together even when the final
coefficient field has characteristic different from \(\ell\).
In a binomial expansion of an intersection polynomial
\cite[(25)--(26), pp.~361--362]{FranklWilson1981},
the index \(j=0\) contributes the constant term, a matrix of
rank at most one.

\begin{theorem}[Prime-radix transforms]
\label{thm:fourier-prime-radix}
For every prime \(\ell\), every \(\alpha>1/2\),
and every integer \(k\ge0\),
\(D_\ell^{\otimes k}\) has effectively constructible
\(R_\ell\)-linear circuits of size
\[
 O_{\ell,\alpha}\bigl(\ell^k(1+k)^\alpha\bigr).
\]
The same bound counts ring operations, including prescribed
scalar multiplications, and address operations on
\(O(1+k)\)-bit words. Integer arithmetic, comparison, lookup,
and digit extraction on such a word have unit cost.
For fixed \(\ell,\alpha\), control depends only on \(k\).
All coefficient identities survive every homomorphism
from \(R_\ell\).
\end{theorem}

\paragraph{Proof outline.}
Build one finite template on \(A\) axes, each of length
\(\ell^f\). It transforms \(W\) arrays with fewer than
\(WA^\theta\) one-axis calls, for some \(1/2<\theta\le\alpha\).
An intersection matrix over the address field chooses
orthogonal directions, while a second, integral matrix
decomposes the identity on routing labels. Orthogonal
rectangles share their endpoint transforms across all
queries. After this finite saving is fixed, inactive
digits of a single large input supply the independent
rows needed by the template.

\subsection{The finite template and the strict saving}

We use \cite[Theorem~5.1 and Sections~5.1--5.4, pp.~20--24]{OpenAIFourier2026}.
For every \(1/2<\theta\le\alpha\) this construction fixes
integers \(A,W,\sigma\) such that, for every \(f\ge1\), the
transform on \(W\) arrays of \(A\) axes of \(\ell^f\) entries
each requires \(\sigma\) calls transforming one axis at every
choice of the other coordinates, and a fixed number of linear
passes on the arrays. The essential inequality is
\begin{equation}\label{eq:fourier-template-saving}
 \sigma/W<A^\theta .
\end{equation}
We record the two counts used in Chapter~IV.

Use \(m\equiv1\bmod\ell\) distinguished axes and \(D-1\)
auxiliary axes in each half, so \(A=2(m+D-1)\). In the
Fourier basis the \(j\)-th query has multiplier
\[
 \zeta^{\sum_{c=1}^f(X_{c,j}Z_{c,j}
           +\sum_{i=m+1}^{m+D-1}X_{c,i}Z_{c,i})},
\]
where \(X_c,Z_c\) are the two halves of digit column \(c\).
In the product every auxiliary term is counted \(m\) times,
hence once in the exponent field. Inverting the Fourier basis
therefore gives a transform up to phases, permutation and scaling.

To share the calls, take labels \(v,w\in\{0,\ldots,q-1\}^L\),
where \(q\) is a power of two and \(L\) is fixed. With Hamming
distance \(\Delta\), the form \(1-\Delta(v,w)^{\ell-1}\)
over \(\mathbb F_\ell\) is a Gram matrix of unit vectors \(d_v\)
in dimension \(D=O_{\ell,L}(q^{\ell-1})\), after dividing out
its radical. In contrast, the weights of the identity decomposition
on the labels belong to \(\mathbb Z[1/\ell]\). With
\(t=\lfloor L/\ell\rfloor\) they use
\[
 p(k)=\prod_{h=1}^t(1-k/(\ell h)).
\]
For a prime \(b\ne\ell\), at least \(\lfloor t/b^i\rfloor\)
of the factors \(\ell h-k\) are divisible by \(b^i\), so no
\(b\)-denominator survives. Expand \(p(\Delta)\) in the basis
\(\binom{L-\Delta}{j}\) for \(0\le j\le t\). These terms require
\(O_L(q^t)\) rectangles by imposing specified matches.
Cancel its off-diagonal entries by partitioning differing coordinates
according to their first differing bits. Each label occurs in
\(O_L((1+\log q)^L)\) such rectangles. Since
\(p(\ell)=\cdots=p(t\ell)=0\), every nonzero cancellation is
between orthogonal directions.

Run an independent copy of the pencil at each label \(v\).
In both halves identify coordinate \(j\) and the auxiliary
coordinates with the space of the form. Use dual bases starting
with \(d_v\), fixed independently of \(j\). For power
\(a\in\mathbb F_\ell^\times\), Fourier inversion first in \(Z\)
and then in \(X\) gives the common kernel per column
\[
 K_a(s,t';x,y)=\ell^{-D}\zeta^{\langle x-s,t'-y\rangle/a}.
\]
Indeed the \(Z\)-sum forces \(aX=t'-y\). All unused digits
pass through unchanged. From \(v\) to \(w\) the input and output
basis changes depend on \(v,w,j\), but are the same in every
rectangle containing this pair. The weights therefore cancel
all transfers with \(v\ne w\) and give the desired query on
the diagonal.

For a cancellation rectangle, let \(H\) be the span of the destination
directions. Use a splitting \(H\oplus C\) at input and its
paired dual at output. The cross terms in the exponent are
\[
 (x_H\cdot t'_1+y_H\cdot s_1)/a
       +(x_C\cdot t'_2+y_C\cdot s_2)/a .
\]
Thus one sums along \(H\) at the source and, in the transposed
kernel, along \(H^\perp\) at the destination. Both operations
use only auxiliary directions, since \(H\subset d_v^\perp\) and
\(H^\perp\subset d_w^\perp\). Changing a coset representative
only scales a Fourier coefficient by a character. The remaining
phase at either end factors into an auxiliary phase and a phase
in coordinate \(j\), constant on each such coset. Hence all
\(j\)-dependent phases and row combinations can be placed between
the endpoint transforms, which are shared by all \(m\) queries.
The respective counts are
\(2\dim H\) and \(2(D-\dim H)\), even if the form on \(H\)
is degenerate. For the other rectangles use \(2D\) calls per
query power and rectangle. The cost per row of one pencil is
therefore bounded by
\[
 C_{\ell,L}D\bigl((1+\log q)^L+m q^{-(L-t)}\bigr).
\]
Take \(L\) large with \((\ell-1)/(L-t)<\min(1,\theta-1/2)\)
and \(q\) within a factor two of \(m^{1/(L-t)}\). Multiplying
by the stage count in Theorem~\ref{thm:fourier-spectral-repair}
and adding \(O_\ell(A/m^3)\) calls per row for the conversions
gives \(o(A^\theta)\). Fix \(m\) sufficiently large. Expanding
a free coefficient basis multiplies the width and call count
by the same rank, giving \eqref{eq:fourier-template-saving}.

\subsection{Recursion on one array and its address cost}

Choose a fixed \(r\) so that
\(b=(\sigma/W)(1+W/\ell^r)<A^\theta\).
For a \(k\)-digit array take
\(f=\lfloor(k-r)/A\rfloor>0\). The \(k-Af\)
inactive digits provide independent input rows.
Group them into batches of \(W\), padding the last.
The padding factor is at most
\[
 \frac{\lceil\ell^{k-Af}/W\rceil W}{\ell^{k-Af}}
 \le1+W/\ell^r.
\]
There remain fewer than \(r+A\) digit transforms,
which are handled directly. Each call applies the
single-array algorithm to its fibers. Thus work
divided by \(\ell^k\) satisfies
\[
 T(k)\le C+bT(f).
\]
Use direct transforms at bounded \(k\).
The ratio \(b(1+f)^\theta/(1+k)^\theta\) tends to
\(b/A^\theta<1\), so induction proves
\(T(k)=O((1+k)^\theta)\).

For the asserted address model, store columns in
positional layout. Each coordinate change applies a
fixed linear map to every column. Each permutation
of axes or change of fiber stride has fixed positional
weights. Enumerate column prefixes, extending both
the original and transformed addresses by one digit
tuple at a time. There are a fixed number of children
per prefix and \(O(\ell^{Af})\) prefixes.
Accumulate phase and query exponents modulo \(\ell\)
along the same traversal. Their final values choose
the prescribed repair table. Fixed ring constants
have fixed expressions in \(\zeta,1/\ell\).
Normalization powers depending on \(f\) need only
\(O(1+\log f)\) ring operations. Packing and unpacking
use a fixed number of such traversals.
Thus local address work is linear in volume, with
polynomial setup in the local exponent absorbed by
that volume. All addresses fit \(O(1+k)\)-bit words,
since storage and circuit size are polynomial in
\(\ell^k\). This proves the theorem with its stated
uniformity and specialization scope.

\section{Binary layout and numerical stability}
\label{sec:fourier-binary}

The binary form of the finite template is useful when some address
bits carry other data. Its exact layout and stability conclusions
are those of \cite[Section~5.5]{OpenAIFourier2026}. Stability here
uses the usual Euclidean norm over \(\mathbb R\) or \(\mathbb C\).

\begin{proposition}[Binary implementations]
\label{prop:fourier-binary-template}
Fix \(\theta>1/2\) and a radix-two template with
\(\sigma/W<A^\theta\).
\begin{enumerate}
\item On \(Af\) bits, its work outside recursive calls consists
of pointwise maps on a fixed number of row entries, row
rewirings, and invertible \(\mathbb F_2\)-linear reindexings
of the \(A\) bits in each column. Coefficients come from a
fixed finite dyadic list and signed powers of two whose
exponents have magnitude \(O(f+1)\).
Each call transforms one \(f\)-bit axis at every choice
of the other bits. If an axis consists of \(f\) consecutive
blocks of \(K\) bits, the template may use any fixed
offset \(0\le\rho<K\), leaving every other bit's address
unchanged.
\item For even \(k\), the normalized transform
\(2^{-k/2}D_2^{\otimes k}\) has a uniform dyadic circuit
of size \(O_\theta(2^k(1+k)^\theta)\), with a fixed
finite coefficient list outside recursive calls.
There are constants \(B,C,c>0\), depending only on
the template, such that multiplying each gate value
by \(1+\delta_g\), with
\(|\delta_g|\le u\le c(1+k)^{-B}\), changes the
computed map in Euclidean operator norm by at most
\(Cu(1+k)^B\).
\end{enumerate}
\end{proposition}

For the proof see
\cite[Proposition~5.2, pp.~25--26]{OpenAIFourier2026}.
On selected address bits an elementary update is
\(y_{\rho+iK}\leftarrow y_{\rho+iK}+x_{\rho+iK}\) in
\(\mathbb F_2\), for \(0\le i<f\). Such additions generate
all binary column changes. For even \(k\) choose the largest
even positive \(f\le(k-r)/A\) when it exists. Now all child
normalizations are dyadic. Each rectangular kernel acquires
\((2^{-f/2})^{2D}=2^{-Df}\) from its two endpoint counts
together. The two normalizations around a spectral table cancel.
Thus the remaining coefficients belong to a fixed finite dyadic
set. The Euclidean error of a direct sum of child transforms
is bounded by the largest child error. Telescoping the bounded
number of sequential stages gives \(e(k)\le C_0(u+e(f))\)
while \(e(f)\le1\). There are \(O(1+\log(1+k))\) levels, hence
the polynomial loss and the stated smallness requirement.

\begin{remark}[Odd normalized widths]
\label{rem:fourier-odd-width}
Over \(\mathbb Q(\sqrt2)\), remove one bit from an
odd-width transform, apply \(2^{-1/2}D_2\) to it,
and use the even-width circuit on the remaining
bits. This retains the size and polynomial error
bound after changing constants.
One may also normalize every call in a one-level
template for arbitrary \(f\), since its \(2D\) factors
still multiply to \(2^{-Df}\). The call count,
inactive-bit layout and column maps are unchanged,
and the remaining coefficients form a fixed finite
algebraic list. Their dyadic approximations to
\(p\) places can be computed in time polynomial
in \(p\), for example by bisection for the positive
root of \(2x^2=1\), followed by the fixed rational
operations defining the list.
\end{remark}

\section{Synchronized layers and restored workspace}
\label{sec:fourier-layers}

We next prevent a tensor product of many axis algorithms
from paying for a separate data pass on every axis.
The construction of \cite[Section~6]{OpenAIFourier2026}
uses monomial layers and tensor powers of the unit shear
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The prime-field entries of this shear allow all extension
coordinates to be processed independently. For earlier
generation and synchronization arguments see
\cite[Sections~2--3]{FiniteFourier}.

Over fields the estimate for \(U^{\otimes j}\) follows from
generation of \(\mathrm{GL}_4\) by monomial matrices and Fourier
blocks \cite[Lemma~6.1, pp.~26--27]{OpenAIFourier2026}.
In that proof the tangent spaces of conjugates of the diagonal
torus span the matrix space. Smoothness and openness
\cite[Appendix~A.69 and A.71, p.~586]{Milne2022AlgebraicGroups}
give a generating open set. We will need the integral form,
Lemma~\ref{lem:fourier-integral-shear}, which gives one circuit
of size \(O_\beta(2^j(1+j)^\beta)\) for every \(j\) and
\(\beta>1/2\) before any choice of field.

A word is a sequence of invertible layers over an
arbitrary commutative ring \(E\) with identity. A monomial
layer permutes coordinates and scales them by units. A shear layer partitions
them into blocks and applies \(U^{\otimes j}\)
on each block of size \(2^j\), with singleton
blocks fixed. Tensor products of monomial layers
are monomial. Tensor products of shear blocks
are shear blocks after permutation.
Assigning a monomial slot and a shear slot to
each step, with identities in unused slots,
therefore synchronizes any tensor product of
words of length at most \(D\) into length
\(O(D)\). Disjoint calls use the same schedule.
Inverse words also have length \(O(D)\), since
\(U^{-1}\) is diagonally conjugate to \(U\).

For a radix power \(s=\ell^j\), \(\ell=2,3\), take a root of
unity of order \(s\) with pairwise unit differences of powers.
Cooley--Tukey recursion \cite{CooleyTukey}, in the indexing of
\cite[Section~2, pp.~3--5]{JohnsonFrigo2008}, gives a word for
\(F_s\) of length \(O(1+\log s)\) on its own coordinates.
The small butterflies and their pivots over rings are displayed
in \eqref{eq:fourier-protected-butterflies}.

\subsection{A geometric Vandermonde factorization}

\begin{lemma}[Geometric Newton factorization]
\label{lem:fourier-newton}
Let \(V=V_a(q)=(q^{ij})_{0\le i,j<a}\) have nodes
whose pairwise differences are units in a commutative ring \(E\). There is a lower triangular
\(L\), diagonally equivalent to an invertible
triangular Toeplitz matrix, such that
\[
 V=L\Delta^{-1}L^{\mathsf T},
 \qquad \Delta=\operatorname{diag}(L_{ii}).
\]
Thus both \(V\) and \(V^{-1}\) are bounded products
of invertible diagonals and invertible triangular
Toeplitz factors.
\end{lemma}

\begin{proof}
This is the geometric Newton-basis factorization
of Bostan and Schost
\cite[Section~5, author pp.~21--27, Propositions~3--5 and Lemma~3]
{BostanSchost}. For related factorizations see
\cite{orucPhillips2000}, and for circuit implementations see
\cite{ExplicitFourier,FiniteFourier}. Kuznetsov
\cite[Theorem~1, pp.~774--776]{Kuznetsov2018}
gives the symmetric diagonal factorization over
\(\mathbb C\). The following formulas fix its
normalization over the arbitrary fields treated
by Bostan and Schost. For a nonzero ratio in a
field the distinct-node hypothesis reads \(q^i\ne1\) for
\(1\le i<a\) \cite[Propositions~3--4, author pp.~22--25]{BostanSchost}.
For \(a=1\) the matrix is the identity. For \(a=2\) one has
\(L=\left(\begin{smallmatrix}1&0\\1&q-1\end{smallmatrix}\right)\),
which gives the stated factorization even for nonunit \(q\).
For \(a\ge3\), the difference \(q^2-q\) being a unit implies that
\(q\) is a unit.

Put the power-basis coefficients of
\(\prod_{s<j}(X-q^s)\) in column \(j\) of a unit
upper triangular matrix \(P\). Then \(L=VP\)
is lower triangular. With
\(H_i=\prod_{k=1}^i(1-q^k)\) and \(H_0=1\),
\[
 L_{ij}=(-1)^j q^{\binom j2}\frac{H_i}{H_{i-j}}
 \quad(0\le j\le i<a).
\]
All \(H_i\) are units. Removing the row and
column diagonal factors leaves the Toeplitz
coefficients \(1/H_k\).
Now \(V=(L\Delta^{-1})\Delta P^{-1}\) is a
unit lower--diagonal--unit upper decomposition.
Symmetry and uniqueness of that decomposition
give \(P^{-1}=(L\Delta^{-1})^{\mathsf T}\).
An invertible triangular Toeplitz matrix is
multiplication by a unit modulo \(X^a\), whose
reciprocal gives another triangular Toeplitz
matrix. This proves the assertion about inverses.
\end{proof}

\subsection{Using scratch registers without erasing their data}

Writing \(T\oplus I\) requires the word to send
\((x,z)\) to \((Tx,z)\) for every initial scratch
value \(z\), including arbitrary nonzero data.
The restoration principle has earlier computational
forms in \cite{bennett1973,BuhrmanCleveKouckyLoffSpeelman2014,ExplicitFourier}.
Here the explicit commutator identities give the
linear word and its exact storage count.

\begin{lemma}[One factor with occupied workspace]
\label{lem:fourier-occupied-workspace}
Suppose \(2a\le b\le6a\), \(E\) contains a \(b\)-th root \(u\)
with pairwise unit differences among its first \(b\) powers,
and a length-\(D\)
word implements \(F_b\oplus I\) on at most \(Cb\)
registers. If \(T\) is an invertible triangular
Toeplitz matrix of side \(a\), a geometric evaluation
matrix as in Lemma~\ref{lem:fourier-newton}, or its inverse,
then a word of length \(O(D+1)\) implements \(T\oplus I\)
on \(O((C+1)a)\) registers, provided that each coefficient of
the added transvections below is a unit or a sum of two units
(zero coefficients may be omitted). The list requiring this
condition has length \(O(b)\), apart from the given Fourier word.
\end{lemma}

\paragraph{Proof outline.}
A circulant embedding gives an addition of a Toeplitz
image into a second array. A four-update identity
cancels the unknown contents of intermediate arrays.
Finally a diagonal commutator turns additions of
Toeplitz images into the desired invertible map
on one array while restoring the other.

\begin{proof}
For any Toeplitz \(A\) of side \(a\), write \(A=RLJ\),
where \(J\) pads to \(b\), \(R\) truncates to \(a\),
and \(L\) is circulant. Its \(2a-1\) diagonals
occupy distinct residues modulo \(b\).
To add \(Lx\) into \(y\), Fourier-transform both
arrays, add the source scaled by the diagonal
\(F_bLF_b^{-1}\), and undo both transforms.
Each diagonal entry used in this addition is a transvection
weight. A unit weight is realized by a diagonally conjugated
unit shear. A sum of two units uses two such shears. There are
at most \(b\) such weights per circulant. Padding and
truncation have additions made of disjoint shears.

For composable maps \(A_1,A_2\), perform
\[
 z\gets z+A_1x,\quad y\gets y+A_2z,\quad
 z\gets z-A_1x,\quad y\gets y-A_2z.
\]
The net effect is \(y\gets y+A_2A_1x\), with
\(z\) restored regardless of its initial value.
Applying this twice builds addition of \(RLJx\),
using a bounded number of the Fourier words and
\(O((C+1)b)\) registers.

For lower triangular \(T\), divide out its main
diagonal and write its action as multiplication
by \(h\in E[X]/(X^a)\), with \(h(0)=1\).
Solve \(f(uX)=h(X)f(X)\pmod{X^a}\), \(f(0)=1\),
coefficient by coefficient. At degree \(i\),
the multiplier of the new coefficient is
the unit \(u^i-1\), for \(1\le i<a\).
If \(S\) multiplies by \(f\) and
\(D_u=\operatorname{diag}(1,u,\ldots,u^{a-1})\),
then \(T=D_uSD_u^{-1}S^{-1}\).

Both \(S\) and \(S^{-1}\) are Toeplitz, so their
addition maps are available. The block identity
\[
 \begin{pmatrix}I&S\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\-S^{-1}&I\end{pmatrix}
 \begin{pmatrix}I&S\\0&I\end{pmatrix}
 \begin{pmatrix}0&-I\\I&0\end{pmatrix}
 =\operatorname{diag}(S,S^{-1})=:B
\]
implements \(B\) with restored auxiliary storage.
The commutator
\((D_u\oplus I)B(D_u^{-1}\oplus I)B^{-1}\)
is \(T\oplus I\). Restore the main diagonal.
Reversing coordinates handles upper triangular
matrices. There are only boundedly many Toeplitz additions. Apply the finitely many factors of
Lemma~\ref{lem:fourier-newton} for evaluation
or interpolation, reusing the same scratch.
\end{proof}

\begin{lemma}[Synchronizing axis operations]
\label{lem:fourier-axis-synchronization}
For each \(i\), let \(T_i\) act on \(a_i\ge2\)
coordinates, and suppose a word of length at most
\(D\) implements \(T_i\oplus I\) on at most
\(Ca_i\) registers. If \(B=\prod_i a_i\), a word
of length \(O_C(D+1)\) implements
\((\bigotimes_iT_i)\oplus I\) on \(O_C(B)\)
registers.
\end{lemma}

\begin{proof}
Enlarge \(C\) to at least one, put
\(m=\lceil C\rceil\), and
\(k=1+\lceil\log_2m\rceil\).
When there are at least \(k\) factors, partition
them into blocks of \(k\) through \(2k-1\) factors.
Within a block, an axis of length \(a\) has at
least \(2^{k-1}\ge m\) fibers. Partition these
fibers into groups of \(m\) through \(2m\).
Process one fiber in each group, borrowing
scratch from the others, then process the next.
The borrowed values are restored after each
call, even if they are previously computed
outputs. Thus \(O_C(1)\) calls handle an axis,
and \(O_C(1)\) axes handle the block using
exactly its data coordinates.
Synchronize the tensor product of the block
words to obtain length \(O_C(D+1)\).
With fewer than \(k\) factors, process the
bounded number of axes in sequence and provide
disjoint scratch for their parallel fiber calls
in \(O_C(B)\) additional registers.
\end{proof}

\subsection{Where the field argument uses division}
\label{sec:fourier-convolution}

Over fields, OpenAI
\cite[Theorem~7.1 and Lemmas~7.2--7.4, pp.~30--36]{OpenAIFourier2026}
prove an \(O_\alpha(n(1+\log n)^\alpha)\) bound for formal
multiplication, \(\alpha>1/2\), with a field-independent constant.
In positive characteristic the construction packs coefficients
into an extension and evaluates at roots of unity. In characteristic
zero it deforms several binomial algebras with one parameter.
The product of inputs of parameter degree below \(r\) has degree
at most \(2r-2+d\) if at most \(d\) binomial factors can wrap
once. This is why a short jet can recover the product at the other
endpoint. For antecedents on packing and smooth lengths see
\cite{harveyhoevenfinite,harveyhoevenconditional} and
\cite[Sections~4--5]{DvirLiu2020Read}. For inputs \(a,b\) the bilinear convention is
\(V((Ua)\odot(Ub))\), with coordinatewise product \(\odot\)
\cite[author p.~2]{CantorKaltofen}. The shifted-prime input of
\cite[Section~7.2, p.~31]{OpenAIFourier2026} uses
Bombieri--Vinogradov \cite[Theorem~17 and Exercise~24]{Tao2015BombieriVinogradovRead}.
The integral argument below separates the supports of several
lists instead.

\begin{lemma}[The one-orbit factor]\label{lem:fourier-prime-algebra}
For an odd prime \(p\) let \(m=p-1\). If a field \(E\) of
characteristic zero contains a primitive \(m\)-th root, then
\(E[X]/(X^p-1)\simeq E\times E[Y]/(Y^m-\lambda)\) for some
\(\lambda\in E^\times\). The coordinate map uses a transform of
length \(m\), unit scalings and a two-coordinate map with
determinant \(-p/m\).
\end{lemma}
\begin{proof}
This is \cite[Lemma~7.3, pp.~33--34]{OpenAIFourier2026}.
Order the nonzero indices by powers of a generator mod \(p\)
as in Rader's transform \cite{rader,BurrusFFTRaderRead}.
On the cyclotomic factor this gives the regular representation
of the cyclic group of order \(m\). A nonzero vector \(y\)
in a primitive eigenline has \(y^m\) invariant, hence scalar.
It is nonzero by reducedness. Thus \(y\) is a unit and its powers
span all eigenlines. The zeroth coefficient \(v_*\) and the sum
\(w_0\) of the nonzero-index coefficients give
\(v_*+w_0\) and \(v_*-w_0/m\) in the two scalar coordinates.
This last division prevents the same argument at two.
\end{proof}

The integral construction will also use polynomial shifts.
In characteristic zero the usual factorial convolution
\cite[Section~4, pp.~17--18]{BostanSchost} suffices.
With restricted denominators one must instead implement the
change of parameter using the available units. For deformation
and lifting of triangular systems see
\cite[Section~2.2, proof of Theorem~2]{triangularLMS} and
\cite[Section~4.2, Proposition~7]{homotopyBCHS}.

\section{One integer circuit for polynomial multiplication}
\label{sec:fourier-integral-convolution}

Fix the input length before any coefficient ring is chosen.
Theorem~\ref{thm:fourier-integral-convolution} constructs a
division-free circuit with integer constants whose correctness
is a formal polynomial identity. It therefore specializes to
every commutative ring, with the same number of additions,
subtractions and multiplications. The arithmetic model allows
prescribed integer constants of unrestricted description length.

We give a proof of the integral convolution theorem in OpenAI's
formal development \cite{OpenAIIntegralFourier2026}. The issue
is how to use roots of unity and division while producing a
circuit over \(\mathbb Z\). Suppose a local computation uses
only fractions with odd denominators. Clearing them gives
\(D_0(x*y)\), where \(D_0\) is odd and \(x*y\) denotes the
desired convolution. A power-of-two multiple of \(x*y\) would
suffice to recover it. The obstacle is that the construction
using binary Fourier transforms also inverts some odd primes.

First fix both binary root orders \(M_i\) and products \(N_i\)
of prime axis lengths, with disjoint odd prime supports for
\(M_1N_1\) and \(M_2N_2\). In the first binary construction forbid
all odd divisors of \(M_2N_2\) in the denominators. Its clearing
multiplier \(D_1\) is then prime to the odd part of \(M_2N_2\).
The second construction can therefore forbid every odd prime
dividing the actual \(D_1\). Thus its multiplier
\(D_2\) has at most a power of two in common with \(D_1\), and
\(\gcd(D_0,D_1,D_2)=1\). This explains why the cost bounds have
to be uniform in a finite set of forbidden primes of arbitrary
size. Lemma~\ref{lem:fourier-integral-three-lists} carries out
the argument, including the scales passed to the child products.

Let \(M(n)\) be the minimum arithmetic cost of a formal integer
circuit for multiplying two coefficient lists of length \(n\),
and put
\[
 \mu(s)=1+\max_{1\le j\le s}\frac{M(j)}j,
 \qquad s\in\mathbb Z_{\ge1}.
\]
Direct multiplication makes every \(M(n)\) finite. The minimum
is attained since costs are nonnegative integers. The envelope
\(\mu\) is nondecreasing. This definition is used in the local
reductions before the final recurrence bounds it.

\subsection{One integral circuit for the fixed shear tensor}
\label{sec:fourier-integral-fixed-shear}

Identify the binary indices with subsets of
\(\{1,\ldots,k\}\). Then \(U^{\otimes k}\) sends a list
\((x_T)_T\) to \((\sum_{T\supseteq S}x_T)_S\), the zeta
transform of the Boolean lattice in the upper-sum convention.
We need the same circuit for this operation in every
characteristic.

We use the ternary cycle isolation and two-prime recovery
of OpenAI \cite[modules \texttt{TernaryShearIsolation} and
\texttt{IntegralTensorRecovery}]{OpenAIIntegralFourier2026}.
Pairing binary
axes lets us prove the fixed-shear case directly. It also
explains why the unused third port in one ternary operation
may already hold data. We use both the coefficient ring and
the specialization assertion of
Theorem~\ref{thm:fourier-prime-radix}.

\begin{lemma}[Integral fixed-shear tensors]
\label{lem:fourier-integral-shear}
Put \(U=\left[\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right]\).
For every real \(\beta>1/2\), there is a constant \(C_\beta\)
such that, for every integer \(k\ge0\), one integer-coefficient
linear circuit computes \(U^{\otimes k}\) with at most
\[
 C_\beta\,2^k(1+k)^\beta
\]
additions and prescribed integer scalar multiplications.
The same circuit therefore acts correctly on every abelian group,
and specializes over every commutative ring.  Neither the constants
nor the circuit are chosen after a characteristic is specified.
\end{lemma}

\paragraph{Proof outline.}
A fixed binary Fourier word realizes the unit shear with denominators
supported at two. A fixed ternary word realizes the same shear, after
pairing binary coordinates, with denominators supported at three.
Synchronizing each fixed word preserves the tensor volume. Coordinate
descent, denominator clearing and one Bézout combination then give an
integer circuit with the same asymptotic size.

\begin{proof}
\par\smallskip\noindent\textbf{A binary word with only powers of two in denominators.}\quad
Let
\[
 S_2=\mathbb Z[1/2][a]/(a^4+1),
 \qquad
 H=\begin{bmatrix}1&1\\1&-1\end{bmatrix}.
\]
This is free of rank \(4\) over \(\mathbb Z[1/2]\), with
basis \(1,a,a^2,a^3\).  The elements \(a\), \(a-1\), \(a+1\),
and \(a^2+1\) are units.  Indeed, \(a^8=1\), and
\[
 \begin{split}
 (a-1)(a^3+a^2+a+1)&=-2,\\
 (a+1)(a^3-a^2+a-1)&=-2,\\
 (a^2+1)(a^2-1)&=-2.
 \end{split}
\]
Set
\[
 b=-\frac{a+1}{a-1},\qquad
 A=-\frac{4a}{a-1},\qquad
 B=-\frac{2(a^2+1)}{a-1},\qquad
 C=-2(a+1).
\]
All four coefficients are units of \(S_2\).  Direct multiplication
gives
\[
 H\operatorname{diag}(a,1)H\operatorname{diag}(b,1)H
   =\begin{bmatrix}A&B\\0&C\end{bmatrix}.
\]
Consequently
\[
 U=
 \operatorname{diag}(B^{-1},C^{-1})\,
 H\operatorname{diag}(a,1)H\operatorname{diag}(b,1)H\,
 \operatorname{diag}(B/A,1).
 \tag{I2}
\]
There are three forward binary Fourier factors and four diagonal
factors.  Tensoring this identity over all \(k\) axes synchronizes the
three calls.  Theorem~\ref{thm:fourier-prime-radix} over
\(\mathbb Z[1/2]\), followed by its coefficient map into \(S_2\),
computes each \(H^{\otimes k}\) in
\(O_\beta(2^k(1+k)^\beta)\) operations.  Each tensor of the diagonal
factors costs \(O(2^k)\).  We obtain the desired size bound over
\(S_2\), using only denominators which are powers of \(2\).

\par\smallskip\noindent\textbf{A ternary word with only powers of three in denominators.}\quad
Work instead in the free rank-\(6\) algebra
\[
 S_3=\mathbb Z[1/3][a]/(a^6+a^3+1),
 \qquad \omega=a^3.
\]
Here \(a^9=1\), \(\omega^2+\omega+1=0\), and
\[
 (\omega-1)(\omega^2-1)=3.
\]
Thus \(a,\omega,\omega-1,1+\omega=-\omega^2\), and
\(1+\omega^2=-\omega\) are units.  Let
\[
 F=(\omega^{ij})_{0\le i,j<3},
 \qquad
 P=\begin{bmatrix}0&0&1\\1&0&0\\0&1&0\end{bmatrix}.
\]
The relation \(FP=\operatorname{diag}(1,\omega,\omega^2)F\)
and the orthogonality identity \(F^2=3J\), where \(J\)
interchanges the last two coordinates, prove
\[
 I+tP
  =F^{-1}\operatorname{diag}(1+t,1+t\omega,1+t\omega^2)F,
 \qquad F^{-1}=3^{-1}JF.                       \tag{I3}
\]
For \(t=a\) and \(t=a^2\), the three diagonal entries in
\((\mathrm{I3})\) are units because their products are respectively
\(1+a^3\) and \(1+a^6\).  Their inverses are therefore in
\(S_3\).  Both \(I+aP\) and its inverse, and also \(I+a^2P\),
are words of at most four monomial or forward-Fourier factors.
Every scalar used belongs to \(S_3\).

Write
\[
 T=I+aP,\quad
 T'=\operatorname{diag}(a^2,a,1)(I+a^2P)
                 \operatorname{diag}(a^{-2},a^{-1},1)
   =\begin{bmatrix}1&0&a^4\\a&1&0\\0&a&1\end{bmatrix},
\]
and put
\[
 t=(1+a^3)^{-1},\qquad
 v=\frac{1+a^3}{1+a^6}.
\]
Since
\[
 T^{-1}=t(I-aP+a^2P^2),
\]
matrix multiplication gives
\[
 \operatorname{diag}(v,1,1)T'T^{-1}
   =R(x,y):=
       \begin{bmatrix}1&x&y\\0&1&0\\0&0&1\end{bmatrix},
 \quad
 x=v(a^2-a^5)t,\qquad y=v(a^4-a)t.             \tag{I4}
\]
This is a word of at most \(11\) monomial or forward-Fourier
factors, with six for \(T'\), four for \(T^{-1}\), and one
normalizing diagonal.  Moreover \(x\) is a unit, because
\(a^2-a^5=-a^2(\omega-1)\).

Set \(D=\operatorname{diag}(\omega,1,\omega)\) and
\(E=\operatorname{diag}(-1,1,1)\).  These diagonals give
\[
 DR(x,y)D^{-1}=R(\omega x,y),\qquad
 ER(x,y)E^{-1}=R(-x,-y).
\]
Their product is
\[
 R(\omega x,y)R(-x,-y)
      =I+cE_{01},\qquad c=(\omega-1)x\in S_3^\times.
\]
Conjugating by \(\operatorname{diag}(c^{-1},1,1)\) gives
\(I+E_{01}\).  We have constructed this unit transvection
using at most \(28\) monomial or forward ternary-Fourier
factors.  The third register returns to its arbitrary initial
value.  Relabeling the three ports and adjoining identity wires
preserves this assertion. The extra registers need not start
at zero.

\par\smallskip\noindent\textbf{Pairing axes without increasing the tensor volume.}\quad
On four coordinates indexed by \(00,01,10,11\), the identity
\[
 U\otimes U
    =(I+E_{02})(I+E_{13})(I+E_{01})(I+E_{23})               \tag{I5}
\]
expresses a pair of binary shears as four unit transvections.
For each transvection choose a third distinct coordinate for
the ternary word just proved, and preserve the fourth one.
We thus obtain a fixed word for \(U\otimes U\) with at most
\(112\) slots.  A slot is either a monomial matrix on four
coordinates or a relabeling of \(F\oplus I_1\).

For \(m\) pairs, synchronize corresponding slots in
\((U\otimes U)^{\otimes m}\).  A tensor of monomial slots
is still monomial and costs \(O(4^m)\).  Up to permutations,
a tensor of the Fourier slots is the direct sum, over
subsets \(A\subseteq\{1,\ldots,m\}\), of
\(F^{\otimes |A|}\).  Theorem~\ref{thm:fourier-prime-radix}
therefore bounds its cost by
\[
 C_\beta\sum_{r=0}^{m}\binom mr\,3^r(1+r)^\beta
 \le C_\beta\,4^m(1+m)^\beta.                         \tag{I6}
\]
The scalar factors of the word require the same linear
volume charge as before.  The rank-\(6\) coefficient algebra
is fixed, independently of \(m\).  When \(k=2m+1\), the
remaining binary shear on each fiber costs \(O(2^k)\)
ordinary additions.  For \(k=0\), use the identity circuit.
This constructs \(U^{\otimes k}\) over \(S_3\) with the same
asymptotic bound as over \(S_2\).

\par\smallskip\noindent\textbf{Coordinate descent and integer recovery.}\quad
Represent an \(S_2\)-wire or \(S_3\)-wire by its \(4\) or
\(6\) coefficients in the displayed free basis.  Multiplying
by a fixed coefficient becomes a fixed matrix of order
\(4\) or \(6\) over \(\mathbb Z[1/2]\) or
\(\mathbb Z[1/3]\), respectively.  Its cost is bounded by
an absolute constant.  Embed the input in the constant
coordinate and read the constant coordinate of the output.
Because the matrix \(U^{\otimes k}\) has integer entries,
this computes exactly that matrix, with a constant-factor
cost increase.  In particular no trace or division by the
extension degree is used.

For completeness, consider any finite linear circuit over
\(\mathbb Z[1/p]\), for \(p\in\{2,3\}\), computing an integer
matrix \(M\).  Scale each input wire by \(1\).  In a
topological order, if a gate is
\[
 y=\lambda z+\mu z',
\]
and the previously represented wires are \(p^e z\) and
\(p^{e'}z'\), choose an integer \(f\ge0\) large enough that
\(\lambda p^{f-e}\) and \(\mu p^{f-e'}\) are integers.
Then one integer linear gate produces \(p^f y\).
After doing this at every gate, choose a common power
\(D_p=p^{h_p}\) that also clears all output coefficients
against their wire scales.  At most one prescribed integer
scaling per output produces \(D_p Mx\).  This construction
preserves the number of binary gates. It adds only a linear
number of charged readout scalings.  Coefficient bit lengths
are unrestricted in this operation-count model.

Apply this to the two descended circuits.  They give
\(D_2 U^{\otimes k}x\) and \(D_3 U^{\otimes k}x\), with
\(D_2\) a power of \(2\) and \(D_3\) a power of \(3\).
The coprime-multiple recovery is the method of Cantor and Kaltofen
\cite[author p.~2]{CantorKaltofen}. There are integers \(r,s\) with
\[
 rD_2+sD_3=1.
\]
Compute both circuits on the same input and combine
corresponding outputs using these fixed coefficients.
The extra cost is \(O(2^k)\), and the result is
\(U^{\otimes k}x\) with integer coefficients throughout.
Each integer binary linear gate can be expanded into at
most two scalar multiplications and one addition.
All constants are therefore absorbed in \(C_\beta\).
Finally, integer matrix identities are preserved by their
natural action on any abelian group, and by every ring
homomorphism from \(\mathbb Z\).  This proves all the stated
uniformity assertions.
\end{proof}

\subsection{Coefficient orders and restored transform words}
\label{sec:fourier-protected-local}

The integral construction uses several local coefficient rings and
then combines the resulting integer multiples.  Throughout this
subsection, if \(L\) is a finite set of rational primes, put
\[
 S_L=\left\{\frac ab\in\mathbb Q:
             a,b\in\mathbb Z,\ b\ne0,\
             \ell\nmid b\text{ for every }\ell\in L\right\}.
\]
In particular, \(S_{\{2\}}\) permits precisely odd denominators.
We say that \(L\) is \emph{protected} when all the coefficients
are in \(S_L\). For any \(\ell\in L\) they can then be reduced
modulo \(\ell\). The protected coefficient orders, cyclic
coordinates and deformation at two endpoints used here are
those of OpenAI \cite{OpenAIIntegralFourier2026}.

We use the words of Section~\ref{sec:fourier-layers}, with the
requirement that every occupied auxiliary register return to its
original value.

\begin{lemma}[Protected transform words and their coordinate cost]
\label{lem:fourier-protected-ring-transforms}
Let \(R\) be a commutative semilocal ring whose residue fields have
more than two elements.  Suppose \(a\) and \(B\) are integers with
\(1\le a\le B\), and \(q\in R^\times\) has pairwise unit-separated
powers \(1,q,\ldots,q^{a-1}\).
Choose \(\ell\in\{2,3\}\). Suppose that for each
\(j\ge0\) with \(\ell^j\le8B\) there is a \(u_j\in R\) such that
\[
 u_j^{\ell^j}=1,\qquad
 \ell^j\in R^\times,\qquad
 u_j^s-u_j^t\in R^\times\quad(0\le s<t<\ell^j).
\]
Then the geometric matrix
\((q^{ij})_{0\le i,j<a}\) and its inverse have words of depth
\(O(1+\log B)\) with at most \(13a\) occupied auxiliary registers.
The implied constant is absolute.

These words, arbitrary invertible matrices of order two, and their
direct sums can be synchronized over any tensor grid, using a
constant multiple of its data volume and the same asymptotic depth.

More precisely, let \(e,h,V\) be positive integers and \(D\) a
nonnegative integer, and suppose
\[
 R_h=S[\eta,Z,T]/(g(\eta),f(Z),T^h),
 \qquad \deg g=2,\quad \deg_Z f=e,
\]
where both defining polynomials are monic, \(g\) is one of
\(\eta^2+1\) and \(\eta^2+\eta+1\), and the coefficients of \(f\)
belong to \(S[\eta]/(g)\).
Suppose \(2eh\le s\), and let \(\mu(s)\ge1\) be a nondecreasing
normalized upper bound for integer-coefficient formal convolution
at every input length at most \(s\).  A synchronized word of depth
\(D\) on \(V\) registers over \(R_h\), including its occupied
registers, has an \(S\)-linear implementation of cost
\[
 O_\beta\!\left(
 D\,Veh\bigl((1+\log V)^\beta+\mu(s)\bigr)\right),
 \qquad \beta>\frac12.
 \tag{P1}
 \label{eq:fourier-protected-word-cost}
\]
Here Lemma~\ref{lem:fourier-integral-shear} supplies the shear
layers. The constants precede the choices of \(S,R_h\), all
coefficients, and all protected primes.
\end{lemma}

\paragraph{Proof outline.}
The residue-field hypothesis splits every coefficient into two units.
It therefore permits arbitrary weighted additions in bounded depth.
Radix-two or radix-three Fourier words give additive Toeplitz maps.
The polynomial commutators already used for occupied workspace turn
these into triangular Toeplitz factors.  The Newton identities apply
over the ring because their denominators are precisely the specified
units.  Finally, the free monomial coordinates turn coefficient
multiplication into shorter convolution, while integer shear circuits
act independently on every coordinate.

\begin{proof}
\par\smallskip\noindent\textbf{Units and small matrices.}\quad
For every \(x\in R\), choose, in each residue field, a value distinct
from \(0\) and the residue of \(x\).  The Chinese remainder theorem
for the finitely many maximal ideals lifts these choices to an
element \(v\in R\).  Both \(v\) and \(x-v\) avoid every maximal
ideal and hence are units.  Thus
\[
 x=v+w,\qquad v,w\in R^\times.
 \tag{P2}
 \label{eq:fourier-two-unit-split}
\]
A transvection with coefficient \(x\) is the product of the two
transvections with coefficients \(v,w\).  Each unit transvection
is a diagonally conjugated unit shear.
These decompositions are made simultaneously on disjoint pairs.
The depth does not depend on their number.

For an invertible matrix
\(\left[\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right]\),
choose \(t\) so that \(a+tc\) is a unit.  In each residue field this
requires avoiding at most one value when \(c\ne0\), and requires
nothing when \(c=0\), because the first column is unimodular.
Again the Chinese remainder theorem supplies one \(t\).
After the corresponding row addition, elimination uses the unit
pivot \(a+tc\) and the unit second pivot determined by the
determinant.  Equation~\eqref{eq:fourier-two-unit-split} implements
each coefficient.  This is a bounded-depth word for the matrix
and its inverse.  The same argument applies simultaneously to
any collection of such two-by-two blocks.

\par\smallskip\noindent\textbf{Radix transforms and additive Toeplitz maps.}\quad
Write \(E_{ij}(c)=I+c\,e_ie_j^{\mathsf T}\), \(i\ne j\).
The small butterflies have the polynomial factorizations
\[
 \begin{split}
 (q^{ij})_{0\le i,j<2}
   &=E_{10}(1)\operatorname{diag}(1,q-1)E_{01}(1),\\
 (q^{ij})_{0\le i,j<3}
   &=E_{10}(1)E_{20}(1)E_{21}(1+q)\\
   &\quad{}\cdot
     \operatorname{diag}\bigl(1,q-1,(q^2-1)(q^2-q)\bigr)
     E_{12}(1+q)E_{02}(1)E_{01}(1).
 \end{split}
 \tag{P3}
 \label{eq:fourier-protected-butterflies}
\]
Unit separation makes all pivots units.  In the three-point case,
\((q-1)(q+1)=q^2-1\) also makes \(1+q\) a unit.
The usual index identity in the Cooley--Tukey decomposition is a
polynomial identity in the root.  Its twiddle factors are units.
Applying \eqref{eq:fourier-protected-butterflies} at each of its
\(j\) levels therefore gives a word of depth \(O(j)\) for a transform
of length \(b=\ell^j\), without auxiliary registers.
Orthogonality gives the inverse as \(b^{-1}\) times a permutation
of the same transform.  All these identities hold over \(R\).
No extension to a field has been used.

Take \(b\) to be the least power of \(\ell\) at least \(2a\).
Then
\[
 2a\le b\le6a,\qquad
 j=O(1+\log B),\qquad b\le8B.
 \tag{P4}
\]
Use Lemma~\ref{lem:fourier-occupied-workspace}, with
\eqref{eq:fourier-two-unit-split} for each circulant weight.
The padding and truncation in its four-update identity require
two arrays of length \(b\), since the radix transforms act on
their own coordinates. The commutator needs one partner of
length \(a\), for a total of \(a+2b\le13a\) auxiliary registers.
The recurrence for \(f(u_jX)=h(X)f(X)\bmod X^a\) divides only
by \(u_j^i-1\) for \(1\le i<a\). All factors in
Lemma~\ref{lem:fourier-newton} reuse the same storage.

\par\smallskip\noindent\textbf{Tensor grids.}\quad
The grouping argument of
Lemma~\ref{lem:fourier-axis-synchronization} uses only the identity
\((x,z)\mapsto(Ax,z)\), permutations, and padding of word slots.
It is consequently valid over any commutative ring.
One-dimensional factors are removed as unit scalings.
Group consecutive axes into blocks of five through nine, when
there are at least five axes.  Every selected axis then has at
least sixteen fibers. Partition those fibers into groups
of fourteen through twenty-seven. Each group supplies thirteen
occupied fibers while one fiber is processed. Run the calls
sequentially, restoring each borrowed fiber before the next call.
The depth increases by at most \(9\cdot27=243\).
If fewer than five axes remain in total, use a common auxiliary
array of width at most thirteen times the data volume and run
these at most four axes sequentially.  Tensor products of
monomial layers remain monomial. Tensor products of the shear
blocks remain direct sums of tensor powers of \(U\).
Thus the depth is independent of the number of axes and the
total register width is a constant times the data volume.

\par\smallskip\noindent\textbf{Free coordinates and cost.}\quad
The elements \(\eta^\epsilon Z^iT^j\), with
\(0\le\epsilon<2\), \(0\le i<e\), \(0\le j<h\), form a free
\(S\)-basis of \(R_h\).  A fixed multiplication in these
coordinates costs \(O(eh\mu(s))\).
To see this explicitly, multiply the two quadratic-coordinate
components by the three products
\(ac\), \(bd\), and \((a+b)(c+d)\), then use the monic
quadratic relation.  Flatten the \(Z,T\) exponents with spacing
\(2e-1\).  The operand length is at most \(2eh\).
Reduction by the fixed monic \(f\), independently at each
\(T\)-coefficient, uses reversed-polynomial division with its
fixed reciprocal, followed by multiplication by \(f\).
Both operations have length at most \(2e\).
Truncating \(T^h\) is a projection.
Specializing one operand of the integer convolution circuit
and taking its linear part makes every gate \(S\)-linear, at
constant-factor cost.  This proves the estimate without
introducing any denominator.

A shear layer acts independently on the \(2eh\) coordinates.
For blocks of total width \(V\), Lemma~\ref{lem:fourier-integral-shear}
gives cost
\[
 O_\beta\bigl(eh\,V(1+\log V)^\beta\bigr).
\]
A monomial layer uses \(V\) fixed multiplications and permutations.
Summing these costs over the \(D\) slots proves
\eqref{eq:fourier-protected-word-cost}.  Every ring-dependent
choice has changed only a prescribed coefficient. No depth,
width, or cost constant depends on that choice.
\end{proof}

\subsection{A prime-axis factorization that preserves characteristic two}

The prime factorization in Lemma~\ref{lem:fourier-prime-algebra}
uses inversion of a length-\((p-1)\) Fourier transform. When
we protect \(2\), the scalar \(p-1\) cannot be inverted.
Choose \(p\equiv3\pmod4\) and split the multiplicative group
into two orbits of odd size. The price is one extra quadratic
coordinate, whose discriminant will be \(-p\).

\begin{lemma}[The quadratic and odd-binomial prime factor]
\label{lem:fourier-two-local-prime-axis}
Let \(p\ge7\) be a prime with \(p\equiv3\pmod4\), and put
\(m=(p-1)/2\) and \(\rho=(p+1)/4\).
Let \(R\) be a nonzero commutative ring in which \(p,m\) are units,
and let \(\zeta\in R^\times\) satisfy \(\zeta^m=1\) with
pairwise unit-separated powers.  Then there is a unit
\(\beta\in R^\times\) and an explicit algebra isomorphism
\[
 R[X]/(X^p-1)
 \ \cong\
 R\times
 \left(R[U,Y]/(U^2+U+\rho,\ Y^m-\beta)\right).
 \tag{P5}
 \label{eq:fourier-two-local-axis}
\]
In the second factor, \(U\) is the square-residue period and
\(Y\) is the sum of the frequency-one vectors on the two
multiplicative square cosets.  The basis conversion and its
inverse consist of two length-\(m\) Fourier transforms,
invertible two-by-two blocks and one fixed three-by-three
block whose determinant is a unit.
No division by \(2\) is required.
\end{lemma}

\paragraph{Proof outline.}
Fourier-transform the two multiplicative square cosets.  The
frequency-zero space has the integral basis \(1,U\).
A Gauss-sum identity makes the sum of the two frequency-one
vectors a unit. Its powers transport that basis to every
frequency, and its \(m\)-th power is scalar.  Counting pairs
of quadratic residues gives the quadratic relation.

\begin{proof}
Write \(A=R[X]/\Phi_p(X)\) and let \(x\) be the residue of \(X\).
Choose a generator \(g\) of the square subgroup of
\(\mathbb F_p^\times\), which has order \(m\).
Because \(-1\) is a nonsquare, its two cosets are
\(\{g^t\}\) and \(\{-g^t\}\).
The \(p-1\) vectors \(x^a\), \(a\ne0\), form an \(R\)-basis of
\(A\), since the one monic relation is
\(1+\sum_{a\ne0}x^a=0\).  Define
\[
 b_{\epsilon,j}
   =\sum_{t=0}^{m-1}\zeta^{-jt}x^{(-1)^\epsilon g^t},
 \qquad \epsilon\in\{0,1\},\quad 0\le j<m.
 \tag{P6}
\]
The two Fourier changes are invertible because their determinant is
a product of units, and their inverse is the usual
\(m^{-1}\) Fourier inverse.  Thus the \(b_{\epsilon,j}\) form
a basis.

Let \(\sigma(x)=x^g\) and \(\tau(x)=x^{-1}\).
Then
\[
 \sigma(b_{\epsilon,j})=\zeta^j b_{\epsilon,j},
 \qquad
 \tau(b_{\epsilon,j})=b_{1-\epsilon,j}.
 \tag{P7}
\]
Unit separation shows, by comparing coefficients in this basis,
that the \(\zeta^j\)-eigenspace of \(\sigma\) is exactly the
span of its two displayed frequency-\(j\) vectors.
Put \(U=b_{0,0}\) and \(V=b_{1,0}\).
Since \(U+V=-1\), the zero-frequency space has basis \(1,U\).
Its \(\tau\)-fixed vectors are precisely the scalar vectors.
Indeed, if \(aU+bV\) is fixed, comparison of the \(U,V\) coefficients
gives \(a=b\), without division by \(2\).

Put \(Y=b_{0,1}+b_{1,1}\).
For a direct unit certificate, define the multiplicative
character \(\chi\) by
\(\chi(g^t)=\chi(-g^t)=\zeta^{-t}\).
It is nontrivial because \(m>1\), and
\(\sum_{a\ne0}\chi(a)=0\), since \(\zeta-1\) is a unit.
In the cyclotomic algebra,
\[
 \begin{split}
 \left(\sum_{a\ne0}\chi(a)x^a\right)
 \left(\sum_{b\ne0}\chi(b)^{-1}x^b\right)
 &=\sum_{t\ne0}\chi(t)\sum_{b\ne0}x^{(t+1)b}\\
 &=p\,\chi(-1)=p.
 \end{split}
 \tag{P8}
 \label{eq:fourier-ring-gauss-unit}
\]
The term \(t=-1\) contributes \(p-1\), and every other inner
sum is \(-1\). This proves the second equality.
The first factor is \(Y\), so \(Y\) is a unit.
By \eqref{eq:fourier-ring-gauss-unit} and the actions in
\(\mathrm{(P7)}\),
\(\sigma(Y)=\zeta Y\) and \(\tau(Y)=Y\).
Consequently \(Y^m=\beta\) is scalar.
Applying the same argument to the inverse character shows that
its \(m\)-th power is a scalar \(\beta'\) with
\(\beta\beta'=p^m\).  Thus \(\beta\) is a unit in \(R\).

Multiplication by \(Y^j\) identifies the zero-frequency space
with the frequency-\(j\) space, since \(Y\) is a unit.
Therefore
\[
 \{\,Y^j,\ UY^j:0\le j<m\,\}
 \tag{P9}
 \label{eq:fourier-two-local-basis}
\]
is a basis of \(A\).

It remains to identify the quadratic relation over the integers.
For a nonzero \(t\in\mathbb F_p\), the number of ordered
quadratic-residue pairs \(a,b\) with \(a+b=t\) is
\((p-1-2\chi_2(t))/4\), where \(\chi_2\) is the quadratic
character.  Here is a count that also fixes the endpoints.
The change of variables
\((v,w)=(2z-1,2y)\) identifies
\(y^2=z(z-1)\) with \((v-w)(v+w)=1\), which has \(p-1\)
solutions.  Hence
\(\sum_z\chi_2(z(z-1))=-1\).
Because \(\chi_2(-1)=-1\), the sum
\(\sum_a\chi_2(a(t-a))\) is \(1\).
Expanding
\((1+\chi_2(a))(1+\chi_2(t-a))\) and subtracting the
two contributions at \(a=0,t\) gives the asserted count.
There is no pair summing to zero, since \(-1\) is a nonsquare.
Thus, in \(\mathbb Z[X]/\Phi_p\), and then by base change,
\[
 U^2=\frac{p-3}{4}U+\frac{p+1}{4}V=-U-\rho.
 \tag{P10}
\]
Both \((p+1)/4\) and \((p-3)/4\) are integer counts formed
before base change. Neither requires division by \(4\) in \(R\).
Equations \(U^2+U+\rho=0\), \(Y^m=\beta\), and the basis
\eqref{eq:fourier-two-local-basis} now give
the indicated isomorphism onto \(A\).
Finally \(\Phi_p(1)=p\) is a unit, so the Chinese remainder
map splits \(R[X]/(X^p-1)\) as \(R\times A\).

For the circuit assertion, the nonzero-frequency changes in
\eqref{eq:fourier-two-local-axis} are invertible two-by-two
changes from \(b_{0,j},b_{1,j}\) to \(Y^j,UY^j\).
At frequency zero, if \(c\) is the coefficient of \(1\) in
the original cyclic basis and \(s,t\) are the two orbit sums,
the scalar coordinate and the two nonscalar coordinates are
\[
 (c+s+t,\ c-t/m,\ (s-t)/m).
 \tag{P11}
\]
The corresponding matrix is
\[
 \begin{bmatrix}
 1&1&1\\ 1&0&-m^{-1}\\ 0&m^{-1}&-m^{-1}
 \end{bmatrix},
 \qquad \det=\frac{p}{m^2}.
 \tag{P12}
\]
Subtracting the first row from the second uses the first pivot
\(1\), leaves second pivot \(-1\), and leaves final pivot
\(-p/m^2\).  Its inverse therefore uses only the stated units.
This also proves the conversion claim whenever the coefficient
ring meets the semilocal hypotheses of
Lemma~\ref{lem:fourier-protected-ring-transforms}.
\end{proof}

For example, at \(p=7\) the two orbits are \(\{1,2,4\}\)
and \(\{3,5,6\}\). In the cyclotomic factor let
\(U=x+x^2+x^4\) and \(V=x^3+x^5+x^6\).
Then \(U^2=U+2V=-U-2\). Modulo two the quadratic is
\(U(U+1)\), with two distinct roots. The two length-three
transforms retain their inverses over any characteristic-two
field containing a primitive cube root. The single length-six
transform would have lost its inverse.

\subsection{The two protected local convolution reductions}

An \emph{open linear reduction} of length-\(n\) convolution over \(S\)
has child lengths \(l_j\), one common linear encoder
\(E=(E_j)_j\), and a linear decoder \(D\), satisfying
\[
 \operatorname{conv}_n(x,y)
   =D\!\left(\bigoplus_j
        \operatorname{conv}_{l_j}(E_jx,E_jy)\right).
 \tag{P13}
 \label{eq:fourier-open-linear-reduction}
\]
The same encoder acts on both inputs. In particular a common
rescaling of a child encoder by \(d_j\) rescales its entire
output product by \(d_j^2\). Its charged linear work is
\(2\operatorname{size}(E)+\operatorname{size}(D)\), and its
child volume is \(\sum_jl_j\).  The child products remain formal
ordinary convolution. Their implementation is supplied later.

\begin{lemma}[Protected local reductions]
\label{lem:fourier-protected-local-reductions}
Fix a real \(\beta>1/2\).  There is a constant \(C_\beta\)
with the following property. Let \(n,B,r\) be positive integers,
\(B\ge6\), and let \(P\) be a set of \(d\) distinct primes,
each at most \(B\). Put \(N=\prod_{p\in P}p\).
Suppose that \(e\) is the free coefficient rank specified below,
and that
\[
 d\le r,\qquad N\le n,\qquad
 8n\le erN\le9n.
 \tag{P14}
 \label{eq:fourier-local-packing-conditions}
\]
In each of the following two cases there is an open linear
reduction with the specified protected coefficients.

\begin{enumerate}
\item Suppose \(M\) is odd, \(e=\varphi(M)\), every
\(p\in P\) satisfies \(p\ge7\), \(p\equiv3\pmod4\), and
\((p-1)/2\mid M\).  Suppose also that
\(3^j\mid M\) whenever \(3^j\le8B\).
There is a reduction over \(S_{\{2\}}\), with
\[
 \max_j l_j\le 8er,\qquad \sum_jl_j\le216n.
 \tag{P15}
 \label{eq:fourier-two-local-children}
\]
\item Suppose \(8\mid M\), \(e=\varphi(M)/2\), every
\(p\in P\) is odd and \(p-1\mid M\), and
\(2^j\mid M\) whenever \(2^j\le8B\).
For every finite set \(L\) of odd primes satisfying
\(\gcd(\ell,MN)=1\) for \(\ell\in L\), there is a reduction
over \(S_L\), with
\[
 \max_j l_j\le6er,\qquad \sum_jl_j\le162n.
 \tag{P16}
 \label{eq:fourier-dyadic-local-children}
\]
\end{enumerate}
In either case put \(s=8er\) or \(s=6er\), respectively.
The linear work is at most
\[
 C_\beta n(1+\ln B)^2
 \left((1+\log n)^\beta
          +(1+\ln(2+r))\mu(s)\right).
 \tag{P17}
 \label{eq:fourier-protected-local-work}
\]
The constant is independent of \(L,M,P,n,B,r\), and the
coefficient choices. All assertions are identities over the
indicated localization, before reduction to any characteristic.
\end{lemma}

\paragraph{Proof outline.}
Choose one finite free coefficient order containing every needed
root.  Convert each prime cyclic algebra into its scalar and
active factors.  Deform every active relation with the same
parameter. The binomial degree is \(p-1\) in the Gaussian
case. At two we use degree \((p-1)/2\) and an unramified
quadratic.  A long jet at the split endpoint recovers
the product at the original endpoint.  Three ordinary products
descend the fixed quadratic coefficient ring.  Packing and
gathering then give the claimed common encoder and child counts.

\begin{proof}
\par\smallskip\noindent\textbf{The coefficient order at two.}\quad
Put \(S=S_{\{2\}}\) and
\[
 A=S[\omega]/(\omega^2+\omega+1),\qquad
 R=A[Z]/\Phi_M(Z).
 \tag{P18}
 \label{eq:fourier-two-local-order}
\]
This is free of rank \(e=\varphi(M)\) over the quadratic
ring \(A\), and of rank \(2e\) over \(S\).
All odd integers are units in \(S\).
The residue of \(Z\) supplies an \(a\)-th root for every
\(a\mid M\), by taking its \(M/a\)-th power.
Its distinct powers are unit-separated.
One direct verification is the cyclotomic identity
\[
 \prod_{j=1}^{a-1}(1-u^j)=a
 \tag{P19}
 \label{eq:fourier-cyclotomic-unit-separation}
\]
for a primitive \(a\)-th root \(u\), and the same identity
for every divisor order.  These are integral polynomial
identities in a primitive \(M\)-th root, so they hold in
\(R\) by the monic cyclotomic relation.  Since \(a\) is a
unit, every factor is a unit.

The ring \(R\) is finite over the local ring \(S\), and
therefore has finitely many maximal ideals, since each lies over
the maximal ideal \(2S\), and \(R/2R\) is a finite ring.
Every residue field contains the image of
\(\mathbb F_2[\omega]/(\omega^2+\omega+1)\cong\mathbb F_4\).
It has more than two elements.
The same statements hold after adjoining a nilpotent jet
parameter.  Thus Lemma~\ref{lem:fourier-protected-ring-transforms}
applies, with radix three.

\par\smallskip\noindent\textbf{The Gaussian coefficient order.}\quad
For the second case, put \(S=S_L\) and
\(A=S[i]/(i^2+1)\).  Write \(M=2^a d_0\), where
\(a\ge3\) and \(d_0\) is odd, and set \(\lambda=i^{d_0}\).
The explicit monic polynomial
\[
 f(Z)=\lambda^{\varphi(d_0)}
       \Phi_{d_0}\!\left(\lambda^{-1}Z^{\,2^{a-2}}\right)
       \in\mathbb Z[i][Z]\subseteq A[Z]
 \tag{P20}
 \label{eq:fourier-gaussian-monic-order}
\]
has degree
\(e=2^{a-2}\varphi(d_0)=\varphi(M)/2\).
Take \(R=A[Z]/f(Z)\).
Over \(\mathbb C\), the roots of \(f\) are precisely the
primitive \(M\)-th roots \(z\) for which \(z^{M/4}=i\).
Indeed, \(z^{2^{a-2}}/\lambda\) must have exact odd order
\(d_0\), and \(\lambda^{d_0}=i\).
It follows, by monic polynomial division, that \(f\) divides
\(\Phi_M\) in \(\mathbb Z[i][Z]\), and that its root in
\(R\) has the required \(M\)-th root identities and
fourth-power coordinate.  This constructs a free rank-\(e\)
order without invoking a field-minimality assumption.

Every prime dividing \(MN\) is invertible in \(S_L\).
Equation~\eqref{eq:fourier-cyclotomic-unit-separation}
therefore gives unit-separated nodes for all divisors of \(M\).
In particular it supplies all the binary padding transforms.
The ring \(S_L\) is semilocal. For \(L\ne\varnothing\) its
maximal ideals are \(\ell S_L\) for \(\ell\in L\). For
\(L=\varnothing\) the ring is \(\mathbb Q\) with sole
maximal ideal \((0)\).
A finite monic algebra over it is semilocal.
All residue characteristics are odd, or zero when \(L\) is
empty, so every residue field has more than two elements.
Jets preserve these properties.  The free coordinate rank
over \(S_L\) is again \(2e\).

\par\smallskip\noindent\textbf{Prime cyclic coordinates.}\quad
In the first case apply
Lemma~\ref{lem:fourier-two-local-prime-axis} to every prime.
Its parameters are
\[
 m_p=(p-1)/2,\qquad
 \rho_p=(p+1)/4,\qquad
 \beta_p\in R^\times.
 \tag{P21}
\]
Here \(m_p,p\) are odd units, and
\[
 1-4\rho_p=-p\in R^\times.
 \tag{P22}
 \label{eq:fourier-two-local-discriminant}
\]
The length-\(m_p\) Fourier maps and the bounded block
conversions consequently have protected occupied words
of depth \(O(1+\log B)\).

For the second case use the single multiplicative orbit
of length \(m_p=p-1\).  The same argument has one
Fourier vector at every frequency.  Its frequency-one
vector \(Y\) is a unit by the identity
\eqref{eq:fourier-ring-gauss-unit}, whose right side is now
\(\chi(-1)p\), still a unit.  Every invariant vector is
scalar because the zero-frequency vector is \(-1\).
Thus \(Y^{m_p}=\beta_p\in R^\times\), and its powers form
a basis.  This proves, over \(R\),
\[
 R[X]/(X^p-1)\cong R\times R[Y]/(Y^{p-1}-\beta_p).
 \tag{P23}
 \label{eq:fourier-dyadic-prime-axis}
\]
For completeness, write the orbit Fourier vectors as
\(b_j=d_jY^j\), where each \(d_j\) is a unit and \(d_0=-1\).
If \(c\) is the original constant coordinate and
\(s_j\) are the orbit Fourier coordinates of its nonzero
addresses, the scalar coordinate is \(c+s_0\), the
active zero coordinate is \(c-s_0/m_p\), and the remaining
coordinates are \(d_js_j/m_p\).
The two-by-two block has determinant \(-p/m_p\), a unit.
This gives both conversion directions using one
length-\(m_p\) transform and bounded-depth layers.

Tensor these prime changes of coordinates.
Selecting the scalar factor or the active factor at each
prime gives sectors indexed by subsets \(Q\subseteq P\).
Their data widths are
\[
 w_Q=\prod_{p\in Q}2m_p
       \quad\hbox{at two},\qquad
 w_Q=\prod_{p\in Q}m_p
       \quad\hbox{in the Gaussian case}.
 \tag{P24}
\]
In both cases
\[
 \sum_{Q\subseteq P}w_Q
   =\prod_{p\in P}p=N.
 \tag{P25}
 \label{eq:fourier-sector-volume}
\]
The conversions and their inverses use the same chosen
presentations for both operands. Their synchronized
working volume is \(O(N)\), even for many prime axes.

\par\smallskip\noindent\textbf{One deformation parameter and its two endpoints.}\quad
Let \(t\) be a single parameter for all active axes.
For each binomial replace \(\beta_p\) by
\[
 b_p(t)=1+t(\beta_p-1).
 \tag{P26}
\]
At two also replace the quadratic relation by
\[
 U_p^2+U_p+t\rho_p=0.
 \tag{P27}
\]
Use the short jet \(R[z]/z^r\) at \(t=1+z\), and a long
jet \(R[z]/z^H\) at \(t=z\).
The symbol \(z\) here is the nilpotent parameter, distinct
from the coefficient coordinate \(Z\).

At zero, the binomial has a unique root \(v_p\equiv1\pmod z\)
of \(v_p^{m_p}=b_p(z)\).  Successive coefficients are
determined by multiplication by the unit \(m_p\).
Its roots are \(v_p\zeta_p^j\), with unit differences.
At two, the quadratic has a unique root \(c_p\equiv0\pmod z\)
of \(c_p^2+c_p+z\rho_p=0\). The other root is
\(-1-c_p\).  Their difference is a unit because it is
congruent to \(1\) modulo the nilpotent ideal.
These coefficient recursions use no factorials and no
inverse of \(2\).  Evaluation at these roots splits
each sector into \(w_Q\) copies of the long jet.

At \(t=1+z\), the binomial change is a diagonal power
scaling by the unique root congruent to \(1\) of
\[
 v_p^{m_p}=\frac{b_p(1+z)}{\beta_p}.
 \tag{P28}
\]
For the quadratic let \(X^2+X+\rho_p=0\) in the original
factor.  Solve
\[
 c^2+c=\frac{\rho_p-\rho_p(1+z)}{1-4\rho_p},
 \qquad c\equiv0\pmod z,
 \tag{P29}
\]
and set \(Y=(1+2c)X+c\).
Then
\[
 Y^2+Y+\rho_p(1+z)=0.
\]
This follows on substituting \(X^2=-X-\rho_p\).
The remaining constant is
\((1-4\rho_p)(c^2+c)+\rho_p(1+z)-\rho_p\).
Since \(c\equiv0\pmod z\), the slope \(1+2c\) is a unit.
In the successive equations for the coefficients of \(c\),
each new coefficient occurs with multiplier one.
The only scalar division is by \(1-4\rho_p=-p\), a unit by
\eqref{eq:fourier-two-local-discriminant}. Thus both coordinate changes and their
inverses are sparse two-by-two grids and power scalings
over the short jet.

Apply the inverse near-one transport to each operand.
Lift each resulting coordinate to its unique polynomial
of degree less than \(r\) in \(t-1\), then express it in
powers of \(t\).  Multiply in the deformed sector at zero
and recover the polynomial product before returning
to the short jet at one.
To justify this recovery, observe that a product of basis monomials wraps at most once on each
binomial axis and reduces at most once on each quadratic
axis.  Its structure coefficient has degree at most
\(\lvert Q\rvert\) in the Gaussian case, or at most
\(2\lvert Q\rvert\) at two.
Together with the two input degrees, the product has
degree at most \(2r-2+\lvert Q\rvert\) or
\(2r-2+2\lvert Q\rvert\).
Consequently the choices
\[
 H_Q=2r+\lvert Q\rvert\le3r
       \quad\hbox{in the Gaussian case},\qquad
 H=2r+2d\le4r
       \quad\hbox{at two}
 \tag{P30}
 \label{eq:fourier-protected-jet-heights}
\]
recover the entire relevant polynomial from its zero-endpoint
jet.  Reading it at \(1+z\), truncating to \(z^r\), and
applying the forward near-one transport gives the original
sector product exactly.  We never evaluate an arbitrary
truncated power series at \(1\).
The sector with \(Q=\varnothing\) is included. Its
transforms are identities and the same degree bound applies.

\par\smallskip\noindent\textbf{Linear work of the endpoint maps.}\quad
The near-one changes are sparse grids, hence bounded-depth
protected words.  At zero, the quadratic evaluations and
power scalings are also bounded-depth grids. The remaining
binomial evaluations and interpolations have the words of
Lemma~\ref{lem:fourier-protected-ring-transforms}.
The simultaneous prime conversions use \(O(N)\) short-jet
registers in total. The endpoint transforms within sector \(Q\)
use \(O(w_Q)\) jet registers. Both have depth \(O(1+\log B)\).
Using the larger bound
\(O((1+\ln B)^2)\) accommodates all slot padding with one
absolute constant.

The change between the \(t\)-basis and the \((t-1)\)-basis
requires no divisions.  Split a polynomial as
\(f_0+t^a f_1\), translate both smaller polynomials
recursively, and multiply the second by the fixed
\((t\pm1)^a\). At each level the total translated length
is \(O(h)\), and there are \(O(1+\log h)\) levels.
Using fixed-input convolution as in
\eqref{eq:fourier-protected-word-cost}, this costs
\[
 O\bigl(eh(1+\log h)\mu(s)\bigr)
 \tag{P31}
\]
per sector coordinate.  The formulas for both endpoints
use only a bounded number of such translations and
fixed multiplications.

Since \(H_Q\le3r\) or \(H\le4r\), every fixed
coefficient calculation fits the common cutoff
\(s=6er\) or \(8er\).
Equations~\eqref{eq:fourier-protected-word-cost},
\eqref{eq:fourier-sector-volume}, and
\eqref{eq:fourier-local-packing-conditions} bound the
sum of all linear stages by
\[
 O_\beta\!\left(
 erN(1+\ln B)^2
 \bigl((1+\log n)^\beta
       +(1+\ln(2+r))\mu(s)\bigr)\right).
 \tag{P32}
\]
All semilocal choices alter only fixed coefficients.
Thus the implied constant is uniform in the protected
set \(L\), including its cardinality.

\par\smallskip\noindent\textbf{Three child products per transformed coordinate.}\quad
Each long-jet value has two quadratic coefficient
components over \(S\).  Before reduction by the monic
degree-\(e\) polynomial, flatten a component's \(Z,z\)
monomials with spacing \(2e-1\).
An operand of \(Z\)-degree less than \(e\) and
\(z\)-degree less than \(H_Q\) or \(H\) fits in length
\(2eH_Q\) or \(2eH\).  The three ordinary child products
needed for the quadratic multiplication are
\[
 ac,\qquad bd,\qquad (a+b)(c+d).
 \tag{P33}
\]
Recombination, fixed monic reduction, and jet truncation
are \(S\)-linear maps.  In the Gaussian case, for example,
the two resulting components are \(ac-bd\) and
\((a+b)(c+d)-ac-bd\). For the cubic-root quadratic
relation the latter component has one additional
subtraction of \(bd\).
No additional nonlinear call is hidden in these reductions.

There are \(w_Q\) transformed coordinates in sector \(Q\).
Thus in the Gaussian case every child length is at most
\(6er\), and
\[
 \sum_jl_j
   \le \sum_Q3(2eH_Q)w_Q
   \le18erN\le162n.
 \tag{P34}
\]
At two every child length is at most \(8er\), and
\[
 \sum_jl_j\le3(2eH)N\le24erN\le216n.
 \tag{P35}
\]
For each operand the same three child encoders take the first component, the second, and their sum.

\par\smallskip\noindent\textbf{Packing ordinary inputs and gathering the output.}\quad
The distinct prime axes identify their product cyclic
group with a cyclic group of order \(N\) by the Chinese
remainder theorem.  Work first in the original
coefficient and jet power basis.  Put
\[
 e_0=\lceil e/2\rceil,\qquad
 r_0=\lceil r/2\rceil,\qquad
 N_0=\lceil N/2\rceil.
\]
Then \(e_0r_0N_0\ge erN/8\ge n\).
Encode the coefficient indexed by
\(j=i+e_0v+e_0r_0w\), \(0\le j<n\), at
the basis monomial \(Z^i z^v X^w\) in the constant
quadratic coefficient.  Here
\(i<e_0\), \(v<r_0\), and \(w<N_0\).
In a product of two such monomials,
\[
 i+i'<e,\qquad v+v'<r,\qquad w+w'<N.
\]
There is therefore no reduction by the coefficient
polynomial, no jet truncation loss, and no cyclic wrap.
Gather a resulting coefficient into output index
\[
 i+i'+e_0(v+v')+e_0r_0(w+w').
\]
This is exactly the sum of the two original indices.
Different triples with the same weight are added, so
positional carries are retained correctly.
The packing, zero padding, and gathering have total
linear cost \(O(erN)\).

Compose this common packing with the common prime and
endpoint maps, the three-product encoders, and the
decoder just described.  The algebraic identity is
\eqref{eq:fourier-open-linear-reduction}.
The child counts are
\eqref{eq:fourier-two-local-children} and
\eqref{eq:fourier-dyadic-local-children}. The linear cost
is \eqref{eq:fourier-protected-local-work}.
Every coefficient belongs to the stated protected
ring throughout.  This completes the proof.
\end{proof}

\subsection{A uniform sieve for two linear forms}

\begin{lemma}[A coefficient-uniform two-linear-form sieve]
\label{lem:fourier-uniform-prime-pair-sieve}
There is an absolute constant \(C\) such that, for every positive
integer \(h\) and every real \(X\ge2\),
\[
 \#\{q\le X:q\text{ and }hq+1\text{ are prime}\}
 \le C\frac{X}{(\ln X)^2}\frac{h}{\varphi(h)}.
\]
One may take \(C=2^{21}+2\).
\end{lemma}

The proof applies Selberg's general quadratic sieve, in the form of
\cite[Section~2, Theorem~30]{Tao2015SelbergSieveRead}.
Its denominator is compared with a finite Euler product. A first-moment
bound keeps a fixed fraction of that product below the truncation, with
all dependence on \(h\) isolated in \(\varphi(h)/h\).
The elementary prime estimate uses Chebyshev's binomial argument
\cite[Proposition~12]{Tao2014MertensRead}.

\begin{proof}
We first record the explicit elementary estimate
\begin{equation}
\label{eq:fourier-chebyshev-log-moment}
 \vartheta(t):=\sum_{p\le t}\ln p\le4t\ln2,
 \qquad
 \sum_{p\le z}\frac{\ln p}{p}\le8\ln z\quad(z\ge2).
\end{equation}
For an integer \(m\ge1\), every prime in \((m,2m]\)
divides \(\binom{2m}{m}\), and every prime in
\((m+1,2m+1]\) divides \(\binom{2m+1}{m}\).
The binomial theorem bounds these coefficients by \(2^{2m}\)
and \(2^{2m+1}\), respectively. For the first inequality,
induction bounds the even step by \((4m+2m)\ln2\le4(2m)\ln2\),
and the odd step by \((4(m+1)+2m+1)\ln2
\le4(2m+1)\ln2\) for \(m\ge1\). The smaller integers are direct.
The real case follows by taking the integer part. Partial summation gives
\[
 \sum_{p\le z}\frac{\ln p}{p}
 =\frac{\vartheta(z)}z+\int_2^z\frac{\vartheta(t)}{t^2}\,dt
 \le4\ln2(1+\ln z)
 \le8\ln z.
\]

Suppose first that \(h\) is even and \(X\ge2^{1024}\).
Set
\[
 R=X^{1/16},\qquad z=R^{1/64}=X^{1/1024},\qquad
 P=\prod_{p\le z}p.
\]
For \(p\mid P\), exclude the residues on which
\(n(hn+1)\equiv0\pmod p\). Their number is
\[
 \omega(p)=
 \begin{cases}1,&p\mid h,\\2,&p\nmid h.\end{cases}
\]
In particular \(\omega(2)=1\), and \(0<\omega(p)<p\)
for every such prime. Put
\(g(p)=\omega(p)/p\) and
\(H(p)=g(p)/(1-g(p))=\omega(p)/(p-\omega(p))\),
and extend both functions multiplicatively on squarefree divisors of
\(P\). Let
\[
 J=\sum_{\substack{d\mid P\\d\le R}}H(d),\qquad
 J_\infty=\sum_{d\mid P}H(d)
          =\prod_{p\mid P}(1-g(p))^{-1}.
\]
The finite product has logarithmic first moment
\[
 \frac1{J_\infty}\sum_{d\mid P}H(d)\ln d
 =\sum_{p\mid P}\frac{H(p)}{1+H(p)}\ln p
 =\sum_{p\le z}\frac{\omega(p)\ln p}{p}
 \le16\ln z=\tfrac14\ln R.
\]
Consequently the terms with \(d>R\) have total weight at most
\(J_\infty/4\), and \(J\ge J_\infty/2\).
For \(p\nmid h\),
\((1-2/p)^{-1}\ge(1-1/p)^{-2}\), whereas for \(p\mid h\)
the factor is \((1-1/p)^{-1}\). Hence
\[
 J_\infty
 \ge\prod_{\substack{p\le z\\p\mid h}}(1-1/p)
       \prod_{p\le z}(1-1/p)^{-2}
 \ge\frac{\varphi(h)}h(\ln z)^2.
\]
For the last inequality, the finite Euler product
\(\prod_{p\le z}(1-1/p)^{-1}\) includes every term
\(1/n\) with \(1\le n\le\lfloor z\rfloor\), whose sum is
at least \(\ln(\lfloor z\rfloor+1)\ge\ln z\).
Thus
\[
 J\ge\frac{\varphi(h)}{2h}\frac{(\ln X)^2}{1024^2}.
\]

By the Chinese remainder theorem, the excluded classes modulo a
squarefree \(d\mid P\) number
\(\omega(d)=\prod_{p\mid d}\omega(p)\).
Their count in \([1,X]\) is \(Xg(d)+r_d\), with
\(|r_d|\le\omega(d)\). Selberg's theorem, with level
\(D=R^2\), bounds the number of survivors by
\[
 \frac XJ+
 \sum_{\substack{d\mid P\\d\le R^2}}\tau_3(d)|r_d|
 \le\frac XJ+R^8.
\]
Indeed \(d\) is squarefree, so the summand is at most
\(3^{\nu(d)}2^{\nu(d)}=6^{\nu(d)}\le d^3\), where
\(\nu(d)\) is the number of distinct prime factors. There are at most
\(R^2\) summands, each at most \((R^2)^3\).
A prime pair with \(q>z\) survives, since both its prime values
exceed \(z\). The omitted pairs with \(q\le z\) number at most
\(z\). Therefore the desired count is at most
\[
 2^{21}\frac{h}{\varphi(h)}\frac{X}{(\ln X)^2}
       +X^{1/2}+X^{1/1024}.
\]
For \(X\ge2^{1024}\), one has \((\ln X)^2\le X^{1/2}\).
For example, putting \(u=\ln X\), the quotient
\(e^{u/2}/u^2\) is increasing for \(u\ge4\) and exceeds one
already at \(u=16\). The two error terms are therefore at most
\(2X/(\ln X)^2\). Since \(h/\varphi(h)\ge1\), the
claimed constant follows.

If \(2\le X<2^{1024}\), the trivial count is at most \(X\),
while \((\ln X)^2<2^{20}<C\). The same bound holds uniformly
in \(h\). Finally, if \(h\) is odd, any prime \(q>2\)
makes \(hq+1\) an even integer greater than two. There is at
most the single pair with \(q=2\). The preceding small-range
estimate or, in the large range, \((\ln X)^2\le X^{1/2}\),
again gives the required bound. No constant depends on \(h\).
\end{proof}

\subsection{Arithmetic inputs for the separated prime lists}

The only analytic progression input in this subsection is the classical
Siegel--Walfisz theorem. By the form in
\cite[Exercise~64, following Theorem~62]{Tao2014PrimeNumberTheoremRead},
for each fixed \(A>0\), uniformly in primitive residue classes
\(a\pmod q\) with \(q\le(\ln x)^A\),
\[
 \psi(x;q,a):=\sum_{\substack{m\le x\\m\equiv a\pmod q}}
               \Lambda(m)
 =\frac{x}{\varphi(q)}+
       O_A\bigl(x\exp(-c_A\sqrt{\ln x})\bigr),
 \qquad c_A>0.
\]
The constants may be ineffective. Only existence of a fixed threshold
is used below. The circuit families under construction are nonuniform.
The uniformity in a varying linear coefficient comes instead from
Lemma~\ref{lem:fourier-uniform-prime-pair-sieve}, whose proof uses the
general Selberg inequality with a cutoff independent of the
coefficient.

\begin{lemma}[Small progressions and a fixed residue class]
\label{lem:fourier-integral-small-progressions}
For all sufficiently large integers \(B\), write
\[
 \mathcal P_B=\{p:\ p\text{ prime},\ B/2<p\le B\},
 \qquad D_B=|\mathcal P_B|.
\]
There is an absolute constant \(C_1\) such that
\[
 D_B\ge\frac{B}{4\ln B},\qquad
 \#\{p\in\mathcal P_B:\ell\mid p-1\}
 \le\frac{D_B}{\ell-1}+\frac{C_1B}{(\ln B)^6}
\]
for every prime \(3\le\ell\le(\ln B)^4\). Moreover,
\[
 \sum_{\substack{p\in\mathcal P_B\\p\equiv3\pmod4}}\ln p
 \ge\frac{B}{32}.
\]
\end{lemma}

\paragraph{Proof outline.}
Apply Siegel--Walfisz with one fixed logarithmic modulus range. Removing
prime powers and partial summation transfer its estimate to prime counts.
Subtracting the estimates at \(B\) and \(B/2\) gives the same main
dyadic integral in every residue class. The unrestricted dyadic count
then supplies the normalization in the collision estimate.

\begin{proof}
We spell out the uniform transfer to prime counts. For any fixed
modulus \(q\le(\ln B)^4\), and for
\(t\in[\sqrt{B/2},B]\), one has
\(q\le(\ln t)^{12}\) when \(B\) is sufficiently large.
Use Siegel--Walfisz with \(A=12\). The exponential error is at most
\(C_jt/(\ln t)^j\) for every fixed \(j\), uniformly over this
entire interval. Removing prime powers changes \(\psi\) by at most
\(O(\sqrt t(\ln t)^2)\), uniformly in the residue class, since each
prime-power base is at most \(\sqrt t\), there are at most
\(\log_2t\) exponents, and each summand is at most \(\ln t\).
Thus the same estimate with arbitrary fixed logarithmic saving holds
for the prime-weighted count \(\vartheta(t;q,a)\).

For \(x=B\) or \(x=B/2\), partial summation gives
\[
 \pi(x;q,a)=\frac{\vartheta(x;q,a)}{\ln x}
       +\int_2^x\frac{\vartheta(t;q,a)}{t(\ln t)^2}\,dt.
\]
Below \(\sqrt x\), the trivial bound
\(\vartheta(t;q,a)\le t\ln t\) makes the contribution
\(O(\sqrt x\ln x)\), including the corresponding main integral.
Above \(\sqrt x\), use the uniform estimate just proved, with
\(j=8\). The error integral is
\(O(x/(\ln x)^8)\), by \(\ln t\ge\tfrac12\ln x\).
After adjusting an absolute constant, this proves
\[
 \pi(x;q,a)=\frac{\operatorname{Li}(x)}{\varphi(q)}
                  +O\left(\frac{B}{(\ln B)^8}\right)
 \quad(x=B,B/2),
\]
uniformly in the stated moduli and primitive residue classes.
The harmless additive constant in the convention for
\(\operatorname{Li}\) is absorbed in the error.

Set \(L_B=\int_{B/2}^Bdt/\ln t\). Taking \(q=1\) yields
\[
 D_B=L_B+O(B/(\ln B)^8),\qquad
 L_B\ge\frac{B}{2\ln B}.
\]
This gives \(D_B\ge B/(4\ln B)\) for sufficiently large \(B\).
For a prime \(\ell\) in the specified range, take
\((q,a)=(\ell,1)\) and subtract the endpoint estimates to obtain
\[
 \#\{p\in\mathcal P_B:p\equiv1\pmod\ell\}
 =\frac{L_B}{\ell-1}+O(B/(\ln B)^8)
 =\frac{D_B}{\ell-1}+O(B/(\ln B)^8).
\]
The asserted weaker logarithmic saving follows, with one constant
independent of \(\ell\).

Finally take \((q,a)=(4,3)\). The dyadic count is
\(L_B/2+O(B/(\ln B)^8)\), hence at least
\(B/(8\ln B)\) eventually. Every counted prime has logarithm at
least \(\ln(B/2)\ge\tfrac12\ln B\) for \(B\ge4\). This
gives the stronger lower bound \(B/16\), and therefore the stated
\(B/32\).
\end{proof}

\begin{lemma}[A uniform rough-predecessor bound]
\label{lem:fourier-integral-rough-predecessors}
There is an absolute constant \(K\) such that, for every real
\(B\ge8\) and every \(0<\eta\le1/4\), the number
\(R(B,\eta)\) of primes \(p\le B\) for which \(p-1\) has
a prime factor exceeding \(B^{1-\eta}\) satisfies
\[
 R(B,\eta)\le
 K\left(\eta+\frac1{\ln B}\right)\frac{B}{\ln B}.
\]
Their total logarithmic mass is at most
\(K(\eta+1/\ln B)B\). If the constant in
Lemma~\ref{lem:fourier-uniform-prime-pair-sieve} is \(C_0\), one
may take \(K=6C_0\).
\end{lemma}

\paragraph{Proof outline.}
Write a rough predecessor as \(p-1=hq\), where the large prime
factor \(q\) forces \(h\le B^\eta\). Apply the coefficient-uniform
prime-pair estimate for each \(h\). An elementary divisor identity
then bounds the sum of \(1/\varphi(h)\) by a logarithm, with an
absolute constant.

\begin{proof}
Write \(\mu_{\rm M}\) for the M\"obius function. For every real \(Y\ge1\),
\[
 \sum_{h\le Y}\frac1{\varphi(h)}
 \le\exp(1)(1+\ln Y)<3(1+\ln Y).
\]
To see this, the multiplicative identity
\[
 \frac h{\varphi(h)}=
       \sum_{d\mid h}\frac{\mu_{\rm M}(d)^2}{\varphi(d)}
\]
is verified on prime powers, where the right side is
\(1+1/(p-1)=p/(p-1)\). Summing with \(h=dm\) gives
\[
 \sum_{h\le Y}\frac1{\varphi(h)}
 =\sum_{d\le Y}\frac{\mu_{\rm M}(d)^2}{d\varphi(d)}
       \sum_{m\le Y/d}\frac1m
 \le(1+\ln Y)\prod_p\left(1+\frac1{p(p-1)}\right).
\]
The product is at most
\(\exp(\sum_{m\ge2}1/(m(m-1)))=\exp(1)\). This also justifies its
convergence without any prime-distribution input.

For a counted \(p\), choose a prime divisor
\(q>B^{1-\eta}\) of \(p-1\) and put \(h=(p-1)/q\).
Then \(h\le B^\eta\), both \(q\) and \(hq+1\) are prime,
and \(q\le B/h\). In fact \(q>B^{3/4}\) makes \(q\) unique,
since two such factors would have product greater than \(B\).
For \(h\le B^\eta\), the sieve parameter
\(X=B/h\) satisfies \(X\ge B^{3/4}\ge2\), and
\(\ln X\ge\tfrac34\ln B\). Hence
\begin{align*}
 R(B,\eta)
 &\le\sum_{h\le B^\eta}
       C_0\frac{B/h}{(\ln(B/h))^2}\frac h{\varphi(h)}\\
 &\le\frac{16C_0B}{9(\ln B)^2}
       \sum_{h\le B^\eta}\frac1{\varphi(h)}\\
 &\le\frac{16C_0}{3}
       \left(\eta+\frac1{\ln B}\right)\frac{B}{\ln B}.
\end{align*}
Increasing the constant to \(6C_0\) proves the first assertion.
Multiplication by \(\ln B\) proves the logarithmic-mass bound.
\end{proof}

\paragraph{Exact relation to the prime-list construction.}
The two preceding lemmas establish estimates (A)--(B) used in
Lemma~\ref{lem:fourier-integral-prime-lists}. The same progression
lemma supplies the \(B/32\) residue-class mass used in
Lemma~\ref{lem:fourier-integral-at-two-primes}. The rough-predecessor
lemma bounds what is removed. Thus the coloring and packing deductions
have no remaining number-theoretic assumption beyond the cited
Siegel--Walfisz theorem and the fully proved uniform sieve lemma.

\subsection{Prime lists with disjoint odd supports}

Dvir and Liu use smooth predecessors and Fourier factors in
multiplicative residue coordinates
\cite[Sections~4--5, especially Lemma~4.15 and Theorem~4.7]{DvirLiu2020Read}.
For the integral algorithm smoothness controls the size of the
coefficient order, but we need a second property as well.
Across two lists we must separate all odd prime divisors of
\(p(p-1)\). A prime in the address length of one list must
even avoid the predecessors in the other.

For an integer \(B\ge8\), let
\[
 \mathcal P_B=\{p:\ p\text{ prime},\ B/2<p\le B\},
 \qquad D_B=|\mathcal P_B|.
\]
For \(0<\eta\le1/4\), write \(\mathcal E_{B,\eta}\)
for those \(p\in\mathcal P_B\) whose predecessor \(p-1\)
has no prime factor exceeding \(B^{1-\eta}\). Let
\(R(B,\eta)\) count all primes \(p\le B\) with a prime
factor of \(p-1\) exceeding that threshold.

The quantitative arithmetic inputs used in this subsection are
\[
 D_B\ge\frac{B}{4\ln B},\qquad
 \#\{p\in\mathcal P_B:\ell\mid p-1\}
 \le\frac{D_B}{\ell-1}+\frac{CB}{(\ln B)^6}
 \quad\bigl(\ell\text{ prime},\ 3\le\ell\le(\ln B)^4\bigr),
 \tag{A}
\]
for one constant \(C\) and all sufficiently large \(B\), and
\[
 R(B,\eta)\le
 K\left(\eta+\frac1{\ln B}\right)\frac B{\ln B}
 \quad(0<\eta\le1/4),
 \tag{B}
\]
for one absolute constant \(K\). The small-progression input
in (A) is the Siegel--Walfisz estimate with a fixed logarithmic
modulus range. Estimate (B) bounds the number of primes with
a large prime divisor of their predecessor.
Having established these estimates, we will count collisions
of prime factors and color the remaining supports.

\begin{lemma}[Separated prime lists]
\label{lem:fourier-integral-prime-lists}
The estimates (A)--(B) imply that there is \(0<\eta\le1/4\)
such that, for every \(\varepsilon>0\) and all sufficiently large
integers \(B\), there are \(\mathcal R,\mathcal S\subseteq
\mathcal E_{B,\eta}\) satisfying
\[
 |\mathcal R|,|\mathcal S|\ge B^{1-\varepsilon}
\]
and such that no odd prime divides both \(p(p-1)\) and
\(q(q-1)\) for any \(p\in\mathcal R,q\in\mathcal S\).
\end{lemma}

\paragraph{Proof outline.}
Most ordered pairs remain after deleting rough predecessors and
collisions at odd primes. Small collision moduli are controlled
by (A), and large moduli by counting all multiples. Randomly
coloring the prime supports then turns many disjoint pairs into
two large lists whose supports are disjoint across the lists.

\begin{proof}
Write \(D=D_B\), \(L=\ln B\),
\(H=\lfloor L^4\rfloor\), and \(a=CB/L^6\).
For an odd prime \(\ell\), let
\(d_\ell=\#\{p\in\mathcal P_B:\ell\mid p-1\}\).
The sum over small moduli satisfies
\[
 \sum_{\substack{3\le\ell\le H\\\ell\text{ prime}}}d_\ell^2
 \le \frac54D^2\sum_{\ell\text{ odd prime}}
                  \frac1{(\ell-1)^2}+5Ha^2
 \le\frac58D^2+5Ha^2.
\]
Here \((x+a)^2\le\tfrac54x^2+5a^2\), and
\[
 \sum_{\ell\text{ odd prime}}\frac1{(\ell-1)^2}
 \le\frac14\sum_{j\ge1}\frac1{j^2}\le\frac12.
\]
The last inequality follows by bounding the tail after its first
term by \(\int_1^\infty t^{-2}\,dt=1\).
For \(\ell>H\), even without primality of \(p\), there are
at most \(B/\ell\) positive multiples of \(\ell\) that can
equal \(p-1\). Thus
\[
 \sum_{\substack{\ell>H\\\ell\text{ prime}}}d_\ell^2
 \le B^2\sum_{j>H}\frac1{j^2}\le\frac{B^2}{H}.
\]

For distinct primes \(p,q\in\mathcal P_B\), neither can divide
the other's predecessor. Indeed \(p\mid q-1\), together with
\(p>B/2\) and \(q\le B\), would force \(q-1=p\), which
is incompatible with both primes being odd. Hence a common odd
prime factor of \(p(p-1)\) and \(q(q-1)\) must divide both
predecessors. If \(G\) counts the ordered eligible pairs with
disjoint odd supports, the union bound therefore gives
\[
 D^2\le G+2R(B,\eta)D+D
             +\frac58D^2+5Ha^2+\frac{B^2}{H}.
\]
Choose \(\eta\le\min(1/4,1/(512K))\). For sufficiently
large \(B\), (A)--(B) give \(R(B,\eta)\le D/64\), while
\(D\ge16\) and
\[
 5Ha^2+B^2/H=o(D^2)\le D^2/8.
\]
It follows that \(G\ge D^2/8\). In particular, for every
\(\delta>0\), eventually \(G\ge B^{2-\delta}\).

For an eligible prime \(p\), let
\(A_p=\{\ell:\ell\text{ odd prime},\ell\mid p(p-1)\}\).
Uniformly for integers \(m\le B^2\), the number \(r\) of
distinct prime factors is \(o(\ln B)\). To see this without
any prime-distribution estimate, their product is at least
\(r!\), and for \(r\ge4\),
\[
 \ln(r!)\ge\frac r2\ln(r/2).
\]
Since \(\ln m\le2\ln B\), a lower bound
\(r\ge c\ln B\) for a fixed \(c>0\) is impossible for large
\(B\). Thus, for every \(\delta>0\), eventually
\(2^{2|A_p|}\le B^\delta\) simultaneously for all eligible
\(p\).

Color independently every prime appearing in these finite
supports red or blue, each with probability one half. Let
\(\mathcal R\) consist of primes with entirely red support and
\(\mathcal S\) of primes with entirely blue support. Across
these two lists the supports are automatically disjoint. A
specified ordered pair with disjoint supports belongs to
\(\mathcal R\times\mathcal S\) with probability
\(2^{-|A_p|-|A_q|}\). Use \(\delta=\varepsilon/2\) both
in the pair-count bound and in the uniform support bound. The
expected product \(|\mathcal R||\mathcal S|\) is at least
\(B^{2-\varepsilon}\). One coloring attains that expectation.
A bound on the two expectations separately would allow the
lists to be large for different colorings. Here each list has
at most \(B\) members, so both have at least
\(B^{1-\varepsilon}\) members.
\end{proof}

\begin{lemma}[An odd-order list at the prime two]
\label{lem:fourier-integral-at-two-primes}
In addition to (B), use the prime-number theorem in the fixed
progression \(p\equiv3\pmod4\). There are
\(0<\eta_0\le1/4\) and \(c>0\) such that, for all sufficiently
large \(B\), the primes \(p\in(B/2,B]\) with \(p\ge7\),
\(p\equiv3\pmod4\), and \(p-1\) having all prime factors at
most \(B^{1-\eta_0}\), have logarithmic mass at least \(cB\).
\end{lemma}
\begin{proof}
The progression theorem gives logarithmic mass at least \(B/32\)
in that dyadic interval, for large \(B\). By (B), the logarithmic
mass lost by deleting all rough predecessors is at most
\(KB(\eta_0+1/\ln B)\). Choose
\(\eta_0\le\min(1/4,1/(256K))\), then take \(B\) large
enough that \(K/\ln B\le1/256\). The remaining mass is at
least \(B/32-B/128\ge B/64\). Deleting the finitely many
primes below seven has no effect once the dyadic interval lies
above seven. Thus \(c=1/64\) is permissible after a threshold.
\end{proof}

\begin{lemma}[Finite prime and jet packing]
\label{lem:fourier-integral-finite-packing}
Let \(P\) be a finite set of primes in \([3,B]\), and let
\(n,e\) be positive integers. If
\[
 \sum_{p\in P}\ln p>2\ln n,\qquad eB^2\le n,
\]
there are a nonempty subset \(A\subseteq P\) and a positive
integer \(r\), writing \(N=\prod_{p\in A}p\), such that
\[
 8n\le eNr\le9n,\qquad
 B\le r\le8B^2+1,\qquad |A|\le B,\qquad N\le n.
\]
The coefficient degree \(e\) is fixed before choosing \(A\).
\end{lemma}
\begin{proof}
Choose a subset \(A\) of maximum cardinality subject to
\(eB\prod_{p\in A}p\le n\). Every singleton is feasible by
\(eB^2\le n\), so \(A\) is nonempty. The product of all
primes in \(P\) exceeds \(n^2\), so \(A\ne P\).
For any omitted prime \(q\), maximality gives
\(eBqN>n\). Since \(q\le B\),
\[
 \frac n{eB^2}<N\le\frac n{eB}.
\]
Take \(r=\lceil8n/(eN)\rceil\). These inequalities give
\(8B\le r\le8B^2+1\), and
\(8n\le eNr<8n+eN\le9n\). Distinct primes at most \(B\)
give \(|A|\le B\). Feasibility also implies \(N\le n\).
All choices are finite.
\end{proof}

\begin{lemma}[Three compatible packed boxes]
\label{lem:fourier-integral-packing}
The preceding prime-list conclusions give one fixed
\(0<\sigma<1\) with the following property for all sufficiently
large \(n\). One can choose three boxes indexed by \(i=0,1,2\),
the first of odd order and the other two dyadic. Write
\(M_i\) for the root orders, \(e_i\) for the coefficient
degrees, \(N_i\) for the products of the prime axes and
\(r_i\) for the jet lengths. The prime cutoffs \(B_i\) satisfy
\(B_1=B_2\) and \(B_i\le(\ln n)^2\). The parameters satisfy
\[
 8n\le e_iN_ir_i\le9n,\qquad
 B_i\le r_i\le8B_i^2+1,\qquad N_i\le n.
\]
The odd box has prime axes \(p\equiv3\pmod4\), all at least
seven, and an odd root order containing every \((p-1)/2\) and
every ternary radix \(3^j\le8B_0\). The two dyadic root orders
contain every predecessor \(p-1\) in their respective pools and
every binary radix \(2^j\le8B_1\). The integers \(M_1N_1\)
and \(M_2N_2\) have no odd prime divisor in common.
Finally,
\[
 s=\max(8e_0r_0,6e_1r_1,6e_2r_2)
 \quad\text{satisfies}\quad \ln s\le(\ln n)^\sigma.
\]
Every root order and coefficient degree is chosen from its full
prime pool before selecting the smaller set of actual axes.
\end{lemma}

\paragraph{Proof outline.}
Form each root order first from smooth predecessors, so its
logarithm is sublinear in the parent logarithm. The odd list uses
a cutoff proportional to \(\ln n\). The two separated lists
use a slightly larger power of \(\ln n\) to retain enough primes
after coloring. The finite packing lemma then fills a box of
volume between \(8n\) and \(9n\) without changing the root order.

\begin{proof}
For \(B\) large and \(0<\theta\le1/4\), define the common
smooth order
\[
 Q(B,\theta)=\prod_{\substack{\ell\le B^{1-\theta}\\\ell\text{ prime}}}
       \ell^{\lfloor\ln(8B)/\ln\ell\rfloor}.
\]
Every \(B^{1-\theta}\)-smooth predecessor of a prime at most
\(B\) divides this integer. Every binary or ternary radix at
most \(8B\) also divides it once its base is below the smoothness
cutoff. Counting possible primes by possible integers gives
\[
 \ln Q(B,\theta)\le B^{1-\theta}\ln(8B).
\]

The order \(Q(B,\theta)\) is a bound. Taking it for both
dyadic boxes would put the same odd primes into both orders.
We take the actual least common multiples for the two pools
separately, before selecting any subset of axes.

Write \(T=\ln n\). For the odd box take
\(B_0=\lceil3T/c\rceil\) and the full pool from
Lemma~\ref{lem:fourier-integral-at-two-primes}. Let \(M_0\)
be the least common multiple of its half-predecessors
\((p-1)/2\) and the largest power of three not exceeding
\(8B_0\). This order is odd and divides \(Q(B_0,\eta_0)\).
Put \(e_0=\varphi(M_0)\). The pool has logarithmic mass at
least \(cB_0\ge3T>2T\), and
\[
 \ln\bigl(8e_0(8B_0^2+1)\bigr)
 =O(T^{1-\eta_0}\ln T)
 \le T^{1-\eta_0/2}
\]
eventually. In particular \(e_0B_0^2\le n\), so the finite
packing lemma supplies its axes and \(r_0\).

For the two dyadic boxes use the fixed \(\eta\) from
Lemma~\ref{lem:fourier-integral-prime-lists} and set
\(B=\lceil T^{1+\eta/3}\rceil\). Choose its two full pools
with \(\varepsilon=\eta/8\). Since
\[
 (1+\eta/3)(1-\eta/8)>1,
\]
each pool has at least \(B^{1-\eta/8}>2T\) primes eventually,
and hence logarithmic mass greater than \(2T\). For each pool
\(P_i\), let
\[
 M_i=\operatorname{lcm}\left(2^{\lfloor\log_2(8B)\rfloor},
                              \operatorname{lcm}_{p\in P_i}(p-1)\right).
\]
Choose the coefficient degree
\(e_i=\varphi(M_i)/2\), the degree of the explicit monic
Gaussian factor in Lemma~\ref{lem:fourier-protected-local-reductions}.
Since \(8\mid M_i\), this is a positive integer, and
\(1\le e_i\le M_i\le Q(B,\eta)\). This free algebra rank is
fixed before choosing any actual axes. No identification with a
minimal field-extension degree is needed.
Now
\[
 \ln\bigl(6e_i(8B^2+1)\bigr)
 =O\left(T^{(1+\eta/3)(1-\eta)}\ln T\right)
 \le T^{1-\eta/2},
\]
because
\((1+\eta/3)(1-\eta)=1-2\eta/3-\eta^2/3<1-\eta/2\).
Again \(e_iB^2\le n\), so the finite packing lemma applies.

An odd prime dividing \(M_iN_i\) divides \(p(p-1)\) for
some prime in the corresponding full pool. Indeed a factor of the
root order comes from a predecessor, while a factor of the
address product comes from a selected axis. Thus the separation
of the full pools implies disjoint odd supports of
\(M_1N_1\) and \(M_2N_2\), even after selecting subsets.
All cutoffs are at most \(T^2\) for large \(T\). Taking
\[
 \sigma=\max(1-\eta_0/2,1-\eta/2)<1
\]
gives every asserted child-length bound. The chosen degrees,
root orders and lists are independent of the protected sets
subsequently requested by the three-list assembly.
\end{proof}

\subsection{Clearing and combining the local programs}

Write \(R_L=S_L\) for the protected localization already defined.
We now denote the common encoder and decoder in
\eqref{eq:fourier-open-linear-reduction} by \(F\) and \(H\).
An open convolution reduction of length \(n\) over \(R_L\)
has a finite list of positive child lengths \((m_j)_{j\in J}\),
one linear encoder
\[
 F:R_L^n\longrightarrow\bigoplus_{j\in J}R_L^{m_j},
\]
used separately on each operand, and a linear decoder
\[
 H:\bigoplus_{j\in J}R_L^{2m_j-1}\longrightarrow R_L^{2n-1}.
\]
Writing \(*\) for ordinary polynomial convolution, correctness means
\[
 H\bigl((F_jx*F_jy)_{j\in J}\bigr)=x*y.
\]
If encoder and decoder use respectively \(a\) and \(b\) binary
weighted linear gates, their charged linear work is \(2a+b\).
Coordinate permutations, storage and readout selections are free.
When an open reduction is converted into an arithmetic program,
all prescribed readout scalings will be charged explicitly.

\begin{lemma}[Clearing protected denominators]
\label{lem:fourier-integral-clearing}
An open convolution reduction over \(R_L\) can be replaced by
an integer open reduction with exactly the same child lengths and
the same encoder and decoder gate counts. Its output is
\(D(x*y)\), for a positive integer \(D\) divisible by no prime
in \(L\).
\end{lemma}

\paragraph{Proof outline.}
Rescale each intermediate linear wire to clear its denominators.
Align every coordinate of one child block to a common scale on
both operands. That child's product then has the square of this
scale. Clear the decoder with those input scales and align all
final outputs once more.

\begin{proof}
Here is the elementary rescaling rule, including prescribed
nonunit input scales. Suppose a rational linear program receives
\(\delta_i x_i\), where every \(\delta_i\) is a positive integer
with prime divisors outside \(L\). If an original gate computes
\(av+bw\), and the available integer wires are \(\delta_vv\)
and \(\delta_ww\), choose \(\delta\) to be the least common
multiple of the positive reduced denominators of
\(a/\delta_v\) and \(b/\delta_w\). The gate with integer coefficients
\(\delta a/\delta_v\) and \(\delta b/\delta_w\) computes
\(\delta(av+bw)\). These denominators divide the original denominators
times the respective input scales. Thus neither they nor
their least common multiple contain a prime in \(L\). The same rule applies to a scaled readout. Induction
on the gates gives a program of unchanged length computing a
positive integer multiple of each original output, with all
scales avoiding \(L\).

The scales within a child matter. For instance, scaling the
entries of both length-three operands by \(1,2,3\) weights the
terms \(x_0y_2\) and \(x_1y_1\) in the same coefficient by
\(3\) and \(4\). A scalar on that output cannot undo both.

Apply this rule to the encoder with all original input scales
equal to one. If its coordinate scales in child block \(j\)
are \(\delta_{j,i}\), multiply the readout coefficients by the
appropriate integers so that all become the common scale
\(d_j=\prod_i\delta_{j,i}\). This adds no linear gates.
Because the same encoder is used on both operands, the child
convolution is now exactly
\[
 (d_jF_jx)*(d_jF_jy)=d_j^2(F_jx*F_jy).
\]
Apply the rescaling rule to the decoder with these prescribed
input scales \(d_j^2\). If its final output scales are
\(e_0,\ldots,e_{2n-2}\), align them to
\(D=\prod_k e_k\) by integer readout scalings. Every scale is
positive and avoids \(L\), and the integer output is
\(D(x*y)\). The identity holds coefficientwise because the outputs
are bilinear combinations of the original two input lists.
\end{proof}

\begin{lemma}[Three protected lists]
\label{lem:fourier-integral-three-lists}
Fix positive integers \(a,b\) with disjoint odd prime supports.
Suppose that at parent length \(n\) there are the following open
reductions, with their bounds uniform in each allowed protected set.
\begin{enumerate}
\item A reduction over \(R_{\{2\}}\), with total child length
at most \(216n\), largest child at most \(s_0\), and linear
work at most \(W_0\).
\item For every finite set \(L\) of odd primes not dividing
\(a\), a reduction over \(R_L\), with total child length at
most \(162n\), largest child at most \(s_1\), and linear work
at most \(W_1\).
\item For every finite set \(U\) of odd primes not dividing
\(b\), a reduction over \(R_U\), with the corresponding bounds
\(162n,s_2,W_2\).
\end{enumerate}
Then there is an exact integer open reduction, with total child
length at most \(540n\), largest child at most
\(s=\max(s_0,s_1,s_2)\), and linear work at most
\(W_0+W_1+W_2+2(2n-1)\).
\end{lemma}

\paragraph{Proof outline.}
In the second reduction protect the odd primes dividing \(b\).
In the third protect the odd primes dividing the actual clearing
multiplier of the second. These two multipliers have at most
a power of two in common, and the first reduction gives an odd
multiplier. B\'ezout's identity therefore recovers the product.

\begin{proof}
Set \(L=\{\ell:\ell\text{ odd prime},\ \ell\mid b\}\).
The disjointness hypothesis makes this an allowed set in the
second family. Clear the first and second reductions by
Lemma~\ref{lem:fourier-integral-clearing}. Call their positive
multipliers \(D_0,D_1\). The integer \(D_0\) is odd, and
\(D_1\) has no odd prime factor dividing \(b\).

Only now choose
\(U=\{\ell:\ell\text{ odd prime},\ \ell\mid D_1\}\).
This is an allowed protected set for the third family. Clear
that reduction as well, obtaining a positive multiplier \(D_2\)
with no odd prime factor in common with \(D_1\). Therefore
\(\gcd(D_1,D_2)\) is a power of two, and
\(\gcd(D_0,D_1,D_2)=1\). There are integers \(c_0,c_1,c_2\)
such that \(c_0D_0+c_1D_1+c_2D_2=1\).
This recovery from coprime integer multiples is the method of
Cantor--Kaltofen \cite[author p.~2]{CantorKaltofen}.
Here a prescribed integer is a circuit constant regardless
of its bit length. In the repeated-doubling model the cost
depends on this length. For example, take the multiplier in
\cite[author p.~7, before Lemma~3.2]{CantorKaltofen}.
At fixed radix \(s\ge2\), let \(\tau_s=p\) for a prime power
\(s=p^j\) and \(1\) otherwise. Choose \(Q\ge3\) least with
\(\varphi(s^Q)\ge2n\), and \(2^H+2\le Q\le2^{H+1}+1\).
Then
\[
   \tau_s^{H+1}s^{Q-2}
       =\Theta_s\bigl(n(\ln n)^{\log_2\tau_s}\bigr),
\]
since \(s^Q=\Theta_s(n)\) and \(2^H=\Theta(Q)\).
The bit length is \(O_s(\ln n)\), also for a composite prime
power. Two coprime radices have disjoint prime supports, so
the B\'ezout coefficients can each be bounded by the other
multiplier. Thus recovery in that construction takes
\(O_s(\ln n)\) additions per coordinate. This bound concerns
those particular multipliers.

Run all three reductions on the same two input lists, using their
disjoint lists of child calls, and output the indicated integer
linear combination. Two binary weighted gates per final coordinate
suffice. The child lengths and their multiplicities are unchanged,
so their total is at most
\((216+162+162)n=540n\). The construction chooses the third
circuit after observing \(D_1\). This is why the family bounds
must hold uniformly over every allowed finite protected set.
\end{proof}

\begin{lemma}[Compiling the child calls]
\label{lem:fourier-integral-open-cost}
An exact integer open reduction with linear work \(W\) and child
lengths \((m_j)\) gives
\[
 M(n)\le3W+2\sum_jm_j+(2n-1)+\sum_jM(m_j).
\]
\end{lemma}
\begin{proof}
A weighted binary linear gate over \(\mathbb Z\) is implemented
using at most two scalar multiplications and one addition. Apply
the encoder separately to both inputs, retaining all its outputs.
Charge at most one arithmetic operation for each of its scaled
readouts, giving \(2\sum_jm_j\) additional operations. Insert a
minimum-cost integer program for each child convolution and then
run the decoder. Its \(2n-1\) scaled readouts contribute at most
another \(2n-1\) operations. All original and intermediate
values remain available for reuse. This is an actual arithmetic
program of the displayed cost, and substitution of its child
polynomial identities gives the formal parent identity.
\end{proof}

\begin{lemma}[A contracting integer recurrence]
\label{lem:fourier-integral-recurrence}
Fix \(0<\sigma<1\) and \(0<\beta<\alpha\). Suppose that for
all sufficiently large \(n\), with \(T=\ln n\), there is an
exact integer open reduction whose child lengths are positive,
at most \(s\), and have sum at most \(540n\), where
\[
 \ln s\le T^\sigma,
 \qquad
 \frac Wn\le C\bigl(T^\beta(1+\ln T)^2
                 +(1+\ln T)^3\mu(s)\bigr).
\]
Then \(M(n)=O_{\alpha,\beta,\sigma,C}
(n(1+\log_2n)^\alpha)\) for all \(n\ge1\).
\end{lemma}

\paragraph{Proof outline.}
The sum of child costs is controlled by their total length and
the shorter-length envelope. A fixed power of \(\ln T\) is
absorbed both by the gap \(\alpha-\beta\) and by the contraction
gap \(\alpha(1-\sigma)\). Strong induction then closes with a
threshold independent of its inductive constant.

\begin{proof}
Lemma~\ref{lem:fourier-integral-open-cost} and the child-volume
bound imply, after increasing a fixed constant \(C_1\),
\[
 \frac{M(n)}n\le C_1\bigl(T^\beta(1+\ln T)^2
                       +(1+\ln T)^3\mu(s)\bigr).
\]
For large \(n\), \(s<n\). Assume inductively
\(M(j)/j\le A(1+\ln j)^\alpha\) for \(1\le j<n\), with
\(A\ge1\). Then
\[
 \mu(s)\le1+A(1+T^\sigma)^\alpha.
\]
Both
\[
 \frac{T^\beta(1+\ln T)^2+(1+\ln T)^3}{(1+T)^\alpha}
 \quad\text{and}\quad
 \frac{(1+\ln T)^3(1+T^\sigma)^\alpha}{(1+T)^\alpha}
\]
tend to zero. Choose one threshold making the first contribution
at most \(1/2\) and the second at most \(1/2\) after
multiplication by \(C_1\). This threshold is chosen before
\(A\). Increase \(A\ge1\) to cover the finitely many smaller
lengths. The inequality gives
\(M(n)/n\le\tfrac12+\tfrac12A\), times
\((1+T)^\alpha\), which is at most the desired bound.
Induction proves the assertion. Changing from natural to base-two
logarithms changes only the absolute multiplicative constant.
\end{proof}

\begin{theorem}[Integral convolution from protected local reductions]
\label{thm:fourier-integral-convolution}
For every \(\alpha>1/2\) there is \(C_\alpha>0\) such that,
for every integer \(n\ge1\), one division-free arithmetic
circuit with integer constants formally multiplies two length-\(n\)
polynomials using at most
\[
 C_\alpha n(1+\log_2n)^\alpha
\]
operations. The same circuit and polynomial identity specialize
to every commutative ring, and in particular to every field.
\end{theorem}

\paragraph{Proof outline.}
Choose the three root orders and packed boxes before choosing
their protected denominator sets. The two odd supports are
disjoint, so the protected local circuits combine over the
integers. Their volume is linear in \(n\), while the logarithm
of every child length is at most \((\ln n)^\sigma\) for
a fixed \(\sigma<1\). The contracting recurrence gives the bound.

\begin{proof}
Choose \(\beta\) with \(1/2<\beta<\alpha\). The local
constructions use Lemma~\ref{lem:fourier-integral-shear} at exponent
\(\beta\). Lemma~\ref{lem:fourier-integral-packing} supplies
three boxes with root degrees \(e_i\), jet lengths \(r_i\),
prime cutoffs \(B_i\), and a common child cutoff \(s\), such
that
\[
 B_i\le(\ln n)^2,\qquad
 r_i\le8B_i^2+1,\qquad
 \ln s\le(\ln n)^\sigma
\]
for one fixed \(\sigma<1\). If the \(i\)-th box has \(d_i\)
prime axes, then \(d_i\le B_i\le r_i\). Together with \(N_i\le n\)
and \(8n\le e_ir_iN_i\le9n\) this verifies
\eqref{eq:fourier-local-packing-conditions}. Set \(a=M_1N_1\)
and \(b=M_2N_2\) for the two dyadic boxes. They have no odd prime
divisor in common. All these choices precede any denominator
restrictions.

Apply Lemma~\ref{lem:fourier-protected-local-reductions} and
then Lemma~\ref{lem:fourier-integral-three-lists} with these
\(a,b\). The linear work
is at most the sum of three expressions
\[
 C n(1+\ln B_i)^2
       \bigl((1+\log_2n)^\beta
             +(1+\ln(2+r_i))\mu(s)\bigr),
\]
plus \(4n\). All constants precede the protected-set choices.
Since \(B_i\le(\ln n)^2\) and \(r_i\le8B_i^2+1\), this
is the work estimate in
Lemma~\ref{lem:fourier-integral-recurrence}, after increasing
its constant. That lemma proves the stated arithmetic bound.
The circuit is over \(\mathbb Z\). Coefficientwise application
of any homomorphism \(\mathbb Z\to R\) proves the final
specialization assertion. No field is chosen during this
construction.
\end{proof}

The converse follows from
Corollary~\ref{cor:fourier-convolution-exponent} below. Its
lower bound uses only the Fourier lower bound over a field.

\begin{corollary}[Convolution for an arbitrary biadditive pairing]
\label{cor:fourier-integral-pairing}
Let \(A,B,C\) be abelian groups and let
\(b:A\times B\to C\) be additive in each argument. Count
a group addition, subtraction, prescribed integer scaling or
evaluation of \(b\) as one operation. For every \(\alpha>1/2\),
all the sums
\[
  \sum_{i+j=k} b(x_i,y_j),\qquad 0\le k\le 2n-2,
\]
on two lists of length \(n\) can be computed by one program of
size \(O_\alpha(n(1+\log n)^\alpha)\) independent of the groups
and pairing. The same integer linear circuit encodes both lists.
For an absolute constant \(\kappa\), the program evaluates \(b\)
only \(O(n(1+\ln\ln(3n))^\kappa)\) times.
\end{corollary}

\begin{proof}
We use the bilinear principle of Cantor and Kaltofen
\cite[pp.~1--2]{CantorKaltofen}, keeping track of the cost
of the linear maps and of the number of pairings separately.
An integer open reduction is an identity of bilinear maps.
Indeed its coefficients are determined by evaluating on the
pairs of standard basis vectors. On replacing each \(x_i y_j\)
by \(b(x_i,y_j)\), the identity still holds, because \(b\)
commutes with addition and integer scalings in each argument.
This observation applies after clearing and combining the
three reductions. Thus no fraction need ever act on a group.

Use these reductions recursively for the child products.
At bounded lengths include every diagonal pairing
\(b(x_i,y_i)\) and, for \(i<j\), also evaluate
\(b(x_i+x_j,y_i+y_j)\). Subtracting the two diagonal pairings
gives \(b(x_i,y_j)+b(x_j,y_i)\), exactly the joint contribution
to coefficient \(i+j\). This gives a common encoder even at
the leaves. Composing all the encoders first and then all
the decoders gives the claimed form of the program.

To check the total cost, let \(L(n)\) be the number of operations
in this construction. All encoder and decoder gates are integer
linear after clearing. In particular, the uses of \(\mu(s)\) for
\emph{fixed} multiplication in
Lemma~\ref{lem:fourier-protected-ring-transforms} count linear
gates obtained by taking the linear part with one operand fixed.
They make no calls to \(b\). Thus the compilation estimate gives
\[
 L(n)\le3W+2\sum_jm_j+(2n-1)+\sum_j L(m_j).
\]
Specializing the program to multiplication in \(\mathbb Z\)
gives the formal coefficient identity, so \(M(n)\le L(n)\).
We may therefore bound \(\mu(s)\) by the envelope defined with
\(L\) in place of \(M\). The induction of
Lemma~\ref{lem:fourier-integral-recurrence} now applies verbatim.

Finally choose the fixed contraction exponent \(\sigma\)
of Lemma~\ref{lem:fourier-integral-packing}, and stop below a
fixed threshold \(n_0\) large enough for the reductions and with
\(\ln\ln n_0\ge1\). For a parent of length \(n\) and child of length \(m\),
both at least \(n_0\), we have
\(\ln\ln m\le\sigma\ln\ln n\). For \(n\ge n_0\) the tree thus has depth at
most \(1+\lfloor\log_{1/\sigma}(\ln\ln n)\rfloor\).
Each replacement multiplies the total length at that node by
at most \(540\). Carrying terminated leaves unchanged to the
last level bounds the sum of all leaf lengths by
\[
  540 n(\ln\ln n)^\kappa,\qquad
  \kappa=\frac{\ln 540}{\ln(1/\sigma)}.
\]
At lengths below \(n_0\) the number of pairings is at most
a fixed multiple of the length. This proves the claimed bound.
\end{proof}

\section{Geometric grids over a commutative ring}
\label{sec:fourier-grids}

The integral circuit gives the two uniform estimates used in
OpenAI's field argument
\cite[Theorem~8.1, pp.~36--38]{OpenAIFourier2026}.
There are two more issues over a general ring. A coefficient need
not be a sum of units, and a single auxiliary radix need not be
invertible. We use one finite free algebra to split all the
coefficients of a block, then descend from two coprime auxiliary
orders. The independent fibers of the grid pay for the rank of the
algebra. No regularity assumption on an integer in the ring is needed.

\begin{theorem}[Geometric and triangular Toeplitz grids]
\label{thm:fourier-geometric-grid}
Let \(R\) be a commutative ring with identity, \(a_i\ge2\) and
\(N=\prod_{i=1}^r a_i\). For each \(i\), choose a factor of side
\(a_i\) from
\begin{itemize}
\item the matrix \(V_{a_i}(q_i)=(q_i^{jk})_{0\le j,k<a_i}\)
or its inverse, where \(q_i\in R\) and the difference of every
two distinct indexed powers in \(1,q_i,\ldots,q_i^{a_i-1}\)
is a unit,
\item an invertible upper or lower triangular Toeplitz matrix over
\(R\).
\end{itemize}
For every \(\alpha>1/2\), the tensor product of the chosen matrices
has a binary \(R\)-linear circuit of size
\(O_\alpha(N(1+\log N)^\alpha)\), uniformly in \(R\), the dimensions
and the entries. Prescribed scalar weights have unit cost.
Over a field, forward geometric and triangular Toeplitz factors
may also be singular.
\end{theorem}

\begin{lemma}[Fixed convolution and Toeplitz maps]
\label{cor:fourier-fixed-convolution}
For every commutative ring \(R\) with identity, convolution of
length \(n\) with one prescribed operand, or an arbitrary Toeplitz
matrix of side \(n\), costs \(O_\beta(n(1+\log n)^\beta)\)
binary linear gates for each \(\beta>1/2\).
\end{lemma}
\begin{proof}
Specialize Theorem~\ref{thm:fourier-integral-convolution}. Keep
the constant term and the part linear in the free operand at each
gate. At a multiplication gate the latter is \(u_0v_1+v_0u_1\).
For a matrix \((t_{i-j})_{0\le i,j<n}\), multiply the input
polynomial by \(\sum_{k=1-n}^{n-1}t_k X^{k+n-1}\) and read the
coefficients at \(i+n-1\).
\end{proof}

\begin{lemma}[One extension for a list of coefficients]
\label{lem:fourier-one-extension}
Let \(A\) be a commutative ring and \(c_1,\ldots,c_k\in A\).
There is a monic extension of rank \(k+1\) in which each \(c_i\)
is the sum of two units. In a tower
\[
 R\ \longrightarrow\ A=R[Z]/(g)
 \ \longrightarrow\ D=A[T]/(f)
\]
of two monic extensions of positive degrees \(u,v\), multiplication
by a prescribed element of \(D\) costs \(O_\beta(e(1+\log e)^\beta)\)
binary \(R\)-linear gates on the power coordinates, for
\(e=uv\) and \(\beta>1/2\).
\end{lemma}
\begin{proof}
Use \(f(T)=1+T\prod_{i=1}^k(T-c_i)\). The product after the
constant term equals \(-1\) in the quotient. Both \(T\) and every
\(c_i-T\) are units, giving the required decompositions.

For the cost claim first multiply polynomials of \(T\)-degree
less than \(v\) with coefficients of \(Z\)-degree less than \(u\),
one operand prescribed. Encode \(Z^iT^j\) by the power
\(X^{i+(2u-1)j}\). No two distinct output monomials collide.
Apply Lemma~\ref{cor:fourier-fixed-convolution} at length
at most \(2uv\), then reduce each resulting coefficient modulo
\(g\). Monic reduction in one variable costs a bounded number of
fixed convolutions. Indeed, for a monic divisor \(a\) of degree
\(l\) and dividend \(b\) of degree less than \(2l\), the polynomial
\[
 (X^{2l-1}b(1/X))(X^l a(1/X))^{-1}\pmod {X^l}
\]
is the quotient with its \(l\) coefficients reversed. The reciprocal
exists since the constant term is one. Reverse back, multiply by \(a\)
and subtract. This costs \(O_\beta(u(1+\log u)^\beta)\) for each
of fewer than \(2v\) coefficients. The same formula modulo \(f\)
now needs only a bounded number of the products over \(A\) just
constructed. This is the monic reduction in
\cite[Lemma~7.2, p.~32]{OpenAIFourier2026} used twice, keeping the
rank of the tower in the bound.
\end{proof}

\paragraph{Proof outline for Theorem~\ref{thm:fourier-geometric-grid}.}
Long axes use fixed convolution. For a block of shorter axes we
produce a short sequence of synchronized operations after adjoining
roots and splitting the coefficients. To eliminate both extensions,
fill their basis coordinates with independent inputs. This works
because the map descends to the original ring. Finally compute two
integer multiples of the map and combine them.

\begin{proof}
Fix \(1/2<\beta<\min(1,\alpha)\), let \(t=\lceil\log N\rceil\)
and take \(c=1/24\). Direct circuits suffice for bounded \(t\).
On any axis \(a>N^c\), Lemma~\ref{lem:fourier-newton} and
Lemma~\ref{cor:fourier-fixed-convolution} give a total cost
\(O_\beta(N(1+t)^\beta)\) on its \(N/a\) fibers. There are fewer
than \(1/c\) such axes. Group the others successively, closing
each group when its product first reaches \(N^c\). Each of at
most \(1+1/c\) groups has volume \(B\le N^{2c}\), including the
last group. Fix one group with map \(H\) and \(h=N/B\) fibers.

\paragraph{Two coprime choices.}
Use the two-level choice of auxiliary lengths of
\cite[proof of Theorem~8.1, pp.~36--37]{OpenAIFourier2026}
twice. Partition the primes of \([t,t^2]\) into two lists of
product greater than \(2N\) each. For large \(t\) their sum of
logarithms is of order \(t^2\) by the prime number theorem
\cite[Corollary~39 and Exercise~40]{Tao2014PrimeNumberTheoremRead}
and each summand is \(O(\log t)\), so a greedy partition works.
Use radix \(\ell=2\) with the first list and \(\ell=3\) with
the second. For each axis \(a\) take the longest prefix product
\(P<2a\) and put \(b_a=P\ell^j\) with \(j\) least such that
\(b_a\ge2a\). Thus
\[
 2a\le b_a<6a,\qquad \ell^j\le3t^2.
\]
The second inequality uses the next prime. Each \(b_a\) is a
product of pairwise coprime factors \(d\le3t^2\), taking the radix
power as a single factor. For each \(d\ge2\) choose the least
radix power \(s_d\ge2d\), so \(s_d<6d\). Within this list let
\(M\) be the least common multiple of the \(b_a\) and \(s_d\).
Only the radix and primes on its own list occur, so the two
integers \(M_2,M_3\) obtained this way are coprime. If the group
has \(k\) axes then \(2^k\le B\), whence
\[
 M\le O(t^2)\prod_a b_a\le O(t^2)6^k B\le O(t^2B^4).
\]

\paragraph{The coefficient ring for one list.}
Put \(S=R[1/M]\) and \(A=S[Z]/(\Phi_M(Z))\), of rank
\(\varphi(M)\) over \(S\). A zero localization gives the zero
map there and can be treated directly in the clearing step.
For each \(b\mid M\), \(Z^{M/b}\) is a \(b\)-th root with
pairwise unit-separated powers. Indeed, in every residue field
\(X^M-1\) is separable, so its cyclotomic factors have disjoint
sets of roots and \(Z\) has order \(M\). A difference avoiding
every maximal ideal is a unit.

First allow transvections with arbitrary coefficients over \(A\)
as instructions on disjoint pairs, recording the coefficients
before synchronizing tensor factors. The butterflies in
\eqref{eq:fourier-protected-butterflies} give \(F_{s_d}\) in
\(O(1+\log t)\) layers. Lemma~\ref{lem:fourier-occupied-workspace}
then gives \(F_d\) in the same order of depth on \(O(d)\)
registers. Good's factorization \cite{Good}, with the two
Chinese remainder index maps of
\cite[Section~2.2]{BurrusFFTIndexRead}, expresses \(F_{b_a}\)
as their tensor product up to permutations. In fact, for
\(b_a=\prod d\), use \(x=\sum_d x_d b_a/d\bmod b_a\)
and \(y_d=y\bmod d\). The root raised to \(xy\) factors into
the product of the \(d\)-th roots raised to \(x_dy_d\).
Applying Lemma~\ref{lem:fourier-occupied-workspace} again gives
the desired factor of side \(a\). At each stage
Lemma~\ref{lem:fourier-axis-synchronization} allows the other
fibers to be occupied.

Here the only unsplit coefficients are those in ordinary
transvections, including the diagonal additions for the
circulants. The list needed by one axis has length
\(O(a(1+\log t))\). Indeed the radix words cost at most this
many scalar positions since \(\sum_{d\mid b_a}^{*}d\le b_a\),
where the star sums over the chosen coprime factors only.
The two applications of the occupied-register construction
use a bounded number of copies and \(O(b_a)\) additional
coefficients. The outer application needs just the diagonal
of each transformed circulant, computed over \(A\) from the
root, independently of the inner implementation. Repetition
on fibers uses the same coefficients. Since \(\sum a\le B\),
Lemma~\ref{lem:fourier-one-extension} supplies a single extension
\(D/A\) of rank \(O(B(1+\log t))\). Split each coefficient
before tensoring. A transvection of weight \(c=v+w\) is the
product of the two transvections of unit weights \(v,w\), each
a diagonal conjugate of the unit shear. We therefore have actual
monomial and shear layers over \(D\). Synchronization gives
\(H\oplus I\) in \(O(1+\log t)\) layers on \(O(B)\) registers.

\paragraph{Filling the basis.}
The \(S\)-rank of \(D\) is
\[
 e=O(t^2 B^5(1+\log t))\le N/B=h
\]
for all sufficiently large \(N\). For its monomial basis
\((u_j)_{1\le j\le e}\) and fibers \(x_j\in S^B\), we have
\[
 H\Bigl(\sum_{j=1}^e u_j x_j\Bigr)=\sum_{j=1}^e u_j Hx_j
\]
because \(H\) has entries in the image of \(R\).
Use \(\lceil h/e\rceil\le2h/e\) batches, filling spare coordinates
with zero. Each monomial layer costs at most
\(O_\beta(Be(1+t)^\beta)\) per batch by
Lemma~\ref{lem:fourier-one-extension}. Each shear layer costs the
same by Lemma~\ref{lem:fourier-integral-shear} applied independently
in each basis coordinate. Hence the map on all fibers costs
\(O_\beta(N(1+t)^\beta(1+\log t))\) linear gates over \(S\).
The basis identity would fail for a product of two independently
packed operands, which is why the preceding convolution construction
needed space for exponents to grow.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \y/\z in {1.5/1,0.65/2,-0.2/e}{
 \node[anchor=east] at (0,\y) {\(x_{\z}\)};
 \draw[fill=ink!6,draw=ink] (.1,\y-.22) rectangle (1.7,\y+.22);
 \foreach \x in {.5,.9,1.3} \draw[ink!60] (\x,\y-.22)--(\x,\y+.22);
 \draw[->,teal] (1.85,\y)--(2.7,.65);
 \draw[->,teal] (8,.65)--(8.85,\y);
 \draw[fill=teal!8,draw=teal] (9,\y-.22) rectangle (10.6,\y+.22);
 \foreach \x in {9.4,9.8,10.2} \draw[teal!65] (\x,\y-.22)--(\x,\y+.22);
 \node[anchor=west] at (10.7,\y) {\(Hx_{\z}\)};
}
\foreach \y in {.14,.22,.30}{
 \fill[ink] (.90,\y) circle (.019);
 \fill[teal] (9.80,\y) circle (.019);
}
\node[draw=ink,fill=ink!4,minimum height=8mm] (a) at (3.77,.65)
 {\(\sum_j u_jx_j\)};
\node[draw=teal,fill=teal!5,minimum height=8mm] (b) at (6.85,.65)
 {\(\sum_j u_jHx_j\)};
\draw[->,thick,ink] (a.east)--node[above]{\(H\)}(b.west);
\node[ink] at (5.3,-.24) {\(D^B\simeq (S^B)^e\)};
\end{tikzpicture}
\caption{One batch in Theorem~\ref{thm:fourier-geometric-grid},
shown for \(B=4\). The coefficients of \(H\) lie in the base ring.
Intermediate gates may mix all \(e\) coordinates of a coefficient
in \(D\). At the output each coordinate again holds exactly one
transformed fiber.}
\label{fig:fourier-ring-basis}
\end{figure}

\paragraph{Clearing in the presence of torsion.}
For each gate of the localized linear program compute an
\(R\)-valued multiple by a power of \(M\). Choose its exponent
large enough to absorb both input exponents and the denominators
of both weights. Equalize exponents on the outputs. The resulting
matrix \(H'\) on all fibers agrees with \(M^u(I_h\otimes H)\)
after localization, for some \(u\ge0\). Entrywise equality
in \(S\) says that a further power of \(M\) kills each difference
over \(R\). A common power works for the finitely many entries.
This also covers \(S=0\), when a power of \(M\) kills \(1\).
For example, over \(\mathbb Z/6\mathbb Z\), \(3\) vanishes after
inverting \(2\) but is nonzero before localization. Multiplying
the difference by \(2\) is essential in this example.
The extra scaling costs at most \(N\) gates. We now have exact
multiples over \(R\) by powers of \(M_2\) and \(M_3\).
Combine them coordinatewise by an integer B\'ezout identity.
There are boundedly many groups, and
\(1+\log t=O_{\alpha,\beta}((1+t)^{\alpha-\beta})\).
This gives the claimed cost over \(R\).

\paragraph{Singular factors over fields.}
For a nonzero triangular Toeplitz factor, remove the initial zero
coefficients of its symbol, pad at the high end, and apply the
resulting invertible factor followed by a shift. A zero factor
annihilates the product. For an evaluation factor with \(q\ne0\)
of order \(m<a\), group inputs by exponent modulo \(m\), apply
\(V_m(q)\) and repeat outputs periodically. If \(q=0\), an axis
of length at least two groups exponent zero separately from all
positive exponents and uses \(V_2(0)\), repeating its second output.
The tensor product of the grouping maps sums disjoint classes in
one pass and the output maps merely place, copy or zero coordinates.
The middle grid has volume at most \(N\). This proves the final
assertion, including order one.
\end{proof}

\begin{corollary}[Split Fourier matrices over rings]
\label{cor:split-ring-fourier}
Let \(R\ne0\) be a commutative ring with identity. For each of
\(J\) finite abelian groups of order \(N\ge2\) choose a cyclic
decomposition. On a cyclic factor of order \(a\) use an \(a\)-th
root in \(R\) whose first \(a\) powers have pairwise unit
differences. Choose the forward or inverse transform in each
block. The cost of the direct sum satisfies
\[
 cJN\sqrt{\log N}\le C_R(T)\le C_\alpha JN(1+\log N)^\alpha
 \qquad(\alpha>1/2)
\]
with absolute \(c>0\). The lower bound even allows exact linear
feedback with an invertible state matrix \(I-C\).
\end{corollary}
\begin{proof}
The cyclic transforms and inverses are the factors of
Theorem~\ref{thm:fourier-geometric-grid}. For the lower bound,
reduce a circuit modulo any maximal ideal. Order and invertibility
of the Fourier matrices survive, since the powers remain distinct
and a field with an element of order \(a\) has characteristic
prime to \(a\). An invertible state matrix also stays invertible.
Apply Theorem~\ref{thm:fourier-robust} over this field. In particular
this recovers Theorem~\ref{thm:fourier-main}.
\end{proof}

\subsection{Independent formal products}
\begin{corollary}[Batched formal multiplication]
\label{cor:fourier-convolution-exponent}
Over every nonzero commutative ring \(R\) with identity, the
minimum number \(S_R(J,n)\) of binary additions, subtractions and
multiplications in a division-free circuit computing all coefficients
of \(J\ge1\) independent formal products of polynomials of degree
less than \(n\ge2\) satisfies
\[
 cJn\sqrt{\log n}\le S_R(J,n)\le C_\alpha Jn(1+\log n)^\alpha
 \qquad(\alpha>1/2).
\]
Here \(c>0\) is absolute and \(C_\alpha\) depends only on \(\alpha\).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:fourier-integral-convolution} separately
to each pair. For the lower bound reduce the formal identities
modulo a maximal ideal. Now use
\cite[Corollary~8.2, pp.~38--39]{OpenAIFourier2026}.
To see why block mixing is allowed, over the algebraic closure
of the residue field take \(m=\lfloor n/2\rfloor\) or
\(\lfloor n/2\rfloor-1\) prime to the characteristic for \(n\ge8\)
and a primitive \(m\)-th root \(q\). Bluestein's identity
\cite{Bluestein,BurrusFFTBluesteinRead} with \(b(j)=j(j-1)/2\) gives
\[
 q^{b(i)}[X^{m-1+i}]
 \left(\sum_{|d|<m}q^{-b(d)}X^{m-1+d}\right)
 \left(\sum_{j=0}^{m-1}q^{b(-j)}x_j X^j\right)
 =\sum_{j=0}^{m-1}q^{ij}x_j,\quad 0\le i<m .
\]
Indeed \(b(i)+b(-j)-b(i-j)=ij\) over the integers and \(2m-1\le n\).
Fix the first operand in every block and take the linear part in
all other variables together. Each arithmetic gate gives at most
one linear gate, so Theorem~\ref{thm:fourier-robust} applies to
the entire batch. For \(2\le n<8\) the \(J(2n-1)\) outputs are
pairwise nonproportional quadratic forms over the residue field,
each requiring its own gate.
\end{proof}

The same linearization and the simulation of each weighted gate
by at most three arithmetic operations give the identical logarithmic
exponent for exact formal arithmetic circuits computing the split
Fourier maps of Corollary~\ref{cor:split-ring-fourier}.

\clearpage
\def\chaptermarktext{IV\qquad Multitape integer multiplication}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v4.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v4.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{IV\quad Multitape integer multiplication}
\refstepcounter{bookpart}\label{chapter-4}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter IV\par\smallskip
\noindent\LARGE\bfseries\color{ink}Multitape integer multiplication\par}
\medskip
{\small\noindent Unless deterministic \(3\)-SAT on \(v\) variables takes
\(2^{O(v^{1-\delta})}\) time up to polynomial input factors for
some fixed \(\delta>0\), a multitape machine needs
\(\Omega(n\sqrt{\log n})\) time to return the low \(n\) product bits
with signed error at most \(\epsilon n\) and success probability
at least \(2^{-\alpha n}\) on uniform inputs with independent
randomness, if \(4\alpha+\sqrt2\,\psi(2\epsilon)<1-1/\sqrt2\).
Here \(\psi(x)=(1-x)h_2(x/(1-x))+x\) for \(0\le x\le1/3\),
with \(h_2\) binary entropy, and \(\psi(x)=1\) above that range.
Signed error counts the fewest signed powers of two needed to
correct the output modulo \(2^n\). The result also applies to
sound nondeterministic machines with exact outputs.
It suffices in both cases that some field admit no ports
in the sense of Chapter~I. The bound also holds for Boolean
circuit size with noisy low products.\par}
\medskip

\section{The multiplication exponent on tapes}
\label{sec:tape-findings}

Faster multiplication on a multitape machine has to save time on two
operations at once. The machine must perform the arithmetic and it must
bring the operands of each operation under its heads. Harvey and van
der Hoeven obtained \(O(n\log n)\) time \cite[Theorem~1.1]{hvh}.
The conjecture of Sch\"onhage and Strassen was that multiplication in
this model has complexity \(\Theta(n\log n)\)
\cite[Section~1, pp.~1--2]{hvh}. OpenAI's September construction
\cite[Theorem~1]{Tape} broke that bound. Its November construction
\cite[Theorems~1.1--1.2]{OpenAIInteger2026} gives the exponent
\(1/2+o(1)\) on the logarithm and the matching lower exponent under
variable-count Weak ETH. This hypothesis excludes, for every
fixed \(0<\delta<1\), deterministic algorithms for \(3\)-SAT
on \(v\) variables that take \(2^{O(v^{1-\delta})}\) time up
to a polynomial in the input length. It is compatible with the
subexponential algorithms of \cite[Theorem~1.1]{OpenAISAT2026}
and \cite[Theorem~1]{AnthropicETH2026}. The upper bound is unconditional. Whether a
fixed exact machine attains \(O(n\sqrt{\log n})\) is a separate question.

\paragraph{One machine.}
A saving in the number of recursive calls pays for a change of layout
only if the cost of the change is measured in the same units.
Section~\ref{sec:tape-interchange} accounts for the
bits actually moved, including spectator bits and occupied workspace.
In particular, the cost of adding one address slot to another depends
on the active slot width even when the addresses are much longer.
This is the point at which the transforms of Chapter~III become tape
algorithms. In Section~\ref{sec:tape-integer-multiplication}, the
prime intervals of Baker, Harman and Pintz allow many short transform
axes. Their lengths differ, yet they share one schedule of permutations,
phases and Walsh layers. The common schedule and the restoration of
occupied work areas give an exact multiplier for each fixed exponent
above \(1/2\).

Choosing a smaller excess exponent can increase the space constant
without any usable bound on that increase.
Section~\ref{sec:tape-uniform-machine} varies both the program and the
number of chunks per operand. A fixed number of chunks suffices for
each fixed program. The resulting single machine obeys one linear space
bound and all the time estimates in Theorem~\ref{thm:tape-main}.
Section~\ref{sec:tape-arithmetic-consequences} gives the corresponding
results for exact quotients, remainders and integer square roots.

\paragraph{Two lower bounds.}
The geometry of Chapter~I gives one placement for a small tape network
in which the edges have little total length and most desired pairs of
terminals are far apart. The placement must work before one chooses the
inputs to keep. Section~\ref{sec:tape-spectral-lower} states this
uniformity under Weak ETH and shows how to charge the entropy of an
input bit recovered at two terminals. In
Section~\ref{sec:tape-partial-transposition}, the two terminals are
a row and a column. The resulting transposition bound supplies the
premise of Harvey and van der Hoeven's Corollary~6.3
\cite[pp.~19--20]{hvhtranspose} at the very operand length under
consideration.

Section~\ref{sec:tape-robust-lower} instead extracts two shifted copies
of the same string from four products. Its starting point is OpenAI's
lower bound for noisy randomized and sound nondeterministic computations
\cite{OpenAIIntegerFormal2026}. A fixed choice of four columns might
lose most input rows or give differences divisible by a very high power
of two. The weighted selection in
Lemma~\ref{lem:integer-weighted-four-columns} pays for both losses at
once. We allow a wrong low word if its difference from the correct
one is a sum of at most \(\epsilon n\) signed powers of two modulo
\(2^n\). This includes any \(\epsilon n\) bit flips. For independent
uniform operands and success probability at least \(2^{-\alpha n}\),
Theorem~\ref{thm:integer-robust-lower} gives the same conditional
lower bound whenever \(0\le\epsilon\le1/2\), \(\alpha\ge0\), and
\[
 4\alpha+\sqrt2\,\psi(2\epsilon)<1-1/\sqrt2 ,
\]
where \(\psi\) counts sparse signed representations
(Definition~\ref{def:integer-signed-error}). The proof also covers
sound nondeterministic acceptance at this density with exact outputs.
An edge weighting prevents different accepting runs from cancelling
in positive characteristic. Thus the absence of ports in any single
characteristic suffices. Section~\ref{sec:low-circuit} transfers the
argument to Boolean circuits without requiring a tape simulation.

\section{The machine model and the main implications}
\label{sec:tape-models}

We write \(\log\) for the base-two logarithm and \(\ln\) for the
natural logarithm.  Changing the base changes fixed constants in every
complexity estimate.  For a positive integer \(a\),
\([a]=\{0,\ldots,a-1\}\).  Matrices act on column vectors, and an
address permutation \(f\) sends the entry at \(x\) to \(f(x)\).
All shape lengths and instruction indices are supplied in canonical
binary, with no leading zero padding; operand strings may have leading
zeros as specified below.

A machine has one fixed finite alphabet, one fixed finite state set,
and a fixed number of one-dimensional tapes with one head per tape.
A transition reads and writes at most the symbol under each head and
moves each head by at most one cell.  An input consists of two positive
length binary strings \(x,y\), each of length \(n\), written most
significant bit first as \(x\), a delimiter, and \(y\) on one input
tape.  The delimiter, blank and the two bit symbols are distinct.  Every
head starts at zero, and all other tapes are blank.  Leading zeros are
allowed.  The machine halts with exactly \(2n\) output bits on a
prescribed interval of a designated tape, blank elsewhere on that tape.
Its space is the number of distinct tape/address pairs visited by any
head from initialization through the halting configuration.  The output
interval and any temporary copy count toward this quantity.

For the lower bounds we allow the more general input-independent
background and layouts specified in Sections~\ref{sec:tape-partial-transposition}
and~\ref{sec:tape-robust-lower}.  Enlarging that model strengthens the
lower conclusion; the upper machine uses the blank initial convention.

\paragraph{The two time scales for satisfiability.}
OpenAI \cite[Theorem~1.1]{OpenAISAT2026} and Claude
\cite[Theorem~1, pp.~1--2]{AnthropicETH2026} refuted the Exponential
Time Hypothesis (ETH). For a binary-encoded \(3\)-CNF formula \(\Phi\)
on \(v\) variables they give deterministic counting, hence also
decision, in \(2^{O(f(v))}\operatorname{poly}(|\Phi|)\) bit operations,
where
\[
 f(v)=\frac{v\log\log v}{\sqrt{\log v}},\qquad
 \frac{f(v)}{v}\longrightarrow0,\qquad
 \frac{f(v)}{v^{1-\delta}}\longrightarrow\infty
 \quad(\delta>0\ \text{fixed}).
\]
The first limit explains the refutation. The second explains why
these bounds are compatible with \emph{variable-count Weak ETH},
the hypothesis that for no fixed \(0<\delta<1\) is there a
deterministic decision algorithm using
\begin{equation}\label{eq:tape-sat-power}
 2^{O(v^{1-\delta})}\operatorname{poly}(|\Phi|)
 \quad\text{bit operations}.
\end{equation}
This is the hypothesis of \cite[Theorem~1.2 and p.~3]{OpenAIInteger2026},
equivalent to the Stearns--Hunt satisfiability hypothesis by
\cite[Theorem~2.4, p.~7]{WeakSH}. No hypothesis on satisfiability
enters the upper bounds.

\begin{theorem}[One multiplier and its actual worst-case clock]
\label{thm:tape-main}
There is one deterministic finite-alphabet multitape machine in the
preceding model and one constant \(S\) such that every pair of
positive-length \(n\)-bit inputs has the exact full product as output
and visits at most \(Sn\) cells.  Let \(W(n)\) be the greatest actual
halting time among all pairs of \(n\)-bit inputs.  There is a function
\(\delta(n)\to0\) for which, for all sufficiently large \(n\),
\[
 W(n)\le n(1+\ln n)^{1/2+\delta(n)}.
\]
Equivalently, for each \(\epsilon>0\) the same machine satisfies
\(W(n)=O_\epsilon(n(1+\log n)^{1/2+\epsilon})\).
\end{theorem}
The uniform choice of program is explained in
Section~\ref{sec:tape-uniform-machine}.  This is the
OpenAI single-machine theorem, with the whole-output and actual
maximum conventions made explicit \cite[Theorem~1.1]{OpenAIInteger2026}.

\begin{theorem}[Conditional all-length multiplication lower bound]
\label{thm:tape-multiplication-lower}
Assume variable-count Weak ETH.  For every deterministic multitape
machine computing the exact full product there are \(c>0\) and
\(n_0\) such that, for each \(n\ge n_0\), some pair of \(n\)-bit
operands requires at least \(c n\sqrt{\log n}\) transitions.
\end{theorem}
Section~\ref{sec:tape-partial-transposition} proves this implication using Harvey
and van der Hoeven's exact-length reduction
\cite[Corollaries~6.2--6.3, pp.~19--20]{hvhtranspose}, after the
geometric transposition bound of OpenAI.  Section~\ref{sec:tape-robust-lower}
gives a second, direct low-product route and the stronger randomized
and sound nondeterministic conclusions.  The latter proof needs only one field without ports.

\begin{corollary}[The logarithmic exponent under Weak ETH]
\label{cor:tape-optimal-exponent}
Assume variable-count Weak ETH.  Let \(\mathcal E\) consist of real
numbers \(r\) for which some exact deterministic multitape multiplier
has worst-case time \(O(n(1+\ln n)^r)\).  Then
\(\inf\mathcal E=1/2\).  Every \(r>1/2\) is achievable, and no
\(r<1/2\) is achievable.  This statement does not assert attainment
at \(r=1/2\).
\end{corollary}
\begin{proof}
The one-machine upper bound supplies every exponent greater than
\(1/2\).  If a fixed machine attained an exponent \(r<1/2\), the
ratio \((1+\ln n)^r/\sqrt{\log n}\) would tend to zero, contradicting
Theorem~\ref{thm:tape-multiplication-lower} on every sufficiently large
length.  These two facts identify the infimum without deciding its
attainment.
\end{proof}

\subsection{Tensor prices and finite transform programs}
\label{sec:tape-common-inputs}
Fix an algebraically closed coefficient field \(K\).
The application to Weak ETH uses \(K=\overline{\mathbb Q}\).
For the network comparison we keep the characteristic arbitrary.
Chapter~I proves extension of finite tensor prices without
changing old values, their compatible completion in complete
\(\catzero\) spaces, and the corresponding tensor-wire comparison (Chapter~I, Lemma~\ref{lem:spectral-field-comparison} and Theorem~\ref{thm:spectral-extension}, Theorem~\ref{thm:geom-catzero},
Equations~\eqref{eq:spectral-transport}--\eqref{eq:spectral-sum}).
The order-theoretic ingredients are Strassen's asymptotic spectrum
\cite[Corollary~2.6, pp.~114--115; Theorem~3.10, p.~126]{Strassen1988Original}
and Fritz's strict comparison
\cite[Corollary~2.18, pp.~9--10]{Fritz2020v6}.  Chapter~I develops the metric completion and the compatible
prices from these ingredients.

We denote by \(\mathcal X\) this class of complete spectral spaces.
A local table at a vertex is a linear map over the one fixed field.
A wire of \(q\) bits between placed vertices \(x_u,x_v\) has price
\(q\,d(x_u,x_v)\).  Products of edge wires have additive price.
Applying all local tables, including tables at coincident sites and
joint maps on several copies, cannot increase price.  Thus the total
supply for a graph is
\begin{equation}\label{eq:tape-supply}
 S=\sum_{e=uv}q_e d(x_u,x_v).
\end{equation}
A positive common rescaling of distances and prices is allowed.  Chapter~I also gives the logarithmic obstruction to uniform nonlinear
expansion (Chapter~I, Proposition~\ref{prop:entropy-logarithmic-obstruction}) and
the enumerable closed-network contraction theorem in the expansion
class (Chapter~I, Theorem~\ref{thm:enumerable-contraction}).
We state their exact applications before using them.

\section{What the Fourier algorithm must do on a tape}
\label{sec:tape-interchange}

The upper bound is OpenAI's
\cite[Theorems~1.1, 2.1 and 5.1, pp.~1, 6 and 20]{OpenAIInteger2026}.
There are three different lengths in this argument. Movement is
charged by the width of the address field being changed, arithmetic
by the precision of a record, and space by the largest visited
region, including regions erased between calls.

\begin{theorem}[Interchanging address chunks]\label{thm:tape-interchange}
Fix \(\alpha>1/2\). For positive \(P,G,B,u\), a bit array on
\([P]\times[2^u]\times[G]\times[2^u]\times[B]\), in lexicographic
order, can have its second and fourth indices interchanged on fixed
tapes in \(O_\alpha(Vu^\alpha)\) time and \(O_\alpha(V)\) visited
space, where \(V=PGB2^{2u}\). One machine works for all the lengths.
The result holds for every fixed finite alphabet.
\end{theorem}

The construction in \cite[Section~2, pp.~6--13]{OpenAIInteger2026}
uses the simultaneous swaps of Chapter~III,
Corollary~\ref{cor:fourier-swap-repair}. The ranks over the address
field exploit the intersection representations of Frankl--Wilson
and Alon \cite[Theorem~1, pp.~357--362]{FranklWilson1981}
\cite[Sections~2--3]{Alon1998}. The reserve coordinates in the two
layouts carry the pointwise checks. Restoring those coordinates
before applying the checks would lose the shared layout.

The physical primitives are described in
\cite[Lemmas~3--4, 9--10 and 12, Proposition~11, pp.~9--11 and 20--25]{Tape}.
An ordered shift may use earlier coordinates as controls. Thus in
a triangular change one processes the destination rows in reverse
order while the controls are intact. The matrix factorization is
the reverse-order form of \cite[Appendix~A.1, Proposition~11, p.~53]{Grigoriev1982}.
Padding both exchanged widths to the next powers of a fixed radix
\(q\) costs a factor less than \(q^2\), independent of the intervening
spectator field. In recursion the parked streams are stored in
depth-first order. Only strict volume decreases pay for storage
by a geometric sum. Along a chain of full-volume operations the
same work area must be restored before reuse.

\paragraph{Packed address bits.}
OpenAI \cite[Lemma~3.1, Corollary~3.2 and Lemma~3.3, pp.~13--16]{OpenAIInteger2026}
pass from interchange to the selected-bit permutations. One detail
matters for exactness. The guarded rotation word \(S\) of
\cite[Lemma~13, (20)--(21)]{Tape} agrees off the exceptional set
with the desired exclusive-or permutation \(D\). The good inputs
have the same images under both bijections. Thus \(DS^{-1}\)
fixes those images and permutes the remaining records. Only the
remaining records have to be collected and sorted. Two involutions
per cycle give bit permutations. The controlled blocks use the
switching network of Bene\v{s}
\cite[Theorem~1, p.~1649]{Benes1964Read}.

\subsection{The cost of a selected Walsh layer}
\label{sec:tape-walsh}

For a selected set of address bits, apply the normalized Walsh
matrix on these bits independently for every choice of the other
bits. Let \(N=2^k\). The numerical statement needed in the
multiplication algorithm is
\cite[Lemma~4.1, pp.~17--19]{OpenAIInteger2026}.

\begin{lemma}[Selected-bit Walsh layers]\label{lem:tape-walsh}
Fix \(1/2<\rho<1\) and \(c,L,D>0\). With
\(s\le ck/\log(2+k)\) selected bits, a represented input of Euclidean
norm at most \(2^{Lk}\) can be transformed to absolute error
\(2^{-Dk}\) in a fixed-point format of \(O_{\rho,c,L,D}(k)\)
bits per entry. The format and order are preserved. Time, including
movement and scalar preparation, and visited space are respectively
\[
 O_{\rho,c,L,D}\bigl(Nk(1+k)^\rho(1+\log(2+k))\bigr),
 \qquad O_{\rho,c,L,D}(Nk).
\]
In exact arithmetic the map from the input to any intermediate array
and the propagation of an additive error to any later array have
operator norms bounded by a fixed polynomial in \(k\). The same
bounds hold for the adjoint.
\end{lemma}

The strict inequality \eqref{eq:fourier-template-saving} of
Chapter~III applies with \(\theta=\rho\). Write
\(\lfloor s/2\rfloor=\sum_{j=0}^J b_j A^j\) in base \(A\)
with leading digit nonzero, setting \(J=0\) for the zero expansion.
Use \(b_j\) pieces of width \(2A^j\), with at most one extra bit.
Pad the \(2^{k-s}\) spectator rows to a multiple of \(W^J\).
This gives exact batches at every level and bounded overhead since
\(W^J\) is polynomial in \(k\). For a free rectangle the two
endpoints transform \(2\dim H\) and \(2(D'-\dim H)\) directions,
where \(D'\) is the address-space dimension in Chapter~III.
The two normalizations together give \(2^{-D'f}\) on \(f\)-bit
axes. Equality of the two counts is unnecessary. The completed
normalized child layers are unitary. Intermediate error amplification
therefore accumulates along a recursion path of logarithmic length,
as in Proposition~\ref{prop:fourier-binary-template}. Arithmetic
on an \(O(k)\)-bit record uses \(O(k\log(2+k))\) time by
\cite[Theorem~1.1]{hvh}.

\subsection{From the layers to one exact product}
\label{sec:tape-integer-multiplication}

\begin{theorem}[Multiplication at a fixed exponent]\label{thm:tape-fixed-exponent}
For each \(\epsilon>0\) a deterministic fixed multitape machine
computes the full product in time
\(O_\epsilon(n(1+\log n)^{1/2+\epsilon})\) and visited space
\(O_\epsilon(n)\) for every \(n\ge1\).
\end{theorem}
The proof in \cite[Theorem~5.1 and Lemma~5.2, pp.~20--27]{OpenAIInteger2026}
takes \(b=\lceil\log_2 n\rceil\), \(h=\lceil n/b\rceil\)
and \(k=\lceil\log_2(4h)\rceil\) for sufficiently large \(n\).
The \(h\) digits per operand have radix \(2^b\).
Short prime intervals \cite[Theorem~1, p.~532]{bhp} give pairwise
coprime axes \(a_i\le2^{l_i}\) with
\[
 S=\prod_i a_i\ge2h,\qquad
 \sum_i l_i=k,\qquad \max_i l_i=O(\log k),\qquad
 \#\{i\}=O(k/\log k).
\]
The Chinese remainder index maps
\cite[Section~2.2]{BurrusFFTIndexRead} use only \(2^k=O(h)\)
addresses. A schedule of \(O(\log(2+k))\) unitary layers
uses blockwise permutations, products of phases and Walsh layers
on \(O(k/\log(2+k))\) bits. Here are the two identities that
explain the register and precision requirements.

\paragraph{Restoring the occupied complement.}
Put \(e(t)=\exp(2\pi i t)\) and
\(U_a=(a^{-1/2}e(jh/a))_{0\le j,h<a}\). Amplification gives
\(B=U_a\oplus B'\) with \(B'\) unitary. In the construction of
\cite[Lemma~5.2, pp.~22--25]{OpenAIInteger2026}, the compression of
the initial unitary to the selected coordinates is
\(\sin(\pi/258)U_a\). Sixty-four pairs of reflections bring the
angle to \(129\pi/258=\pi/2\). For the amplification principles
see \cite[Lemma~1 and Theorem~4]{BHMT},
\cite[Sections~2 and 4]{MZ} and \cite[Lemmas~3.6--3.7]{berry}.
The complementary block \(B'\) may act on live data.
Use the periodic chirp of Bluestein's factorization
\cite[Section~4.3]{BurrusFFTBluesteinRead}
\[
 \chi(t)=e\big((t^2+(a\bmod 2)t)/(2a)\big),\qquad
 \chi(j)\chi(-h)/\chi(j-h)=e(jh/a).
\]
Thus \(U_a=D_1 C D_3\) with \(D_1(j)=\chi(j)\),
\(D_3(h)=\chi(-h)\) and circulant kernel
\(a^{-1/2}\overline{\chi(t)}\) for \(C\).
Writing \(D_2=U_aCU_a^*\), diagonal by Fourier conjugacy, gives
\[
 (D_1\oplus I)B^*(D_2\oplus I)B(D_3\oplus I)=U_a\oplus I .
\]
This is the restoration step for occupied registers
\cite[Lemmas~4--5, author pp.~4--8]{BuhrmanCleveKouckyLoffSpeelman2014}.
Radix-two transforms in the construction factor into the usual
butterflies \cite[Section~2, pp.~3--5]{JohnsonFrigo2008}.

\paragraph{Exact rounding.}
With \(\mathcal U=\bigotimes_i(U_{a_i}\oplus I_{2^{l_i}-a_i})\)
and digit inputs \(A,B\) in the active residue box and zero outside,
the cyclic convolution there is
\[
 A*B=\sqrt S\,\mathcal U^*
       \big((\mathcal UA)\odot(\mathcal UB)\big).
\]
The multiplier is the square root of the active volume. There is
no wrap since \(S\ge2h\). The bound on propagation in
Lemma~\ref{lem:tape-walsh} permits \(O(k)\) fractional bits
with a sufficiently large constant. The error estimate of
\cite[Section~5, pp.~25--27]{OpenAIInteger2026} is below \(1/2\)
after the final scaling. Round each coefficient before carrying
in radix \(2^b\). As \(2^k k=O(n)\), choosing
\(1/2<\rho<\min(1,1/2+\epsilon)\) absorbs the factors polynomial
in \(\log(2+k)\) in the time bound.

\section{One machine for all exponents}\label{sec:tape-uniform-machine}

The space constant in Theorem~\ref{thm:tape-fixed-exponent}
may grow with the requested precision of the exponent. The
uniformization in \cite[Section~6, pp.~27--30]{OpenAIInteger2026}
takes computable candidate programs for
\(\theta_j=1/2+1/(j+2)\), \(j\ge1\), serialized on a common
fixed collection of tapes. Use one fixed linear space bound
for all attempts. In addition to \(j\), guess a chunk count
\(r=2^l\le n\). Multiply \(r\) padded digits of each input in
base \(2^{\lceil n/r\rceil}\) by \(r^2\) sequential calls.
For each fixed program some fixed \(r\) makes a call fit for
all large \(n\), regardless of whether its space constant can be
computed. Since \(2r\lceil n/r\rceil\le4n\), shifted accumulation
also fits. The cost for that pair is \(O_{j,r}(n(1+\log n)^{\theta_j})\).

Number the attempts, including a schoolbook algorithm for small
lengths. At stage \(s\) restart each index \(i\le s\) for at most
\(2^{s-i}\) steps, using Levin's weighting
\cite[Theorem~2, pp.~115--116]{Levin}. Clear only the intervals
visited in that attempt. Time through stage \(s\) is \(O(2^s)\)
after one initial scan, while the same fixed bounds on tape
positions apply throughout. A completed attempt of cost \(t\)
at fixed index \(i\) is therefore reached in \(O(n+2^i t)\)
time. Each completed attempt computes the exact product, including
all leading zeros. This yields every fixed excess exponent on one
machine. With \(W(n)\) its actual maximum over the finite input set,
put, for \(n>1\),
\[
 \delta(n)=\max\left(0,\frac{\ln\max(1,W(n)/n)}{\ln(1+\ln n)}
                                  -\tfrac12\right).
\]
For every \(\epsilon>0\), the estimate with excess
\(\epsilon/2\) gives \(\delta(n)\le\epsilon\) eventually.
This is the assertion of Theorem~\ref{thm:tape-main}, with no
effective rate of convergence required.

\section{Weak ETH and the geometry of a small tape network}
\label{sec:tape-spectral-lower}
A short computation would give a bounded-degree network carrying the
input bits to their new positions.  We place that network in one spectral
space where its edges are inexpensive, while most prescribed terminal
pairs are separated.  We need a uniform estimate on distances for all terminal lists
and a price inequality for the correlated bits selected later.  The nonlinear spectral construction is
from Chapter~I. The satisfiability and pin arguments are due to OpenAI \cite[Sections~7--8]{OpenAIInteger2026}.

\subsection{Expansion and the satisfiability hypothesis}
A finite tensor network has a finite table at every vertex and an edge
of width \(q\) for each shared string of \(q\) bits.  Fixing external
indices, its contraction is the sum over all internal strings of the
product of its table entries.  A network is closed if it has no external
indices, and it is a bit network if every edge has width one.

We say that \(K\) \emph{admits ports} if there are
symmetric regular multigraphs of arbitrarily large orders, uniformly
bounded positive degrees, and one constant \(C\) such that every
placement of every such graph in every \(X\in\mathcal X\) obeys
\begin{equation}\label{eq:tape-ports}
 \mathbb E d(x_U,x_V)^2\le C\mathbb E d(x_I,x_J)^2.
\end{equation}
Here \(U,V\) are independent uniform vertices and \((I,J)\) is a
uniform directed arc; a diagonal arc contributes once to degree.
The characteristic dependence and this expansion convention agree with
the spectral-field comparison and expansion class of Chapter~I (Lemma~\ref{lem:spectral-field-comparison}, Section~\ref{sec:ports-reconstruction}).

\begin{theorem}[The expansion implication]\label{thm:tape-noports}
If characteristic zero admits ports, then for some fixed \(\delta>0\)
a deterministic algorithm decides every \(3\)-CNF with \(v\) variables
in \(2^{O(v^{1-\delta})}\) bit operations times a polynomial in its
input length.  Consequently, assuming variable-count Weak ETH,
characteristic zero does not admit ports.
\end{theorem}
This is \cite[Theorem~7.1, pp.~33--34]{OpenAIInteger2026}.
The variable-dependent thresholds in the flower decomposition
of a \(3\)-CNF permit both a power saving in the logarithm of
the number of branches and sufficiently few clauses per branch.
For the sparsification argument see
\cite[Section~2, pp.~519--523]{IPZ}. The resulting bit networks
use the enumerable contraction of Chapter~I,
Theorem~\ref{thm:enumerable-contraction}. This is where the
variable-count form of the hypothesis enters.

\subsection{A single placement for all terminals and pins}

\begin{lemma}[Short supply, separated terminals and a common root]
\label{lem:tape-terminal-geometry}
Suppose \(K\) admits no ports.
Let a multigraph have \(P_0\)
vertices, maximum degree \(D\), and edge widths at most \(Db\).
For all sufficiently large \(P_0\), there are a placement in one
\(X\in\mathcal X\) and a point \(o\in X\) such that, for the
least power of two \(P\ge P_0\),
\begin{align}
 S&\le C_D bP/\sqrt{\log P},\label{eq:tape-short-supply}\\
 \mathbb E_{a\in A,t\in B}(d(x_a,x_t)-1)^2
    &\le C_D P/(N\log P),\label{eq:tape-terminal-distance}\\
 \sum_vh_vd(x_v,o)&\le \frac1{\sqrt2}\sum_vh_v+
  C_D\left(\frac P{\log P}\sum_vh_v^2\right)^{1/2}.
  \label{eq:tape-central-cost}
\end{align}
The same placement works for every two lists \(A,B\) of \(N\)
vertices, distinct within each list, sampled independently and uniformly,
and every nonnegative weight profile \((h_v)\).  Constants depend only
on \(D\).  If \(P=O(N\sqrt{\log N})\), the mean absolute terminal
deviation is \(o(1)\); if also \(\max h_v=O(b)\) and
\(\sum_vh_v=O(Nb)\), the root error is \(o(Nb)\), uniformly over
these lists and profiles.
\end{lemma}
\begin{proof}
We use the proof of OpenAI
\cite[Lemma~8.2, (8.2)--(8.4), pp.~35--36]{OpenAIInteger2026}.
Tomar \cite[Lemma~5.27, p.~59]{TomarInnerV4} observes that
the first two estimates require only the absence of ports in
characteristic zero. We need the third as well, over any \(K\).

Pad to \(P\) vertices. Superimpose the degree-\(64\) scalar
expander of Lemma~\ref{lem:all-order-scalar-expanders}
of Chapter~I and add holding arcs to equalize the degrees.
See also \cite[Sections~7.2.1 and 4.5.2]{HLW2006Read}.
By Proposition~\ref{prop:entropy-logarithmic-obstruction}
of Chapter~I, failure of a uniform expansion bound on the class
\(\mathcal X\) gives a placement with mean square distance one
and mean square arc length \(O_D(1/\log P)\). Cauchy--Schwarz
on the original edges proves \eqref{eq:tape-short-supply}.

Each real \(1\)-Lipschitz function has variance
\(O_D(1/\log P)\) on these sites by the scalar gap.
Apply this first to \(x\mapsto d(x,y)\) for fixed \(y\),
then to \(y\mapsto \mathbb E_U d(x_U,y)\), where \(U\)
is uniform on all sites. The variance of \(d(x_U,x_V)\)
for independent uniform \(U,V\) is therefore \(O_D(1/\log P)\),
so its nonnegative mean is \(1-O_D(1/\log P)\).
Restricting each of the two centered square estimates to its
own list increases it by at most \(P/N\), proving
\eqref{eq:tape-terminal-distance}.

Finally take the barycenter \(o\) of the uniform law. Averaging
the variance inequality \cite[Proposition~4.4, author pp.~14--15]{Sturm2003Read}
over the comparison point gives
\(2\mathbb E_U d(o,x_U)^2\le\mathbb E_{U,V}d(x_U,x_V)^2=1\).
Apply the scalar gap to distance from \(o\) and use
Cauchy--Schwarz on the centered weighted sum, with zero weights
at padding sites. This proves \eqref{eq:tape-central-cost}.
\end{proof}

\subsection{Entropy extracted at paired terminals}
At each site a \emph{pin} chooses the entire local table.
The inequality of OpenAI \cite[Lemma~8.3, pp.~36--37]{OpenAIInteger2026}
is stated for rational tables. We give its field extension, keeping
track of scalars since witness counts can vanish modulo a prime.

\begin{lemma}[Paired-terminal entropy]\label{lem:tape-paired-entropy}
Let a finite network over the fixed field \(K\) have pairs of sites
\((a_j,t_j)\), \(1\le j\le L\), and let
\(W=(W_1,\ldots,W_L)\) be a random binary vector.  Suppose that, for
each \(w\) in its support, pins \(C_v(w)\) make the contracted
tensor a nonzero scalar multiple of
\[
 \bigotimes_{j=1}^L
    (e_{w_j})_{a_j}\otimes(e_{w_j})_{t_j}.
\]
For every placement in \(X\in\mathcal X\), every \(o\in X\),
and every ordering of the bits, numbered in that order,
\begin{equation}\label{eq:tape-entropy-price}
 \sum_jH(W_j\mid W_1,\ldots,W_{j-1})d(x_{a_j},x_{t_j})
 \le S+\sum_vH(C_v(W))d(o,x_v).
\end{equation}
Endpoints may coincide.
\end{lemma}
\begin{proof}
Use the column coloring in \cite[proof of Lemma~8.3, p.~37]{OpenAIInteger2026}.
For a rational law \(p\) on the payloads and multiples \(R\)
of its denominator, take \(R\) rows of that joint type.
Given any compatible prefix of \(j-1\) columns, the next column
has
\[
 M_j=\prod_u\binom{Rp(W_{<j}=u)}{Rp(W_{<j}=u,W_j=1)}
     =2^{R H(W_j\mid W_{<j})+o(R)}
\]
possible values by the type bound
\cite[Theorem~11.1.3, pp.~351--352]{CT}. All extend to that type.
Give binary columns \(2^{\ell_j}\) colors with
\(\ell_j=\max\{0,\lfloor\log(M_j/R^2)\rfloor\}\).
When there is more than one color, independent uniform coloring
misses a prescribed color at a given prefix with probability
at most \(e^{-R^2}\). A union bound over at most \(L2^{RL}\)
choices gives all colors at every prefix for large \(R\).
Select one full array per color tuple by successive extension.

The pin streams distinguish the selected arrays, since the nonzero
output at fixed pins determines all displayed bits. At vertex \(v\)
there are at most \(2^{RH(C_v(W))}\) streams by their common type.
Supply their indices from \(o\) using
\(\lceil RH(C_v(W))\rceil\) bits there. A tensor at \(o\)
selects exactly the chosen joint streams. If \(c(w)\ne0\) is the
one-copy scalar, give every selected entry weight
\(\bigl(\prod_w c(w)^{Rp(w)}\bigr)^{-1}\in K\).
Mapping each endpoint column to its color basis vector gives
one term per tuple, with coefficient one irrespective of the
characteristic. This realizes \(\ell_j\) equality bits per
pair using the \(R\) copies and the pin wires. Compare their
prices, divide by \(R\) and let \(R\) grow. Approximation by
rational laws on the same support gives the result by continuity.
\end{proof}

\section{Partial transposition and the deterministic lower bound}
\label{sec:tape-partial-transposition}
A row-major binary matrix puts each bit with its row; its transpose puts
that bit with its column.  The preceding geometry charges these paired
locations simultaneously.  The argument tolerates an exponentially
small successful input set, which is what remains after fixing the
coarse movement of adaptive tape heads.  Both results below and their
composition with the exact-length reduction are due to OpenAI \cite[Section~8]{OpenAIInteger2026}.

\begin{theorem}[Transposition on a subset of inputs]
\label{thm:tape-transposition-lower}
Assume variable-count Weak ETH and \(0\le\rho<1-1/\sqrt2\).
Let a fixed deterministic multitape machine halt with the correct
transpose by time \(T\) on a fraction at least \(2^{-\rho N^2}\)
of all binary \(N\times N\) matrices. Input and output use
prescribed contiguous intervals in row-major order. Arbitrary
auxiliary data may depend on \(N\) but are fixed independently
of the input. Then \(T=\Omega_{\mathcal M,\rho}(N^2\sqrt{\log N})\)
for all sufficiently large \(N\), uniformly in these data and offsets.
\end{theorem}

This is \cite[Theorems~8.1 and 8.4, pp.~34--39]{OpenAIInteger2026}.
Use \(K=\overline{\mathbb Q}\). For a network on the successful matrices, the paired-bit entropy
on the left of \eqref{eq:tape-entropy-price} is at least
\((1-\rho-o(1))N^2\) if there are \(O(N\sqrt{\log N})\) sites.
Indeed the uniform law on this set has that much entropy before
weighting, and the total distance error is \(o(N^2)\).
The row pins on the right cost at most
\((1/\sqrt2+o(1))N^2\). The positive gap forces
\(\Omega_\rho(N\sqrt{\log N})\) sites for bounded degree and
bundles of \(O(N)\) bits. For a tape computation, fixing the
coarse movement of the heads in epochs of \(N\) steps costs
\(O_{\mathcal M}(1+T/N)\) bits of log density. At the proposed
scale this is \(o(N^2)\). The construction gives
\(O_{\mathcal M}(N+T/N)\) sites. A version for accepting
schedules appears in Lemma~\ref{lem:integer-coarse-retention}.

\subsection{The exact-length multiplication reduction}
Harvey and van der Hoeven's known reduction is essential here: it uses
boundedly many multiplier calls at the specified length, including after
rounding to dyadic shapes.  Thus no regularity of a particular machine's
actual time function is needed.
\begin{proof}[Proof of Theorem~\ref{thm:tape-multiplication-lower}]
Assume variable-count Weak ETH.  Let \(M(m)\) be the actual worst-case
time of the given exact multiplier on two \(m\)-bit inputs.  The
reduction of Harvey and van der Hoeven
\cite[Lemma~3.2, p.~8; Corollary~6.2, p.~19;
Corollary~6.3, pp.~19--20]{hvhtranspose} transposes a bit matrix of
side \(N=\lfloor\sqrt m\rfloor\) in
\[
 O\bigl(M(m)+m(1+\log\log(2m))\bigr)
\]
steps.  The padded dyadic multiplier invocations are split into a
bounded number of calls on operands of exactly \(m\) bits.  Copying,
padding and translating the binary input/output convention cost
\(O(m)\) more steps.  In particular the bound uses only \(M(m)\).

Use \(m\) as fixed auxiliary data in
Theorem~\ref{thm:tape-transposition-lower}, with \(\rho=0\).  Its
constants are uniform in that datum.  Since
\(N^2\sqrt{\log N}=\Theta(m\sqrt{\log m})\) and the additive
reduction cost is \(o(m\sqrt{\log m})\),
\[
 M(m)=\Omega(m\sqrt{\log m})
\]
at every sufficiently large \(m\), as asserted.
\end{proof}

\section{Randomized noisy and sound nondeterministic multiplication}
\label{sec:tape-robust-lower}
OpenAI's lower bound for the low \(n\) product bits
\cite[\texttt{MultitapeWeakETH.MainStatement}]{OpenAIIntegerFormal2026} allows one per cent Hamming error and
success probability \(2^{-n/100}\). Its argument shares the placement
and entropy inequalities with transposition. It extracts the distant
pairs directly from multiplication, using four columns of the product
table. We give that argument with separate parameters for errors and
success, then allow partial information about the input in the choice
of a schedule.

All logarithms and entropies in this section have base two. Write
\[
 \gamma=1-1/\sqrt2,\qquad
 h_2(t)=-t\log_2t-(1-t)\log_2(1-t),\qquad 0\log_2 0=0.
\]
We can allow an error in the \emph{value} of the output. This
distinction matters for carries. Modulo \(2^n\), the two words
\(0\) and \(2^n-1\) differ in all \(n\) bits and by one signed unit.

\begin{definition}[Signed error]\label{def:integer-signed-error}
For \(a\in\mathbb Z/2^n\mathbb Z\), let \(w_n(a)\) be the least
number of terms in an expression for \(a\) as a sum of signed
powers \(\pm2^j\), \(0\le j<n\). The error of a reported word
\(z\) for the product of \(x,y\) is \(w_n(z-xy)\). It is at most
the Hamming distance from the correct low word, by subtracting
the two bit expansions. For \(0\le x\le1\) put
\[
 \psi(x)=
 \begin{cases}
 (1-x)h_2\bigl(x/(1-x)\bigr)+x,&0\le x\le1/3,\\
 1,&1/3\le x\le1 .
 \end{cases}
\]
\end{definition}

For the table bound fix \(0\le\epsilon\le1/2\) and \(\rho\ge0\)
such that
\begin{equation}
 g:=\gamma-4\rho-\sqrt2\,\psi(2\epsilon)>0 .
 \label{eq:integer-positive-margin}
\end{equation}
We will use four columns with good-pair density at least
\(2^{-\rho n}\), each good output having signed error at most
\(\epsilon n\). Only the two \emph{differences} of the products
are needed. Correcting their values directly costs less entropy
than specifying four Hamming masks. Here is the count.

\begin{lemma}[Sending two corrections in groups]\label{lem:signed-pins}
Let \(E_1,E_2\) be two random residues modulo \(2^n\) with
\(w_n(E_1)+w_n(E_2)\le 2xn\) on every outcome, \(0\le x\le1\).
Partition the \(n\) positions into \(G\) consecutive intervals.
One can represent each residue by digits in \(\{0,\pm1\}\)
with no two nonzero neighbors. If \(C_I\) is the joint digit
string of both residues in interval \(I\), then
\[
 \sum_I H(C_I)\le 2n\psi(x)+2G .
\]
No independence of intervals or of residues is required.
\end{lemma}

\begin{proof}
Use the minimum-weight property of Reitwiesner's non-adjacent
form \cite[Section~2, author p.~2]{GrabnerHeuberger2006}.
For clarity, take an integer lift given by a shortest signed sum.
If \(w(k)\) is the shortest signed length over the integers,
cancelling opposite units and carrying pairs of equal units gives
\[
 w(2a)=w(a),\qquad w(2a+1)=1+\min\{w(a),w(a+1)\}.
\]
An odd integer costs at least either adjacent even integer since
\(|w(a)-w(a+1)|\le1\). Thus at each odd step choose the sign
whose quotient after subtraction and halving is even. This keeps
the minimum and forces the next digit to be zero. The procedure
ends, including at \(1\) and \(-1\), where it chooses quotient
zero. Drop positions at or above \(n\). This preserves the residue
and cannot increase the weight.

For \(0<z\le1\), let \(Z_l\) sum \(z^{\text{weight}}\) over these
non-adjacent words of length \(l\), including either sign. Then
\[
 Z_0=1,\quad Z_1=1+2z,\quad Z_l=Z_{l-1}+2zZ_{l-2},\qquad
 Z_l\le \lambda^{l+1},\quad
 \lambda=\frac{1+\sqrt{1+8z}}2 .
\]
Condition on whether the first digit is zero to get the recurrence.
The bound follows by induction from \(\lambda^2=\lambda+2z\).
On an interval of length \(l\) compare the joint digit law with
the law proportional to \(z\) raised to the total weight of the
two words. Nonnegativity of relative entropy gives
\[
 H(C_I)\le 2(l+1)\log_2\lambda+
          \mathbb E[\operatorname{wt}(C_I)]\log_2(1/z).
\]
Sum, use \(\lambda\le2\), and take
\(z=x(1-x)/(2(1-2x)^2)\) for \(0<x\le1/3\).
Then \(\lambda=(1-x)/(1-2x)\) and
\(\log_2\lambda-x\log_2 z=\psi(x)\).
Take \(z=1\) for \(x\ge1/3\). At \(x=0\) both words vanish.
\end{proof}

The entropy gain is strict. For \(0<x<1/3\),
\[
 \frac{d}{dx}\bigl(2h_2(x/2)-\psi(x)\bigr)
 =\log_2\frac{(2-x)(1-x)}{2(1-2x)^2}>0,
\]
and the difference vanishes at zero. It stays positive up to
\(x=1\) by monotonicity of \(h_2(x/2)\). Thus even for Hamming
errors the condition \eqref{eq:integer-positive-margin} improves
the cost \(4h_2(\epsilon)/\sqrt2\) obtained by sending four masks
separately. The constant cost per interval will be absorbed by
choosing the group size once.

For the rest of the table argument let \(K\) be algebraically
closed and admit no ports. The estimates on binary strings are
independent of this choice. The tables will all use this same
field.

\subsection{One placement for all column choices}
Lemma~\ref{lem:tape-terminal-geometry} supplies the following form after
padding by a factor less than two and increasing its degree-dependent
constant. A graph of maximum degree at most \(D\) on sufficiently many
\(P\) sites has one placement \(p_v\) and one root \(o\) for which,
with \(E=C_DP/\log_2P\),
\begin{align}
 \sum_{e=uv}q_e d(p_u,p_v)
   &\le C_D bP/\sqrt{\log_2P}
       &&\text{if }0\le q_e\le Db,\label{eq:integer-geometry-supply}\\
 \frac1{N^2}\sum_{i,j=0}^{N-1}|d(p_{a_i},p_{a_j})-1|
   &\le \sqrt{12E/N},\label{eq:integer-geometry-terminal}\\
 \sum_v h_vd(p_v,o)
   &\le \frac1{\sqrt2}\sum_vh_v+
                 \sqrt{E\sum_vh_v^2}.
                 \label{eq:integer-geometry-root}
\end{align}
The indicated \(N\) sites are distinct.  The same placement works for
all of their shifts and all nonnegative profiles \((h_v)\); weights
are zero at padding sites.  The terminal estimate follows from the
proved squared estimate by Cauchy--Schwarz.  Thus the graph and placement
can be chosen before selecting any payload below.

If pins \(C_v(w)\) produce nonzero scalar singleton tensors displaying
bit \(W_j\) at both \(a_j,t_j\), the proved finite-type extraction
in Lemma~\ref{lem:tape-paired-entropy} gives
\begin{equation}
 \sum_j H(W_j\mid W_{<j})d(p_{a_j},p_{t_j})
       \le S+\sum_vH(C_v(W))d(o,p_v).
       \label{eq:integer-paired-entropy}
\end{equation}
Its root may lie outside the network, and endpoints may coincide.  The
inequality uses only the pin entropies, so changing the local tables
with the selected columns leaves the placement valid. All maps and
coefficients stay in the same \(K\).

\subsection{Selecting four columns without losing the payload}

We use the weighted collision argument of OpenAI
\cite[\texttt{FourColumns} and \texttt{Valuation},
\texttt{exists\_shifted\_columns}]{OpenAIIntegerFormal2026}.

For a residue \(a\in\mathbb Z/2^n\mathbb Z\), let
\(\nu_n(a)\in\{0,\ldots,n\}\) be its number of trailing zero bits,
with \(\nu_n(0)=n\).

\begin{lemma}[Weighted four-column selection]
\label{lem:integer-weighted-four-columns}
Let \(A\subseteq (\mathbb Z/2^n\mathbb Z)^2\) have density
\(\delta>0\), and let \(u\ge0\) be an integer.  For any
\(0<\lambda<1\), there exist columns \(c_0,c_1,c_2,c_3\) satisfying
\[
 c_2-c_3=2^u(c_0-c_1)
\]
such that their common set of good rows has density \(q>0\), and
\begin{equation}
 \delta^4 2^{\lambda s}\le K_\lambda q,
 \qquad s=\nu_n(c_0-c_1),\qquad
 K_\lambda=1+\frac1{2-2^\lambda}.
 \label{eq:integer-four-column-bound}
\end{equation}
Repeated columns are permitted.
\end{lemma}

\paragraph{Proof outline.}
Two applications of Cauchy--Schwarz count collisions in the map
\((y,y')\mapsto 2^uy-y'\).  A bounded trailing-zero moment then
selects a collision whose row density pays for its valuation.

\begin{proof}
Write \(f(x,y)=1_A(x,y)\), with all averages uniform.  For fixed \(x\),
translation of \(t\) shows
\[
 \mathbb E_t\mathbb E_y f(x,y)f(x,2^uy-t)
       =(\mathbb E_yf(x,y))^2.
\]
Cauchy--Schwarz in \(t\), followed by the fourth-moment inequality
in \(x\), gives
\[
 \delta^4\le
 \mathbb E_{t,y,z}\mathbb E_x
 f(x,y)f(x,2^uy-t)f(x,z)f(x,2^uz-t).
\]
The inner expectation is the common-row density for
\((c_0,c_1,c_2,c_3)=(y,z,2^uy-t,2^uz-t)\).
For \(a=2^\lambda<2\), the valuation of a uniform residue satisfies
\[
 \mathbb E a^{\nu_n(v)}
  =\frac12\sum_{j=0}^{n-1}(a/2)^j+(a/2)^n
  \le \frac1{2-a}+1=K_\lambda.
\]
The identity includes \(n=0\), when the sum is empty.  In the displayed
triple average, \(y-z\) is uniform.  Choose a triple maximizing the
ratio of its common-row density to \(a^{\nu_n(y-z)}\).  Its ratio is
at least \(\delta^4/K_\lambda\), which proves the assertion and
positivity of \(q\).
\end{proof}

Suppose now that \(\delta\ge2^{-\rho n}\), take \(\lambda=\gamma\),
and fix a positive period \(B\) and a shift \(0\le u<B\).  Put
\[
 L=B\left\lfloor\frac{(n-s-u)_+}{B}\right\rfloor,
 \qquad I_n(B)=(\gamma-4\rho)n-2\gamma B-\log_2K_\gamma.
\]
The elementary bound \(n\le L+s+2B\), together with
\eqref{eq:integer-four-column-bound}, gives
\begin{equation}
 \gamma L+\log_2q\ge I_n(B).
 \label{eq:integer-retained-information}
\end{equation}
If \(I_n(B)>0\), then \(q\le1\) forces \(L>0\), hence
\(s+u+L\le n\) and \(s<n\).  In particular the chosen first difference
is nonzero, and its representative has the form \(2^sd\) with \(d\)
odd.  Fixing some high \(n-L\) input bits preserves row density at least
\(q\) among the low \(L\) bits.  Multiplication by \(d\) permutes
\(\mathbb Z/2^L\mathbb Z\).  For every retained row \(x\), the two
differences \(x(c_0-c_1)\) and \(x(c_2-c_3)\), computed modulo
\(2^n\), display the same payload
\(dx\bmod2^L\) in their bit intervals starting at \(s\) and
\(s+u\), respectively.  The fit inequality ensures that reduction
modulo \(2^n\) does not alter either interval.  No division by an even
residue is performed in a coefficient field.

\subsection{A robust programmable multiplication table}

Take an integer block width \(b\ge1\), and put \(m=\lceil n/b\rceil\).
A programmable network has \(P_0\) vertices, degree at most \(D\) in
edge bundles, and width at most \(Db\) in each bundle. The blocks of
the first operand and those of the output have prescribed vertices.
The first operand affects a table only through the input
block assigned there. Output bits are external indices at the
assigned sites. Each list is injective, and the two lists may meet.  Block zero comprises the least
significant bits.  The second operand \(y\) may select every local
table, but the graph, edge widths and block locations are common to all
\(y\).  Call \((x,y)\) good if the contracted output is a nonzero
scalar multiple of one basis vector \(z\) and
\(w_n(z-xy)\le\epsilon n\).

\begin{lemma}[Robust multiplication-table bound]
\label{lem:integer-robust-table}
Suppose \(K\) admits no ports. For every fixed \(D\), there exist
\(c_D>0\) and \(m_D\) such that every programmable network above,
over \(K\) whose good-pair
density is at least \(2^{-\rho n}\), satisfies
\[
 P_0\ge c_Dm\sqrt{\log_2m}\qquad(m\ge m_D).
\]
The constants may depend on the fixed \(\epsilon,\rho\). They are
uniform over \(n,b\), the graph, all tables and all nonzero singleton
coefficients.  The same conclusion holds for finite
Boolean relations with a unique attainable output on every good pair.
\end{lemma}

\paragraph{Proof outline.}
Use four copies of the network and two blockwise subtractors.  Fold
their difference blocks onto a fixed set of terminals.  For each folded
shift, the four-column lemma supplies a retained payload, while its
input bits and two signed corrections supply the only pins.  The
paired-entropy inequality is averaged over all shifts on this one graph.
The root coefficient \(1/\sqrt2\) leaves a positive information margin
which a small graph's supply cannot pay.

\begin{proof}
Use the margin \(g\) in \eqref{eq:integer-positive-margin}.
Choose a fixed positive integer \(r\) sufficiently large below, and
take \(N=\lfloor m/r\rfloor\).  For \(m\ge r+2\),
\begin{equation}
 1\le N\le m,\quad m\le2rN,\quad mb\le n+b\le2n,
 \quad rb\le n,\quad Nb\le2n/r.
 \label{eq:integer-fold-rounding}
\end{equation}

Use the folded graph of
\cite[\texttt{RetainedSupply}, \texttt{retained\_supply}]{OpenAIIntegerFormal2026}
with a different correction at the processors.
The common graph has the original \(P_0\) sites, one processor for
each of the \(m\) blocks, and \(N\) new terminals.  Put four
independent copies of every original edge at the same original sites.
Send the four output blocks at each position to its processor.
Pass two carries along the processors in increasing order and
send the pair of difference blocks from processor \(j\) to
terminal \(j\bmod N\). Group successive processors into sets
of \(k\) (the last set may be shorter), where \(k\) is a fixed
positive integer chosen below. At the first processor of each
group supply the two correction strings for that group. From
it send the corresponding two signed digit blocks directly to
each of the other processors. These links each need at most
\(4b\) bits. Consequently
\[
 P=P_0+m+N\le3P_0,\qquad
 \deg\le4D+7+2r+k,\qquad q_e\le(D+4)b .
\]
Here the two carries together fit in four bits. We count the two
ends of a loop separately. This graph is independent of every
shift, column quadruple and error pattern.

For each \(t\in\{0,\ldots,N-1\}\), set \(u=tb\) and \(B=Nb\).
Select columns by Lemma~\ref{lem:integer-weighted-four-columns}; their
valuation \(s\), density \(q\), fixed high input part and positive
payload length \(L\) may depend on \(t\).  They satisfy
\eqref{eq:integer-retained-information}, once \(I_n(B)>0\).
On every retained row, the four singleton output words may be noisy.
Let \(z_i\) be the output in column \(c_i\). For each pair
\((i,j)=(0,1),(2,3)\), take the signed correction
\[
 E_{ij}=x(c_i-c_j)-(z_i-z_j)\pmod {2^n}.
\]
It has weight at most \(2\epsilon n\) by the triangle inequality.
Represent both by Lemma~\ref{lem:signed-pins}. At a bit position
subtract the reported bits, add the signed digit and the incoming
carry, and write the residue modulo two. Pass the floor of half
the sum to the next position. Starting at zero, a carry always
belongs to \(\{-2,-1,0,1\}\), since the sum is between \(-4\)
and \(3\). Discard the final carry at position \(n\), padding
the last block only afterwards. This gives both exact differences
modulo \(2^n\). The deterministic processors therefore display
the two copies of the payload with nonzero coefficient equal to
the product of the four singleton coefficients, including when
columns repeat.

Let the retained low input be uniform on its good set.  Its odd multiple
\(W\) has at least \(q2^L\) values.  Its successive bit rates
\(a_j=H(W_j\mid W_{<j})\) obey
\begin{equation}
 0\le a_j\le1,\qquad \sum_{j=0}^{L-1}a_j=H(W)\ge L+\log_2q.
 \label{eq:integer-payload-rates}
\end{equation}
At an original site, the pin is just its local input block.  All high
bits were fixed; thus the sum of these pin entropies is at most \(L\),
and each is at most \(b\). The only other pins are the two
correction strings at each group head. There are
\(G=\lceil m/k\rceil\le n/k+1\) groups. The intervals in the
count end at the actual last bit. Lemma~\ref{lem:signed-pins}
with \(x=2\epsilon\) gives
\begin{equation}
 \sum_{\text{processors }v}H(C_v)
 \le H_b:=2n\psi(2\epsilon)+2n/k+2 .
 \label{eq:integer-mask-budget}
\end{equation}
The group strings are coordinated by their common row. No entropy
of their internal transmissions is charged as an additional pin.
Encoding a signed digit with two bits gives
\begin{equation}
 0\le h_v\le4kb,\qquad \sum_vh_v\le L+H_b\le n+H_b.
 \label{eq:integer-joint-pin-budget}
\end{equation}

Choose the one geometric placement for this enlarged graph.  For
\(d_{ij}=d(p_{a_i},p_{a_j})\), the two copies of bit \(j\) of the
payload lie at
\[
 i=\left\lfloor\frac{s+j}{b}\right\rfloor\bmod N,
 \qquad i+t\pmod N.
\]
This remains true when \(s\) is not a multiple of \(b\).  Since
\(L\) is a positive multiple of \(Nb\), the index \(i\) is uniform
when \(j\) is uniform in the payload.  The root cost, by
\eqref{eq:integer-geometry-root} and
\eqref{eq:integer-joint-pin-budget}, is at most
\[
 \frac{L+H_b}{\sqrt2}+\sqrt{4kb(n+H_b)E}.
\]
Applying \eqref{eq:integer-paired-entropy}, replacing each paired
distance by one, and using \(0\le a_j\le1\), gives for this shift
\[
 I_n(B)-\frac{H_b}{\sqrt2}
 -\sqrt{4kb(n+H_b)E}
 -n\,\mathbb E_{i\in\mathbb Z/N\mathbb Z}|d_{i,i+t}-1|
 \le S.
\]
Here the multiplication of the average deviation by \(n\) is valid
because \(L\le n\).  All terms other than the final deviation bound
are independent of \(t\).  Averaging over \(t\) makes \((i,i+t)\)
an independent uniform ordered terminal pair.  This averaging is
essential; no individual-shift independence is asserted.  Therefore
\begin{equation}
 I_n(B)-\frac{H_b}{\sqrt2}
 \le S+\sqrt{4kb(n+H_b)E}+n\sqrt{12E/N}.
 \label{eq:integer-robust-price-gap}
\end{equation}

By \eqref{eq:integer-fold-rounding},
\[
 I_n(B)-H_b/\sqrt2
\ge gn-\left(\frac{4\gamma}{r}+\frac{\sqrt2}{k}\right)n
       -\log_2K_\gamma-\sqrt2 .
\]
Choose \(r,k\) so the displayed linear loss is at most \(gn/4\)
and then take \(m\) large enough for the constant loss to be at
most \(gn/4\). Since \(m\le n\), this cutoff works uniformly in
\(b\). Thus the left side of \eqref{eq:integer-robust-price-gap}
is at least \(\tau n\), where \(\tau=g/2>0\). In particular
\(I_n(B)>0\) holds throughout. Also \(H_b\le 6n\).

Suppose \(P_0\le c m\sqrt{\log_2m}\) with \(0<c\le1\).  Since
\(m\le P\le3P_0\), the supply estimate gives \(S\le Cc n\), with
\(C\) depending only on the fixed degree, group size and fold ratio.  The other
two terms on the right of \eqref{eq:integer-robust-price-gap} are
\(O(n/(\log_2m)^{1/4})\), uniformly in \(b\): use
\(mb\le2n\), \(m/N\le2r\), and
\(E=O(m/\sqrt{\log_2m})\).  Choose \(c\) sufficiently small and
then \(m\) sufficiently large to contradict \(\tau n\).  This proves
the field-table bound.

\emph{Multiple witnesses in arbitrary characteristic.}
For a Boolean relation put its indicator at each vertex.
A sum of ones could vanish even when witnesses exist. Assign
each internal edge \(e\) to one of its ends and multiply the
table there by a variable \(U_{e,a}\) when its label is \(a\).
For a fixed input, program and output the coefficient is now
\[
 \sum_{\text{admissible internal labelings }a}
                \prod_e U_{e,a_e}.
\]
Different labelings give distinct monomials with coefficient one.
The product of these polynomials over all attainable triples
is nonzero. Since \(K\) is infinite, specialize the variables
once in \(K\) so this product remains nonzero. This preserves
every output support, including every singleton, with exactly
the original graph, widths and block locations. No additional
input-dependent pins are used.
\end{proof}

\paragraph{An example of the folded shift.}
Take \(n=10\), \(b=3\), \(N=2\) and \(u=b\). For \(x=5\) and
column differences \(6=2\cdot3\) and \(48=2^3\cdot6\) the two
products are \(30\) and \(240\). Here \(s=1\), \(B=L=6\).
The heavy lines mark the two occurrences of the same low six bits
of \(3x\), written least significant bit first.
\begin{center}
\begingroup\small\setlength{\unitlength}{1pt}
\begin{picture}(302,103)
\put(83,94){\makebox(0,0){0}}
\put(83,79){\makebox(0,0){0}}
\put(83,51){\makebox(0,0){0}}
\put(83,18){\makebox(0,0){0}}
\put(105,94){\makebox(0,0){1}}
\put(105,79){\makebox(0,0){0}}
\put(105,51){\makebox(0,0){1}}
\put(105,18){\makebox(0,0){0}}
\put(127,94){\makebox(0,0){2}}
\put(127,79){\makebox(0,0){0}}
\put(127,51){\makebox(0,0){1}}
\put(127,18){\makebox(0,0){0}}
\put(149,94){\makebox(0,0){3}}
\put(149,79){\makebox(0,0){1}}
\put(149,51){\makebox(0,0){1}}
\put(149,18){\makebox(0,0){0}}
\put(171,94){\makebox(0,0){4}}
\put(171,79){\makebox(0,0){1}}
\put(171,51){\makebox(0,0){1}}
\put(171,18){\makebox(0,0){1}}
\put(193,94){\makebox(0,0){5}}
\put(193,79){\makebox(0,0){1}}
\put(193,51){\makebox(0,0){0}}
\put(193,18){\makebox(0,0){1}}
\put(215,94){\makebox(0,0){6}}
\put(215,79){\makebox(0,0){0}}
\put(215,51){\makebox(0,0){0}}
\put(215,18){\makebox(0,0){1}}
\put(237,94){\makebox(0,0){7}}
\put(237,79){\makebox(0,0){0}}
\put(237,51){\makebox(0,0){0}}
\put(237,18){\makebox(0,0){1}}
\put(259,94){\makebox(0,0){8}}
\put(259,79){\makebox(0,0){0}}
\put(259,51){\makebox(0,0){0}}
\put(259,18){\makebox(0,0){0}}
\put(281,94){\makebox(0,0){9}}
\put(281,79){\makebox(0,0){1}}
\put(281,51){\makebox(0,0){0}}
\put(281,18){\makebox(0,0){0}}
\put(34,94){\makebox(0,0){Bit position}}
\put(34,79){\makebox(0,0){Terminal}}
\put(34,51){\makebox(0,0){Product 30}}
{\linethickness{0.4pt}\put(72,42){\line(0,1){18}}}
{\linethickness{0.4pt}\put(138,42){\line(0,1){18}}}
{\linethickness{0.4pt}\put(204,42){\line(0,1){18}}}
{\linethickness{0.4pt}\put(270,42){\line(0,1){18}}}
{\linethickness{0.4pt}\put(292,42){\line(0,1){18}}}
{\linethickness{0.4pt}\put(72,42){\line(1,0){220}}}
{\linethickness{0.4pt}\put(72,60){\line(1,0){220}}}
{\linethickness{1.5pt}\put(94,40){\line(1,0){132}}}
\put(34,18){\makebox(0,0){Product 240}}
{\linethickness{0.4pt}\put(72,9){\line(0,1){18}}}
{\linethickness{0.4pt}\put(138,9){\line(0,1){18}}}
{\linethickness{0.4pt}\put(204,9){\line(0,1){18}}}
{\linethickness{0.4pt}\put(270,9){\line(0,1){18}}}
{\linethickness{0.4pt}\put(292,9){\line(0,1){18}}}
{\linethickness{0.4pt}\put(72,9){\line(1,0){220}}}
{\linethickness{0.4pt}\put(72,27){\line(1,0){220}}}
{\linethickness{1.5pt}\put(160,7){\line(1,0){132}}}
\end{picture}
\endgroup
\end{center}
The first copy goes to terminals \(0,0,1,1,1,0\), the second to
\(1,1,0,0,0,1\). Each terminal receives three bits of each copy,
although neither starts at a block boundary. The same diagram illustrates signed correction. Take column pairs
\((6,0)\) and \((48,0)\). Suppose that the second pair of outputs
is \(239,0\). The reported \(239\) and true \(240\) differ in
five bits. The correction at bit zero is \(+1\), and every other
correction digit is zero. The first processor sends carry \(1\)
to the next, which changes the second block from \(101\) to \(011\)
in the displayed low-bit-first order. The corrected bottom row
therefore has the indicated payload. This example concerns the
map itself, independently of the asymptotic error threshold.

\subsection{Extracting a common trace from a tape computation}

Fix a finite number of tapes, finite alphabet, finite state set and
finite nonempty choice set.  Every choice selects a local transition
rule; a rule sees only the state and symbols under the heads, writes at
the heads, and moves each head by at most one cell.  A missing transition
halts, and an accepting state and a prescribed contiguous binary output
interval are required.  The two \(n\)-bit operands occupy prescribed
disjoint contiguous intervals.  Initial heads, state and all other tape
contents may depend arbitrarily on \(n\), but are independent of the
operand pair.  The output interval may overlap an input interval and its
offset may depend on \(n\).

A schedule for deadline \(T\) is a vector of \(T+1\) choices.
The extra choice tests halting at the inclusive deadline. In the
private-randomness model its distribution is arbitrary and independent
of the operands.  A timely output means that at some \(t\le T\) the run
has reached a configuration, the next selected transition is absent,
its state accepts, and the prescribed interval contains the output bits.
Soundness means that every such output, for every input, deadline and
schedule, equals the low \(n\) product bits.  Accepting runs whose
prescribed interval is not binary do not count as outputs.

\begin{lemma}[Retention after one coarse trace]
\label{lem:integer-coarse-retention}
For every fixed machine there are constants \(D,A\), independent of
\(n,T\) and of the input-independent background, with the following
property. Fix \(0<\eta\le1\). Suppose either one fixed schedule
produces a timely low word of signed error at most \(\epsilon n\)
on a fraction at least \(\eta\) of operand pairs, or the machine
is sound and a fraction at least \(\eta\) of operand pairs has some
timely accepting schedule.  Put \(b=\lfloor\sqrt n\rfloor+1\).  There is a Boolean
programmable network as above, of degree and width factor at most \(D\),
with
\[
 P_0b\le A(b+T+n),\qquad
 \text{good-pair density}\ge
 \eta\,2^{-A(1+T/b)}.
\]
\end{lemma}

\paragraph{Proof outline.}
Use the block-and-epoch method of Hopcroft, Paul and Valiant
\cite[Section~2, pp.~333--336]{HopcroftPaulValiant1977Read}, keeping only the sequence of
head blocks at epoch boundaries.  After choosing
one frequent sequence, wire each physical block between its successive
uses.  Exact contents and head offsets remain labels in the network.
Local nondeterministic epoch witnesses concatenate because their memory,
state and offsets agree at every boundary; soundness then forces a
single output.

\begin{proof}
Divide each tape into integer-coordinate blocks of \(b\) consecutive
cells.  Freeze a halted configuration, and process \(T+1\) transition
tests in \(e=\lfloor T/b\rfloor+1\) epochs, cutting the final epoch
at \(T+1\).  During each epoch every head moves by at most \(b\)
cells, so its block number changes by one of \(-1,0,1\).  For a
machine with \(h\) heads there are at most \(3^{he}\) coarse records,
independently of the absolute starting positions.  In the nondeterministic
case choose one witnessing schedule for each successful input solely for
this pigeonhole step.  Keep a record realized on at least the original
successful fraction divided by \(3^{he}\).

For the network, first use \(m=\lceil n/b\rceil\) input vertices to
load the first operand's low-end blocks.  The second operand selects
the initial contents of every physical memory block; all input-independent
background values are already fixed.  Next use one vertex per epoch,
and finally \(m\) output vertices.  An input or output block interval
meets at most two physical blocks.  An epoch can access only the starting
block and its two neighbors on each tape, together with one controller
register.  The controller register consists of the state, halted flag
and one within-block head offset per tape.  Its size is
\(O_M(1+\log b)\), and a tape block has \(O_M(b)\) bits; both are
bounded by \(C_Mb\) for every \(b\ge1\).

For each register, connect successive stages whose access sets contain
it, using its initial value at the first access.  This is an edge even
when arbitrarily many intervening stages do not use the register.  The
local tables require all unchanged registers to retain their values and
all accessed registers to satisfy the appropriate input-load, epoch or
output-read relation.  No register other than those in a stage's access
set becomes incident to its vertex.  Hence degrees are bounded by a
machine-dependent constant and all edge widths are at most \(C_Mb\).
The number of vertices is \(2m+e\), so
\((2m+e)b\le3(n+T+b)\).

As in \cite[\texttt{CoarseTrace}, \texttt{coarseTraceBound}]{OpenAIIntegerFormal2026},
the epoch relation asks for a local run with the given boundary registers,
positions in the recorded blocks, and allowed choices.  At the last
epoch it additionally requires an accepting halted configuration.  In
the fixed-schedule case, only that schedule's choice at each time is
allowed.  In the nondeterministic case every local choice is allowed.
If all network tables hold, initialize the actual infinite tapes as
prescribed and execute the witnessing choices of successive epochs.
Inductively the controller and the accessed blocks match the table
witness; locality implies that blocks outside the access set are
unchanged.  Thus the local witnesses splice to an actual run with the
same entire memory at each boundary.  Conversely, every run following
the record yields these labels.  The final output reads precisely its
prescribed contiguous interval, including positions never visited by a
head, whose initial contents have remained on the corresponding edges.

For each retained input in the fixed-schedule case, determinism gives
one attainable output.  In the sound nondeterministic case, there may
be many witnesses and paths, but all attained binary outputs are the
same exact low product.  Thus every retained pair is a good pair of the
relation network.  Finally,
\(3^{he}\le2^{2h(1+T/b)}\), so increasing \(A\) to cover both
size and density proves the lemma.  None of these constants uses the
values or description length of the background configuration.
\end{proof}

\begin{theorem}[Success density, signed error and time on tapes]
\label{thm:integer-robust-lower}
Suppose some field admits no ports. Variable-count Weak ETH
implies this hypothesis in characteristic zero.
Fix \(0\le\epsilon\le1/2\) and
\(\alpha\ge0\) with
\[
 4\alpha+\sqrt2\,\psi(2\epsilon)<1-1/\sqrt2 .
\]
For every fixed machine of the model above there exist \(c>0\) and
\(n_0\) such that for every \(n\ge n_0\) and every deadline \(T\),
each of the following implies \(T\ge c n\sqrt{\log_2 n}\).
\begin{enumerate}
\item For uniform independent \(n\)-bit operands and an independent
random schedule, the probability of a timely output \(z\) with
\(w_n(z-xy)\le\epsilon n\) is at least \(2^{-\alpha n}\).
In particular, this holds if the same success probability is
achieved with at most \(\epsilon n\) Hamming errors.
\item The machine is sound and at least a \(2^{-\alpha n}\) fraction
of operand pairs admits a timely accepting output along some schedule.
Here one may take \(\epsilon=0\).
\end{enumerate}
The constants depend only on the finite local machine parameters and
\(\alpha,\epsilon\). They are uniform over the allowed backgrounds and
prescribed interval offsets. In particular every fixed deterministic
exact full-product machine has worst-case time
\(\Omega(n\sqrt{\log_2 n})\) at each sufficiently large length.
\end{theorem}

\paragraph{Proof outline.}
Averaging fixes one successful schedule in the randomized case.
The coarse trace loses only \(o(n)\) bits of density below the proposed
clock. The table bound then requires more vertices than the trace can
supply, even after allowing separate input and output vertices.

\begin{proof}
Pass to an algebraic closure of the given field by
Lemma~\ref{lem:spectral-field-comparison} and the port comparison
in Section~\ref{sec:ports-reconstruction}. Choose \(\rho>\alpha\) satisfying \eqref{eq:integer-positive-margin},
which is possible by the strict inequality. In the randomized case
fix a schedule maximizing the fraction of successful operand pairs.
By independence its fraction is at least the average success
probability. Thus Lemma~\ref{lem:integer-coarse-retention} applies
in either case with \(\eta=2^{-\alpha n}\).
It suffices to treat \(T\le n\sqrt{\log_2n}\); larger deadlines
already satisfy the conclusion after ensuring \(c\le1\).
For \(b=\lfloor\sqrt n\rfloor+1\),
\[
 A(1+T/b)=O_M(\sqrt{n\log_2n})=o(n).
\]
Uniformly over such deadlines, it is at most \((\rho-\alpha)n\) once \(n\)
is large.  The retained density is then at least \(2^{-\rho n}\).
By Lemma~\ref{lem:integer-robust-table},
\[
 A(T+n+b)\ge bP_0\ge c_Dbm\sqrt{\log_2m}
                  \ge \frac{c_D}{2}n\sqrt{\log_2n}
\]
for all sufficiently large \(n\); here \(bm\ge n\), and
\(n\le m^4\) for \(n\ge4\).  The terms \(A(n+b)=O_M(n)\)
are absorbed into half the right-hand side, proving the stated lower
bound with a fixed positive constant.

For a deterministic exact full-product machine, use a singleton choice
set, accept every halting state, and read the suffix of length \(n\)
of the prescribed \(2n\)-bit output.  The successful fraction is one
with no errors.  The lower theorem therefore applies directly, with no
monotonicity assumption on a worst-case clock and without padding to
nearby operand lengths.
\end{proof}

\paragraph{The one per cent case.}
Take \(\epsilon=\alpha=1/100\), \(\rho=11/1000\), as in
\cite{OpenAIIntegerFormal2026}. The inequalities
\(\ln100\le7\ln2\), \(\ln(100/99)\le1/99\) and \(\ln2>2/3\)
give \(h_2(1/100)<17/200\). The last logarithm bound follows by
integrating the tangent lower bound for \(1/x\) at \(3/2\) over
\([1,2]\). Since \(\psi(2\epsilon)\le2h_2(\epsilon)\) and
\(\sqrt2>141/100\),
\[
 g>\frac{239}{250}-\frac{134}{141}
   =\frac{199}{35250}>0 .
\]
The two rates can also be varied separately. With exact outputs one
can take any \(\alpha<(1-1/\sqrt2)/4\).

\begin{corollary}[From fast multiplication to a power saving for \(3\)-SAT]
\label{cor:tape-sat-power}
Fix a machine and parameters as in Theorem~\ref{thm:integer-robust-lower}.
Suppose that along an unbounded sequence of lengths either success
condition holds with deadlines \(T=o(n\sqrt{\log n})\).
Then every characteristic admits ports and a deterministic algorithm
decides \(3\)-SAT within \eqref{eq:tape-sat-power} for some fixed
\(0<\delta<1\), on all inputs.
\end{corollary}
\begin{proof}
If any field lacked ports, the preceding theorem would bound
the deadlines below at every sufficiently large length. Thus
all fields admit ports. Apply Theorem~\ref{thm:tape-noports}
in characteristic zero. The algorithm does not have to recognize
the sequence of lengths.
\end{proof}

\paragraph{What a schedule can reveal.}
The averaging step has a useful extension. Let \(X,Y\) be the operands
and \(R\) the schedule, with an arbitrary joint distribution. Suppose
\[
 \sum_s\max_{x,y}\Pr\{X=x,Y=y,R=s\}\le 2^{-(2-\beta)n}
\]
for some fixed \(\beta\ge0\). The left side is the largest probability
of correctly guessing both operands after seeing the schedule. If the
probability of timely output with signed error at most \(\epsilon n\) is
at least \(2^{-\alpha n}\), the lower bound still holds provided
\[
 4(\alpha+\beta)+\sqrt2\,\psi(2\epsilon)<1-1/\sqrt2 .
\]
Indeed, let \(d_s\) be the successful fraction of all \(2^{2n}\)
pairs for the fixed schedule \(s\), measured uniformly. The joint
probability of success is at most
\[
 2^{2n}\max_s d_s\,\sum_s\max_{x,y}\Pr\{X=x,Y=y,R=s\}
 \le 2^{\beta n}\max_s d_s .
\]
Some schedule therefore succeeds on a fraction at least
\(2^{-(\alpha+\beta)n}\) under the uniform law. Use that single
schedule in the first part of Theorem~\ref{thm:integer-robust-lower}.

For example, with uniform independent operands, allow an adviser who
knows both operands to select one of \(M\le2^{\beta n}\) distributions
on schedules. If these distributions are \(\mu_1,\ldots,\mu_M\), then
\(\Pr\{X=x,Y=y,R=s\}\le2^{-2n}\sum_i\mu_i(s)\), even for a randomized
selection. Summing over \(s\) gives the required guessing bound.

\section{Exact quotients and square roots}

\label{sec:tape-arithmetic-consequences}

OpenAI \cite[Corollaries~6.1--6.2, pp.~30--32]{OpenAIInteger2026}
gives both bounds for the following operations on \(m\)-bit
integers with leading zeros allowed:
\[
 (a,b)\longmapsto(\lfloor a/b\rfloor,a\bmod b)\quad(b>0),
 \qquad a\longmapsto\lfloor\sqrt a\rfloor .
\]
Each output word has \(m\) bits. A single machine per problem
takes \(m(1+\log m)^{1/2+o(1)}\) time and visits \(O(m)\)
cells. In the precision doubling of Brent
\cite[Section~2, Lemmas~2.1--2.4, pp.~242--244]{Brent1976}
one reads only the prefix at the working precision and checks
one final residual exactly. See also \cite[Section~10 and Corollary~2]{Tape}.

For either quotient alone or integer square root, the lower bound
is \(\Omega(m\sqrt{\log m})\) at each sufficiently large length
if any field lacks ports. Indeed, for each residue \(0\le r<20\)
the exact integer reductions in the proof of
\cite[Corollary~6.2, pp.~31--32]{OpenAIInteger2026} turn a
worst-case clock \(D\) for the operation into a \(k\)-bit
multiplier with clock \(O(D(20k+r)+k)\).
Apply Theorem~\ref{thm:integer-robust-lower} to each of the
twenty deterministic machines and take the minimum constant.
This uses no regularity of \(D\). For the floating-point
equivalences see Brent \cite[Theorem~3.1, author pp.~1--7]{BrentMultiplePrecision}.

\section{Exact lengths and computational models}
\label{sec:tape-formal-nearest}
\subsection{Low product bits in a Boolean circuit}
\label{sec:low-circuit}

For exact multiplication Afshani, Freksen, Kamma and Larsen
\cite[Conjecture~1 and Theorems~1--2, pp.~10:2--10:3]{AFKL}
used multiplication by a power of two to force a shift. Their
conditional \( \Omega(n\log n)\) argument uses equality of coding
and multicommodity flow rates for undirected networks. That
equality fails, even with degree three and distinct leaf terminals
\cite[Theorem~III.1, p.~4]{ZLLUnicast2026}. See also Braverman
and He \cite[Theorem~1.1 and Corollary~1.2, p.~2]{BHUnicast2026}.
These counterexamples concern the premise of the argument.

Weis \cite[Sections~3 and 6.5]{WeisListCircuits2026} uses the absence
of ports over a finite field, and Tomar
\cite[Theorem~5.28 and Corollaries~5.31, 5.33, pp.~60--62]{TomarInnerV4}
uses their absence in characteristic zero, to bound the cost
of shifting and hence of multiplication.
In particular, under variable-count Weak ETH, the logarithmic
exponent for exact Boolean multiplication of integers or of
binary polynomials is \(1/2\) \cite[Corollary~5.36, p.~63]{TomarInnerV4}.
For success on a small fraction of pairs we cannot restrict the
second operand to powers of two. There need not be a single good
pair in those columns. Instead use the two differences from
Lemma~\ref{lem:integer-weighted-four-columns} on the circuit itself.

Use circuits with fan-in at most two and arbitrary fan-out, counting
gates. For fixed wiring, even the truth table of every gate may
depend freely on the second operand \(y\). Only the first operand
\(x\) needs input terminals. This includes ordinary two-input-word
circuits by treating the \(y\)-inputs as programmable constants.
An index \(R\) may select the whole circuit, including its wiring.
Take the index set finite and allow any joint law of \(X,Y,R\).

\begin{corollary}[Circuits correct on a small fraction of pairs]
\label{cor:low-circuit}
Suppose every selectable circuit has at most \(s\) gates and
\[
 \sum_r\max_{x,y}\Pr(X=x,Y=y,R=r)\le 2^{-(2-\beta)n}.
\]
Suppose also that with probability at least \(2^{-\alpha n}\)
its \(n\) output bits give the product in the indicated ring
within the indicated error. Take fixed \(\alpha,\beta\ge0\) and
\(0\le\epsilon\le1/4\). Put
\[
\begin{array}{c|c|c}
 \text{ring} &\text{permitted error} & H\\ \hline
 \mathbb Z/2^n\mathbb Z & w_n(z-xy)\le\epsilon n & \psi(2\epsilon)\\
 \mathbb F_2[T]/(T^n) &
   \text{at most }\epsilon n\text{ wrong coefficients} & h_2(2\epsilon)
\end{array}
\]
If \(4(\alpha+\beta)+\sqrt2\,H<1-1/\sqrt2\) and some field
admits no ports, then \(s=\Omega(n\sqrt{\log n})\).
In particular this holds under variable-count Weak ETH.
Without any complexity hypothesis, circuits meeting the same
probability and error requirements with \(s=o(n\sqrt{\log n})\)
along any unbounded sequence of lengths
would give a deterministic \(3\)-SAT algorithm with
\eqref{eq:tape-sat-power}.
\end{corollary}

\begin{proof}
The guessing inequality in Section~\ref{sec:tape-robust-lower}
fixes one circuit index with good-pair density at least
\(2^{-(\alpha+\beta)n}\) under the uniform law. As in
Lemma~\ref{lem:matrix-boolean-trivalent} of Chapter~V, represent
each gate by its truth relation and copy signals by binary
equality trees. Counting output reads there are at most \(2s+n\)
uses, so the trees have at most \(2s+n\) internal vertices.
Add one terminal per input bit and per output bit. Unused
inputs carry the constant table one. Acyclicity gives one internal
assignment and one output. The resulting programmable network
has \(O(n+s)\) vertices of bounded degree with \(b=1\).
For integers Lemma~\ref{lem:integer-robust-table} applies with
\(\rho=\alpha+\beta\) over an algebraic closure of the given field.

For polynomials use the same proof with shifts by \(T^u\).
Addition of words is now exclusive-or. The collision count uses
only the additive group and the shift endomorphism. The order
of vanishing at zero of a uniform difference, capped at \(n\),
has exactly the trailing-zero law in
\eqref{eq:integer-four-column-bound}. After extracting \(T^a\)
from a nonzero difference of order \(a\), its remaining factor
is a unit modulo \(T^L\), so the retained low \(L\) bits give
the same two shifted copies. Correct each difference by exclusive-or with
a binary mask of weight at most \(2\epsilon n\). No carries
are needed. The sum of the pin entropies for one mask is at most
the sum of its bit entropies, hence at most \(nh_2(2\epsilon)\)
by concavity and \(2\epsilon\le1/2\). The two masks use at most
two bits per processor. Thus \eqref{eq:integer-robust-price-gap}
holds with \(H_b=2nH\) and \(k=1\). These operations on binary
indices are implemented by zero-one tables over the chosen field.
In both cases \(n+s=\Omega(n\sqrt{\log n})\).
If this fails along the stated sequence, every characteristic
admits ports and Theorem~\ref{thm:tape-noports} applies in
characteristic zero.
\end{proof}

\subsection{Full products and low products}
The upper bound uses a single program on initially blank work
tapes and counts every visited cell. For the lower bound even
the low word suffices and the initial background may vary with
the length.

These distinctions also occur in OpenAI's Lean statements
\cite{OpenAIIntegerFormal2026}. The full-product specification is
given in \path{NearSquareRootMultiplication}. For the low-product
argument, \path{MultitapeWeakETH} uses the density and error rates
\(2^{-n/100}\) and \(1/100\). The weighted collision, retention and
trace arguments of Section~\ref{sec:tape-robust-lower} correspond,
respectively, to the modules \path{FourColumns} and \path{Valuation},
\path{RetainedSupply}, and \path{CoarseTrace}.
The signed correction, its entropy cost and the allowance for
information in the schedule give the stated extension.

\clearpage
\def\chaptermarktext{V\qquad Rectangular matrix multiplication}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v5.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v5.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{V\quad Rectangular matrix multiplication}
\refstepcounter{bookpart}\label{chapter-5}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter V\par\smallskip
\noindent\LARGE\bfseries\color{ink}Rectangular matrix multiplication\par}
\medskip
{\small\noindent An asymptotic restriction between two direct sums of rectangular
matrix products over one field can always be realized by integer
maps.  We prove this by identifying the three logarithmic wire
prices over the integers with the region determined over every
field by Huanyi Zhou.  An explicit pair of direct sums passes all
boundary tests for restriction but fails at an interior price.
For scalar multiples of the blocks over a commutative algebra
over a field, the relative cost is the maximum of one and the
ratios of their weighted sums over all pairs of a wire price and
a bounded multiplicative non-Archimedean seminorm, provided the
source coefficients generate the unit ideal. For an arbitrary
nonzero commutative ring the asymptotic rank of the weighted sum
is the maximum over its reductions to fields.

At every fixed rectangular shape, one family of integer bilinear
circuits achieves the field exponent over all associative rings
up to any fixed positive slack.\par}
\medskip

\section{From individual products to direct sums}
\label{sec:matrix-findings}

Three indices run through a matrix product.  Regard each as a label
shared by the two factors in which it occurs.  A rank decomposition
with \(r\) products replaces these three pairwise labels by one
label with \(r\) choices shared by all three factors.  The problem
is to compare the cost of those two ways of sharing information.
A spectral point does precisely this.  On the logarithmic scale,
write \(d_{ij}\) for the cost per unit of a label shared by sites
\(i,j\), and \(D\) for the cost when all three sites must see it.
If the label on the pair opposite \(i\) has \(N^{a_i}\) choices,
monotonicity forces, up to rounding,
\[
  D\ln r\ \ge\ (a_1d_{23}+a_2d_{31}+a_3d_{12})\ln N .
\]
Changing the aspect ratio changes the linear combination we must
maximize.

What if several different matrix products occur in a direct sum?
One spectral point evaluates them all.  Number the factors of
\(T_{A,B,C}\) in the order \(e_{ij},e_{jk},e_{ki}\).
The indices \(i,j,k\), with \(A,B,C\) choices respectively,
are opposite sites \(2,3,1\), in that order.  Thus in dimension order
the normalized prices are
\[
           p=(d_{13},d_{12},d_{23})/D\qquad (D>0).
\]
For a direct sum with dimensions \((A_j,B_j,C_j)\) the value is
\(\sum_j A_j^{p_1}B_j^{p_2}C_j^{p_3}\).  Comparing two such
expressions requires the actual set of triples \(p\).
Huanyi Zhou determined this set over every field
\cite[Theorem~4.19, (24)]{HuanyiZhouSpectral2026}.
Theorem~\ref{thm:matrix-price-body} gives the same region over
the integers.  Take \(0\le p_i\le1\) and put
\(s=(p_1+p_2+p_3)/2,\ r_i=s-p_i\).  Then the two remaining
conditions are
\[
  1\le s,\qquad
  s-\left(\sum_i\frac1{r_i}\right)^{-1}\le1,
\]
where the reciprocal term is zero if an \(r_i\) vanishes.
The first inequality comes from extracting a large diagonal.
Polynomial multiplication gives the second.  In Zhou's argument,
sharp rectangular prices realize the curved boundary, and Strassen's
star-convexity theorem supplies every intervening point.
Figure~\ref{fig:matrix-price-section} shows a section.
Corollary~\ref{cor:matrix-sums} uses the common region to pass
from an asymptotic restriction over a single field to one choice
of integer maps valid over every field.  The example following it
shows why the comparison needs interior points. For scalar
multiples of the blocks we combine the integral price theorem
with Sheshadri's theory of tensor characters over rings
\cite{SheshadriCoefficients2026}. A coefficient extraction in
tensor powers gives the converse comparison over algebras
over a field, including rings with zero divisors
(Theorem~\ref{thm:matrix-weighted-sums}).

\subsection{One tripod, many aspect ratios}

Return to site order and unnormalized prices.
Write \(d_{ij}=r_i+r_j\) with \(r_i\ge0\), as the triangle
inequalities allow.  Polynomial multiplication gives the bound
\[
  D\ge D_*(r):=r_1+r_2+r_3-
                  (r_1^{-1}+r_2^{-1}+r_3^{-1})^{-1}.
\]
The reciprocal term is zero on the boundary.  The sharpness of
this inequality on \emph{one} system of three rays, simultaneously
for all positive \(r_i\), is decisive.  On unit arms the ratio for
the square is \(6/(8/3)=9/4\).  For the shape \((1,2,1)\), put
the two ends of the double-weight wire on unit arms and take the
remaining arm of length \(1/3\).  The ratio is
\((20/3)/(32/15)=25/8\).  Cyclically multiplying three copies of
this shape and using only the square exponent would give \(3\).
Vassilevska Williams identifies the extra geometric information
in the square proof and optimizes the ratio for every shape
\cite[pp.~2--4]{WilliamsRectangularExact}.

OpenAI proved the square lower bound \cite{OpenAIMatrix2026}.
The part of the proof needed for other shapes is a dichotomy
over an algebraically closed field. Either one extension prices
all specializations of each family subject to the common-parameter
tests in Corollary~\ref{cor:matrix-sharedprice}, or three fixed
rays have sharp common-label prices at every positive arm ratio.
Sections~\ref{sec:matrix-price-extension}--\ref{sec:matrix-synchronization}
give the valuation and contact argument, including the comparison
needed at a moving residue. Sections~\ref{sec:matrix-hypothesis}--\ref{sec:matrix-final-compression}
show how the first alternative alone would compress trivalent
networks over a finite field too far. The second therefore holds
over its algebraic closure. Specialization of a single finite tensor
identity then supplies lower bounds over every field.
Section~\ref{sec:matrix-boolean-transfer} follows Weis
\cite{WeisListCircuits2026} in applying the independent-list
obstruction to Boolean circuits with unrestricted fan-out.

\subsection{A single choice of coefficients}

For the reverse inequality one can work entirely over the integers.
For \(a\ge b\ge c\ge0\), the answer is \(a+b\)
up to \(c=ab/(a+b)\) (threshold zero if \(a=b=0\)), and
\((ab+ac+bc)^2/(4abc)\) above it.  In
Section~\ref{sec:matrix-rectangular} we obtain the field formula.
In Section~\ref{sec:matrix-integral-rectangular} we derive it again
on the upper side, with a choice of coefficients made before the
ring is specified.  Integer multiples cost additions and negations.
The order of the two operands is preserved even in the recursive
block products.

The field upper bounds use the polynomial constructions of Amanov,
van den Berg and Zuiddam \cite{abvz} and the separation argument
of L\"u \cite{lu}.  Zhou and Wang \cite{ZhouWangRings2026} give
integer identities and the sharp upper exponent for the shapes
\((1,k,1)\).  OpenAI's integral development
\cite{OpenAIMatrixFormal2026} contains weighted rank witnesses for
general shapes.  We give a direct proof with integer tensors by
applying the unaveraged growth argument to the integral identities.
For example the shape \((15,10,6)\) lies exactly at the transition.
The universal upper bound of Zhou and Wang, Section~9, gives
\(25+1/11\) there.  Keeping the three prices separate gives \(25\),
the exponent already forced by the largest flattening.

Section~\ref{sec:matrix-formal-nearest} relates these formulas
to division-free circuits.  The final example separates
the rank obstruction at a fixed format from the question of
which local substitutions cancel the poles of a Laurent tensor
(Section~\ref{sec:matrix-character-rows}).

\section{Models, results and the common spectral input}
\label{sec:matrix-models}

Throughout, \(F\) is a field.  Arithmetic circuits compute identities in
rational function fields: the inputs are algebraically independent
variables, coefficients belong to \(F\), and a division gate must divide
by a nonzero rational function.  Thus agreement merely on the finitely
many points of a finite field is insufficient.  The operation count
includes addition, subtraction, multiplication and division; constants
may be prescribed.  A nonscalar operation is a multiplication whose
two operands are nonconstant rational functions, or a division whose
divisor is nonconstant.  In the nonscalar-operation consequence below,
all affine operations may be free.  The square matrix multiplication
exponent \(\omega_F\) is the infimum of the real \(\tau\) for which
\(n\)-by-\(n\) multiplication has circuits of size \(O(n^\tau)\).
Taking an infimum asserts no algorithm at its endpoint.

Write
\[
 T_{a,b,c}=\sum_{i=1}^{a}\sum_{j=1}^{b}\sum_{k=1}^{c}
                  e_{ij}\otimes e_{jk}\otimes e_{ki},\qquad T_n=T_{n,n,n}.
\]
Its tensor rank is \(R_F(T)\).  Its geometric border rank is the
least rank whose locus has \(T\) in its Zariski closure over
\(\overline F\), and is denoted \(\underline R_{\overline F}(T)\).
The asymptotic rank over the original field is
\(\widetilde R_F(T)=\lim_{j\to\infty}R_F(T^{\otimes j})^{1/j}\).
The limit exists by submultiplicativity.

\begin{theorem}[The square exponent over every field]
\label{thm:matrix-square}
For every field \(F\),
\[
                            \omega_F=\frac94.
\]
\end{theorem}

The lower bound is OpenAI's \cite[Theorem~1.1]{OpenAIMatrix2026}.
For the matching upper bound over every field see Amanov, van
den Berg and Zuiddam \cite[Theorem~1.1]{abvz} and L\"u \cite{lu}.
The concurrent all-field results of Sela Navot and Kunal Marwaha
are described in \cite[p.~41]{abvz}.  We will need the
finite polynomial constructions, including information about equality
that the numerical upper bound alone does not provide.

\begin{corollary}[Finite and asymptotic rank consequences]
\label{cor:matrix-tight}
For every field \(F\) and integer \(n\ge1\),
\[
 \underline R_{\overline F}(T_n)\ge n^{9/4},\qquad
 \widetilde R_F(T_n)=n^{9/4}.
\]
Every exact bilinear algorithm has at least \(\lceil n^{9/4}\rceil\)
simple products.  Every formal arithmetic circuit for matrix
multiplication has at least \(\lceil n^{9/4}/2\rceil\) nonscalar
multiplication or division gates, even when all affine operations are free.
\end{corollary}

For rectangular shapes let \(\omega_F(a,b,c)\) denote the exponent
for dimensions \(\lceil N^a\rceil,\lceil N^b\rceil,\lceil N^c\rceil\).
Write \(\alpha_F=\sup\{k\ge0:\omega_F(1,k,1)=2\}\).
The next estimate follows from cyclic symmetry and the square
result \cite[Corollary~1.3]{OpenAIMatrix2026}.  We will see in
Section~\ref{sec:matrix-rectangular} where this estimate loses
information.

\begin{corollary}[A rectangular lower bound from cyclic symmetry]
\label{cor:matrix-rectangular}
For positive integers \(a,b,c\),
\[
 \widetilde R_F(T_{a,b,c})\ge
            \max\{ab,bc,ca,(abc)^{3/4}\}.
\]
For nonnegative real \(a,b,c\),
\[
 \omega_F(a,b,c)\ge
           \max\{a+b,b+c,c+a,\tfrac34(a+b+c)\}.
\]
In particular the dual exponent satisfies \(1/2\le\alpha_F\le2/3\).
\end{corollary}

The proof of Theorem~\ref{thm:matrix-square} is completed after
Theorem~\ref{thm:matrix-shaving}; the two corollaries are proved in
Section~\ref{sec:matrix-rank-consequences}.  This order keeps the finite
and asymptotic claims distinct from the contradiction used to establish
\(\omega_F\ge9/4\).

\subsection{Bit tensor networks and counted size}

A bit tensor network has one binary index on each wire.  Each station
is a table of its incident bits with entries in the coefficient field;
contraction sums the product of the station entries over the internal
bits.  Exterior bits remain distinct named coordinates.  A trivalent
network has station arity at most three.  Its trivalent size counts
stations and exterior bits; its volume counts stations and all wires.
These two quantities differ by absolute constant factors.  For a table
network of arbitrary arity we instead charge
\[
                 \#\{\text{stations}\}+\sum_v t_v,
\]
where \(t_v\) includes both internal incidences and exterior bits.
A table label identifies its entries in a fixed dictionary.  Producing
a label never licenses free evaluation of that table.

Write \(\operatorname{Tag}(h,w)\) for the zero-one tensor on
\(2^h\) source records, their \(h\)-bit destination tags, and proposed
\(w\)-bit destination records.  It is one precisely when the tags are
a permutation and every destination contains its specified source.
This is Chapter~I's relation \(q_i=p_{a_i}\), with \(q_i\) the
source, \(a_i\) its destination and \(p_j\) the record at \(j\).
Stable sorting includes payload equality and preserves input order at
equal keys.  Every occurrence of these relations below represents their
exact zero-one tensor over the stated field; branch counts are not
identified with Boolean acceptance.

We use \(\ln\) for natural logarithms and \(\log_2\) for bit lengths.
The analytic price arguments use natural logarithms.  At the start of
the routing construction we rescale prices so that a binary wire of
metric length \(d\) has price \(d\).  This change of units does not
change any spectral comparison.

\subsection{Spectral points, prices and transport}
\label{sec:matrix-common-input}

For a finite set of at least two tensor parties, a spectral point is a monotone
semiring homomorphism \(\varphi\) to \(\mathbb R_{\ge0}\), preserving
zero and one.  Restrictions apply one linear map at each party;
products group legs at each party and direct sums have separate blocks
at every party.  A price is \(H=D\ln\varphi\), with \(D>0\) and
\(H(0)=-\infty\).  For a common label
\(\Delta_A(q)=\sum_{j=1}^q\bigotimes_{i\in A}e_j\), power comparison
and truncation give
\[
 H(\Delta_A(q))=\delta(A)\ln q.
\]
The wire distance is \(d(x,y)=\delta(\{x,y\})\); at one site it is zero.
The full-party rate is \(D\).  A wire joining two successive sites
restricts to their composite wire, so \(d\) obeys the triangle inequality.
Transporting each tensor index in both directions gives
\begin{equation}\label{eq:matrix-transport}
 |H(T;\mathbf x)-H(T;\mathbf y)|
               \le\sum_i d(x_i,y_i)\ln q_i.
\end{equation}
For nonzero summands on a fixed placement,
\begin{equation}\label{eq:matrix-sum}
 H\left(\sum_iT_i\right)
 \le D\ln\sum_i e^{H(T_i)/D}
 \le\max_i H(T_i)+D\ln\#\{i\}.
\end{equation}
At scale zero all nonzero tensors have price zero, with the same
collapsed convention for these inequalities.

We use the following results from Chapter~I.  Lemma~\ref{lem:spectral-limits} preserves
prices under metric completion, positive rescaling and pointed
ultralimits.  Lemma~\ref{lem:spectral-comparison} turns strict comparison of two nonzero
tensors at every spectral point into
\(T^{\otimes j}\le C U^{\otimes j}\) for one integer \(C\) and every
\(j\ge1\).  Here the right side is a direct sum of \(C\) copies.
Lemma~\ref{lem:spectral-field-comparison} preserves all simultaneous evaluations on old tensors
under any scalar-field extension.  Proposition~\ref{prop:spectral-joint-convexity} and
Theorem~\ref{thm:geom-catzero} provide a complete \(\operatorname{CAT}(0)\)
extension with all old tensor prices preserved and joint geodesic
convexity of prices.  Lemma~\ref{lem:price-zariski-closure-reconstructed} gives Zariski-closed price
sublevels in every fixed format over an algebraically closed field.
These inputs apply with one fixed coefficient field at each limit;
changes of field use the stated extension lemma.

The order principles are Strassen's spectral theorem and Fritz's
strict comparison \cite[Corollary~2.6 and Theorem~3.10,
pp.~114--115 and~126]{Strassen1988Original}
\cite[Corollary~2.18, pp.~9--10]{Fritz2020v6}.
The geometric extension is OpenAI's construction
\cite{OpenAIEuclidean2026}, developed in Chapter~I.  A finitely supported distribution in a complete
\(\operatorname{CAT}(0)\) space has a unique barycenter and the
variance inequality; projections onto closed convex sets do not
increase distance \cite[Propositions~4.3--4.4, pp.~14--15; Proposition~2.6, pp.~8--9]{Sturm2003Read}.

The network construction will use only a graph hypothesis
in the expansion case. Section~\ref{sec:matrix-ports} gives
the descent under that hypothesis alone.

\section{Formal circuits and reduction to a finite field}
\label{sec:matrix-field}

The field reduction must preserve one finite tensor identity.  Reducing
an entire asymptotic family at unrelated primes would not do this.
First extract a finite bilinear decomposition from one circuit, then
specialize all its coefficients together.

\begin{lemma}[Two simple products per nonscalar gate]
\label{lem:matrix-bilinearize}
A formal arithmetic circuit over \(F\) for square matrix
multiplication, with \(q\) nonscalar multiplication and division gates,
gives \(R_{\overline F}(T_n)\le2q\).
\end{lemma}

\begin{proof}[Specialization of Strassen's bilinearization theorem]
Strassen's division-elimination Corollary~3 in Section~2
\cite[p.~187]{Strassen1973Division}, together with his bilinear
Lemma~6 in Section~4 \cite[pp.~195--196]{Strassen1973Division},
gives \(R_k(T)/2\le L_k(T)\) for every bilinear map over an infinite
field \(k\). Here \(L_k\) allows divisions and makes all affine
operations free. Apply this theorem to \(k=\overline F\).
The given formal circuit remains valid over that extension and has
\(L_k(T_n)\le q\), so \(R_{\overline F}(T_n)\le2q\).
The cited bilinear lemma has no characteristic restriction; the
separate symmetric-form specialization requiring characteristic
unequal to two is not used.
\end{proof}

\begin{lemma}[Specialization of one strict saving]
\label{lem:matrix-specialize}
If \(\omega_F<9/4\) for some field \(F\), then
\(\omega_k<9/4\) for a finite field \(k\).
\end{lemma}

\paragraph{Proof outline.}
Choose one matrix side with rank strictly below its threshold.  A
maximal ideal specializes the finitely many coefficients to a finite
field.  Tensor powers of that one identity give the strict exponent
saving over the same residue field.

\begin{proof}
Lemma~\ref{lem:matrix-bilinearize} supplies a fixed side \(s\ge2\)
and a rank decomposition over \(\overline F\) of rank
\(r<s^{9/4}\).  Let \(A\) be the unital ring generated over
\(\mathbb Z\) by its finitely many coefficients.  All equations of
the decomposition have integer coefficients.  A maximal-ideal quotient
\(k\) of \(A\) is a field finitely generated as a ring over
\(\mathbb Z\).  Such a field is finite
\cite[Theorem~10.34.1 and Lemma~10.34.2, Tags~00FV and~00FY]{Stacks00FV00FY}.
Here are the two cases.
In positive characteristic, the weak Nullstellensatz makes it a finite
extension of its finite prime field.  In characteristic zero it is
finitely generated as a \(\mathbb Q\)-algebra, hence would be a number
field.  After inverting one integer \(M\), all its chosen generators
belong to \(\mathcal O_k[1/M]\).  A rational prime not dividing \(M\)
has no inverse in that ring, whereas the field contains its inverse,
a contradiction.  The specialization is unital and preserves the
matrix multiplication identity, hence its rank is at most \(r\).

The \(j\)-th tensor power is multiplication of side \(s^j\).
At each input or output, apply the fixed decomposition maps one
coordinate at a time.  All intermediate arrays have at most \(r^j\)
coordinates, because flattening gives \(r\ge s^2\).  Thus the cost
is \(O_{r,s}(jr^j)\).  Padding a general side to the next power of
\(s\) proves \(\omega_k\le\log_s r<9/4\).
\end{proof}

\begin{proposition}[The finite-field contradiction]
\label{prop:matrix-finitefield}
Every finite field \(k\) satisfies \(\omega_k\ge9/4\).
\end{proposition}

Its proof, given after the compression construction, uses two precise
statements.  The independent-list theorem provides one fixed
\(\sigma>0\), uniformly for every allowed number of lists.
The compression theorem has a uniform subpolynomial replication factor
and retains every exterior position.  Neither statement permits
identifying the independent copies' exposed bits.  Once the finite-field
proposition is proved, Lemma~\ref{lem:matrix-specialize} gives the lower
bound over arbitrary fields, and the cited upper theorem completes
Theorem~\ref{thm:matrix-square}.

\section{Valued prices, simultaneous extension and pinned sites}
\label{sec:matrix-price-extension}

An ordinary price records the cost of sharing tensor indices.  A valued
price additionally records orders of vanishing.  The extension theorem
below makes these two records compatible, and its product tests are what
will later allow many parameter values to use the same new site.

Let \(K\) have a real additive valuation \(\nu\), with valuation ring
\(\mathcal O\).  A restriction is integral if all its local matrices
have entries in \(\mathcal O\).  The full base has at least two
parties whenever its scale is positive.  A valued price of scale \(D>0\) obeys
\(p(0)=-\infty\), \(p(\mathbf1)=0\), integral monotonicity,
tensor additivity, \(p(cT)=p(T)-\nu(c)\) for \(c\ne0\), and
\[
 p(T\oplus U)=D\ln(e^{p(T)/D}+e^{p(U)/D}).
\]
It is enough to require the corresponding upper bound for ordinary
sums and the value \(D\ln q\) on the full diagonal.  Indeed, in a
large tensor power of a direct sum, retain the blocks of a fixed rational
type.  Their multinomial multiplicity is a common diagonal.  Stirling's
formula and optimization over the type frequencies give the reverse
log-sum-exp inequality.  This uses separately indexed copies, so it
remains valid in positive characteristic.

For a nonzero tensor with local dimensions \(q_i\), let
\(\nu_{\min}(T)\) be its least coefficient valuation.  Projection to
such a coefficient and coordinate expansion give
\begin{equation}\label{eq:matrix-valued-range}
 -\nu_{\min}(T)\le p(T)
       \le-\nu_{\min}(T)+D\sum_i\ln q_i.
\end{equation}
All prices of a given scale consequently lie in a compact product of
closed bounded intervals, and their axioms are closed conditions.

Fix a valued price on base sites \(S\), and finitely many new sites
\(L\).  Its assisted cost is
\[
 \beta_p(T)=\sup_{m\ge1}\frac1m\sup_{\Lambda}
                   p\bigl(\Lambda(T^{\otimes m})\bigr),
\]
where \(\Lambda\) is one integral functional at each new site, acting
jointly on all its copies.  It may couple those copies.  Every extension
majorizes this cost.

\begin{theorem}[Exact product tests for extension]
\label{thm:matrix-extension}
For every tensor \(T\),
\(\beta_p(T)=\min_{\widehat p\supset p}\widehat p(T)\), with the
scale unchanged.  For nonzero tensors \(T_i\) and real bounds \(h_i\),
one extension satisfies all inequalities \(\widehat p(T_i)\le h_i\)
if and only if
\begin{equation}\label{eq:matrix-product-test}
 \beta_p(T_{i_1}\otimes\cdots\otimes T_{i_m})
                           \le\sum_{j=1}^m h_{i_j}
\end{equation}
for every finite list, including repetitions.
\end{theorem}

This is OpenAI's valued extension theorem
\cite[Theorem~5.1, pp.~16--18]{OpenAIMatrix2026}.
In particular one can dominate all prices from above by a prescribed
convex combination of extensions of the same base. Each product
test holds for each extension, hence for the averaged bounds.
Enlarging the base without changing its old prices leaves an old
assisted minimum unchanged, since all additional base legs are trivial.

\begin{lemma}[Prices at geodesically specified sites]
\label{lem:matrix-geodesic}
Ordinary price data on a subset of a complete
\(\operatorname{CAT}(0)\) spectral space determine, up to a
price-preserving isometry fixing that subset, all prices on its closed
geodesic convex hull.  Suppose also that a central placement's price
of every tensor on the original slots is at most a fixed weighted
average of its prices at finitely many end placements.  Adjoin points
on corresponding geodesics at all these placements.  If each new
point's two distances to its endpoints at the center equal the same
weighted averages of those distances at the ends, the submean
inequality holds for every tensor on the enlarged slots.
\end{lemma}
See \cite[Lemma~5.2, pp.~18--19]{OpenAIMatrix2026}.
Both endpoint distances are required because they specify the
new point and force equality when one uses averaged bounds on
the two wires.

\subsection{A strongly convex objective that fixes new sites}

From this subsection onward, assume that \(K\) contains a specified
trivially valued subfield \(F\).  Restriction to \(F\) supplies the
ordinary spectral geometry, including compatible completions and
\(\operatorname{CAT}(0)\) midpoints, used below.  The preceding
algebraic extension theorem required no such subfield.

Choose a base anchor \(o\).  For a nonzero tensor \(U\), an integer
\(M\ge1\), and one new site for each of its new legs, use the objective
\[
 W=U^{\otimes M}\otimes
               \bigotimes_{j\in L}\bigl(\mathbf1\oplus\Delta_{\{o,j\}}(2)\bigr).
\]
Each direct-sum tag in this objective is visible on the full base
and its new-site list, and is padded by unit factors when further
lists are added.  Its direct-sum scale is therefore \(D\), rather
than only the rate of its two-site wire.
The penalty at distance \(r\) is
\(f(r)=D\ln(1+\exp(r\ln2/D))\).  On \([0,D]\) choose \(c_D>0\)
so that \(f(r)-4c_Dr^2\) is convex and nondecreasing.  Such a choice
exists because both \(f'\) and \(f''\) have positive minima there.
The midpoint inequality then gives
\begin{equation}\label{eq:matrix-pin-midpoint}
 f(d(o,m))\le\tfrac12 f(d(o,x))+\tfrac12 f(d(o,y))
                                  -c_Dd(x,y)^2.
\end{equation}

\begin{lemma}[Unique pinned placements and evaluation]
\label{lem:matrix-pinning}
For any finite family of these objectives on disjoint new-site lists,
a same-scale valued extension minimizes them all.  All minimizing
extensions give the same price to every tensor on their joint list,
and these prices agree on overlaps of subfamilies.  The restriction
to a trivially valued subfield \(F\), for an arbitrary family, is
realized in a complete ordinary spectral space over \(F\).
If \(G\) is the sum of the minima for a finite collection and
\(h_T\) is the pinned price of any nonzero test tensor \(T\), then
\[
 0\le h_T-\bigl[\beta_p(W^{\otimes n}\otimes T)-nG\bigr]
          \le\frac{\sum_j(\ln q_j)^2}{8c_D n},
\]
where \(W\) is the product of the objectives and \(q_j\) are the
local dimensions of \(T\) at the new sites.
\end{lemma}

The estimate is the pinned evaluation of
\cite[Lemma~5.3, pp.~19--20]{OpenAIMatrix2026}. We give the
argument to distinguish the midpoint comparison over the valuation
ring from ordinary convexity after restriction to the ground field.
\begin{proof}
Minimize one objective by Theorem~\ref{thm:matrix-extension}, then
adjoin its sites to the base and minimize the next.  The observation
about enlarging the base leaves the later assisted minima unchanged.
Finite intersection compactness gives all finite lists together.
For any one finite extension, restrict to \(F\) and use its complete
ordinary spectral realization.  Suppose two minimizing lists are
present in that finite extension.  The tensor \(U\) can have
coefficients in \(K\), so we need a midpoint estimate for its
\emph{valued} price.  Regard the entire extension as base and
adjoin a third list.  Identifying the third list with the first,
or with the second, gives two extensions of this enlarged base.
In each case group the legs at coincident sites before evaluating.
By Theorem~\ref{thm:matrix-extension} there is one extension
dominated on every valued tensor by the mean of these two evaluations.
Test the wires from each new site to the two old ones.  Both lengths
are at most half the old distance, so the triangle inequality forces
equality.  In the ordinary realization these new sites are the
midpoints.  Their valued price of \(U\) is at most the average.
Together with \eqref{eq:matrix-pin-midpoint}, minimality now forces
each pair of corresponding sites to have distance zero.  To compare two minimizing extensions that were not initially
present together, adjoin to the first a duplicate list with every
upper price bound furnished by the second.  These bounds pass the
product test on the original base, hence on the enlarged base.
Every copied objective still attains its minimum, so corresponding
sites have zero distance.  Transport gives one inequality on every
valued test tensor.  Indeed, moving a leg uses an equality wire
and contractions with entries zero or one, which are integral.
Interchanging the extensions gives equality.
This proves compatibility across all finite minimizing extensions.
The compatible ordinary restrictions now have one spectral realization;
complete it to realize the arbitrary family.

Given any competing extension, adjoin a disjoint minimizing
list to it.  This is possible by invariance of the assisted minima.
Compare the two lists by the same construction and write \(d_j\)
for their distances.  Its objective exceeds \(G\) by at least
\(2c_D\sum_jd_j^2\): apply the midpoint estimate and use the minimum
at the midpoint.  Transport bounds its price of \(T\) below by
\(h_T-\sum_jd_j\ln q_j\).  Consequently every competing price of
\(W^{\otimes n}\otimes T\) is at least
\[
 nG+h_T+\sum_j(2nc_Dd_j^2-d_j\ln q_j)
          \ge nG+h_T-\frac{\sum_j(\ln q_j)^2}{8nc_D}.
\]
Take the minimum and compare with the actual pinned placement for the
opposite inequality.  This also proves that the compatible finite
minimizers determine a single completed collection, since the formula
recovers every fixed tensor price on it.
\end{proof}

\section{Gauss prices and finite-star inequalities}
\label{sec:matrix-gauss}

The parameter \(t\) will measure a collision depth.  Its powers must
record both the ordinary price of a coefficient and that coefficient's
order.  The construction below supplies a valued price without relying
on a characteristic-zero norm or on analytic convergence.  The scalar
Gauss-norm and slope analogy is in Rumely--Baker
\cite[Section~1, pp.~3--6; Examples~5.2--5.3, p.~63]{RumelyBaker2004v1};
for the tensor-valued extension we follow OpenAI
\cite[Sections~5--6]{OpenAIMatrix2026}.

\begin{theorem}[Gauss extension of an ordinary price]
\label{thm:matrix-gauss}
Let \(H\) be an ordinary price over a field \(E\), of scale \(D>0\).
On \(K=\operatorname{Frac}(E[t^{\mathbb Q}])\), with its least-exponent
valuation, there is a valued price extending \(H\).  For a nonzero
polynomial tensor it is
\begin{equation}\label{eq:matrix-gauss-formula}
 p(T)=\lim_{n\to\infty}\frac1n\max_j
                    \{H([t^j]T^{\otimes n})-j\}.
\end{equation}
The formula extends to fractions by the scalar valuation rule.
\end{theorem}

For the coefficient formula see
\cite[Theorem~6.1, pp.~20--22]{OpenAIMatrix2026}. In particular
the formula is applied to all powers, since different products of
coefficients can contribute to one exponent.

\subsection{Generic coefficients}

Let \(F\) be algebraically closed, let \(\mathcal U\) be an
uncountable set of algebraically independent variables, and let
\(E=F(\mathcal U)\).  Extend an ordinary price by taking the supremum
over regular \(F\)-specializations of each fixed rational tensor.
Closed price sublevels imply that a strict lower bound holds on a
nonempty open set.  Finitely many such open sets meet.  This proves
all spectral identities, including product additivity, simultaneously
and makes the extension invariant under permutations of the variables.
Apply Theorem~\ref{thm:matrix-gauss} to obtain a valued price on
\(\operatorname{Frac}(E[t^{\mathbb Q}])\).

The following finite-star inequality is the algebraic substitute for
a subharmonic comparison on a disk.  A variable called fresh is
independent of the finitely many coefficients used in the test.

\begin{lemma}[Specialization and weighted stars]
\label{lem:matrix-star}
Let \(T(c)\) be a nonzero polynomial tensor over \(K\) of degree at most \(d\), and let
\(P\) denote either its valued price or its assisted cost.  Its generic
unit-disk value \(P_*\) satisfies
\[
              P(c)\le P_*=P(u)=\sup_{a\in F}P(a)
                         \qquad(c\in\mathcal O).
\]
For centers \(a_1,\ldots,a_s\in\mathcal O\) with distinct residues,
positive rational inner depths \(r_1,\ldots,r_s\), and positive rational
outer depth \(r_\infty\), put
\(P_j=P(a_j+t^{r_j}u)\) and \(P_\infty=P(t^{-r_\infty}u)\).
Then
\begin{equation}\label{eq:matrix-star}
 \sum_{j=1}^s\frac{P_*-P_j}{r_j}
           \le\frac{P_\infty-P_*}{r_\infty}\le d.
\end{equation}
The generic unit-disk value \(P_*\) is unchanged by an integral
affine change of variable whose linear coefficient is a unit, with
the residue variable fresh for that affine data.  A particular inner
disk is compared with its corresponding image under that change;
its value at a fixed untransformed center need not be invariant.
The same conclusions hold after
adding fixed tensor factors and integral closures.
\end{lemma}

This is the disk comparison of
\cite[Section~6, pp.~22--25]{OpenAIMatrix2026}. Here is the
interpolation step for the first inequality of
\eqref{eq:matrix-star}, including the case of zero drops.
\begin{proof}[Proof of the first comparison]
For a valued price, interpolation at \(nd+1\) constant residues
uses an integral inverse Vandermonde matrix. With \(Q=T^{\otimes n}\)
it gives
\[
 p([v^\ell]Q(a_j+v))\le nP_j+r_j\ell+D\ln(nd+1),\qquad
 p([c^\ell]Q(c))\le nP_\infty-r_\infty\ell+D\ln(nd+1).
\]
Suppose the first inequality of \eqref{eq:matrix-star} fails. The outer disk contains the
unit disk, so \(P_\infty\ge P_*\).  Discard every inner disk of
zero drop.  At least one positive drop remains.  Choose positive
numbers strictly
below the inner drops divided by \(r_j\), and a number strictly above
the outer increase divided by \(r_\infty\), with the former sum
larger than the latter.  After taking a sufficiently large power,
coefficients above the corresponding outer-degree cutoff and jets
below the corresponding inner cutoffs all have price at most
\(n(P_*-\epsilon)\), for one \(\epsilon>0\).  The number of these
data is \(O(n)\).  Subtract the high-degree part.  The remaining
polynomial has degree less than the outer cutoff, while the total
number of prescribed inner jets exceeds that cutoff.  Since the
center differences are units, the ideals
\((c-a_j)^{m_j}\) are pairwise comaximal over \(\mathcal O\).
Their Chinese remainder reconstruction is integral.  It reconstructs
the generic evaluation from the jets and high coefficients.  The
ordinary-sum inequality gives price at most
\(n(P_*-\epsilon)+O(\ln n)\), contradicting power additivity.
Rational approximation of the strict choices handles nonintegral
cutoff values by floors and ceilings.

For assisted cost, fix a power and write a closure with its functional
entries as independent variables.  The resulting tensor is polynomial
in finitely many such variables.  Interpolate its high tensor powers
on a rectangular grid of ordinary \(F\)-points.  For this fixed power,
a polynomial number of nodes suffices and evaluation at integral
functional entries has integral weights.  Thus its supremum over integral closure
entries equals its supremum over constant entries in \(F\).
Apply the inequality to each constant closure that is nonzero
as a polynomial family and divide by its power. Zero families
contribute only \(-\infty\) to the supremum.  Written as a positive weighted submean inequality,
\eqref{eq:matrix-star} survives taking the supremum.  The outer degree
bound is \(md\) for a closure of \(m\) copies, hence becomes \(d\)
after division.  This proves all asserted assisted-cost versions.
\end{proof}

\section{The tripod bound and contact at infinity}
\label{sec:matrix-profiles}

For three sites at distances \(a_i+a_j\), define
\[
 D_*(a)=a_1+a_2+a_3-\left(a_1^{-1}+a_2^{-1}+a_3^{-1}\right)^{-1}.
\]
The reciprocal term is interpreted as zero if an arm is zero.  A
common label with \(q\) values costs \(D(a)\ln q\).  The following
principle is the geometric input needed by the moving-family argument.
Its inequality concerns any three sites with the indicated distances;
its equality assertion concerns one fixed system on three rays.
We follow OpenAI \cite[Proposition~8.1 and Sections~9--11]{OpenAIMatrix2026},
using the following precise form of contact.

\begin{proposition}[Tripod bound and propagation of contact]
\label{prop:matrix-tripod}
Over an algebraically closed field, \(D(a)\ge D_*(a)\) for every
three-site placement with pairwise distances \(a_i+a_j\).
Suppose, in addition, that three infinite rays form a metric tripod
and that all prices on them are homogeneous under simultaneous radial
dilation.  If \(D(a)-D_*(a)=0\) at one positive arm triple, it is
zero at every positive arm triple.  The same conclusion holds if the
defect tends to zero when one arm tends to infinity and the other two
remain fixed and positive.
\end{proposition}

The polynomial profiles and degree energies in
\cite[Sections~9--11, pp.~34--43]{OpenAIMatrix2026} prove
the proposition, including contact in the limit. The limit
clause matters here. Without fixed rays a sequence of nearly
sharp inequalities for different aspect ratios would give no
single price for a direct sum.

\section{From parameter motion to a valuation tree}
\label{sec:matrix-motion}

We now turn the weighted-star comparisons into a geometric obstruction.
The decisive object is a tangent tree at the first depth where a
translation ceases to fix a point.  A four-tip calculation on that tree
will force contact with the tripod price bound of
Proposition~\ref{prop:matrix-tripod}.

Let \(F\) be algebraically closed, let \(\mathcal U\) be an uncountable set of independent indeterminates,
and put
\[
 K_0=\operatorname{Frac}(F(\mathcal U)[t^{\mathbb Q}]),\qquad
                  J=\{z\in K_0:\nu(z)>0\}.
\]
Consider sites \(x_z\), indexed by \(J\), in a spectral space over
\(F\).  Impose three conditions.  Common translations by elements of
\(J\) and permutations of \(\mathcal U\) preserve every tensor price.
For any finite affine list \(x_{a_i+b_i c}\), where \(a_i,b_i\in J\),
the price \(P(c)\) of every nonzero \(F\)-tensor satisfies
\(P(c)\le P(u)\) for \(\nu(c)\ge0\) and \(u\) fresh for the affine
list. With \(u\) fresh also for the star data, require
\begin{equation}\label{eq:matrix-motion-star}
 \sum_j\frac{P(c_j+t^{r_j}u)-P(u)}{r_j}
       +\frac{P(t^{-r_\infty}u)-P(u)}{r_\infty}\ge0
\end{equation}
whenever the outer indices still belong to \(J\). The centers
\(c_j\) have nonnegative valuation and distinct residues and all displayed depths are positive rational
numbers.  Finally, the family is nonconstant and
\(d(x_0,x_z)\to0\) as \(\nu(z)\to\infty\).

\begin{theorem}[A nonconstant analytic family forces the rank bound]
\label{thm:matrix-motion}
If these conditions hold, then \(R_F(T_n)\ge n^{9/4}\) for every
positive integer \(n\).
\end{theorem}

This theorem and the construction of the limiting tree are
due to OpenAI \cite[Theorem~7.1, pp.~25--30]{OpenAIMatrix2026}.
We need the stronger geometric consequence of its proof, namely
contact for every arm ratio on one fixed tripod. We specify the
normalization and the range of the collision calculation.

\subsection{Depth and continuity in the limiting tree}
Rescaling at the first nonzero displacement slope as in
\cite[Section~7, pp.~26--28]{OpenAIMatrix2026} gives leaves
\(L_z\) indexed by \(z\in K_0\) with
\[
 d(L_z,L_{z'})=2(1-\nu(z-z'))_+.
\]
The price comparisons for affine families survive the rescaling.
The same construction identifies the geodesics to leaves with
arbitrarily small valuation. They give a tree with the leaves at
depth one. For each \(z\), use the segment starting at \(L_z\)
and ending at a sufficiently distant auxiliary leaf.
Denote by \(P(z,\ell)\), for \(\ell\le1\), the point at distance
\(1-\ell\) from \(L_z\) on such a path.  The tree formula in \cite[Section~7, pp.~27--28]{OpenAIMatrix2026}
shows that it is independent of the chosen distant leaf and that
\begin{equation}\label{eq:matrix-tree-distance}
 d(P(z,\ell),P(z',\ell'))
   =\ell+\ell'-2\min\{\ell,\ell',\nu(z-z')\}.
\end{equation}
For a finite set of points choose one auxiliary leaf \(L_w\)
with \(\nu(w)\) smaller than all the depths and valuations involved.
Every point is now specified on a segment \([L_z,L_w]\) by its
distance \(1-\ell\) from \(L_z\).  In a finite star comparison
choose \(w\) once for all the tested configurations, with valuation
so low that even the generic and outer indices have larger valuation.
Then the total segment lengths are constant.  If the distances
\(1-\ell\) satisfy the weighted mean identity, both endpoint
distances do.  Lemma~\ref{lem:matrix-geodesic} thus gives the star
comparison for tensor prices at these points.  On fixed rays joint
convexity applies directly as the radii grow from the center.

We will also use convexity when a residue itself moves.  For example
substitute
\(z=b+t^su\), with fresh \(u\) and \(s\) rational, and allow
the tip depths to depend affinely on \(s\).  Let \(P(s)\) denote
the price of a fixed nonzero tensor on this configuration.  At
\(s_1<s<s_2\), use \(z=b+t^sc\), one inner arm centered at zero
of length \(s_2-s\), and the outer arm of length \(s-s_1\).
The comparison just proved gives
\[
  \frac{P(s)-P(s_1)}{s-s_1}
        \le \frac{P(s_2)-P(s)}{s_2-s}.
\]
It holds also with \(s\) replaced by its negative as parameter.
The distances are bounded on compact parameter intervals, hence
so are prices by transport to one site.  The rational convex
function therefore extends continuously to the interior.  At
\(s=0\) use both positive and negative \(s\).  This argument uses
convexity of the \emph{price} and does not require the moving
residue to describe a geodesic.

\subsection{Four tips at small radius}

Choose \(z_1=0,z_2=1,z_3\) distinct in \(F\), and a fresh fourth residue
\(u\).  Begin with rational \(0<\ell<1/2\), so that even after
the following motions every tip has depth at most one.  Put the four
tips at depth \(\ell\), and write
\(D_\ell\) for their common-label rate.  Their distances are
\(2\ell\).  Convexity and transport through the central point give
\(D_0=0\), \(D_\ell\le4\ell\), and a limit
\[
                   \underline D=\lim_{\ell\downarrow0}
                                           D_\ell/(2\ell).
\]
At collision of the fourth residue with residue \(i\in\{1,2,3\}\),
write \(z_i\) for the corresponding fixed residue, substitute
\(z_i+t^ru\) for the fourth residue, and move the colliding two
depths up by \(r/2\) and the other two down by
\(r/2\), for \(0\le r\le2\ell\).  The within-pair distances become
\(2\ell-r\), the cross distances stay \(2\ell\), and the endpoint
is just a wire with rate \(2\ell\).

The three collision arms have total depth slope \(-1/2\) at each
of the first three tips and \(3/2\) at the fourth.  Add an unused
finite arm of length \(\ell\), increasing all depths at slope
\(1/2\); specialization bounds its terminal rate by \(D_{3\ell/2}\).
Add an outer arm of length \(\ell\), decreasing only the fourth depth
at slope two.  Its endpoint is \(P(0,-\ell)\); denote the resulting
rate by \(D_\ell^-\).  All depth slopes now sum to zero, so the
geodesic star comparison is applicable and gives
\begin{equation}\label{eq:matrix-four-tip}
 0\le3\frac{2\ell-D_\ell}{2\ell}
       +\frac{D_\ell^--D_\ell}{\ell}
       +\frac{D_{3\ell/2}-D_\ell}{\ell}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[ink,thin,dashed] (-1.6,0)--(-3.1,0);
\draw[ink,line width=.9pt] (0,2.4)--(0,-2.4)
 (-1.6,.8)--(-1.6,0)--(2.4,0);
\draw[teal,line width=1.9pt] (-.8,0)--(.8,0) (0,-.8)--(0,.8);
\foreach \x/\y in {-.8/0,.8/0,0/.8,0/-.8}
 \fill[teal] (\x,\y) circle(2.1pt);
\foreach \x/\y in {0/2.4,2.4/0,0/-2.4,-1.6/.8}
 \fill[ink] (\x,\y) circle(2.1pt);
\draw[ink,fill=white] (0,0) circle(2pt) node[below right]{\(o\)};
\node[above] at (0,2.4) {\(1\)};
\node[right] at (2.4,0) {\(2\)};
\node[below] at (0,-2.4) {\(3\)};
\node[above] at (-1.6,.8) {\(4\)};
\node[above left] at (-1.6,.21) {\(\lambda-R\)};
\node[below=4pt,teal] at (-.93,0) {\(P(0,-\ell)\)};
\draw[rust] (-1.6,-.91)--(-1.6,-1.07) (-1.6,-.99)--(0,-.99)
 node[midway,below]{\(R\)};
\node[anchor=west,text width=6.9cm] at (3.4,0){
 \(\lambda=3/8,\quad R=1/4,\quad\ell=1/8\)\\[4pt]
 The distance from \(o=P(0,0)\) to tip \(4\) is
 \(R+(\lambda-R)=\lambda\). The first \(R\) units are
 independent of the fresh residue \(u\).\\[5pt]
 At radius \(\ell\le R\) all four tips therefore lie
 on fixed rays. The fourth lies on the outward ray,
 shown dashed beyond the turn.};
\end{tikzpicture}
\caption{The outer arm in \eqref{eq:matrix-four-tip}.
Lengths are measured along the tree. The thick segments form the
smaller configuration giving \(D_\ell^-\). One must shrink the
radius before sending the turn towards the centre
\cite[pp.~29--30]{OpenAIMatrix2026}.}
\label{fig:matrix-outer-contraction}
\end{figure}

We need \(\limsup D_\ell^-/(2\ell)\le\underline D\).
Figure~\ref{fig:matrix-outer-contraction} shows why the radii
are contracted in the following order.
Start the same outer ray with all radii \(\lambda\) and stop at depth
\(0<R<\lambda<1/2\).  The fourth tip is now
\(P(t^{-R}u,\lambda-2R)\), at distance \(\lambda\) from the
center \(P(0,0)\).  Its segment from the center shares its first
\(R\) units with the outward ray by \eqref{eq:matrix-tree-distance}.
Call the rate \(D(\lambda,R)\).  Contracting all radii to
\(\ell\le R\) gives the configuration of \(D_\ell^-\).
Joint convexity yields
\(D_\ell^-/(2\ell)\le D(\lambda,R)/(2\lambda)\).
First let \(\ell\downarrow0\), then \(R\downarrow0\), then
\(\lambda\downarrow0\).  The two-arm comparison above gives continuity at \(R=0\) and
\(D(\lambda,0)=D_\lambda\), proving the claim.
Dividing the other terms in \eqref{eq:matrix-four-tip} by their displayed
lengths and taking limits gives
\(0\le3(1-\underline D)+\underline D\).  Hence
\begin{equation}\label{eq:matrix-four-tip-bound}
                           \underline D\le\frac32.
\end{equation}
The decoder in Section~\ref{sec:matrix-secondary} converts this
four-party estimate into contact at infinity on one fixed tangent
tripod.  The contact principle of Proposition~\ref{prop:matrix-tripod} propagates it to all positive
arm triples, which completes the stated rank conclusion.

\section{A short-row decoder and contact on the moving tripod}
\label{sec:matrix-secondary}

We complete the moving-family rank argument using half-width matrix
multiplication.  If \(N\) is a fourth power, its two inputs have
shapes \(N^{1/2}\)-by-\(N^{1/4}\) and
\(N^{1/4}\)-by-\(N^{1/2}\).  There are \(N\) output bilinear
forms, denoted \(B_e\).  For every \(\eta>0\) there are unbounded
such \(N\) with exact rank at most \(N^{1+\eta}\).  This is a
consequence of the known all-field half-width upper bound
\cite[Corollary~4.17, p.~31]{abvz}.  It also follows directly from
the unconditional tripod bound. Place the output at arm length \(c\)
and the two inputs at \(a,b\). The price divided by \(\ln N\) is
\[
 c+\tfrac34(a+b)\le c+a+b-\frac{ab}{a+b}\le D_*(c,a,b).
\]
At every spectral point this is bounded by the common-label rate.
Strict spectral comparison with a diagonal of size
\(\lceil N_0^{1+\eta/2}\rceil\), followed by large tensor powers,
absorbs the fixed comparison multiplicity and gives exact rank
at most \(N^{1+\eta}\).  The convention at \(a=b=0\) is the continuous one.

The sparse-row cutoff has a related precedent in Kivva
\cite[Lemma~18 and Theorems~19--20, pp.~68:9--68:10]{Kivva2021}.
Kivva gives the sparse-factor method.  The decoder with one work
register and the correction-space estimate below are due to OpenAI
\cite[Section~8.2]{OpenAIMatrix2026}.

\begin{lemma}[Short rows and a small correction space]
\label{lem:matrix-secondary}
For every \(\epsilon>0\), some \(\delta>0\) and unbounded fourth
powers \(N\) admit decompositions of all output forms
\[
 B_e=S_e+R_e,\qquad R_F(S_e)\le N^\epsilon,\qquad
                     \dim\langle R_e:1\le e\le N\rangle\le N^{1-\delta}.
\]
\end{lemma}

The proof is \cite[Lemma~8.2, pp.~31--32]{OpenAIMatrix2026}.
It implements the decoder on tensor powers through one work register.
Off this register a retained path changes few bits, while the
discarded Hamming tails have small total rank. What matters in
applying the lemma is that the correction space is common to all
output rows.

\subsection{Using two copies of the output}

In the four-tip configuration of Section~\ref{sec:matrix-motion},
let \(A,B\) be one short pair and \(C,D'\) the other.  Their
within-pair distances are \(h\), their cross distances \(L=2\ell\),
and \(0<h<L\).  Write \(D_\ell(h)\) for their common-label rate.
At \(h=0\) it is \(L\), and at \(h=L\) it is \(D_\ell\).
Use the collision of the fourth residue with the third.  Assign
\(A,B\) to the first two fixed residues and \(C\) to the third.
Then \(r=L-h\) in the two-arm comparison of
Section~\ref{sec:matrix-motion}.  Its chord inequality gives
\[
                    D_\ell(h)\le L+(h/L)(D_\ell-L).
\]
Duplicate the output index of the half-width product at \(A,B\):
\[
 U_N=\sum_e e_e\otimes e_e\otimes B_e
     =\sum_{i,i',j}e_{ii'}\otimes e_{ii'}\otimes e_{ij}\otimes e_{ji'}.
\]
The indices \(i,i'\) are labels on \(ABC\) and \(ABD'\),
respectively, and \(j\) is a wire on \(CD'\).  Thus
\[
 \frac{H(U_N)}{\ln N}=\frac{D_{ABC}+D_{ABD'}}2+\frac h4.
\]
Both triples have arms \((h/2,h/2,L-h/2)\).  Their harmonic
correction is at most \(h/4\), so each rate is at least \(L+h/4\).

The \(S_e\) part of \(U_N\) is supplied by sharing \(e\) at all
four sites and then a wire of size \(N^\epsilon\) on \(CD'\).
Its normalized cost is at most \(D_\ell(h)+\epsilon h\).
The \(R_e\) part has rank at most \(N^{1-\delta}\) across
\(AB\mid CD'\).  Send that rank on \(AC\), then use wires of
dimension at most \(N\) within the two pairs to deliver the remaining
indices.  Its cost is at most \((1-\delta)L+2h\).
Choose \(h/L<\delta/2\).  This last bound is less than \(L\),
whereas \(D_\ell(h)\ge L\) by restriction to a cross wire.
The ordinary-sum loss is constant for the fixed placement, so division
by \(\ln N\) and passage along the decoder formats gives
\[
 \frac{D_{ABC}+D_{ABD'}}2+\frac h4
 \le D_\ell(h)+\epsilon h
 \le L+\left(\frac12+\epsilon+o_{\ell\downarrow0}(1)\right)h.
\]
Subtract the unconditional bound for \(D_{ABD'}\).  We obtain
\begin{equation}\label{eq:matrix-secondary-contact}
                 D_{ABC}\le L+h/4+(2\epsilon+o_{\ell\downarrow0}(1))h.
\end{equation}

The three fixed residue rays do not depend on \(\epsilon\).
Take their tangent at the depth-zero point: place sites at depths
\(ta_i\), divide prices by \(t\), and let \(t\downarrow0\).
For every nonzero tensor these quotients have a limit because its
price is convex in \(t\) and zero at \(t=0\).  A spectral ultralimit
realizes them simultaneously; the limiting prices are radially
homogeneous.  Put \(t=h/2\) and keep \(b=2L/h-1\) fixed in
\eqref{eq:matrix-secondary-contact}.  It gives
\[
 D(1,1,b)\le b+\frac32+4\epsilon,\qquad
 D_*(1,1,b)=b+\frac32+\frac1{4b+2}.
\]
For each \(\epsilon\), this holds for all sufficiently large rational
\(b\), hence for real \(b\) by continuity.  The defect tends to zero
at infinity on this same tripod.  Proposition~\ref{prop:matrix-tripod}
therefore gives equality for every positive arm triple, in particular
\(D(1,1,1)=8/3\).  The square product has price \(6\ln n\) on
unit arms, while rank \(r\) supplies it from a shared label costing
\((8/3)\ln r\).  Thus \(r\ge n^{9/4}\), completing
Theorem~\ref{thm:matrix-motion}.  We will retain the stronger
all-arm equality to determine the exact rectangular exponent.

\section{Synchronizing tensor parameters}
\label{sec:matrix-synchronization}

Fix an algebraically closed field \(F\), an ordinary price \(H\) of
positive scale on a finite base, and finitely many additional parties,
called openings.  For a polynomial tensor family put
\[
 \beta_H^{\rm gen}(T(\mathbf s))
                      =\sup_{\mathbf c\in F^d}\beta_H(T(\mathbf c)).
\]
This is the assisted cost at independent indeterminates in the generic
extension of \(H\).  A rational closure and the tensor can be
specialized on one common open set.  Conversely, a fixed closure
witnessing a strict lower bound at one point witnesses it on a nonempty
open set, by closedness of price sublevels.  The supremum is therefore
unchanged on any dense open parameter domain.

\begin{theorem}[Synchronization]
\label{thm:matrix-sync}
If \(\omega_F<9/4\), polynomial families \(U_1,\ldots,U_a\)
with the same base and openings satisfy
\[
 \beta_H^{\rm gen}\!\left(\bigotimes_{i=1}^aU_i(\mathbf s_i)\right)
 =\beta_H^{\rm gen}\!\left(\bigotimes_{i=1}^aU_i(\mathbf s)\right).
\]
The parameters on the left are independent; on the right they coincide.
In both products all factors' legs at one opening are grouped, so the
closing functionals may couple those factors.
\end{theorem}

This is \cite[Theorem~12.1, pp.~44--46]{OpenAIMatrix2026}.
The only use of the strict square saving in its proof is to
exclude the nonconstant family of Theorem~\ref{thm:matrix-motion}.
For a single family \(U\) in one variable the construction pins
the sites of \(U(s+z)\) for all \(\nu(z)>0\) with one fresh \(s\).
Lemma~\ref{lem:matrix-pinning} transfers the comparisons for the
objectives to the pinned sites, by letting \(n\) tend to infinity
for each fixed price test. Lemma~\ref{lem:matrix-star} gives
the required comparisons on the disk. Stationarity identifies
the sites for different \(z\), so their independent tensor product
can be priced with the same openings. Letting the disk depth tend
to zero, then regrouping the factors cyclically and interpolating
through finite parameter lists, gives the displayed identity.
Consequently failure of the identity forces motion, even without
assuming anything about the numerical value of the square exponent.

We use the following consequence in the precise form of
\cite[Corollary~12.2, p.~46]{OpenAIMatrix2026}.

\begin{corollary}[One extension prices every parameter]
\label{cor:matrix-sharedprice}
Under the preceding hypotheses, let \(\{U_i(\mathbf s)\}_{i\in I}\)
be polynomial families with common base and openings, each in a fixed
finite format, and let \(h_i\in\mathbb R\).  Suppose that for every
finite index list, with repetitions allowed, all closures of
\(\bigotimes_jU_{i_j}(\mathbf s)\) at a common generic parameter
have price at most \(\sum_jh_{i_j}\).  Then one same-scale extension
\(\widehat H\) satisfies
\(\widehat H(U_i(\mathbf c))\le h_i\) for all \(i,\mathbf c\).
The assertion remains valid for rational families on a common nonempty
open domain of regularity.  For one family on that domain \(\Omega\),
\[
 \min_{\widehat H\supset H}\sup_{\mathbf c\in\Omega}
                  \widehat H(U(\mathbf c))
                 =\sup_{\mathbf c\in\Omega}\beta_H(U(\mathbf c)).
\]
\end{corollary}

\begin{proof}
Repeating the finite list proves the corresponding bound for every
closed power, hence for assisted cost.  Synchronization supplies the
same bounds at independently chosen parameters.  The product tests
of Theorem~\ref{thm:matrix-extension} give the one extension.
For rational families, first clear scalar denominators for any finite
list on their common dense open set.  Ordinary prices ignore nonzero
scalar factors.  A strict failure at a regular tuple would be witnessed
by a fixed power and closure, and persist on an open neighborhood by
closedness of sublevels.  That neighborhood meets the dense open set,
a contradiction.  For the minimax formula use the pointwise supremum
as the bound.  Shared-parameter products obey it by homogeneity on
powers; every extension also bounds assisted cost below.  The fixed
format makes the supremum finite for a nonzero family.  For the zero
family both sides are \(-\infty\).
\end{proof}

Say that an algebraically closed field has \emph{simultaneous
pricing} if the implication from the product tests to the common
extension holds for every finite base, price, opening list and
family as in Corollary~\ref{cor:matrix-sharedprice}, without any
hypothesis on the exponent.  A strict square saving is sufficient.
There is another way to use the proof.  If simultaneous pricing
fails, one of the pinned analytic families above is nonconstant.
The construction in Sections~\ref{sec:matrix-motion}--\ref{sec:matrix-secondary}
then supplies a fixed homogeneous metric tripod with
\(D(a)=D_*(a)\) for every positive arm triple.  Indeed, the only use
of a square saving in the proof was to rule out that nonconstant family.
This stronger geometric conclusion is needed for the rectangular
comparison; square equality alone would not replace it.

\section{Where the compression uses simultaneous pricing}
\label{sec:matrix-hypothesis}

The geometric alternative is useful only if we can rule out
simultaneous pricing itself. The numerical square bound would
not do this. We specify the dependence of OpenAI's construction
on the hypothesis, since the statements of its sorting and
compression theorems assume \(\omega_k<9/4\).

\paragraph{One common site in the collision estimate.}
In \cite[Lemma~14.2, pp.~52--53]{OpenAIMatrix2026} the tensors on
a marked sphere have a new leg at a variable position. A product
of several such tensors, including repetitions, may be closed
using any one functional on the joint leg. The Laurent order at
each of the fixed marks controls the sum of the intermediate
energies there, by the fusion identity
\cite[Proposition~13.1, pp.~48--49]{OpenAIMatrix2026}.
These bounds concern closures at a \emph{shared} variable position.
Corollary~\ref{cor:matrix-sharedprice} is invoked there exactly to
price all the rational specializations and energy levels at one
site. It is the only use of a strict square saving in this step.
Thus the simultaneous pricing property gives the conclusion of
that lemma with all its quantifiers.

There are two subsequent uses. The first is the incidence bound
\cite[Theorem~15.1, pp.~56--58]{OpenAIMatrix2026}. For a finite set of at
least two distinct points of \(F^2\) over the algebraically closed
field \(F\), with masses \(a_i>0\), place the points at
sites \(x_i\) with weighted barycenter \(o\), set \(r_i=d(o,x_i)\)
and put
\[
 K_L=\sup_{y\ne o}
       \left(\sum_{i\in L}a_i r_i\cos\angle_o(x_i,y)\right)_+ .
\]
Here \(L\) ranges over lines through at least two of the points,
\(t_i\) counts such lines through \(i\), and terms with \(r_i=0\)
vanish. In the one-point space put \(K_L=0\).
The simultaneous collisions give
\(\sum_L K_L^2\le\sum_i(t_i-1)a_i^2 r_i^2\).
This bounds the changes in the positions of address bits under
permutations. The projection from projective to affine data and
the estimates for alternating permutations use only this inequality,
field extension and the spectral comparison of Chapter~I
\cite[Lemmas~17.1--17.3 and Proposition~18.1, pp.~61--70]{OpenAIMatrix2026}.
The second use is concentration of local tables with a bound on the
sum of squared arities. Here the prescribed widths and simultaneous
dimension bounds of \cite[Theorem~14.1 and Corollaries~14.3--14.4,
pp.~51--55]{OpenAIMatrix2026} follow from the same collision estimate.
The energy truncation, tests by principal parts and summation over
species in \cite[Sections~19--22, pp.~73--86]{OpenAIMatrix2026}
require these width bounds and the finite tensor identities.
Neither application requires a bound on the square exponent in
addition to simultaneous pricing.

\subsection{The two network estimates}

Fix a finite field \(k\) with simultaneous pricing over \(\bar k\).
This hypothesis is in force through the two estimates below,
including table lookup. In the permutation estimates use base-two
prices, so a binary wire has price equal to its length.

\begin{theorem}[Exact conditional stable sorting]
\label{thm:matrix-sort}
For \(n=2^h\), the following exact trivalent networks exist over \(k\).
There is a \(p\in(1,2)\) such that \(\operatorname{Tag}(h,h)\)
has size \(O(nh^p)\), as does stable sorting of records of at most
\(ch\) bits for every fixed \(c\).  For every \(\zeta>0\), some
\(a>1\) gives size \(O_\zeta(nwh^\zeta)\) for both
\(\operatorname{Tag}(h,w)\) and stable sorting whenever \(w\ge h^a\).
All record equalities include their complete payloads.
\end{theorem}

\begin{lemma}[Batched table evaluation]
\label{lem:matrix-batch-table}
Let a binary-wire network with \(K\)-valued tables represent \(T\),
where \(K/k\) is any extension.  If its station arities satisfy
\(t_v\le u\) and \(s=\sum_v(1+t_v)\), then
\(T^{\otimes2^u}\) has an exact trivalent \(K\)-network of size
\[
                           O(2^u s(1+u)^{p-1}).
\]
The constant is independent of \(K\) and the table entries.
\end{lemma}
These are \cite[Theorem~16.1 and Lemma~16.2, pp.~59--60]{OpenAIMatrix2026}.
For the second assertion one sorts a repeated table together with
its queries, checking multiplicities in binary. Stable order
determines the answer wires. The gain comes from charging \(s\)
by incidences, so the loss is \(O((1+u)^{p-1})\).

\section{Iterating the arity saving}
\label{sec:matrix-macro}

A table network is charged by its stations and their incident bits.
Lookup of an arity-\(s\) table has amortized cost \(O(s^p)\),
where \(1<p<2\) is fixed by Lemma~\ref{lem:matrix-batch-table}.
Consequently a network of total arity \(L\) and largest arity \(U\)
costs \(O(LU^{p-1})\) per copy.  We reduce \(L\) faster than we
increase \(U\), while preserving a square-sum bound needed to repeat
local concentration.

\begin{lemma}[Compression of a tensor power]
\label{lem:matrix-macro}
Let \(k\) be a finite field whose algebraic closure admits simultaneous
pricing (in particular, this follows from \(\omega_k<9/4\)), and put
\(h=\lceil\log_2 n\rceil\). Fix
\(0<\delta\le1/10\) and \(0<\beta\le b\le1/2\).
For every sufficiently small fixed \(a>0\), depending only on
\(k,\delta,\beta\), the following holds for sufficiently large
\(n\).  Choose an extension \(K/k\) of degree \(O(\log h)\)
as in \cite[Lemma~19.1, pp.~73--74]{OpenAIMatrix2026} at all the local
concentration scales. An input table network over \(K\) of
size at most \(m\), where \(n\le m\le n^{1.1}\),
maximum arity at most \(h^b\), table-label length
\((\log h)^{O(1)}\), and at most \(e\le mh^{-2a}\) exterior
bits has a power \(1\le d=n^{o(1)}\) represented by a network over
\(K\) satisfying
\[
 \operatorname{size}\le mdh^{-(1-\delta)a},\qquad
 \operatorname{maxarity}\le h^{b+(1+\delta)a}.
\]
All \(de\) exterior bits remain separately accessible.  Installed
table labels again have \((\log h)^{O(1)}\) bits.  The eventual
cutoff may depend on the fixed input-label exponent.
\end{lemma}

Apply \cite[Lemma~23.1, p.~86, and Sections~24--26, pp.~89--106]{OpenAIMatrix2026}.
The replication factor there has \(\log_2d=O((\log h)^2)\).
The small parameter \(a\) can be chosen uniformly for the indicated
interval of \(b\). The lower bound \(\beta\) absorbs all factors
of the form \(h^{Ca+o(1)}\) that have to fit in the local budget.

\subsection{The coefficient field of the fixed network}
\label{sec:matrix-transcript}

A different network for each summand would not give the asserted
size. In \cite[Section~26, especially pp.~102--104]{OpenAIMatrix2026}
a transcript specifies the construction choices as well as messages
between processors. It uses one address per host position shared by
all blocks there. The payloads of these blocks are separate. Chunk
numbers and timestamps are sorted with the addresses so that each
send is paired with exactly one receive. A duplicate on one side
already conflicts at chunk zero.

The stable sort tests a zero-one relation. For fixed records there is
exactly one sorted output to sum out once the check has passed.
This uniqueness concerns the output. The trivalent network realizing
the test may have many internal assignments whose weights cancel in
\(k\). Only its tensor identity over \(k\) is needed. Entry by entry
that identity has the form
\[
 \sum_{\xi}\prod_v A_v(x,\xi)
       =\mathbf1_{\{\text{records }x\text{ satisfy the relation}\}}
       \quad\text{in } k .
\]
Applying \(k\hookrightarrow K\) commutes with the finite sums and
products. Thus the same test can be contracted with arbitrary
\(K\)-valued dictionaries in the rest of the transcript, without
lifting an identity through a change of characteristic.
The resulting fixed network has the size and maximum arity of
Lemma~\ref{lem:matrix-macro}. This is why we can do coefficient
descent once, after the last lookup.

\section{Returning to trivalent networks over the base field}
\label{sec:matrix-shaving}

The arity saving is useful only if table evaluation and removal of the
coefficient extension preserve it.  We carry out both operations after
a fixed number of macros.  The construction uses simultaneous pricing over \(\bar k\). The inequality
\(\omega_k<9/4\) was a sufficient condition for that property.
Retaining the weaker hypothesis will also recover the contact tripod.

\begin{theorem}[Trivalent compression under simultaneous pricing]
\label{thm:matrix-shaving}
Let \(k\) be finite and suppose \(\bar k\) has simultaneous pricing.
For every \(\eta>0\) there is \(\gamma>0\) such that, for all
sufficiently large \(n\), the following holds.  Put
\(h=\lceil\log_2n\rceil\).  If a trivalent \(k\)-network of
size \(m\le n^{1.05}\), with \(e\ge n\) exterior bits,
represents \(V\), then for some integer \(1\le d=n^{o(1)}\)
its power \(V^{\otimes d}\) has a trivalent \(k\)-network of
size at most
\begin{equation}\label{eq:matrix-shaving}
                        d(mh^{-\gamma}+eh^\eta).
\end{equation}
The \(de\) exterior bits are all distinct.  The subpolynomial bound
is uniform in the input network for fixed \(k,\eta\).  In particular
the conclusion holds under the hypothesis \(\omega_k<9/4\) of
\cite[Theorem~2.1]{OpenAIMatrix2026}.
\end{theorem}

\begin{lemma}[Finite coefficient descent for a trivalent network]
\label{lem:matrix-table-descent}
If \([K:k]=D<\infty\), a trivalent \(K\)-network of size \(s\)
whose tensor entries lie in \(k\) has an exact trivalent
\(k\)-realization of size \(O(sD^2)\), retaining the same exterior
positions.
\end{lemma}
See \cite[Lemma~27.1, p.~106]{OpenAIMatrix2026}. In a basis
beginning with one, multiply the regular-representation matrices of
all station entries along a chain and take the first coordinate of
the result on one. This coordinate map is \(k\)-linear, so it
commutes with summation over the old wires. The two added basis
indices cost \(O(D^2)\) entries per station.

\paragraph{Proof outline for compression.}
Choose the macro's total arity increase before choosing how many
small increments realize it.  This leaves a strict net saving after
lookup.  At each increment increase the allowed size if exterior
bits would otherwise violate the macro's hypothesis.  Dividing by
the current number of exterior bits removes every replication factor
from the recurrence.  One common finite extension suffices for all
increments, and the preceding coordinate descent costs only a
subpower logarithmic factor.

\begin{proof}[Proof of Theorem~\ref{thm:matrix-shaving}]
Let \(p\in(1,2)\) be the sorting/lookup exponent and put
\(\rho=p-1\).  Choose \(0<\delta\le1/10\) with
\(1-\delta>\rho(1+\delta)\).  First choose a small \(A>0\)
and then a sufficiently small \(\beta>0\) such that
\[
 b_*:=\beta+(1+\delta)A<1/2,\qquad
 \rho b_*<\eta/2,\qquad
       \Delta:=(1-\delta)A-\rho b_*>0.
\]
Take a fixed integer \(J\) large enough that \(a=A/J\) is
allowed in Lemma~\ref{lem:matrix-macro} uniformly for
\(\beta\le b\le1/2\), and \(2a<\eta/2\).

All local arity scales \(T\) lie between a constant times \(h^\beta\) and
a fixed power of \(h\).  Choose one extension \(K/k\) whose
degree is divisible by the finitely many fixed extension degrees
and whose cardinality meets the largest polynomial requirement.
Since \(k\) is finite, \([K:k]=O(\log h)\) suffices, and is
\(O(\log T)\) at every scale.

After \(j\) macros let \(s_j\) be table-network size,
\(d_j\) the cumulative replication factor and \(e_j=d_je\).
Initially \(s_0=O(m)\), \(d_0=1\), and maximum arity is at
most \(3\le h^\beta\).  Original trivalent tables have a fixed
finite dictionary over \(k\).  For the next macro use allowance
\[
                   M_j=\max\{s_j,\lceil e_jh^{2a}\rceil\}.
\]
Then \(M_j\ge n\), \(e_j\le M_jh^{-2a}\), and maximum arity
is at most \(h^{\beta+(1+\delta)aj}\).  If that macro makes
\(r_j\) copies, its conclusion is
\[
      s_{j+1}\le r_jM_jq,\qquad d_{j+1}=r_jd_j,
                       \quad q=h^{-(1-\delta)a}.
\]
Its explicit construction has \(\log_2r_j=O((\log h)^2)\),
uniformly in the network.  A fixed number of such factors and
powers of \(h\), starting at \(O(n^{1.05})\), remain
\(n^{1.05+o(1)}\le n^{1.1}\).  Thus all macro invocations
satisfy their upper size bound.

Let \(x_j=s_j/e_j\).  Replication cancels, giving for large \(h\)
\[
 x_{j+1}\le q\max\{x_j,2h^{2a}\},\qquad
                  x_J\le\max\{q^Jx_0,2qh^{2a}\}.
\]
The latter follows by induction: a contribution from an earlier
exterior allowance is reduced by each later factor \(q<1\).
Let \(u\le h^{b_*}\) be the final maximum arity.  Batched lookup
makes \(2^u\) copies and costs at most \(O((1+u)^\rho)\)
per surviving incidence.  Thus the total copy count is
\[
 d=2^ud_J,\qquad
 \log_2d\le h^{b_*}+O(J(\log h)^2)=o(h).
\]
The tensor still has entries in \(k\), so coefficient descent
adds the factor \(O([K:k]^2)=h^{o(1)}\).  Both operations retain
every exterior position.  The final trivalent size divided by
\(de\) is at most
\[
             O(m/e)h^{-\Delta+o(1)}
                   +h^{2a+\rho b_*+o(1)}.
\]
Set \(\gamma=\Delta/2\).  The strict margins
\(\Delta>\gamma\) and \(2a+\rho b_*<\eta\) absorb all
constants and lower-order factors.  This gives
\eqref{eq:matrix-shaving}.  No step beyond simultaneous pricing
has been assumed.
\end{proof}

\section{Descent for tagged permutations using expanding graphs}
\label{sec:matrix-ports}
A class of complete \(\operatorname{CAT}(0)\) spaces has
\emph{ports} if there are regular graphs of unbounded order and
common bounded degree, with one constant bounding mean squared
pair distance by mean squared edge length for every placement in
every space of the class.  A field has ports when its complete
spectral spaces have this property.  This definition refers only
to binary-wire distances, with the simultaneous field-extension
comparison of Chapter~I, Lemma~\ref{lem:spectral-field-comparison}.

\subsection{Exact descent under the ports hypothesis alone}
\label{sec:matrix-ports-descent-interface}

We apply the compression theorem of Chapter~I with its
precise hypothesis on graphs. The descent result is OpenAI's
\cite[Proposition~14.1, pp.~71--74]{OpenAIEuclidean2026}.
Here we give the implementation with the costs of the table
lookup and the exterior inputs separated.

\begin{lemma}[Ports suffice for exact tagged descent]
\label{lem:matrix-ports-descent}
Let \(k\) be a fixed finite field that has ports. There exists
\(a\in(0,1)\) such that, for each fixed \(J\ge2\), all sufficiently
large \(h\), \(N=2^h\), and \(N\le m\le N^J\), the following
holds uniformly. If a normalized trivalent bit network \(G\) has
size at most \(m\) and \(e\) exterior bits, some integer \(d\ge1\)
with \(\log_2d=O((\log h)^2)\) has an exact realization of
\(G^{\otimes d}\) of size
\[
                 O\bigl(d(mh^{-a}+e(\log h)^C)\bigr).
\]
The only vertices of unbounded arity are tests
\(\operatorname{Tag}(h,h)\), and every incident bit at those tests
is charged. Normalization inserts a separate equality leaf for each
exterior bit and subdivides self-loops, at constant cost.
\end{lemma}

\paragraph{Proof outline.}
Ports supply the degree-refresh graphs directly. The universal
six-party inequality and exact comparison maps therefore give the
same compressor without the largest-flat assumption. Stack many
replicas, keep local contraction keys short, and match long streams
with tagged sorts. A fixed lookup table evaluates the short local
keys, and unique deterministic checks preserve the exact contraction.

\begin{proof}
Use Proposition~\ref{prop:uniform-ports} to fix a loopless family
of one degree and bound. Theorem~\ref{thm:iterated-compressor}
and Lemma~\ref{lem:compressor-records} apply over \(k\). Write
\(d_0,b_0,C_2\) for the degree, lane cost and growth constant
there. The coefficient \(\rho_*+\varepsilon\) in
Proposition~\ref{prop:packed-six} can be used in every shrinking
step before refresh. The estimates below use only the resulting
constants, with no assertion that reducing one of them improves
the final exponent.

We give the remaining charged realization. Make the loopless base
directed by supplying both arcs of each internal edge and placing its
wire on only one. Add a zero-width duplicate of the topology, with
unit factors, and zero-width arcs between paired vertices until every
position has degree \(d_0\). Exterior bits stay at the original
factors. Set
\[
 s=\lceil2a\log_2h\rceil,\quad L=2^{b_0s},\quad
 B=\lceil h^{1/2}\rceil,\quad R=2^{\lceil4\log_2h\rceil},
 \quad d=BLR,\quad P=mLR.
\]
Use \(LR\) lanes with zero displacement and \(B\) copies per
lane, reserving the \(\log_2R\) replication coordinates. Initially
there are \(O(P)\) positions, maximum width \(B\), and square-root
energy \(O(PB)\). After \(s\) blocks the total final internal
width is \(O(dm/h^{2a})\). Here \(d=h^{O(1)}\), which is stronger
than the required bound on its logarithm.

The \(O(s)\) layout bits fix the unweighted topology. Since no
operation changes the reserved coordinates, final positions form
\(R\) replicas of common hosts. A local operand has at most
\(2^{O(s)}B\) bits. A program key unfolds the local contraction
record using local names, field lengths, offsets, slot ordinals,
ties, motif terms and labels of original trivalent tables over the
fixed finite field. It has
\(2^{O(s)}\operatorname{polylog}h\) bits; global vertex names
are not repeated in the key. Select one layout pattern, reject
inadmissible terms, apply its energy tie rules, and pin unused
patterns' guesses to zero. Balanced addition of the fixed-denominator
energy numerators costs \(O(P\operatorname{polylog}h+h)\).
All patterns together cost
\(P2^{O(s)}\operatorname{polylog}h\). The \(O(h)\)-bit global
names are read once per host and shared over its replicas, costing
\((P/R)2^{O(s)}O(h)\). Choose \(a<0.02\) small enough that every
fixed factor \(2^{O(s)}\operatorname{polylog}h\) here is
\(O(h^{0.1})\); operands then have length \(O(h^{0.6})\).

For each host slot concatenate its operands in replica order.
Internal streams must match their partners, and exterior streams of
\(BR\) bits must match their separately named inputs. Put controls
and streams into rows of \(h\) bits, padding each stream after
combining replicas. Controls and row rounding at one host use
\(O(Rh^{0.1}+h^{1.1})\) bits, so the entire allocation is
\[
 O\bigl(Ph^{0.1}+(P/R)h^{1.1}+d(m/h^{2a}+e)\bigr)
           =O(S_*),\qquad S_*=d(m/h^{2a}+e).
\]
A host occupies \(O(Rh^{0.6}+h^{1.1})\) bits. Pack whole hosts
by next fit into bins of \(h^8\) rows. Each host is less than
half a bin, so \(O(S_*/h+h^8)\) rows suffice. Computing the
lengths from the keys costs \(O(Ph^{0.1}\operatorname{polylog}h)\).
Scan the hosts with an \(O(h)\)-bit bin index and a within-bin
offset, spending \(O(h)\) per host. A tagged scatter puts controls at
these rows. Guess only stream bits, forcing padding and unused bits
to zero. Sort by stream name, row ordinal and side to compare
both ends and to check the fixed exterior inputs. The length increase in Chapter~I,
Lemma~\ref{lem:descent-length-lifting}, costs
\(O((l+N)h)\) for every such list of \(l\le N^{O(1)}\) records.
It uses short tagged sorts with every incident bit charged. Thus
these operations cost \(O(S_*+Nh)=O(S_*)\), because
\(m\ge N\) and \(R\ge h^4\).

Finally, combine each replica's key and operands in their specified
order. Each resulting self-delimiting record has length
\(O(h^{0.6})<h/2\). Pack records into half-length rows inside
each bin with unique zero padding. A deterministic local memory
trace scans the controls and streams, copies the designated slices,
and checks lengths. The bin capacity is polynomial in \(h\), so
verifying its time-stamped memory records with the bitonic
construction costs only \(\operatorname{polylog}h\) per bit.
Each packed row determines a product of local factor values; the
empty row has value one. There are at most \(2^{h/2}\) possible
rows. Hardwire their values over the fixed field, and use a tagged
sort, dictionary scan and return sort for simultaneous lookup.
Its cost, including the dictionary, is \(O(S_*)\).

Fix the exterior bits and selectors. The surviving streams are
in bijection with assignments of final internal wire bits. Every
deterministic check has exactly one valid completion, and the looked-up
scalars multiply to the final local contractions. Summing first over
streams and then over selectors therefore gives exactly
\(G^{\otimes d}\), in every characteristic. The cost is
\(O(S_*\operatorname{polylog}h)\). Absorb the interior factor
\(h^{-2a}\operatorname{polylog}h\) into \(h^{-a}\), obtaining
the statement. Every step has used ports, fixed finite-field tables,
the unconditional comparison and CAT(0) identities, and deterministic
sorting; none has used a largest flat dimension.
\end{proof}

\section{The uniform cost of testing independent lists}
\label{sec:matrix-list}

Let \(D_w\) be the zero-one tensor that tests pairwise distinctness
of \(2^w\) words of \(2w\) bits.  Its exterior arity is
\(n_w=2w2^w\).  The product \(D_w^{\otimes t}\) tests each
of \(t\) independent lists; a realizing network may share arbitrary
internal work between lists.  Let \(\operatorname{vol}_k\) denote
minimum trivalent volume over \(k\).

\begin{theorem}[The list-distinctness volume lower bound]
\label{thm:matrix-many}
For every fixed finite field \(k\), there is \(\sigma>0\) such
that, for every sufficiently large integer \(w\) and every integer
\(1\le t\le2^w\),
\begin{equation}\label{eq:matrix-many}
                 \operatorname{vol}_k(D_w^{\otimes t})
                                >tn_ww^\sigma.
\end{equation}
\end{theorem}

This is \cite[Theorem~2.2, p.~7, Section~4, pp.~12--15]{OpenAIMatrix2026}.
We give the reduction in the notation of Chapter~I to make explicit
which alternative is required for each field.
We first reduce tagged routing to two distinctness tests.  If there
are no ports, one spectral placement makes a positive fraction of
all required destinations far apart.  If ports exist, exact descent
would turn a cheap distinctness network into a forbidden batch of
the signed universal tensor of Chapter~I.  Neither case assumes
Weak ETH or a largest spectral flat.

\subsection{Two tests for a tagged permutation}

Put \(h=w-1\) and \(N=2^h\).  The tensor
\(\operatorname{Tag}(h,h)\) receives records \((j_i,x_i)\)
and ordered payloads \(y_j\), all tags/payloads of \(h\) bits.
It is one exactly when the tags form a permutation \(\pi\) and
\(x_i=y_{\pi(i)}\).  Feed one \(D_w\) with the \(N\) words
\((0,j_i,0^{h+1})\) and the \(N\) distinct fillers
\((1,j,0^{h+1})\).  It verifies precisely that the tags are a
permutation.  For the second test take first-half words
\((j_i,0,x_i,0)\).  At second-half address \(j\), sum the
reserve word \((j,1,0^h,0)\), with weight one, and the comparison
word \((j,0,y_j,0)\), with weight minus one.  Once tags are a
permutation, the signed sum of the second test is
\[
 \prod_j\left(1-\mathbf1_{x_{\pi^{-1}(j)}\ne y_j}\right)
                        =\prod_j\mathbf1_{x_{\pi^{-1}(j)}=y_j}.
\]
This is an integral identity, including characteristic two.  One
selector bit per address chooses its word and sign.  Copying,
selecting and pinning cost \(O(Nh)\) trivalent volume.  Consequently
a network of volume \(V\) for \(D_w^{\otimes t}\) gives an exact
network for \(\operatorname{Tag}(h,h)^{\otimes t}\) of volume
\(2V+O(tNh)\).  This remains true if either input network shares
work across all its lists.

\subsection{A single placement for many destinations}

\begin{lemma}[Uniform destinations in a field without ports]
\label{lem:matrix-uniform-demand}
Suppose the coefficient field has no ports.  Consider a fixed
trivalent topology with \(r\) input and \(r\) output bits.  For
each permutation in a distribution's support, suppose some choice
of its vertex tables realizes the \(r\) independent equality wires
from each input to its assigned output.  If every input has a
uniform destination on a set of \(q\ge2\) outputs, the topology
has size \(\Omega(r\sqrt{\log q})\).  Destination sets may
depend on the input.
\end{lemma}
See \cite[Lemma~4.1, pp.~13--14]{OpenAIMatrix2026}.
The entropy inequality in Chapter~I, Theorem~\ref{thm:observable-entropy},
applies in the product class of Theorem~\ref{thm:product-subclass}.
One uses it for all destination laws of density at most two with
respect to the given law. Minimax \cite[Theorem~3.4, p.~174]{Sion1958}
then gives one placement for which conditioning on the shorter half
of the connections still incurs large squared distance. This yields
the required positive fraction of long wires.

Pin the tags in each list to independent uniform permutations.
The tagged network then routes \(r=tNh\) payload bits, each
uniformly to \(q=N\) possible destinations at its own bit position
in its own list.  The lemma yields
\(2V+O(tNh)\ge c tNh\sqrt h\).  Since
\(n_w=4N(h+1)\), this proves \eqref{eq:matrix-many} for any
fixed \(0<\sigma<1/2\), uniformly in \(t\), in the no-ports case.

\subsection{Ports and the signed universal batch}

Suppose now that \(k\) has ports.  Simultaneous binary-wire prices
are invariant under field extension, so the same ports inequality
holds in algebraically closed spectral placements and for the
characteristic class in the expansion case of Chapter~I.
Consequently Proposition~\ref{prop:exact-batch-expansion} of that chapter applies here.
For its signed universal tensor \(U_\ell^*\), there are
\(\delta,\xi>0\) such that, for sufficiently large \(\ell\),
\begin{equation}\label{eq:matrix-universal-batch}
 \operatorname{vol}_k((U_\ell^*)^{\otimes j})
                   >j\ell^{1+\delta}
               \quad(1\le j\le2^{\ell^\xi}).
\end{equation}
One copy has an exact network of size \(\ell^{O(1)}\): the
polynomial-time universal verifier sums its guess strings, requires
unused guesses to be zero and weights the output by its sign.
The fixed family matters here.  The proof uses the quantitative
bound \eqref{eq:matrix-universal-batch} on its tensor powers.  A
qualitative completeness assertion for a polynomial would give no
such estimate.

Use Lemma~\ref{lem:matrix-ports-descent} with exponent \(a>0\).
Choose
\[
 b>\max\{2,2/\xi\},\qquad
       0<\sigma<\min\{a/4,b\delta/4,1/4\}.
\]
Suppose, for arbitrarily large \(w=h+1\), that some
\(1\le t\le2N\) has a \(D_w^{\otimes t}\)-network of volume
at most \(tn_ww^\sigma\).  The two-test identity supplies \(t\)
tagged tests at cost \(O(tNh^{1+\sigma})\).  In a descent
network, group all tagged tests into batches of \(t\), and substitute
this product tensor.  In the last batch pin unused tests to the
identity permutation with zero payloads, where each test equals one.
Exact tensor substitution remains valid even if surrounding wires
join tests in the same batch.  Every full batch had charged
\(3tNh\) incident bits, so a descent network of charged size
\(S\) becomes trivalent at cost
\[
                       O(h^\sigma S+tNh^{1+\sigma}).
\]

Set \(\ell=\lceil h^b\rceil\) and start with \(j=N^2\)
polynomial-size copies of \(U_\ell^*\).  If current size is
\(s\), put \(x=s/(j\ell)\).  Descent makes \(d\) copies and
the substitution gives, for sufficiently large \(h\),
\[
 \begin{split}
 x'&\le C'\left(h^{-a+\sigma}x+h^\sigma(\log h)^C
                         +\frac{tNh^{1+\sigma}}{dj\ell}\right)\\
   &\le h^{-a/2}x+h^{2\sigma}.
 \end{split}
\]
Indeed \(j\ge N^2\), \(d\ge1\), \(t\le2N\), and the last
fraction is \(O(h^{1+\sigma-b})\).  Initially \(x\le h^{A_1}\)
for a fixed \(A_1\).  Iterate a fixed number
\(L>2A_1/a\) of times.  Each replication has
\(\log_2d=O((\log h)^2)\), so throughout
\(j=N^{2+o(1)}\) and size remains \(N^{2+o(1)}\) times a
fixed power of \(h\).  It lies in the ports-descent polynomial
range after the constant-cost normalization.  At the end
\(x=O(h^{2\sigma})\).  But
\(j\le2^{\ell^\xi}\), since \(\log_2j=(2+o(1))h\), and
\(h^{2\sigma}=o(\ell^\delta)\).  The resulting volume is
\(o(j\ell^{1+\delta})\), contradicting
\eqref{eq:matrix-universal-batch}.  This proves the remaining case
of Theorem~\ref{thm:matrix-many}.

\section{Closing the square argument and its rank consequences}
\label{sec:matrix-final-compression}

\paragraph{The fixed-length contradiction.}
The lower bound is uniform in the number of independent lists, and
the compression makes only a uniformly subpolynomial number of
copies.  Keeping the original length parameter fixed permits a
constant number of compressions without leaving either theorem's
range.

\begin{proof}[Proof of Proposition~\ref{prop:matrix-finitefield} and
Theorem~\ref{thm:matrix-square}]
Sorting \(2^w\) words by Batcher's network takes
\(O(2^ww^2)\) comparisons \cite{Batcher1968Author}.  Each comparison and
conditional swap of \(2w\)-bit words has \(O(w)\) Boolean gates.
After sorting, test all adjacent inequalities and take their conjunction.
The gate relation, equality trees for fan-out and an output pin give
a trivalent zero-one network of size \(O(n_ww^2)\) over any
field: every input has one deterministic internal assignment before
the output pin.  Thus positive characteristic creates no multiplicity.

Suppose that \(\bar k\) has simultaneous pricing.  This is a
consequence of \(\omega_k<9/4\) by field extension and
Corollary~\ref{cor:matrix-sharedprice}.  Choose \(0<\eta<\sigma\), with
\(\sigma\) from Theorem~\ref{thm:matrix-many}, and take
\(\gamma\) from Theorem~\ref{thm:matrix-shaving}.  Fix an integer
\(J>2/\gamma\).  Keep \(n=n_w\) and
\(h=\lceil\log_2n\rceil=w+O(\log w)\) fixed through all
\(J\) applications.  Write \(t_j\) for the current number of
lists and \(x_j=m_j/(t_jn)\) for size per exterior bit.  Then
\[
 t_0=1,\quad x_0=O(w^2),\qquad
 t_{j+1}=d_jt_j,\quad x_{j+1}\le h^{-\gamma}x_j+h^\eta.
\]
Uniformity of \(d_j=n^{o(1)}\) and fixed \(J\) imply
\(t_j=n^{o(1)}\).  Also \(x_j=O(w^2+h^\eta)\), so
\(m_j=t_jnx_j\le n^{1.05}\) for sufficiently large \(w\).
Every stage has at least \(n\) exterior bits.  All compression
hypotheses therefore hold.  Summing the recurrence gives
\[
 x_J\le h^{-J\gamma}x_0+h^\eta
                  \sum_{i=0}^{J-1}h^{-i\gamma}=O(w^\eta).
\]
Since \(\log_2t_J=o(w)\), the list lower bound applies to these
\(t_J\le2^w\) lists.  Their trivalent volume is
\(O(t_Jn_ww^\eta)\), contradicting
\eqref{eq:matrix-many}.  Thus simultaneous pricing fails over
\(\bar k\), proving in particular the finite-field proposition.
Finite specialization in Lemma~\ref{lem:matrix-specialize} gives
the lower bound over every field.  The known all-field upper theorem
\cite[Theorem~1.1, p.~2]{abvz}, also obtained by setting \(a=b=c=1\)
in the spectral upper bound of Section~\ref{sec:matrix-rectangular}, gives \(\omega_F=9/4\).
\end{proof}

\subsection{Finite format, border closure, and the original field}
\label{sec:matrix-rank-consequences}

\paragraph{Proof outline.}
A finite rank saving would contradict the square exponent by tensor-power
recursion.  To pass to border rank, take polynomial-power spans over the
same algebraic closure.  For the asymptotic upper bound over the original
field, fix the finite coefficient extension before powering, then descend
and take the limits in that order.

\begin{proof}[Proof of Corollary~\ref{cor:matrix-tight}]
The case \(n=1\) is immediate.  For \(n\ge2\), a rank-\(r\)
identity at side \(n^j\) gives exponent at most
\(\log_{n^j}r\) by the fixed-identity tensor-power recursion in
Lemma~\ref{lem:matrix-specialize}.  Square equality therefore forces
\(R_K(T_{n^j})\ge n^{9j/4}\) over every field \(K\).  Roots
give the asymptotic-rank lower bound.  At \(K=\bar F\), known
bilinearization gives the lower bound
\(\lceil n^{9/4}/2\rceil\) on nonscalar gates.

For border rank fix the tensor space \(V\) over \(\bar F\).
If \(T_n\) is in the closure of rank-at-most-\(r\) tensors,
then \(T_n^{\otimes j}\) lies in the linear span of their
\(j\)-th powers.  Indeed the inverse image of that span under
the polynomial power map is closed and contains the original locus.
The dimension of the span is at most the number of homogeneous
degree-\(j\) monomials in \(\dim V\) coordinates, namely
\(O_n(j^{\dim V-1})\).  A basis from those powers expresses
\(T_n^{\otimes j}\) using that many tensors, each of rank at
most \(r^j\).  Compare with \(n^{9j/4}\), take \(j\)-th
roots and let \(j\) grow.  This proves
\(r\ge n^{9/4}\) without replacing a closure over one field
by an unrelated closure over another.

For the upper asymptotic rank over the original \(F\), fix
\(\varepsilon>0\).  The all-field upper circuit theorem and
bilinearization give, at side \(n^j\), a decomposition over
\(\bar F\) of rank
\(r_j=O_{F,\varepsilon}(n^{j(9/4+\varepsilon)})\).
Its finitely many coefficients lie in a finite extension
\(E_j/F\) of degree \(d_j\).  For fixed \(j\), take its
\(t\)-th power.  Expand each of the three factor vectors in
an \(F\)-basis of \(E_j\) containing one, and take the
one-coordinate of each product of basis coefficients.  The target
has coefficients in \(F\), so
\[
                  R_F(T_n^{\otimes jt})\le d_j^3r_j^t.
\]
First take \((jt)\)-th roots and let \(t\) tend to infinity
with \(j\) fixed.  Then let \(j\) grow and
\(\varepsilon\downarrow0\).  Submultiplicativity gives the
full asymptotic-rank limit, equal to \(n^{9/4}\).  The finite
bilinear-rank assertion follows from its already proved lower bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:matrix-rectangular}]
The three flattenings have ranks \(ab,bc,ca\).  Closedness of
matrix-rank conditions and multiplicativity under powers make these
lower bounds for geometric border rank and asymptotic rank.  Grouping
the three cyclically permuted factors gives
\[
       T_{a,b,c}\otimes T_{b,c,a}\otimes T_{c,a,b}\simeq T_{abc}.
\]
The grouped indices are triples with \(abc\) possibilities each.
Cyclic invariance and submultiplicativity imply that either rank
quantity, cubed, is at least \((abc)^{9/4}\).  This also covers
\(abc=1\).  The displayed lower bound in the corollary follows.
At shapes \((\lceil N^a\rceil,\lceil N^b\rceil,
\lceil N^c\rceil)\), rectangular bilinearization and these
finite-format inequalities give its exponent bound; constants and
ceilings disappear at the exponent scale.  In particular a quadratic
algorithm for shape \((1,\beta,1)\) requires
\(3(2+\beta)/4\le2\), so \(\alpha_F\le2/3\).
The known half-width upper result
\cite[Corollary~4.17, p.~31]{abvz} gives \(\alpha_F\ge1/2\).
This is Corollary~1.3 of \cite{OpenAIMatrix2026}.
\end{proof}

\begin{corollary}[The matrix tensor is a tight-support counterexample]
\label{cor:matrix-tight-support-counterexample}
For every integer \(n\ge2\), the matrix multiplication tensor
\(T_n\) has tight support and all three flattening ranks \(n^2\),
but its asymptotic rank over every field is \(n^{9/4}>n^2\).
In particular, over the complex field it contradicts the prediction
for this tensor in Strassen's
Conjecture~5.3 \cite[Conjecture~5.3, author p.~13]{Strassen1994}.
\end{corollary}
\begin{proof}
Choose an integer \(B>n\).  Give the basis vectors on the three
legs weights \(i-Bj\), \(Bj-B^2k\), and \(B^2k-i\), respectively.
Each assignment is injective on its leg, and the sum on each support
triple is zero.  This is precisely tightness.  Each flattening has
\(n^2\) independent rows, since their supports are disjoint and
nonempty.  Corollary~\ref{cor:matrix-tight} supplies the larger
asymptotic rank.  This is the weight assignment of OpenAI
\cite[Section~2.4]{OpenAIMatrix2026}.
\end{proof}

\subsection{The common contact certificate}

\begin{corollary}[A single contact tripod]
\label{cor:matrix-contact-tripod}
For every finite field \(k\), over \(\bar k\) there is a spectral
metric tripod with three infinite rays and homogeneous tensor prices
whose common-label price at every positive arm triple is
\[
 D(r_1,r_2,r_3)=r_1+r_2+r_3-
                    (r_1^{-1}+r_2^{-1}+r_3^{-1})^{-1}.
\]
\end{corollary}
\begin{proof}
The fixed-length contradiction just proved excludes simultaneous
pricing over \(\bar k\).  By the alternative proved
at the end of the synchronization proof, a nonconstant pinned analytic
family exists.  The motion construction and
Lemma~\ref{lem:matrix-secondary} give, on one fixed homogeneous
tripod, vanishing long-arm defect.  The contact propagation in
Proposition~\ref{prop:matrix-tripod} then gives equality for all
positive arm triples on those same rays.  Vassilevska Williams isolates this deduction in Lemma~3 of
\cite[p.~3]{WilliamsRectangularExact}.  The argument uses the
mechanism of the square lower bound.  Its numerical value alone
would only give the weaker cyclic estimate above.
\end{proof}

\section{The exact rectangular exponent}
\label{sec:matrix-rectangular}

Vassilevska Williams proves the following formula and the matching
lower bound \cite[Theorem~1 and Sections~3--4, pp.~2--4]{WilliamsRectangularExact}.
The upper formula was obtained in characteristic zero by Uzna\'nski
\cite{uznanski} and over every field by Amanov, van den Berg and
Zuiddam \cite[Theorem~1.2]{abvz}.  We give the optimization in
natural logarithms.  In these units it also identifies the
asymptotic rank of each fixed integer format.

\begin{theorem}[Vassilevska Williams's rectangular formula]
\label{thm:matrix-exact-rectangular}
Let \(F\) be any field and let \(a\ge b\ge c\ge0\).  In the
formal arithmetic model of Section~\ref{sec:matrix-models},
\[
 \omega_F(a,b,c)=
 \begin{cases}
       a+b,&c\le ab/(a+b),\\[2pt]
       (ab+ac+bc)^2/(4abc),&c>ab/(a+b).
 \end{cases}
\]
If \(a=b=0\), the threshold is interpreted as zero.  Other orders
of the coordinates are obtained by permutation.  Negative weights,
if allowed, are first replaced by zero.
\end{theorem}
\begin{proof}
Denote the displayed function by \(U(a,b,c)\), extended
symmetrically.  Fix positive integer dimensions \(A,B,C\).
Pair the weights \((\ln A,\ln B,\ln C)\) with their opposite
sites \((2,3,1)\) in the factor order of
Section~\ref{sec:matrix-models}.  Sort these pairs by decreasing
weight and renumber the sites in that order.  Thus the wire of
weight \(a_i\) is now opposite site \(i\).
If \(d_{ij}=r_i+r_j\) and \(L=\sum_i a_i\), then the price of
\(T_{A,B,C}\) is
\[
  W(r)=\sum_i(L-a_i)r_i.
\]
A shared label with \(q\) choices supplies a rank-\(q\)
decomposition at cost \(D\ln q\).  Thus every spectral placement
with \(D>0\) gives \(\ln q\ge W/D\).

First let \(c>ab/(a+b)\), and put \(S=ab+ac+bc\), \(P=abc\),
\(t_i=S-2P/a_i\).  The smallest \(t_i\) is \(c(a+b)-ab>0\).
Since \(\sum_i t_i=S\) and \(U-(L-a_i)=t_i^2/(4P)\),
\[
 U D_*(r)-W(r)
  =\frac{1}{4P}
      \left(\sum_i t_i^2 r_i-\frac{S^2}{\sum_i r_i^{-1}}\right)
   \ge0.
\]
Cauchy--Schwarz gives the inequality, with equality at \(r_i=1/t_i\).
Over the algebraic closure of any finite field,
Corollary~\ref{cor:matrix-contact-tripod} realizes this choice
with \(D=D_*\).  Hence \(q\ge\exp U\).  A rank decomposition
over an arbitrary field can be reduced to a finite field by the
coefficient specialization in Lemma~\ref{lem:matrix-specialize}.
Extending to its algebraic closure preserves the resulting identity.
This proves the same lower bound everywhere.  For \(c\le ab/(a+b)\)
the largest flattening gives \(q\ge\exp(a+b)\), including on
coordinate planes.

Conversely, an arbitrary scale-one spectral point has \(D=1\)
and \(D\ge D_*(r)\) by Proposition~\ref{prop:matrix-tripod}
and extension to the algebraic closure.  Thus \(W\le U\) in
the first case, allowing zero arms by continuity.  At the positive
threshold take the limit from above in the inequality for \(W\)
with the placement fixed.  Below it the wire lengths are
nonnegative, so decreasing the smallest weight cannot increase
\(W\).  If \(b=0\) the one relevant wire has length at most one.
Spectral rank duality gives the upper bound \(\exp U\) for the
asymptotic rank.  The finite lower bound survives every tensor
power because \(U\) is homogeneous of degree one.  We have proved
\begin{equation}\label{eq:matrix-fixed-field}
  \ln\widetilde R_F(T_{A,B,C})=U(\ln A,\ln B,\ln C).
\end{equation}

Now take the weights in the theorem.  The logarithms of the rounded
dimensions divided by \(\ln N\) converge to those weights.  The
two formulas for \(U\) agree at the threshold.  In the active
region \(0\le U-(a+b)\le bc/(4a)\le c/4\), which also proves
continuity as \(c\downarrow0\), even at the origin.  Indeed, use
\(U=a+b+((a+b)c-ab)^2/(4abc)\) and
\(0<(a+b)c-ab\le bc\) when \(a\ge b\ge c\).
Rectangular bilinearization as in Lemma~\ref{lem:matrix-bilinearize}
and the finite lower bound therefore give the arithmetic lower
exponent, including in the presence of divisions.

For the upper exponent fix \(\varepsilon>0\), then a base integer
\(q\ge2\) large enough that the log asymptotic rank of the rounded
base format is below \((U+\varepsilon/2)\ln q\).
By \eqref{eq:matrix-fixed-field} some \(m\)-th power has a
decomposition of rank \(r<(q^m)^{U+\varepsilon/2}\).
The largest of its three matrix areas is at most \(r\) by
flattening.  Taking its \(j\)-th power costs
\(O(jr^j)\) by applying the fixed linear maps one coordinate at
a time.  Taking \(j=\lfloor\log_{q^m}N\rfloor+1\) covers all
rounded dimensions by padding and gives \(O(N^{U+\varepsilon})\).
This also handles the all-unit format directly.  Finally
\(\lceil N^a\rceil=1\) for \(a<0\), which justifies clipping.
\end{proof}

\begin{corollary}[The full one-parameter curve and the dual exponent]
\label{cor:matrix-dual-exponent}
For every field \(F\),
\[
 \omega_F(1,k,1)=
 \begin{cases}
 2,&0\le k\le1/2,\\
 1+k+1/(4k),&k>1/2.
 \end{cases}
 \qquad
 \alpha_F:=\sup\{k\ge0:\omega_F(1,k,1)=2\}=1/2.
\]
In particular \(\omega_F(1,2,1)=25/8\).  This is Vassilevska Williams's
Corollary~2 \cite[p.~2]{WilliamsRectangularExact}.
\end{corollary}
\begin{proof}
Substitute the weights \((1,k,1)\) in the preceding piecewise
formula, sorting them when \(k>1\).  For \(k>1/2\), the
excess over two is \((2k-1)^2/(4k)>0\), so the supremum is
exactly \(1/2\).  Restricting the supremum to \([0,1]\), as in
the division-free formula of Section~\ref{sec:matrix-formal-nearest}, has the same value.
\end{proof}

\section{Integer algorithms and the rectangular spectrum}
\label{sec:matrix-integral-rectangular}

There is a distinction between the two orders of choice
\[
  \text{ring}\ \longrightarrow\ \text{algorithm},
  \qquad
  \text{integer algorithm}\ \longrightarrow\ \text{arbitrary ring}.
\]
An identity over each field separately need not give a single
choice of integral coefficients.  We derive the latter directly.
Zhou and Wang \cite[Sections~2--6 and 8]{ZhouWangRings2026}
supply the finite integer identities and the passage from one
fixed decomposition to a circuit.  Their Theorem~1.1 treats
\((1,k,1)\).  In their proof, averaging two leg prices exploits
the equality of the two outer dimensions.  For unequal dimensions
we keep all three prices, as in the field argument of Amanov,
van den Berg and Zuiddam \cite[Sections~4.5--4.6]{abvz}.

The integral argument of OpenAI
\cite[Integral.WeightedGrowth and Integral.UpperBound]{OpenAIMatrixFormal2026}
already gives near-optimal integer rank witnesses in all three
dimensions.  There one compares tensors over the algebraic
integers, takes a power to absorb the comparison overhead and
a second power to absorb descent from a fixed finite free order.
Here the comparison from the outset concerns restrictions over
\(\mathbb Z\).  The only auxiliary algebras occur in the finite
convolution estimate.  This will also give the exact asymptotic
integer rank without numerical rounding.

For nonnegative weights, sort them as \(a\ge b\ge c\ge0\), and put
\begin{equation}\label{eq:matrix-integral-benchmark}
 U(a,b,c)=
 \begin{cases}
 a+b,&c=0\text{ or }c\le ab/(a+b),\\[2pt]
 \dfrac{(ab+ac+bc)^2}{4abc},&c>ab/(a+b).
 \end{cases}
\end{equation}
When \(a=b=0\), the first line means \(U=0\); the quotient
\(ab/(a+b)\) is not evaluated.  Extend \(U\) symmetrically to all
nonnegative triples.  This is the function in Theorem~\ref{thm:matrix-exact-rectangular}.  At the positive boundary \(c=ab/(a+b)\), the two
expressions agree.

\subsection{The exact integer inputs}

Following Zhou and Wang \cite[Section~2]{ZhouWangRings2026},
take as objects finite three-index arrays over \(\mathbb Z\).
A restriction applies an integer matrix independently on each leg.
Write \(R_{\mathbb Z}(T)\) for the least \(r\) such that the
integer diagonal of length \(r\) restricts to \(T\).  This is
exactly the minimum number of products of three integral linear
forms whose sum represents \(T\).  Expansion in the coordinate
basis makes the number finite.  Let
\(\mathcal S\) be zero together with tensors restricting to the
one-dimensional unit, modulo mutual restriction.  Write \(A\ge T\)
when \(A\) restricts to \(T\).  Direct sum and tensor product make
\(\mathcal S\) a commutative preordered semiring.  Every nonzero
\(T\) satisfies \(1\le T\le R_{\mathbb Z}(T)\), and flattening
over \(\mathbb Q\) preserves the usual order on the natural numbers.
For nonzero \(B\), the relation \(1\le B\) gives cofinality:
\(A\le mB\) for some integer \(m\).  These are exactly the
hypotheses of the spectral rank theorem for a Strassen preorder
\cite[Theorem~2.13, Corollary~2.14 and Theorem~2.16]{ZuiddamDiss2020}.
It gives a nonempty compact space of normalized monotone semiring
characters \(\chi\) into \(\mathbb R_{\ge0}\).  Every such
character takes value at least one on nonzero \(T\).  Hence
\begin{equation}\label{eq:matrix-integral-duality}
 \widetilde R_{\mathbb Z}(T)
 =\inf_{r\ge1}R_{\mathbb Z}(T^{\otimes r})^{1/r}
 =\sup_\chi\chi(T).
\end{equation}
For zero the equality is immediate.  Each convolution, pairing
and matrix tensor evaluated below has an entry equal to one.
The choice of \(\mathcal S\) matters.  A one-entry tensor with
coefficient two cannot restrict to the unit over the integers.

Let \(B_X(q)\) be the pairing on the last two legs with a singleton
first leg, and define \(B_Y,B_Z\) cyclically.  Coordinate restriction
and tensor product give
\begin{equation}\label{eq:matrix-integral-dot-laws}
 \chi(B_X(q))=q^{p_X},\quad
 \chi(B_Y(q))=q^{p_Y},\quad
 \chi(B_Z(q))=q^{p_Z},\qquad 0\le p_X,p_Y,p_Z\le1.
\end{equation}
Indeed, the values are multiplicative and nondecreasing in the positive
integer \(q\), lie between one and \(q\), and comparison of powers
with adjacent powers of two proves the displayed power law.  The
three matrix indices appear respectively on \(XZ,XY,YZ\), so
\begin{equation}\label{eq:matrix-integral-orientations}
 \chi(T_{A,B,C})=A^{p_Y}B^{p_Z}C^{p_X}.
\end{equation}
This convention matters in the weighted estimate.

For positive integers \(r,s\), write
\[
 C_{XY}(r,s)=\sum_{0\le i<r,\,0\le j<s}x_i y_j z_{i+j},
 \qquad
 C_{XZ}(r,s)=\sum_{0\le i<r,\,0\le j<s}x_i z_j y_{i+j},
\]
and use the analogous notation for other ordered input legs.
We spell out the integer steps of Zhou and Wang
\cite[Sections~3--6]{ZhouWangRings2026} because divisions at
any of them could change the class of admissible coefficient rings.

\paragraph{Interpolation with integer multipliers.}
Put \(N=r+s-1\).  Then
\(1\le\chi(C_{XY}(r,s))\le N\) in every orientation.  To see
the upper bound, let \(B=\mathbb Z[t]/(g)\), with \(g\) monic
of degree \(d\), and choose \(N\) nodes in \(B\).  Let \(V\)
be their Vandermonde matrix and \(\delta=\det V\).  Evaluate
both polynomials, multiply pointwise, and apply the adjugate of
\(V\).  This computes \(\delta\) times their product with \(N\)
multiplications in \(B\).  If \(E\) is the determinant of
multiplication by \(\delta\) on \(B\), its adjugate applied to
\(1\) gives \(\gamma\) with \(\gamma\delta=E\).
Thus the same number of products supplies \(E C_{XY}(r,s)\).

For the \(m\)-th tensor power keep the \emph{same} algebra.
It supplies \(E^m C_{XY}(r,s)^{\otimes m}\) in \(N^m\) terms.
Extract the constant coordinate \(\pi\) in the basis
\(1,t,\ldots,t^{d-1}\).  An individual coefficient product becomes
\[
 \pi(uvw)=\sum_{a,b<d}u_a v_b\,\pi(t^{a+b}w),
\]
so the integer cost is at most \(d^2N^m\).  First use ordinary
integer nodes \(0,\ldots,N-1\), with nonzero multiplier \(E_0\).
For each prime \(p\mid E_0\) take a monic lift of an irreducible
polynomial over \(\mathbb F_p\) of degree \(d_p\) with
\(p^{d_p}\ge N\).  Choose nodes distinct modulo \(p\).  In this
residue field \(\delta\ne0\), so the corresponding \(E_p\) is
prime to \(p\).  These finitely many multipliers have gcd one,
as do their \(m\)-th powers.  A B\'ezout combination of the
integer decompositions now gives
\[
 R_{\mathbb Z}(C_{XY}(r,s)^{\otimes m})
       \le \bigl(1+\sum_{p\mid E_0}d_p^2\bigr)N^m .
\]
Taking \(m\)-th roots proves the claim.  The scaled tensors
were used only as coefficient identities.  We never have to
evaluate a character on a nonprimitive multiple.

\paragraph{Leading coefficients.}
Suppose Laurent-polynomial leg maps over the integers take \(A\)
to \(t^\ell T+\) higher powers of \(t\), with
\(A,T\in\mathcal S\).  Multiply the maps by monomials to make
them polynomial, increasing \(\ell\) accordingly.  In power \(m\),
select the coefficient of degree \(m\ell\) by adjoining
\(H_{m\ell}=\sum_{i+j+k=m\ell}u_i v_j w_k\).
On each leg apply the coefficient of the local map indexed by
that leg of \(H_{m\ell}\).  The result is \(T^{\otimes m}\).
There are at most \((m\ell+1)^2\) summands in \(H_{m\ell}\).
Consequently \(\chi(T)\le\chi(A)\) after taking roots.

\paragraph{Separating a shared first leg.}
Let \(T=\sum_{i=1}^s T_i\), with nonzero \(T_i\in\mathcal S\)
on \(X,Y_i,Z_i\), where the \(Y_i\)'s and the \(Z_i\)'s form
direct sums.  For every probability vector \(q\),
\begin{equation}\label{eq:matrix-integral-shared-entropy}
 \chi(T)\ge \exp\bigl(p_X H(q)\bigr)\prod_i\chi(T_i)^{q_i},
 \qquad H(q)=-\sum_i q_i\ln q_i
\end{equation}
with \(0\ln0=0\).  For rational \(q\), retain the
\(M=m!/\prod_i(mq_i)!\) ordered sector words of type \(q\) in
power \(m\), deleting all other coordinates on the last two legs.
Each retained tensor has value \(\prod_i\chi(T_i)^{mq_i}\).
The first leg is still common to all these words.

Number the words \(h=1,\ldots,M\).  Tensor with
\(C_{XY}(2M-1,2M-1)\) and label its three indices by
\[
 i=2g-2,\qquad j=u-h+M-1,\qquad k=v+h+M-3,
 \qquad 1\le g,u,v\le M .
\]
On each leg retain just the indicated coordinates, using the
sector label \(h\) available on the second and third legs.
The support equation becomes \(u-v+2(g-h)=0\).
Assign weights \(g^2,hu-h^2,-hv\), respectively.
Their sum on this support is \((g-h)^2\), so the leading term
has \(g=h,\ u=v\).  We now have a full direct sum with a factor
\(B_X(M)\) in every sector.  The preceding two paragraphs give
\[
 (4M-3)\chi(T)^m\ge M^{1+p_X}\prod_i\chi(T_i)^{mq_i}.
\]
Take roots along multiples of a common denominator and apply
Stirling's formula.  Continuity removes rationality.  For
\(p_X>0\), choosing \(q_i\) proportional to
\(\chi(T_i)^{1/p_X}\) gives
\(\chi(T)^{1/p_X}\ge\sum_i\chi(T_i)^{1/p_X}\).

\paragraph{Two filtrations.}
Multiplying homogeneous binary forms of degrees \(r-1,s-1\)
gives \(C_{XY}(r,s)\).  The factor \(B_X(2)\) doubles the
second space and the output.  In degree \(e\) write
\(A_i=u^{e-i}v^i\sigma,\ B_i=u^{e-i}v^i\tau\) for the doubled
monomials.  Substitute \((\sigma,\tau)=(u,v)\).  The basis
\[
 A_0,\ldots,A_e,B_e,\quad B_i-A_{i+1}\quad(0\le i<e)
\]
is unimodular, with the last \(e\) vectors a basis of the
kernel.  Multiplication by the first form respects the kernel.
On quotient and kernel it gives \(C_{XY}(r,s+1)\) and
\(C_{XY}(r,s-1)\), respectively, for \(s\ge2\).
Weight the input kernel by \(-1\) and its output dual by \(1\).
The only off-diagonal block that can be nonzero has weight one,
leaving the two matched sectors at weight zero.

For the other filtration start with \(C_{XY}(r,3s+r-1)\).
Give the interval \([s,2s+r-2]\) on the \(Y\)-leg weight \(1\),
and \([s+r-1,2s+r-2]\) on the \(Z\)-leg weight \(-1\).
All remaining weights vanish.  Whenever the output is in the
negative interval its second input lies in the positive interval.
The terms of weight zero have the following indices, for
\(0\le i<r,\ 0\le j<s\),
\[
 \begin{array}{c|ccc}
 & X & Y & Z\\ \hline
 \text{left} &i&j&i+j\\
 \text{middle}&r-1-i&s+i+j&s+r-1+j\\
 \text{right}&i&2s+r-1+j&2s+r-1+i+j .
 \end{array}
\]
The two outer tensors are \(C_{XY}(r,s)\).  The middle one has
the value of \(C_{XZ}(r,s)\) by reversing its first coordinate.
This reversal identifies an individual sector's value.  It does
not change that coordinate independently on the shared leg of
the original tensor.  Both filtrations allow all permutations
of the three legs.

\subsection{The unaveraged weighted character inequality}

The weighted growth method is the integer-semiring adaptation of
Amanov--van den Berg--Zuiddam's unaveraged character argument
\cite[Lemma~4.13 and Proposition~4.14, pp.~27--29]{abvz}.
Paired profile growth telescopes in both coordinate orders.  We give the logarithmic
form of the two-order argument used in OpenAI's
\texttt{Rectangle.Weighted} \cite{OpenAIMatrixFormal2026}.

\begin{lemma}[Weighted growth of three integer convolution prices]
\label{lem:matrix-weighted-character-growth}
Every character of \(\mathcal S\) satisfies
\begin{equation}\label{eq:matrix-integral-weighted-growth}
 4\bigl(p_XBC+p_YAC+p_ZAB\bigr)\le(A+B+C)^2
                         \qquad(A,B,C>0).
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
Keep the six oriented convolution profiles separate.  Each pair with
the same first input has concave rooted rows and two coupled tripling
inequalities.  These imply a paired logarithmic secant bound.  Apply
it before and after each coordinate change along an integer ray;
the six inequalities telescope into one potential, whose logarithmic
upper growth bounds the required weighted expression.

\begin{proof}
First suppose the three parameters are positive.  For a fixed first
degree \(m\ge0\), set
\[
 f(n)=\chi(C_{XY}(m+1,n+1))^{1/p_X},\qquad
 g(n)=\chi(C_{XZ}(m+1,n+1))^{1/p_X}.
\]
Both are positive.  The first filtration and
\eqref{eq:matrix-integral-shared-entropy} give nonincreasing
successive differences.  Indeed, for \(n\ge1\)
the extra pairing has value \(2^{p_X}\) before taking the root,
so the two sectors give \(2f(n)\ge f(n+1)+f(n-1)\) and likewise
for \(g\).  The three-sector input and
its interchange of \(Y,Z\) give
\begin{equation}\label{eq:matrix-integral-row-tripling}
 2f(n)+g(n)\le f(3n+m+2),\qquad
 2g(n)+f(n)\le g(3n+m+2).
\end{equation}
Concavity and the first inequality imply
\[
 \frac{f(n)+g(n)}{2n+m+2}\le f(n+1)-f(n),
\]
and similarly for \(g\).

We derive an estimate at different indices.  Fix integers \(j,k\ge0\)
and \(b,c\ge1\), and put
\[
 N=j+b+k+c,\quad
 L=\frac{f(N)+g(N)}{2N+m+2},\quad
 X=f(j+b),\quad Y=g(k+c).
\]
Every increment of either row ending by index \(N\) is at least
\(L>0\).  Consequently
\[
 f(N)\ge X+(k+c)L,\qquad
 g(N)\ge Y+(j+b)L,
\]
and therefore \(X+Y\le(N+m+2)L\).  Also
\(f(j+b)-f(j)\ge bL\).  The inequality
\(\ln y-\ln x\ge(y-x)/y\) for \(0<x\le y\) gives
\[
 \frac{\ln f(j+b)-\ln f(j)}b\ge\frac LX,
 \qquad
 \frac{\ln g(k+c)-\ln g(k)}c\ge\frac LY.
\]
Since \(1/X+1/Y\ge4/(X+Y)\), their sum is at least
\(4/(m+j+b+k+c+2)\).

Define the three unrooted logarithmic profiles
\[
 \begin{aligned}
 P(m,n)&=\ln\chi(C_{XY}(m+1,n+1)),\\
 Q(m,k)&=\ln\chi(C_{XZ}(m+1,k+1)),\\
 R(n,k)&=\ln\chi(C_{YZ}(n+1,k+1)).
 \end{aligned}
\]
The paired bound becomes
\begin{equation}\label{eq:matrix-integral-paired-secant}
 c\bigl(P(m,j+b)-P(m,j)\bigr)
 +b\bigl(Q(m,k+c)-Q(m,k)\bigr)
 \ge\frac{4p_Xbc}{m+j+b+k+c+2}.
\end{equation}
The same argument applies to \((P^{\mathsf T},R,p_Y)\) and
\((Q^{\mathsf T},R^{\mathsf T},p_Z)\).  Input commutation of
convolution supplies these exact identifications; no numerical
symmetry of a character is assumed.

Take positive integers \(A,B,C\), put \(S=A+B+C\), and define
\[
 \Phi(n)=C P(nA,nB)+B Q(nA,nC)+A R(nB,nC).
\]
Apply \eqref{eq:matrix-integral-paired-secant} for the \(X\)-pair
at both fixed first indices \(nA,(n+1)A\), with increments
\(b=B,c=C\).  Each denominator is at most \((n+3)S\).
Do the same for the \(Y\)-pair at \(nB,(n+1)B\), and the
\(Z\)-pair at \(nC,(n+1)C\).  The sum of their six left sides
is exactly \(2(\Phi(n+1)-\Phi(n))\).  To see the cancellation
for \(P\), write \(P_{ij}=P((n+i)A,(n+j)B)\).  Its four
contributions, divided by \(C\), are
\[
  (P_{01}-P_{00})+(P_{11}-P_{10})
  +(P_{10}-P_{00})+(P_{11}-P_{01})=2(P_{11}-P_{00}).
\]
Using just one fixed first index would leave two corner values
uncanceled.  The same identity with weights \(B,A\) handles
\(Q,R\), respectively.  Thus
\[
 \Phi(n+1)-\Phi(n)
 \ge\frac{4(p_XBC+p_YAC+p_ZAB)}{S(n+3)}.
\]
The integral convolution bound also gives
\[
 P(i,j),\ Q(i,j),\ R(i,j)\le\ln(i+j+1),\qquad
 \Phi(n)\le S\ln(n+3)+S\ln S.
\]
Sum the lower increment bound.  Since
\(\sum_{n<N}1/(n+3)=\ln N+O(1)\), comparison of the two
logarithmic coefficients yields
\(4(p_XBC+p_YAC+p_ZAB)/S\le S\), as required.

If, for example, \(p_X=0\), the bounds \(p_Y,p_Z\le1\) give
\[
 4(p_YAC+p_ZAB)\le4A(B+C)\le(A+B+C)^2;
\]
the last difference is \((A-B-C)^2\).  The other zero cases are
cyclic.  This avoids taking a root with exponent zero.  Finally
homogeneity extends the positive-integer inequality to positive
rational triples, and continuity extends it to positive real triples.
\end{proof}

\subsection{A universal integer circuit family}

\begin{theorem}[Exact rectangular upper bound over every ring]
\label{thm:matrix-integral-rectangular-upper}
For every nonnegative real triple \((a,b,c)\) and every
\(\epsilon>0\), there is a family of integer bilinear circuits and
a constant \(C>0\), both chosen before the coefficient ring, such
that for every associative ring \(R\) and every integer \(N\ge1\)
the circuit multiplies matrices of shape
\[
 \lceil N^a\rceil\times\lceil N^b\rceil
 \quad\hbox{and}\quad
 \lceil N^b\rceil\times\lceil N^c\rceil
\]
using at most \(CN^{U(a,b,c)+\epsilon}\) additions, negations and
ordered multiplications.  Commutativity and an identity in \(R\)
are unnecessary.  Integer scalar multiples are implemented by those
operations.  Zero, input reads, copying and the selection of output
coordinates have zero arithmetic cost.
\end{theorem}

\paragraph{Proof outline.}
Optimize the weighted character inequality at the prescribed shape.
Integral spectral duality selects one finite integer decomposition
with a strict rank saving relative to the allowed slack.  Recurse on
that fixed decomposition and charge its fixed integer coefficients
at every level.  The coefficient identity keeps the first input to
the left of the second, so the same circuit works in every associative
ring, including rings without an identity.

\begin{proof}
Fix a character and order the shape weights \(a\ge b\ge c\).
Permute its parameters in the same way, and write them as
\(p_1,p_2,p_3\) so that its logarithmic matrix objective is
\(ap_1+bp_2+cp_3\).  If \(a,b,c>0\), substitute
\(A=bc,B=ac,C=ab\) into
\eqref{eq:matrix-integral-weighted-growth}.  It gives
\[
 ap_1+bp_2+cp_3\le\frac{(ab+ac+bc)^2}{4abc}.
\]
When \(a,b>0\) and \(0<c\le c_0:=ab/(a+b)\), use this inequality at
\((a,b,c_0)\) and \(p_3\ge0\) to obtain instead the bound
\(a+b\).  If \(c=0\), that bound follows directly from
\(p_i\le1\).  Thus in every case the character objective is at
most \(U(a,b,c)\).  The permutation was used solely on the numerical inequality.
Equation~\eqref{eq:matrix-integral-orientations} evaluates the tensor
in its original order, so we never have to exchange the factors of
a product over a noncommutative ring.

If all weights are zero, one ordered scalar multiplication suffices.
Otherwise choose a sufficiently large integer \(q\ge2\).  The
integer matrix tensor with dimensions
\(\lceil q^a\rceil,\lceil q^b\rceil,\lceil q^c\rceil\)
has every character value at most \(8q^{U(a,b,c)}\): each ceiling
contributes at most a factor two, and each character exponent is at
most one.  Choose \(q\) so that \(8<q^{\epsilon/4}\).
Spectral duality supplies an integer \(m\ge1\) and an exact
integer rank decomposition of its \(m\)-th power of rank \(r\)
such that
\[
 r<(q^m)^{U(a,b,c)+\epsilon/2}.
\]
Write \(Q=q^m\) and let \(d_1,d_2,d_3\) be its actual base
matrix dimensions.  They satisfy \(d_i\ge Q^{a_i}\).
Flattening over \(\mathbb Q\) gives
\(r\ge d_*:=\max\{d_1d_2,d_2d_3,d_3d_1\}\).

To specify the universal identity, let the coefficient arrays of
this base decomposition be \(\alpha,\beta,\gamma\), all integral.
For matrices \(X,Y\) of these dimensions the instruction for an
output entry is
\[
 (XY)_{ik}=\sum_{\ell=1}^{r}\gamma_{ik,\ell}
      \Big(\sum_{u,v}\alpha_{\ell,uv}X_{uv}\Big)
      \Big(\sum_{v',w}\beta_{\ell,v'w}Y_{v'w}\Big).
\]
Indeed the coefficient of \(X_{uv}Y_{v'w}\) is
\(\mathbf1_{u=i}\mathbf1_{v=v'}\mathbf1_{w=k}\) by the
integer tensor identity.  No monomial in the reverse order occurs.
Consequently any biadditive product between abelian groups can
replace the displayed product.  In particular one may use
rectangular block multiplication at every stage.
Let \(K\) bound the cost of the three base linear maps when each
integer multiple is formed by repeated addition and a possible
negation.  This is a finite constant fixed before \(N\) and \(R\).
The recursive preparation and reconstruction at depth \(t+1\) act
on blocks having at most \(d_*^t\) entries.  Each of the \(r\)
recursive products is computed once and reused.  Hence its actual
arithmetic cost satisfies
\[
 T(0)=1,\qquad T(t+1)\le rT(t)+K d_*^t,
 \qquad T(t)\le(1+K)(t+1)r^t.
\]
Choose \(t=\lfloor\log_QN\rfloor+1\).  Then
\(N<Q^t\le QN\), and \(d_i^t\ge N^{a_i}\).
Zero-padding inputs and selecting output entries give the requested
ceilings.  Since \(\log_Qr<U+\epsilon/2\), the displayed cost
is \(O(N^{U+\epsilon/2}(1+\ln N))\), which is
\(O(N^{U+\epsilon})\).  A fixed constant covers \(N=1\).

This is the recursion of Zhou and Wang
\cite[Section~8]{ZhouWangRings2026} with three distinct base
dimensions.  Even when \(d_i^t/N^{a_i}\) grows, the estimate
has charged the full padded computation.
\end{proof}

\begin{corollary}[The exponent over nonzero commutative rings]
\label{cor:matrix-commutative-ring-exponent}
Let \(R\) be a nonzero commutative unital ring.  In the formal
division-free arithmetic model with arbitrary constants from \(R\),
the rectangular exponent is \(U(a,b,c)\) for every nonnegative
shape triple.  The same upper bound is witnessed by the universal
integer circuits of the preceding theorem.
\end{corollary}

\begin{proof}
The upper bound has already been proved in a model that even charges
integer coefficient arithmetic.  For the lower bound choose a maximal
ideal \(\mathfrak m\) of \(R\).  The quotient
\(k=R/\mathfrak m\) is a field.  Apply the quotient map to every
constant and coefficient in any proposed formal circuit identity.
Addition, subtraction, multiplication, inputs and output coordinates
are preserved, so this gives a circuit of no greater size over \(k\)
with the same rectangular formal polynomial identity.  The exact
all-field rectangular theorem therefore gives a lower exponent
\(U(a,b,c)\).  Passing to a residue field would not be available
for arbitrary noncommutative or nonunital rings; no matching lower
claim for those rings is asserted here.
\end{proof}

There is no matching lower bound for \emph{each} associative
ring in the larger class.  For example, on an abelian group with
zero multiplication the output is always zero.  But a universal
algorithm works in particular over \(\mathbb Q\).  Its exponent
is therefore at least \(U\), so the infimum of universal integer
exponents equals \(U\).

\begin{corollary}[Asymptotic integer rank at a fixed format]
\label{cor:matrix-integer-format}
Let \(A,B,C\) be positive integers, \(F\) any field, and set
\(u=U(\ln A,\ln B,\ln C)\).  Then
\[
  \widetilde R_{\mathbb Z}(T_{A,B,C})
  =\widetilde R_F(T_{A,B,C})=e^u,\qquad
  \underline R_{\overline F}(T_{A,B,C})\ge\lceil e^u\rceil .
\]
Every exact bilinear algorithm over \(F\) needs at least
\(\lceil e^u\rceil\) products, and every formal arithmetic circuit
needs at least \(\lceil e^u/2\rceil\) nonscalar operations.
\end{corollary}

\begin{proof}
Apply the character estimate in the proof of
Theorem~\ref{thm:matrix-integral-rectangular-upper} to the exact
logarithms.  There is no ceiling loss in
\eqref{eq:matrix-integral-orientations}, so
\eqref{eq:matrix-integral-duality} gives
\(\widetilde R_{\mathbb Z}\le e^u\).
Reducing each coefficient through \(\mathbb Z\to F\) gives
\(\widetilde R_F\le\widetilde R_{\mathbb Z}\), and
\eqref{eq:matrix-fixed-field} gives equality throughout.
For the border assertion, a border decomposition of length \(r\)
places the \(j\)-th tensor power in the span of powers of
rank-at-most-\(r\) tensors over \(\overline F\), as in
Corollary~\ref{cor:matrix-tight}.  Its rank is therefore at most
\(\binom{\dim V+j-1}{j}r^j\), where \(V\) is the fixed ambient
tensor space.  Taking roots gives \(e^u\le r\).  Ordinary rank
dominates border rank.  The last bound follows by the same
bilinearization as in Lemma~\ref{lem:matrix-bilinearize}.
\end{proof}

For the finite format \((2^{15},2^{10},2^6)\) the exponent
computed in Section~\ref{sec:matrix-findings} gives asymptotic
integer rank \(2^{25}\).  No claim of a \(2^{25}\)-term
decomposition at this unpowered format is needed.

\subsection{The complete set of three wire prices}
\label{sec:matrix-price-body}

Knowing the best price of a single rectangular product determines
supporting planes of a set.  A direct sum poses a different
problem.  A character must price all its summands at once, and
its value on the sum is nonlinear in the three logarithmic prices.
We will need to know which points between the supporting planes
actually occur.

Let \(B_1=T_{2,1,1}, B_2=T_{1,2,1}, B_3=T_{1,1,2}\).
Write \(\mathcal P_F\) for the set of triples
\(p_i=\log_2\chi(B_i)\) from spectral points on three-tensors
over \(F\), and \(\mathcal P_{\mathbb Z}\) for the corresponding
image of the characters of \(\mathcal S\).
In \eqref{eq:matrix-integral-orientations} this order is
\((p_Y,p_Z,p_X)\).  In either case
\[
  \chi(T_{A,B,C})=A^{p_1}B^{p_2}C^{p_3}.
\]
Amanov, van den Berg and Zuiddam give the quadratic outer
bound in \cite[Proposition~4.14 and (4.4), pp.~28--29]{abvz}.
Huanyi Zhou proved equality after imposing the lower sum bound
over every field \cite[Section~4.3, Lemma~4.18, Theorem~4.19
and Remark~4.20, pp.~72--76]{HuanyiZhouSpectral2026}.
We use his argument by unique contact and star-convexity, writing
the contact vector and the endpoints of the segment explicitly
in terms of the tripod arms.  The integral bounds proved above
will allow us to identify the integer image as well.

\begin{theorem}[The rectangular spectrum over the integers and fields]
\label{thm:matrix-price-body}
For every field \(F\),
\[
 \mathcal P_F=\mathcal P_{\mathbb Z}=\mathcal P,
\]
where \(\mathcal P\) consists of the triples \(p\in[0,1]^3\)
satisfying \(\sum_i p_i\ge2\) and
\begin{equation}\label{eq:matrix-price-body}
 4(p_1x_2x_3+p_2x_1x_3+p_3x_1x_2)
           \le (x_1+x_2+x_3)^2\qquad (x_1,x_2,x_3\ge0).
\end{equation}
Equivalently, set \(s=\tfrac12\sum_i p_i\) and \(r_i=s-p_i\).
Within this cube and half-space, the quadratic tests reduce to
the single inequality
\[
          D_*(r)=s-\left(\sum_i r_i^{-1}\right)^{-1}\le1,
\]
with the boundary convention of Proposition~\ref{prop:matrix-tripod}.
\end{theorem}

\begin{proof}
\emph{The outer inclusions.}
Base change through \(\mathbb Z\to F\) respects both semiring
operations and every integer restriction.  Composing a field
character with this map shows that
\(\mathcal P_F\subseteq\mathcal P_{\mathbb Z}\).
The pairing bounds and Lemma~\ref{lem:matrix-weighted-character-growth},
including its limit at zero coordinates, give the cube and all
quadratic inequalities for \(\mathcal P_{\mathbb Z}\).

For the remaining half-space consider \(T_n\), indexing from zero.
Choose an integer \(m\) for which at least \(n^3/(3n-2)\) triples
satisfy \(i+j+k=m\).  Give the first leg the weight
\(i^2+2ij-2mi+m^2\), the second \(j^2+2jk-2mj\), and the
third \(k^2+2ki-2mk\).  The total is
\((i+j+k-m)^2\).  The leading tensor is a diagonal, since each
pair determines the missing index uniquely on this slice.
Integer degeneration monotonicity therefore gives
\[
 n^{p_1+p_2+p_3}\ge n^3/(3n-2).
\]
Letting \(n\to\infty\) gives the claimed half-space.

\emph{The radial boundary.}
Normalize \(\sum_i x_i=1\).  Here \(r_i\ge0\),
\(\sum_i r_i=s\) and \(p_i=r_j+r_k\) for complementary
indices.  Thus the left side of \eqref{eq:matrix-price-body}
becomes
\[
 4\sum_i r_i x_i(1-x_i)=s-\sum_i r_i(1-2x_i)^2 .
\]
When all \(r_i>0\), put \(h=(\sum_i r_i^{-1})^{-1}\).
Since the three numbers \(1-2x_i\) sum to one, Cauchy--Schwarz
gives \(\sum_i r_i(1-2x_i)^2\ge h\).
Equality occurs at
\begin{equation}\label{eq:matrix-price-normal}
                 x_i=\tfrac12(1-h/r_i).
\end{equation}
Each \(x_i\) is strictly between zero and \(1/2\).
When an \(r_i\) vanishes, set \(h=0\).  The sum of squares is
at least \(h\) and equals \(h\) when the corresponding \(x_i=0\)
and the other two equal \(1/2\).  This proves the equivalence.
Also \(D_*(r)\ge\max_i p_i\), since \(h\le\min_i r_i\).

This calculation gives Zhou's semidefinite description
\cite[(24)]{HuanyiZhouSpectral2026} directly.  Renumber sites
\(2,3,1\) as \(1,2,3\) so that wire \(i\) is opposite site \(i\).
Let \(P\) be symmetric with zero diagonal and \(P_{jk}=p_i\)
for complementary indices.  Write \(J\) for the all-ones matrix.
The bound by \(D_*(r)\) used only \(\sum_i x_i=1\), so it holds
even for signed \(x_i\) with this sum.  By homogeneity, and by
continuity when the sum is zero, the quadratic test therefore
holds for all real \(x\).  This is exactly \(J-2P\succeq0\).
Conversely, this matrix inequality gives the tests and its
two-by-two principal minors give \(0\le p_i\le1\).

\emph{Every point on the curved boundary is attained.}
The support function of \(\mathcal P_F\) on nonnegative weights
is \(U\).  In fact \eqref{eq:matrix-fixed-field} and spectral
duality give this first on logarithms of integer dimensions.
For general weights \(a_i\), use the dimensions
\(\lceil N^{a_i}\rceil\), divide by \(\ln N\), and pass to
the limit.  The error in the objective is uniform because
\(0\le p_i\le1\).  Compactness gives a maximizing character.

Take \(p\in\mathcal P\) with \(s>1\), so every \(r_i>0\).
Let \(d=D_*(r)\le1\) and \(q=p/d\).  By homogeneity and
\(d\ge\max_i p_i\), the point \(q\) belongs to \(\mathcal P\)
and attains equality in \eqref{eq:matrix-price-body} at
\eqref{eq:matrix-price-normal}.  For these \(x_i\) put
\[
       a_1=x_2x_3,\qquad a_2=x_3x_1,\qquad a_3=x_1x_2 .
\]
These weights lie in the strictly active branch of the rectangular
formula.  Indeed, with \(S=\sum_{i<j}a_i a_j=x_1x_2x_3\)
and \(P=a_1a_2a_3=S^2\), we have
\(S-2P/a_i=S(1-2x_i)>0\) for each \(i\).
Consequently \(U(a_1,a_2,a_3)=1/4\).  A field character with
this value has equality in the same quadratic test.

There is only one possible triple giving this equality.  To see it,
write \(r'_i\) for the arms of any such triple in \(\mathcal P\).
If one arm were zero, its half-sum would be one, and equality
would force \(1-2x_j=0\) at every positive arm.  This contradicts
\(x_j<1/2\).  Otherwise equality in Cauchy--Schwarz forces the
three numbers \(r'_i(1-2x_i)\) to agree, fixing all arm ratios.
The equation \(D_*(r')=1\) fixes their scale.  The maximizing
field character must therefore give \(q\).

\emph{Filling the segments.}
Strassen's theorem \cite[Theorem~3.10 and Corollary~6.6]{Strassen1988Original},
in the all-field form proved by Vrana and Zuiddam
\cite[Theorem~4.8, pp.~34--35]{VranaZuiddam2026Connected},
states that \(\mathcal P_F\) is star-convex with respect to
every point of the triangle
\[
 \Gamma=\operatorname{conv}\{(1,1,0),(1,0,1),(0,1,1)\}.
\]
These vertices are the logarithmic values of the three flattening
ranks.  The assertion means that each segment from any point of
\(\Gamma\) to any point of \(\mathcal P_F\) lies in
\(\mathcal P_F\), including its endpoints.  For \(s=1\) we
already have \(p\in\Gamma\).  For \(s>1\), the point \(p/s\)
belongs to \(\Gamma\), and
\[
       p\in [p/s,p/d],\qquad d\le1<s .
\]
The other endpoint \(p/d=q\) has just been realized over \(F\).
Hence \(p\in\mathcal P_F\).  This proves both equalities.
\end{proof}

\paragraph{A symmetric section.}
Put \(p_1=p_2=u,\ p_3=v\).  Then
\[
  \tfrac12\le u\le1,\qquad
             2-2u\le v\le4u(1-u).
\]
Indeed, at fixed \(x_3\) and \(\sum_i x_i=1\) the quadratic
expression is largest at \(x_1=x_2\).
For \(x_3<1\) put \(z=1/(1-x_3)\).  The tests become
\(v\le z^2-4uz+4u\) for \(z\ge1\).  Their minimum is at
\(z=2u\), since the lower plane and \(v\le1\) imply \(u\ge1/2\).
This gives the section in Figure~\ref{fig:matrix-price-section}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(318,220)
\put(38,24){\vector(1,0){202}}
\put(40,22){\vector(0,1){190}}
\put(245,22){\makebox(0,0)[l]{\(u\)}}
\put(29,211){\makebox(0,0){\(v\)}}
\put(40,20){\line(0,1){8}}
\put(40,9){\makebox(0,0){\(1/2\)}}
\put(220,20){\line(0,1){8}}
\put(220,9){\makebox(0,0){\(1\)}}
\put(36,204){\line(1,0){8}}
\put(27,204){\makebox(0,0){\(1\)}}
\put(27,24){\makebox(0,0){\(0\)}}
\thicklines
\qbezier(40,204)(130,204)(220,24)
\put(40,204){\line(1,-1){180}}
\put(100,144){\line(2,1){30}}
\put(100,144){\circle*{4}}
\put(130,159){\circle*{4}}
\thinlines
\put(130,159){\line(1,0){52}}
\put(186,159){\makebox(0,0)[l]{\(\left(\tfrac34,\tfrac34\right)\)}}
\put(100,144){\line(0,-1){30}}
\put(100,104){\makebox(0,0){\(\left(\tfrac23,\tfrac23\right)\)}}
\put(85,192.75){\line(2,1){24}}
\put(114,205){\makebox(0,0)[l]{\(v=4u(1-u)\)}}
\put(168,76){\line(1,0){54}}
\put(226,76){\makebox(0,0)[l]{\(v=2-2u\)}}
\end{picture}
\caption{The section \(p=(u,u,v)\) consists of all points
between the line and the parabola.  The marked segment on
\(u=v\) runs from the center of the flattening triangle to
the price maximizing square multiplication.  This is the section
and segment in Huanyi Zhou's Figure~4, with \((u,v)=(t,s)\)
\protect\cite[p.~76]{HuanyiZhouSpectral2026}.}
\label{fig:matrix-price-section}
\end{figure}

\subsection{Comparing direct sums}

For tensors \(A,B\), write \(A\lesssim B\) when, for each
\(n\ge1\), a direct sum of \(m_n\) copies of \(B^{\otimes n}\)
restricts to \(A^{\otimes n}\), where the positive integers
\(m_n\) satisfy \(m_n^{1/n}\to1\).
For direct sums of matrix products, Zhou
\cite[p.~76]{HuanyiZhouSpectral2026} evaluates this comparison
at the symmetric contact point \((3/4,3/4,3/4)\), obtaining
the necessary inequality on the sums of \((abc)^{3/4}\).
Using all points gives a sufficient criterion as well and permits
one to choose the restriction maps over the integers.

\begin{corollary}[Field-independent comparison of direct sums]
\label{cor:matrix-sums}
Let \(A,B\) be finite direct sums of matrix multiplication tensors
with positive integer dimensions.  For
\(A=\bigoplus_j T_{a_j,b_j,c_j}\) set
\[
             L_A(p)=\sum_j a_j^{p_1}b_j^{p_2}c_j^{p_3}
\]
and define \(L_B\) likewise.  The following are equivalent.
\begin{enumerate}
\item \(A\lesssim B\) over at least one field.
\item \(L_A(p)\le L_B(p)\) for every \(p\in\mathcal P\).
\item \(A\lesssim B\) by integer restrictions, hence by a single
choice of maps working over every field.
\end{enumerate}
\end{corollary}
\begin{proof}
By the representation theorem for a Strassen preorder
\cite[Theorem~2.13, p.~27]{ZuiddamDiss2020}, the asymptotic
restriction holds exactly when it holds after evaluating each
character.  Apply this to the field semiring and to \(\mathcal S\).
Additivity gives \(L_A,L_B\), and Theorem~\ref{thm:matrix-price-body}
identifies their full common domain.  Integer identities specialize
to every field.
\end{proof}

\paragraph{Why boundary tests do not suffice.}
For a positive integer \(m\) let \(mT\) denote a direct sum of
\(m\) copies of \(T\).  Take
\[
 A=\bigoplus_{i=1}^{3} 99 B_i,\qquad
 B=\left(\bigoplus_{i=1}^{3}30 B_i^{\otimes2}\right)
                 \oplus245\mathbf1 .
\]
Writing \(u_i=2^{p_i}\) gives
\[
 \begin{aligned}
 L_B(p)-L_A(p)
   &=30\sum_i u_i^2-99\sum_i u_i+245\\
   &=30\sum_i\left(u_i-\tfrac{33}{20}\right)^2-\tfrac1{40}.
 \end{aligned}
\]
At \(p_i=\log_2(33/20)\) for every \(i\), this equals \(-1/40\).
Yet the difference is strictly positive on the whole boundary of
\(\mathcal P\).  Indeed, any nonpositive value forces
\[
 \left|u_i-\tfrac{33}{20}\right|
      \le \frac1{\sqrt{1200}}<\frac3{100}\qquad(1\le i\le3).
\]
Since \((81/50)^3>4\) and \((42/25)^4<8\), every coordinate
\(p_i\) then lies strictly between \(2/3\) and \(3/4\).
This open cube lies in \(\mathcal P\), since the coordinate sum
exceeds two and, for \(\sum_i x_i=1\), we have
\(\sum_{i<j}x_ix_j\le1/3\).  The indicated negative value is
therefore attained at an interior point.  Even testing every
boundary price would miss the failure of \(A\lesssim B\).

\subsection{Scalar coefficients on the blocks}
\label{sec:matrix-coefficients}

One can multiply a block by a scalar instead of making several
copies of it. Over a field the only question about that scalar is
whether it is zero. Over \(k[t]\), a map producing a block with
coefficient \(t\) can use a block with coefficient \(1\), but
blocks divisible by \(t^2\) cannot suffice. Tensor powers add
orders of vanishing. We shall isolate all blocks with a prescribed
coefficient at once, at a cost polynomial in the power. This permits
us to vary the wire price independently of the size of the scalar.

Throughout this subsection \(R\) is a nonzero commutative ring with
identity. Write \([a]\) for the scalar three-tensor with entry \(a\).
Consider
\[
 A=\bigoplus_i [a_i]\otimes M_i,\qquad
 B=\bigoplus_j [b_j]\otimes N_j ,
\]
where the \(M_i,N_j\) are matrix multiplication tensors of arbitrary
positive integer dimensions and the lists are finite. Assume that
\((b_j)_j=R\) as an ideal. Thus \(B\) restricts to \(\mathbf1\).
Indeed, select one nonzero entry of each \(N_j\) and on one leg
apply the coefficients of a relation \(\sum_j d_j b_j=1\).
All three legs map to rank-one free modules.

Following Sheshadri \cite[Definition~2.2]{SheshadriCoefficients2026},
let \(c_n\) be the least \emph{positive} number of copies of
\(B^{\otimes n}\) whose direct sum restricts over \(R\) to
\(A^{\otimes n}\). The relative cost is
\(\rho_R(A\mid B)=\lim_n c_n^{1/n}\). The costs are finite by
coordinate expansion and the limit exists by submultiplicativity.
Thus \(A\lesssim B\) exactly when \(\rho_R(A\mid B)=1\).

Let \(\mathcal V(R)\) consist of all functions
\(\nu:R\to[0,1]\) with \(\nu(0)=0,\ \nu(1)=1\),
\(\nu(ab)=\nu(a)\nu(b)\) and
\(\nu(a+b)\le\max\{\nu(a),\nu(b)\}\).
Write \(\mathcal V_0(R)\) for those for which every integer has
value zero or one. Equivalently, on the fraction field of
\(R/\ker\nu\) the induced absolute value is trivial on its prime
field. For \(p\in\mathcal P\) set
\[
 L_A(p,\nu)=\sum_i \nu(a_i)L_{M_i}(p),\qquad
 H(E)=\max\left\{1,\ \max_{\substack{\nu\in E\\p\in\mathcal P}}
        \frac{L_A(p,\nu)}{L_B(p,\nu)}\right\},
\]
using the corresponding formula for \(B\). Some \(b_j\) has value
one by the unit ideal assumption. Both sets of seminorms are compact
in the product topology, being closed in \([0,1]^R\), and both
contain the functions \(\nu_{\mathfrak p}=\mathbf1_{R\setminus
\mathfrak p}\) for prime ideals \(\mathfrak p\).

For scalar blocks alone, \(M_i=N_j=\mathbf1\), Sheshadri
\cite[Proposition~3.5, p.~33]{SheshadriCoefficients2026}
proves the exact relative-cost formula over every ring considered
here. For rank, his Theorem~4.6 (p.~42) gives the maximum over
residue fields for \emph{arbitrary} tensors over algebras over a
field and over rings of positive characteristic. In the following
result the matrix blocks can have different shapes. For these blocks
the rank formula applies also in mixed characteristic. The
relative-cost bounds pair each wire price with a scalar seminorm.

\begin{theorem}[Independent tests for coefficients and dimensions]
\label{thm:matrix-weighted-sums}
For these scalar multiples of matrix products,
\begin{equation}\label{eq:matrix-compared}
 H(\mathcal V_0(R))\ \le\ \rho_R(A\mid B)\
                      \le\ H(\mathcal V(R)).
\end{equation}
The two tests coincide if \(R\) is an algebra over a field or has positive
characteristic. Over every \(R\), if either list of coefficients
consists entirely of units, the exact cost is obtained by using
only the \(\nu_{\mathfrak p}\) in \(H\). In particular
\begin{equation}\label{eq:matrix-weighted-rank}
 \widetilde R_R(A)
 =\max_{\mathfrak p\in\operatorname{Spec}R}\ 
   \max_{p\in\mathcal P}\sum_{a_i\notin\mathfrak p} L_{M_i}(p).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Upper bound.}
Sheshadri's dual formula
\cite[Lemma~3.4, Theorems~2.15 and~2.17]{SheshadriCoefficients2026}
applies to a source restricting to \(\mathbf1\) and any target.
It expresses the cost as the larger of one and the supremum of
\(\lambda(A)/\lambda(B)\) over spectral characters, extended to all
tensors by \(\lambda(T)=\lambda(\mathbf1\oplus T)-1\).
The extension preserves sums and products and assigns
\(\nu(a)=\lambda([a])\) in \(\mathcal V(R)\).
Pulling the character back along \(\mathbb Z\to R\) on the integral
tensors dominating \(\mathbf1\) gives one \(p\in\mathcal P\) by
Theorem~\ref{thm:matrix-price-body}. Hence
\(\lambda(A)=L_A(p,\nu)\), and likewise for \(B\) with the
\emph{same} pair. This proves the upper bound. The duality argument
alone does not show that arbitrary pairs can be used in the other
direction.

\emph{Extracting a coefficient.}
Fix \(p\in\mathcal P\), \(\nu\in\mathcal V_0(R)\). We first prove
that a single restriction from \(B\) to \(A\) forces
\(L_A(p,\nu)\le L_B(p,\nu)\). Map the restriction to
\(K=\operatorname{Frac}(R/\ker\nu)\), and let \(k\) be its prime
field. We use \(\nu\) also for the absolute value on \(K\).
The images of the scalars and all entries of the three restricting
maps form a fixed list of \(d\) elements of \(K\) of value at most
one. Let \(W_N\) be the \(k\)-span of monomials in this list of
degree at most \(N\). Then
\[
 \dim_k W_N\le \binom{N+d}{d},\qquad
 \nu(w)\le1\quad(w\in W_N).
\]
The second statement uses triviality on \(k\).

Raise the given restriction to the \(N\)-th tensor power. Fix
multiplicities \(u_i\ge0\), \(\sum_i u_i=N\), of the target
letters. All words with these multiplicities carry the same
scalar \(a=\prod_i a_i^{u_i}\). Project onto their direct sum,
writing \(D_u\) for the sum with coefficients removed. Ignore
types with \(\nu(a)=0\). Denote a source word by \(J\), its
coefficient by \(b_J\) and its unweighted tensor by \(N_J\).
The projected identity over \(K\) reads
\[
 a D_u=\sum_J b_J
       (X_J\otimes Y_J\otimes Z_J)N_J ,
\]
where every matrix entry lies in \(W_N\). Indeed, each is a product
of \(N\) entries of the original maps, or zero. The rectangular
blocks of the three maps have all target words of the chosen type
as their common output index set.

On \(W_{4N}\) choose a \(k\)-linear functional \(\ell\) sending
\(a\) to one and vanishing on
\(\{w\in W_{4N}:\nu(w)<\nu(a)\}\).
This is possible since the latter set is a \(k\)-subspace missing
\(a\). Applying \(\ell\) entrywise kills all source words with
\(\nu(b_J)<\nu(a)\). To see the cost of the other words, write
\(X_J=\sum_s w_s X_{Js}\) in a basis of \(W_N\), and similarly
for \(Y_J,Z_J\), with matrices over \(k\). Then
\begin{equation}\label{eq:matrix-coefficient-extraction}
 D_u=\sum_{\nu(b_J)\ge\nu(a)}\ \sum_{s,t,h}
  \ell(b_J w_s w_t w_h)
  (X_{Js}\otimes Y_{Jt}\otimes Z_{Jh})N_J .
\end{equation}
Absorb the scalar on the first leg. This is a restriction over
\(k\) from at most \((\dim_k W_N)^3\) copies of the direct sum of
the surviving source words. The maps on different summands may
have overlapping images, since the source has no cross terms.

\emph{Testing and taking roots.}
By Theorem~\ref{thm:matrix-price-body} the price \(p\) is available
over \(k\). Apply it to \eqref{eq:matrix-coefficient-extraction}
and multiply by \(\nu(a)\) to obtain
\[
 \nu(a)L_{D_u}(p)
 \le(\dim_k W_N)^3\sum_J\nu(b_J)L_{N_J}(p)
 =(\dim_k W_N)^3 L_B(p,\nu)^N .
\]
Summing the left side over types gives \(L_A(p,\nu)^N\).
The number of types is at most \((N+1)^{\#\{i\}}\), so taking
\(N\)-th roots and letting \(N\) tend to infinity proves the
claim for a single restriction. Apply that claim to the restriction
defining \(c_n\) with \(n\) fixed. Then
\(L_A(p,\nu)^n\le c_n L_B(p,\nu)^n\). Taking \(n\)-th roots
proves the lower bound in \eqref{eq:matrix-compared}.

\emph{When the bounds agree.}
Every unit has value one. If \(R\) is an algebra over a field, each nonzero
integer image is a unit. In positive characteristic the prime
subring is finite, so the powers of any element of it take only
finitely many values. Either observation gives
\(\mathcal V_0(R)=\mathcal V(R)\).
For arbitrary \(R\), the ideals
\(\mathfrak p=\{\nu=0\}\) and \(\mathfrak q=\{\nu<1\}\) are
prime and
\[
 \nu_{\mathfrak q}\le\nu\le\nu_{\mathfrak p}.
\]
For unit source coefficients, replace \(\nu\) by
\(\nu_{\mathfrak p}\) to increase the numerator weakly while
fixing the denominator. For unit target coefficients use
\(\nu_{\mathfrak q}\) to decrease the denominator weakly with
fixed numerator. This proves the claim about prime ideals.
Taking \(B=\mathbf1\) gives \eqref{eq:matrix-weighted-rank}
unless the maximum there is zero. In that case all \(a_i\) are
nilpotent, so some tensor power of \(A\) is zero, giving the
stated rank even though the copy cost is one.
\end{proof}

\paragraph{Which orders of vanishing matter?}
For \(R=k[t]\) and scalar coefficients \(t^{e_i},t^{f_j}\),
with at least one \(f_j=0\), the exact tests for \(A\lesssim B\) are
\[
 \sum_i z^{e_i}L_{M_i}(p)\le\sum_j z^{f_j}L_{N_j}(p)
 \qquad(0\le z\le1,\ p\in\mathcal P),
\]
where \(0^0=1\). Every \(z\) occurs by the \(t\)-adic order, with
the trivial absolute value at \(z=1\). Reduction to fields sees
only \(z=0,1\). For two scalar blocks on each side with exponents
\((0,1)\) and \((0,2)\), both endpoint ratios are one, whereas
\((1+z)/(1+z^2)\) has maximum \((1+\sqrt2)/2\) at \(z=\sqrt2-1\).
This is Sheshadri's discrete valuation example
\cite[Theorem~2.21 and Example~2.22, p.~26]{SheshadriCoefficients2026}
applied here over the polynomial ring. The scalar and wire tests
can both require interior points, for different reasons. For a
seminorm nontrivial on the prime field, the small-value set used
in the extraction need not be a vector space over that field.
We leave open whether the upper bound in \eqref{eq:matrix-compared}
is always exact in mixed characteristic.

\section{Boolean circuits for independent lists}
\label{sec:matrix-boolean-transfer}

The Boolean lower bound for one list was observed by Arnon
\cite{ArnonCircuit2026} and Cruz \cite[Theorem~1.1]{CruzDistinct2026}.
Robin \cite[Theorem~1.1]{RobinDistinct2026} gives a Lean proof
relative to the network theorem. Weis
\cite[Sections~3--4]{WeisListCircuits2026} gives both the exact
trimmed count below and the bound for a conjunction of independent
instances. Bhattacharjee
\cite[Proposition~14.9 and Corollary~14.12(i)]{BhattacharjeeDistinct2026}
derives an explicit gate bound for this conjunction even for
\(t\le 2^{w^{1+\eta}}\), with some \(\eta>0\), using
\texttt{manyList\_full} of OpenAI
\cite[BatchDescent.Hard]{OpenAIMatrixFormal2026}, which charges
vertices and exterior bits. We use the volume bound of
Theorem~\ref{thm:matrix-many}, which charges vertices and all wires.

The key property of a deterministic circuit is that every input has
one consistent assignment of internal bits.  This makes a sum
over those bits valid even in characteristic two.  The use of
equality trees to implement fan-out is the normal factor-graph
construction of Forney and Vontobel \cite{ForneyVontobel2011v1}.
We count unequal gate arities and unused inputs explicitly and
pass to separate outputs and arbitrary list lengths.

A Boolean circuit here is a finite acyclic circuit with named input bits, arbitrary Boolean
gates of fan-in at most two, and designated outputs. Its size counts
all non-input gates, including nullary constant gates. Fan-out is
unrestricted. The circuit may depend arbitrarily on its input length.
There is no uniformity assumption.

\begin{lemma}[A charged deterministic truth-table encoding]
\label{lem:matrix-boolean-trivalent}
Let a one-output Boolean circuit with \(B\) named input bits have
\(S\) gates in this model. Over every field \(k\), its exact zero-one
output function is represented by a trivalent bit tensor network of
volume at most
\[
                         5S+2B.
\]
If all \(B\) inputs are used after removal of gates that do not
feed the output, the volume is at most \(5S-2B+4\).
The network has exactly the original \(B\) exterior bits. All its
vertex entries lie in \(\{0,1\}\subset k\). For each exterior input,
there is exactly one internal assignment satisfying all gate and
copying constraints before the output is pinned.
\end{lemma}

\paragraph{Proof outline.}
Use the relation of each deterministic gate, split each fan-out by a
binary tree of equality tensors, and pin the single output to one.
Count uses of signals before introducing the copying vertices.
Acyclicity gives uniqueness of the internal assignment, so the
contraction represents the Boolean answer even in positive
characteristic.

\begin{proof}
Delete gates that do not feed the designated output; this does not
increase \(S\). A gate with \(a\le2\) input bits and Boolean function
\(g\) receives the table
\[
             G(z_1,\ldots,z_a,y)
                  =\mathbf 1_{\{y=g(z_1,\ldots,z_a)\}}.
\]
This includes the unary table fixing the output of a nullary constant
gate. There is one distinct input port for each use of a signal: in
particular, using the same signal twice at one gate creates two uses.
Count the designated output pin as one further use. If \(d_v\) is the
number of uses of input or gate signal \(v\), then
\[
                     \sum_v d_v\le2S+1.
\]
For \(d_v\ge2\), a rooted binary tree with \(d_v\) leaves has
\(d_v-1\) internal vertices. Put the equality table
\(\mathbf 1_{\{x=y=z\}}\) at each such vertex. Its root receives the
signal, and its leaves connect separately to its uses. For \(d_v=1\)
connect the signal directly. An input bit with no use remains a named
exterior bit incident to the unary all-ones table. Every retained gate
has a used output. Finally attach the unary table
\(\mathbf 1_{\{y=1\}}\) to the designated output.

Let \(s\le S\) be the number of remaining gates, \(a\le2s\)
the sum of their input arities and \(b\le B\) the number of used
inputs.  The sum of the use counts is exactly \(a+1\), and
exactly \(s+b\) of those counts are positive.  Thus the number of
copying vertices is \(p=a+1-s-b\).  Counting the unused-input
tables and the pin gives \(v=s+p+B-b+1\) vertices.  Count each
internal wire at its producing gate or copying vertex.  There
are \(s+2p\) such wires and \(B\) exterior wires.  Hence
\[
  \operatorname{vol}=v+s+2p+B=3a-s+2B-4b+4 .
\]
When \(b\ge1\), this is at most \(5s+2B\).  If \(b=0\),
acyclicity forces a nullary gate and \(a\le2s-2\), which gives
the same bound.  For \(b=B\) one gets \(5s-2B+4\), with
equality for binary gates, as in Weis's trimmed count.
For instance, on two named inputs a single AND gate has one
output pin, no copying vertices and three wires, giving volume
\(5\).  If one input feeds both slots and the other is unused,
one copying vertex and one unused-input table give volume \(9\).

Fix the exterior input. Following the original circuit in topological
order determines each gate output. Every equality tree then determines
all the copies of that signal uniquely. Conversely, any assignment
satisfying the gate and equality tables must have precisely those
values. The unused-input tables contribute one. Hence exactly one
internal assignment contributes before the final pin. After the pin,
that assignment contributes one if the circuit accepts and zero
otherwise. The contraction is therefore the Boolean answer as an
element of \(k\), without a sum of multiple accepting witnesses or any
characteristic restriction.
\end{proof}

\begin{corollary}[Bounded-fan-in circuits for independent lists]
\label{cor:matrix-boolean-distinctness}
There are constants \(c,\sigma>0\) and \(w_0\) such that the following
holds for every integer \(w\ge w_0\) and \(1\le t\le2^w\). Put
\(B=t\,2w\,2^w\). A Boolean circuit that accepts precisely when each
of \(t\) independently specified lists of \(2^w\) words, each word
of length \(2w\), has distinct entries has at least
\[
                         cB(\log_2 B)^\sigma
\]
gates. The same lower bound, after changing \(c\), holds when the
circuit has one distinctness output for each list.
\end{corollary}

\begin{proof}
Fix the field \(\mathbb F_2\) and take \(\sigma>0\) from the
independent-list volume theorem. This is one fixed field for the entire
family. The Boolean acceptance function is exactly
\(D_w^{\otimes t}\), since the product of zero-one answers is their
conjunction. Every input bit matters.  In its list give two words values that
differ only at that bit and make all other words different from
these and each other.  Choose all other lists distinct internally.
Flipping the chosen bit changes the answer.  Thus all \(B\) inputs
are used, and the lemma with Theorem~\ref{thm:matrix-many} gives
\[
                      5S-2B+4>Bw^\sigma.
\]
In particular \(S>Bw^\sigma/5\) for the indicated range, and
\[
       \log_2 B=\log_2t+w+\log_2(2w)\le3w
                      \qquad(w\ge2,\ t\le2^w).
\]
The claimed estimate follows with a constant independent of \(w,t\).
For \(t\) separate outputs, append a binary conjunction tree with
\(t-1\) gates. Since \(B/t=2w2^w\), this additive term is absorbed
in the lower bound uniformly for all sufficiently large \(w\).
\end{proof}

\begin{corollary}[Arbitrary numbers of records]
\label{cor:matrix-boolean-distinctness-rounded}
For every sufficiently large integer \(M\), set
\(w=\lceil\log_2 M\rceil\). For every \(1\le t\le M\), exact
distinctness testing within each of \(t\) independent lists of \(M\)
words of \(2w\) bits requires
\[
            \Omega\bigl(B(\log_2 B)^\sigma\bigr)
              \quad\text{gates},\qquad B=2twM,
\]
with one common positive \(\sigma\) and uniform implied constant.
The conclusion holds both for a single conjunction output and for
separate outputs for the lists.
\end{corollary}

\begin{proof}
Put \(A=2^{w-1}\) and \(t'=\min\{t,A\}\). Then
\(A\le M\le2A\) and \(t'\ge t/2\). In each of \(t'\) lists,
reserve \(A\) positions for arbitrary words of \(2(w-1)\) bits with
two zero bits prefixed. Fill the remaining positions with distinct
fixed words having first bit one. These fixed words cannot collide
with an active word. Pin every other list to a fixed distinct list.
The restricted acceptance function is exactly
\(D_{w-1}^{\otimes t'}\).  There is no test of distinctness between
different lists.

Substituting constants into a gate truth table yields a truth table
of no larger arity. Thus restriction does not increase the number
of gates in the stated model. Its number of active input bits is
\[
        B'=2t'(w-1)A\ge B/8\qquad(w\ge2),
\]
and \(t'\le2^{w-1}\). The preceding proof gives a lower bound
\(\Omega(B'(w-1)^\sigma)\). Since
\(\log_2 B\le3w\) and \(w-1\ge w/2\), this is the asserted
uniform estimate. Separate outputs again cost only a conjunction
tree to reduce to the one-output problem.
\end{proof}

These are deterministic bounded-fan-in Boolean circuit statements.
They also apply to every fixed finite Boolean gate basis by a constant
cost conversion to fan-in two. If constants are free in the size
convention, two shared constant gates suffice and do not affect the
asymptotic bound. The argument uses the proved volume lower bound and
the forward circuit encoding.  It does not require an efficient
evaluation of arbitrary tensor networks. It asserts no lower bound
for a different unbounded-fan-in, word-operation, or randomized model.

\section{Division-free arithmetic, parameter tests and finite rank}
\label{sec:matrix-formal-nearest}

\begin{remark}[Exact arithmetic and coefficient-ring model maps]
\label{rem:matrix-formal-models}
In the division-free model used for the matrix exponent in
\cite{OpenAIMatrixFormal2026}, the operations are addition,
subtraction and multiplication, with inputs and constants free.
Correctness is a polynomial identity, including over finite
fields.  Row, inner and column weights in the notation of
\texttt{FormalAdmissibleExponent} are
\((w_{31},w_{12},w_{23})\).  Clip the three weights at zero,
then sort them as \(x\ge y\ge z\).  In this model over every
field the exponent is
\[
 x+y+\frac{\bigl((x+y)z-xy\bigr)_+^2}{4xyz},
 \qquad u_+=\max(u,0),
\]
with zero correction on coordinate planes.  In particular the
square exponent is \(9/4\) and the dual exponent is \(1/2\).
Corollary~\ref{cor:matrix-commutative-ring-exponent} gives the
same formula for nonzero commutative rings with identity.
\end{remark}
\begin{proof}
The field lower bound allows division gates, so it applies to
division-free circuits.  The integer algorithm of
Theorem~\ref{thm:matrix-integral-rectangular-upper} uses only
ordered products, additions and negations.  A subtraction from
zero implements each negation at unit cost.  Thus both bounds hold
with the stated operations.  The coefficient identity gives
polynomial correctness without assumptions on field size.
Permutations of legs and their indices preserve rank, and the
arithmetic upper bound was established in the original order of
the inputs.

The definition takes \(\tau\) to be admissible when for every
\(\varepsilon>0\) a constant bounds all positive integer scales
by \(N^{\tau+\varepsilon}\).  Its infimum equals the infimum
of ordinary big-O exponents.  Every ordinary upper exponent is
admissible.  Conversely, admissibility at \(\tau\) gives ordinary
exponent at most \(\tau+\varepsilon\) for every positive
\(\varepsilon\).  The sets are nonempty by naive multiplication
and bounded below by the flattening lower bounds.  At a negative
weight the ceiling format is identically one, so clipping to zero
is exact.  For sorted nonnegative weights \(x\ge y\ge z\),
the active branch identity is
\[
 \frac{(xy+xz+yz)^2}{4xyz}
       =x+y+\frac{((x+y)z-xy)^2}{4xyz}.
\]
For \(x+y>0\) and \(z\le xy/(x+y)\) the positive part of \((x+y)z-xy\)
vanishes \emph{before} squaring.  On coordinate planes the stated
convention agrees with the separately proved formula.
Restricting the dual supremum to \([0,1]\) preserves its value
by Corollary~\ref{cor:matrix-dual-exponent}.
\end{proof}

\subsection{The one-parameter test}

The specialization from Corollary~\ref{cor:matrix-sharedprice}
to \texttt{SharedPrice} in \texttt{Prices.Sync}
\cite{OpenAIMatrixFormal2026} merits care.  Over an algebraically
closed field take one opening, one polynomial parameter and a
finite excluded set \(B\).  The hypothesis is multiplicative.
For every \(s\notin B\) and every finite word \(i_1,\ldots,i_m\)
it asks that
\[
  f(T)\le\prod_{j=1}^m p_{i_j}
  \quad\text{if}\quad
  T\otimes\mathbf1_{\rm open}\le
                      \bigotimes_{j=1}^m U_{i_j}(s),
\]
where \(f\) is a monotone unital semiring homomorphism to
\(\mathbb R\).  Here the left side in the restriction is \(T\)
with a one-dimensional leg adjoined.  Closing the right-hand
tensor at the opening gives just such a test.  Conversely any
restriction to a tensor with that one-dimensional leg is a
closure followed by restrictions at the base sites.  Monotonicity
thus makes the two tests equivalent.

The one-site base has no such character, since its unit is
equivalent to the sum of two copies of itself.  In the other
cases \(f\ge0\) by monotonicity.  Testing the zero tensor on
one letter gives \(p_i\ge0\).  For a family not identically zero,
some \(s\notin B\) gives a nonzero tensor, since the field is
infinite.  Projection onto a nonzero entry and rescaling give
the unit and hence \(p_i\ge1\).  Remove identically zero
families, which satisfy even a zero bound.  Taking
\(H=\ln f\) and \(h_i=\ln p_i\) gives the finite-list tests of
Corollary~\ref{cor:matrix-sharedprice}.  Whenever simultaneous
pricing holds, exponentiating the conclusion gives the desired
single extension.  This is a conditional implication.  Over the
algebraic closure of a finite field the proof of
Corollary~\ref{cor:matrix-contact-tripod} forces contact.
The corresponding implication from failure of the one-parameter
property is \texttt{contact\_of\_not\_shared} in
\texttt{Valued.Shared} \cite{OpenAIMatrixFormal2026}.

\subsection{Distinct circuit models and a finite-format obstruction}

The circuit consequence should also be distinguished from the
comparator-circuit model in G\'al and Robere
\cite{GalRobere2020}.  Comparator gates do not permit arbitrary
copying of their wires, whereas the Boolean encoding above permits
unrestricted fan-out and charges its equality trees.  Matrix rank,
trivalent tensor volume, comparator size and arbitrary bounded-fan-in
Boolean size are therefore separate statements with explicit maps.
No quantum-query, randomized or unbounded-fan-in lower bound is
inferred from the list theorem.

\subsection{Which changes of rows preserve a finite degeneration?}
\label{sec:matrix-character-rows}

There are two distinct tests at finite size. For example, at
\(n=8\), Corollary~\ref{cor:matrix-tight} requires
\(\underline R(T_{2^n})\ge2^{18}\). Hence a proposed upper
bound \(2^{2n+1}=2^{17}\) cannot hold. This numerical comparison
is in \cite[Section~2.4]{OpenAIMatrix2026} for the bound in
\cite[Theorem~1.4]{Sun2026v1}. It does not say which changes
of coordinates are available in a local construction. We determine
these for the following family of rows. The test is before
identifying any of the output variables.

Use the five copies of the cubic tensor in
\cite[Section~9.5, (9.11)--(9.15) and Appendix~A.7, pp.~55--56]{Sun2026v1},
over a field of characteristic different from two. In each copy
the tensor is
\[
  \sum_{i=1}^{3}(x_0 y_i z_i+x_i y_0 z_i+x_i y_i z_0)
       +x_0y_0z_\infty+x_0y_\infty z_0+x_\infty y_0z_0.
\]
Write \(e_i\) for the \(i\)-th coordinate row of length ten,
\(J\) for the permutation swapping the halves, and
\(L=(0,0,0,0,0,1,1,1,1,1)^{\mathsf T}\). Take the rows
\[
\begin{aligned}
 B:\ &e_2,e_3,e_4,\quad 2e_1-e_6+e_j\quad(7\le j\le10),\\
 D:\ &e_j-e_{10}\quad(7\le j\le9),\quad e_2,e_3,e_4,\\
     &-\tfrac12e_1-e_2-e_3-e_4+\tfrac14(e_6-e_{10}),\\
 c:\ &e_1+(e_6-e_{10})/2.
\end{aligned}
\]
On \(H=\mathbb F_2^4\) use the binary integer labels
\(\xi=(0,3,4,9,12)\). Put \(s_i(\delta)=(-1)^{\langle i,\delta\rangle}\)
and let \(\Sigma_\delta\) have diagonal
\((s_{\xi_j}(\delta))_{j=1}^5\) repeated twice. Direct multiplication
with \(S=\operatorname{diag}(s_3,s_4,s_9)(\delta)\) gives
\[
 M_\delta=B\Sigma_\delta JD^{\mathsf T}=
 \begin{pmatrix}
 S&0&0\\0&S&(I_3-S)\mathbf1\\0&0&1
 \end{pmatrix},\qquad M_\alpha M_\beta=M_{\alpha+\beta}.
\]

Here is the substitution in coordinates. Use seven independent
variables each in columns \(P,Q\), and two scalar variables \(U,V\).
For matrices \(A_\alpha,E_\beta\) with seven rows and ten columns
put
\[
       a=P^{\mathsf T}A_\alpha,\quad
       b=Q^{\mathsf T}E_\beta+Uc,\quad z=Vc .
\]
In copy \(j\) use
\[
 \begin{array}{c|cc}
     &0&\infty\\ \hline
 X&t^{-2}\bar X+t a_j & t a_{5+j}\\
 Y&t^{-2}\bar Y+t b_j & t b_{5+j}\\
 Z&t^{-2}\bar Z+t z_j & t z_{5+j}+\mathbf1_{j=1}t^4\bar Z'
 \end{array}
\]
with each satellite coordinate \(i=1,2,3\) equal to \(t\) times
its own variable. Multiply the entire \(X,Y,Z\) substitutions in
this copy by \(s_{\xi_j}(\alpha),s_{\xi_j}(\beta),s_{\xi_j}(\gamma)\)
respectively. On the closed locus \(\gamma=\alpha+\beta\) their
product is one.

\begin{proposition}\label{prop:row-freedom}
Allow the changes
\[
 A_\alpha=U_\alpha B\Sigma_{\lambda_\alpha},\qquad
 E_\beta=V_\beta^{\mathsf T}D\Sigma_{\mu_\beta},
 \qquad U_\alpha,V_\beta\in\operatorname{GL}_7,
 \quad \lambda_\alpha,\mu_\beta\in H .
\]
Keep the two scalar rows equal to \(c\). On every closed triple
require all negative powers to vanish and the coefficient of
\(\bar Z\) bilinear in \(P,Q\) to be \(P^{\mathsf T}M_\gamma Q\).
These requirements are equivalent to
\[
 \lambda_\alpha=\mu_\beta=0,\qquad
 U_\alpha=M_\alpha W,\qquad V_\beta=W^{-1}M_\beta
\]
for a single \(W\in\operatorname{GL}_7\).
The scalar pairing then has coefficient one, and the cross
pairings of regular and scalar rows vanish.
\end{proposition}

\begin{proof}
The only possible negative degree is \(-3\), from two barred
variables and one entry of the second half of a row. Its vanishing
is precisely \(A_\alpha L=E_\beta L=0\), since \(cL=0\).
With \(s_i=s_i(\delta)\),
\[
\begin{aligned}
 (B\Sigma_\delta L)^{\mathsf T}
    &=(0,0,0,s_3-1,s_4-1,s_9-1,s_{12}-1),\\
 (D\Sigma_\delta L)^{\mathsf T}
    &=(s_3-s_{12},s_4-s_{12},s_9-s_{12},0,0,0,(1-s_{12})/4).
\end{aligned}
\]
Both tests separately force \(\delta=0\), since \(3,4,9,12\)
span \(H\). Thus the internal signs are trivial. The pairing is
now \(U_\alpha BJD^{\mathsf T}V_\beta=U_\alpha V_\beta\).
Setting first \(\alpha=0\) and then \(\beta=0\) determines the two
families with \(W=U_0\). Conversely these families give
\(M_\alpha M_\beta=M_\gamma\). The other assertions follow from
\(cJc^{\mathsf T}=1\) and \(BJc^{\mathsf T}=DJc^{\mathsf T}=0\).
The satellites have degree one and the \(t^4\) term contributes
\(\bar X\bar Y\bar Z'\) once.
\end{proof}

The distinction matters for the local identity in
\cite[Lemma~9.3, p.~33, and Appendix~A.7, p.~56]{Sun2026v1}.
The three signs on an entire copy multiply to one on the closed
locus. Thus they leave no additional factor \(\Sigma_\gamma\)
between the two regular rows in the pairing. Applying also the
row signs in (9.15) and \(c\Sigma_\gamma\) on the \(Z\) side gives
\[
 [t^{-3}\bar X\bar Y V]=c\Sigma_\gamma L=(1-s_{12}(\gamma))/2.
\]
This is nonzero for half the \(256\) closed pairs. The two
regular-row tests leave only \(\alpha=\beta=0\), and the regular
pairing becomes \(M_\alpha M_{\alpha+\beta}M_\beta=I_7\).
Taking \(W=I_7\) in Proposition~\ref{prop:row-freedom} supplies
the prescribed closed-locus coefficients. The calculation does
not impose vanishing off this locus or supply the subsequent
global degeneration.

\paragraph{Authorship of the cited arguments.}
Amanov, van den Berg and Zuiddam disclose proof assistance by
language models and retain responsibility for their exposition
and barrier argument \cite{abvz}.  L\"u names GPT~6.1 Sol and
Deepseek~V4.1 Flash \cite{lu}.  Uzna\'nski attributes the proof,
analysis and writing of his version-two note to OpenAI Codex
(GPT-6.1) \cite{uznanski}.  Vassilevska Williams credits ChatGPT
and Claude among the tools used for the rectangular argument
\cite{WilliamsRectangularExact}.  Weis credits Claude (Anthropic)
for help with the observation, exposition and accompanying
formalization \cite{WeisListCircuits2026}.  Vrana and Zuiddam
attribute the ideas to the authors and describe use of Claude,
ChatGPT and GPT-6 Astra in developing and checking proof details
\cite[p.~59]{VranaZuiddam2026Connected}.  Sun acknowledges
AI assistance and AI production of the tables and numerical data
\cite{Sun2026v1}.

\clearpage
\def\chaptermarktext{VI\qquad Sunflower bounds and random petals}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v6.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v6.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{VI\quad Sunflower bounds and random petals}
\refstepcounter{bookpart}\label{chapter-6}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter VI\par\smallskip
\noindent\LARGE\bfseries\color{ink}Sunflower bounds and random petals\par}
\medskip
{\small\noindent Let \(N\ge1\) distinct sets have size at most \(k\ge1\).
Retain each element independently with probability at least
\(0<\delta<1\). For fixed \(r\ge3\), the probability that
no \(r\)-sunflower has all its petals in the retained set is
\[
 O_{r,\delta}\left(\frac1{N\sqrt k}
          \left(\frac{b_r+1-\delta}{\delta}\right)^k\right),
\]
where \(b_r\) is the optimal exponential base for ordinary
sunflower-free families. The core is unrestricted. A weighted
inequality allows conditions on the tuple of sets and charges
the asymptotic rank of the corresponding arrays on each link.
We also obtain finite bounds for disjoint subsets of equal sum.\par}
\medskip

\section{Sunflowers with conditions on the petals}
\label{sec:sunflower-findings}

Erd\H{o}s and Rado \cite[p.~86]{ER} asked how large a family of
\(k\)-sets can be if it avoids \(r\) distinct members with the same
pairwise intersection. OpenAI \cite[Theorem~1.1]{OpenAISunflower2026}
bounded the size exponentially in \(k\) for each fixed \(r\).
Here the problem is to find a sunflower whose petals all lie
inside a single random set. Its core may lie anywhere. How does
the failure probability depend on the individual retention
probabilities, and what if an additional constraint specifies
which tuples may be used?

We develop a weighted form of the reduction of Alweiss, Lovett,
Wu and Zhang \cite[Lemma~5.4 and Theorem~5.7]{ALWZ}. The key
quantity is the number of family members that can fit into the
union of one member \(A\) and a random set \(W\). Once \(W\)
outside \(A\) is known, this number is fixed. Each element of a
candidate outside \(W\) lowers its remaining uniformity by one.
Keeping the distribution of this saving gives
Theorem~\ref{cor:sunflower-random-petals}. With fixed \(0<\delta<1\) as
a lower bound on retention and a fixed exponential bound on the
link sizes, this saves a factor of order \(\sqrt k\) over using
the mean of the same exponential majorant
(Corollary~\ref{cor:sunflower-tilt}).

An array on the members can specify the allowed tuples. The
asymptotic rank of its restriction to each link then enters
the same probability bound. For a trace of three matrices the
result uses the rectangular spectrum of Chapter~V. For disjoint
sets with equal sums we distinguish two hypotheses. The stronger
one passes to products and removes a polynomial loss in the
ground-set bound of Naslund and Sawin.

\section{Sunflowers, words and tensor prices}
\label{sec:sunflower-models}

All logarithms denoted by \(\log\) have base two. Here \(\ln\) is natural.
A sunflower consists of distinct sets \(A_1,\ldots,A_r\) such that
\(A_i\cap A_j=C\) for all \(i\ne j\), for a single core \(C\).
The petals are \(A_i\setminus C\). The empty core is permitted. Let \(M_r(k)\) be the maximum cardinality
of a sunflower-free family of distinct sets of cardinality \(k\), with
no restriction on the finite ground set.

\begin{theorem}[The fixed-petal bound with quantitative dependence]
\label{thm:sunflower-main}
There is an absolute constant \(C>0\) such that, for every integer
\(r\ge3\), with
\[
 H=\log(2r),\qquad L=\log(2H),\qquad
 B_r=2^{C H^4L^{5/2}},
\]
every family of distinct sets of cardinality at most an integer \(k\ge0\)
which contains no \(r\)-sunflower has cardinality at most \(B_r^k\).
In particular \(M_r(k)\le B_r^k\) for \(k\ge1\).
\end{theorem}

This is \cite[Theorem~1.1 and p.~34]{OpenAISunflower2026}.
The case \(k=0\) includes just the empty set. We will also
use \(M_r(0)=1\).

\subsection{Words and set families}

A column of \(r\) symbols is \emph{admissible} if its entries are all
equal or all different. A family
\(\mathcal W\subseteq\Sigma_1\times\cdots\times\Sigma_k\) is
sunflower-free if every ordered \(r\)-tuple whose columns are admissible
consists of one repeated word. The alphabets are finite and may have
different cardinalities.

\begin{lemma}[Transversal selection and padding]
\label{lem:sunflower-transversal}
A bound \(|\mathcal W|\le M^k\), valid for sunflower-free word families
over all finite alphabets, implies
\[
 |\mathcal F|\le \frac{k^k}{k!}M^k\le(eM)^k
\]
for every sunflower-free \(k\)-uniform family \(\mathcal F\), \(k\ge1\).
A bound for uniform families also applies to families of sets of
cardinality at most \(k\).
\end{lemma}

This is the Erd\H{o}s--Kleitman transversal argument
\cite[Theorem~1, pp.~165--166]{EK}, in the word
formulation of Alon--Shpilka--Umans \cite[Theorem~2.6]{ASU}.
\begin{proof}
Color each ground element independently with one of \(k\) colors.
A fixed \(k\)-set is rainbow with probability \(k!/k^k\); some coloring
therefore retains at least that fraction of the family. List each
retained set in color order. The resulting word map is injective, and
its coordinates use disjoint color classes. An \(r\)-tuple of distinct
transversals is a sunflower exactly when its columns are admissible:
an element occurring in two transversals must occur in all of them.
If an admissible tuple has two identical rows, every column is constant,
so every row is identical. Thus the retained words satisfy the stated
word-family condition. The displayed bound follows; the estimate
\(k!\ge(k/e)^k\) gives the last inequality.

For the nonuniform assertion, adjoin to each member enough new elements
to make its cardinality \(k\), using elements private to that member.
Distinct members have exactly their original pairwise intersections,
and their padded sets remain distinct. A sunflower among the padded
sets would therefore give one among the original sets. Infinite ground
sets cause no additional issue: apply the finite argument to every
finite subfamily.
\end{proof}

\subsection{Tensors, controls, and one compatible price}

Fix an algebraically closed field \(\mathbb F\) of positive
characteristic as in \cite[Sections~2 and~8]{OpenAISunflower2026}.
In particular we may take the algebraic closure of the binary field.

A tensor on a finite site set \(S\), with \(|S|\ge2\), belongs to
\(\bigotimes_{v\in S}V_v\), where every \(V_v\) is finite-dimensional
over \(\mathbb F\). A restriction applies one linear map at each site.
Tensor products group their factors at each site. In a direct sum,
every site carries the same summand tag. The finite set includes the sites used for the tests as well as
those carrying the word labels. We choose the price only after fixing
this entire configuration. For nonempty \(P\subseteq S\),
write
\[
 E_P(a)=\bigotimes_{v\in P}e_a,\qquad
 G_P(q)=\sum_{a=1}^qE_P(a),
\]
with scalar factors outside \(P\). A normalized spectral point
\(\varphi\) is multiplicative for tensor products, additive for direct
sums, monotone under restriction, and takes the scalar unit to \(1\).
Set \(h(T)=\log\varphi(T)\) for \(T\ne0\) and \(h(0)=-\infty\).
Every nonzero tensor restricts to the unit, so \(h(T)\ge0\).

Put \(w(P)=h(G_P(2))\). Monotonicity and tensor products of diagonals give
\begin{equation}
\label{eq:sunflower-diagonal-price}
 h(G_P(q))=w(P)\log q,\qquad
 0\le w(P)\le w(S)=1 .
\end{equation}
Indeed, compare \(q^n\) with its two neighboring powers of \(2\), apply
the corresponding diagonal restrictions, and divide the resulting
bounds by \(n\). Deleting a site from a diagonal proves monotonicity of
\(w\). A singleton has weight zero.

\begin{theorem}[Compatible Euclidean prices]
\label{thm:sunflower-euclidean-prices}
For every field there is one compatible assignment of tensor prices to
all finite labeled configurations in a real Hilbert space. It is
jointly convex in the leg positions, invariant under isometries, and
positively homogeneous under simultaneous dilation. At coincident
sites the tensor factors are grouped. For a finite nonempty set \(P\),
write
\[
 \delta(P)=\sqrt{2\pi}\,
       \mathbb E\max_{x\in P}\langle G,x\rangle ,
\]
where \(G\) is standard Gaussian in a finite-dimensional space containing
\(P\). Translation leaves this expression unchanged. If
\(S\) has \(D=\delta(S)>0\), normalizing the common assignment by \(D\)
gives a spectral point satisfying
\[
 w(P)=\delta(P)/D\qquad(\varnothing\ne P\subseteq S).
\]
The unnormalized price of \(G_P(q)\) is \(\delta(P)\log q\).
\end{theorem}

This is the Euclidean specialization of Chapter~I (Theorems~\ref{thm:mean-width-law-reconstructed} and~\ref{thm:hilbert-prices-reconstructed}).
The normalization by the full width matters when sites are added.
The assignment is the same for every configuration used below.
In particular, it supplies the convexity used when the degree-tensor
sites move. The function \(\delta\) depends only on the convex hull,
is additive under Minkowski addition, equals length on a segment,
and in the plane equals half the perimeter, with a segment traversed
twice.

A control register is a basis vector \(e_x\). Any family of linear maps
\(M_x\) with common source and target defines the single local map
\(e_x\otimes v\mapsto e_x\otimes M_xv\). Hence a site can retain its
word index while using its symbol to select a restriction. We always
specify a fixed output tensor \(Q\ne0\) on agreement. If the input
resource is \(R\), its \emph{net cost} is \(h(R)-h(Q)\).
Both tensors and their spaces are independent of the symbol values.

\section{The cost of an array on the word indices}
\label{sec:sunflower-final-bound}

Here is the quantitative input from OpenAI's construction
\cite[Proposition~2.1, Lemmas~7.1, 9.1 and~12.2, pp.~32--34]{OpenAISunflower2026}.
In a finite configuration with the compatible price above, divide
the sites into \(r\) nonempty groups \(J_i\). There are such
configurations with
\[
 \sigma=1-\sum_i w(J_i)\gg (H\sqrt L)^{-1}
\]
and a controlled test of one column of arbitrary finite alphabet
with net cost \(O(H^3 L^2)\). It returns the same nonzero tensor on
every constant column and zero on an inadmissible column. The
test preserves the group controls. For \(r=3\) one uses the planar
construction \cite[Section~3, pp.~7--10]{OpenAISunflower2026},
with absolute positive surplus and bounded cost. For \(r\ge4\)
the enlarged groups have surplus \(9\rho/10\) in the notation of
\cite[Section~12.3, p.~34]{OpenAISunflower2026}.
The normalizing width is that of the entire configuration,
including the auxiliary sites.

\paragraph{The common return in the mask argument.}
One point of the construction matters when a further tensor is
contracted against the word indices. The return is an equality
of tensors with coefficient one, even in positive characteristic.
To see the role of the auxiliary factors in
\cite[Lemma~11.1, equations~(11.3)--(11.5), pp.~29--30]{OpenAISunflower2026},
split a binary letter into a head \(a\) and a tail \(v\) of
length \(b'\). The shorter test sees \(v+m_a\), with a common
mask \(m_a\in\mathbb F_2^{b'}\) for each head. A repeated full
letter remains repeated. If a surviving violation gives agreement
at the shorter test, all shifted tails have a single value \(z\).
At that value the exact mask factor of a head is
\[
 I_a(z)=
 \begin{cases}
 G_S(2^{b'}),&\text{no occurrence},\\
 E_S(v+z),&\text{all occurrences have tail }v,\\
 0,&\text{two different tails occur}.
 \end{cases}
\]
The guard leaves two distinguished, unrepeated letters at the
anchors. In a false agreement their heads are distinct and never
occur elsewhere, since equality of shifted tails at the same head
would force the letters themselves to agree.

Write \(Q_a\) for the return of the comparison at head \(a\),
padded by the unused count branches. On a head with a repeated
full letter its child operation \(T_a(z)\) returns exactly
\(\widehat I_a(z)=I_a(z)\otimes Q_a\). Indeed, at an eligible
count, unequal tails kill the child and equal tails force both
dummy masks to equal \(v+z\). At an oversized count the guard
forces unequal tails and both tensors are zero. With
\(\mathcal H\) the non-anchor heads the correction contains
\[
 \bigotimes_{a\in\mathcal H}\widehat I_a(z)
 -\bigotimes_{a\in\mathcal H}
               \bigl(\widehat I_a(z)-T_a(z)\bigr).
\]
The second product vanishes at the repeated head. For the first
one, include the two anchor mask factors \emph{and} the unused
\(Q_a\) at both anchors, together with the shorter return.
Pad the main branch by \(\bigotimes_a Q_a\) over all heads.
Exactly one ordered guess of the anchor heads contributes on
a false agreement and none on a constant column. For a fixed mask
tuple the common \(z\) is unique when it exists. Subtracting the
correction therefore cancels the exact erroneous tensor and
preserves the same output space and return for every agreeing letter.

\begin{corollary}[Cost of a tensor vanishing on admissible tuples]
\label{cor:sunflower-weighted}
Let \(\mathcal W\) consist of \(N\ge1\) distinct words of length \(k\).
Suppose an order-\(r\) array \(P\) over \(\mathbb F\), indexed by
\(\mathcal W^r\), equals one on the diagonal and vanishes on every
nondiagonal tuple admissible in every coordinate. Then
\[
 \log N\ll kH^4 L^{5/2}
          + H\sqrt L\,\log\widetilde R_{\mathbb F}(P).
\]
More precisely, if \(x_i\) is any representative of \(J_i\) in
the construction above, then
\[
 \sigma\log N\le O(kH^3 L^2)+h(P;x_1,\ldots,x_r).
\]
\end{corollary}

\begin{proof}
OpenAI \cite[Corollary~12.3, p.~34]{OpenAISunflower2026}
uses ordinary rank by summing simple tensors. Instead bring in
\(P\) itself, with leg \(i\) at \(x_i\). Begin with the resource
\(\bigotimes_i G_{J_i}(N)\) giving each group its own word.
At \(x_i\) contract leg \(i\) of \(P\) against the coordinate
functional of that word, retaining the control. This multiplies
each joint term by its array entry. Apply the tests at all \(k\)
coordinates. The tests kill terms with an inadmissible column.
The array kills every other nondiagonal term. The surviving words
give \(G_S(N)\) times the common return. Subtracting the prices of
the returns leaves exactly the stated inequality. Finally, at
each power \(m\), a decomposition of \(P^{\otimes m}\) is
supplied by a full diagonal of size \(R_{\mathbb F}(P^{\otimes m})\).
Thus \(m h(P;x_1,\ldots,x_r)\le\log R_{\mathbb F}(P^{\otimes m})\).
Divide by \(m\) and take the limit.
\end{proof}

\begin{proposition}[Product growth and the optimal base]
\label{prop:sunflower-growth-rate}
For \(r\ge3\) and integers \(k,l\ge0\), with \(M_r(0)=1\),
\[
 M_r(k+l)\ge M_r(k)M_r(l).
\]
Consequently
\[
 b_r:=\sup_{k\ge1}M_r(k)^{1/k}
      =\lim_{k\to\infty}M_r(k)^{1/k},
 \qquad
 r-1\le b_r\le 2^{C H^4L^{5/2}}<\infty.
\]
The product inequality is Abbott's; the limit is its Fekete consequence.
The finite upper bound uses Theorem~\ref{thm:sunflower-main}.
\end{proposition}
For the product argument see
\cite[Theorem~1, pp.~155--156]{Abbott66} and
\cite[pp.~34--35]{OpenAISunflower2026}. A repeated projection
of a sunflower in the Cartesian product forces every projection
in that factor to coincide by uniformity. Distinct projections
would themselves form a sunflower. Apply Fekete's lemma
\cite[Lemma~6.24, p.~53]{Shapiro2025Fekete} to
\(-\log M_r(k)\). All transversals through \(k\) blocks of size
\(r-1\) give the lower bound.

Whether \(b_r=O(r)\) remains open. This is the stronger dependence
suggested by Erd\H{o}s and Rado \cite[p.~86]{ER};
the fixed-petal question allows an arbitrary base depending on \(r\)
\cite[Section~4, pp.~123--124, equation~(4.2)]{ERstrong}.

\section{A weighted bound for petals in a random set}
\label{sec:sunflower-human-consequences}

Alweiss, Lovett, Wu and Zhang
\cite[Lemma~5.4, p.~16, and Theorem~5.7, p.~17]{ALWZ} count
members \(T\) of a family inside \(A\cup W\), where \(A\) is
one member and \(W\) is random. We partition them by
\(T\setminus W\). Each element of this outside part reduces the
remaining set size by one. A second saving comes from exposing
\(W\) outside \(A\) first. At this point we know the exact number
of candidates. Only the probability that the outside parts can
account for \emph{that many} candidates is needed.

Let \(\mathcal F\) be a family of \(N\ge1\) distinct sets of size
at most \(k\), on a finite ground set. For \(r\ge3\), designate any
collection of \(r\)-sunflowers in \(\mathcal F\) as allowed. The
ordinary case allows them all. For each \(D\) contained in some
member, choose a bound \(u_D\) for the size of any subfamily of
\(\{T\in\mathcal F:D\subseteq T\}\) containing no allowed sunflower.
We call this a bound on the link of \(D\). For the ordinary case
one can use
\begin{equation}\label{eq:sunflower-link-u}
 u_D=M_r(k-|D|),
\end{equation}
since deleting or restoring the same \(D\) preserves the sunflower
condition within the link. Padding gives the bound for all smaller
sizes. One can always take the minimum with the link size.

Retain each element \(x\) in \(W\) independently with probability
\(p_x\in(0,1]\). Write \(\mathcal E\) for the event that there is
no allowed sunflower with all petals contained in \(W\). There is
no condition on its core. Define
\[
 q_A=\prod_{x\in A}p_x,\qquad
 G(S)=\sum_{D\subseteq S}u_D,\qquad
 C_A=\max_{t>0}t\,\Pr\{G(A\setminus W)\ge t\}.
\]
It suffices to maximize over the finitely many values of
\(G(A\setminus W)\). They are all at least one.

\begin{theorem}[A tail bound for random petals]
\label{cor:sunflower-random-petals}
With these choices,
\begin{equation}\label{eq:sunflower-weighted-petals}
 \Pr(\mathcal E)\sum_{A\in\mathcal F}\frac{q_A}{C_A}
 \ \le\ \Pr\{\exists A\in\mathcal F:\ A\subseteq W\}\ \le\ 1 .
\end{equation}
One may replace \(C_A\) by the larger quantity
\[
 L_A=\mathbb E G(A\setminus W)
     =\sum_{D\subseteq A}u_D\prod_{x\in D}(1-p_x).
\]
\end{theorem}

\begin{proof}
Put \(m(Z)=|\{T\in\mathcal F:T\subseteq Z\}|\). Fix \(A\) and
reveal \(W\setminus A\), thereby fixing \(Z=A\cup W\) with
\(m(Z)\ge1\). On \(\mathcal E\), each class \(T\setminus W=D\)
among those \(m(Z)\) candidates contains no allowed sunflower.
Indeed, the common part \(D\) outside \(W\) would belong to
the core. All remaining elements of each member would lie in \(W\).
Since \(D\subseteq A\setminus W\), we have on \(\mathcal E\)
\[
                 m(Z)\le G(A\setminus W).
\]
Only the still independent choices inside \(A\) enter the right
side. Using the fixed threshold \(t=m(Z)\) therefore gives
\[
 \Pr(\mathcal E\mid W\setminus A)\le
 \Pr\{G(A\setminus W)\ge m(Z)\mid W\setminus A\}
 \le C_A/m(Z).
\]
The law of \(A\cup W\) is the conditional law of \(W\) given
\(A\subseteq W\). Average and multiply by \(q_A/C_A\) to obtain
\[
 \frac{q_A}{C_A}\Pr(\mathcal E)
 \le q_A\,\mathbb E\frac1{m(A\cup W)}
 =\sum_{Z\supseteq A}\frac{\Pr(W=Z)}{m(Z)}.
\]
Each \(Z\) with \(m(Z)>0\) occurs \(m(Z)\) times on summing over
\(A\). This proves \eqref{eq:sunflower-weighted-petals}.
Finally \(t\Pr\{G\ge t\}\le\mathbb E G\) for a nonnegative random
variable \(G\). Expanding the expectation gives \(L_A\).
\end{proof}

\subsection{The gain over the mean}

\begin{corollary}[Unequal retention probabilities]
\label{cor:sunflower-tilt}
Suppose \(k\ge1\), \(p_x\ge\delta>0\) and
\(u_D\le U B^{k-|D|}\) for constants \(U,B\ge1\).
Set \(\theta=(B+1)(1-\delta)/(B+1-\delta)\).
Then
\begin{equation}\label{eq:sunflower-tilted}
 \Pr(\mathcal E)
 \le\frac{U}{N}\left(\frac{B+1-\delta}{\delta}\right)^k
 \min\left\{1,(B+1)\sqrt{\frac{\pi}{8k\theta(1-\theta)}}\right\},
\end{equation}
using the factor one for \(\delta=1\).
For all sunflowers take \(U=1,\ B=b_r\), or use any upper
bound on \(b_r\). For fixed \(0<\delta<1\) and \(B\), the
extra factor is \(O_{B,\delta}(k^{-1/2})\).
\end{corollary}

\begin{proof}
Put \(s=1+1/B\). Then \(G(S)\le U B^k s^{|S|}\).
By coupling independent uniform random variables,
\(|A\setminus W|\) is stochastically dominated by
\(X\sim\operatorname{Bin}(k,1-\delta)\). Hence
\[
 C_A\le U B^k\max_{0\le d\le k}s^d\Pr(X\ge d),
\]
where the maximum is over integers. Tilting the mass function
by \(s^j\) gives \(Y\sim\operatorname{Bin}(k,\theta)\) and
\[
 \frac{s^d\Pr(X\ge d)}{(\delta+(1-\delta)s)^k}
    =\sum_{j=d}^k s^{d-j}\Pr(Y=j)
    \le\min\{1,(B+1)\max_j\Pr(Y=j)\}.
\]
For \(0<\theta<1\), Fourier inversion bounds each atom by
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}
    |1-\theta+\theta e^{it}|^k\,dt
 \le\frac1{2\pi}\int_{\mathbb R}
    e^{-2k\theta(1-\theta)t^2/\pi^2}\,dt
 =\sqrt{\frac{\pi}{8k\theta(1-\theta)}} .
\]
Indeed the squared modulus is
\(1-4\theta(1-\theta)\sin^2(t/2)\), and
\(|\sin(t/2)|\ge |t|/\pi\) on the first interval.
Now use \(q_A\ge\delta^k\) in
\eqref{eq:sunflower-weighted-petals}.
\end{proof}

For the ordinary choice \eqref{eq:sunflower-link-u} the mean alone
gives \(L_A\le B^{k-|A|}\prod_{x\in A}(B+1-p_x)\).
The gain in \eqref{eq:sunflower-tilted} comes from keeping a
tail probability through the comparison. Already for a singleton
\(A=\{x\}\) with \(k=1\) one has
\[
 C_A=\max\{r-1,r(1-p_x)\},\qquad L_A=r-p_x.
\]
Here \(M_r(1)=r-1\) and \(M_r(0)=1\). Thus the first constant is
strictly smaller whenever \(0<p_x<1\).

For example, let \(k=3\), \(A=\{1,2,3\}\) and \(W=\{3,4,5\}\).
The two rows show their overlap. On \(\mathcal E\) the sets
\(T\subseteq A\cup W\) in the family fall into four classes.
The size left is the maximum possible size of \(T\cap W\).
\begin{center}
\begingroup\small\setlength{\unitlength}{1pt}
\begin{picture}(310,131)
{\linethickness{0.4pt}\put(6,99){\line(1,0){172}}}
{\linethickness{0.4pt}\put(6,117){\line(1,0){172}}}
{\linethickness{0.4pt}\put(6,99){\line(0,1){18}}}
{\linethickness{0.4pt}\put(178,99){\line(0,1){18}}}
{\linethickness{0.4pt}\put(106,75){\line(1,0){198}}}
{\linethickness{0.4pt}\put(106,93){\line(1,0){198}}}
{\linethickness{0.4pt}\put(106,75){\line(0,1){18}}}
{\linethickness{0.4pt}\put(304,75){\line(0,1){18}}}
\put(54,108){\makebox(0,0){\(A\setminus W=\{1,2\}\)}}
\put(142,108){\makebox(0,0){3}}
\put(142,84){\makebox(0,0){3}}
\put(239,84){\makebox(0,0){\(W\setminus A=\{4,5\}\)}}
\put(240,108){\makebox(0,0){\(A=\{1,2,3\}\)}}
\put(54,84){\makebox(0,0){\(W=\{3,4,5\}\)}}
{\linethickness{0.4pt}\put(6,63){\line(1,0){298}}}
\put(44,50){\makebox(0,0){\(T\setminus W\)}}
\put(44,32){\makebox(0,0){Size left}}
\put(44,14){\makebox(0,0){Class bound}}
\put(108,50){\makebox(0,0){\(\varnothing\)}}
\put(108,32){\makebox(0,0){\(\le 3\)}}
\put(108,14){\makebox(0,0){\(M_r(3)\)}}
\put(163,50){\makebox(0,0){\(\{1\}\)}}
\put(163,32){\makebox(0,0){\(\le 2\)}}
\put(163,14){\makebox(0,0){\(M_r(2)\)}}
\put(218,50){\makebox(0,0){\(\{2\}\)}}
\put(218,32){\makebox(0,0){\(\le 2\)}}
\put(218,14){\makebox(0,0){\(M_r(2)\)}}
\put(273,50){\makebox(0,0){\(\{1,2\}\)}}
\put(273,32){\makebox(0,0){\(\le 1\)}}
\put(273,14){\makebox(0,0){\(M_r(1)\)}}
\end{picture}
\endgroup
\end{center}
The four bounds add to \(M_r(3)+2M_r(2)+M_r(1)\).  This is
\(G(\{1,2\})\) for the choice \eqref{eq:sunflower-link-u}.
If \(0<p_x<1\) for each \(x\in A\), all eight subsets of
\(A\) contribute to the distribution of \(G(A\setminus W)\).

\subsection{Which sunflowers may be used?}
\label{sec:sunflower-filter}

Theorem~\ref{cor:sunflower-random-petals} does not require that
every sunflower be allowed. Here is one way of obtaining the link
bounds for a prescribed condition, using the tensor estimate at
each remaining set size.

Let \(P\) be an order-\(r\) array over the working field, indexed
by \(\mathcal F^r\), with \(P(A,\ldots,A)=1\) for every \(A\).
Allow a sunflower if some ordering of its members has nonzero
entry in \(P\). For \(D\) in the theorem put
\[
 \mathcal L_D=\{A\in\mathcal F:D\subseteq A\},\qquad
 R_D=\widetilde R_{\mathbb F}
      \bigl(P|_{\mathcal L_D^r}\bigr).
\]

\begin{corollary}[Random petals subject to a tensor condition]
\label{cor:sunflower-links}
There are absolute \(c_1,c_2>0\) such that
\eqref{eq:sunflower-weighted-petals} holds with
\[
 u_D=\min\{|\mathcal L_D|,\ B^{k-|D|} R_D^{\,\lambda}\},
 \qquad B=2^{c_1H^4L^{5/2}},\qquad \lambda=c_2H\sqrt L.
\]
In particular \eqref{eq:sunflower-tilted} holds with this \(B\)
and \(U=\widetilde R_{\mathbb F}(P)^\lambda\).
\end{corollary}

\begin{proof}
Fix a subfamily in \(\mathcal L_D\) without an allowed sunflower.
Delete \(D\) from each member and pad privately to size \(j=k-|D|\).
If \(j=0\) there is at most one member. Otherwise select a
transversal subfamily of relative size at least \(e^{-j}\)
by Lemma~\ref{lem:sunflower-transversal}. In its word encoding,
a nondiagonal tuple admissible in every coordinate has a column
of \(r\) distinct entries. Its words are therefore pairwise
distinct and form a sunflower, also after undoing the padding
and restoring \(D\). The corresponding entry of the restricted
array must vanish. Apply Corollary~\ref{cor:sunflower-weighted}
and absorb the factor \(e^j\) in \(B^j\).
Restriction of the index sets is a local projection, so it
cannot increase asymptotic rank. This proves both conclusions.
\end{proof}

\paragraph{A trace condition.}
For \(r=3\) attach to each member \(A\) three matrices
\(X_A,Y_A,Z_A\) of shapes \(a\times b,b\times c,c\times a\),
with \(\operatorname{tr}(X_A Y_A Z_A)\ne0\). Require a sunflower
whose members in some order satisfy
\(\operatorname{tr}(X_A Y_B Z_C)\ne0\). Use
\[
 P(A,B,C)=\frac{\operatorname{tr}(X_A Y_B Z_C)}
                  {\operatorname{tr}(X_A Y_A Z_A)} .
\]
This is a restriction of \(T_{a,b,c}\). The three maps send the
matrix units to their lists of entries in the respective matrices,
dividing the first list coordinatewise by the displayed denominators.
By Chapter~V, Theorem~\ref{thm:matrix-price-body}, we can use
\[
 R_D\le\max_{p\in\mathcal P}a^{p_1}b^{p_2}c^{p_3}.
\]
In particular square labels of order \(d\) cost at most
\(d^{9/4}\) in this estimate, by Corollary~\ref{cor:matrix-tight}.
If on a link the three lists use only smaller common index sets
on the three wires, the same computation uses those smaller
dimensions. This local saving enters the tail in
\eqref{eq:sunflower-weighted-petals} before any averaging.

\paragraph{When the core is allowed to grow.}
A block example isolates the effect of this quantifier. Take
the family of all transversals of \(m\) disjoint \(m\)-point
blocks. The link calculation is due to Plasma AI
\cite[Sections \emph{Parameters and an admissible family} and
\emph{A direct check on the final required property}]{Plasma}
in the setting of \cite[Section~2, Proposition~2.3]{Fukuyama}.
A partial transversal of size \(j\) belongs to a fraction
\(m^{-j}\) of the family. In its link, the fraction of members
meeting a fixed member in precisely the prescribed core is
\((1-1/m)^{m-j}\), less than \(1/2\) for \(j\le m/10\).
Yet there are \(m\) pairwise disjoint members, obtained by
numbering the elements in each block and taking the same number
throughout.

For the event of this section the failure probability can be
computed exactly. Let \(3\le r\le m\), retain every element with
probability \(p\), and put \(u=\Pr\{\operatorname{Bin}(m,p)\ge r\}\).
In a block the \(r\) selections either all agree or are all
distinct. In the first case the common element lies in the core,
and in the second all \(r\) elements must be retained. At least
one block must be of the second kind. Hence, if the core is
required to have size at most \(j<m\),
\[
 \Pr\{\text{failure}\}=\Pr\{\operatorname{Bin}(m,u)<m-j\}.
\]
In particular unrestricted failure is \((1-u)^m\). At
\(p=c\,m^{-1-1/r}\) for fixed \(r\ge3\) and fixed \(c>0\),
one has \(m u\to c^r/r!\). Indeed the term for exactly \(r\)
successes and the union bound over \(r\)-subsets give matching
estimates. Unrestricted failure tends to \(e^{-c^r/r!}\),
whereas failure with \(j\le m/10\) tends to one by Markov's
inequality.

\section{Disjoint subsets of equal sum}
\label{sec:sunflower-equal-sums}

\subsection{Two hypotheses on equal sums}

\begin{corollary}[A finite subset-sum obstruction]
\label{cor:sunflower-equivoluminous}
Let \(G\) be a finite Abelian group with \(|G|\ge2\), and let
\(S\subseteq G\), \(|S|=m\).
Suppose \(S\) contains no three pairwise disjoint, individually
nonempty subsets of equal cardinality and equal group sum.
Then, for every integer \(0\le k\le m\),
\[
 \binom mk\le|G|B_3^k,\qquad
 |S|\le4B_3\log|G|.
\]
\end{corollary}

The subset-sum-fiber reduction is due to
Alon--Shpilka--Umans \cite[Theorem~3.2, p.~9]{ASU}.
Their condition of no three disjoint equivoluminous subsets
\cite[Definition~3.1, p.~8]{ASU} forbids any three disjoint subsets,
not all empty, with equal sums; it imposes no cardinality condition.
It implies the weaker hypothesis above.
The asymptotic obstruction to the proposed Coppersmith--Winograd group
sequence was already supplied by Naslund--Sawin's ground-set bound
\cite[Theorem~3]{NS} together with the ASU reduction.
Buci\'c, He and Lee \cite[p.~13, \emph{Equal subset sums}]{BHL}
explicitly use both sum and cardinality as colors. Their logarithmic
bound holds for any fixed number of petals, even for sequences with
repetition. The first inequality of the corollary gives a bound in
each layer with exponent \(k\) independent of the ambient size \(m\).

\begin{proof}
In each fiber of the sum map on \(k\)-subsets of \(S\), a three-petal
sunflower would, after deletion of its core, give three disjoint
nonempty equal-size subsets with equal sums.
Every fiber is therefore sunflower-free and has at most \(B_3^k\)
members. Summation over \(G\) proves the binomial bound.
If \(m\ge2B_3\), let \(k=\lfloor m/(2B_3)\rfloor\).
Then \(k\ge m/(4B_3)\), \(m/k\ge2B_3\), and
\[
 |G|\ge\binom mk/B_3^k
       \ge(m/(kB_3))^k\ge2^k.
\]
The middle inequality follows by comparing each factor
\((m-i)/(k-i)\) with \(m/k\).
Taking logarithms proves the claim.
For \(m<2B_3\), use \(\log|G|\ge1\).
\end{proof}

\begin{proposition}[The earlier group obstruction with an explicit constant]
\label{prop:sunflower-classical-group-bound}
Let \(G\) be a finite Abelian group with \(|G|\ge2\).
Suppose \(S\subseteq G\) has the Alon--Shpilka--Umans property:
any three pairwise disjoint subsets of \(S\) with the same group sum
are all empty. Then
\[
 |S|\le\frac{\log|G|}{\,5/3-\log3\,}.
\]
This conclusion uses the known Naslund--Sawin ground-set theorem,
independently of Theorem~\ref{thm:sunflower-main}.
\end{proposition}

This is an explicit product specialization of
\cite[Definition~3.1 and Theorem~3.2, pp.~8--9]{ASU} and
\cite[Theorem~3, p.~2; proof, pp.~3--4]{NS}.

\begin{proof}
Write \(m=|S|\) and \(c=3/2^{2/3}<2\); the empty case is immediate.
The hypothesis implies \(0\notin S\).
For each integer \(t\ge1\), put a copy of \(S\) in each coordinate
of \(G^t\), with zero in every other coordinate.
These copies are disjoint, so their union \(S_t\) has \(mt\) elements.
Projection to each coordinate shows that \(S_t\) has the same property.

Every subset-sum fiber in the power set of \(S_t\) is
three-sunflower-free. Otherwise delete the common core of a sunflower:
the three petals are pairwise disjoint and have equal sums, and they
cannot all be empty because the original sets are distinct.
Naslund--Sawin's theorem therefore gives
\[
 2^{mt}\le |G|^t\,3(mt+1)
          \sum_{j\le mt/3}\binom{mt}{j}.
\]
For every positive integer \(M\), evaluating \((1+x)^M\) at \(x=1/2\)
gives
\[
 \sum_{j\le M/3}\binom Mj
 \le 2^{M/3}(3/2)^M=c^M.
\]
Take \(t\)-th roots and let \(t\to\infty\). We obtain
\(2^m\le |G|c^m\); taking base-two logarithms proves the assertion.
\end{proof}

The direct-product step uses the full equivoluminous-subset hypothesis.
For the weaker equal-cardinality hypothesis of
Corollary~\ref{cor:sunflower-equivoluminous}, the same earlier
Naslund--Sawin proof applied separately to each uniform fiber gives
\[
 2^m\le3|G|(m+1)\sum_{j\le m/3}\binom mj
       \le3|G|(m+1)c^m.
\]
This already implies \(m=O(\log|G|)\).
The distinction already appears for \(S=\{1,-1\}\) in
\(\mathbb Z/3\mathbb Z\). There is no room in \(S\) for three disjoint
nonempty sets. In three coordinate copies, however, take the pair
\(\{e_i,-e_i\}\) in each of the three coordinates, with \(e_i\) the
\(i\)-th unit vector. The resulting three disjoint sets each have
size two and sum zero. Thus the weaker property can fail on passing
to the coordinate copies used in the proof.

\section{Ground-set size, uniformity and robustness}
\label{sec:sunflower-comparison}

\subsection{Ordinary and robust sunflower bounds}

Alweiss, Lovett, Wu and Zhang proved an ordinary sunflower threshold
\((Cr^3\log k\log\log k)^k\), with their small-parameter logarithm
convention \cite[Theorem~1.4, p.~2]{ALWZ}.
Rao's entropy encoding gives \((Cr\log(rk))^k\)
\cite[Theorem~1, p.~1]{Rao}, and Bell, Chueluecha and Warnke obtain
\((Cr\log k)^k\) for \(r,k\ge2\)
\cite[Theorem~1, p.~1]{BCW}.
The difference in Theorem~\ref{thm:sunflower-main} is that its base
depends only on \(r\). For \(k\ge2\), the independent bounds combine as
\[
 M_r(k)\le\min\{B_r^k,(Cr\log k)^k\}.
\]
The earlier bounds use spread families and random-set hitting
estimates. The fixed-petal estimate uses controlled tensor restrictions
to compare the prices of independent and shared word labels.

The stronger robust conclusion is a different question.
For \(0<\alpha,\beta<1\), a nonempty family \(\mathcal A\) is \((\alpha,\beta)\)-robust when
\(C=\bigcap_{A\in\mathcal A}A\), the core \(C\) is not itself a
member of \(\mathcal A\), and a random set which retains each element
independently with probability \(\alpha\) contains some \(A\setminus C\)
with probability strictly greater than \(1-\beta\)
\cite[Definitions~1.5 and~1.7, pp.~2--3]{ALWZ}.
Alweiss--Lovett--Wu--Zhang give the following threshold for a robust sunflower in a \(k\)-uniform family
\[
 \left[\frac{C}{\alpha^2}
 \bigl(\log k\log\log k+(\log(1/\beta))^2\bigr)\right]^k
\]
\cite[Theorem~1.9, p.~4; proof, Section~2]{ALWZ}.
For the improved dependence
\(\bigl((C/\alpha)\log(k/\beta)\bigr)^k\) for \(k\ge2\), see
\cite[Section~4, p.~12]{ALWZ} and the spread-family estimate in
\cite[Theorem~3, p.~2]{BCW}.
Lemma~3.1 of \cite[pp.~11--12]{ALWZ} supplies, for large \(k\), families of size at least
\(((\log k)/8)^{k-\sqrt k}\) without a \((1/2,1/2)\)-robust sunflower.
Thus the ordinary fixed-petal bound does not give a constant-base
robust theorem. Theorem~\ref{cor:sunflower-random-petals} uses the
different, explicitly proved monochromatic-petal reduction.
This argument allows every petal to use the same random set. It gives
no assertion with a separately prescribed color for each petal.

Naslund--Sawin's Boolean ground-set theorem and its alphabet version
use slice rank \cite[Theorems~3 and~5]{NS}. The former already gives
the group obstruction in
Proposition~\ref{prop:sunflower-classical-group-bound}.
It bounds families by the size of their ambient ground set, whereas
Theorem~\ref{thm:sunflower-main} depends on their members' cardinality
and permits arbitrary ground sets.
Buci\'c, He and Lee extend the Erd\H{o}s--Szemer\'edi
ground-set theorem to any fixed number of petals \cite[Theorems~1--2, Sections~2--4]{BHL}.
Their disclosure says that the proof of Theorem~2 was found by the
model they call \emph{ChatGPT 6 Astra Pro}. They rewrote and verified
that proof.

In Corollary~\ref{cor:sunflower-weighted} the array itself
is available at one site per group. Its price is bounded by the
logarithm of its asymptotic rank. Slice rank permits a factor involving all but one of the
indices jointly. Such a factor need not act locally at these groups.
Compare the diagonal slice-rank argument of Naslund and Sawin and
Tao's lemma \cite[Lemma~1]{Tao2016SliceRank}.
Razborov's sunflower-based approximation method
\cite[pp.~354--357]{Razborov} concerns monotone Boolean complexity.
The bounds here concern the size of the set family itself.

\subsection{The order of the quantifiers}

A fixed base means that for each \(r\ge3\) one can choose an integer
\(C_r\ge1\) \emph{before} specifying \(k\), the ground set or the
family. In this formulation, used in OpenAI's Lean statement
\cite{OpenAISunflowerFormal2026}, more than \(C_r^k\) distinct
\(k\)-sets force an \(r\)-sunflower. Theorem~\ref{thm:sunflower-main}
gives \(C_r=\lceil B_r\rceil\). Conversely, the uniform assertion
gives the at-most-\(k\) assertion by padding in
Lemma~\ref{lem:sunflower-transversal}, with the same base. When \(k=0\),
there is at most one distinct set. The bare existence assertion leaves
the dependence on \(r\) unspecified.

\clearpage
\def\chaptermarktext{VII\qquad The cost of sharing a summand index}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v7.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v7.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{VII\quad The cost of sharing a summand index}
\refstepcounter{bookpart}\label{chapter-7}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter VII\par\smallskip
\noindent\LARGE\bfseries\color{ink}The cost of sharing a summand index\par}
\medskip
{\small\noindent Let a single scaled logarithmic spectral point over any field
realize all pairwise wire distances of a finite centrally symmetric
Euclidean set. We prove that the cost of sharing a binary label
among any subset of the sites is forced to be its Gaussian mean
width. This remains true in the limit of vanishing distance
errors at fixed sites. On \(k\) orthogonal antipodal pairs of
diameter one the cost is asymptotic to \(\sqrt{\pi\ln k}\).
Replacing the attainable wire profiles by their convex hull can
underestimate the minimum cost on \(n\) Euclidean sites by a
factor asymptotic to \(\sqrt{(\pi/2)\ln n}\), and this is sharp.

We also determine the sharp two-hub bridge scales for a bound on
the target lengths and for targets with binary or finite-image averaging certificates.
For labelled equal partitions into a power of two parts we determine
the sharp orders for fixed and adaptive trees, including the Gaussian
charge. The finite cut estimate
then gives the criterion for polynomial-size clique circuits
at every parameter. We compare choosing and omitting vertices,
classify the homomorphism polynomials of bipartite multigraphs in
characteristic zero, and bound the circuit exponent of a single
pairing in the hypercomputant.\par}
\medskip

\section*{Results and the comparison problem}
\addcontentsline{toc}{section}{Results and the comparison problem}

A binary wire carries the same bit to two sites. A diagonal
carries one bit to several sites at once. If a single tensor
price assigns Euclidean lengths to all the wires of a finite set,
how much can it charge for the diagonal? In a circuit lower bound
this is the cost per bit of telling all outputs which summand
to use. It is multiplied by the logarithm of the number of
summands, which can be of the order of the number of vertices.

For the \(2k\) points \(\pm e_i/2\), the sign construction in
\cite[Proposition~E.9, pp.~36--37]{Anthropic2026} gives the
bound \(\sqrt k\). The Euclidean prices of
\cite[Theorem~1.1]{OpenAIEuclidean2026} give a charge of order
\(\sqrt{\ln k}\). Yet one can recover the same distances by
a bounded positive combination of cut metrics. Could a different
spectral point charge only a constant?

\paragraph{The price forced by finitely many wires.}
Theorem~\ref{thm:hub-antipodal-rigidity} answers this question
for every finite centrally symmetric set \(P\). The cost on
each nonempty \(S\subseteq P\) is
\(\sqrt{2\pi}\,\E\max_{x\in S}\ip{G}{x}\), with \(G\) a
standard Gaussian. An isometry of \(P\) into the ambient spectral
space forces an isometric copy of its convex hull. This brings
the diagonal law for Euclidean regions
\cite[proof of Lemma~2.2, pp.~8--9]{OpenAICircuit2026}
to bear on a finite specification of distances.
Corollary~\ref{cor:hub-orthogonal-diagonal} rules out a constant
charge even for arbitrarily accurate distance realizations at
each fixed \(k\). Theorem~\ref{thm:hub-wire-ray} determines
the largest asymptotic discrepancy left by imposing every
affine inequality on the normalized wire prices. The upper bound
uses Zhou's copositivity constraint
\cite[Lemma~3.2, pp.~48--49]{HuanyiZhouSpectral2026}.

\paragraph{From a charge to a bridge width.}
Fix the graph, terminals, widths and charge before the balanced
cut. After the cut choose a hub for each side, join the terminals
to their hubs, and pay for a bridge between the hubs. How wide
can the bridge be if every balanced cut must save more than the
selector costs? Section~\ref{sec:hub-models} specifies the test.
Theorems~\ref{thm:hub-generic-sharp} and
\ref{thm:hub-binary-unit-sharp} give sharp orders \(B^{3/2}\)
for a charge dominating the target lengths and \(B^{4/3}\)
for equal lengths under binary averaging, where \(B\) bounds
the incident load. Widths may be positive real numbers. These
are upper bounds on the geometric comparisons. A circuit lower
bound in addition requires a decomposition into the layouts
under study.

Le Blanc \cite[Theorem~A.1 and (A.2), p.~36]{LeBlancGrids}
proves a related obstruction in complete \(\catzero\) spaces.
For each prescribed balanced cardinality, exponentially many
cuts save at most a constant times \(B\) times the diameter of
the terminal set, even with a free bridge. In the Hilbert space
comparison below, the largest length of an individual edge
can be much smaller than that diameter. We also need the dependence
of the saving on the distance between the hubs.

The paired-cut estimate has constant \(33+96\sqrt2\) and allows
arbitrary segment centers. Lemma~\ref{lem:hub-simultaneous-bands}
controls each length band simultaneously by normalizing the
bands jointly. Proposition~\ref{prop:hub-relative-certificate}
keeps the original charge in both cutoff and debit.
The signing input is Banaszczyk's theorem in the normalization of
Dadush, Garg, Lovett and Nikolov
\cite[Theorem~1.1, p.~2]{DadushGargLovettNikolov2019Read}.
For the many-signing estimate we use Matou\v{s}ek's equal-cell
and half-difference argument
\cite[Section~4.6, pp.~128--129]{Matousek2010PartialColoringRead}.
The cut relaxation of Goemans and Williamson
\cite[Theorem~2.4, pp.~303--304]{GoemansWilliamson1995}
supplies the finite tree refinement for graph certificates.

\paragraph{Which certificate is being priced.}
For images of size at most \(q\), Theorem~\ref{thm:hub-finite-seed-sharp}
gives the sharp order \(\min\{B^{3/2},q^{1/6}B^{4/3}\}\) even
for arbitrary lengths. If the same graph must pay the Gaussian
cost as well, a sample size of order \(B/(\ln B)^{3/2}\)
is necessary and sufficient to attain the Gaussian scale.
Section~\ref{sec:jointwidth} treats the common-charge and
direct-sum tests together. The Gaussian scale alone is
\cite[Theorem~1]{HexagonTwoHub2026}. Graph certificates still
give the four-thirds scale even with arbitrarily many auxiliary
vertices (Corollary~\ref{cor:hub-graph-seed-bounds}).

The narrower independent-coordinate selector has the different sharp
scale in Theorem~\ref{thm:hub-orthogonal-sharp}. Lemma~\ref{lem:hub-exact-binary-cost} proves that the binary
averaging cost of the orthogonal pairs is exactly \(\sqrt k\).
This explains the difference between the two charges on that
configuration.

\paragraph{Several hubs and the order of choices.}
Fix \(r=2^t\) labelled hubs and charge \(t\) bits per vertex.
Put \(X=B/t\). With a binary certificate, the supremum of feasible
widths on every prescribed tree has order \(BX^{1/3}\). If the
tree may depend on the partition it has order
\(B\max\{r,r^{1/6}X^{1/3}\}\), uniformly as \(X\to\infty\).
Theorems~\ref{thm:hub-fixed-sharp} and \ref{thm:hub-adaptive-sharp}
also give the sharp scales for diameter, growing finite images,
Gaussian mean width and simultaneous charges. They apply both to
a common debit on every partition and to the sum test over
labelled assignments. The proofs combine the positive incident
loads of Section~\ref{sec:hub-multihub} with signed prefixes
for a prescribed order, or with simultaneous estimates on every
subset when there is no prescribed order. In both cases the
matching graphs use only \(2s\) coordinate directions for
groups of size \(s\), regardless of the number of hubs.
Proposition~\ref{prop:hub-adaptive-singleton-countermodel}
shows the separate restriction imposed by the tensor cover.

\paragraph{Finite layouts and algebraic consequences.}
Section~\ref{sec:hub-finite-crossing} gives the exact four-terminal
optimum, the sharp quadratic saving near its threshold, and the
rank obstruction for fixed-format border covers with full access
widths. A price argument excludes strict shortening with the
stated selector debit at every width.
The interior geometric formula specializes the multifacility Weber
calculation of Uteshev and Semenova
\cite[Theorem~4.1, pp.~13--18]{UteshevSemenova2020v2}; the endpoint
cases and the selector obstruction have their scopes stated separately.
For the complete-graph polynomial, Proposition
~\ref{prop:hub-complete-network-finite-bound} proves
\(\log_2\underline s_{\mathbb F}^{[d]}(f_{d,m})>md^{3/2}/6\)
for \(d\ge4\) and \(m\ge100\sqrt{\ln d}\).
The gate-context method of Valiant, Skyum, Berkowitz and Rackoff
\cite[Lemma~1, pp.~642--643]{VSBR1983Read}
is applied directly to the original operation gates. This removes
the component-expansion loss from the finite inequality in
\cite[Equation~(12)]{HexagonTwoHub2026}.

\paragraph{Where the hypotheses enter.}
Proposition~\ref{prop:hub-selector-exponent-transfer} isolates
the dependence of a circuit exponent on the shared label cost.
The price lower bound needs the sum inequality on all lists
of tensors. The formal circuit implication only uses the
inequality for the layouts in that decomposition. Section
~\ref{sec:hub-comparison-limits} also gives counterexamples
when one tests only one cut or changes the labels or topology
after seeing the groups.

\section{The fixed graph and its comparison costs}
\label{sec:hub-models}

Let a finite multigraph have vertex set \(\{1,\ldots,k\}\), with
\(k\ge2\). Each edge has a positive real width \(b_e\) and one
terminal \(p_{ei}\) for each incidence at a vertex \(i\). Terminals
lie in a real Hilbert space. Replacing that space by the finite
dimensional affine span of the terminals and projecting hubs onto it
does not increase any cost. All subsequent linear operators act on
finite dimensional real spaces. Count a loop twice in the incident
load, and suppose that
\[
 \sum_{e\ni i}b_e\le B\quad(1\le i\le k),\qquad B>0.
\]
The sum here counts incidences. Edges of zero width may be
deleted before taking the span. For integral widths and
antipodal unit terminals the resulting direction span has
dimension at most the number of remaining edges, hence at most
\(\sum_e b_e\le kB/2\). Directions of deleted edges need
not satisfy this bound. Put
\[
 \ell_e=\norm{p_{ei}-p_{ej}},\quad
 T=\sum_e b_e\ell_e,\quad L=\max_e\ell_e,
\]
and assume \(T>0\). A cut \(S\) is balanced when
\(k/3\le |S|\le2k/3\). Given two hubs \(z,w\), use \(z_i=z\)
on \(S\) and \(z_i=w\) off \(S\), and define the fan cost
\[
 F_S(z,w)=\sum_{(e,i)}b_e\norm{p_{ei}-z_i}.
\]
For a prescribed bridge width \(h\ge0\), its saving is
\begin{equation}\label{eq:hub-saving}
 D_S(h)=T-\inf_{z,w}\{F_S(z,w)+h\norm{z-w}\}.
\end{equation}
The infimum is a minimum: projection onto the compact convex hull of
the finite terminal set decreases both the fan and the bridge cost.
The terminals, graph, widths and charge are fixed before the cut is
chosen. The two hubs may depend on that cut.

For fixed \(a>0\), the \emph{common-charge test} with charge \(G>0\)
requires
\begin{equation}\label{eq:hub-common-test}
 D_S(h)>akG\qquad\text{for every balanced }S.
\end{equation}
The generic model assumes only \(G\ge L\). Its sharpness statements
allow a freely stipulated charge satisfying that inequality. A price
coming from a separate tensor theorem may satisfy further constraints;
the upper bound still applies, but an example with \(G=L\) does not
establish that the price realizes this value.

A \emph{binary pointwise-averaging certificate} on the terminal set
\(P\) is a random map \(X:P\longrightarrow\R^n\) whose image has
at most two points almost surely, such that \(\E X(p)=p\) for every
\(p\in P\). The maps are integrable and their expected image diameter
is finite. Its cost is
\begin{equation}\label{eq:hub-binary-cost}
 C=\E\operatorname{diam}X(P).
\end{equation}
Finite probability spaces are included. The binary test is
\eqref{eq:hub-common-test} with the stipulated \(G=C\). Jensen's
inequality gives \(C\ge\norm{p-q}\) for every \(p,q\in P\),
in particular \(C\ge L\). This certificate is a sufficient way to
pay a shared selector in applications; a lower bound on the cost of
this certificate class is not automatically a lower bound on every
spectral construction.

All upper arguments may discard loops and zero-length edges, because
each of their contributions to \(T-F_S\) is nonpositive. This only
relaxes the comparison. We retain all \(k\) vertices and the original
\(B\) and charge in the relaxed inequalities, so the balance condition
and the debit \(akG\) are unchanged. In the formulas below, sums over
edges concern the retained positive-length nonloops unless stated
otherwise. If none remain, the test is impossible. No lower bound on
a positive width, and no relation between dimension and the number
of edges, is assumed.

\section{A dimension-free curvature estimate and the generic sharp scale}
\label{sec:hub-generic}

The spring estimate in \cite[Section~3]{HexagonTwoHub2026}
bounds the saving for a mean-width charge. Here we retain separate
parameters for the curvature and the size of the displacement.
The scalar identity term and the rank-one term are estimated
separately, so the resulting bound depends on the maximum target
length even when the segment centers vary.

Orient each retained edge from \(i\) to \(j\), and write
\(p_{ei}-p_{ej}=\ell_e x_e\), with \(\norm{x_e}=1\). Define
\[
 v_i=\sum_{e\ni i}\varepsilon_{ie}b_ex_e,\qquad
 U=\sum_e b_e,
\]
where the incidence signs are \(+1\) at the initial endpoint and
\(-1\) at the final endpoint. Then
\begin{equation}\label{eq:hub-vertex-sums}
 \sum_i v_i=0,\qquad \norm{v_i}\le B,\qquad
 \sum_i\norm{v_i}^2\le2BU,\qquad 2U\le kB.
\end{equation}
The third inequality follows by weighted Cauchy--Schwarz at each vertex.
For a cut put \(R_S=\sum_{i\in S}v_i\); equivalently it is the
signed sum of crossing edge directions, weighted by \(b_e\).

\begin{lemma}[Spring and resultant inequalities]\label{lem:hub-spring}
For a crossing edge, put \(\sigma_e=+1\) if its initial vertex
lies in \(S\), and \(\sigma_e=-1\) otherwise. Put
\(y=z-w\), \(r=\norm y\). Then
\begin{equation}\label{eq:hub-spring}
 T-F_S(z,w)\le
 \sum_{e\text{ crossing }S}b_e
       \{\ell_e-\norm{\sigma_e\ell_ex_e-y}\}
 \le R_S\cdot y.
\end{equation}
For any \(\rho>0\), put
\[
 q_e=b_e\min\{1,\rho^2/\ell_e^2\},\quad
 Q_S=\sum_{e\text{ crossing }S}q_e(I-x_ex_e^{\mathsf T}).
\]
Then the stronger upper bound is
\begin{equation}\label{eq:hub-spring-curvature}
 T-F_S(z,w)\le R_S\cdot y-
       \frac{y^{\mathsf T}Q_Sy}{2(\rho+r)}.
\end{equation}
If every balanced cut has positive saving after the bridge, then
\begin{equation}\label{eq:hub-random-cut-bound}
 h<B\sqrt{k/2}.
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
The triangle inequality removes the segment centers while retaining
an upper bound for the actual saving. Rationalizing the remaining
norm keeps the transverse curvature, which the supporting linear
bound alone would lose. A separate balanced-cut average bounds the
bridge without requiring that it be the later certificate cut.

\begin{proof}\label{proof:hub-spring}
An edge with both vertices on one side has fan cost at least its
length, by the triangle inequality. A crossing edge has fan cost at
least \(\norm{\sigma_e\ell_ex_e-y}\), again by the triangle
inequality. The supporting inequality for the Euclidean norm proves
the last inequality in \eqref{eq:hub-spring}. Rationalizing the norm
gives, for a unit vector \(x\) and \(\ell>0\),
\[
 \norm{\ell x-y}\ge\ell-x\cdot y+
 \frac{r^2-(x\cdot y)^2}{2(\ell+r)}.
\]
When the rationalizing denominator vanishes, the numerator vanishes
too and the displayed inequality follows directly. Otherwise the
denominator \(\norm{\ell x-y}+\ell-x\cdot y\) is at most
\(2(\ell+r)\). The elementary inequality
\[
 \frac1{\ell+r}\ge
 \frac{\min\{1,\rho^2/\ell^2\}}{\rho+r}
\]
holds separately for \(\ell\le\rho\) and \(\ell>\rho\).
Summation proves \eqref{eq:hub-spring-curvature}.

Strictly positive saving requires \(y\ne0\) and
\(h<\norm{R_S}\). Choose \(S\) uniformly among sets of size
\(s=\lfloor k/2\rfloor\), all of which are balanced. Since
\(\sum_i v_i=0\), direct expansion gives
\[
 \E\norm{R_S}^2
 =\frac{s(k-s)}{k(k-1)}\sum_i\norm{v_i}^2
 \le\frac{k^2}{4(k-1)}B^2\le\frac{k}{2}B^2.
\]
Some such cut satisfies this bound, proving the conclusion.
\end{proof}

\begin{lemma}[Curvature with a principal direction]\label{lem:hub-master-gain}
Let \(U=\sum_e q_e>0\),
\(Q=\sum_e q_e(I-x_ex_e^{\mathsf T})\), and let \(u\) be a top
unit eigenvector of \(\sum_e q_ex_ex_e^{\mathsf T}\). Suppose a
subspace \(V\) contains \(u\), and for the cut under consideration
\[
 \norm{\Pi_VR_S}\le K,\qquad
 \norm{(I-\Pi_V)R_S}\le J.
\]
Suppose also that \(0\preceq Q'\preceq Q_S\) and
\(\norm{Q'-\theta Q}_{\op}\le\delta\), where \(0<\theta\le1\).
Then
\begin{equation}\label{eq:hub-master-gain}
 T-F_S(z,w)\le
 \left(K+\frac{12J\delta}{\theta U}\right)r
       +\frac{2J^2(\rho+r)}{\theta U}.
\end{equation}
The same assertion holds for the spring sum on the middle of
\eqref{eq:hub-spring}.
\end{lemma}

\paragraph{Proof outline.}
Only a principal direction can have small curvature: the trace
bounds every other eigenvalue by half the total mass. Separate that
direction, and divide according to whether transverse displacement
is small enough to pay linearly or large enough to pay quadratically.
This avoids any assumption that the operator error is small.

\begin{proof}\label{proof:hub-master-gain}
Every eigenvalue other than a largest one of
\(\sum_e q_ex_ex_e^{\mathsf T}\) is at most \(U/2\), since their
sum is \(U\). Thus \(Q|_{u^\perp}\succeq(U/2)I\).
Write \(y=\alpha u+y_0\), with \(s=\norm{y_0}\le r\).
The principal diagonal term of \(Q'\) is nonnegative; the
off-diagonal block of \(Q\) vanishes. Consequently
\[
 y^{\mathsf T}Q_Sy\ge y^{\mathsf T}Q'y
 \ge\frac{\theta U}{2}s^2-\delta s^2-2\delta|\alpha|s
 \ge\frac{\theta U}{2}s^2-3\delta rs.
\]
Also \(R_S\cdot y\le Kr+Js\), because the orthogonal complement
of \(V\) lies in \(u^\perp\). If
\(s\le12\delta r/(\theta U)\), use just \(Q_S\succeq0\)
to bound the gain by \((K+12J\delta/(\theta U))r\).
Otherwise the last quadratic form is at least
\(\theta Us^2/4\). The spring inequality and maximization of
\(Js-\theta Us^2/[8(\rho+r)]\) give an upper bound
\(Kr+2J^2(\rho+r)/(\theta U)\). Both cases imply the statement.
There is no small-error assumption on \(\delta/U\).
\end{proof}

\begin{lemma}[Many paired cuts with bounded free saving]\label{lem:hub-pair-cut}
For arbitrary positive real widths and lengths at most \(L\), at
least \(2^{\lceil k/2\rceil-2}\) complementary pairs of balanced
cuts satisfy
\begin{equation}\label{eq:hub-free-saving}
 \sup_{z,w}\{T-F_S(z,w)\}\le c_*BL,
 \qquad c_*=33+96\sqrt2<169.
\end{equation}
In particular at least one balanced cut has this property.
\end{lemma}

\paragraph{Proof outline.}
Pair nearby principal coordinates so that their signed sum is
bounded deterministically. The perpendicular resultant and the
scalar and rank-one curvature pieces then have dimension-free
second moments, as in the paired-sign argument of
\cite[Section~3]{HexagonTwoHub2026}. Projecting the relaxed spring
displacement into the length ball sharpens the numerical constant;
it does not impose a common center on the original segments.

\begin{proof}\label{proof:hub-pair-cut}
Use \(q_e=b_e\), \(\rho=L\), and the principal direction \(u\)
from Lemma~\ref{lem:hub-master-gain}. Add a dummy vertex with vector
zero if \(k\) is odd. Order the numbers \(\alpha_i=u\cdot v_i\),
pair consecutive vertices, and assign opposite signs within each
pair. Flip pairs independently. All resulting cuts, after deleting
the dummy, are balanced. If \(R\) is the resultant, then
\[
 |u\cdot R|\le\frac12\sum_{\text{pairs }(i,j)}
           |\alpha_i-\alpha_j|\le B,
 \qquad \E\norm{R_{u^\perp}}^2\le BU.
\]
The first sum is at most the full range \(2B\); for the second,
\(R=\tfrac12\sum\epsilon_{ij}(v_i-v_j)\), and
\eqref{eq:hub-vertex-sums} applies.

Here is the dimension-free operator estimate. Write \(Q_{\rm in}\)
for edges within a pair, which always cross, and \(Q_{\rm out}\)
for the other edges. Let
\(Q'=Q_{S,\rm out}+\tfrac12Q_{\rm in}\), so
\(0\preceq Q'\preceq Q_S\). For two distinct pairs \(p,q\),
let \(w_{pq}\) be their total joining width. Their signed operator
is
\[
 H_{pq}=c_{pq}I-N_{pq},\qquad
 |c_{pq}|\le w_{pq},\quad \norm{N_{pq}}_{\Frob}\le w_{pq},
\]
because \(N_{pq}\) is a signed sum of rank-one matrices
\(b_ex_ex_e^{\mathsf T}\), each of Frobenius norm \(b_e\).
With independent pair signs \(\epsilon_p\),
\[
 Q'-Q/2=-\frac12\sum_{p<q}\epsilon_p\epsilon_qH_{pq}.
\]
Distinct products \(\epsilon_p\epsilon_q\) are orthogonal in
mean square. Separating the scalar and rank-one sums gives
\begin{align*}
 \E\norm{Q'-Q/2}_{\op}^2
 &\le\frac12\sum_{p<q}
       (c_{pq}^2+\norm{N_{pq}}_{\Frob}^2)\\
 &\le\sum_{p<q}w_{pq}^2\le2BU.
\end{align*}
Indeed \(w_{pq}\le2B\) and \(\sum_{p<q}w_{pq}\le U\).
No Frobenius norm of the identity is taken.

By Markov's inequality and a union bound, at least half the pair
signings satisfy simultaneously
\[
 J=\norm{R_{u^\perp}}\le2\sqrt{BU},\qquad
 \delta=\norm{Q'-Q/2}_{\op}\le\sqrt{8BU}.
\]
Write \(S_S(y)\) for the spring sum in
\eqref{eq:hub-spring}. Every spring point
\(\sigma_e\ell_ex_e\) lies in the closed ball of radius \(L\).
If \(y_L\) is the metric projection of \(y\) onto this ball,
projection decreases each distance to a spring point. Consequently
\[
 T-F_S(z,w)\le S_S(y)\le S_S(y_L),\qquad \norm{y_L}\le L.
\]
Apply the spring-sum conclusion of
Lemma~\ref{lem:hub-master-gain} at \(y_L\), with \(K=B\),
\(\theta=1/2\), and \(V=\R u\). It gives
\[
 T-F_S(z,w)
 \le BL+96\sqrt2\,BL+32BL=c_*BL.
\]
The projection was applied to the relaxed spring displacement,
so arbitrary original terminal centers are allowed. There are
\(2^{\lceil k/2\rceil}\) pair signings; complementation identifies
exactly two signings, proving the count.
For unit antipodal targets, \(L=2\), and the bound is
\(2c_*B<338B\).
\end{proof}

\begin{theorem}[Sharp common-charge scale]\label{thm:hub-generic-sharp}
Fix \(a>0\). Under \eqref{eq:hub-common-test} with \(G\ge L\),
every feasible instance satisfies
\[
 k<\frac{c_*B}{a},\qquad
 h<B\sqrt{k/2}<\sqrt{\frac{c_*}{2a}}\,B^{3/2}.
\]
The supremum of feasible \(h\), over all such geometric data with
load at most \(B\), is \(\Theta_a(B^{3/2})\) as \(B\to\infty\).
The lower bound holds with integer widths. It is a sharpness statement
for the freely stipulated common-charge model.
\end{theorem}

\paragraph{Proof outline.}
The free-saving cut forces a bound on the number of vertices;
the random-cut resultant converts that into a bridge bound. For
attainment, root-vector terminals on a complete graph make every
balanced cut have a large resultant while the common charge stays
equal to the target length. The charge is stipulated in this model.

\begin{proof}\label{proof:hub-generic-sharp}
The cut in Lemma~\ref{lem:hub-pair-cut} gives
\(akG<c_*BL\le c_*BG\), proving the bound on \(k\).
Lemma~\ref{lem:hub-spring} proves the bound on \(h\).

For the lower bound take the complete graph on \(k\) vertices,
with a fixed integer width \(m>36a\) on every edge. Put the
terminal at \(i\) of edge \(ij\) at
\(p_{ij}=(e_i-e_j)/\sqrt2\). Opposite incidences are negatives,
\(L=2\), \(T=mk(k-1)\), and the load is \(m(k-1)\).
For a cut \(S\) of size \(s\), the unweighted incidence sum is
\[
 v_S=\frac{k\one_S-s\one}{\sqrt2},\qquad
 \norm{v_S}^2=\frac{ks(k-s)}2\ge\frac{k^3}{9}.
\]
Set \(t=1/(3\sqrt{k})\), and choose hubs
\(z=tv_S/\norm{v_S}\), \(w=-z\). The concavity estimate
\(\norm{p-tu}\le1-t(p\cdot u)+t^2/2\) for unit \(p,u\)
gives
\[
 T-F_S(z,w)\ge2tm\norm{v_S}-\frac{mk(k-1)t^2}{2}.
\]
With \(h=mk^{3/2}/6\), subtraction of \(2th\) leaves at least
\(mk/18\). Taking \(G=L=2\), this exceeds \(akG\).
For any sufficiently large budget \(B\), choose
\(k=\lfloor B/m\rfloor+1\). Its actual load is at most \(B\),
and its feasible bridge has order \(B^{3/2}\), as required.
\end{proof}

The universal-cut requirement cannot be replaced by one selected cut.
Take a perfect matching on \(2n\) vertices, with width one and
terminals \(0,1\) on each edge. For the cut separating all left
endpoints from all right endpoints the minimum cost is
\(\min\{n,h\}\), so its saving is positive for every \(h<n\)
at fixed \(B=L=1\). If \(n\) is even, a balanced union of whole
matching edges has resultant zero and no positive saving. This also
tests precisely why a direct-sum test must include its specified
family of cuts.

\section{Binary certificates and the sharp equal-length scale}
\label{sec:hub-binary-equal}

An integrable binary certificate determines an ellipsoid whose
trace bound uses only the expected diameter. We apply
Banaszczyk's theorem in the normalization of
\cite[Theorem~1.1, p.~2]{DadushGargLovettNikolov2019Read}:
vectors of norm at most \(1/5\) admit a signed sum in any symmetric
convex body of standard Gaussian measure at least \(1/2\).

\begin{lemma}[Certificate ellipsoid]\label{lem:hub-binary-ellipsoid}
For a binary certificate of cost \(C\), there is a positive
semidefinite operator \(Q_0\) such that
\[
 \tr Q_0\le C^2/4,\qquad
 (p-q)/2\in Q_0^{1/2}\mathbb B_2\quad(p,q\in P).
\]
More precisely, all half differences belong to a common centrally
symmetric convex set \(Z\) contained in this ellipsoid.
\end{lemma}

\paragraph{Proof outline.}
Weight each rank-one covariance by the inverse generator length.
Its trace then depends on the first moment of the image diameter,
which is the actual charge. A support-function comparison puts all
half differences in the resulting ellipsoid without assuming a
second moment.

\begin{proof}\label{proof:hub-binary-ellipsoid}
Select and order the two image points of each sample, using the first
two different images in a fixed enumeration of \(P\); use difference
zero for a one-point image. Let their difference be \(q_\omega\).
There is a measurable \(t_{pq,\omega}\in\{-1,0,1\}\) with
\[
 (p-q)/2=\E[t_{pq,\omega}q_\omega/2].
\]
Set \(g_\omega=q_\omega/2\) and \(M=\E\norm{g_\omega}=C/2\).
Let \(Z\) be the closure of the set of
\(\E[t_\omega g_\omega]\), for measurable \(|t_\omega|\le1\).
It is bounded, convex and centrally symmetric. On the span of the
generators put
\[
 Q_0=M\E\left[\frac{g_\omega g_\omega^{\mathsf T}}
                         {\norm{g_\omega}}\right],
\]
with the zero integrand at \(g_\omega=0\). The trace is \(M^2\).
For every \(u\), Cauchy--Schwarz gives
\[
 h_Z(u)^2=(\E|u\cdot g_\omega|)^2
 \le M\E\frac{(u\cdot g_\omega)^2}{\norm{g_\omega}}
 =u^{\mathsf T}Q_0u.
\]
The equality for the support function follows by taking the sign of
\(u\cdot g_\omega\). Comparison of support functions proves
\(Z\subseteq Q_0^{1/2}\mathbb B_2\). Projection of sample images
onto the finite span of the terminals, if needed, preserves their
means and can only reduce \(C\); this explains the permitted
inequality in the trace statement.
\end{proof}

\begin{lemma}[A balanced cut from a binary certificate]\label{lem:hub-binary-cut}
If all retained lengths equal one and \(k\ge43\), there is a
balanced cut satisfying
\[
 \norm{R_S}\le5\sqrt2\,BC.
\]
For lengths all equal to \(L>0\), the right-hand side is
\(5\sqrt2\,BC/L\).
\end{lemma}

\paragraph{Proof outline.}
Use the certificate ellipsoid for the geometric coordinates and
one extra coordinate for cardinality. Their joint Gaussian measure
is large enough for Banaszczyk's theorem in
\cite[Theorem~1.1, p.~2]{DadushGargLovettNikolov2019Read}, so one
signing controls both the resultant and the balance condition.

\begin{proof}\label{proof:hub-binary-cut}
For unit lengths, \(x_e/2\in Z\), so
\(v_i/(2B)\in Z\subseteq Q_0^{1/2}\mathbb B_2\).
All inverses below are taken on the range of \(Q_0\). The vectors
\[
 \frac1{5\sqrt2}\left(Q_0^{-1/2}\frac{v_i}{2B},1\right)
\]
have norm at most \(1/5\). Consider the symmetric convex body
\[
 K=\{(y,t):\norm{Q_0^{1/2}y}\le C,\ |t|\le2\}.
\]
Its standard Gaussian measure is at least \((3/4)^2>1/2\):
Markov's inequality uses \(\tr Q_0\le C^2/4\) for its first
coordinate and \(\E t^2=1\) for its second, and the coordinates
are independent. Banaszczyk's theorem gives signs with
\[
 \norm{\sum_i\sigma_i v_i}\le10\sqrt2\,BC,\qquad
 |\sum_i\sigma_i|\le10\sqrt2.
\]
For \(k\ge43\), the positive-sign set is balanced. Its resultant
is half the signed sum, since \(\sum_i v_i=0\). Rescale all
terminals and certificate images by \(1/L\) for the final assertion.
\end{proof}

\begin{theorem}[Sharp equal-length binary scale]\label{thm:hub-binary-unit-sharp}
Fix \(a>0\). Suppose every positive target length is the same,
and every balanced cut passes the binary test with charge \(akC\).
Then
\[
 h=O_a(B^{4/3}).
\]
The supremum of feasible bridge widths in this geometric model is
\(\Theta_a(B^{4/3})\) as \(B\to\infty\). Its lower bound has
integer widths and a finite binary certificate. Thus the exponent
and the absence of a logarithmic factor are sharp in this model.
\end{theorem}

\paragraph{Proof outline.}
The binary cut is strongest when the charge is small, while the
free-saving cut forces that charge to be small when there are many
vertices. Combining these with the random-cut bound gives the
four-thirds power. A complete graph and a finite random-sign
certificate give matching order for every sufficiently large
load budget.

\begin{proof}\label{proof:hub-binary-unit-sharp}
Scale the common length to one. Lemma~\ref{lem:hub-pair-cut} gives
\(akC<c_*B\), whereas Lemmas~\ref{lem:hub-spring} and
\ref{lem:hub-binary-cut} give, for \(k\ge43\),
\[
 h<B\min\left\{\sqrt{k/2},\frac{5\sqrt2c_*B}{ak}\right\}.
\]
Splitting at \(k=B^{2/3}\) bounds this by \(O_a(B^{4/3})\).
For \(k<43\), the random-cut bound is \(O(B)\). Feasibility
implies \(B>2a\), since \(T\le kBC/2\) and the debit is
\(akC\); hence the bounded-\(k\) estimate also has the asserted
form, including budgets smaller than one.

For sharpness use the complete graph on \(k\) vertices, width
\(m\) on every edge. For \(i<j\), place its endpoints at
\(e_i\) at vertex \(i\) and \(-e_i\) at vertex \(j\).
All lengths are two. With a uniform sign vector
\(\epsilon\in\{-1,1\}^k\), define
\[
 X_\epsilon(e_i)=\epsilon_i\epsilon,\qquad
 X_\epsilon(-e_i)=-\epsilon_i\epsilon.
\]
Every sample has image in \(\{\epsilon,-\epsilon\}\), and
\(\E(\epsilon_i\epsilon)=e_i\). Thus this certificate has cost
\(C=2\sqrt{k}\).

Let \(S\) be any balanced cut of size \(s\). Each crossing edge
contributes to the coordinate of its smaller endpoint. Contributions
to a fixed coordinate all have the same sign, because that sign is
determined by whether the smaller endpoint belongs to \(S\).
Consequently
\[
 \norm{R_S}\ge\frac{\norm{R_S}_1}{\sqrt{k}}
 =\frac{m s(k-s)}{\sqrt{k}}
 \ge\frac{2m k^{3/2}}9.
\]
There are \(U=mk(k-1)/2\) edges counted with width and
\(T=2U\). Use hubs \(\pm tR_S/\norm{R_S}\). The same
concavity estimate as in Theorem~\ref{thm:hub-generic-sharp} gives
\[
 D_S(h)\ge\sup_{t\ge0}
      \{2t(\norm{R_S}-h)-Ut^2\}.
\]
For \(h=mk^{3/2}/9\), this is at least
\[
 \frac{h^2}{U}=\frac{2mk^2}{81(k-1)}>\frac{2mk}{81}.
\]
Choose \(m=\lceil100\max\{1,a\}\sqrt{k}\rceil\). Then
\(m>81a\sqrt{k}\), so the last quantity exceeds
\(akC=2ak\sqrt{k}\). The load is
\(m(k-1)=\Theta_a(k^{3/2})\), while
\(h=\Theta_a(k^2)\). For each sufficiently large budget take the
largest affordable \(k\); consecutive loads have bounded ratio,
so this proves the lower bound for all such budgets. Scaling every
terminal and sample image by \(1/2\) gives unit lengths and cost
\(\sqrt{k}\), with the same bridge width.
\end{proof}

For a circuit application one would also need a compatible
tensor price and a decomposition yielding the layouts. The
geometric assertion alone requires neither.

\section{Arbitrary lengths by two successive signings}
\label{sec:hub-binary-arbitrary}

Unequal lengths call for one cut controlling every relevant
scale. We normalize the vector families by the total incident
load and put all second-stage curvature errors into one joint
covariance block. This gives bounds on each length band as well
as on the sum of the gains.
Banaszczyk's theorem is used in the normalization of
\cite[Theorem~1.1, p.~2]{DadushGargLovettNikolov2019Read}.
The estimates allow arbitrary positive real widths and
integrable certificates.

\begin{lemma}[Jointly normalized length bands]
\label{lem:hub-simultaneous-bands}
Partition a nonempty collection of retained edges into \(m\ge1\)
nonempty bands, with radii \(r_j>0\) such that
\[
 r_j/2<\ell_e\le r_j\qquad(e\in E_j).
\]
Suppose that all original terminals admit an integrable binary
pointwise-averaging certificate of cost \(C\). If
\(k\ge300\sqrt m\), there is a single balanced cut for which,
simultaneously for every band,
\begin{align}
 \|R_j\|&<100\sqrt m\,BC/r_j,
 \label{eq:hub-band-resultant}\\
 \sup_y S_j(y)&<2^{18}mBr_j.
 \label{eq:hub-band-saving}
\end{align}
Here \(R_j\) is the signed band resultant, and \(S_j\) is the
spring sum from Lemma~\ref{lem:hub-spring}. The constants do not
depend on dimension, the terminal centers, positive-width lower
bounds, or the certificate's probability space.
\end{lemma}

\paragraph{Proof outline.}
First fix an auxiliary vertex partition with moderate curvature
error in every band. Sign its two parts successively. In either
signing, the selector, principal-direction and transverse vector
families form three whole stacks of norm at most one. In the
second signing, all curvature errors form one additional covariance
block of norm at most one. Gaussian second moments and a union
bound give one body of measure greater than one half. The resulting
cut has simultaneous resultant and curvature bounds; the existing
master-gain inequality converts those bounds into free saving.

\begin{proof}\label{proof:hub-simultaneous-bands}
Orient the edges. For each vertex and band let
\[
 d_{ij}=\sum_{\substack{e\in E_j\\e\ni i}}b_e,
 \qquad
 v_{ij}=\sum_{\substack{e\in E_j\\e\ni i}}
                    \varepsilon_{ie}b_ex_e.
\]
Thus \(\sum_jd_{ij}\le B\), \(\|v_{ij}\|\le d_{ij}\),
and \(\sum_i v_{ij}=0\). Put
\[
 U_j=\sum_{e\in E_j}b_e>0,\quad
 A_j=\sum_{e\in E_j}b_ex_ex_e^{\mathsf T},\quad
 Q_j=U_jI-A_j,\quad
 M_e=b_e(I-x_ex_e^{\mathsf T}).
\]
Choose a top unit eigenvector \(u_j\) of \(A_j\), let \(P_j\)
be projection onto \(u_j^\perp\), and write
\[
 v_{ij}=\alpha_{ij}u_j+w_{ij},\qquad
 A_{j,\perp}=P_jA_jP_j|_{u_j^\perp}.
\]
Inverse operators are always restricted to their ranges. A zero
range is omitted, and its corresponding vector is zero.

\paragraph{The auxiliary partition.}
Take independent signs \(\tau_i\) and let \(U,V\) be their sign
classes. Group parallel edges of a band by their unordered vertex
pair, writing their total width as \(c_{iv,j}\) and
\(N_{iv,j}=\sum_{e=iv,\ e\in E_j}b_ex_ex_e^{\mathsf T}\).
The curvature of edges crossing this partition satisfies
\[
 Q_{UV,j}-Q_j/2
 =-\frac12\sum_{i<v}\tau_i\tau_v(c_{iv,j}I-N_{iv,j}).
\]
The distinct sign products are orthogonal in mean square.
Separate the scalar sum from the matrix sum before using the
Frobenius norm. Since \(\|N_{iv,j}\|_{\mathrm F}\le c_{iv,j}\),
\[
 \mathbb E\|Q_{UV,j}-Q_j/2\|_{\mathrm{op}}^2
 \le\sum_{i<v}c_{iv,j}^2\le BU_j.
\]
The last inequality uses \(c_{iv,j}\le B\). Markov's inequality
and a union bound give a choice of the auxiliary partition with
\begin{equation}
 \|Q_{UV,j}-Q_j/2\|_{\mathrm{op}}
 \le2\sqrt{mBU_j}\qquad(1\le j\le m).
 \label{eq:hub-auxiliary-curvature}
\end{equation}
Its probability of failure is at most \(1/4\). This auxiliary
partition need not be balanced and will not be the final cut.

\paragraph{Three stacks with uniformly bounded norms.}
Let \(Q_0\) and \(Z\) be the certificate ellipsoid and symmetric
convex set from Lemma~\ref{lem:hub-binary-ellipsoid}. In particular
\(\operatorname{tr}Q_0\le C^2/4\) and
\(\ell_ex_e/2\in Z\subseteq Q_0^{1/2}\mathbb B_2\).
For each vertex form the three stacks
\begin{equation}\label{eq:hub-vector-blocks}
\begin{aligned}
 a_i^{\mathrm{sel}}&=
  \bigoplus_j\frac{r_j}{4B}Q_0^{-1/2}v_{ij},\\
 a_i^{\mathrm{pr}}&=(\alpha_{ij}/B)_{j=1}^m,\\
 a_i^{\mathrm{tr}}&=
  \bigoplus_j B^{-1/2}A_{j,\perp}^{-1/2}w_{ij}.
\end{aligned}
\end{equation}
All three have norm at most one. Indeed, if \(d_{ij}>0\),
\[
 \frac{r_jv_{ij}}{4d_{ij}}\in Z,
\]
because it is a convex combination of signed vectors
\(r_jx_e/4\in Z\). Therefore the selector stack has squared
norm at most \(\sum_j(d_{ij}/B)^2\le1\). The same bound
holds for the principal stack.

For the transverse stack, weighted Cauchy--Schwarz gives the
sharper, band-load-dependent estimate
\[
 w_{ij}w_{ij}^{\mathsf T}
 \preceq d_{ij}\sum_{\substack{e\in E_j\\e\ni i}}
            b_e(P_jx_e)(P_jx_e)^{\mathsf T}
 \preceq d_{ij}A_{j,\perp}.
\]
After applying the inverse square root on the range, this implies
\(\|A_{j,\perp}^{-1/2}w_{ij}\|^2\le d_{ij}\).
Summing over the bands proves
\(\|a_i^{\mathrm{tr}}\|^2\le\sum_jd_{ij}/B\le1\).
Using \(B\) in place of \(d_{ij}\) before this summation would
unnecessarily lose the improvement.

Add a single scalar count coordinate equal to one. Set
\[
 \Lambda=5\sqrt5.
\]
For the selector, principal, transverse and count Gaussian
coordinates, respectively, impose the conditions
\begin{equation}\label{eq:hub-vector-body}
\begin{aligned}
 \|Q_0^{1/2}g_j^{\mathrm{sel}}\|&\le2\sqrt m\,C,
 & |g_j^{\mathrm{pr}}|&\le4\sqrt m,\\
 \|A_{j,\perp}^{1/2}g_j^{\mathrm{tr}}\|&\le4\sqrt{mU_j},
 & |g^{\mathrm{count}}|&\le4\sqrt m.
\end{aligned}
\end{equation}
Each condition fails with probability at most \(1/(16m)\),
using respectively second moments at most \(C^2/4\), \(1\),
and \(U_j\).
All Gaussian spaces are finite dimensional. If a body below is
unbounded, intersect it with a sufficiently large centered ball;
the strict measure margins leave measure greater than one half
and preserve every stated constraint.

Apply Banaszczyk's theorem to vertices in \(U\), with their
three stacks and count coordinate divided by \(\Lambda\).
Each input has norm at most \(2/\Lambda<1/5\). The symmetric
convex product body has Gaussian measure at least
\(1-(3m+1)/(16m)\ge3/4\). Fix signs \(\sigma_i\) on \(U\)
given by the theorem.

\paragraph{One joint covariance for the second signing.}
For \(v\in V\), put
\[
 H_{vj}=\sum_{\substack{i\in U\\e=iv\in E_j}}\sigma_iM_e
       =s_{vj}I-N_{vj}.
\]
If \(d_{vj}^{UV}\) is the total width of these edges, then
\[
 |s_{vj}|\le d_{vj}^{UV},\quad
 \|N_{vj}\|_{\mathrm F}\le d_{vj}^{UV},\quad
 d_{vj}^{UV}\le B,\quad
 \sum_{v\in V}d_{vj}^{UV}\le U_j.
\]
For independent standard scalar Gaussians \(g_v\), separating
the scalar and rank-one sums gives
\begin{equation}
 \mathbb E\left\|\sum_{v\in V}g_vH_{vj}\right\|_{\mathrm{op}}^2
 \le2\sum_vs_{vj}^2+2\sum_v\|N_{vj}\|_{\mathrm F}^2
 \le4BU_j.
 \label{eq:hub-matrix-second-moment}
\end{equation}
Take the direct-sum Hilbert vector
\[
 c_v=\bigoplus_{j=1}^m(s_{vj},N_{vj}),\qquad
 \mathcal C=\sum_{v\in V}c_v\otimes c_v,
\]
where a matrix component has the Frobenius inner product. Each
\(\mathcal C^{-1/2}c_v\) has norm at most one: its squared
norm is a diagonal entry of the orthogonal projection onto the
row space of the matrix with columns \(c_v\). This statement
holds for singular \(\mathcal C\) on its range.

For a standard Gaussian \(g\) on that range,
\(\mathcal C^{1/2}g\) has the same joint law as
\(\sum_vg_vc_v\). This identity is joint over all bands, not
a replacement by independently chosen band errors. Define a body
in that one covariance block by requiring, for each band, that
the corresponding linear output obey
\[
 \|s_jI-N_j\|_{\mathrm{op}}\le8\sqrt{mBU_j}.
\]
It is a symmetric convex set, and its Gaussian measure is at least
\(1-m/(16m)=15/16\) by \eqref{eq:hub-matrix-second-moment} and
a union bound. No independence between the band conditions is used.

Now sign the vertices in \(V\), using the previous three stacks,
the one joint covariance block and the one count coordinate, all
divided by \(\Lambda\). The squared input norm is at most five,
so the normalized norm is at most \(1/5\). The entire Gaussian
body has measure at least
\[
 1-\frac{3m+1+m}{16m}\ge\frac{11}{16}>\frac12.
\]
Banaszczyk's theorem provides the required signs. An empty part
has signed sum zero; it requires no application of the theorem.

\paragraph{The one final cut.}
Let \(S\) be the positive-sign set after the two signings.
Each stage has count discrepancy at most \(4\Lambda\sqrt m\),
so the union has discrepancy at most
\(8\Lambda\sqrt m<90\sqrt m\le k/3\). The cut is balanced.
Because the full vertex sum in every band is zero, its resultant
is half the full signed sum. The Gaussian-body inequalities yield
\begin{align*}
 \|R_j\|&\le8\Lambda\sqrt m\,BC/r_j
                       <100\sqrt m\,BC/r_j,\\
 |u_j\cdot R_j|&\le4\Lambda\sqrt m\,B<45\sqrt m\,B,\\
 \|P_jR_j\|&\le4\Lambda\sqrt{mBU_j}<45\sqrt{mBU_j}.
\end{align*}
Let \(Q'_j\) be the curvature of edges crossing both the
auxiliary partition and \(S\). It is a genuine positive
semidefinite suboperator of the final crossing curvature, and
\[
 Q'_j=\frac12\left(Q_{UV,j}-\sum_{v\in V}\sigma_vH_{vj}\right).
\]
Consequently
\[
 \|Q'_j-Q_j/4\|_{\mathrm{op}}
 \le(1+4\Lambda)\sqrt{mBU_j}<46\sqrt{mBU_j}.
\]
The random auxiliary signs and the two existential signings have
different roles. No random-sign concentration claim is made for
the final signs.

Use Lemma~\ref{lem:hub-master-gain} in the band with
\(\rho=r_j\), \(\theta=1/4\), and principal subspace
\(\mathbb R u_j\). To bound the unconstrained spring supremum,
project \(y\) onto the ball of radius \(r_j\). Every spring
point \(\sigma_e\ell_ex_e\) lies in that ball, so this projection
does not increase any spring distance. Thus \(\|y\|\le r_j\)
suffices. Substitution in the master-gain estimate gives
\[
 \sup_y S_j(y)
 <\left(45\sqrt m+48\cdot45\cdot46\,m
                   +16\cdot45^2m\right)Br_j
 <2^{18}mBr_j.
\]
The last inequality uses \(m\ge1\). In a one-dimensional
direction space the transverse ranges are zero, and the same
bounds remain valid. This proves the lemma.
\end{proof}

The estimate gives control separately on each band.
For a bound on the total saving, a single span of well-separated
differences avoids the cost of summing over bands.
We develop this argument in Section~\ref{sec:jointwidth}.

\section{The exact cost of replacing a finite image by two points}
\label{sec:hub-finite-seeds}

When a certificate uses many image points we can first condition
on the entire sample and then refine it to a binary certificate.
The dimension of the ambient Hilbert space will play no role.
The same factor therefore applies to images that vary with the
sample and with the load budget.

\begin{lemma}[Exact cost of binary refinement]\label{lem:hub-finite-binary}
Let an integrable random map \(X\) on a finite terminal set have
at most \(q\ge2\) image points almost surely. There is a map \(Y\)
with at most two values in each sample and
\[
  \E[Y(p)\mid X]=X(p),\qquad
  \E[\diam Y(P)\mid X]\le\rho_q\diam X(P),\qquad
  \rho_q=(q-1)\sqrt{\frac{q}{2\lfloor q^2/4\rfloor}} .
\]
This factor is optimal even for deterministic \(X\).
Thus if \(X\) averages pointwise to the identity, so does \(Y\).
\end{lemma}

\begin{proof}\label{proof:hub-finite-binary}
The same balanced subsets give the upper estimate and the dual
witness on a regular simplex. Condition on \(X\) and enumerate its
distinct images \(a_1,\ldots,a_r\) in order of first occurrence.
Keep a constant sample unchanged. Otherwise write
\[
 D=\diam X(P),\quad b_i=a_i-\bar a,\quad
 \bar a=r^{-1}\sum_i a_i,\quad m=\lfloor r/2\rfloor,\quad
 \gamma=\frac{m(r-m)}{r(r-1)} .
\]
Choose a uniform \(m\)-subset \(I\) of the \(r\) indices and put
\(Z=\sum_{i\in I}b_i\). Send every preimage of \(a_i\) to
\[
       \bar a+\gamma^{-1}(\one_{\{i\in I\}}-m/r)Z .
\]
Indeed \(\E Z=0\) and
\(\E[\one_{\{i\in I\}}Z]=(m/r-m(m-1)/(r(r-1)))b_i=\gamma b_i\).
In particular \(\E\norm Z^2=\gamma\sum_i\norm{b_i}^2\).
The two outputs are separated by \(\norm Z/\gamma\), of mean at most
\[
 \left(\frac1{\gamma r}\sum_{i<j}\norm{a_i-a_j}^2\right)^{1/2}
 \le (r-1)\sqrt{\frac{r}{2m(r-m)}}D .
\]
The bound increases with \(r\): its square is \(2(r-1)^2/r\)
for even \(r\) and \(2r(r-1)/(r+1)\) for odd \(r\), and direct
comparison at consecutive integers gives the assertion.
All choices are measurable. Displacements from the first image
are \(O_q(D)\), so only first moments of the original law are used.

For sharpness let \(a_i=(e_i-\mathbf1/q)/\sqrt2\) for \(1\le i\le q\).
These points have diameter one. For any binary outputs \(Y_i\)
with means \(a_i\), write \(I\) for one fibre and \(v\) for its
output minus the other one, with \(v=0\) on constant samples. Then
\[
 \frac{q-1}2=\E\sum_i\ip{a_i}{Y_i}
 =\E\Big\langle\sum_{i\in I}a_i,v\Big\rangle
 \le\sqrt{\frac{\lfloor q^2/4\rfloor}{2q}}\,\E\norm v ,
\]
since the squared subset norm is \(|I|(q-|I|)/(2q)\).
This gives exactly \(\rho_q\).
\end{proof}

The order \(\rho_q\asymp\sqrt q\) explains the exponent \(1/6\)
in the bridge width. The span argument below shows that the
permitted width grows at most as the cube root of the ratio
between the refined and original charges.

\section{Graph-certified seeds reduce to binary certificates}
\label{sec:hub-graph-seeds}

An averaging seed may itself be realized through a graph with many
auxiliary vertices. The relevant hypothesis is a cut constraint on
that graph. Goemans and Williamson's Steiner cut-relaxation theorem
\cite[Table~1, p.~297; Theorem~2.4, pp.~303--304]{GoemansWilliamson1995}
then produces a short tree. Sampling a tree edge gives an exact binary
refinement. Its relative cost is independent of the number of
auxiliary vertices.

For a finite labelled terminal set \(P\), let \(a:P\to\R^n\)
be one seed map. A graph certificate for \(a\) consists of a finite
undirected graph, distinguished terminal vertices carrying these
labels at positions \(a(p)\), arbitrary auxiliary vertex positions
\(z_v\), nonnegative real edge loads \(c_e\), and a number
\(\eta>0\) such that
\begin{equation}\label{eq:hub-graph-seed-cut}
 \sum_{e\in\delta(S)}c_e\ge\eta
 \quad\text{whenever }S\text{ separates terminal labels}.
\end{equation}
Distinct labels may have coincident positions. Write
\[
 G(a)=\eta^{-1}\sum_e c_e\norm{z_{e,+}-z_{e,-}}.
\]
A finite pointwise-averaging distribution of such seeds has
\(\E a(p)=p\) and charge \(G=\E G(a)\). The graph and its size
may differ between seeds. The seed graphs are distinct from the
fixed graph whose two-hub comparison is being tested.

\begin{proposition}[Binary refinement of graph certificates]
\label{prop:hub-graph-binary-refinement}
Every graph-certified distribution above has a binary
pointwise-averaging refinement of cost at most \(2G\), and
\(G\ge\operatorname{diam}P\). For
\(P_d=\{\pm e_i/2:1\le i\le d\}\), necessarily
\[
 G\ge\sqrt d/2.
\]
There is no bound on the number of auxiliary vertices or on the
number of distinct seed values in these assertions.
\end{proposition}

\paragraph{Proof outline.}
Goemans and Williamson's cut-relaxation theorem
\cite[Theorem~2.4, pp.~303--304]{GoemansWilliamson1995}
turns the fractional graph cost into a short terminal tree.
Sampling a tree edge preserves every terminal mean. Level cuts
then compare the original charge with diameter, and the same tree
expansion gives the orthogonal-set lower bound.

\begin{proof}\label{proof:hub-graph-binary-refinement}
Fix a seed. The vector \(x_e=c_e/\eta\) is feasible for the
undirected Steiner cut relaxation on its graph. Its proper function
is one on exactly the cuts separating its terminal vertices.
Goemans and Williamson's theorem gives a terminal-connecting forest
of total edge length at most twice the fractional optimum, and
hence at most \(2G(a)\). Its component containing all terminals
can be pruned to a tree without increasing its length. The source
theorem has the sharper factor \(2-2/t\) for \(t\ge2\) terminal
vertices; we only need the uniform factor two. For an empty or
singleton terminal set use a trivial tree. Feasibility ensures that
two or more terminals lie in one connected component.

The stated theorem uses rational costs. For the present real
nonnegative edge lengths, approximate the cost vector by nonnegative
rational vectors on this fixed finite graph. For each approximation
the theorem supplies one of finitely many forests. An infinite
subsequence uses the same forest, and passage to the limit preserves
its cost bound against the fixed feasible vector \(x\). Thus zero
lengths and arbitrary real positions cause no exception. No claim
about algorithmic bit complexity on real data is required.

Let the resulting tree have total length \(M\), and root it at a
vertex of position \(z_0\). For an oriented edge toward its child,
write its displacement as \(u_e\), and let \(S_e\subseteq P\)
be the labels below it. Telescoping along the root path gives
\[
 a(p)=z_0+\sum_e\one_{S_e}(p)u_e.
\]
If \(M>0\), choose a positive-length edge with probability
\(\norm{u_e}/M\), and use the binary map
\[
 Y_e(p)=z_0+\frac{M}{\norm{u_e}}\one_{S_e}(p)u_e.
\]
It has conditional mean \(a(p)\) and diameter at most \(M\).
If \(M=0\), all terminal positions coincide, and the seed is
already constant. Averaging these refinements over the original
finite distribution proves a binary cost at most \(2G\).
The new images are allowed outside the original seed's convex hull,
as the binary certificate definition permits.

We verify the original charge's diameter lower bound directly.
For two seed terminals at different positions, project every graph
vertex onto the line in the direction of their difference; call
the resulting scalar function \(\phi\). For every threshold
strictly between their two projected values, the level cut
separates the terminals, so its load is at least \(\eta\).
The finite edge identity
\[
 \sum_e c_e|\phi(z_{e,+})-\phi(z_{e,-})|
 =\int_{\R}\sum_{e\in\delta(\{v:\phi(z_v)<t\})}c_e\,dt
\]
therefore bounds the left side below by their distance times
\(\eta\). Euclidean lengths dominate projected lengths, giving
\(G(a)\ge\norm{a(p)-a(q)}\). Jensen's inequality after
averaging gives \(G\ge\norm{p-q}\), and then the diameter bound.

For the final assertion define
\[
 F(a)=\sum_{i=1}^d
     \ip{e_i}{a(e_i/2)-a(-e_i/2)}.
\]
In the tree expansion, the coefficient of each \(u_e\) is a
vector whose coordinates are in \(\{-1,0,1\}\); its norm is at
most \(\sqrt d\). Therefore
\(F(a)\le\sqrt d\,M\le2\sqrt d\,G(a)\).
The pointwise mean identity gives \(\E F(a)=d\), so
\(G\ge\sqrt d/2\). This argument allows coincident images of
different labels.
\end{proof}

\begin{corollary}[Two hubs with a graph certificate]
\label{cor:hub-graph-seed-bounds}
For arbitrary lengths and centers the common-charge test
\eqref{eq:hub-common-test} with a graph-certified charge implies
\(h=O_a(B^{4/3})\). The estimate is uniform in the number of
auxiliary vertices. It is attained in order with equal lengths
and integer edge widths.
\end{corollary}

\begin{proof}
The preceding proposition gives \(G\ge L\) and a binary certificate
of cost \(C\le2G\). Apply Proposition~\ref{prop:hub-relative-certificate}
below with \(\kappa=2\). Its proof uses only the separated
directions and the binary certificate.

For attainment,
use the finite binary certificate
in Theorem~\ref{thm:hub-binary-unit-sharp}. For each binary sample
with values \(u,v\), join two auxiliary vertices at these positions
by an edge of load one. Attach each labelled terminal to its
appropriate auxiliary vertex by a load-one edge of length zero.
Every terminal-separating cut in this connected graph crosses at
least one load-one edge. With \(\eta=1\), its graph cost is
\(\norm{u-v}\), exactly the sample's binary diameter. A constant
sample uses a zero-length star. Thus the same finite distribution
has the same charge and retains the matching geometric lower bound.
\end{proof}

\begin{proposition}[Necessary tensor cut condition]
\label{prop:hub-graph-seed-tensor-cut}
Fix a finite seed graph and real loads \(c_e\ge0\). Suppose that,
over an arbitrary field, a terminal diagonal tensor of logarithmic
dimension \(N\eta+o(N)\) is a sum of \(2^{o(N)}\) local restrictions
of graph-wire tensors on this graph. Assume their edge dimensions
have logarithms at most \(Nc_e+N\varepsilon_N\), where the same
\(\varepsilon_N\to0\) applies to every edge and every summand.
In particular, all summands may use one common graph-wire tensor.
Then \eqref{eq:hub-graph-seed-cut} holds on
every terminal-separating cut. Exact restrictions and ordinary
asymptotic subrank certificates are special cases.
\end{proposition}

\begin{proof}\label{proof:hub-graph-seed-tensor-cut}
Across a cut separating at least two terminal labels, the diagonal
tensor has flattening rank equal to its dimension. A graph-wire
tensor has flattening rank equal to the product of dimensions of
the wires crossing that cut: internal wires belong to one tensor
factor and contribute rank one to this bipartition. Local linear
maps and contractions cannot increase the rank, and matrix rank
is subadditive under addition. Thus the proposed sum satisfies
\[
 2^{N\eta+o(N)}
 \le2^{o(N)}\prod_{e\in\delta(S)}2^{Nc_e+o(N)}.
\]
The graph is fixed and finite, and the edge errors are uniform
over the summands, so their sum on a cut is still \(o(N)\).
Taking base-two logarithms, dividing by \(N\),
and passing to the limit gives the asserted cut inequality.
The argument is valid over every field and makes no converse
claim about whether cut constraints suffice for tensor restriction.
\end{proof}

These results bound the specified graph certificates. They do not
show that an arbitrary actual spectral selector has such a
certificate, or that its optimal price equals the graph-certified
charge. The number of terms required in an actual tensor cover must
also be checked separately.

\section{The sharp scale for a Gaussian mean-width charge}
\label{sec:hub-meanwidth}

We use the Gaussian comparison of
\cite[Theorem~1]{HexagonTwoHub2026}. We specify both tests since
the same construction works for the two and the distinction
matters for simultaneous charges.

For the original finite terminal set \(P\), define
\begin{equation}\label{eq:hub-meanwidth-definition}
 W=W(P)=\sqrt{2\pi}\,\E\max_{p\in P}g\cdot p
 =\sqrt{\pi/2}\,\E\left(\max_{p\in P}g\cdot p-
                              \min_{p\in P}g\cdot p\right).
\end{equation}
Here \(g\) is a standard Gaussian in a finite-dimensional space
containing \(P\). The expectation is unchanged by translating \(P\);
the equality follows from the symmetry of \(g\).
For any \(p,q\in P\), the range is at least
\(|g\cdot(p-q)|\), whose expectation is
\(\sqrt{2/\pi}\norm{p-q}\). Thus
\[
 W\ge\operatorname{diam}P\ge L>0.
\]
Projection of the hubs onto \(\operatorname{conv}P\) permits
\(\norm{z-w}\le\operatorname{diam}P\), although the estimates below
will also control larger separations.

Let \(\mathcal A_k\) contain one representative from each
complementary pair of balanced cuts. Complements have equal
\(D_S(h)\), by interchanging the two hubs. We consider two tests:
\begin{align}
 D_S(h)&>akW\quad(S\in\mathcal A_k),\quad a>0\text{ fixed},
       \label{eq:hub-meanwidth-common-test}\\
 \sum_{S\in\mathcal A_k}2^{-D_S(h)/W}&<1.
       \label{eq:hub-meanwidth-direct-test}
\end{align}
They are separate hypotheses. Both require positive saving on every
balanced cut. The second tests each cut at its own cost; in a tensor
application it corresponds to a direct-sum inequality on the common
terminal spaces. No such application is assumed in the geometric
proof here. Unless a base is written, logarithms in this section are
natural. We assume \(B\ge1\) to include bounded vertex counts in the
uniform estimates.

\begin{theorem}[Sharp mean-width scale]\label{thm:hub-meanwidth-sharp}
For either \eqref{eq:hub-meanwidth-common-test} or
\eqref{eq:hub-meanwidth-direct-test}, the supremum of feasible bridge
widths over the configurations of Section~\ref{sec:hub-models} with
load at most \(B\) satisfies
\[
 \sup h=\Theta_a\!\left(
          \frac{B^{3/2}}{(\ln B)^{1/4}}\right)
 \qquad(B\longrightarrow\infty).
\]
For the direct-sum test all constants are absolute. The lower bound
uses integer widths and holds at every sufficiently large real
budget \(B\).

Every feasible instance satisfies \(k=O_a(B)\). On the complete
graph with common edge width \(m\), bridge width at least
\(cB\sqrt k\) for fixed \(c>0\) requires \(m=\Omega_a(\sqrt{\ln k})\)
as \(k\) tends to infinity, and this order suffices for some \(c>0\).
\end{theorem}

The upper bounds are \cite[Theorem~1, \S3]{HexagonTwoHub2026}.
In Section~\ref{sec:jointwidth} we give the more general argument
that controls Gaussian and finite-image charges on the same
layout. We record here the finite constants for the circuit bound.

\subsection{The complete-graph lower construction}
\label{sec:hub-meanwidth-construction}

Use the root-vector construction from
Theorem~\ref{thm:hub-generic-sharp} on \(k\ge2\) vertices, with an
integer width \(m\) on every edge. Its incidence at \(i\) on \(ij\) is
\[
 p_{ij}=(e_i-e_j)/\sqrt2,\qquad p_{ji}=-p_{ij}.
\]
Thus \(T=mk(k-1)\) and the actual load is \(B_k=m(k-1)\).
For a balanced cut of size \(s\), its unweighted incidence sum is
\[
 v_S=\frac{k\one_S-s\one}{\sqrt2},\qquad
 \norm{v_S}^2=\frac{ks(k-s)}2\ge\frac{k^3}{9}.
\]
Taking \(t=1/(3\sqrt k)\), hubs \(\pm tv_S/\norm{v_S}\), and
\(h=mk^{3/2}/6\), the explicit calculation in that theorem gives
\begin{equation}\label{eq:hub-meanwidth-construction-saving}
 D_S(h)\ge mk/18\qquad(S\in\mathcal A_k).
\end{equation}
In particular, the same choice of \(m\) and \(h\) works for every cut.

The terminal projection range gives
\[
 W=2\sqrt\pi\,\E\max_{i\le k}g_i\le 2\sqrt{2\pi\ln k}
\]
for independent standard normal \(g_i\). The inequality follows
from \(\E\exp(\lambda\max_i g_i)\le k\exp(\lambda^2/2)\)
at \(\lambda=\sqrt{2\ln k}\). Thus
\(m=\lceil100a\sqrt{\ln k}\rceil\) pays the first test strictly
since \(100/18>2\sqrt{2\pi}\). Take \(a=1\) for the second
test, with at most \(2^k\) terms.

\subsection{Rounding two orthogonal components}

We will use the rounding step of
\cite[Lemma~5, \S3]{HexagonTwoHub2026} inside a count of
simultaneous sign choices. The two components have different
budgets. The first is controlled by its dimension, the second
by its total squared norm.

\begin{lemma}[Rounding two orthogonal components]
\label{lem:hub-meanwidth-rounding}
Let \(l_i\) lie in a space of dimension \(D_0\ge1\), with
\(\norm{l_i}\le B\), and let \(w_i\) lie in its orthogonal
complement. For every finite index set \(I\) there are signs
\(\tau_i\in\{-1,1\}\) such that
\[
 \norm{\sum_{i\in I}\tau_i l_i}^2\le4D_0B^2,\qquad
 \norm{\sum_{i\in I}\tau_i w_i}^2
       \le6\sum_{i\in I}\norm{w_i}^2.
\]
\end{lemma}

\section{Separated directions and the cost of a finite image}
\label{sec:jointwidth}
How many values must one sample of an unbiased map take if the
bridge is as wide as the Gaussian comparison permits? We show that
the threshold is of order \(B/(\ln B)^{3/2}\). The obstruction is a
sequence of long successive orthogonal residuals, forced by the
width alone. It applies for arbitrary edge lengths. It also
applies if one replaces the common lower bound on each cut by
the sum of their individual contributions.

Use the multigraph, terminals \(P\), incident bound \(B\) and
savings \(D_S(h)\) of Section~\ref{sec:hub-models}. Orient each
edge and put \(a_e=p_{ei}-p_{ej}\) for its terminal difference.
Fix \(G>0\) before choosing the cut. Allow either test
\[
 \begin{aligned}
 \text{(I)}\quad &D_S(h)>akG\text{ for every balanced }S,\quad a>0,\\
 \text{(II)}\quad &\sum_{S\in\mathcal A_k}2^{-D_S(h)/G}<1.
 \end{aligned}
\]
As in \eqref{eq:hub-meanwidth-direct-test}, the sum uses each
complementary pair once. The optimizing hubs may depend on the pair.

\begin{theorem}\label{thm:joint-directions}
Let \(A=2^{13}\). In (I) take \(\alpha=a\). In (II) assume \(k\ge8\)
and take \(\alpha=1/8\). Under either test set
\[
 r=\left\lfloor\left(\frac{h}{AB}\right)^2\right\rfloor,\qquad
 \rho=\frac{\alpha kG}{AB}.
\]
There are \(r\) nonloop edges with differences \(a_1,\ldots,a_r\) such that
\(\dist(a_j,\operatorname{span}\{a_1,\ldots,a_{j-1}\})>\rho\)
for \(1\le j\le r\). Also \(h^2<kB^2/2\), including for \(k<8\) in (II).
\end{theorem}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\fill[teal!9] (-.15,-.3) rectangle (4.8,.3);
\draw[teal](-.15,0)--(4.85,0);
\draw[->,thick,ink](0,0)--(2.4,0)node[below=4pt]{\(a_1\)};
\draw[->,thick,ink](0,0)--(3.65,1.08)node[above left]{\(a_2\)};
\draw[<->,rust,thick](3.65,0)--node[right]{\(>\rho\)}(3.65,1.08);
\node[anchor=west,text width=8.15cm] at (5.45,.38)
{The shaded strip has radius \(\rho\) around the first span.
Each new difference escapes the corresponding tube around \emph{all} earlier differences.};
\end{tikzpicture}
\end{center}
\noindent
In particular, when \(h\) is at least a fixed positive multiple of \(B\sqrt k\)
and \(k\) is sufficiently large, a positive fraction of \(k\) directions is required.
The distance at each step is at least a constant times \(kG/B\).

\smallskip\noindent
The theorem gives a necessary condition. It cannot certify feasibility by itself.
For example, separate a graph into two equal parts with no edge between them.
Even independent edge differences inside those parts give no positive saving at that cut.

\subsection{Counting simultaneous signings}
We use the successive sign choices of
Lemma~\ref{lem:hub-simultaneous-bands} and the rounding of
Lemma~\ref{lem:hub-meanwidth-rounding}. We need many first
choices and, for each such choice, many second choices.

\begin{lemma}\label{lem:joint-signs}
Let \(\norm{l_i}\le B\) in dimension \(d\ge1\) and let \(w_i\) lie in any
real Hilbert space, \(1\le i\le n\). Put \(V=\sum_i\norm{w_i}^2\).
At least \(2^{n/2}\) sign vectors satisfy both
\[
 \Big\|\sum_i\sigma_i l_i\Big\|\le4B\sqrt d,\qquad
 \Big\|\sum_i\sigma_i w_i\Big\|\le2\sqrt{6V}.
\]
\end{lemma}
\begin{proof}
First work on any subset \(I\) and obtain one signing with bounds
\(2B\sqrt d,\sqrt{6V_I}\), \(V_I=\sum_{i\in I}\norm{w_i}^2\).
Apply Lemma~\ref{lem:hub-meanwidth-rounding} in the orthogonal
direct sum of the two spaces. Now apply the subset argument of Cai, Chen, Shu, Wang and Zou
\cite[Theorem B.1, pp.~32--33]{CaiChen2024}, who credit Kim, Matou\v{s}ek and Vu
\cite{Kim2005}. For each \(I\subseteq[n]\) choose such signings on \(I\) and its
complement. Join them, then negate the signs on \(I\) alone. Both resulting
vectors obey the displayed bounds by the triangle inequality.
Their disagreement set recovers \(I\) exactly. Thus the square of the number
of good signings is at least \(2^n\). This includes \(n=0\).
\end{proof}

\paragraph{Why this count matters.}
One small saving can defeat (I). Under (II) it takes a bound on the aggregate.
If \(2^{k/8}\) complementary pairs have \(D_S(h)\le kG/8\), then the sum
is at least one. Our two-stage argument will produce at least
\(2^{\lceil k/2\rceil/2-1}\) such pairs if the differences lie close to
a sufficiently small subspace.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=east] at (0,1.3){joined};
\node[anchor=east] at (0,.64){flipped};
\foreach \i/\a/\b in {1/+/{+},2/-/{+},3/-/{-},4/+/{-},5/+/{-},6/-/{-},7/+/{+}}{
\ifnum\i=2\fill[teal!16](\i-.4,.37) rectangle (\i+.4,1.57);\fi
\ifnum\i=4\fill[teal!16](\i-.4,.37) rectangle (\i+.4,1.57);\fi
\ifnum\i=5\fill[teal!16](\i-.4,.37) rectangle (\i+.4,1.57);\fi
\node at (\i,1.3){\(\a\)};
\node at (\i,.64){\(\b\)};}
\node[anchor=west,text width=4.8cm] at (7.85,1.01)
{The two rows determine \(I=\{2,4,5\}\) without knowing the choices used on either subset.};
\end{tikzpicture}
\end{center}

\subsection{Geometry of the two signings}
Suppose every nonzero nonloop \(a_e\) is within \(\rho>0\) of a subspace
of dimension \(d_0\). We show that on at least \(2^{\lceil k/2\rceil/2-1}\)
complementary pairs, simultaneously for all hubs,
\begin{equation}\label{eq:joint-profile}
  T-F_S(z,w)\le AB\rho+AB\sqrt{d_0+1}\,\norm{z-w}.
\end{equation}
Omit loops and zero-length edges in upper estimates, keeping all vertices and the
original charges. Their savings are nonpositive. If no edge remains neither test
can pass, and \eqref{eq:joint-profile} holds on all cuts.

\paragraph{Curvature and residuals.}
Fix an orientation \(i\to j\) and put \(x_e=a_e/\ell_e\).
Give the two incidences signs \(+1,-1\), respectively.
Let \(v_i\) sum the signed \(b_ex_e\) at \(i\), and set \(R_S=\sum_{i\in S}v_i\).
Define
\[
 t_e=\min\{1,\rho^2/\ell_e^2\},\quad q_e=b_et_e,\quad
 U=\sum_e q_e,\quad P_e=I-x_ex_e^{\mathsf T},\quad Q=\sum_e q_eP_e .
\]
Write \(Q_S\) for the crossing part of \(Q\). For \(y=z-w\), \(t=\norm y\),
\begin{equation}\label{eq:joint-spring}
 T-F_S(z,w)\le R_S\cdot y-\frac{y^\top Q_Sy}{2(\rho+t)} .
\end{equation}
Indeed, internal edges cannot save, and for crossing edges the fan costs at least
\(b_e\norm{\ell_ex-y}\), with \(x\) the direction pointing to the incidence in \(S\).
Rationalizing gives
\(\norm{\ell_ex-y}\ge\ell_e-x\cdot y+y^\top P_e y/[2(\ell_e+t)]\).
If the rationalizing denominator vanishes so does the perpendicular numerator.
Now \(1/(\ell_e+t)\ge t_e/(\rho+t)\). This is Lemma~\ref{lem:hub-spring}.

Enlarge the approximating space by a top unit eigenvector \(u\) of
\(UI-Q\). Denote the resulting projection by \(\Pi\) and its rank by \(d\le d_0+1\).
Since \(UI-Q\) is positive semidefinite of trace \(U\),
\(Q|_{u^\perp}\succeq (U/2)I\). By the approximation hypothesis
\(\norm{(I-\Pi)x_e}^2\le t_e\). Weighted Cauchy--Schwarz at each vertex gives
\[
 \sum_i\norm{(I-\Pi)v_i}^2\le B\sum_i\sum_{e\ni i} b_et_e=2BU .
\]
Add a zero-load dummy if \(k\) is odd. Pair vertices arbitrarily and assign
opposite signs \((\sigma_p,-\sigma_p)\) to each pair \(p=(i,j)\).
The positive vertices after dummy deletion form a balanced cut. Since \(\sum_i v_i=0\),
\[
 R_S=\sum_p\sigma_p c_p,\quad c_p=(v_i-v_j)/2,\quad
 \norm{\Pi c_p}\le B,\qquad \sum_p\norm{(I-\Pi)c_p}^2\le BU .
\]

\paragraph{Splitting the pairs.}
Write \(Q_{\rm in}\) for the within-pair part and \(Q_{\rm out}=Q-Q_{\rm in}\).
For different pairs \(p,j\) let \(M_{pj}\) sum \(q_eP_e\) on their joining edges,
of total \(q\)-weight \(w_{pj}\). Let \(H_{pj}\) be the same sum with factors
\(\eta_v\eta_{v'}\), where \(\eta=1,-1\) on the first and second vertex of each pair.
Both matrices can be written \(sI-N\), with \(|s|,\norm N_{\rm F}\le w_{pj}\)
because \(\norm{x_ex_e^\top}_{\rm F}=1\).

\paragraph{Controlling curvature with the second signing.}
Give the pairs independent random signs \(\tau_p\), splitting them into classes
\(L,J\). Write \(M=\sum_{p\in L,j\in J}M_{pj}\). Then
\(M-Q_{\rm out}/2=-\tfrac12\sum_{p<j}\tau_p\tau_jM_{pj}\).
Distinct unordered pairs give orthogonal sign products in mean square.
Using \(\norm{sI-N}_{\op}^2\le 2(s^2+\norm N_{\rm F}^2)\) after summing the
scalar and matrix coordinates separately gives
\[
 \E\norm{M-Q_{\rm out}/2}_{\op}^2\le\sum_{p<j} w_{pj}^2\le2BU .
\]
Each pair has load at most \(2B\). Fix a split with error at most \(2\sqrt{BU}\).

\paragraph{Two choices with a uniform count.}
Apply Lemma~\ref{lem:joint-signs} on \(L\) with vectors \(\Pi c_p,(I-\Pi)c_p\).
For each successful first signing set \(H_j=\sum_{p\in L}\sigma_pH_{pj}=s_jI-N_j\).
On \(J\) use the vectors
\[
 \Pi c_j,\qquad ((I-\Pi)c_j,s_j,N_j),
\]
with the Hilbert direct sum and Frobenius norm. The sum of squared norms of
the second vectors is at most \(BU+2\sum_{j\in J}(\sum_{p\in L}w_{pj})^2\le5BU\).
This uses \(\sum_p w_{pj}\le 2B\) and \(\sum_{p\in L,j\in J}w_{pj}\le U\).
Thus the second application works uniformly, even though its vectors depend
on the first signing. Multiplying the two counts gives at least
\(2^{\lceil k/2\rceil/2}\) full signings. The signs on the original vertices determine
them uniquely, even in the dummy pair. Passing to complementary pairs costs at most two.
For each,
\[
 \norm{\Pi R_S}\le8B\sqrt d,\quad
 \norm{(I-\Pi)R_S}\le22\sqrt{BU},\quad
 \Big\|\sum_{j\in J}\sigma_jH_j\Big\|_{\op}\le16\sqrt{BU}.
\]
Here \(4\sqrt{30}<22\) and \(2\sqrt{60}<16\). Within-pair edges always cross.
Between classes the crossing indicator is
\((1-\eta_v\eta_{v'}\sigma_p\sigma_j)/2\). Hence
\[
 0\preceq Q'=\tfrac14 Q_{\rm in}+
 \tfrac12\Big(M-\sum_{j\in J}\sigma_jH_j\Big)\preceq Q_S,\qquad
 \norm{Q'-Q/4}_{\op}\le9\sqrt{BU}.
\]
Writing \(s=\norm{y-(u\cdot y)u}\), the \(u\)-diagonal of \(Q'\) is nonnegative,
and \(Q\) has zero mixed block. Thus
\(y^\top Q_S y\ge Us^2/8-27\sqrt{BU}\,ts\).
In \eqref{eq:joint-spring} the residual part of \(R_S\) pairs only with \(u^\perp\). Consequently
\[
 T-F_S\le8B\sqrt d\,t+36\sqrt{BU}\,s-\frac{Us^2}{16(\rho+t)}
 \le8B\sqrt d\,t+5184B(\rho+t).
\]
Indeed the linear coefficient in \(s\) is at most
\((22+27/2)\sqrt{BU}\), and completing the square gives \(4\cdot36^2=5184\).
Since \(d\le d_0+1\) and \(5184+8<A\), this proves \eqref{eq:joint-profile}.

\begin{proof}[Proof of Theorem~\ref{thm:joint-directions}]
Both tests force \(h<\norm{R_S}\) for every balanced cut by \eqref{eq:joint-spring}.
For a uniform \(m=\lfloor k/2\rfloor\) subset, expansion using \(\sum_i v_i=0\)
gives \(\E\norm{R_S}^2=\frac{m(k-m)}{k(k-1)}\sum_i\norm{v_i}^2\le kB^2/2\).
If the successive selection stops at \(d_0<r\), then \(h\ge AB\sqrt{d_0+1}\).
Equation~\eqref{eq:joint-profile} gives \(D_S(h)\le AB\rho=\alpha kG\) on the stated
pairs. This contradicts (I), or (II) since \(k/4-1\ge k/8\) for \(k\ge8\).
\end{proof}

\subsection{What different charges can pay for}
Assume \(B\ge1\). Constants below may depend on \(a\) in (I) and are
absolute in (II). If \(k<8\) or \(h<2AB\), we have \(h=O(B)\), so
for the asymptotic upper bounds assume otherwise. Now
\(r\ge h^2/(2A^2B^2)\). Write \(a_j=p_j-p'_j\) for the selected differences.
Normalize their successive orthogonal residuals to get orthonormal \(f_j\)
with \(f_j\cdot a_j>\rho\).

\paragraph{Diameter.}
If \(G\ge\max_e\ell_e\), already \(\rho<G\), whence \(k=O(B)\).
Thus \(h=O(B^{3/2})\).

\paragraph{Finite images, including rare large images.}
Let \(X\) be an integrable random map of \(P\) with \(\E X(p)=p\)
and at most \(q\ge2\) image points in each sample. Put
\(D=\diam X(P)\), and let \(L_X\) be the span of the differences in the
sample, of dimension \(d_X\). If the ambient space is larger than the terminal
span we may project first, retaining upper bounds on \(D,d_X\).
Each sample satisfies
\[
 \sum_j f_j\cdot(X(p_j)-X(p'_j))
 \le D\sum_j\norm{\Pi_{L_X}f_j}
 \le D\sqrt{r\min(r,d_X)}.
\]
Indeed \(\sum_j\norm{\Pi_{L_X}f_j}^2\le\min\{r,d_X\}\) by Bessel's
inequality, and each sample difference lies in \(L_X\) and has norm at most \(D\).
Taking expectations gives the more informative necessary condition
\[
 \rho\sqrt r < \E\big[D\sqrt{\min(r,d_X)}\big].
\]
In particular, at any original charge \(G\ge\E D\), Jensen gives
\(G\ge\max_e\ell_e\), and \(d_X\le q-1\) gives
\(kh=O(B^2\sqrt{q-1})\). Since \(2h^2<kB^2\), we get
\begin{equation}\label{eq:joint-finite}
 h=O\big(\min\{B^{3/2},q^{1/6}B^{4/3}\}\big).
\end{equation}
This works for arbitrary lengths and centers. In particular
\(h\ge cB^{4/3+\epsilon}\) forces
\(q=\Omega_{a,c}(B^{6\epsilon})\), and \(\epsilon>1/6\)
is impossible for large \(B\).

\begin{proposition}[Keeping the original charge]
\label{prop:hub-relative-certificate}
In test \textup{(I)}, assume \(G\ge L\). Suppose a binary
certificate has cost \(C\le\kappa G\) for some \(\kappa>0\).
Then, uniformly in \(\kappa\),
\[
 h=O_a\bigl(\min\{B^{3/2},\kappa^{1/3}B^{4/3}\}\bigr).
\]
\end{proposition}
\begin{proof}
For \(k\ge8\) and \(h\ge2AB\), the estimate above with
\(d_X\le1\) gives \(\rho\sqrt r<C\le\kappa G\), so
\(kh=O_a(\kappa B^2)\). Multiply by \(h^2<kB^2/2\).
Also \(\rho<G\) gives \(k=O_a(B)\). In the remaining cases
\(h=O(B)\). By Jensen \(C\ge L\), whereas
\(akG<T\le kBL/2\), so
\(B>2a\) and \(\kappa B>2a\). Hence both estimates absorb
this last range as well.
\end{proof}

\paragraph{Graph certificates.}
Take an unbiased random map as above, now with no image-count constraint. In Proposition~\ref{prop:hub-graph-binary-refinement}, each sample has a finite graph carrying
its image points and auxiliary vertices. Loads \(c_e\ge0\) give every
terminal-separating cut load at least \(\eta>0\). Its cost is
\(g=\sum c_e\ell_e/\eta\) using that graph's own lengths, and \(G=\E g\).
The Steiner cut relaxation with feasible vector \(c/\eta\) gives a connecting
tree of length at most \(2g\) by Goemans--Williamson
\cite[Table 1 and Theorem 2.4]{GoemansWilliamson1995}. For real lengths pass from rational
approximations along a subsequence with the same tree. Expand each sample
difference along its tree path. Each tree displacement is paired with a
signed subset of the \(f_j\), of norm at most \(\sqrt r\). The sample sum of the \(r\) inner products is therefore at most \(2g\sqrt r\).
Taking expectations gives \(r\rho<2G\sqrt r\), hence \(h=O(B^{4/3})\) regardless of the graph size.
The binary lower example below is also graph-certified by a unit-load edge
joining the two image points and zero-length unit-load attachments to their labels.

\subsection{The Gaussian scale and a matching family}
Let \(g\) be standard Gaussian on the terminal span. Write
\[
 W(P)=\sqrt{\pi/2}\,\E\big[\max_{p\in P}g\cdot p-\min_{p\in P}g\cdot p\big].
\]
The span argument of \cite[Lemma 4]{HexagonTwoHub2026} now applies to the selected edges.
Conditional on \(g\cdot f_i\) for \(i<j\), the variable \(g\cdot a_j\) is
normal with standard deviation greater than \(\rho\). A centered interval
has greatest probability when the mean is zero, by symmetry and unimodality.
Thus for \(v>0\) and a standard normal \(Z\), successive conditioning gives
\[
 \Prob\{\max_{j\le r}|g\cdot a_j|\le\rho v\}\le\Prob\{|Z|\le v\}^r .
\]
Taking \(v=\sqrt{\ln r}\) for large \(r\), integration from \(v\) to \(v+1/v\)
gives \(\Prob(Z>v)\gtrsim 1/(v\sqrt r)\). The maximum therefore exceeds
\(\rho v\) with probability at least \(1/2\) for large \(r\). It is bounded by the
projection range. For bounded positive \(r\), use one difference.
Hence \(W(P)\gtrsim\rho\sqrt{\ln(1+r)}\).
At \(G\ge W(P)\) this gives \(k\sqrt{\ln(1+r)}=O(B)\).
For \(h>B^{5/4}\) and large \(B\), we have \(\ln(1+r)\gtrsim\ln B\).
Using \(h^2<kB^2/2\) and absorbing smaller widths yields
\[
 h=O\big(B^{3/2}/(\ln B)^{1/4}\big).
\]

\paragraph{Matching both costs on the same graph.}
Take \(G=\max\{W(P),\E\diam X(P)\}\), or just the second term.
Give each edge \(i<j\) of \(K_k\)
width \(m\) and incidences \(e_i,-e_i\), with \(e_i\) the \(i\)-th coordinate vector.
Put \(b=\lfloor q/2\rfloor\) and partition the \(k\) coordinates as evenly as
possible into \(\min\{b,k\}\) nonempty groups. With independent uniform signs
send \(\pm e_i\) to \(\pm\epsilon_i\sum_{j\text{ in its group}}\epsilon_j e_j\).
Because \(\E\epsilon_i\epsilon_j=\one_{i=j}\), this preserves means. The map has at most \(q\) images, and has diameter at most
\(2\sqrt{\lceil k/b\rceil}\). The Gaussian exponential moment bound
\(\E\max_i|g_i|\le\inf_{t>0}(\ln(2k)/t+t/2)=\sqrt{2\ln(2k)}\)
gives \(W(P)\le 2\sqrt{\pi\ln(2k)}\).
Set \(H_k=\max\{1,\sqrt{k/b},\sqrt{\ln(2k)}\}\), omitting the log term
when charging images alone. Then \(G\le4H_k\).

For every balanced \(S\), each coordinate's crossing signs agree since the smaller endpoint determines that coordinate.
Thus \(\norm{R_S}\ge m|S|(k-|S|)/\sqrt k\ge2mk^{3/2}/9\).
With \(h=mk^{3/2}/9\) take hubs \(\pm tR_S/\norm{R_S}\), positive on \(S\).
For unit \(x\), \(\norm{x-v}\le1-x\cdot v+\norm v^2/2\) by concavity of the square root.
Summing the linear terms over the two incidences of each edge cancels internal
edges and gives \(2t\norm{R_S}\) on crossing edges. Thus
\[
 D_S(h)\ge\max_{t\ge0}\{2t(\norm{R_S}-h)-m\tbinom k2 t^2\}>2mk/81 .
\]
The maximizing \(t\) is \((\norm{R_S}-h)/(m\binom k2)\), giving at least \(2mk^2/[81(k-1)]\). Take \(m=m_k=\lceil200\max\{1,a\}H_k\rceil\) (use \(a=1\) in (II)).
Since \(G\le4H_k\), this pays (I) and even \(D_S>kG\), sufficient for (II) since there are fewer than \(2^k\) pairs.

\subsection{Sharp orders and scope}
\label{sec:joint-choices}
Choose the largest \(k\ge2\) satisfying \(b_k=m_k(k-1)\le B\).
For all sufficiently large budgets this is possible uniformly in \(q\), since \(H_2\le\sqrt2\).
Since \(H_{k+1}\le\sqrt2H_k\), we have \(b_{k+1}\le4b_k\). Thus
\(h>B\sqrt k/36\). Also \(k\le B+1\) and, using \(b\ge q/3\),
\[
 B<b_{k+1}\lesssim_a
 \max\{k,k^{3/2}/\sqrt q,k\sqrt{\ln(2+B)}\}
\]
with the last term omitted for images alone. At least one term on the right
is a constant multiple of \(B\) or larger. Solving each alternative for \(k\)
and taking the smallest lower bound gives the lower estimates in
the following statement. The preceding bounds prove the converses.

\begin{theorem}[Joint charges and arbitrary lengths]\label{thm:hub-finite-seed-sharp}
For each of the charges in the table, and for either test,
the supremum of feasible bridge widths at incident budget \(B\)
has the indicated order as \(B\to\infty\), uniformly in integers
\(q\ge2\). The upper estimates allow arbitrary lengths and
centers. Equal lengths and integer widths suffice for the lower
estimates.

\begin{center}
\small\renewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}ll@{}}
\hline
Charge & Order of the supremal width\\\hline
Free \(G\ge\max_e\ell_e\) & \(B^{3/2}\)\\
Binary or graph-certified & \(B^{4/3}\)\\
At most \(q\) images & \(\min\{B^{3/2},q^{1/6}B^{4/3}\}\)\\
Gaussian mean width & \(B^{3/2}/(\ln B)^{1/4}\)\\
Larger of Gaussian and \(q\)-image charges &
\(\min\{B^{3/2}/(\ln B)^{1/4},q^{1/6}B^{4/3}\}\)\\
\hline
\end{tabular}
\end{center}
\noindent
The freely prescribed charge is realized geometrically by the identity map, with \(q\ge2k\) and \(G=2\).
For Gaussian alone take \(q\ge2k\) in the joint construction, since \(W(P)\)
dominates each distance by the absolute one-dimensional Gaussian moment.
For the binary and graph cases take \(q=2\) without the Gaussian charge.
All lower examples have integer edge widths.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\draw[->,ink](0,0)--(10,0)node[right]{\(\ln q\)};
\draw[->,ink](0,0)--(0,2.77)node[above right]{\(\ln h\) up to additive constants};
\draw[dashed,gray](5,0)--(5,1.65) (8,0)--(8,2.37);
\draw[teal,line width=1.5pt](.4,.55)--(8,2.37)--(9.7,2.37);
\draw[rust,line width=1.4pt,dashed](.4,.55)--(5,1.65)--(9.7,1.65);
\node[teal,anchor=west] at (9.74,2.37){images alone};
\node[rust,anchor=west] at (9.74,1.65){both costs};
\node[anchor=north] at (5,0){\(\ln(B/(\ln B)^{3/2})\)};
\node[anchor=north] at (8,0){\(\ln B\)};
\node[teal]at (2.5,1.58){slope \(1/6\)};
\end{tikzpicture}
\end{center}
\noindent
Thus \(q\) of order \(B/(\ln B)^{3/2}\) is necessary and sufficient to attain
the Gaussian scale even when the \emph{same} layout must pay both costs.
At that width \(r\gtrsim B/\sqrt{\ln B}\) and \(k\gtrsim B/\sqrt{\ln B}\).
The graph-certificate obstruction persists even with unboundedly many auxiliary vertices.

The tests concern a fixed graph, a fixed charge and all balanced
cuts. A random map witnessing a finite-image charge need not
supply a spectral point at that charge. In particular,
Section~\ref{sec:hub-antipodal} imposes an additional constraint
on a single price. The Gaussian order by itself is
\cite[Theorem~1]{HexagonTwoHub2026}. The successive-distance
condition is what permits one to impose both charges on a single
layout and to treat all edge lengths in both tests.

\section{Independent coordinate directions with a separate selector debit}
\label{sec:hub-orthogonal}

Giving each edge its own orthogonal direction makes the cost
of a cut depend on the number of crossing edges. Charging
separately for the independent coordinates leads to a sharp
\(5/4\) scale.

Let a graph on \(k\ge2\) vertices have \(D\ge1\) individually
labelled edges and maximum incidence degree \(\Delta\). Parallel
edges are permitted, and a loop has two incidences at its vertex.
Give every edge the same positive width \(m\). In \(\R^D\), put
its two terminals at \(+e_j,-e_j\), where \(j\) is its edge label.
Thus different edges use independent orthogonal coordinates,
including when they share graph endpoints. The target cost and
actual maximum load are
\[
 T=2Dm,\qquad B_*=m\Delta.
\]
The prescribed selector debit is
\begin{equation}\label{eq:hub-orthogonal-selector}
 2D\log_2 A,\qquad A\in\mathbb Z_{\ge1},\qquad
 \log_2 A\ge ak,
\end{equation}
where \(a>0\) is fixed. One value of \(A\) is used for the whole
instance. For every balanced cut we require hubs satisfying
\begin{equation}\label{eq:hub-orthogonal-test}
 F_S(z,w)+h\norm{z-w}+2D\log_2 A<2Dm.
\end{equation}
The original model places the hubs in the unit ball. The upper
estimates below remain valid for arbitrary hubs, and the lower
construction uses hubs in the unit ball. The upper bounds allow
positive real \(m\); the attaining constructions use integers.

\begin{lemma}[Exact orthogonal cut estimates]
\label{lem:hub-orthogonal-cut}
Let a cut have \(c\) crossing edge occurrences. If \(c=0\), its
fan saving is nonpositive. If \(c\ge1\), then for every hub pair
\[
 2Dm-F_S(z,w)
 \le 2m\bigl(c-\sqrt{c(c-1)}\bigr)\le2m.
\]
The crossing terminals on each side, considered by themselves,
have minimum sum of distances \(\sqrt{c(c-1)}\).
Moreover, if \(h\ge m\sqrt c\), then
\[
 F_S(z,w)+h\norm{z-w}\ge2Dm
 \qquad\text{for every }z,w.
\]
\end{lemma}

\paragraph{Proof outline.}
Internal edges already pay their full target length.
The crossing terminals on one side are orthogonal signed unit
vectors; averaging a proposed hub over their coordinate
permutations solves their distance-minimization problem exactly.
A supporting inequality for the norm then supplies the bridge
threshold.

\begin{proof}\label{proof:hub-orthogonal-cut}
An internal edge contributes both \(+e_j\) and \(-e_j\) to one
hub, and its two distances sum to at least \(2\).
This includes loops. If \(c=0\), summing proves the first claim.

For \(c\ge1\), apply an isometry sending the crossing terminals
on one side to \(e_1,\ldots,e_c\).
Projection of a hub onto their span cannot increase its distances
to those points. The convex objective
\(\sum_{i=1}^c\norm{e_i-z}\) is invariant under coordinate
permutations. Averaging all those permutations therefore replaces
any proposed hub by \(z=t\one\) without increasing the objective.
For that hub the objective equals
\[
 c\sqrt{1-2t+ct^2}
 =c\sqrt{c(t-1/c)^2+1-1/c}.
\]
It is minimized at \(t=1/c\), with value
\(\sqrt{c(c-1)}\). This hub has norm \(1/\sqrt c\le1\), so
the same minimum holds with the original unit-ball constraint.
The other side consists of the negatives and has the same minimum.
Adding the internal-edge lower bound gives
\[
 F_S(z,w)\ge2m(D-c)+2m\sqrt{c(c-1)}.
\]
Finally, \(c-\sqrt{c(c-1)}\le1\): for \(c\ge1\),
\(c(c-1)\ge(c-1)^2\). This proves the fan-saving estimate.
The value \(2m\) is attained by the crossing-only problem at
\(c=1\); no simultaneous minimization of unrelated internal
edge pairs is being asserted.

Let \(r_S\) be the sum of all unit incidence vectors on the first
side. Internal pairs cancel, and each crossing edge contributes
one signed coordinate vector. Hence
\[
 \norm{r_S}=\sqrt c,
\]
and the sum on the other side is \(-r_S\).
For a unit vector \(p\) and any \(x\),
\(\norm{p-x}\ge1-p\cdot x\). Sum this inequality at the two
hubs and add the bridge to obtain
\[
 \begin{split}
 F_S(z,w)+h\norm{z-w}
 &\ge2Dm-mr_S\cdot(z-w)+h\norm{z-w}\\
 &\ge2Dm+(h-m\sqrt c)\norm{z-w}.
 \end{split}
\]
This gives the bridge assertion, including \(c=0\).
\end{proof}

\begin{theorem}[Sharp scale in the orthogonal selector model]
\label{thm:hub-orthogonal-sharp}
Fix \(a>0\). Every instance satisfying
\eqref{eq:hub-orthogonal-test} on every balanced cut, with
\(B_*\le B\), obeys
\[
 B_*>2aD^2,\qquad
 h<(2a)^{-1/4}B^{5/4}.
\]
Conversely, for every sufficiently large real budget \(B\), there
is such a geometric instance with integer edge widths, load at
most \(B\), and \(h\ge c_aB^{5/4}\), for a constant \(c_a>0\).
Thus the optimal geometric bridge scale in this precise model is
\(\Theta_a(B^{5/4})\).
\end{theorem}

\paragraph{Proof outline.}
The cutwise fan saving forces the width \(m\) to pay the entire
selector debit. Combining this with the degree sum bounds the
number of independent coordinate diameters. For sharpness use
the fixed-degree graph from Chapter~I and calculate
the cost of opposite displacements on every balanced cut.

\begin{proof}\label{proof:hub-orthogonal-sharp}
The selector debit is positive. For any balanced cut, strict
improvement and Lemma~\ref{lem:hub-orthogonal-cut} require
\[
 2D\log_2 A<2m,\qquad
 m>D\log_2 A\ge aDk.
\]
The degree sum, with loops counted twice, gives \(k\Delta\ge2D\).
Therefore
\[
 B_*=m\Delta>aDk\Delta\ge2aD^2.
\]
A feasible cut has \(c>0\) and \(h<m\sqrt c\le m\sqrt D\).
Since \(D\ge1\) implies \(\Delta\ge1\),
\[
 h<m\sqrt D\le B_*\sqrt D
 <(2a)^{-1/4}B_*^{5/4}
 \le(2a)^{-1/4}B^{5/4}.
\]

For attainment we use the finite graph of Chapter~I (Lemma~\ref{lem:balanced-expander-reconstructed}).
For every sufficiently large \(k\), it supplies a labelled
multigraph of degree \(16\), with \(D=8k\), and at least
\(\gamma k\) edges across every balanced cut, where
\(\gamma=1/300\). Its eight-permutation construction is the
model of \cite[Section~7.2.1, pp.~496--497]{HLW2006Read};
the common lemma proves the stated constants by a finite union
bound. We use that proved interface, including its loop and
multiplicity conventions.

Place the two ends of each of its \(D\) labelled edges at
its own pair \(\pm e_j\), and give every edge width \(m\).
For a balanced cut, let \(u=r_S/\norm{r_S}\), so that
\(\norm{r_S}=\sqrt c\ge\sqrt{\gamma k}\).
Choose
\[
 z=tu,\quad w=-tu,\qquad
 t=\frac{\sqrt\gamma}{16\sqrt k},\qquad
 h=\frac m2\sqrt{\gamma k}.
\]
Both hubs lie in the unit ball.
For a unit terminal \(p\), concavity of the square root gives
\(\norm{p-tu}\le1-t(p\cdot u)+t^2/2\).
There are \(2D\) incidences, with total incidence vector
\(r_S\) on the first side and \(-r_S\) on the second.
Consequently
\[
 F_S(tu,-tu)+2th
 \le2Dm-2t(m\sqrt c-h)+Dm t^2.
\]
Using \(D=8k\), the saving after paying the bridge is at least
\begin{equation}\label{eq:hub-orthogonal-expander-saving}
 2t\left(m\sqrt{\gamma k}-\frac m2\sqrt{\gamma k}\right)
             -8km t^2
 =\frac{\gamma m}{32}.
\end{equation}
Every balanced cut has this same lower bound.

Set
\[
 M_a=\left\lceil\frac{1024(a+1)}{\gamma}\right\rceil,\qquad
 m=M_a k^2,\qquad A=2^{\lceil ak\rceil}.
\]
Then \(\log_2 A\ge ak\), and the selector debit satisfies
\[
 2D\log_2 A=16k\lceil ak\rceil
 \le16(a+1)k^2.
\]
By \eqref{eq:hub-orthogonal-expander-saving}, the saving after
the bridge is at least
\[
 \frac{\gamma M_a}{32}k^2
 \ge32(a+1)k^2>2D\log_2 A.
\]
This verifies the strict test for every balanced cut.
The actual load and bridge width are
\[
 B_k=16M_a k^2,\qquad
 h_k=\frac{M_a\sqrt\gamma}{2}k^{5/2}.
\]
For any sufficiently large real budget \(B\), choose
\(k=\lfloor\sqrt{B/(16M_a)}\rfloor\).
This is large enough for the common graph lemma, and
\(B_k\le B\). Since the floor is at least half its argument
once that argument is at least two, \(h_k\ge c_aB^{5/4}\).
If an integer bridge width is required, round \(h_k\) down;
the comparison only improves, and its order is unchanged.
\end{proof}

The attainment statement is geometric and unconditional once the
explicit finite graph lemma is used. Its selector debit is the
stipulated \(2D\log_2 A\), rather than a minimum over all selector
constructions. Neither the upper bound nor the example asserts an
upper bound on arithmetic circuit complexity. Applying the example
as a circuit obstruction still requires the appropriate
rank-decomposition, price-realization, and coefficient-map interfaces.
In particular, the theorem does not cover changing the target
diameters, discarding most cut layouts, using additional hubs, or
replacing the selector accounting rule.

\section{Dimension-free comparisons with several hubs}
\label{sec:hub-multihub}

A recursive partition controls the resultants at each scale of
a fixed tree. We combine interval sums on that tree with the
scalar and rank-one second-moment method of
\cite[Sections~3--4]{HexagonTwoHub2026} and
Lemma~\ref{lem:hub-pair-cut}. One joint covariance block controls
all bands, while positive incident loads control every later
halving step. The estimates are uniform in the dimension
and allow positive real widths. The signing input is
Banaszczyk's theorem in
\cite[Theorem~1.1, p.~2]{DadushGargLovettNikolov2019Read}.

Throughout this section \(a>0\), \(B>0\), \(r=2^t\mid k\),
\(t\in\mathbb Z_{\ge1}\), and \(s=k/r\).
All widths are positive real numbers. The charge and geometric data
are fixed before the equal partition is selected. In the fixed-graph
statements, the connected hub graph and its labels are fixed at that
same time. Only the adaptive statement changes that order.
Deleting loops or target edges retains the original vertices, load
bound and selector debit.

More explicitly, a labelled equal partition \((S_1,\ldots,S_r)\)
maps each vertex \(i\) to its group index \(\pi(i)\). If the
hub graph is \(G\), the hub positions are \(z_1,\ldots,z_r\),
the bridge widths are \(h_{jl}\), and the selector debit is \(D\),
strict improvement means
\[
 \sum_{(e,i)} b_e\norm{p_{ei}-z_{\pi(i)}}
  +\sum_{jl\in E(G)}h_{jl}\norm{z_j-z_l}+D<T.
\]
The bounds below concern the common lower bound \(h\) on the
bridge widths. All comparisons require strict improvement for
every labelled equal partition, with positions chosen afterwards.
\subsection{Incidence data and a simultaneous halving}

There are \(k\) circuit vertices and \(r=2^t\mid k\) labelled groups,
where \(t\ge1\). A connected hub graph and its labels are fixed
before the partition. Fix a spanning tree, its root and its depth-first
preorder. Its subtrees are intervals in this order. For hub positions
\(z=(z_1,\ldots,z_r)\), write
\(\operatorname{TV}(z)=\sum_{ij\in E(T)}\|z_i-z_j\|\)
for variation on this fixed tree.
There are \(m\ge1\) nonempty bands. For each band \(j\), the incidence
data at vertex \(a\) have the form
\begin{align*}
 d_{aj}&=\sum_{\nu\in(a,j)}b_\nu,&
 v_{aj}&=\sum_{\nu\in(a,j)}b_\nu u_\nu,\\
 N_{aj}&=\sum_{\nu\in(a,j)}b_\nu u_\nu u_\nu^{\mathsf T},&
 H_{aj}&=d_{aj}I-N_{aj},\\
 b_\nu&>0,& \|u_\nu\|&\le1 .
\end{align*}
The total incident load satisfies \(\sum_jd_{aj}\le B\).
Assume
\begin{equation}
\sum_ad_{aj}=2W_j,\qquad \sum_av_{aj}=0,\qquad
 A_j=\tfrac12\sum_aN_{aj},\qquad Q_j=W_jI-A_j .
 \label{eq:hub-multi-d1}
\end{equation}
Thus \(N_{aj}\succeq0\), \(\operatorname{tr}N_{aj}\le d_{aj}\),
\(\|v_{aj}\|\le d_{aj}\), \(H_{aj}\succeq0\), and
\(\operatorname{tr}A_j\le W_j\).
Choose a top unit eigenvector \(u_j\) of \(A_j\), and put
\begin{equation}
q_j=u_j^{\mathsf T}Q_ju_j,\quad P_j=I-u_ju_j^{\mathsf T},\quad
 c_{aj}=u_j^{\mathsf T}H_{aj}u_j,\quad
 \alpha_{aj}=u_j\cdot v_{aj}.
 \label{eq:hub-multi-d2}
\end{equation}
Then \(0\le c_{aj}\le d_{aj}\le B\), \(\sum_ac_{aj}=2q_j\),
and \(Q_j|_{u_j^\perp}\succeq W_jI/2\).
The latter follows because the second largest eigenvalue of \(A_j\)
is at most \(\operatorname{tr}A_j/2\). Zero-dimensional perpendicular
spaces are omitted.

In the binary-certificate case there are also a fixed matrix \(Q_0\),
cost \(C>0\), and band radii \(\rho_j>0\) such that
\begin{equation}
\operatorname{tr}Q_0\le C^2/4,\qquad
 \|Q_0^{-1/2}v_{aj}\|\le4d_{aj}/\rho_j .
 \label{eq:hub-multi-d3}
\end{equation}
The inverse acts on the range. For common-origin radial edges,
their endpoints are \(r_e^+x_e,-r_e^-x_e\), with
\(\rho_j/2<\max(r_e^+,r_e^-)\le\rho_j\).
Their half differences belong to the certificate ellipsoid, so
\(\|Q_0^{-1/2}x_e\|\le4/\rho_j\), proving \eqref{eq:hub-multi-d3}.
The same ellipsoid is valid for an integrable binary certificate.
It is fixed before any partition.

The graph, bands, axes, certificate and all normalized data are
therefore fixed first. At a node of the partition tree, its already
selected vertex set determines the local positive loads and the
Gaussian covariance used at that node. Only then are the pair signs
chosen. No simultaneous assertion over all hypothetical parent sets
is needed.

\begin{lemma}[Joint halving with positive loads]\label{lem:hub-joint-halving}
Let \(S\) be any even-sized parent set. Put
\(D_j(S)=\sum_{a\in S}d_{aj}\), \(C_j(S)=\sum_{a\in S}c_{aj}\),
and \(K=40\sqrt{3m}\).
There are two children of size \(|S|/2\) such that their deviations
from half the parent sums satisfy
\begin{equation}
\begin{array}{ll}
 |E_d|\le K\sqrt{BD_j(S)},&
 |E_c|\le K\sqrt{BC_j(S)},\\
 \|E_v\|\le K\sqrt{BD_j(S)},&
 \|E_H\|_{\rm op}\le2K\sqrt{BD_j(S)},\\
 |u_j\cdot E_v|\le KB/2,&
 \|E_v\|\le KBC/\rho_j\quad\hbox{if \eqref{eq:hub-multi-d3} is used}.
 \end{array}
 \label{eq:hub-multi-d7}
\end{equation}
Here \(E_d,E_c,E_v,E_H\) denote the respective child-sum deviations
for \(d,c,v,H\), and the last bound applies when \eqref{eq:hub-multi-d3} is supplied.
The inequalities hold simultaneously for every band.
\end{lemma}

\paragraph{Proof outline.}
Pair the vertices, combine all covariance data in one Hilbert block, and normalize the principal and selector stacks using the total incident budget. Elementary Gaussian second moments give one symmetric convex body of sufficiently large measure; Banaszczyk then chooses exact equal halves.

\begin{proof}\label{proof:hub-joint-halving}
Let \(S\) be an even-sized parent set. Pair its vertices arbitrarily.
For a pair \(e=(a,b)\), write
\[
 \delta_ed_j=(d_{aj}-d_{bj})/2,\quad
 \delta_ec_j=(c_{aj}-c_{bj})/2,\quad
 \delta_ev_j=(v_{aj}-v_{bj})/2,\quad
 \delta_eN_j=(N_{aj}-N_{bj})/2 .
\]
Collect all four quantities for all bands in one finite-dimensional
real Hilbert space, using the Frobenius inner product for matrices:
\[
 Y_e=(\delta_ed_j,\delta_ec_j,\delta_ev_j,\delta_eN_j)_{j=1}^m,
 \qquad {\cal V}=\sum_eY_eY_e^{\mathsf T}.
\]
On the range of \({\cal V}\),
\(\|{\cal V}^{-1/2}Y_e\|\le1\).
The image of a standard Gaussian under \({\cal V}^{1/2}\) has the
law of \(\sum_eg_eY_e\), with independent standard Gaussian \(g_e\).
This is one covariance block, not one separately normalized block
for each band.

Put \(D_j(S)=\sum_{a\in S}d_{aj}\) and
\(C_j(S)=\sum_{a\in S}c_{aj}\). Direct Hilbert-space second moments give
\begin{equation}
\begin{split}
 \mathbb E\Big|\sum_eg_e\delta_ed_j\Big|^2&\le BD_j(S)/2,\\
 \mathbb E\Big|\sum_eg_e\delta_ec_j\Big|^2&\le BC_j(S)/2,\\
 \mathbb E\Big\|\sum_eg_e\delta_ev_j\Big\|^2&\le BD_j(S)/2,\\
 \mathbb E\Big\|\sum_eg_e
       (\delta_ed_jI-\delta_eN_j)\Big\|_{\rm op}^2
       &\le2BD_j(S).
 \end{split}
 \label{eq:hub-multi-d4}
\end{equation}
For example, \(\sum_e\|\delta_eN_j\|_F^2
\le\tfrac12\sum_{a\in S}\|N_{aj}\|_F^2
\le\tfrac B2D_j(S)\). For the last line use
\(\|sI-N\|_{\rm op}^2\le2s^2+2\|N\|_F^2\).
This separates the scalar identity coefficient from the matrix;
it does not charge the Frobenius norm of a high-rank identity.

There are two further entire stacks. The principal stack has
coordinates \((\alpha_{aj}-\alpha_{bj})/(2B)\). The optional
selector stack has coordinates
\begin{equation}
\frac{\rho_j}{4B}Q_0^{-1/2}\delta_ev_j .
 \label{eq:hub-multi-d5}
\end{equation}
Each entire stack has Euclidean norm at most one. Indeed, the norm
of its \(j\)-th entry is bounded by
\((d_{aj}+d_{bj})/(2B)\), and the sum of these bounds over \(j\)
is at most one. This is where the common total incident budget,
rather than separate band budgets, is used.

The concatenation of these two stacks and the one covariance block
has norm at most \(\sqrt3\). Divide by
\(\Lambda=5\sqrt3\), omitting a selector block if none is supplied.
For each principal Gaussian coordinate impose absolute value at
most \(4\sqrt m\). For each selector Gaussian coordinate impose
\(\|Q_0^{1/2}z_j\|\le4\sqrt m(C/2)\).
The total failure probability of each kind is at most \(1/16\).
On the covariance image impose, for every band,
\begin{equation}
\begin{array}{ll}
 |\delta d_j|\le8\sqrt{mBD_j(S)},&
 |\delta c_j|\le8\sqrt{mBC_j(S)},\\
 \|\delta v_j\|\le8\sqrt{mBD_j(S)},&
 \|\delta d_jI-\delta N_j\|_{\rm op}
       \le16\sqrt{mBD_j(S)} .
 \end{array}
 \label{eq:hub-multi-d6}
\end{equation}
Each condition fails with probability at most \(1/(128m)\), by
\eqref{eq:hub-multi-d4}. Consequently this symmetric convex body has Gaussian measure
at least \(1-1/16-1/16-1/32=27/32>1/2\).
Zero-load constraints are identically zero and may be omitted.
All inverse images are taken on the indicated covariance ranges.

Banaszczyk's theorem supplies a signing of the pairs. Assign opposite
members of each pair to its two children; their cardinalities are
exactly equal, without a later count correction.

The covariance image inequalities are multiplied by \(\Lambda\).
Thus the first four errors have the asserted coefficients
\(K,K,K,2K\). The principal coordinate error is at most
\(4\Lambda\sqrt m\,B=KB/2\).
The selector image error is at most
\((4B/\rho_j)\Lambda\,4\sqrt m(C/2)=KBC/\rho_j\).
These are constraints on the same chosen signs.
\end{proof}

\subsection{Dyadic nodes and the exceptional direction}
For an equal partition \((S_i)_{i=1}^r\) and a label set \(I\), put
\(R_{I,j}=\sum_{i\in I}\sum_{a\in S_i}v_{aj}\) and
\(H_{I,j}=\sum_{i\in I}\sum_{a\in S_i}H_{aj}\). For a singleton
\(I=\{i\}\), we also write \(R_{ij},H_{ij}\).

\begin{lemma}[One partition controlling every dyadic node]\label{lem:hub-dyadic-halving}
Set \(\Theta=2^{17}m\). One labelled equal partition has,
for every dyadic interval \(I\) of final labels and \(p=|I|/r\),
\begin{equation}
\begin{split}
 \|R_{I,j}\|,\ \|H_{I,j}-2pQ_j\|_{\rm op}
       &\le4\sqrt{\Theta BW_jp}+\Theta B,\\
 |u_j^{\mathsf T}H_{I,j}u_j-2pq_j|
       &\le4\sqrt{\Theta Bq_jp}+\Theta B,\\
 |u_j\cdot R_{I,j}|&\le\Theta B,\\
 \|R_{I,j}\|&\le\Theta BC/\rho_j
                              \quad\hbox{if \eqref{eq:hub-multi-d3} is used}.
 \end{split}
 \label{eq:hub-multi-d12}
\end{equation}
The final line is present only when \eqref{eq:hub-multi-d3} is supplied. All bounds
hold in every band.
\end{lemma}

\paragraph{Proof outline.}
First control the square root of each positive parent load. Sum the signed halving errors with geometric weights, retaining their additive floor. Apply the same calculation to incident load and to the curvature in the potentially degenerate direction.

\begin{proof}\label{proof:hub-dyadic-halving}
For a nonnegative load \(D\) satisfying
\(D'\le D/2+K\sqrt{BD}\),
\begin{equation}
\sqrt{D'}\le\sqrt D/\sqrt2+K\sqrt{B/2}.
 \label{eq:hub-multi-d8}
\end{equation}
Starting from a root load \(D_0\), a node of relative size \(p=2^{-d}\)
therefore has
\begin{equation}
\sqrt{D_{\rm node}}\le\sqrt{pD_0}
                         +K\sqrt B/(\sqrt2-1).
 \label{eq:hub-multi-d9}
\end{equation}
Sum the signed error equations with their halving weights. The
two geometric sums are bounded by \(2/(\sqrt2-1)<5\), giving
\begin{equation}
|D_{\rm node}-pD_0|
       \le5K\sqrt{BpD_0}+5K^2B.
 \label{eq:hub-multi-d10}
\end{equation}
The same bound applies to a vector deviation whose local norm is
bounded by \(K\sqrt{BD_{\rm parent}}\); for the matrix deviation
in \eqref{eq:hub-multi-d7} it is multiplied by two.
Apply this separately to the incident load with root \(2W_j\)
and the positive principal curvature with root \(2q_j\).
The additive \(K^2B\) floor is retained at every depth; arbitrarily
small real widths do not justify discarding it.

Apply these recurrences at every node of the constructed partition
tree. The vector deviation uses root load \(2W_j\); the matrix
deviation has twice its error coefficient. The scalar principal
curvature uses root load \(2q_j\).
Since \(K^2=4800m\), \(\Theta=2^{17}m\) dominates all constants:
the largest square-root coefficient is \(10\sqrt2K\), at most
\(4\sqrt\Theta\), and the largest additive coefficient is
\(10K^2\), at most \(\Theta\).
The constant principal and selector errors sum geometrically from
zero root resultants to at most \(KB\) and \(2KBC/\rho_j\),
respectively, both within the displayed bounds.
No probabilistic union over all nodes is used: each finite
child construction is performed after its parent is fixed.
The leaves each have \(k/r\) vertices.
\end{proof}

\begin{lemma}[Coarse quadratic saving]\label{lem:hub-coarse-quadratic}
For the partition of Lemma~\ref{lem:hub-dyadic-halving}, suppress the
band index. Let \(L\mid r\) be dyadic, and let \(I\) run through
the consecutive blocks of \(L\) labels. Put \(p=L/r\) and
\[
 f_I=\sup_{\|z\|\le1}\{R_I\cdot z-\tfrac14z^{\mathsf T}H_Iz\}.
\]
Each block has \(f_I\le78\Theta B\). In particular we may use
the following common bound in all the applications,
\begin{equation}
\sum_I f_I\le78(r/L)\Theta B\le 2000(r/L)\Theta B.
 \label{eq:hub-multi-d13}
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
On the unit ball the component in the exceptional direction
costs at most the principal resultant. The mixed term is linear
in the perpendicular displacement, where the mean quadratic
form has curvature at least \(pW\).

\begin{proof}\label{proof:hub-coarse-quadratic}
Set \(X=\Theta B\) and \(\delta=\norm{H_I-2pQ}_{\op}\).
By \eqref{eq:hub-multi-d12} both \(\delta\) and \(\norm{R_I}\)
are at most \(4\sqrt{XpW}+X\), while \(|u\cdot R_I|\le X\).
If \(pW<X\), positivity of \(H_I\) gives \(f_I\le5X\).
Otherwise \(\delta,\norm{R_I}\le5\sqrt{XpW}\).
Write \(z=\tau u+w\) with \(w\perp u\), \(s=\norm w\), and
\(\norm z\le1\). Use \(u^{\mathsf T}H_Iu\ge0\),
\(w^{\mathsf T}Qu=0\) and \(2Q|_{u^\perp}\succeq WI\).
Then
\[
 z^{\mathsf T}H_Iz\ge pW s^2-\delta s^2-2\delta|\tau|s
                    \ge pW s^2-3\delta s .
\]
Thus
\[
 f_I\le X+\frac{(\norm{R_I}+3\delta/4)^2}{pW}
       \le\bigl(1+(35/4)^2\bigr)X<78X
\]
by maximizing the remaining linear term minus \(pW s^2/4\).
This also works in dimension one and when \(q=0\).
The \(r/L\) blocks give \eqref{eq:hub-multi-d13}.
\end{proof}

\paragraph{A relative estimate when the principal curvature is large.}
The independent scalar estimate for \(u^{\mathsf T}H_Iu\) in
\eqref{eq:hub-multi-d12} yields a second proof of the bound with
constant \(2000\). Its additional conclusion is a lower bound
for the whole quadratic form, useful even without the unit ball
constraint when \(pq\) is large.

If \(pW<256\Theta B\), positivity of \(H_I\) gives
\(\sum_If_I\le\sum_I\|R_I\|\le2W<512(r/L)\Theta B\).
Suppose \(pW\ge256\Theta B\). Then \eqref{eq:hub-multi-d12} gives
\begin{equation}
\tfrac12pWP\preceq PH_IP\preceq3pWP,\qquad
                  \|PR_I\|^2\le33\Theta BpW .
 \label{eq:hub-multi-d14}
\end{equation}

If also \(pq\ge256\Theta B\), write \(E=H_I-2pQ\).
The principal scalar estimate in \eqref{eq:hub-multi-d12} gives
\[
 |u^{\mathsf T}Eu|/q\le(65/256)p.
\]
The normalized perpendicular block is at most
\(2(65/256)p\). The normalized off-diagonal block is at most
\[
 \sqrt{\frac2{qW}}\|E\|
 \le\sqrt2\,p\left(4\sqrt{\frac{\Theta B}{pq}}
                    +\frac{\Theta B}{p\sqrt{qW}}\right)
 \le\sqrt2(65/256)p .
\]
It follows that
\begin{equation}
\|Q^{-1/2}EQ^{-1/2}\|
       \le(2+\sqrt2)(65/256)p<p,\qquad H_I\succeq pQ .
 \label{eq:hub-multi-d15}
\end{equation}
Here separate control in the \(u\)-direction is useful because
the unnormalized error bound scales with \(W\) even if \(q\)
is much smaller. By maximizing over the whole space we now get
\begin{equation}
f_I\le p^{-1}R_I^{\mathsf T}Q^{-1}R_I
 \le\frac{\Theta^2B^2}{pq}
       +\frac{2\|PR_I\|^2}{pW}<67\Theta B .
 \label{eq:hub-multi-d16}
\end{equation}

In the remaining case \(pq<256\Theta B\), put
\(a_I=u^{\mathsf T}H_Iu\). Positivity of \(H_I\) and \eqref{eq:hub-multi-d14} imply
\(\|PH_Iu\|^2\le3pWa_I\). Writing \(z=\tau u+w\), \(|\tau|\le1\),
and completing the mixed square gives
\[
 z^{\mathsf T}H_Iz\ge(pW/4)\|w\|^2-12a_I.
\]
Thus
\begin{equation}
f_I\le\Theta B+\frac4{pW}\|PR_I\|^2+3a_I
       \le133\Theta B+3a_I .
 \label{eq:hub-multi-d17}
\end{equation}
Since \(\sum_Ia_I=2q<512(r/L)\Theta B\), its sum is below
\(1669(r/L)\Theta B\).
In dimension one, \(f_I\le|u\cdot R_I|\le\Theta B\) directly.
This also covers \(q=0\) without taking its inverse.
These cases give the second inequality with constant \(2000\)
independently of the preceding unit ball estimate.

\subsection{Averaging on the fixed tree}
\begin{lemma}[Interval flows and tree averaging]\label{lem:hub-tree-averaging}
For the partition of Lemma~\ref{lem:hub-dyadic-halving},
every nonempty preorder interval satisfies
\begin{equation}
\|R_{I,j}\|,\ \|H_{I,j}-2|I|Q_j/r\|
       \le M_j(|I|),\qquad
 M_j(v)=32\sqrt{\Theta BW_jv/r}+2\Theta Bt .
 \label{eq:hub-multi-d18}
\end{equation}
After averaging the vectors and matrices on consecutive blocks
of a dyadic length \(L\mid r\), each residual tree-edge flow has
norm at most \(4M_j(L)\). For positions in the unit ball, its
linear and quadratic objective costs, with quadratic coefficient
\(1/4\), together are at most \(6M_j(L)\) times tree variation.
The remaining averaged objective, scaled by \(\rho_j\), is at
most \(2000(r/L)\Theta B\rho_j\).
When \eqref{eq:hub-multi-d3} holds, it is also at most
\((4t\Theta BC/\rho_j)\operatorname{TV}(z)\), for the physical
positions projected to the radius-\(\rho_j\) ball.
\end{lemma}

\paragraph{Proof outline.}
Decompose each preorder interval into dyadic blocks. Residuals cancel on whole averaging blocks, leaving at most two ends. Summation by parts controls their linear and matrix terms; a second use of the certificate bounds the averaged flow.

\begin{proof}\label{proof:hub-tree-averaging}
Every preorder interval of \(v\) labels decomposes into at most
two dyadic blocks per scale. The square roots of their sizes sum
to at most \(8\sqrt v\). This gives the stated interval estimate.
Average vectors and matrices on consecutive blocks of a dyadic
length \(L\). The residual on a tree-edge subtree has contributions
from at most two partial blocks. Each has vector and matrix norm
at most \(2M_j(L)\), since its uniform root terms cancel.
Thus each residual flow has norm at most \(4M_j(L)\).
On the unit ball,
\begin{equation}
\|zz^{\mathsf T}-ww^{\mathsf T}\|_*
                       \le2\|z-w\|.
 \label{eq:hub-multi-d19}
\end{equation}
Summation by parts on the fixed tree bounds the residual linear
term by \(4M_j(L)\) times total variation, and its quadratic term,
including the factor \(1/4\), by \(2M_j(L)\) times that variation.
Their sum costs at most \(6M_j(L)\).
For \(L=1\) the residual is exactly zero.

In a radial band, project each hub separately onto the ball of
radius \(\rho_j\) and then divide its position by \(\rho_j\).
This lowers every fan distance in that band. The factor \(\rho_j\)
in the band objective cancels the \(1/\rho_j\) in variation,
because projection is nonexpansive. Hence the preceding residual
cost is \(6M_j(L)\operatorname{TV}(z)\) in the original positions.
The averaged objective is at most
\begin{equation}
2000(r/L)\Theta B\rho_j .
 \label{eq:hub-multi-d20}
\end{equation}

When \eqref{eq:hub-multi-d3} is present, an interval resultant is also bounded by
\(2t\Theta BC/\rho_j\). The averaged resultant across a tree edge
has a whole-block interval and at most two fractional end blocks,
so its norm is at most \(4t\Theta BC/\rho_j\).
Discarding the nonpositive quadratic part of the averaged objective
therefore gives its second bound
\begin{equation}
(4t\Theta BC/\rho_j)\operatorname{TV}(z).
 \label{eq:hub-multi-d21}
\end{equation}
Only the fixed preorder tree is used; the statement does not
permit relabelling or choosing a new topology after the partition.
\end{proof}

\paragraph{A bound independent of depth.}
For the unweighted interval count in \eqref{eq:hub-multi-d18}
one can avoid accumulating the additive floor. With \(A=\Theta B\),
one may replace \(M_j(v)\) by
\begin{equation}\label{eq:multi-node-free}
           40\sqrt{AW_jv/r}+32A .
\end{equation}
To see this take the maximal dyadic intervals contained in the
given interval. On a node of size \(l\) with \(W_j l/r\ge A\)
absorb its floor in its square-root term. Their total is at most
\(40\sqrt{AW_jv/r}\). For smaller nodes take the largest dyadic
size \(l_0\le r\) with \(W_j l_0/r<A\), if any. For \(l_0<r\), take the
ancestor of size \(2l_0\) of each maximal node of size at most
\(l_0\). Such an ancestor meets the interval but is not contained
in it, by maximality. There are at most two of them, since they
are disjoint and each contains an end of the interval. Use the root
alone for \(l_0=r\). For any covering node of relative size \(p\),
\(2pW_j<4A\). By \eqref{eq:hub-multi-d10} its load is at most
\[
 4A+10K\sqrt{BA}+5K^2B<7A
 \qquad(K^2/\Theta=4800/2^{17}).
\]
This bounds the resultant norm and the norm of the positive
curvature matrix on any subset of the node. Subtracting the
mean costs at most another \(4A\) there. Thus the small nodes
together cost at most \(2(7+4)A<32A\).
This proves \eqref{eq:multi-node-free}, also for real loads.
It does not remove a depth factor by summing absolute values
in the separate certificate estimate \eqref{eq:hub-multi-d21}.

\paragraph{An explicit calculation for one radial band.}
Here is a numerical consequence that uses only the halving
argument. For terminals \(r_e^+x_e,-r_e^-x_e\), with nonnegative
radii at most \(R>0\), use the two opposite directions at each
edge. Projecting the hubs to the radius-\(R\) ball and dividing
by \(R\) gives the unit-ball objective with factor \(R\). Indeed
for \(0\le l\le R\) and \(\norm z\le R\),
\[
 \norm{lx-z}\ge l-x\cdot z+
     \big(\norm z^2-(x\cdot z)^2\big)/(4R)
\]
by rationalization, using the supporting inequality if the
denominator is zero. Put \(W=\sum b_e,\ \Theta=2^{17}\).
With \(h\ge 1024\Theta B\), choose the largest dyadic \(L\le r\)
not exceeding \(h^2 r/(2^{22}\Theta BW)\), or \(1\) if there is
none. Then the residual cost is at most half the bridge cost by
\eqref{eq:multi-node-free}, since \(240/2^{11}+192/1024<1/2\),
and is zero for \(L=1\). If \(L=r\) the averaged objective is
nonpositive. Otherwise \eqref{eq:hub-multi-d13} gives a free bound
\[
        A_0=2^{30}\Theta^2 B^2 W R/h^2
\]
since \(78\cdot 2^{23}<2^{30}\), including the choice \(L=1\).
If all maximum radii exceed \(R/2\) and a binary certificate
costs \(C'\), the same objective is at most \(D_0 v\), with
\(D_0=4t\Theta BC'/R\) and \(v=\operatorname{TV}(z)\) in physical
units, by \eqref{eq:hub-multi-d21}. Hence the saving is at most
\[
 \min(A_0,D_0v)-hv/2\le\sqrt{A_0D_0v}-hv/2
 \le A_0 D_0/(2h).
\]
To pay \(aktG\) strictly for every equal partition one needs
\(h^3<2^{30}\Theta^3 B^4 C'/(aG)\) in this range. This estimate
is independent of any lower bound on the angular curvature.

For comparison suppose the endpoints are \(x_e,-x_e\) with
\(\norm{x_e}=1\), and the labelled tree is a star. The leaf
certificate bound gives \(h<\Theta BC'\) by pairing each leaf
resultant with the displacement from the centre. On a second
partition minimize the sum of squared group resultants. Swapping
\(v_a,v_b\) in groups \(i,j\) gives
\[
 (R_i-R_j)\cdot(v_a-v_b)\le\norm{v_a-v_b}^2\le4B^2.
\]
Averaging over the \(s^2\) choices gives
\(\norm{R_i-R_j}\le2B\sqrt s\), thus
\(\norm{R_i}\le2B\sqrt s\) by the zero total. This forces
\(h<2B\sqrt s\) on the star. Also
\(astG<78\Theta B\) by \eqref{eq:hub-multi-d13} with \(L=1\)
on the first partition. Multiplication gives
\(h^3<312\Theta^2B^4C'/(atG)\).
The same swap calculation gives the topology-independent bound
\(h<rB\sqrt s\) by summing over the smaller shore of any bridge
cut. The next two sections determine how much of this dependence
on \(r\) is necessary.

\subsection{Prefixes and prescribed block endpoints}

For a fixed tree the charge across a bridge is controlled by a
sum on a preorder interval. Adding the certificate estimates on
dyadic nodes would cost a factor of the depth \(t\). We instead
control all the prefixes of a projection and retain the quadratic
estimate in the complementary space. Two requirements are imposed
on the \emph{same} ordering. The sums of projected vectors must
stay small over long intervals. The curvature data must be
balanced on disjoint blocks of a prescribed size. The following
signing lemma separates these two requirements.

\begin{lemma}\label{lem:hub-reset}
Let \(l_i\in\R^d\), \(\norm{l_i}\le1\), and \(|a_i|\le1\),
for \(1\le i\le n\). Partition the ordered indices into nonempty
consecutive intervals \(J\). On each \(J\) prescribe a real
matrix \(V_J\) with columns indexed by \(J\), with no restriction
on its number of rows. There is an absolute constant \(K\)
such that at least \(2^{n/2}\) sign vectors satisfy, simultaneously,
\begin{equation}\label{eq:hub-reset}
 \max_{j\le n}\Big\|\sum_{i\le j}\epsilon_i l_i\Big\|
 \le K\sqrt{d+1},\qquad
 \Big|\sum_{i\in J}\epsilon_i a_i\Big|\le K,\qquad
 \norm{V_J\epsilon_J}\le K\norm{V_J}_{\Frob}\quad(\text{all }J).
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
In the contracted walk of OpenAI
\cite[Section~2.2, pp.~6--8]{HubSteinitz} and Hollom
\cite[proof of Proposition~2.1, p.~5]{HubHollom}, add a scalar
coordinate, record it at the end of each interval and erase it
before starting the next. The energy lost at the erasures pays
for \emph{all} these scalar observations. A second energy inequality
allows simultaneous tests by a system of orthonormal rows. These
rows will be right singular vectors of the \(V_J\).

\begin{proof}
We state the precise analytic input. By Hollom
\cite[Lemmas~3.1 and 3.2, p.~4]{HubHollom}, let \(E_0=0\),
\(E_i\subseteq E_{i-1}+\R e_i\) be subspaces of \(\R^n\) and
let \(U\) have every row and column of Euclidean norm at most one.
There is an absolute \(A\ge1\) and a compact convex set \(K_0\)
on which
\[
 \norm{\Pi_{E_i}x}\le A\sqrt{\dim E_i},\qquad \norm{Ux}_\infty\le A .
\]
For every strictly lower triangular \(M\) with
\(\norm{Mx}_\infty\le1/4\) on this set, some \(x\in K_0\) has
\((I-M)x\in\{-1,1\}^n\). In fact one takes the convex hull of
the support of the even density of Lemma~3.1 and applies Lemma~3.2.
Here and below \(\Pi\) denotes orthogonal projection.

Put \(\lambda=1/(8A)\), \(b_i=\lambda(l_i,a_i)/\sqrt2\)
and \(C_i=I-b_i b_i^{\mathsf T}\).
Let \(D_i\) delete the last coordinate at the end of an interval
(by setting it to zero), and be the identity otherwise. Define
linear maps \(R_0=0\), \(R_i,\widehat R_i:\R^n\to\R^{d+1}\) and \(M\) by
\[
 \widehat R_i x=C_iR_{i-1}x+b_i x_i,\quad R_i=D_i\widehat R_i,\quad
 (Mx)_i=b_i^{\mathsf T}R_{i-1}x .
\]
Thus \(M\) is strictly lower triangular and
\[
 \widehat R_i x=R_{i-1}x+b_i[(I-M)x]_i.
\]
Use \(E_i=\operatorname{row}(\widehat R_i)\). These spaces have
the stated nesting, and \(\norm{\widehat R_i}_{\op}\le1\)
by induction, since \(R_{i-1}e_i=0\) and
\(C_i^2+b_ib_i^{\mathsf T}\preceq I\).
Let \(Z\) consist of the last rows of \(\widehat R_i\) at the ends
of the intervals. Every row of \(M/\lambda\) and of \(Z\) has
norm at most one. For each column \(j\), the state first becomes
\(b_j\) before deletion. At subsequent times \(i>j\), contraction
reduces the squared norm by
\((2-\norm{b_i}^2)|(Me_j)_i|^2\), and each deletion loses the
square of the reported coordinate. Hence
\begin{equation}\label{eq:hub-reset-energy}
       \norm{Me_j}^2+\norm{Ze_j}^2\le\lambda^2 .
\end{equation}
A different estimate controls arbitrary inputs. With \(y=(I-M)x\),
\[
 \norm{\widehat R_i x}^2-\norm{R_{i-1}x}^2
  =2x_i y_i-(2-\norm{b_i}^2)y_i^2
  \le x_i^2-(1-\lambda^2)y_i^2 .
\]
Deletions only decrease the norm. Summation gives
\(\norm{I-M}_{\op}\le(1-\lambda^2)^{-1/2}\le2\).

Stack the orthonormal right singular rows for the nonzero
singular values of all \(V_J\), extended by zero off their
respective intervals, into \(V\). They are jointly orthonormal
because the intervals are disjoint. Use
\[
       U=\tfrac12\begin{pmatrix}M/\lambda\\ Z\\ V(I-M)/2\end{pmatrix}.
\]
The row and column bounds follow from \eqref{eq:hub-reset-energy}
and the operator bound. Now \(\norm{Mx}_\infty\le2A\lambda=1/4\)
on \(K_0\). For the resulting signing \(y=(I-M)x\), the first
\(d\) entries of \(\widehat R_i x\) are
\(\lambda\sum_{j\le i}y_j l_j/\sqrt2\) and its norm is at most
\(A\sqrt{d+1}\). The entries of \(Zx\) are
\(\lambda\sum_{i\in J} y_i a_i/\sqrt2\), each bounded by \(2A\).
Finally \(\norm{Vy}_\infty\le4A\); summing the squares with the
squared singular values gives the required Frobenius estimate.

This gives one signing on any subsequence, with empty intervals
omitted and the matrices restricted to the surviving columns.
For the count use the subset argument of Kim, Matou\v{s}ek and Vu
\cite{Kim2005} in the form of Cai, Chen, Shu, Wang and Zou
\cite[Theorem~B.1, p.~32]{CaiChen2024}. For each subset concatenate
the two choices on it and its complement in the original order,
then flip just that subset. Both signings satisfy the displayed
estimates with doubled constants, since restriction cannot increase
a Frobenius norm. The pair identifies the subset. There are at least
\(2^n\) ordered pairs, proving the count after enlarging \(K\).
\end{proof}

\subsection{A partition with small prefix sums and balanced curvature}

\begin{lemma}\label{lem:hub-fold}
On \(k\) indexed objects take \(l_i\in\R^d\) with
\(\sum_i l_i=0\), \(\norm{l_i}\le B\), and take the data
\(d_i,v_i,N_i,H_i\) of one band in
\eqref{eq:hub-multi-d1}--\eqref{eq:hub-multi-d2}, with the
band index suppressed. Write \(R_J=\sum_{i\in J}v_i\),
\(H_J=\sum_{i\in J}H_i\). For \(n=2^j\mid k\), \(j\ge0\),
there are at least \(k!\,2^{-kj/4}\) orders of the objects with
the following properties on the consecutive blocks of \(m=k/n\)
objects. The sum of the \(l_i\) up to each block boundary has
norm \(O(B\sqrt{d+1})\). In every block \(J\), writing \(p=1/n\),
\begin{align}
  \norm{R_J},\ \norm{H_J-2pQ}_{\op}
    &\lesssim\sqrt{BpW}+B,\qquad |u\cdot R_J|\lesssim B ,
          \label{eq:fold-block}\\
  \sup_{\norm y\le1}
    \{R_J\cdot y-\tfrac14 y^{\mathsf T}H_Jy\}&\lesssim B .
          \label{eq:fold-gain}
\end{align}
All constants are absolute. The \(l_i\) need have no relation to
the band data. A zero band is allowed, with the scalar constraint
omitted.
\end{lemma}

\paragraph{Proof outline.}
Chobanyan's transference from signings to permutations
\cite{HubChobanyan} in the form of \cite[Theorem~2.1 and Remark~1, p.~22]{HubPositive} takes the positive subsequence
forwards and the negative subsequence backwards
\cite[Section~1.1, p.~3]{HubSteinitz}. Pair adjacent entries
so the two lengths are exact. Apply this operation to the
\emph{whole} list at every step. The new block boundaries descend
from old boundaries and the inherited prefix is divided by two.
The scalar observation in Lemma~\ref{lem:hub-reset} controls the
one direction in which the curvature may vanish.

\begin{center}
\begin{tikzpicture}[x=1.04cm,y=1cm,font=\small]
\foreach \i/\a in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8}{
  \pgfmathtruncatemacro{\hue}{\i<4?12:28}
  \fill[teal!\hue] (\i,.88) rectangle ++(.96,.5);
  \node at (\i+.48,1.13) {\(\a\)};
}
\foreach \i/\a/\b in {0/1/2,1/3/4,2/4/5,3/6/7,4/7/8,5/5/6,6/2/3,7/0/1}{
  \pgfmathtruncatemacro{\hue}{\a<4?12:28}
  \fill[teal!\hue] (\i,-.43) rectangle ++(.96,.5);
  \draw[thin,ink!75] (\a+.48,.87)--(\i+.48,.08);
  \node at (\i+.48,-.18) {\(\b\)};
}
\draw[teal,thick](4,1.42)--(4,.86);
\foreach \i in {2,4,6}{\draw[teal,thick](\i,.09)--(\i,-.48);}
\node[anchor=west,ink] at (8.3,1.13){two old blocks};
\node[anchor=west,ink] at (8.3,-.18){four new blocks};
\end{tikzpicture}
\end{center}
\noindent
Here the first choices within the four adjacent pairs are
\(2,4,5,7\). The unchosen entries return in reverse pair order.
The two children of an old block need not be adjacent.

\begin{proof}
Start with any permutation as a single block. At a refinement step
pair adjacent entries \(i,i'\) of the current list. Each current
block has even length, and its pairs form an interval in the pair
list. In Lemma~\ref{lem:hub-reset} use the columns
\[
 \frac{l_i-l_{i'}}{2B},\qquad
 \frac{u\cdot(v_i-v_{i'})}{2B},\qquad
 \frac12(d_i-d_{i'},\,v_i-v_{i'},\,N_i-N_{i'})
\]
for the prefix, scalar and matrix data, respectively. The last
matrix coordinate uses the Frobenius inner product. The sign
chooses the first or the second member of each pair. List the chosen
members in order and the others in reverse order. Thus every old
block becomes two new blocks, each half as long.

If the norm of every old boundary prefix was at most \(P\), then
the new bound is \(P/2+KB\sqrt{d+1}\). In the first half, a new prefix
is half the old prefix plus the signed sum of the half-differences.
In the second half apply this argument with opposite signs to the
unused suffix and use total sum zero. Starting at \(P=0\) thus
gives \(2KB\sqrt{d+1}\) at every stage.

The sum of squared norms of the last columns on a parent of load
\(D=\sum d_i\) is at most \(3BD/2\), since
\(\norm{v_i},\norm{N_i}_{\Frob}\le d_i\le B\).
Consequently each of the deviations of the two child sums from half
the parent sum is \(O(\sqrt{BD})\), with the same bound in operator
norm for \(H\) by separating the identity term. The scalar deviations
are \(O(B)\). The positive-load recursion
\eqref{eq:hub-multi-d8}--\eqref{eq:hub-multi-d10}, with a changed
absolute constant, gives \eqref{eq:fold-block}. To see
\eqref{eq:fold-gain} directly put \(M=pW\). For \(M\le B\) drop
the negative quadratic term. Otherwise write \(y=\tau u+w\),
\(w\perp u\). Since \(H_J\succeq0\) and \(2Q|_{u^\perp}\succeq WI\),
the objective is at most
\(O(B)+O(\sqrt{BM})\norm w-M\norm w^2/4\)
as in Lemma~\ref{lem:hub-coarse-quadratic}. Its maximum is \(O(B)\).

At each step at least \(2^{k/4}\) signings work for every input
order. Given the output and the \(k/2\) signs one can reconstruct
the input, since corresponding chosen and unchosen positions are
mirror images. Thus every output has at most \(2^{k/2}\) preimages
counting signings. Starting with \(k!\) orders proves the claim.
\end{proof}

\section{Sharp bridge widths on every fixed tree}
\label{sec:hub-multihub-specializations}

Let \(r=2^t\) with \(t\ge1\), let \(k=rs\), and use the graph
and endpoints of Section~\ref{sec:hub-models}. Put
\(\mathcal P=\{\pi:[k]\to[r]:|\pi^{-1}(j)|=s\ \text{for all }j\}\).
Fix a connected labelled graph \(H\) on the hubs. For
\(\pi\in\mathcal P\) define the saving before the selector charge by
\[
  D_{\pi,H}(h)=\sup_z
   \left\{T-\sum_{(e,i)} b_e\norm{p_{ei}-z_{\pi(i)}}
                -h\sum_{jl\in E(H)}\norm{z_j-z_l}\right\}.
\]
Taking every width equal to the allowed minimum \(h\) maximizes
this saving. We consider either of the following tests with a fixed charge \(G>0\), chosen before the partition.
\begin{equation}\label{eq:multi-tests}
 \begin{aligned}
 &D_{\pi,H}(h)>aktG\quad(\pi\in\mathcal P),\quad a>0,\\
 &\sum_{\pi\in\mathcal P}2^{-D_{\pi,H}(h)/G}<1 .
 \end{aligned}
\end{equation}
The second sum is over \emph{labelled} partitions. Its use requires
a summand for each such assignment. In particular one may not
replace a list of unlabelled partitions by this longer list in a
hypothesis about the sum. The two-hub sum over complementary pairs
was treated separately in Section~\ref{sec:hub-meanwidth}.

\begin{theorem}[Uniform scales on fixed trees]\label{thm:hub-fixed-sharp}
Set \(X=B/t\). Fix any labelled tree on \(r\) hubs. In each row
the supremum of feasible \(h\), over the group size \(s\) and
the geometric data of incident load at most \(B\), is comparable
to the displayed quantity as \(X\) tends to infinity:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Charge hypothesis & Order of the supremum\\
\midrule
\(G\ge\max_e\ell_e\) & \(B\sqrt X\)\\[2pt]
Unbiased image of size at most \(q\), \(\E\diam X_{\rm im}(P)\le G\)
 & \(B\min\{\sqrt X,q^{1/6}X^{1/3}\}\)\\[2pt]
\(G\ge W(P)\) & \(B\sqrt X/(\ln(2+X))^{1/4}\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(q\ge2\) is an integer, the random map \(X_{\rm im}\)
is integrable, and \(W(P)\) is \eqref{eq:hub-meanwidth-definition}.
For simultaneous charge hypotheses take the minimum of the
corresponding scales. Constants and the threshold are independent
of \(r,q\) and the tree. They may depend on \(a\) for the first
test and are absolute for the second. The upper bounds apply to
every fixed connected labelled graph. The matching examples use
integer widths on the target edges and a single configuration
that works for all trees on the prescribed labels.
\end{theorem}

In particular the binary bound is \(O_a(B^{4/3}t^{-1/3})\),
including unequal lengths, arbitrary segment centres and
arbitrarily small positive widths. The factor \(t^{-1/3}\)
comes from the charge for \(t\) bits per vertex. The proof does
not assume that a circuit has a decomposition on any such tree.

\paragraph{Proof outline.}
A good approximation of the edge differences by a subspace splits
the comparison into a linear term in that subspace and a second
network with short edges. Controlling the linear term needs
prefixes. For the second network we use a geometric median,
projection to a ball, and curvature on blocks. The point of
projecting the \emph{endpoints as well as the hubs} is to make the
radius depend on the residual edge lengths even when the centres
are very far apart. The ordering in Lemma~\ref{lem:hub-fold}
controls both calculations. A family of repeated complete graphs
will force half-integral discrepancies on every part of every
partition, giving all three lower bounds.

\subsection{Orthogonal projection and truncation of the endpoints}
Write \(a_e=p_{ei}-p_{ej}=\ell_e x_e\) with \(\norm{x_e}=1\)
on the positive-length nonloops. Let \(\Pi\) be projection to a
space of dimension \(d\), write \(P_0=I-\Pi\), and assume
\[
                  \max_e\norm{P_0a_e}\le\delta .
\]
Keep all vertices and the original charge. At the two incidences of
\(e\), use signs \(\sigma_{ei}=1,\ \sigma_{ej}=-1\), and set
\[
  l_i=\sum_{e\ni i} b_e\sigma_{ei}\Pi x_e,\qquad
  c_e=b_e\norm{P_0x_e},\qquad p'_{ei}=P_0p_{ei}.
\]
Thus \(\sum l_i=0,\ \norm{l_i}\le B,\ 0\le c_e\le b_e\).
By Cauchy--Schwarz,
\[
 b_e\norm{p_{ei}-z}\ge
 b_e\sigma_{ei}\ip{\Pi x_e}{p_{ei}-z}
       +c_e\norm{p'_{ei}-P_0z}.
\]
At the two endpoints together the two target terms add exactly,
since
\[
  b_e\ip{\Pi x_e}{a_e}+c_e\norm{P_0a_e}=b_e\ell_e .
\]
It follows that target minus fan cost is at most
\begin{equation}\label{eq:multi-split}
 \sum_i\ip{l_i}{z_{\pi(i)}}+
 \sum_{e=ij}c_e\big(\norm{p'_{ei}-p'_{ej}}
  -\norm{p'_{ei}-P_0z_{\pi(i)}}-\norm{p'_{ej}-P_0z_{\pi(j)}}\big).
\end{equation}
If \(\delta=0\) or all \(c_e=0\) the last sum vanishes. Otherwise
omit zero weights and take the origin in \(P_0\)'s range to be
a weighted geometric median of the projected endpoint incidences,
with weights \(c_e\). A minimum exists by coercivity. At nonzero
incidences use \(u_x=x/\norm x\). If the weighted sum of these
directions is \(g\) and the weight at the origin is \(w_0\), the
directional derivatives of the objective give \(\norm g\le w_0\).
Use \(u_x=-g/w_0\) at zero incidences if present. Then
\(\norm{u_x}\le1\) and their total weighted sum is zero.

Let \(P_\delta\) be metric projection to the ball of radius
\(\delta\) about this median. For each projected edge \(x,x'\),
\begin{equation}\label{eq:multi-cap}
 \norm{x-x'}\le\norm{P_\delta x}+\norm{P_\delta x'} .
\end{equation}
If either endpoint is outside, the right side is at least \(\delta\).
Otherwise this is the triangle inequality. Each fan distance can
only decrease when both its arguments are projected. For
\(\norm w\le\delta\) we have
\[
 \norm{P_\delta x-w}\ge \norm{P_\delta x}-u_x\cdot w+
                 \frac{\norm w^2-(u_x\cdot w)^2}{4\delta}.
\]
For \(x\ne0\) rationalize the difference of the first two
terms from the left side. The denominator is at most \(4\delta\),
and a zero denominator forces the numerator to vanish. For \(x=0\)
use \((\norm w-u_x\cdot w)(\norm w+u_x\cdot w)
\le 2\delta(\norm w+u_x\cdot w)\).

\begin{center}
\begin{tikzpicture}[x=1.36cm,y=1.36cm,>=stealth,font=\small]
\draw[teal,fill=teal!5] (0,0) circle (1);
\fill (0,0) circle (.025) node[below left]{\(0\)};
\draw[thin,ink!60] (0,0)--(2.4,.7) (0,0)--(2.4,-.3);
\draw[very thick,ink] (2.4,.7) node[right]{\(x\)}--(2.4,-.3)node[right]{\(x'\)};
\draw[teal,thick] (0,0)--(-.6,.8)node[midway,left]{\(\delta\)};
\draw[->,rust] (2.29,.668)--(.96,.28);
\draw[->,rust] (2.28,-.285)--(.992278,-.124035);
\fill[rust] (.96,.28) circle (.028) (.992278,-.124035) circle (.028);
\node[anchor=west,text width=8.1cm] at (3.15,.06) {With \(\delta=1\),
the segment from \((2.4,0.7)\) to \((2.4,-0.3)\) has length one.
Its two projected radii still pay for that length. The distance
between the projected endpoints alone would be too small.};
\end{tikzpicture}
\end{center}

Use one band with incidence weights \(c_e\) and directions \(u_x\).
It satisfies \eqref{eq:hub-multi-d1}--\eqref{eq:hub-multi-d2}.
With \(y_j=P_\delta(P_0z_j)/\delta\) in the translated coordinates,
the last sum of \eqref{eq:multi-split} is at most
\begin{equation}\label{eq:multi-quadratic}
   \delta\sum_i
     \left(v_i\cdot y_{\pi(i)}
     -\tfrac14 y_{\pi(i)}^{\mathsf T}H_i y_{\pi(i)}\right),
 \quad \norm{y_j}\le1,\qquad
 \delta\norm{y_j-y_l}\le\norm{z_j-z_l}.
\end{equation}
This retains the actual target on the left. In particular, replacing
the ambient diameter by the maximum edge length does not require
the endpoints to have a common centre.

\subsection{Many partitions on one fixed tree}
\begin{proposition}\label{prop:multi-profile}
There is an absolute constant \(C\ge1\) with the following
property. Let \(0\le d<k\) and take a projection and a residual
radius \(\delta\) as above. For any fixed labelled tree there
are at least \(2^{kt/5}\) distinct \(\pi\in\mathcal P\) such that,
for all positions,
\begin{equation}\label{eq:multi-profile}
 T-\text{\rm fan cost}\le
 C B\sqrt{d+1}\operatorname{TV}(z)+
 C B\delta\,\frac{k}{\max(s,d+1)} .
\end{equation}
Independently, if either test holds then \(h\lesssim B\sqrt k\).
\end{proposition}

\begin{proof}
Use a preorder of a rooted tree, so subtrees are intervals. Take
\(m=s2^u\) with \(0\le u\le t\), choosing \(m=s\) if \(s\ge d+1\)
and otherwise the smallest such \(m\ge d+1\). In the latter case
\(m<2(d+1)\). Apply Lemma~\ref{lem:hub-fold} with \(j=t-u\).
In the resulting order, each block of \(m\) vertices supplies \(m/s\)
successive labels. Replace the \(v_i,H_i\) inside a block by their
block means. Summed over the block, the resulting objective in
\eqref{eq:multi-quadratic} is at most \(O(B\delta)\) by
\eqref{eq:fold-gain}, applied to each \(y\) and averaged. It
remains to pay for the deviations and the linear term.

If \(m=s\), whole blocks have no deviation and each tree flow of the
\(l_i\) is the difference of two controlled boundary prefixes.
Suppose \(m>s\). Within each block permute the vertices so that
every prefix of the centred data
\[
  (l_i,v_i,d_i,N_i)-\operatorname{mean}_{\rm block}(l,v,d,N)
\]
has norm \(O(B\sqrt m)\) in the Hilbert direct sum. At least
\(15/16\) of all internal orders have this property. Indeed the
centred summands have norm at most \(4B\) and sum zero. Under
sampling without replacement the next summand has conditional
mean equal to minus the current sum divided by the remaining
count. Thus the conditional increase in the squared norm is at
most \(16B^2\). Stop on first attaining \(16B\sqrt m\) or at the
end of the block. The expected stopped square is at most
\(16B^2m\), giving the stated probability bound.

An uncentred \(l\)-prefix is now the linear interpolation of
the two boundary prefixes plus that centred error. Each tree
flow of \(l\) is therefore \(O(B\sqrt{d+1})\). The centred
\(v,H\) flows have this bound as well, since whole blocks cancel
and \(\norm{aI-N}_{\op}\le |a|+\norm N_{\Frob}\).
Summation by parts on the tree, using \eqref{eq:hub-multi-d19}
for the quadratic term and nonexpansion in \eqref{eq:multi-quadratic},
gives the first term of \eqref{eq:multi-profile}.
All estimates hold before the positions are chosen.

The boundary and block conditions are invariant under permutations
within the final blocks. Hence the number of good full orders
is at least
\[
              k!\,2^{-kj/4}(15/16)^{k/m}.
\]
At most \((s!)^r\) orders give a particular labelled partition.
Moreover \(k!/(s!)^r\ge 2^{kt/2}\): split into exact halves \(t\)
times and use \(\binom{2b}{b}\ge2^b\) at each node. For \(m=s\)
there is no loss from internal permutations. For \(m>s\) use
\((15/16)^{k/m}\ge 2^{-k/8}\) and \(j\le t-1\).
Both counts exceed \(2^{kt/5}\).

Finally, take the total unit-direction resultants of
\eqref{eq:hub-vertex-sums}. The same stopped-square argument
on all \(k\) vertices gives one order with every prefix
\(O(B\sqrt k)\). For its partition the supporting inequality
\eqref{eq:multi-split} with \(\Pi=I\) bounds the saving before
bridges by \(O(B\sqrt k)\operatorname{TV}(z)\).
Both tests require strict positivity after bridges on every
partition, proving the last assertion.
\end{proof}

\subsection{Successive directions and the three upper bounds}
\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:hub-fixed-sharp}]
Fix a spanning tree and ignore all other bridges. Write
\(\alpha=a\) for the first test and \(\alpha=1/5\) for the second.
If \(\max_e\ell_e\le G\), feasibility gives \(B>2\alpha t\)
from \(T\le kBG/2\) and \(|\mathcal P|\ge2^{kt/2}\). Thus the
range \(h=O(B)\) is harmless. Choose an absolute \(C_1\ge C\)
large enough that \(h\le C_1 B\sqrt k\) by
Proposition~\ref{prop:multi-profile}, and set
\[
  D=\left\lfloor \frac{h^2}{C_1^2B^2}\right\rfloor,\qquad
  \delta_*=\frac{\alpha tG\max(s,D)}{CB}.
\]
For \(D\ge1\), any space of dimension \(D-1\) misses at least
one difference by more than \(\delta_*\). Otherwise
\eqref{eq:multi-profile} gives \(D_{\pi,H}(h)\le\alpha ktG\)
on at least \(2^{kt/5}\) labelled partitions, contradicting
the respective test. If the ambient dimension is smaller one can
enlarge it isometrically by zero coordinates. Greedy choice now
gives \(D\) differences \(a_1,\ldots,a_D\) with
\[
 \dist(a_i,\operatorname{span}(a_1,\ldots,a_{i-1}))>\delta_* .
\]
Indeed a shorter span may be padded to dimension \(D-1\).
These conclusions for \(D\ge1\) did not require a diameter
hypothesis on \(G\).

The length hypothesis implies \(\delta_*<G\), so
\(\max(s,D)\lesssim_a X\). Under a finite-image hypothesis
let \(f_i\) be the successive normalized orthogonal residuals,
and let \(D_0\) and \(d_0\) be the diameter and affine dimension
of one sample. Since the \(f_i\) are orthonormal, projection to
the linear span of sample differences and Cauchy--Schwarz give
\begin{equation}\label{eq:multi-rare}
 D\delta_*<\sum_i\ip{f_i}{a_i}\le
     \E[D_0\sqrt{D\min(D,d_0)}].
\end{equation}
In particular \(\max(s,D)\sqrt D\lesssim_a X\sqrt{q-1}\).
More generally, if there is only an integrable binary refinement
of cost \(C'\le\rho G\), this gives
\[
             h=O_a(\rho^{1/3}B^{4/3}t^{-1/3})
\]
without assuming \(G\ge\max_e\ell_e\): the bounded-width branch
uses \(\rho B>2\alpha t\), by feasibility and \(\ell_e\le C'\).
The graph refinement in Proposition~\ref{prop:hub-graph-binary-refinement}
therefore also gives the binary order up to an absolute factor.

For the Gaussian hypothesis, \(g\cdot a_i\), conditional on the
first \(i-1\) coordinates \(g\cdot f_j\), has standard deviation
greater than \(\delta_*\). A centred interval has greatest Gaussian
mass at mean zero. Hence for \(v>0\), with \(Z\) standard normal,
\[
 \Prob\{\max_i|g\cdot a_i|\le\delta_* v\}\le\Prob\{|Z|\le v\}^D .
\]
Taking \(v=\sqrt{\ln D}\) for large \(D\) and integrating the
density from \(v\) to \(v+1/v\) gives
\(\Prob\{Z>v\}\gtrsim 1/(v\sqrt D)\). The maximum is bounded by the
projection range of the terminals. Together with one difference
for bounded \(D\), this gives
\(G\ge W(P)\gtrsim\delta_*\sqrt{\ln(2+D)}\), as in
\cite[Lemma~4]{HexagonTwoHub2026}.
Thus \(\max(s,D)\sqrt{\ln(2+D)}\lesssim_a X\).
For \(D\ge\sqrt X\) one may replace the logarithm by
\(\ln(2+X)\) up to constants; for smaller \(D\) the desired upper
bound already holds. Substituting \(D\asymp h^2/B^2\) when
\(h\ge C_1B\) proves all the upper bounds.
\end{proof}

\subsection{Integer widths and a half-integral discrepancy in every group}
\begin{proof}[Proof of the matching bounds in Theorem~\ref{thm:hub-fixed-sharp}]
We give the construction also for later use when the tree may adapt.
Take \(r/2\) disjoint copies of a complete graph on \(2s\)
colours, one vertex of each colour per copy. Between distinct
colours \(i,j\) within each copy take one edge in each direction
of integer width \(b\). The edge \(i\to j\) has terminals
\(e_i\) at its tail and \(-e_i\) at its head. All copies use the
\emph{same} coordinate directions. With
\(b=\lfloor B/[2(2s-1)]\rfloor\) and \(4s\le B\), the actual load
is \(B_0=2b(2s-1)>B/2\). The resultant at a vertex of colour
\(i\) is \(b(2s e_i-\mathbf1)\).

In any group \(j\) of \(s\) vertices let \(n_{ij}\) count colour
\(i\). Thus the group resultant \(R_j\) satisfies
\[
 R_j=2bs\sum_{i=1}^{2s}(n_{ij}-1/2)e_i,\qquad
 \norm{R_j}\ge bs\sqrt{2s}\ge B_0\sqrt{2s}/4 .
\]
This is the reason for using \(2s\) colours. An equal partition
would need half of a vertex of each colour to cancel the group.
For a unit terminal \(p\),
\(\norm{p-z}\le1-p\cdot z+\norm z^2/2\).
Consequently the saving before bridges is at least
\begin{equation}\label{eq:repeat-saving}
   \sum_{j=1}^r R_j\cdot z_j-\frac{sB_0}2\sum_{j=1}^r\norm{z_j}^2 .
\end{equation}
Choose \(z_j\) in the direction of \(R_j\) with length \(1/(8\sqrt s)\).
Every tree has variation at most \(r/(4\sqrt s)\). For
\(h=B_0\sqrt s/16\) the saving after bridges is at least
\[
  rB_0(\sqrt2/32-1/128-1/64)>rB_0/50 .
\]
The following diagram shows the case \(r=4,s=2\). Each row is
one group, and the two copies are distinguished by their shades.
\begin{center}
\begin{tikzpicture}[x=1.07cm,y=.61cm,font=\small]
\foreach \x in {1,2,3,4}{
  \node at (\x,0){\(e_{\x}\)};
  \node[anchor=east] at (.36,-\x){\(\x\)};
}
\foreach \i/\j in {1/1,1/2,2/3,2/4}{
 \fill[teal] (\j-.13,-\i) circle[x radius=.11,y radius=.19];}
\foreach \i/\j in {3/1,3/3,4/2,4/4}{
 \fill[rust!80] (\j+.13,-\i) circle[x radius=.11,y radius=.19];}
\foreach \i in {1,...,4}{\foreach \j in {1,...,4}{
 \draw[ink!20] (\j-.48,-\i-.45) rectangle ++(.96,.9);}}
\node[anchor=west,text width=6.9cm] at (5,-2.35)
{Here \(R_1/(4b)=(1,1,-1,-1)/2\).
The estimate also holds if a group takes both copies
of a colour, when a coordinate has magnitude \(3/2\).};
\end{tikzpicture}
\end{center}

Take the largest of the applicable charges. The diameter is two.
The grouped sign construction of
Theorem~\ref{thm:hub-finite-seed-sharp} on \(2s\) coordinates
costs at most \(2\sqrt{1+6s/q}\), since \(\lfloor q/2\rfloor\ge q/3\).
For a standard Gaussian vector \(g\) in these coordinates,
\(W(P)=\sqrt{2\pi}\,\E\max_i|g_i|\le2\sqrt{\pi\ln(4s)}\)
by the exponential moment bound. Thus both tests hold as soon as
\(stG\max(1,a)<B/100\), since \(|\mathcal P|\le2^{kt}\).
For the sum test alone take \(a=1\).

In detail, let \(U\) be the minimum of \(X\) and whichever of
\((X\sqrt q)^{2/3}\) and \(X/\sqrt{\ln(2+X)}\) correspond to the
chosen additional hypotheses. Set \(s=\lfloor c U\rfloor\).
For \(c\le1/4\) this ensures \(4s\le B\). The three quantities
\(s,\ s^{3/2}/\sqrt q,\ s\sqrt{\ln(4s)}\), where applicable,
are bounded respectively by \(cX,c^{3/2}X,2cX\).
Choosing \(c>0\) sufficiently small in terms of \(a\) therefore
pays the charge strictly. Uniformly in \(q\ge2\), \(U\to\infty\)
as \(X\to\infty\), so \(s\asymp_a U\). This gives \(h\gtrsim_a B\sqrt U\).
\end{proof}

\section{Sharp bridge widths when the hub tree may depend on the partition}
\label{sec:hub-adaptive-radial}

Keep \(k=rs\), \(r=2^t\) and \(X=B/t\).
Replace \(D_{\pi,H}\) in \eqref{eq:multi-tests} by
\(D_\pi^*=\max_H D_{\pi,H}\) where the maximum is over all
labelled trees. Every connected graph contains a spanning tree,
so allowing more connected graphs does not increase this maximum.
In particular the labels too may be chosen after the partition.
The charge, target and incident budget are still fixed first.

\begin{theorem}\label{thm:hub-adaptive-sharp}
In the notation of Theorem~\ref{thm:hub-fixed-sharp}, define
\[
 U_*=\min\left\{X,\
       (X\sqrt{qr})^{2/3},\
       \frac{X}{\sqrt{\ln(2+X/r)}}\right\},
\]
omitting the second entry in the absence of the finite-image
hypothesis and the third in the absence of the Gaussian hypothesis.
With \(G\ge\max_e\ell_e\), the supremum of feasible widths for
either adaptive test is comparable to
\[
                 B\max\{r,\sqrt{U_*}\}
\]
as \(X\to\infty\), uniformly in \(r\) and \(q\). Constants have
the same scope as in Theorem~\ref{thm:hub-fixed-sharp}.
In particular the binary order is
\(B\max\{r,r^{1/6}X^{1/3}\}\).
\end{theorem}

\paragraph{Proof outline.}
A subtree may now be any subset of the labels. To control all
these subsets we use a subgaussian signing at each halving. We
bound the norm of the error at the halving and its moment
generating function in each direction. The squared norm of a
running sum then costs the sum of the squared error bounds plus
a scalar fluctuation. This distinction keeps the variance term
proportional to the total load. Only the fluctuation pays for
the \(2^r\) subsets. We also retain enough entropy for the test
that sums over labelled partitions.

\subsection{One partition estimate for every subset}

\begin{lemma}\label{lem:all-subsets}
Use the data of Lemma~\ref{lem:hub-fold} and put \(\nu=W/(rB)\).
There are at least \(2^{kt/5}\) labelled equal partitions for
which every \(I\subseteq[r]\), \(m=|I|\), satisfies
\begin{align}
  \Big\|\sum_{\pi(i)\in I}l_i\Big\|
      &\lesssim B\sqrt{m(d+r)},\label{eq:subset-low}\\
  \norm{R_I},\quad\norm{H_I-2mQ/r}_{\op}
      &\lesssim B\sqrt{m(\nu+r)},\label{eq:subset-high}\\
  |u\cdot R_I| &\lesssim B\sqrt{mr} .\label{eq:subset-axis}
\end{align}
Here the subscript \(I\) means sum over all vertices in the
indicated groups. The constants are absolute.
\end{lemma}

\begin{proof}
Divide all data by \(B\) for the proof. Thus the incident bound
is one and \(W/r=\nu\). At each internal node of the complete
binary partition tree pair its vertices in a fixed order, and
allocate one member of each pair to the left child and the other
to the right. Let \(D\) be the actual incident load at this node.
Write the three data as
\[
             l_i,\qquad Y_i=(d_i,v_i,N_i),\qquad u\cdot v_i .
\]
Use the Frobenius inner product in the last component of \(Y_i\).
The three deviations \(E_l,E_Y,E_u\) of the left child from half
the parent are signed sums of the corresponding half-differences.
The right child has their negatives.

\paragraph{A law for one halving.}
Conditionally on the parent we claim a law with
\begin{equation}\label{eq:subset-node}
 \norm{E_l}\le C\sqrt d,\quad \norm{E_Y}\le C\sqrt D,\quad
 |E_u|\le C,\qquad
 \E\exp\ip{w}{E}\le 4\exp(C\norm w^2)
\end{equation}
for each of the three errors \(E\) and every fixed test vector \(w\).
Here and below \(C\) may increase by absolute factors. The sign
vector on \(p\) pairs will have Shannon entropy at least \(p/2\)
bits. Zero coordinates or a zero band can simply be omitted.

First work on any prescribed subset of the pairs. At each pair
stack the half-differences of the three data with a separate
unit coordinate vector indexing that pair. Each stacked column
has norm at most \(\sqrt6\). Use the Gram--Schmidt walk of
Bansal, Dadush, Garg and Lovett
\cite[Theorem~1.4, p.~5]{HubGSW} from zero, after division by
\(\sqrt6\). Their theorem gives a signing whose random signed
sum \(Z\), in the original scale, satisfies
\(\E\exp\ip{w}{Z}\le\exp(C\norm w^2)\).
In particular its covariance is bounded by an absolute multiple
of the identity. Thus the expected squares for the first and last
data are \(O(d)\) and \(O(1)\). The added unit coordinates give
the same covariance bound for the signs themselves. If \(V\)
has columns the half-differences of the \(Y_i\), this bounds
the expected squared norm of \(V\epsilon\) by
\(O(\norm V_{\Frob}^2)=O(D)\), since \(\norm{Y_i}^2\le3d_i^2\le3d_i\).
Condition on all three norm bounds, choosing their constants so
the event has probability at least \(1/2\). The exponential
estimate acquires a factor at most two.

Now choose a uniform subset of the \(p\) pairs, and take independent
conditioned signings on that subset and its complement. Form two
full signings by joining the signs and by negating the subset.
Each one satisfies the norm bounds with twice the constants, and
the two conditional exponential estimates multiply. Return a
uniform one of the two signings. The tuple of both signings
determines the uniform subset, so its entropy is at least \(p\).
Subadditivity and concavity of entropy give at least \(p/2\)
bits for the returned signing. This is the entropy argument
of \cite[Theorem~B.1 and Remark~B.2, p.~32]{CaiChen2024}.
It proves \eqref{eq:subset-node}, also for every previously
revealed history. We use no independence between different
levels.

\paragraph{Coefficients of a subset sum.}
For a node \(v\) with \(n_v\) descendant leaves, let \(c_v\)
be the fraction of the left child's leaves in \(I\) minus the
corresponding fraction for the right child. In each of the three
spaces the deviation of the sum on \(I\) from \(m/r\) times the
root sum is
\[
                \sum_{v\ {\rm internal}}c_v E_v,\qquad
 \sum_v n_v c_v^2=4(m-m^2/r)\le4m,\qquad
 \sum_v c_v^2\le2m .
\]
The expansion follows by substitution. For the identity, the
normalized differences of the two child indicators, divided by
\(\sqrt{n_v}\), form an orthonormal basis perpendicular to the
constant vector on the leaves. Their scalar products with
\(\one_I\) are \(c_v\sqrt{n_v}/2\). Also
\(D_v\lesssim n_v\nu+1\) by \eqref{eq:hub-multi-d9}, since the
first component of \(E_Y\) controls the positive load.
For the three spaces, respectively, the deterministic bounds on
the sums \(\sum_v\norm{c_v E_v}^2\) are therefore
\[
           C m d,\qquad C m(\nu+1),\qquad C m.
\]

\paragraph{Concentration for the norm.}
Fix nonempty \(I\), reveal nodes in parent-first order and let
\(S\) denote the running sum in one of the spaces. Stop adding
terms after first reaching norm \(L>0\). Before a step the value
of \(S\) is known, and if active its norm is less than \(L\).
The cross term in the increment of \(\norm S^2\) is
\(\xi_v=2c_v\ip{S}{E_v}\) on an active step and zero otherwise.
By \eqref{eq:subset-node}, iterating conditional expectations gives
\[
       \E\exp\left(\theta\sum_v\xi_v\right)
          \le4^r\exp(C\theta^2m L^2).
\]
Choose \(L^2=K m(b+r)\) with \(b=d,\nu+1,1\), respectively.
For large absolute \(K\) the deterministic sum of squares is at
most \(L^2/2\). Reaching the threshold then implies
\(\sum_v\xi_v\ge L^2/2\). With \(\theta=1/(4Cm)\) its probability
is at most \(4^r\exp(-L^2/(16Cm))\).
Increase \(K\) so the sum over three spaces and \(2^r\) subsets
is at most \(2^{-10}\). This proves the claimed simultaneous
bounds on an event of that probability of failure. For \(H\) use
the scalar and matrix parts of \(Y\) separately.

The entropy of the partition is at least \(kt/4\) bits by the
chain rule, since each level has \(k/2\) pairs and the final
labelled partition recovers every split in the prescribed pairing
order. If \(N\) partitions satisfy the bounds and the failure
probability is \(\epsilon\le2^{-10}\), the same entropy is at most
\[
       H_2(\epsilon)+\epsilon kt+(1-\epsilon)\log_2 N ,
\]
where \(H_2\) is binary entropy, since there are at most \(2^{kt}\)
labelled assignments. Using \(H_2(2^{-10})<1/64\) and \(kt\ge2\)
gives \(N\ge2^{kt/5}\). Restoring \(B\) proves the lemma.
\end{proof}

\subsection{A comparison uniform over the chosen topology}
\begin{proposition}\label{prop:multi-adaptive-profile}
Suppose every difference is within \(\delta\) of a fixed
\(d\)-dimensional subspace. For an absolute \(C_2\ge1\) and
\[
                  h\ge C_2 B\sqrt{r(d+r)}
\]
there are at least \(2^{kt/5}\) partitions on which
\begin{equation}\label{eq:adaptive-profile}
             D_\pi^*(h)
       \le C_2 B\delta\,\frac{k}{\max(s,h^2/B^2)} .
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:all-subsets} to the two terms in
\eqref{eq:multi-split}--\eqref{eq:multi-quadratic}. Now fix
\emph{any} tree and order its vertices in preorder. Every edge
carries the sum over a subset. Since \(\sum l_i=\sum v_i=0\),
the entire linear term in the projected space and the linear
term along \(u\) in the residual space cost at most
\[
          O(B\sqrt{r(d+r)}+Br)\operatorname{TV}(z)
\]
by \eqref{eq:subset-low} and \eqref{eq:subset-axis}. Pay for
these with a quarter of the bridge cost. We keep the entire
negative quadratic term. Write \(\tau=h/B\). If \(\nu\le r\),
\eqref{eq:subset-high} pays for the remaining linear term with
another \(O(Br)\operatorname{TV}(z)\), so no positive saving is
possible for sufficiently large \(C_2\).

Let \(\nu>r\). For any subset of \(m\) labels the perpendicular
resultant and the deviation of its curvature from \(2mQ/r\)
are \(O(B\sqrt{m\nu})\). Average both data on successive blocks
of \(L\) labels where \(L\) is a power of two dividing \(r\).
Every subtree has at most two incomplete end blocks, so as in
Lemma~\ref{lem:hub-tree-averaging} the deviations from these averages
cost at most \(C_3 B\sqrt{L\nu}\operatorname{TV}(z)\) for an
absolute \(C_3\ge1\). This cost is zero for \(L=1\).
The free objective on one averaged block is \(O(B\delta)\).
Indeed its sum of curvature matrices is positive semidefinite,
its perpendicular mean term \(2LQ/r\) has perpendicular eigenvalues
at least \(LB\nu\), and the linear term along \(u\) has already
been paid. For any unit-ball argument with perpendicular coordinate
\(w\) the block objective divided by \(\delta\) is at most
\[
      O(B\sqrt{L\nu})\norm w-\tfrac14 LB\nu\norm w^2=O(B)
      \quad\text{as an upper bound}.
\]
This follows by bounding the mixed and perpendicular error terms
as in \eqref{eq:fold-gain}. For \(\delta=0\) the entire residual
term is absent.

Set \(x=\tau^2/(16C_3^2\nu)\). Use \(L=1\) for \(x<1\), the
largest dyadic \(L\le x\) for \(1\le x<r\), and \(L=r\) otherwise.
The residual cost fits within a further quarter of the bridges.
In the last case the averaged resultant is zero and there is no
positive saving. Otherwise \(r/L\lesssim r\min(1,\nu/\tau^2)\),
with an absolute constant also when \(x<1\). Since
\(2W\le kB\), we have \(r\nu\le k/2\). This proves
\eqref{eq:adaptive-profile}, with \(C_2\) increased as necessary.
All subset estimates held before the tree was selected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hub-adaptive-sharp}]
First suppose \(\tau=h/B\ge 2C_2r\). Take
\(D=\lfloor\tau^2/(2C_2^2r)\rfloor\) and
\(\alpha=a\) or \(1/5\) as in the fixed-tree proof.
Proposition~\ref{prop:multi-adaptive-profile} with \(d=D-1\)
forces \(D\) successive orthogonal residuals larger than
\[
              \delta_*=\frac{\alpha tG\max(s,\tau^2)}{C_2B}.
\]
Indeed \(C_2^2r(D-1+r)\le\tau^2\), and if necessary one
pads the span with zero coordinates. If \(D\) exceeds the number
of available directions the hypothesis is already impossible.
As before, the length, finite-image and Gaussian tests give,
respectively,
\[
 \tau^2\lesssim_a X,\quad
 \tau^2\sqrt D\lesssim_a X\sqrt q,\quad
 \tau^2\sqrt{\ln(2+D)}\lesssim_a X .
\]
Since \(D\asymp\tau^2/r\), these are the required upper bounds.
For the last one, if \(\tau^2/r\ge\sqrt{X/r}\), the logarithm is
at least a constant times \(\ln(2+X/r)\). Otherwise use
\(\tau^2<\sqrt{Xr}\) together with \(X/r\gtrsim_a1\), which
follows from \(\tau\ge2C_2r\) and \(\tau^2\lesssim_a X\).
For a binary refinement costing at most \(\rho G\) one gets
\(h=O_a(B\max\{r,(\rho X\sqrt r)^{1/3}\})\)
by \eqref{eq:multi-rare} with the new residual radius. This last
claim does not need \(G\ge\max_e\ell_e\). The branch
\(\tau<2C_2r\) is covered by the first entry of the maximum.

For the lower bound \(h\gtrsim Br\), take \(r\) singleton
groups, pair the vertices, and give every pair endpoints \(1,-1\)
and width \(b=\lfloor B\rfloor\). For every labelling put hubs
at their endpoints. Connect like signs first and join the two
trees by one bridge. The target is \(rb\), fans vanish,
and the bridge cost for \(h=rb/4\) is \(rb/2\).
Every charge in the theorem can be taken equal to two, including
the Gaussian charge. Thus the remaining saving pays either test
for sufficiently large \(X\).

For the other term suppose \(U_*>r^2\). Use the repeated complete
graphs of \eqref{eq:repeat-saving}, with
\(s=\lfloor c U_*/r\rfloor\) and \(c>0\) sufficiently small.
If \(cU_*/r<2\), the singleton family already gives the desired
order up to a constant depending on \(c\). Otherwise
\(s\asymp_c U_*/r\) and \(4s\le B\).
By averaging over independent signs there are signs with
\[
       \Big\|\sum_j\epsilon_jR_j\Big\|^2
             \ge\sum_j\norm{R_j}^2\ge rB_0^2s/8 .
\]
Both signs occur because \(\sum_j R_j=0\).
Let \(v\) be the direction of the signed sum, put
\(z_j=\epsilon_j v/(8\sqrt{rs})\), and join equal signs first.
Taking \(h=B_0\sqrt{rs}/16\) in \eqref{eq:repeat-saving} gives
a saving after bridges of at least
\[
        B_0(1/(8\sqrt8)-1/128-1/64)>B_0/50 .
\]
Now \(rs\le cX\), and when applicable
\(rs^{3/2}/\sqrt q\le c^{3/2}X\) and
\(rs\sqrt{\ln(4s)}\le2cX\). These inequalities follow by
substitution in \(U_*\). With the same charges as in the
fixed-tree construction and \(c\) small enough, the saving
exceeds \(\max(1,a)rstG\), proving both lower bounds.
\end{proof}

The difference between the two tree theorems concerns the order
of the geometric choices. In particular the singleton construction
does not authorize omitting the cost of a tensor cover.
Proposition~\ref{prop:hub-adaptive-singleton-countermodel} gives
a flattening obstruction to that interpretation.

\section{Certificate costs, conditional transfers, and limits of the comparisons}
\label{sec:hub-comparison-limits}

On \(d\) orthogonal antipodal pairs the least binary averaging
cost is \(\sqrt d\). Cut mixtures give the same distances at
bounded cost. What can one spectral point do? We shall see that
its diagonal charge is forced and has order \(\sqrt{\ln d}\).
We first identify where that charge enters a circuit estimate.
The distinction between the three costs will then give a
quantitative separation of spectral wire profiles from their
convex hull.

\subsection{The exact binary cost of the orthogonal endpoint set}

\begin{lemma}[Exact binary certificate minimum]
\label{lem:hub-exact-binary-cost}
For an integer \(d\ge1\), let
\[
 P_d=\{e_i/2,-e_i/2:1\le i\le d\}\subset\R^d.
\]
Among all integrable binary pointwise-averaging certificates on
\(P_d\), the minimum expected image diameter is exactly \(\sqrt d\).
The minimum is achieved by a finite probability space.
\end{lemma}

\paragraph{Proof outline.}
Each sample has only one difference vector. Testing all antipodal
mean identities against their coordinate directions forces its
expected length to be at least \(\sqrt d\). Independent signs
attain equality. This proves the certificate minimum directly and
keeps it separate from the unrestricted spectral-price question.

\begin{proof}\label{proof:hub-exact-binary-cost}
For each sample, choose an ordering of its two image points and let
\(v\) be their difference; use \(v=0\) for a one-point image.
There are numbers \(\epsilon_i\in\{-1,0,1\}\) such that
\[
 X(e_i/2)-X(-e_i/2)=\epsilon_i v.
\]
The pointwise mean identities and Cauchy--Schwarz imply
\[
 \begin{split}
 d
 &=\E\sum_{i=1}^d
       \langle e_i,X(e_i/2)-X(-e_i/2)\rangle\\
 &=\E\sum_{i=1}^d\epsilon_i\langle e_i,v\rangle
 \le\sqrt d\,\E\norm v.
 \end{split}
\]
Here \(\norm v\) is the sample image diameter. This argument also
allows images in a larger Hilbert space, since orthogonal projection
onto \(\R^d\) cannot increase their diameter.

For the reverse inequality, choose a uniform sign vector
\(\varepsilon\in\{-1,1\}^d\) and set
\[
 X_\varepsilon(\pm e_i/2)
       =\pm\varepsilon_i\varepsilon/2.
\]
The image is contained in
\(\{\varepsilon/2,-\varepsilon/2\}\), its diameter is
\(\sqrt d\), and
\(\E(\varepsilon_i\varepsilon)=e_i\).
This is a certificate attaining the lower bound.
\end{proof}

The sign construction is the one behind the cube estimate in
\cite[Proposition~E.9 and its proof, pp.~36--37]{Anthropic2026}.
There the cost of sharing a summand label is bounded using
convexity of the price in the positions. The minimum just proved
concerns the binary averaging step. We next define the price itself.

\subsection{An exact conditional circuit-exponent transfer}
\label{sec:hub-price-axioms}

\paragraph{One logarithmic price.}
Fix a coefficient field \(F\) and a finite party set \(V\)
with at least two members. Write \(\Delta_S(q)\) for the tensor
\(\sum_{i=1}^q\bigotimes_{p\in S}e_i\) on the nonempty set
\(S\subseteq V\), with one-dimensional factors elsewhere.
At coincident sites group all local factors by tensor product.
A wire is the case \(|S|=2\). A logarithmic price \(H\) is
defined on \emph{all} finite-dimensional tensors on \(V\).
It is finite on nonzero tensors, with \(H(0)=-\infty\),
\(H(1)=0\), is monotone under restriction by local linear maps,
and is additive on tensor products. Put
\[
 g(S)=H(\Delta_S(2)),\qquad d(p,q)=g(\{p,q\}).
\]
In particular \(d(p,p)=0\). We require the following boundary
inequality for every nonempty \(S\subseteq V\) and every finite
list of \(J\ge1\) tensors \(T_j\) with common spaces on \(S\).
Apply linear functionals off \(S\), individually for each \(j\),
leaving the factors on \(S\) fixed. If the results sum to \(t\), then
\begin{equation}\label{eq:hub-full-price-axiom}
 H(t)\le\max_j H(T_j)+g(S)\log_2 J .
\end{equation}
The case \(S=V\) includes all ordinary sums. The same estimate
will hold for finite Laurent functionals whose total output has no
negative powers and has constant term \(t\), with each \(T_j\)
still over \(F\).

Here is why these hypotheses give precisely scaled spectral prices,
apart from the zero price on nonzero tensors. This also explains the
importance of quantifying over the lists. For \(e=g(V)\), monotonicity
under truncation gives
\(H(\Delta_V(q))=e\log_2 q\). Indeed, take \(m\)-th tensor powers,
bound the dimension \(q^m\) between two consecutive powers of two
and divide by \(m\). The same proof works on any subset. For
\(T\ne0\) the unit is a restriction of \(T\), and \(T\) is a
restriction of the full diagonal of size \(\operatorname{rank}T\).
Thus \(0\le H(T)\le e\log_2\operatorname{rank}T\), settling
\(e=0\). For \(e>0\) put \(\varphi(T)=2^{H(T)/e}\).
Only direct-sum additivity requires proof for \(\varphi\) to be
a normalized spectral point, that is, a monotone semiring
homomorphism preserving zero and one.

For nonzero \(A,B\), group \((A\oplus B)^{\otimes m}\) by the
number \(j\) of copies of \(A\). A simultaneous permutation of
the local direct-sum blocks identifies each group with
\(\Delta_V(\binom mj)\otimes A^{\otimes j}\otimes B^{\otimes(m-j)}\).
Each group is a restriction, and the full tensor is the ordinary
sum of the \(m+1\) groups embedded in the ambient spaces.
By \eqref{eq:hub-full-price-axiom} with \(S=V\),
\[
 M_m\le\varphi(A\oplus B)^m\le(m+1)M_m,\qquad
 M_m=\max_{0\le j\le m}\binom mj\varphi(A)^j\varphi(B)^{m-j}.
\]
The same two bounds hold for \((\varphi(A)+\varphi(B))^m\).
Taking roots gives additivity. A zero direct summand can be
removed by mutual restriction. This is the binomial normalization
argument of Chapter~I (Proposition~\ref{prop:cover-normalization})
with the full-party case of \eqref{eq:hub-full-price-axiom}.

Conversely a normalized spectral point is a cover valuation,
since an ordinary sum is a restriction of a direct sum.
The finite-sum lemma of Chapter~I (Lemma~\ref{lem:boundary-type-sum})
gives \eqref{eq:hub-full-price-axiom}, including the Laurent case,
for every \(H=e\log_2\varphi\), \(e>0\).
The zero price on nonzero tensors satisfies the inequality directly.
If the tests are confined to one particular list of layouts,
the full-party inequality used in the binomial argument is
unavailable.

\paragraph{Endpoint and hub positions.}
The circuit inputs are the balanced product decomposition with
one term per gate and the complete-network projections of Chapter~I (Lemma~\ref{lem:complete-network-balanced-gates}, Proposition~\ref{prop:complete-network-projections}).
They apply to exact and same-field approximation circuits.

For an integer \(k\ge2\), put
\(P_k=\{\pm e_i/2:1\le i\le k\}\).
For each balanced \(S\subseteq[k]\), define \(r_{ij}=e_i/2\)
and \(r_{ji}=-e_i/2\) when \(i<j\), and set
\[
 w_S=2\sum_{i\in S,\ j\ne i}r_{ij},\qquad
 \eta_k=\frac{2}{9\sqrt k},\qquad
 z_S=\eta_k\frac{w_S}{\norm{w_S}}.
\]
The denominator is nonzero, as the calculation in the proof shows.
Let \(V_k\) be the finite union of \(P_k\) and all points
\(z_S,-z_S\). Repeated occurrences of a position are grouped there.
One diagonal label can be copied to any number of factors at a
site by the local linear map \(e_i\mapsto e_i^{\otimes b}\).

For \(\beta\ge0\), let \(\mathcal H_\beta(F)\) assert the
existence of constants \(K>0\) and \(k_0\) such that, for every
integer \(k\ge k_0\) and every \(\tau>0\), one logarithmic price
on \(V_k\) over \(F\) and one scale \(c>0\) satisfy
\begin{equation}\label{eq:hub-selector-realization-hypothesis}
 \left|c\,d(p,q)-\norm{p-q}\right|\le\tau
       \quad(p,q\in V_k),\qquad
 c\,g(P_k)\le Kk^\beta+\tau.
\end{equation}
Thus one price must control all balanced cuts and their hub
positions. In the following transfer proof only the inequalities
for the displayed layouts are used. The determination of the
possible \(\beta\) in Corollary~\ref{cor:hub-orthogonal-diagonal}
will use the full price axioms.

\begin{proposition}[Conditional selector-to-circuit exponent]
\label{prop:hub-selector-exponent-transfer}
Assume \(\mathcal H_\beta(F)\). There are constants
\(c_0>0\) and \(n_0\), depending only on the constants in this
hypothesis and on \(\beta\), such that every division-free arithmetic circuit
over \(F\) computing or approximating \(\mathrm{HC}_n\), for
\(n\ge n_0\), has at least
\[
 2^{c_0(\log_2 n)^{\alpha_\beta}},\qquad
 \alpha_\beta=1+\frac{1}{2(1+\beta)},
\]
gates. The same holds for \(\mathrm{PER}_n\) when
\(\operatorname{char}F\ne2\).
Here we count input, addition and multiplication gates as in
Chapter~I, and approximation is over the same field.

More precisely, for integers \(k\ge\max\{2,k_0\}\) and
\(\ell\ge81Kk^\beta\), every such circuit of size \(L\)
for the complete-network polynomial \(f_{k,\ell}\) obeys
\[
 \log_2 L\ge\frac{\ell k^{3/2}}{18}.
\]
The hypothesis \eqref{eq:hub-selector-realization-hypothesis}
cannot hold with a fixed \(K\) and \(\beta<0\).
\end{proposition}

\paragraph{Proof outline.}
The complete-network placement gives an explicit saving at every
balanced cut. The common finite-sum inequality charges the same
selector across all those cuts, giving a lower bound on the circuit's
central wire. We then choose the bundle width at the hypothesized
selector threshold and apply the proved projections at all sufficiently
large output orders.

\begin{proof}\label{proof:hub-selector-exponent-transfer}
Write \(N=\binom{k}{2}\). The coordinate of \(w_S\) indexed
by \(i\) has magnitude equal to the number of crossing pairs
whose smaller endpoint is \(i\); all contributions to that
coordinate have the same sign. Consequently
\[
 \norm{w_S}\ge\frac{|S|(k-|S|)}{\sqrt k}
                    \ge\frac{2k^{3/2}}9.
\]
For \(\norm r=1/2\), concavity of the square root gives
\[
 \norm{r-z}\le\frac12-2\langle r,z\rangle+\norm z^2.
\]
Assign the ends at vertices in \(S\) to \(z_S\), and the
others to \(-z_S\). Their total unit-width fan cost is at most
\[
 N-2\eta_k\norm{w_S}+2N\eta_k^2
                    \le N-\frac{4k}{81},
\]
and the hub separation is \(2\eta_k=4/(9\sqrt k)\).

The polynomial \(f_{k,\ell}\) has one variable block at each
vertex, one variable for each assignment of \(2^\ell\) colours
to its incident edges, and one monomial for each consistent global
edge-colouring. Its coefficient tensor is the complete graph of
dimension-\(2^\ell\) wires. By the cited balanced decomposition,
a circuit of size \(L\) gives at most one term for each gate and
balanced set, with a central wire of dimension \(L\). There are
at most \(2^k\) choices of balanced set. The physical endpoint
positions form a subset of \(P_k\); discarding the other diagonal
parties by the all-ones functional bounds their selector exponent
by \(g(P_k)\). The common boundary-sum inequality therefore
applies, also to the finite Laurent contractions
representing same-field approximation.

Use \eqref{eq:hub-selector-realization-hypothesis} for this finite
configuration. The target wire cost has error at most \(\ell N\tau\);
the fan cost has error at most \(2\ell N\tau\); and the central
wire contributes an error at most \(\tau\log_2 L\). The
selector error is at most \(k\tau\). Let \(\tau\downarrow0\)
after fixing \(k,\ell,L\). No convergence of the prices themselves
is required: the resulting numerical inequalities give
\[
 \ell N\le Kk^{1+\beta}
    +\ell\left(N-\frac{4k}{81}\right)
    +\frac{4\log_2 L}{9\sqrt k}.
\]
Since \(\ell\ge81Kk^\beta\), the first term is at most
\(\ell k/81\). Rearrangement gives the stronger inequality
\(\log_2 L\ge\ell k^{3/2}/12\), and hence the stated bound.

For the complete-polynomial consequence, put
\(D=\max\{1,81K\}\) and choose
\(\ell(k)=\lceil Dk^\beta\rceil\). Then
\[
 Dk^\beta\le\ell(k)\le(D+1)k^\beta.
\]
Let \(u=\log_2 n\), and, for sufficiently large \(n\), choose
\[
 k=\left\lfloor
       \left(\frac{u}{4(D+1)}\right)^{1/(1+\beta)}
     \right\rfloor.
\]
This tends to infinity, and \(k\ell(k)\le u/4\).
The additional projection overhead satisfies
\[
 \log_2(400k^3\ell(k))=O_{D,\beta}(\log u)\le u/4
\]
eventually. Thus the common projection of order at most
\(400k^3\ell(k)2^{k\ell(k)}\) fits inside order \(n\),
with the same conclusion for the smaller permanent projection
in characteristic different from two. A size-\(s\) circuit
would induce a size-at-most-\(5s\) circuit for \(f_{k,\ell(k)}\).
Hence
\[
 \log_2(5s)\ge\frac{D}{18}k^{\beta+3/2}
       =\Omega_{D,\beta}\!\left(u^{\alpha_\beta}\right).
\]
The constant subtraction \(\log_2 5\) is absorbed for large \(n\).
Forced-edge or identity padding in the common projection supplies
every such order \(n\), not merely a subsequence.

Finally, a binary wire between antipodal endpoints is a restriction
of their partial diagonal tensor. Monotonicity yields
\(c\,g(P_k)\ge1-\tau\). Letting \(\tau\downarrow0\)
forces \(Kk^\beta\ge1\) for every large \(k\), which is
impossible when \(\beta<0\).
\end{proof}

The values \(\beta=1/2\) and \(\beta=0\) would yield
\(4/3\) and \(3/2\), respectively. The second value would
require a bounded charge on all the \(P_k\). Corollary
~\ref{cor:hub-orthogonal-diagonal} rules this out for the present
model.

\paragraph{Optimization of the specified parameter bound.}
Fix \(D>0\) and \(\beta\ge0\). For positive
integers \(k,\ell\) with \(\ell\ge Dk^\beta\) and
\(k\ell\le B\),
\[
 \ell k^{3/2}\le
 D^{-1/(2(1+\beta))}B^{1+1/(2(1+\beta))}.
\]
Indeed \(Dk^{1+\beta}\le B\), and the left side is
\((k\ell)\sqrt k\). Conversely, for sufficiently large \(B\),
take
\[
 k=\left\lfloor
       \left(\frac{B}{2(D+1)}\right)^{1/(1+\beta)}
     \right\rfloor,
 \qquad \ell=\lceil Dk^\beta\rceil.
\]
Then \(Dk^\beta\le\ell\le(D+1)k^\beta\), so
\(k\ell\le B/2\), while
\(k\ell=\Theta_{D,\beta}(B)\) and
\(\ell k^{3/2}=\Theta_{D,\beta}
(B^{1+1/(2(1+\beta))})\). This proves both sides of the
optimization, including integer rounding. In particular,
\(\beta=1/2\) gives precisely the exponent \(4/3\) in the
original parameter inequalities. This calculation places no
upper bound on the circuit complexity or on a different
geometric comparison.

\subsection{What a constant-mass cut decomposition does imply}

\begin{lemma}[A finite cut representation of the endpoint metric]
\label{lem:hub-constant-cut-representation}
For \(d\ge1\), the Euclidean metric on \(P_d\cup\{0\}\)
is a nonnegative combination of cut pseudometrics of total mass
\[
 M_d=\left(1+\frac1{\sqrt2}\right)
                       \bigl(1-(\sqrt2-1)^d\bigr).
\]
Every cut occurring in this representation splits \(P_d\).
In particular \(M_d\le M=1+1/\sqrt2\), uniformly in \(d\).
\end{lemma}

\begin{proof}\label{proof:hub-constant-cut-representation}
Put \(p=2-\sqrt2\), so \(M=1/p\).
Keep the origin on side zero. Independently at each antipodal
pair, with probability \(p\) put one uniformly chosen endpoint
on side one and the other on side zero; otherwise put both on
side zero. Write \(\delta_C\) for the resulting zero-one cut
pseudometric. Separation probabilities are \(p/2\) for an
origin--endpoint pair, \(p\) for antipodes, and
\(p-p^2/2\) for endpoints from different pairs. Multiplication
by \(M\) gives respectively
\(1/2,1,1/\sqrt2\), their Euclidean distances.

This is a finite distribution. The only empty cut has probability
\((1-p)^d=(\sqrt2-1)^d\); removing it does not change any
distance and leaves coefficient mass \(M_d\). Every remaining
cut has an endpoint on side one, while its antipode remains on
side zero, so it splits \(P_d\).
\end{proof}

\paragraph{Minimum mass when the centre is prescribed.}
The independent construction is convenient, but correlation can
lower its mass. Put \(\mu=1+(d-1)(2-\sqrt2)\), \(b=\lfloor\mu\rfloor\)
and \(\theta=\mu-b\). Among all cut representations with the
centre the exact minimum is
\begin{equation}\label{eq:centre-mass}
      M_d^*=d\left(\frac{1-\theta}{b}+\frac{\theta}{b+1}\right).
\end{equation}
Indeed, put the origin on side zero. In every positive-weight cut,
side one contains at most one member of each pair. The equality
of the antipodal distance with the sum of the two distances to zero
forces this cut by cut. Discard empty cuts and symmetrize over
permutations and sign changes. Write \(w_j\) for the total weight
of cuts placing exactly \(j\) points on side one. Each pair is split
with mass one. For two distinct pairs the mass on which both split
is \(2-\sqrt2\), as follows. If the
joint splitting mass is \(x\), then the separation mass is
\(1-x/2=1/\sqrt2\). Thus
\[
  \sum j w_j=d,\qquad
  \sum j(j-1)w_j=d(d-1)(2-\sqrt2).
\]
The probabilities \(jw_j/d\) have mean \(\mu\), and the total
mass is \(d\) times their mean reciprocal. Linear interpolation
of \(1/j\) on the positive integers is convex, giving
\eqref{eq:centre-mass}. Conversely, use probabilities \(1-\theta,\theta\)
at \(b,b+1\), omitting zero probabilities, and distribute the
corresponding \(w_j\) uniformly over the choices of \(j\) pairs
and their signs. The two moments give every required distance.
This includes \(d=1\). In the next two propositions one may
therefore replace \(M_d\) by \(M_d^*\). Optimizing without the
centre is a different question, treated in Theorem~\ref{thm:hub-wire-ray}.

\begin{proposition}[The limitation of ordinary wire-product tests]
\label{prop:hub-wire-product-limitation}
Fix a field, an integer \(q\ge2\), and nonnegative logarithmic
wire loads \(a_{xy},b_{xy}\) on the pairs of \(P_d\cup\{0\}\).
Suppose an asymptotic restriction of wire products has the form
\[
 T_a\preceq \langle q^\rho\rangle_{P_d}\otimes T_b,
                 \qquad\rho\ge0.
\]
Here the notation means a sequence of restrictions whose edge
dimensions have base-\(q\) logarithms \(Na_{xy}+o(N)\) and
\(Nb_{xy}+o(N)\), and whose partial diagonal has logarithmic
dimension \(N\rho+o(N)\), as \(N\to\infty\).
Then
\[
 \sum_{xy}(a_{xy}-b_{xy})\norm{x-y}\le M_d\rho\le M\rho.
\]
Thus the lower bound on a scaled diagonal price obtainable from
any one such restriction is at most \(M\). When \(\rho=0\),
the weighted Euclidean length difference is nonpositive.
\end{proposition}

\begin{proof}\label{proof:hub-wire-product-limitation}
Flatten across a nonempty cut in
Lemma~\ref{lem:hub-constant-cut-representation}. Every wire crossing
it contributes its dimension to the rank, and the partial diagonal
also contributes its dimension because the cut splits \(P_d\).
Rank monotonicity, division of base-\(q\) logarithms by \(N\),
and passage to the limit give
\[
 \sum_{xy}(a_{xy}-b_{xy})\delta_C(x,y)\le\rho.
\]
Multiply by the nonnegative cut coefficients and add.
The result is the displayed inequality. On a Euclidean price
realization the same restriction would assert, for \(\rho>0\),
\[
 G\ge\frac{\sum_{xy}(a_{xy}-b_{xy})\norm{x-y}}{\rho},
\]
whose right side is at most \(M_d\). This deduction holds over
every field because only ordinary matrix ranks were used.
\end{proof}

\begin{proposition}[All linear wire-profile constraints have the same limitation]
\label{prop:hub-linear-profile-limitation}
The vector of Euclidean distances on \(P_d\), divided by
\(M_d\), belongs to the convex hull of normalized flattening
wire profiles. Consequently every affine linear inequality valid
for all normalized spectral wire profiles also holds at this
divided Euclidean profile. Such inequalities, even taken all
together, cannot force a diagonal scale larger than \(M_d\)
for this metric. This conclusion concerns linear conditions only.
\end{proposition}

\begin{proof}\label{proof:hub-linear-profile-limitation}
For each retained cut, flattening rank is an ordinary spectral
point. Its logarithmic value on a binary wire is \(\delta_C\),
and its logarithmic value on the binary diagonal on \(P_d\)
is one. Divide the cut coefficients of
Lemma~\ref{lem:hub-constant-cut-representation} by \(M_d>0\).
They now sum to one and express the divided metric as a convex
combination of those normalized profiles. An affine inequality
is preserved under that combination. Equivalently, all these
necessary linear conditions accept the formal choice of diagonal
scale \(M_d\). A convex combination of the wire profiles is not
thereby proved to extend to one spectral point on all tensors.
\end{proof}

The failure of a geometric mean to give a spectral point already
appears in \cite[Section~1.1, pp.~2--3]{OpenAIEuclidean2026}.
For a square with the planar integral of logarithmic cut ranks, Heddon
\cite[Theorems~A and B, pp.~4--5]{HeddonSquare} quantifies the
defect in the direct-sum law. Here two cuts suffice to test the
quantitative hypothesis of a
different extension theorem.

\begin{proposition}[A geometric mean of flattenings fails the required tests]
\label{prop:hub-cut-geometric-mean-obstruction}
For four-party tensors over any field, let
\[
 f(T)=\sqrt{\operatorname{rank}_{12\mid34}(T)
                    \operatorname{rank}_{14\mid23}(T)}.
\]
This function is monotone under restriction, multiplicative,
superadditive under direct sum, and satisfies
\(f(nT^{\otimes m})=n f(T)^m\) for positive integers \(n,m\).
Nevertheless it fails the cover inequality. It also fails the
monomial-dominance hypothesis of
\cite[Theorem~3.9, p.~21]{AlmanLiPratt2026v2Read}.
\end{proposition}

\paragraph{Proof outline.}
Two wires exchange the two flattening ranks. Their geometric
means are small, but the direct-sum ranks add before the square
root is taken. Tensor powers preserve this fixed gap exponentially,
which tests the precise monomial premise of
\cite[Theorem~3.9, p.~21]{AlmanLiPratt2026v2Read}.

\begin{proof}\label{proof:hub-cut-geometric-mean-obstruction}
Flattening ranks are restriction-monotone, multiplicative under
tensor product, and additive under full-party direct sum.
For nonnegative \(a,b,c,d\),
\[
 \sqrt{(a+c)(b+d)}\ge\sqrt{ab}+\sqrt{cd},
\]
because \(ad+bc\ge2\sqrt{abcd}\). These facts prove all the
positive properties asserted in the statement, including natural
direct-sum multiplicities.

Take the binary wires
\(T=\langle2\rangle_{12}\) and
\(U=\langle2\rangle_{14}\), with the other parties
one-dimensional. Their two flattening-rank pairs are respectively
\((1,2)\) and \((2,1)\). Both flattenings of \(T\oplus U\)
have rank three. Thus
\[
 f(T)=f(U)=\sqrt2,\qquad f(T\oplus U)=3>2\sqrt2.
\]
Embedding the two direct summands in their common direct-sum
spaces exhibits a two-term cover violating the cover inequality.

For every integer \(n\ge1\) and \(0\le j\le n\),
multiplicativity gives
\[
 \begin{split}
 \binom nj f(T^{\otimes j}\otimes U^{\otimes(n-j)})
 &=\binom nj 2^{n/2}\\
 &\le(2\sqrt2)^n
 =\left(\frac{2\sqrt2}{3}\right)^n f(T\oplus U)^n.
 \end{split}
\]
The ratio on the right has a fixed negative exponential rate.
It cannot be \(2^{-o(n)}\) for any choice of \(j=j(n)\),
as the cited monomial-dominance condition would require.
Thus that sufficient criterion cannot be applied to this function.
All rank computations use direct-sum multiplicities, which
remain ordinary integers in every characteristic.
\end{proof}

\subsection{The cut and topology quantifiers are essential}

\begin{proposition}[One prescribed cut gives no load-only ceiling]
\label{prop:hub-one-cut-negative-control}
Fix \(a>0\) and a positive integer \(B>4a\). For arbitrarily
large integers \(k\) divisible by four there is a unit-width
graph of maximum load \(B\), with a binary certificate of cost
\(C=2\), such that a prescribed balanced cut satisfies the
strict comparison with bridge width \(h=kB/4\).
There is also a balanced cut of the same instance with no positive
fan saving. Hence an assumption about one prescribed cut cannot
replace the all-balanced-cuts hypothesis of the upper bounds.
\end{proposition}

\paragraph{Proof outline.}
A regular bipartite graph separates the two terminal types on
one cut and mixes them equally on another. The first cut has zero
fan cost; the second has zero resultant. This isolates the universal
cut hypothesis with an explicit finite construction.

\begin{proof}\label{proof:hub-one-cut-negative-control}
Choose \(k\ge2B\), put \(n=k/2\), and connect vertices
\(L_i,R_i\), \(0\le i<n\), by
\[
 L_iR_{i+s\bmod n}\qquad(0\le s<B).
\]
This is a simple \(B\)-regular bipartite graph, with
\(W=kB/2\) unit-width edges. Put all left incidences at
\(+1\) and all right incidences at \(-1\). The target cost
is \(2W\). The identity certificate has cost two, and Jensen's
inequality shows that two is the minimum.

For the prescribed left-versus-right cut, put hubs at
\(+1,-1\). Its fan cost is zero and its bridge cost at
\(h=W/2\) is \(W\). The total after paying \(akC=2ak\)
is strictly smaller than \(2W\), because \(B>4a\).
On the other hand, take a balanced set containing \(k/4\)
left vertices and \(k/4\) right vertices. Its resultant is
\(B(k/4-k/4)=0\). The supporting inequality in
Lemma~\ref{lem:hub-spring} precludes any positive fan saving
on that cut, even with a free bridge.
\end{proof}

\begin{proposition}[Adaptive singleton hubs and the necessary cover cost]
\label{prop:hub-adaptive-singleton-countermodel}
Fix \(a>0\). There are unit-width instances with
\(k=r=2^t\), maximum load \(B\), and a two-point terminal
set of binary cost \(C=2\), for which every labelled singleton
partition admits an adaptively chosen labelled tree with every
bridge width
\[
 h=kB/4.
\]
Its fans, bridges, and debit \(aktC\) cost strictly less than
the target whenever \(B>4at\).
For any fixed real \(M\ge1\), one can choose
\(k=\Theta(B^M)\) and obtain
\(h=\Theta(B^{M+1})\).

The terminal and hub distances have one common scaled flattening
price with diagonal exponent \(G=2\). Nevertheless, any genuine
\(A\)-term tensor cover by these particular networks satisfies
\[
 \log_2 A\ge W-h=W/2,\qquad W=kB/2.
\]
Paying this necessary selector cost eliminates the strict saving.
Thus the construction is a countermodel to dropping the fixed
topology or fixed-label order, and is not a circuit lower-bound
construction.
\end{proposition}

\paragraph{Proof outline.}
Use the two-point regular graph from the preceding proposition.
After identifying the types of the singleton groups, join each
type by a star and connect the two stars. A single flattening
both realizes its two-point metric and supplies the obstruction
to the proposed cheap tensor cover.

\begin{proof}\label{proof:hub-adaptive-singleton-countermodel}
Use that graph with \(k=2^t\ge4\) and \(B\le k/2\).
For each labelled singleton partition, place its left-type hubs
at \(+1\) and its right-type hubs at \(-1\). Choose one root
of each type, connect every other hub of that type to its root,
and join the two roots. Only the last edge has positive length.
Giving every edge width \(h=W/2\) makes the bridge cost \(W\),
while all fans have cost zero. The total is
\[
 W+2akt<2W\quad\Longleftrightarrow\quad B>4at.
\]
Equivalently, the tree shape may be fixed while its labels are
permuted after the singleton types are known; neither choice is
allowed in a fixed labelled topology chosen before the partition.

For \(B=2^j\) and
\(k=2^{\lceil Mj\rceil+1}\), all widths are integers,
\(B\le k/2\), and \(t=O_M(\log B)\). Hence the strict
inequality holds eventually, with the stated growth of \(h\).

For the actual price, flatten between all labels situated at
\(+1\) and all labels situated at \(-1\), and scale its
base-two logarithm by two. One may take separate auxiliary hub
labels for the finitely many layouts before making this common
flattening; the physical endpoint labels are shared throughout.
A binary wire has price zero within either class and price two
across classes, exactly its Euclidean length. The partial binary
diagonal on the endpoint labels has scaled exponent two.

Across the physical left--right output cut, the target tensor
has rank \(2^W\). Each proposed network has rank at most
\(2^h\), because its single between-type bridge separates that
output cut. All other edges are contained within one type, and
the local maps and internal contractions cannot increase rank.
Rank subadditivity for an \(A\)-term cover therefore gives
\(2^W\le A2^h\). The necessary bit count is
\(\log_2 A\ge W-h=W/2\). The debit in the example allows
only \(akt<W/2\) bits, and strict saving would itself require
fewer than \(W/2\) bits. With the actual bit
count the bridge and selector costs are at least
\[
 2h+G\log_2 A\ge2h+2(W-h)=2W.
\]
All of these tensor-rank statements hold over every field.
\end{proof}

\paragraph{A direct estimate using the shortest length.}
For a common charge \(G\ge L\), let \(C\le\rho G\) be the cost of
a binary certificate. Proposition~\ref{prop:hub-relative-certificate}
works without a lower bound on lengths. When the remaining lengths
are at least \(\delta>0\), a short alternative recovers its order
at bounded \(L/\delta\). Indeed \(\delta x_e/2\) belongs to the
convex symmetric set of Lemma~\ref{lem:hub-binary-ellipsoid} on
every edge. For \(k\ge43\), applying the signing in
Lemma~\ref{lem:hub-binary-cut} to \(\delta v_i/(2B)\) gives a
balanced cut with resultant at most \(5\sqrt2\,BC/\delta\).
Also \(akG<c_*BL\) by Lemma~\ref{lem:hub-pair-cut}. Hence
\[
 h<B\min\left\{\sqrt{k/2},
       \frac{5\sqrt2\,c_*\rho BL}{ak\delta}\right\}
    \ll_a B(\rho BL/\delta)^{1/3}.
\]
The two estimates can use different cuts because the width and
charge are fixed. For \(k<43\) use \(h=O(B)\) and
\(\rho B>2a\), the latter from \(akG<T\le kBC/2\).

\subsection{Euclidean wire distances on an antipodal set determine every diagonal}
\label{sec:hub-antipodal}

The Euclidean price theorem
\cite[Theorem~1.1, p.~2]{OpenAIEuclidean2026}
realizes every finite Euclidean configuration over every field,
charging \(W(S)\log_2 q\) for the diagonal of size \(q\) on
\(S\). The corresponding uniqueness theorem on an entire Euclidean
flat uses the surrounding space
\cite[Theorem~5.3, pp.~25--27]{OpenAIEuclidean2026}.
Here the prescribed data consist only of distances between a
finite number of points. The ambient spectral space may be curved.
We show how antipodal pairs force a flat region large enough to
determine the charges.

\begin{theorem}[Rigidity of the diagonal charge on antipodal configurations]
\label{thm:hub-antipodal-rigidity}
Let \(V\) be a finite set of parties, with a nonempty subset
indexed by a finite centrally symmetric Euclidean set \(P\).
Take any logarithmic price as in Section~\ref{sec:hub-price-axioms}
and \(c>0\). Suppose
\[
 c\,d(x,y)=\norm{x-y}\qquad(x,y\in P).
\]
Then for every nonempty \(S\subseteq P\), symmetric or otherwise,
and every integer \(q\ge1\),
\begin{equation}\label{eq:hub-forced-diagonal}
 c\,H(\Delta_S(q))=W(S)\log_2 q .
\end{equation}
No distances to the other parties are prescribed.
For fixed \(P\) and fixed field, if the scaled distances on
\(P\) converge to these Euclidean distances, the scaled diagonal
prices in \eqref{eq:hub-forced-diagonal} converge to its right side.
The other parties may vary with the realization.
\end{theorem}

\paragraph{Proof outline.}
We keep the given prices while completing the ambient geometry.
Extend the given isometry to a nonexpansive map of the Euclidean
span. Equality on two centered diameters gives equality on a
rectangle. This supplies every direction near the center.
Convexity then propagates equality along the segments needed to
fill the convex hull. A diagonal law on convex Euclidean regions
finishes the proof.

\begin{proof}\label{proof:hub-antipodal-rigidity}
A singleton diagonal has price zero, so assume \(|P|\ge2\).
Translate \(P\) to have center zero and put \(E=\operatorname{span}P\).
We write \(D=cH\) on tensors placed in \(P\), padding by trivial
factors at the remaining parties. All the price axioms hold on
\(P\). In particular, a sum with exposed set \(P\) is obtained
by using the identity functional on each trivial factor. By the
normalization above, \(D=\lambda\log_2\varphi_P\), where
\(\lambda=D(\Delta_P(2))>0\) since it dominates every scaled
wire distance on \(P\). This last inequality follows by discarding
all but two diagonal factors with the all-ones functional.

\emph{The ambient space.}
Apply the same restriction and normalization to every subset of
\(P\) with at least two points. On singletons all nonzero prices
vanish. Using \(D\) itself on the padded tensors makes all these
prices compatible under enlarging the occupied set, even though
the normalizing factors for the spectral points can differ.
Thus \(P\) with these tensor values is a finite spectral space.
The extension theorem and curvature theorem
\cite[Corollary~3.4 and Theorem~4.3, pp.~15, 21]{OpenAIEuclidean2026}
give an embedding of this space in a complete geodesic
\(\mathrm{CAT}(0)\) spectral space \(X\) preserving the price of
\emph{every} tensor on the old sites. See also Chapter~I (Corollary~\ref{cor:spectral-geodesic}, Theorem~\ref{thm:geom-catzero}).
In particular the old diagonal charges are unchanged.
Write \(d_X\) for its distance. We use unique geodesics and
convexity of distance along two geodesics with common parameter.

Kirszbraun's extension theorem in the form of Alexander, Kapovitch
and Petrunin \cite[Theorem~10.14, p.~160]{AKPFoundations}
extends the isometric embedding of \(P\) to a map \(f:E\to X\)
with \(d_X(f(x),f(y))\le\norm{x-y}\). Indeed the domain is a
complete length space of curvature bounded below by zero,
the target is a complete length space of curvature bounded
above by zero, and the radius condition is void at curvature zero.
Put \(o=f(0)\). Whenever a segment's endpoints retain their
distance, the triangle inequality at each intermediate point
forces equality along the segment, so \(f\) maps it to the
constant-speed geodesic joining their images.

\emph{Exact directions.}
Call \(u\in E\) exact if
\(d_X(f(u),f(-u))=2\norm u\). Every element of \(P\) is exact.
If \(u\) is exact then so is \(tu\) for \(|t|\le1\).
For two exact vectors \(u,v\), take the cyclic list
\[
 A=f(u),\qquad B=f(v),\qquad C=f(-u),\qquad D'=f(-v).
\]
The quadrilateral inequality in a \(\mathrm{CAT}(0)\) space
\cite[Equation~(4.5), p.~22]{OpenAIEuclidean2026}
gives
\[
\begin{aligned}
 4(\norm u^2+\norm v^2)
 &=d_X(A,C)^2+d_X(B,D')^2\\
 &\le d_X(A,B)^2+d_X(B,C)^2+d_X(C,D')^2+d_X(D',A)^2\\
 &\le 2\norm{u-v}^2+2\norm{u+v}^2
  =4(\norm u^2+\norm v^2).
\end{aligned}
\]
Every side has its Euclidean length since each is bounded above
by that length. In particular \(d_X(f(u),f(v))=\norm{u-v}\).

Now suppose \(u,v\) are linearly independent with the same norm.
The four points \(u,v,-u,-v\) are the vertices of a rectangle,
since \(\ip{u-v}{u+v}=0\). All six distances were just proved
exact. Such vertices in \(X\) bound an isometrically embedded
Euclidean rectangle by the rectangle lemma
\cite[Section~4.4, pp.~22--23]{OpenAIEuclidean2026},
also Chapter~I (Lemma~\ref{lem:geom-rectangle}).
On its sides \(f\) agrees with this embedding by uniqueness
of the joining geodesics. Applying the same argument to the
chords joining opposite sides proves agreement on the entire
rectangle. By central symmetry every point in it is exact.

\begin{center}
\setlength{\unitlength}{0.8pt}
\begin{picture}(220,130)(-110,-65)
\thinlines
\put(-72,-48){\line(3,2){144}}
\put(-72,48){\line(3,-2){144}}
\put(0,0){\circle*{4}}
\put(0,-12){\makebox(0,0){\(0\)}}
\thicklines
\put(-72,-48){\framebox(144,96){}}
\put(36,-48){\line(0,1){96}}
\put(-36,-48){\line(0,1){96}}
\put(36,8){\circle*{5}}
\put(-36,-8){\circle*{5}}
\put(44,8){\makebox(0,0)[l]{\(x\)}}
\put(-44,-8){\makebox(0,0)[r]{\(-x\)}}
\put(72,48){\circle*{4}}\put(80,48){\makebox(0,0)[l]{\(u\)}}
\put(72,-48){\circle*{4}}\put(80,-48){\makebox(0,0)[l]{\(v\)}}
\put(-72,-48){\circle*{4}}\put(-80,-48){\makebox(0,0)[r]{\(-u\)}}
\put(-72,48){\circle*{4}}\put(-80,48){\makebox(0,0)[r]{\(-v\)}}
\end{picture}

\begin{minipage}{0.86\linewidth}\small
For \(u=(3,2)\) and \(v=(3,-2)\), the two diagonals fix the
four sides by the quadrilateral inequality. The sides fix every
vertical chord, including the two through
\(\pm x=\pm(3/2,1/3)\). Thus the distance between \(x\) and
\(-x\) is fixed as well.
\end{minipage}
\end{center}

Let \(U\) consist of vectors some positive multiple of which is
exact. This set contains zero and is invariant under real scaling.
For two independent members choose exact multiples of equal
positive length by shortening the longer one. Their rectangle
contains a neighborhood of zero in their common plane.
Every vector of that plane therefore belongs to \(U\).
Collinear vectors need only the scaling property. This proves
that \(U\) is a vector subspace. As \(P\subseteq U\), we have
\(U=E\). In particular for any \(x,y\in E\) both \(sx\) and
\(sy\) are exact for all sufficiently small \(s>0\).

\emph{Filling the convex hull.}
Set \(M=\{x\in E:d_X(o,f(x))=\norm x\}\). It contains \(P\).
For \(x,y\in M\), both \(f(sx)\) and \(f(sy)\) are geodesics
on \(0\le s\le1\). Their distance \(b(s)\) is convex, satisfies
\(b(0)=0\), and is at most \(s\norm{x-y}\). By the preceding
paragraph equality holds for all sufficiently small \(s>0\).
Since \(b(s)/s\) is nondecreasing, equality holds throughout.
In particular \(f\) is isometric on \(M\).

The sector lemma for geodesics with linear separation
\cite[p.~21, proof following Theorem~4.3]{OpenAIEuclidean2026},
stated in Chapter~I (Lemma~\ref{lem:geom-affine-sector}),
says that joining these two geodesics at equal times gives a
triangle whose distances come from a positive semidefinite
quadratic form. In coordinates with vertices \((0,0),(1,0),(0,1)\),
the form is uniquely determined by the three side lengths
\(\norm x,\norm y,\norm{x-y}\), hence equals
\((a,b)\mapsto\norm{ax+by}^2\), including in the degenerate case.
The side joining \(f(x)\) to \(f(y)\) is parametrized by
\(f((1-s)x+sy)\) because its endpoints retain their distance.
Consequently
\[
 d_X(o,f((1-s)x+sy))=\norm{(1-s)x+sy},\qquad 0\le s\le1.
\]
Thus \(M\) is convex, and \(f\) embeds \(\operatorname{conv}P\)
isometrically. Its image is geodesically convex by uniqueness.

On a convex Euclidean patch carrying spectral prices the binary
diagonal of every nonempty finite subset costs its Gaussian width.
This is the patch argument in
\cite[proof of Lemma~2.2, pp.~8--9]{OpenAICircuit2026},
proved in Chapter~I (Lemma~\ref{lem:euclidean-patch-diagonal}).
It applies to the induced prices on this image. Preservation of
the original prices gives \(D(\Delta_S(2))=W(S)\) for every
nonempty \(S\subseteq P\). Dimension truncation as above gives
\eqref{eq:hub-forced-diagonal}.

\emph{The limit assertion.}
First restrict each scaled price to \(P\) by padding. Write it as
\(D_i=\lambda_i\log_2\varphi_i\) for all sufficiently large \(i\).
Indeed, if \(d_i\) denotes its wire distances, then for any
spanning tree \(\mathcal T\) on \(P\),
\[
 \max_{x,y\in P} d_i(x,y)\le
 \lambda_i=D_i(\Delta_P(2))\le
 \sum_{xy\in\mathcal T}d_i(x,y).
\]
For the upper bound put one binary wire on each tree edge.
At each vertex keep the common label if the incident labels
agree, mapping every other input to zero. This restricts the
wire product to the diagonal. Thus the scales stay in a compact
subinterval of \((0,\infty)\) on a tail. For each nonzero tensor
\(T\), \(1\le\varphi_i(T)\le\operatorname{rank}T\).
The product of these intervals over all tensors in standard
finite-dimensional spaces over \(F\) is compact, and every
spectral axiom is closed under pointwise limits. Adjoin the
fixed zero coordinate and the compact interval of scales.
Every convergent subnet therefore gives a scaled spectral price
on \(P\), exact on its wire distances, with the corresponding
partial diagonal limits. The exact case forces each such limit
to be \eqref{eq:hub-forced-diagonal}. Any subsequence violating
convergence would admit a converging subnet with a different
value. This proves the assertion.
\end{proof}

\begin{corollary}[The orthogonal selector charge]
\label{cor:hub-orthogonal-diagonal}
On \(P_k=\{\pm e_i/2:1\le i\le k\}\) every realization of the
wire distances by a single scaled logarithmic price has the same
charge
\[
 c\,g(P_k)=W(P_k)
   =\sqrt{\pi/2}\,\E\max_{1\le i\le k}|G_i|
   \sim\sqrt{\pi\ln k},
\]
where the \(G_i\) are independent standard real Gaussians.
The value is attained over every field even with all the hub sites
in \(V_k\) prescribed. For each fixed \(k\) it is also the only
possible limiting charge as the wire errors tend to zero.
Thus \(\mathcal H_\beta(F)\) holds exactly for \(\beta>0\)
among nonnegative \(\beta\).
\end{corollary}

\begin{proof}\label{proof:hub-orthogonal-diagonal}
Apply Theorem~\ref{thm:hub-antipodal-rigidity} to \(P_k\)
and use \eqref{eq:hub-meanwidth-definition}. The Euclidean
price theorem \cite[Theorem~1.1]{OpenAIEuclidean2026},
also Chapter~I (Theorem~\ref{thm:hilbert-prices-reconstructed}),
gives attainment on \(V_k\) simultaneously.

Write \(Z_k=\max_i|G_i|\). Jensen's inequality and the Gaussian
exponential moment give
\(e^{t\E Z_k}\le 2k e^{t^2/2}\) for \(t>0\).
Taking \(t=\sqrt{2\ln(2k)}\) gives \(\E Z_k\le\sqrt{2\ln(2k)}\).
For \(0<\epsilon<1\) set \(v=(1-\epsilon)\sqrt{2\ln k}\).
Integrating the Gaussian density on \([v,v+1/v]\) gives
\(\Prob(G_1>v)\ge c_1 e^{-v^2/2}/v\) for \(v\ge1\)
and an absolute \(c_1>0\). Hence \(k\Prob(G_1>v)\to\infty\),
so independence implies
\(\Prob(Z_k<v)\le\exp(-k\Prob(G_1>v))\to0\).
Use \(\E Z_k\ge v\Prob(Z_k\ge v)\) and let \(\epsilon\downarrow0\).

For every \(\beta>0\) the exact realizations therefore have
\(W(P_k)\le Kk^\beta\) with a constant independent of \(k\).
For \(\beta=0\) first let \(\tau\downarrow0\) at each fixed \(k\)
in \eqref{eq:hub-selector-realization-hypothesis}. The limit
assertion would give \(W(P_k)\le K\) for every sufficiently
large \(k\), contradicting the asymptotic. The same argument
excludes a negative exponent.
\end{proof}

The placement \(r_{ij}\) in Proposition
~\ref{prop:hub-selector-exponent-transfer} actually occupies only
\(P_{k-1}\), since \(i<j\) implies \(i\le k-1\).
Restricting to these occupied sites changes \(W(P_k)\) to
\(W(P_{k-1})\) and leaves the asymptotic unchanged. This locates
the obstruction in the cost of the common summand label discussed
in \cite[p.~60, Remarks and open questions]{Anthropic2026}.
The conclusion requires the distances of \emph{all} terminal pairs.
It places no such requirement on arguments using just selected
edge lengths or a different rule for combining the summands.

For centrally symmetric terminal sets the same reasoning applies
to both tests of Theorem~\ref{thm:hub-meanwidth-sharp} whenever
the charge comes from a common spectral price realizing all
the terminal wire distances. In particular,
changing the spectral price while preserving those wire distances
leaves the upper bound \(O_a(B^{3/2}/(\ln B)^{1/4})\) unchanged.
The antipodal examples for the matching lower bound admit the
common Euclidean price.

\subsection{The largest discrepancy between a wire profile and its convex relaxation}

For an ordered set of \(n\ge2\) sites over the field \(F\), let
\(\mathcal D_n(F)\) consist of all symmetric matrices
\[
 D_{ij}=\log_2\varphi(\Delta_{\{i,j\}}(2))
\]
from normalized spectral points \(\varphi\) on those sites.
Every such point charges the full binary diagonal one.
For a set \(P\) of \(n\) distinct Euclidean points write \(d_P\)
for its distance matrix and define
\[
 r(P)=\max\{t>0:t d_P\in\mathcal D_n(F)\},\qquad
 R(P)=\max\{t>0:t d_P\in\operatorname{conv}\mathcal D_n(F)\}.
\]
The two maxima exist. Indeed the spectral points are compact by
the rank bounds and closed axioms above, so the set of matrices
and its finite-dimensional convex hull are compact. The Euclidean
price theorem gives \(d_P/W(P)\in\mathcal D_n(F)\), and every
entry is at most one by discarding diagonal factors. Thus
\(1/r(P)\) is the smallest full diagonal charge for an exact
realization of \(d_P\). The relaxation using every valid affine
inequality on the wire coordinates gives \(1/R(P)\), by separation
of a point from a compact convex set.

Using the Hamming square of OpenAI
\cite[Section~1.1, pp.~2--3]{OpenAIEuclidean2026},
Zhou \cite[Proposition~4.22, p.~77]{HuanyiZhouSpectral2026}
proves nonconvexity for every order at least four. Here the ray is
required to contain an actual Euclidean realization. Even on
these rays the ratio of the two prices can grow without bound.

\begin{theorem}[Sharp discrepancy on Euclidean rays]
\label{thm:hub-wire-ray}
For every field and \(P_k=\{\pm e_i/2:1\le i\le k\}\),
\[
 r(P_k)=\frac{1}{W(P_k)},\qquad
 R(P_k)=\frac{k}{1+\sqrt2(k-1)} .
\]
The latter value is attained by a mixture of balanced
flattenings. Uniformly in the field,
\[
 \sup_{\substack{P\ \mathrm{Euclidean}\\ |P|=n}}
       \frac{R(P)}{r(P)}
    =(1+o(1))\sqrt{\frac{\pi}{2}\ln n}
                       \qquad(n\longrightarrow\infty).
\]
\end{theorem}

\paragraph{Proof outline.}
A quadratic constraint on normalized wire prices gives a bound
on every sum of mutual distances. Balanced cuts attain that
bound on \(P_k\). For general Euclidean sets the same constraint
allows only a bounded number of successive orthogonal projections
with large residual length. The remaining points lie close to
a subspace of bounded dimension, giving the leading constant in
their Gaussian width.

\begin{proof}\label{proof:hub-wire-ray}
By Zhou's copositivity inequality
\cite[Lemma~3.2, pp.~48--49]{HuanyiZhouSpectral2026},
for every \(D\in\mathcal D_n(F)\) and nonnegative vector \(a\),
\[
 \sum_{i<j}a_i a_j D_{ij}\le\frac14\left(\sum_i a_i\right)^2 .
\]
This holds throughout the convex hull by linearity in \(D\).
Taking \(a\) to be the indicator of any \(m\) sites gives
\begin{equation}\label{eq:hub-zhou-subset}
 \sum_{i<j\ \mathrm{in\ the\ subset}}D_{ij}\le m^2/4.
\end{equation}

\emph{The cross-polytope.}
Corollary~\ref{cor:hub-orthogonal-diagonal} determines \(r(P_k)\)
because the full binary diagonal has normalized price one.
The sum of unordered distances on \(P_k\) is
\(k+2k(k-1)/\sqrt2\), from \(k\) antipodal pairs and
\(2k(k-1)\) other pairs. Applying \eqref{eq:hub-zhou-subset}
with \(m=2k\) gives \(R(P_k)\le b_k\), where
\(b_k=k/(1+\sqrt2(k-1))\).

For \(k=1\) take the unique nontrivial cut. For \(k\ge2\), a
cut dividing the vertices equally can split exactly \(j\)
antipodal pairs whenever \(0\le j\le k\) and \(j\equiv k\bmod 2\).
Place one member of each split pair on either side, and half
of the unsplit pairs on either side. Choose \(j\) at random
among those integers with \(\E j=kb_k\), possible since
\(1\le kb_k\le k\). Randomize the resulting cut by a uniform
permutation of the axes and independent sign changes. Its
separation probability on an antipodal pair is \(b_k\).
Every such cut separates \(k^2\) unordered pairs. By symmetry
the common separation probability on the other pairs is
\[
 \frac{k^2-kb_k}{2k(k-1)}=\frac{b_k}{\sqrt2}.
\]
The expected flattening profile is \(b_k d_{P_k}\), proving
equality. This optimizes the mixture on the endpoints alone.
Lemma~\ref{lem:hub-constant-cut-representation} also prescribes
the distances to the center.

\emph{The upper bound for an arbitrary configuration.}
Scale \(P\) by \(R(P)\) and translate one point to zero.
The resulting set \(Q\) has all norms at most one and satisfies
\eqref{eq:hub-zhou-subset} with its own distances. Moreover,
\[
 \frac{R(P)}{r(P)}\le R(P)W(P)=W(Q).
\]
Fix \(\epsilon>0\) and put \(\rho=1/(2\sqrt2)+\epsilon\).
Starting with the zero subspace, choose a point at distance
greater than \(\rho\) from the current span as long as one
exists, adjoining it to the span. Denote the selected points
by \(x_1,\ldots,x_m\), and their normalized successive
orthogonal residuals by \(u_1,\ldots,u_m\). These vectors
are orthonormal, with \(\ip{x_i}{u_i}>\rho\) and
\(\ip{x_i}{u_j}=0\) for \(i<j\). Testing the difference
\(x_i-x_j\) against the unit vector \((u_i-u_j)/\sqrt2\)
therefore gives
\[
 \norm{x_i-x_j}\ge\sqrt2\,\rho-
                         |\ip{x_j}{u_i}|/\sqrt2\quad (i<j).
\]
For each \(j\), Bessel's inequality and \(\norm{x_j}\le1\)
give \(\sum_{i<j}|\ip{x_j}{u_i}|\le\sqrt{j-1}\).
We obtain
\[
 \frac{m^2}{4}\ \ge\
 \sum_{i<j}\norm{x_i-x_j}\ \ge\
 \left(\frac12+\sqrt2\,\epsilon\right)\binom m2
                 -\frac{m^{3/2}}{\sqrt2}.
\]
Thus \(m\) is bounded by a constant depending only on
\(\epsilon\), including the cases \(m=0,1\).

Write \(L\) for the final span. For a standard Gaussian \(G\),
the maximum of \(\ip{G}{x}\) over \(x\in Q\) is at most
\(\norm{\operatorname{proj}_L G}\) plus the maximum of
\(\ip{G}{x-\operatorname{proj}_L x}\) over \(Q\). The first
term has expectation at most \(\sqrt m\). The second is
a maximum of \(n\) centered Gaussians of variance at most
\(\rho^2\), so the exponential moment bound gives expectation
at most \(\rho\sqrt{2\ln n}\), without any independence
assumption. Consequently
\[
 W(Q)\le\sqrt{2\pi}\bigl(\sqrt m+\rho\sqrt{2\ln n}\bigr).
\]
Divide by \(\sqrt{\ln n}\), take the upper limit as \(n\to\infty\),
then let \(\epsilon\downarrow0\). This gives the constant
\(\sqrt{\pi/2}\).

\emph{Attainment of the leading constant.}
For \(n=2k\), the exact formulas and
\(b_k\to1/\sqrt2\) give the asserted asymptotic lower bound.
For \(n=2k+1\) adjoin to \(P_k\) a point on a new orthogonal
axis at distance \(\tfrac12\sqrt{b_k^{-2}-1}\) from the origin,
using the origin itself if \(k=1\). Its distance to each old
point is \(1/(2b_k)\). Assign it independently to a uniform
side in the preceding cut distribution. All the new separation
probabilities are \(1/2\), so \(R(P)\ge b_k\) for the enlarged
set. If \(td_P\) is attained by a normalized point, the partial
binary diagonal on \(P_k\) costs \(tW(P_k)\) by
Theorem~\ref{thm:hub-antipodal-rigidity}, and at most one by
discarding the new factor. Thus \(r(P)\le1/W(P_k)\).
This supplies the same lower bound for odd \(n\).
\end{proof}

\section{Four-terminal crossing layouts and their selector cost}
\label{sec:hub-finite-crossing}

Four terminals already exhibit the distinction between geometric
shortening and a saving after the summand index is shared. We
minimize the geometric cost exactly, then give a rank obstruction
for fixed formats that also applies to limits of total sums.
Geometric widths may be real. Matrix dimensions are integers.

\subsection{Global minimization of the two-hub geometry}

For positive bridge width and distinct optimal hubs, the geometric
formula below is the symmetric specialization of Uteshev and
Semenova's weighted two-facility Weber theorem
\cite[objective (1.2), p.~2; Theorem~4.1, pp.~13--18]{UteshevSemenova2020v2}:
put their four terminal weights equal to one and their bridge weight
equal to \(\rho\). For \(0<\rho<\sqrt2\), write \(r=\rho^2\)
and \(D=\sqrt{r(4-r)}\). With the terminals below, their
four quantities in (4.5)--(4.6) all equal \(4r(D+r)\), and
(4.7) gives \(8r(D+r)(1-r/D)>0\).
The short convex-symmetry argument below also supplies the zero-width
and collapsed-hub endpoints and the arbitrary-Hilbert-space formulation.

Put four terminals, in cyclic order, at
\[
 a=e_1,\qquad b=e_2,\qquad c=-e_1,\qquad d=-e_2
\]
in a real Hilbert space. In the layout for the adjacent cut
\(ab\mid cd\), join \(a,b\) to a hub \(x\), join \(c,d\)
to a hub \(y\), give each of these four access cables width
\(m>0\), and give the bridge \(xy\) width \(h\ge0\).
Its cost is
\[
 m\bigl(\|a-x\|+\|b-x\|+\|c-y\|+\|d-y\|\bigr)
       +h\|x-y\|.
\]
The other adjacent cut is \(ad\mid bc\). The direct crossing
has two cables of length two and width \(m\), hence cost \(4m\).

\begin{proposition}[The global four-terminal optimum]
\label{prop:hub-crossing-cost}
For real \(m>0\) and \(h\ge0\), the least cost of either adjacent
two-hub layout, over all hub positions, is \(mF(h/m)\), where
\begin{equation}\label{eq:hub-crossing-function}
 F(\rho)=
 \begin{cases}
  \sqrt2\bigl(\rho+\sqrt{4-\rho^2}\bigr),
       &0\le\rho<\sqrt2,\\
  4,&\rho\ge\sqrt2.
 \end{cases}
\end{equation}
For the cut \(ab\mid cd\), a minimizer for \(0\le\rho<\sqrt2\)
is
\[
 x=t\frac{e_1+e_2}{\sqrt2},\qquad y=-x,\qquad
 t=\frac1{\sqrt2}
          \left(1-\frac{\rho}{\sqrt{4-\rho^2}}\right).
\]
For \(\rho\ge\sqrt2\), both hubs may be the origin.
These minimizers lie in the closed unit disc, so restricting the
hubs to the unit ball leaves the optimum unchanged. The function
\(F\) is nondecreasing. In particular, without a selector charge,
this layout shortens the crossing exactly when \(h<\sqrt2m\).
\end{proposition}

\paragraph{Proof outline.}
Projection and two convex symmetrizations reduce every layout to
opposite hubs on an adjacent bisector. The remaining strictly
convex one-variable objective has an explicit critical point.

\begin{proof}\label{proof:hub-crossing-cost}
Orthogonal projection onto the terminal plane does not increase
any access or bridge distance. Divide the cost by \(m\) and put
\(\rho=h/m\). The resulting function of \((x,y)\) is convex.
It is invariant under \((x,y)\mapsto(-y,-x)\). Averaging a
layout with that image therefore gives opposite hubs without
increasing the cost. Interchanging the two coordinates of both
hubs is another symmetry; averaging with it preserves the
opposite-hub condition and puts the hubs on the bisector
\(\mathbb R(e_1+e_2)\). Thus it suffices to take
\(x=t(e_1+e_2)/\sqrt2\) and \(y=-x\).
If \(t<0\), replacing \(t\) by \(-t\) decreases the access
distances and leaves the bridge distance unchanged.

For \(t\ge0\), the objective becomes
\[
 f_\rho(t)=4\sqrt{1+t^2-\sqrt2t}+2\rho t.
\]
Its second derivative is positive, and
\(f_\rho'(0)=-2\sqrt2+2\rho\). When \(\rho\ge\sqrt2\)
the minimum on the half-line is consequently \(f_\rho(0)=4\).
Otherwise the unique critical point solves
\[
 \frac{2(1/\sqrt2-t)}
      {\sqrt{(t-1/\sqrt2)^2+1/2}}=\rho.
\]
Solving this equation gives the stated value of \(t\);
substitution gives the first branch of
\eqref{eq:hub-crossing-function}. In this branch,
\(0<t\le1/\sqrt2\), which also verifies the unit-disc assertion.
Every reduction was nonincreasing and the displayed hubs attain
the resulting value, so this is a global minimum.

The other adjacent cut is carried to this one by a symmetry of
the four terminals. Finally, at each fixed pair of hubs the
objective is nondecreasing in \(h\), so its infimum is
nondecreasing. The first branch is strictly below \(4\), whereas
the second equals \(4\). This proves all the assertions.
\end{proof}

\subsection{The maximum layout and the quadratic deficit}

\begin{proposition}[Selector deficit and the energy-scale obstruction]
\label{prop:hub-crossing-selector-deficit}
Let \(A\ge1\) be an integer. Suppose each of \(A\) assigned
layouts uses one of the two adjacent cuts, all four access
widths are \(m>0\), and its bridge width is \(h_j\ge0\).
Let \(w\) be the maximum of their actual geometric costs and put
\[
 h=\max_{1\le j\le A}h_j,\qquad
 \delta=(\sqrt2m-h)_+.
\]
Then
\begin{equation}\label{eq:hub-crossing-deficit}
 4m-w\le4m-mF(h/m)\le\frac{\delta^2}{m}.
\end{equation}
The coefficient \(1\) in the last inequality is sharp as
\(h/m\) increases to \(\sqrt2\) from below. A strict
maximum-cost certificate with selector charge \(4\log_2 A\),
namely \(w+4\log_2 A<4m\), therefore requires
\[
 \delta>2\sqrt{m\log_2 A}.
\]
In particular, if \(E\to\infty\), \(m=\Theta(\sqrt E)\),
\(A\ge2\), and the actual maximum assigned width satisfies
\(h\ge\sqrt2m-O(\log_2 E)\), no such strict certificate exists
for all sufficiently large \(E\).
\end{proposition}

\paragraph{Proof outline.}
The global optimum has zero first derivative at the critical
bridge width. Its loss below that threshold is therefore quadratic,
with the limiting second derivative fixing the best coefficient.
The actual maximum layout must still pay the selector even when
this best possible geometric saving tends to zero.

\begin{proof}\label{proof:hub-crossing-selector-deficit}
Each layout costs at least \(mF(h_j/m)\). Since \(F\) is
nondecreasing, their maximum is at least \(mF(h/m)\).
If \(h\ge\sqrt2m\), this already gives \(w\ge4m\), and
\eqref{eq:hub-crossing-deficit} follows with \(\delta=0\).
For \(0\le\rho<\sqrt2\), differentiation of the first branch
gives
\[
 F(\sqrt2)=4,\qquad F'(\sqrt2-)=0,\qquad
 -F''(\rho)=\frac{4\sqrt2}{(4-\rho^2)^{3/2}}\le2.
\]
The first two equalities denote the continuous one-sided values
of that branch. Integrating twice yields
\[
 4-F(\rho)
 =\int_\rho^{\sqrt2}(s-\rho)(-F''(s))\,ds
 \le(\sqrt2-\rho)^2.
\]
Multiplication by \(m\) proves the claimed inequality.
Moreover, \(-F''(\rho)\to2\) at the upper endpoint, so the
same integral gives
\[
 \lim_{\rho\uparrow\sqrt2}
 \frac{4-F(\rho)}{(\sqrt2-\rho)^2}=1.
\]
Optimal placements from Proposition~\ref{prop:hub-crossing-cost}
therefore show that the coefficient cannot be decreased
uniformly.

Strict shortening forces \(\delta^2/m>4\log_2 A\), proving
the necessary deficit. In the energy regime,
\(\delta=O(\log_2 E)\) and hence
\[
 4m-w\le O\!\left(\frac{(\log_2 E)^2}{\sqrt E}\right)=o(1).
\]
The selector charge is at least \(4\) because \(A\ge2\), a
contradiction for large \(E\). This uses the maximum assigned
bridge width and maximum layout cost throughout; averaging
costs over alternatives would give a different test.
\end{proof}

\subsection{Which crossing tensors the bridges can carry}

A dimension-\(R\) bridge between the two hubs realizes exactly the
tensors of rank at most \(R\) on their cut, provided the four
access wires have the full terminal dimensions. This is the matrix
factorization criterion
\cite[Example~2.17, p.~23]{WigdersonZuiddam2025}. For the network
description over \(\mathbb C\) see
\cite[Example~1.2.1, p.~2, Proposition~6.0.6 and Example~7.0.8, p.~7]{LandsbergQiYe2012v2}.
Indeed a contraction factors through the bridge. Conversely, put
the two factors of a rank factorization at the hubs and transmit the
terminal coordinates unchanged. Over any field the minors defining
the rank condition are closed under specialization, so a limit on
one fixed cut still has a factorization over the field of its entries.

Let \(Q=2^m\) with \(m\ge1\) integral. Use dimension \(Q\)
on all four access wires. Consider the crossing
\[
 C_Q=\sum_{i,j=1}^Q e_i^a\otimes e_j^b\otimes e_i^c\otimes e_j^d.
\]
We take sums on the cuts \(ab\mid cd\) and \(ad\mid bc\), called
\(+\) and \(-\) respectively. A border sum allows the Zariski
closure over the algebraic closure of the set of total outputs
with the cuts and dimensions fixed. This includes same-field formal
degenerations even with poles in the summands. Indeed any polynomial
vanishing on the image pulls back through the network to the zero
polynomial over the infinite algebraic closure. It therefore
vanishes on the Laurent-series output and on its regular limit.

\begin{lemma}[What the matched pins alone detect]
\label{lem:hub-matrix-bridge-criterion}
Require only that for each \(i\) the coordinate covector \(e_i^*\)
at both \(a,c\) leave \(I_Q\) on \(b,d\). With \(A\ge1\)
summands on any prescribed adjacent cuts and bridge dimensions
\(R_j\ge1\), this is possible exactly when \(\sum_j R_j\ge Q\),
also for border sums. On the square the least possible maximum
layout cost for this test with \(A\) terms is
\[
       m F\bigl((\log_2\lceil Q/A\rceil)/m\bigr).
\]
\end{lemma}
\begin{proof}
After either cut is pinned the rank is at most \(R_j\).
The bound \(\sum_jR_j\) on the pinned sum passes to its limit by
minors. Conversely, partition the \(Q\) diagonal entries of \(I_Q\)
into sets of sizes at most \(R_j\), allowing empty sets. Tensor each
partial diagonal on \(b,d\) with the all-ones vector at each of
\(a,c\). The rank on either cut is the size of the set. This meets
all matched pins simultaneously. Equal caps \(\lceil Q/A\rceil\)
minimize the largest cap, so Proposition~\ref{prop:hub-crossing-cost}
gives the cost.
\end{proof}

This identifies the numerical threshold of the pin test. For
\(1\le A<Q\) write \(u=\log_2 A\). Replacing the largest width
by its lower bound \(m-u\), a strict saving after charging \(4u\)
requires
\[
 \sqrt{4m^2-(m-u)^2}<(2\sqrt2-1)(m-u),
 \qquad\text{equivalently}\qquad
 m>\frac{u}{1-2/\sqrt{10-4\sqrt2}} .
\]
For \(A\) a power of two this is sufficient for the matched pins,
since no rounding occurs. The coefficient of \(u\) is between
\(24\) and \(25\), by squaring. Thus two terms first pass at
\(m=25\). The construction fails on every unmatched pin, where
the target requires zero.

\paragraph{The price of the full tensor.}
For a cover of \(C_Q\) by \(A\) arbitrary networks on Euclidean
sites with the given square terminals, let \(w\) be the largest
total wire cost of a summand. Then
\[
                         4m\le w+2\sqrt2\log_2 A .
\]
Indeed, use the Euclidean prices on the union of all sites. The two
target wires have total price \(4m\), and local contraction can
only decrease price. The binary diagonal at the four outputs costs
\(\sqrt{2\pi}\,\mathbb E\max(|G_1|,|G_2|)=2\sqrt2\)
for independent standard Gaussians, since
\(2\max(|x|,|y|)=|x+y|+|x-y|\). Apply
\eqref{eq:hub-full-price-axiom}, or Chapter~I,
Corollary~\ref{cor:mean-width-selector-reconstructed}.
Lemma~\ref{lem:price-zariski-closure-reconstructed} of Chapter~I
passes this bound to border sums for the fixed networks.
Thus the full tensor never permits the strict saving with charge
\(4\log_2 A\).

\subsection{A finite tradeoff between the two bridge ranks}

Group terms by cut. The sum of the bridge dimensions assigned to
a cut bounds its grouped rank, by subadditivity before closure.
Let \(R_+,R_-\ge1\) be integer caps on the grouped ranks and put
\(h_\pm=\min(2m,\log_2 R_\pm)\). A missing group forces the
other rank to be \(Q^2\) by the full flattening. How much of that
rank can a second group with a small cap save?

OpenAI \cite[Corollary~6.2, p.~29]{OpenAIEuclidean2026} uses
orthogonal wires for a common rank exponent. Eriksson
\cite[Section~3]{ErikssonSix2026} treats varying angles for the
limiting comparison. We use the sum inequality of
Sra \cite[Theorem~3.2 and (3.4)--(3.5), pp.~5--6]{SraComposition},
optimizing the two hub distances separately at each angle. This
keeps the curvature of the exact cost as a hub approaches a terminal.

\begin{proposition}[A rank bound near the end of the tradeoff]
\label{prop:hub-full-access-width-obstruction}
For every exact or border sum giving \(C_Q\), put
\[
 u=\arcsin(h_-/(2m)),\qquad v=\arccos(h_+/(2m)).
\]
If \(u<v\), then with \(\theta=(u+v)/2\),
\begin{equation}\label{eq:hub-full-access-obstruction}
 4m\bigl(1-\cos((v-u)/2)\bigr)
             \le 2(\cos\theta+\sin\theta).
\end{equation}
In particular, as \(m\to\infty\),
\[
 \log_2 R_-=o(\sqrt m)
 \quad\Longrightarrow\quad
 \liminf_{m\to\infty}\frac{R_+}{Q^2}\ge\frac1{16}.
\]
The two cuts can be interchanged. For \(m\ge3\) the total satisfies
\[
             \log_2(R_++R_-)\ge\sqrt2\,m-\sqrt{2\sqrt2\,m-1}.
\]
\end{proposition}

\paragraph{Proof outline.}
Rotate the wires until the two cuts lose the same amount of price
relative to the target. Near an endpoint the loss controls the
square of an angle, which also controls the logarithmic deficit of
the larger rank. For the sum of ranks take the square and use the
same displacement on both cuts.

\begin{proof}
Take \(0<t<\pi/2\), write \(p=\cos t,\ q=\sin t\) and put
\(a=(p,q), b=(p,-q), c=-a, d=-b\).
The target still costs \(4m\). The four-site diagonal costs
\(W=2(p+q)\), since the maximum Gaussian projection is
\(p|G_1|+q|G_2|\). Put the hubs at \(\pm(z,0)\), \(z\ge0\),
for the first cut. The price of this group is at most
\[
                4m\sqrt{(p-z)^2+q^2}+2h_+z .
\]
If \(t<v\), take \(z=p-q\cot v\). The cost becomes
\(4m(q\sin v+p\cos v)=4m\cos(v-t)\).
Otherwise use \(z=0\). For the second cut interchange the axes
and replace \(v\) by \(\pi/2-u\). Thus the first inequality in
Chapter~I, \eqref{eq:spectral-sum}, gives
\[
  2^{-4m(1-\cos((v-t)_+))/W}
    +2^{-4m(1-\cos((t-u)_+))/W}\ge1 .
\]
The argument for border sums uses the same closed price bound as
above. Taking \(t=\theta\) proves
\eqref{eq:hub-full-access-obstruction}.

\begin{center}
\begin{tikzpicture}[scale=2.15,every node/.style={font=\small}]
\foreach \shift in {0,3.35}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (A) at ({sqrt(3)/2},.5);
 \coordinate (B) at ({sqrt(3)/2},-.5);
 \coordinate (C) at ({-sqrt(3)/2},-.5);
 \coordinate (D) at ({-sqrt(3)/2},.5);
 \draw[gray!65,dashed] (A)--(C) (B)--(D);
 \ifdim\shift pt<1pt
   \coordinate (U) at ({(sqrt(3)-1)/2},0);
   \coordinate (V) at ({-(sqrt(3)-1)/2},0);
   \draw[teal!80!black,thick] (A)--(U)--(B) (C)--(V)--(D);
   \node at (0,-.8) {\(ab\mid cd,\quad h_+=\sqrt2\,m\)};
 \else
   \coordinate (U) at (0,{2-sqrt(3)});
   \coordinate (V) at (0,{sqrt(3)-2});
   \draw[teal!80!black,thick] (A)--(U)--(D) (B)--(V)--(C);
   \node at (0,-.8) {\(ad\mid bc,\quad h_-=2m\sin(15^\circ)\)};
 \fi
 \draw[orange!80!black,very thick] (U)--(V);
 \foreach \pt in {U,V,A,B,C,D}\fill (\pt) circle(.85pt);
 \node[above right] at (A) {\(a\)}; \node[below right] at (B) {\(b\)};
 \node[below left] at (C) {\(c\)}; \node[above left] at (D) {\(d\)};
 \end{scope}}
\end{tikzpicture}

\small The two layouts at \(u=15^\circ,\ v=45^\circ,\ t=30^\circ\).
The dashed wires are the target. Each layout with these real
bridge widths costs \(4m\cos(15^\circ)\).
\end{center}

If \(h_-=o(\sqrt m)\), then \(u=o(m^{-1/2})\).
When \(v\le u\) we already have \(2m-h_+=o(1)\).
Otherwise the displayed bound first gives \(v-u=O(m^{-1/2})\),
so \(W=2+o(1)\). Expanding the cosine now gives
\(m(v-u)^2\le4+o(1)\), whence
\(2m-h_+=2m(1-\cos v)\le mv^2\le4+o(1)\).
Exponentiating yields the claimed fraction.

Finally put \(t=\pi/4\). For a common displacement
\(0\le z\le1/\sqrt2\) the rank factors in the sum bound are
\(R_\pm^{2z/W}\). By concavity their sum is at most
\(2((R_++R_-)/2)^{2z/W}\). Minimizing over \(z\) as in
Proposition~\ref{prop:hub-crossing-cost} therefore gives
\[
 4m\le 2\sqrt2 + mF\left(\frac{\log_2((R_++R_-)/2)}{m}\right).
\]
At \(m\ge3\), \(4-2\sqrt2/m>F(0)\). Solving on the
increasing branch gives the last bound.
\end{proof}

For the converse at the level of exponents,
Chapter~I, Lemma~\ref{lem:crossing-all-shifts}, with parameter
\(\cos(2t)\) gives an integral decomposition with logarithmic
caps at most \(2m\cos t+O(\log m)\) and
\(2m\sin t+O(\log m)\). The finite bound concerns the size of
the error near the ends of this arc. It does not determine the
best constant in the fraction above.

\subsection{The exact integer cost of a saturated cut}
\label{sec:integral-rectangle}

The price of the output tensor bounds all its realizations at once.
A different question arises when we know some ranks of an individual
summand. Its ranks force minimum cuts, and the least cost of a network
with those cuts can depend on the parity of a single cable width.
We compute this cost for a family of rectangles. The auxiliary
vertices need not be planar, and their number and incidences are free.

Use coordinates
\[
 a=(-x,-y),\quad b=(-x,y),\quad c=(x,y),\quad d=(x,-y),
 \qquad x^2+y^2=1,\quad x,y>0 .
\]
An undirected network has these terminals, vertices in a real Hilbert
space containing their plane, and nonnegative integer edge capacities
\(c_e\). Its cost is \(\sum_e c_e\|\Delta_e\|\), where \(\Delta_e\)
is an oriented edge displacement. For a terminal set \(S\) let
\(\lambda(S)\) be the minimum capacity of a cut inducing \(S\) on
the terminals. We allow distinct vertices at the same position.
Subscripts on \(\lambda\) list the terminals of \(S\).
Assume that
\[
 \lambda_{ab}=\lambda_a+\lambda_b=\lambda_c+\lambda_d=M,
 \qquad \lambda_{ad}=L .
\]
Thus one separation into pairs uses the entire capacity permitted by
the singleton cuts. Define
\[
 \begin{split}
 h_{ac}&=(L+\lambda_a-\lambda_d)/2,\qquad h_{bd}=L-h_{ac},\\
 h_{ad}&=\lambda_a-h_{ac},\qquad h_{bc}=\lambda_b-h_{bd}.
 \end{split}
\]
These four numbers, when nonnegative, specify the amounts to be
carried between the indicated terminal pairs. With real capacities,
direct segments with these weights cost
\[
                         C_0=2x(M-L)+2L .
\]

\begin{theorem}[Integral capacity on a rectangle]\label{thm:integer-rectangle}
Prescribe nonnegative integral singleton cuts, \(M,L\) as above,
and suppose the four \(h\)'s are nonnegative. They are either all
integral or all strictly half-integral. In the first case the minimum
cost is \(C_0\). In the second case, for
\[
                 \frac{\sqrt3-1}{2}\le x\le\sqrt3-1 ,
\]
the minimum is
\begin{equation}\label{eq:rectangle-gap}
           C_0+2\bigl((\sqrt3-1)x+y-1\bigr).
\end{equation}
In particular, at the square with singleton cuts \(m\),
\(\lambda_{ab}=2m\) and \(0\le L\le 2m\), the minimum is
\[
         2\sqrt2\,m+(2-\sqrt2)L+
            \mathbf 1_{\{L\ {\rm odd}\}}(\sqrt6-2).
\]
\end{theorem}

The real lower bound counts lengths of paths between terminal pairs.
For integer capacities we follow the odd edges of the doubled flows
on the two diagonals. Each diagonal leaves a path, and the two paths
may share edges. Two linear functionals measure the additional cost
on these paths even when they overlap. Their coefficients are chosen
so that the four arms and the middle edge of a tree attain the bound.

\begin{proof}
\emph{The attaining networks.}
Integral \(h\)'s give four direct segments. For strictly half-integral
\(h\)'s use the same segments with capacities \(\lfloor h_{ij}\rfloor\).
Add a unit tree with internal vertices
\[
                 (0,-y+x/\sqrt3),\quad(0,y-x/\sqrt3).
\]
Join the first to \(a,d\), the second to \(b,c\), and join the two
internal vertices. The middle length is nonnegative in the stated
range. The tree contributes one to each singleton cut, two to
\(\lambda_{ab}\) and one to \(\lambda_{ad}\). These increments
are exactly the cuts of the four removed half units. Cut values
add since only the terminals are shared. The removed segments cost
\(2x+2\) and the tree costs
\(4(2x/\sqrt3)+2y-2x/\sqrt3=2\sqrt3\,x+2y\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.04,every node/.style={font=\small}]
\foreach \z in {0,6.6}{
 \begin{scope}[xshift=\z cm]
 \coordinate (A) at (-1.25,-1.25);
 \coordinate (B) at (-1.25,1.25);
 \coordinate (C) at (1.25,1.25);
 \coordinate (D) at (1.25,-1.25);
 \draw[gray!45] (A)--(B)--(C)--(D)--cycle;
 \node[below left] at(A){\(a\)}; \node[above left] at(B){\(b\)};
 \node[above right] at(C){\(c\)}; \node[below right] at(D){\(d\)};
 \ifdim\z pt<1pt
  \draw[teal!85!black,very thick,dashed] (A)--(C) (B)--(D);
  \draw[teal!85!black,very thick,dashed] (A)--(D) (B)--(C);
  \node at (0,-2.05) {Four half units, \(2+\sqrt2\)};
 \else
  \coordinate (P) at (0,{-1.25+1.25/sqrt(3)});
  \coordinate (Q) at (0,{1.25-1.25/sqrt(3)});
  \draw[blue!65!black,very thick] (A)--(P)--(D) (B)--(Q)--(C);
  \draw[orange!80!black,very thick] (P)--(Q);
  \fill (P) circle(1.6pt) (Q) circle(1.6pt);
  \node at (0,-2.05) {Unit tree, \(\sqrt6+\sqrt2\)};
 \fi
 \foreach \pt in {A,B,C,D}\fill (\pt) circle(1.7pt);
 \end{scope}}
\end{tikzpicture}
\caption{The fractional part of a square network and its optimal
integer replacement in Theorem~\ref{thm:integer-rectangle}. The
crossing on the left has no vertex. The two diagonal paths on the
right share the middle edge. Both drawings give singleton cuts one
and adjacent cuts two and one. The grey lines mark the square.}
\label{fig:rect-parity}
\end{figure}

\emph{Obtaining the four flows.}
A multiflow locks a terminal cut if the total weight of paths
separated by that cut equals the minimum cut capacity. We use the
Karzanov--Lomonosov locking theorem in the form of
Ibaraki, Karzanov and Nagamochi
\cite[Theorem~2, p.~3 of the author manuscript]{HubLocking}.
In an integer network with even weighted degrees off the terminals,
a family of terminal cuts with no three pairwise crossing members
admits an integral multiflow locking them all. Two cuts cross when
all four intersections of their sides on the terminals are nonempty.
Double the capacities and use the four singletons and the two
indicated pair cuts. Only the pair cuts can cross. Halving the
resulting integral path weights gives a half-integral multiflow.
Its total weight is \(M\), by the singleton equations. Since it locks
\(ab\), every path joins one of \(a,b\) to one of \(c,d\).
The singleton and \(ad\) equations now give precisely the four
values \(h_{ij}\). This also proves their necessity.
The distance between the ends of each path bounds its length below,
giving \(C_0\). The same real-capacity bound follows for rational
capacities by scaling. For real capacities round each edge up to a
multiple of \(1/n\) and lock the same cuts. The resulting path
weights are bounded on a fixed finite set of simple paths. Any
subsequential limit locks the original cuts by continuity, and
the preceding calculation applies to this limit.

\emph{Two paths of odd edges.}
Orient the four flows from left to right. Their unit directions are
\[
               u_{ad}=u_{bc}=(1,0),\qquad
               u_{ac}=(x,y),\quad u_{bd}=(x,-y).
\]
For a reference orientation on edge \(e\), let \(f_i(e)\) denote
the signed net flow of type \(i\). Then \(\sum_i|f_i(e)|\le c_e\).
Telescoping each flow gives
\[
                  \sum_e\sum_i f_i(e) u_i\cdot\Delta_e=C_0.
\]
Write \(J_e=\{i:2f_i(e)\text{ is odd}\}\). When the four demands
are strictly half-integral, the edges with \(ac\in J_e\) have just
two odd-degree vertices, \(a,c\), by conservation modulo two. They
contain a simple \(a,c\) path. In the same way there is a \(b,d\)
path using edges with \(bd\in J_e\). No disjointness is assumed.

\emph{An edge inequality accounting for both paths.}
Put \(\alpha=\sqrt3-1-x,\ \beta=1-y\) and
\[
                    P=(\alpha,\beta)/2,\qquad Q=(\alpha,-\beta)/2.
\]
For a unit direction \(t\), integer capacity and the fractional
parts of the four absolute net flows give
\begin{align}
 c_e-\sum_i f_i(e) u_i\cdot t
 &\ge \left\lceil |J_e|/2\right\rceil
       -\tfrac12\sum_{i\in J_e}|u_i\cdot t|\notag\\
 &\ge \mathbf 1_{\{ac\in J_e\}}|P\cdot t|
       +\mathbf 1_{\{bd\in J_e\}}|Q\cdot t| .     \label{eq:rect-edge}
\end{align}
Indeed the integer parts consume capacity at least equal to their
contributions. To check the second line, write \(u=|t_1|,\ v=|t_2|\),
so \(u^2+v^2\le1\). In the stated range,
\[
  0\le\alpha\le x,\qquad 0\le\beta\le y,\qquad
                         \max(\alpha,\beta)<1/2 .
\]
The right side with both indicators is \(\max(\alpha u,\beta v)\).
For odd \(|J_e|\) the first line is at least \(1/2\). For two
side directions alone it is nonnegative. For one side and one
diagonal the required inequality follows from
\[
                (1+x+\alpha)u+(y+\beta)v=\sqrt3\,u+v\le2 .
\]
For both diagonals, their half sum of absolute projections is
\(\max(xu,yv)\). We need
\[
      \max(xu,yv)+\max(\alpha u,\beta v)
                 \le 1 .
\]
Indeed \(x+\alpha=\sqrt3-1\le1,\ y+\beta=1\), and the two
mixed sums are bounded by \(xu+yv\le1\). If the two side
directions also occur, the left side increases by \(u\) and
the available capacity by one. This proves \eqref{eq:rect-edge}
in all cases.

Multiply by edge length and sum, giving zero contribution to
zero-length edges. On the chosen paths the absolute projections
sum to at least
\[
       P\cdot(c-a)+Q\cdot(d-b)
       =2(\alpha x+\beta y)=2\bigl((\sqrt3-1)x+y-1\bigr).
\]
Adding the telescoping term proves \eqref{eq:rectangle-gap}.
\end{proof}

For instance the square with \(m=6,L=5\) has real optimum
\(10+7\sqrt2<20\) and integer optimum \(8+7\sqrt2+\sqrt6>20\).
The inequalities follow by squaring \(7\sqrt2<10\) and using
\(\sqrt2>7/5,\ \sqrt6>12/5\). For the tensor interpretation,
cutting edges of total integer capacity \(k\) in a bit network
bounds the corresponding matrix rank by \(2^k\). A full rank
\(2^{2m}\) on \(ab\) forces the cut and all singleton cuts to
saturate after attaching zero-length output cables of width \(m\).
A rank lower bound on \(ad\) gives a lower bound on \(L\). The
displayed square minimum is increasing in \(L\) since
\(\sqrt6-2<2-\sqrt2\). Thus a lower bound on the second rank
alone suffices to apply the formula. Attaining the minimum cuts
does not, by itself, realize a specified tensor.

\section{A finite circuit bound for the complete-graph polynomial}
\label{sec:hub-finite-network-transfer}

We use the gate decomposition of Chapter~I
(Lemma~\ref{lem:complete-network-balanced-gates}) in the antipodal
cut estimate of Zhou \cite[Theorem~6.22, (44)--(45),
pp.~119--120]{HuanyiZhouSpectral2026}. Counting only operation
gates removes the additive loss \(d\log_2 3+3\) in
\cite[(12)]{HexagonTwoHub2026}. We keep the dependence on the
bundle width because it controls both ends of the clique range.

For integers \(d\ge4\) and \(m\ge1\), put
\(q=2^m\) and \(B=m(d-1)\). Assign an \(m\)-bit string
\(\sigma_{\{i,j\}}\) to each edge of the complete graph on
\([d]\). At vertex \(i\), concatenate its incident strings
in the fixed increasing order of the other vertices; call the
result \(\sigma_i\in\{0,1\}^B\). With one variable
\(X_{i,\alpha}\) for each \(i\in[d]\) and
\(\alpha\in\{0,1\}^B\), define
\begin{equation}\label{eq:hub-finite-network-polynomial}
 f_{d,m}(X)=
 \sum_{\sigma:\binom{[d]}2\to\{0,1\}^m}
                \prod_{i=1}^d X_{i,\sigma_i}.
\end{equation}
The \(d2^B\) variables are divided into \(d\) row blocks.
This polynomial is homogeneous of degree \(d\) and has degree
one in each row block. Distinct edge assignments give distinct
row tuples, so every nonzero displayed coefficient is exactly
one in every characteristic.

For a coefficient field \(\mathbb F\), let
\(\underline s_{\mathbb F}^{[d]}(f)\) be the least integer
\(s\ge0\) such that \(f\) lies in the coefficientwise Zariski
closure over \(\overline{\mathbb F}\) of the degree-\(d\)
components of outputs of circuits over \(\overline{\mathbb F}\)
with at most \(s\) binary addition, subtraction and multiplication
gates. Inputs are individual variables or field constants and
are not counted. Internal degrees and output components of
other degrees are unrestricted. The coefficient space in this
definition is the finite-dimensional space of homogeneous
degree-\(d\) polynomials in the displayed variables.
This is the convention of \cite[Equation~(12)]{HexagonTwoHub2026}.
It includes exact circuits over \(\mathbb F\).

\begin{proposition}[The finite cut estimate]\label{prop:hub-complete-network-finite-bound}
Let \(d\ge4,\ m\ge1\). Put \(j_d=\lceil d/3\rceil\),
\(b_d=\sqrt{dj_d(d-j_d)/2}\), \(M=m\binom d2\) and
\(P=\{(e_i-e_j)/\sqrt2:i\ne j,\ i,j\in[d]\}\).
Over every field,
\begin{equation}\label{eq:finite-cut-all}
 \log_2\underline s_{\mathbb F}^{[d]}(f_{d,m})
 \ge m b_d-\sqrt{M W(P)d}.
\end{equation}
In particular, for \(m\ge100\sqrt{\ln d}\),
\begin{equation}\label{eq:hub-finite-network-strong}
 \log_2\underline s_{\mathbb F}^{[d]}(f_{d,m})>md^{3/2}/6 .
\end{equation}
\end{proposition}
\begin{proof}
Put \(s=\underline s_{\mathbb F}^{[d]}(f_{d,m})\), necessarily
positive. Take the coefficient with degree one in each row,
then split each row basis into its incident \(m\)-bit bases.
This fixed linear map takes the target to a product of equality
wires, one per edge. By Lemma~\ref{lem:complete-network-balanced-gates}
it takes the approximating outputs to sums of at most \(2^d\)
tensors of rank at most \(s\) across their respective balanced
cuts. We keep the two orientations separate. Thus the wire
product belongs to the Zariski closure of these sums.

Apply Chapter~II, Lemma~\ref{lem:hierarchy-one-cut}, with
\(q=2^m\) and positions \(p_{ij}=(e_i-e_j)/\sqrt2\) and
\(-p_{ij}\) at the ends of \(ij\). For \(|S|=j\),
\[
 \sum_{i\in S,\,l\notin S}p_{il}
 =\frac{d\mathbf1_S-j\mathbf1}{\sqrt2},\qquad
 \left\|\frac{d\mathbf1_S-j\mathbf1}{\sqrt2}\right\|^2
 =dj(d-j)/2 .
\]
This gives \(B=b_d\) and hence \eqref{eq:finite-cut-all}.
Optimality of this divergence is Zhou's
\cite[Corollary~6.24, p.~121]{HuanyiZhouSpectral2026}.

Finally \(b_d\ge d^{3/2}/3\) and \(W(P)\le2\sqrt{2\pi\ln d}\).
For the stated large \(m\) the loss divided by \(md^{3/2}\)
is at most \(\sqrt{W(P)/(2m)}\le(2\pi)^{1/4}/10<1/6\).
\end{proof}

To obtain the uniform bound for all sufficiently large orders \(N\),
one can use the projection in \cite[proof of Theorem~2, \S4]{HexagonTwoHub2026}.
In that construction the Boolean verifier guesses each edge label
once and selects the corresponding rows. With
\(m=\lceil100\sqrt{\ln d}\rceil\), the logarithm of its size
is \(O(md)\). The sparse projections of
Theorem~\ref{thm:sparse-verifier-projections} of Chapter~I
therefore allow \(d\) a sufficiently small constant times
\(\log N/\sqrt{\log\log N}\), rounded down. The degree
drop costs a factor \(O(N)\) by Proposition~\ref{prop:drop-cost}.
Consequently the finite bound gives logarithmic size
\(\Omega((\log N)^{3/2}/(\log\log N)^{1/4})\) for Hamiltonian
cycle and, outside characteristic two, the permanent.
The parameter dependence for clique follows next.

\section{Clique and general vertex cover at every parameter}
\label{sec:all-cliques}

Which sequences of clique sizes admit polynomial-size arithmetic
circuits? Put \(t=\min\{K,N-K\}\). For the ordinary edge polynomial,
bounded \(t\) is necessary and sufficient. The two endpoints have
different explanations. A small clique can encode a network by
testing agreement at every edge. A clique missing few vertices can
encode the same network by a change of weights at a single extra
vertex. We give both maps, including the cost of taking the required
output component. The qualitative separation already follows
by combining the network bound \cite[(12)]{HexagonTwoHub2026}
with the anchored construction of
Lemma~\ref{lem:compatibility-to-ordinary-clique} in Chapter~I.
The maps here give the entire parameter range and do not require
an extra vertex in the small-clique construction. In particular we can decide the general
vertex-cover case raised in \cite[Remark~5.2, p.~3:9]{BlaeserEngels2019Read}.

For \(S\subseteq [N]\) write \(X[S]=\prod_{\{i,j\}\subseteq S}X_{ij}\)
and \(Y[S]=\prod_{i\in S}Y_i\). Put
\[
 L_{N,K}=\sum_{|S|=K}X[S],\qquad C_{N,K}=\sum_{|S|=K}Y[S]X[S],
 \qquad V_{N,K}=\sum_{|S|=K}Y[S]X[[N]\setminus S].
\]
Thus \(L_{N,K}=\operatorname{CL}_{N,K}\) in
Section~\ref{sec:ordinary-clique-consequences}. The second and
third polynomials are weighted clique and the uncovered-edge form
of general vertex cover. In the latter the substitution
\(X_{ij}=1-E_{ij}\) gives precisely Example~4.3 of
\cite[pp.~3:5--3:6]{BlaeserEngels2019Read}. At a fixed Boolean
adjacency matrix the surviving terms enumerate actual covers.
With symbolic edge variables every \(K\)-set contributes.

Write \(s_j\) for the degree-component border cost
\(\underline s_{\mathbb F}^{[j]}\) of
Section~\ref{sec:hub-finite-network-transfer}. All logarithms
measuring size are to base two. Denote \(\binom K2\) by \(D_K\).

\begin{theorem}[Uniform clique and cover bounds]\label{thm:all-cliques}
Let \(u=\log_2 N\). For all sufficiently large \(N\), over every
field, simultaneously for \(2\le K\le N\),
\begin{equation}\label{eq:bothends}
 \log_2 s_{D_K}(L_{N,K})\ \ge\
 c u\sqrt{1+\min\{K,N-K,u/\sqrt{\ln u}\}}
\end{equation}
with an absolute constant \(c>0\). The same holds for
\(s_{D_K+K}(C_{N,K})\) and, when \(N-K\ge2\), for
\(s_{D_{N-K}+K}(V_{N,K})\) and for the top component of the
general vertex-cover polynomial in the \(E,Y\) variables.

For each of these families and every sequence \(0\le K(N)\le N\),
polynomial-size exact circuits exist if and only if
\(\min\{K(N),N-K(N)\}\) is bounded. The criterion is unchanged for
degree-component border size. When the minimum tends to infinity
the lower bound is superpolynomial along the whole sequence.
\end{theorem}

\subsection{Coding incidences without a spare part}

\begin{lemma}\label{lem:cycleclique}
If \(4\le d\le K\), \(m\ge100\sqrt{\ln d}\) is integral and
\(d2^{m(d-1)}+K-d\le N\), then
\[
 \log_2 s_{D_K}(L_{N,K})>
 \frac{md^{3/2}}6-\log_2\bigl(2(D_K-d+1)\bigr).
\]
\end{lemma}
\begin{proof}
Use one part for each vertex of \(K_d\), with one vertex of that
part for every assignment of \(m\)-bit labels to the \(d-1\)
incident edges. Add \(K-d\) singleton parts. Set to zero every
edge within a part and every edge touching an unused vertex.
For two active parts set inconsistent pairs to zero by testing
the one shared label. This is the compatibility construction
of \cite[\S9, p.~26]{OpenAI2026} and
Lemma~\ref{lem:compatibility-to-ordinary-clique}, with the following
change that permits \(K=d\).

Order the active parts in a directed cycle. On each consistent
edge between successive parts put the row variable of the
tail assignment. Put one on every remaining allowed edge.
Each undirected edge now carries at most one variable. Each
surviving clique chooses one assignment from each part.
The tests identify these choices with global edge labelings,
and each choice gives exactly one monomial of
\eqref{eq:hub-finite-network-polynomial}, with its original
coefficient. No ordering of the chosen vertices is counted.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\foreach \i/\x/\y in {1/0/2,2/4/2,3/4/0,4/0/0}
 \node[draw=ink,circle,inner sep=3pt,fill=white] (v\i) at (\x,\y) {\(\i\)};
\draw[rust,dashed] (v1)--(v3) (v2)--(v4);
\draw[thick,teal,->] (v1)--node[above]{\(X_{1,\sigma_1}\)}(v2);
\draw[thick,teal,->] (v2)--node[right]{\(X_{2,\sigma_2}\)}(v3);
\draw[thick,teal,->] (v3)--node[below]{\(X_{3,\sigma_3}\)}(v4);
\draw[thick,teal,->] (v4)--node[left]{\(X_{4,\sigma_4}\)}(v1);
\node[anchor=west,text width=6.9cm] at (6,1)
{One selected assignment per active part. All six pairs
test agreement. The two dashed edges carry only the test.
Each of the four other edges also supplies one weight.};
\end{tikzpicture}
\end{center}

The source cost \(s=s_{D_K}(L_{N,K})\) is at least two by
degree. Proposition~\ref{prop:drop-cost} bounds the target cost
by \((D_K-d+1)(s+2)\le2(D_K-d+1)s\). Apply
Proposition~\ref{prop:hub-complete-network-finite-bound}.
\end{proof}

For \(4\le K\le N/2\), take
\[
 d=\min\{K,\lfloor u/(256\sqrt{\ln u})\rfloor\},\qquad
 m=\left\lfloor\frac{\log_2(N/(2d))}{d-1}\right\rfloor .
\]
For \(N\) sufficiently large,
\(\log_2(2d)+d-1\le u/2\), so
\(m\ge u/(2(d-1))\ge100\sqrt{\ln d}\).
The active parts use at most \(N/2\) vertices. The loss is at
most \(2\log_2 K\), uniformly \(o(u\sqrt d)\). Indeed, if
\(K=d\) use \(K\le u\), and otherwise \(d\) tends to infinity
independently of \(K\). This proves \eqref{eq:bothends} on
the indicated range.

\subsection{An exact complement identity}

The edge factors on a subset and its complement are related
by the products around individual vertices. This is useful
also in characteristic two. For this paragraph work on \(n\)
vertices and put
\[
 E=X[[n]],\qquad R_i=\prod_{j\ne i}X_{\{i,j\}},\qquad
 A_i=X[[n]\setminus\{i\}].
\]
In particular \(A_iR_i=E\). If \(T=[n]\setminus S\), then
\begin{equation}\label{eq:cover-complement}
 X[S]\prod_{i\in T}R_i=E X[T],
 \qquad
 X[S]\prod_{i\in S}A_i=E^{|S|-1}X[T]\quad(|S|\ge1).
\end{equation}
In the first equality an edge of \(T\) appears twice, every
other edge once. In the second equality an edge of \(T\)
appears \(|S|\) times, every other edge \(|S|-1\) times.
Both are polynomial identities over \(\mathbb Z\).

Let \(L_{n+1,K}(X;Z)\) have the original \(n\) vertices with
their old variables and a new vertex \(*\) with incident
weights \(Z_i\). For \(2\le K\le n+1\), putting \(j=n+1-K\)
gives
\begin{align}
 V_{n,j}(X;(Y_iR_i)_i)&= E C_{n,j}(X;Y),\label{eq:cover-weighted}\\
 L_{n+1,K}(X;A)-L_{n+1,K}(X;0)
      &=E^{K-2} L_{n,j}(X). \label{eq:star-complement}
\end{align}
Indeed the difference selects precisely the cliques containing
\(*\). Their old vertices form \(S\) of size \(K-1\).
Thus the second identity uses just two evaluations of the
same polynomial, even in characteristic two.

\begin{lemma}[Removing a common monomial]\label{lem:removecommon}
Suppose \(P\) is homogeneous of polynomially bounded degree
in polynomially many variables in \(n\), and a fixed polynomial
number of substitutions into \(P\), followed by a fixed linear
combination, gives \(M Q\). Suppose the substitutions have
polynomial-size circuits, \(M\) is a monomial of polynomially
bounded degree, and \(Q\) is homogeneous of polynomially bounded
degree. Then
\[
 s_{\deg Q}(Q)+1\le n^{O(1)}(s_{\deg P}(P)+1).
\]
The bound is field independent if the indicated polynomial bounds
are. Here the number of substitutions, their circuits and the
linear combination are fixed independently of the approximating
source circuit.
\end{lemma}
\begin{proof}
Isolate the source degree at the gates by
Proposition~\ref{prop:homogeneous-components}. In all target variables make the
substitution \(X_i=1+z U_i\), with \(z\) formal, and perform
all computations modulo \(z^{e+1}\) for \(e=\deg Q\).
A gate on these arrays costs at most \((e+1)^2\) binary
operations. The factor \(M(1+zU)\) has constant term one.
Compute its inverse to order \(e\) by setting \(b_0=1\) and
\(b_j=-\sum_{i=1}^j M_i b_{j-i}\), where \(M_i\) is its
coefficient of \(z^i\). Multiply by that inverse and take
the coefficient of \(z^e\). At the desired point this recovers
\(Q(U)\) by homogeneity.

The inverse is fixed independently of the source polynomial.
Thus the entire map from its homogeneous coefficient space to
the degree-\(e\) coefficient space is linear, also on points
where the substituted polynomial is not divisible by \(M\).
The circuit construction realizes this map with the stated
overhead on a dense set in the source closure. This proves
the assertion without interpolation or division by a field
integer.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:all-cliques}]
When \(K>N/2\), take \(n=N-1\) and \(j=N-K\).
Then \(j\le n/2\). For \(j\ge4\), \eqref{eq:star-complement}
and Lemma~\ref{lem:removecommon} transfer the lower bound
at \((n,j)\) with a loss of at most \(C\log_2 N\) for an
absolute \(C\). Indeed all \(A_i\) and \(E^{K-2}\) together
use \(O(N^3)\) gates, and both degrees are \(O(N^2)\).
The change from \(\log_2 n\) to \(u\) costs at most an
absolute factor in the leading term.

To absorb every fixed polynomial loss uniformly, observe that
all \(\binom N2\) edge variables are active for \(2\le K\le N\).
A circuit of \(s\) binary operations uses at most \(s+1\)
distinct leaves in the part reaching its output. Depending
on at most \(s+1\) variables is a closed condition in the
coefficient space, a finite union of coordinate subspaces.
Consequently \(s_{D_K}(L_{N,K})\ge\binom N2-1\).
This handles \(j<4\) and \(K=2,3\) as well. If the leading
term is at least twice the loss, retain half of it.
Otherwise the active-variable bound supplies the desired estimate
after decreasing the absolute constant.

For \(C_{N,K}\) put every \(Y_i=1\) after isolating its degree.
For \(V_{N,K}\) this specialization gives \(L_{N,N-K}\).
The highest component with \(X_{ij}=1-E_{ij}\) is
\((-1)^{D_{N-K}}V_{N,K}(E,Y)\). The same polynomial-loss
argument applies, using the dependence on every edge variable
in the specified ranges.

For bounded minimum, enumerate the smaller side of the
partition and form the corresponding monomial, using at most
\(O(N^2)\) operations per term. Conversely an unbounded minimum
has a subsequence tending to infinity. The exponent in
\eqref{eq:bothends} divided by \(u\) then tends to infinity.
An exact circuit is allowed in the component model, proving both
criteria.
\end{proof}

The comparison also extends the stronger characteristic-dependent
bound of Theorem~\ref{thm:quasipolynomial-clique-bound}.
For some integer \(A_\chi\) and all sufficiently large \(N\)
in characteristic \(\chi\), the logarithmic lower bound
\(\Omega((\log N)^2/(\log\log N)^2)\) holds whenever
\(\min(K,N-K)\ge\lceil(\log_2 N)^{A_\chi}\rceil\).
Indeed, in the first half of the range the proof there uses
at most \(N/2\) vertices for all nonsingleton parts and the
anchor, after increasing the threshold. Additional singleton
parts realize every larger \(K\le N/2\). In the second half
use \eqref{eq:star-complement} and note that
\(\log_2(N-1)\le\log_2 N\). All overheads above have logarithm
\(O(\log N)\), so the conclusion applies to the weighted and
cover forms as well.

\begin{corollary}[Complexity of multiples]\label{cor:clique-multiples}
Let \(2\le K\le N-2\). For any of \(L_{N,K},C_{N,K},V_{N,K}\)
or the symbolic general vertex-cover polynomial, ask for a
\emph{nonzero multiple} of polynomial circuit size, allowing
arbitrary degree and extra variables. Require the multiplicity
of the indicated factor to be nonzero in the field. Along a
sequence such multiples exist precisely when
\(\min(K,N-K)\) is bounded. The answer is the same for full
coefficient border size, and also for component border size of
homogeneous multiples of polynomial degree in the first three
cases. In characteristic zero there is no multiplicity restriction.
\end{corollary}
\begin{proof}
First check irreducibility over the algebraic closure. In a product
giving a multiaffine polynomial each active variable belongs to
just one factor, since degrees in that variable add. Thus monomial
supports form a Cartesian product with no cancellation.

For \(L_{N,K}\) with \(K\ge3\), suppose two edges at a vertex \(i\)
belonged to different factors. Choose a \(K\)-set containing both
edges and another omitting \(i\). Take the first factor's monomial
from the first set and all remaining factors' monomials from the
second. The resulting degree at vertex \(i\) is strictly between
\(0\) and \(K-1\), which is impossible. All stars therefore belong
to one factor, and \(L_{N,2}\) is linear.

For \(C\) and \(V\), every term has \(Y\)-degree \(K\) and every
\(K\)-set occurs. All the \(Y_i\) must belong to one factor,
since otherwise exchanging two vertices changes the number
of chosen variables in one factor, which is fixed by homogeneity
in \(Y\). The factor without \(Y\)-variables must be a monomial:
each \(Y\)-choice has only one edge monomial as coefficient.
No edge belongs to every
clique or to every complement, so that monomial is constant.
The change \(X=1-E\) is an affine automorphism preserving
multiplicities. At all coefficients it and its inverse cost at most
\(\binom N2\) extra gates, also in closure.

If the smaller side is bounded, use the polynomial itself. Otherwise
pass to a subsequence where that side diverges. By
Theorem~\ref{thm:multiple-transfer} of Chapter~I, a polynomial-size
multiple would give polynomial component border size for the
homogeneous factor, since its degree is \(O(N^2)\).
This contradicts \eqref{eq:bothends}. In fact for the first three
families the logarithmic loss from a full border multiple to the
factor is only \(O(\log N)\), independent of the multiplier's degree.
\end{proof}

\paragraph{When both sides have polynomial growth.}
In characteristic \(p>0\), fix a field \(\mathbb F\) and a power \(Q\) of \(p\).
For any one of the four families \(F_N\) in
Corollary~\ref{cor:clique-multiples}, suppose
\(\min(K,N-K)\ge N^\eta\) eventually, with fixed \(\eta>0\).
The following three conditions are equivalent.
\begin{enumerate}
\item Some nonzero multiples of \(F_N\) with multiplicity
\(Qv_N\), \(p\nmid v_N\), have polynomial full border size.
\item The family \((\HC_s^Q)_s\) has polynomial full border size.
\item Every family in \(\VNP(\mathbb F)\), raised to \(Q\),
has polynomial full border size.
\end{enumerate}
Indeed Theorem~\ref{thm:multiple-transfer} recovers \(F_N^Q\).
Undo the affine change if present and put the vertex weights
at one. If the edge product is on the larger side, use
\eqref{eq:star-complement} raised to \(Q\) and
Lemma~\ref{lem:removecommon}, with
Proposition~\ref{prop:approximation-maps}. This leaves the
\(Q\)-th power of clique on the smaller side.

For each large \(s\) take \(N=\lceil s^b\rceil\) with
\(b>\max(3,1/\eta)\). Use \(s\) parts labelled by arcs
\((i,j)\), \(i\ne j\), on \([s]\), with \(i=1\) at the first part.
Forbid repeated tails and mismatches between a head and the
next tail in cyclic order. Put the arc variable of each
part on its edge to the next part, as in
Lemma~\ref{lem:cycleclique}. Fill the remaining places by
singleton parts, giving other allowed edges weight one.
This fits since \(s^3+N/2\le N-1\). Zero within-part,
forbidden and unused edges leave one clique per cycle with
rotation fixed. This projects the power onto \(\HC_s^Q\).
Valiant's projection theorem
\cite[Theorem~3, p.~255]{Valiant1979Primary} gives the third
condition since projection commutes with powering.
Each \(F_N\) is in \(\VNP\) by summing over vertex bits,
testing their count by the elementary symmetric recurrence
with absent and present weights \(1-x_i,x_i\), and choosing the
local factors by these bits. Thus \(F_N^Q\) itself supplies
the multiple.

\paragraph{Lower bounds for powers under two geometric hypotheses.}
In two cases we can rule out small powers directly. The
information needed in the counting arguments survives the power.
For the first argument it consists of specified coefficients,
for the second of values at indicator inputs. Neither argument
takes a root of a circuit output.

Fix a prime \(p\). Consider the hypotheses
\begin{description}
\item[\(\mathrm E\)] The class \(\mathcal X_p\) of
Section~\ref{sec:observable-entropy} admits a family of fixed-degree
graphs of unbounded orders with a uniform squared-distance
Poincar\'e bound, as in Lemma~\ref{lem:port-compression-extension}.
\item[\(\mathrm C\)] Prices over \(\overline{\mathbb F}_p\)
have contracting parameters in the sense of
Section~\ref{sec:flat-contracting-alternative}.
\end{description}
Let \(G_m=\HC_m\), or \(G_m=\PER_m\) if \(p\ne2\).
Under either indicated hypothesis, there are \(c,\delta>0\)
such that over every field of characteristic \(p\), for all
sufficiently large \(m\) and every \(p\)-power \(Q\le m^\delta\),
\[\tag{VII.80a}\label{eq:powered-clocks}
 \log_2(1+B_{mQ}(G_m^Q))\ \ge\
 \begin{cases}
 c\,m^\delta&\text{under \(\mathrm E\)},\\[2pt]
 c\,(\log_2m)^2/\log_2\log_2m&\text{under \(\mathrm C\)} .
 \end{cases}
\]
The same conclusion holds, with a possibly smaller \(c\), for the
logarithm of one plus the full border cost of any nonzero
multiple of \(G_m\) whose
multiplicity has characteristic part \(Q\).
Indeed \(G_m\) is irreducible by the proof of
Corollary~\ref{cor:orbit-multiples}, and
Theorem~\ref{thm:multiple-transfer} loses only \(O(\log m)\)
in this logarithm. The two hypotheses are separate sufficient
conditions. We do not know that they cover every prime.

\begin{proof}[Proof under \(\mathrm E\)]
We adapt the signed counting argument
\cite[Theorem~12.2, Lemma~16.2 and \S19]{OpenAICircuit2026}.
In \eqref{eq:signed-universal-polynomial} write
\(Z(x)=\prod_i Z_{i,x_i}\). The integer coefficient
\(U_n^*(x)\) reduces to the prime field. Hence
\[
            (P_n^*)^Q=\sum_x U_n^*(x)\, Z(x)^Q
                         \qquad\text{in characteristic }p.
\]
Use \(n\) for the processor input length as before, but
\(d=nQ\) for the parse degree. We claim that for some
\(b,\sigma>0\),
\[
 B_d((P_n^*)^Q)>2^{n^\sigma}\qquad
                   (Q\le n^{b/2},\ n\text{ sufficiently large}).
\]

Take \(b\) from Theorem~\ref{thm:two-clock-realization}, then
\(\rho>0\) sufficiently small and \(0<\sigma<\rho\).
Keep \(R,w,T_-,T_+\) and \(M\) of
Section~\ref{sec:boundary-counting-contradiction} at length \(n\).
If the claim fails, pad the variable list to \(2d\) and apply
Lemmas~\ref{lem:full-parse-table} and~\ref{lem:original-windowed-boundary}
at degree \(d\) and budget \(\lfloor 2^{n^\sigma}\rfloor\).
Use the integral lift of the target with \(U_n^*(x)\)
in the slot \(Z(x)^Q\) and zeros elsewhere. In the contraction
\(F_D\) read exactly these slots in place of \(Z(x)\).
The processor tensor has not changed. Its contraction at the
target therefore still gives \(Z(D)\) modulo \(p\).
The parameter degree bound is now \(L=R(2d-1)\).

In Lemma~\ref{lem:parse-coefficient-count} use \(2d-1\)
records per tree. At a processor with linked bits \(x\), require
\(Q\) occurrences of each \(Z_{i,x_i}\) and no other leaves.
Count labels in an array without assigning distinct names
to the \(Q\) equal occurrences. Each ordered parse is counted
once. The time is \(O(Rd\operatorname{poly}(w))+M^{O(1)}\),
within \(T_+=\lceil Rn^{1+b}\rceil\) since
\(d\le n^{1+b/2}\) and the fixed polynomial in \(w\)
is \(o(n^{b/2})\) for small enough \(\rho\).
Still \(\log L=O(w)\) and \(d\) is polynomial in \(M\).
The matrix advice, indices and parameter counts occupy
\(M^{O(1)}=o(R)\) bits. Thus \eqref{eq:parse-residue-action}
holds with the new \(L\), and the program
\eqref{eq:column-sum-program} fits the smaller clock by the
same compression. Summing against \(\Omega\) again gives
\(\Omega(H_*)=0\) at the chosen nonzero coordinate.

The formula projections after \eqref{eq:expansion-signed-border-bound}
send \(G_m\) to \(P_n^*\) with
\(n=\lfloor(m/A)^{1/B}\rfloor\) and fixed \(A,B\).
They commute with powering. Proposition~\ref{prop:drop-cost}
costs at most \((m-n)Q+1\) evaluations.
Choose \(0<\delta<\min\{b/(2B),\sigma/B\}\).
Then \(Q\le m^\delta\) is in range and this polynomial loss
is absorbed in \eqref{eq:powered-clocks}.
\end{proof}

\begin{proof}[Proof under \(\mathrm C\)]
Use the low-degree evaluator of
\cite[Lemmas~K.2--K.3 and Theorem~N.5]{Anthropic2026} in the
form of Propositions~\ref{prop:bounded-degree-evaluation}
and~\ref{prop:circuit-to-accelerator}. By
Proposition~\ref{prop:approximation-maps} and
Lemma~\ref{lem:laurent-circuit-constant-descent}, a component
approximation gives a full Laurent approximation to \(G_m^Q\)
over \(K=\overline{\mathbb F}_p\), with at most a polynomial
factor in \(mQ\) on the size plus one.

Take \(v=\lfloor m^{1/B_0}\rfloor\) and \(N=v^{H-32}+1\)
as in Section~\ref{sec:universal-polynomial-accelerators}.
Choose \(\delta<1/B_0\), so \(Q\le v\) eventually.
In the projection of \(G_m\) to \(\Phi_{t,N}(X)\) replace
every scalar entry \(a\) by its unique \(Q\)-th root in \(K\)
and leave variable entries unchanged. Applied to the powered
approximation this gives
\[
 G_m^Q+\epsilon E
 \ \longmapsto\
 \Phi_{t,N}\bigl((X_{j,\tau}^{Q})_{j,\tau}\bigr)+\epsilon E',
 \qquad E'\in K[\epsilon][X].
\]
Indeed the coefficients of \(G_m\) are in the prime field.
Only projection constants were changed. In particular the
weights in the resulting word polynomial are the original ones.

Retain degrees through \(d=QN\le v^{H-23}\).
At the indicator of each plain input the constant coefficient
in \(\epsilon\) is still \(\operatorname{sum}(z)\) by
\eqref{eq:actual-universal-polynomial-value}. The number of
input positions is still \(N\). If the full Laurent circuit
has gate count in the range excluded
in Theorem~\ref{thm:contracting-circuit-bound}, the linear
time factors in \eqref{eq:low-degree-evaluator-time} are at
most \(v\), so the time is at most \(7v^{H-22}\le v^{H-16}\).
The code bound \(v+2(d+1)\) fits the same allowance and the
constant trie and name bounds are unchanged. This gives
the forbidden approximate accelerator of
Theorem~\ref{thm:approximate-accelerator-exclusion}.
The logarithmic losses for the circuit conventions and
full approximation are \(O(\log m)\), proving the claim.
\end{proof}

For the four families of Corollary~\ref{cor:clique-multiples} put
\[
  k=\min(K,N-K),\qquad
  m=\min\{k,\lfloor(N/2)^{1/3}\rfloor\}.
\]
Suppose a nonzero multiple has full border cost \(s\) and its
multiplicity has characteristic part \(Q\le m^\delta\).
The arc projection above now fits since
\(m^3+k-m\le N-1\). The reduction to the smaller side following
Corollary~\ref{cor:clique-multiples} therefore gives
\[
 1+B_{mQ}(\HC_m^Q)\le N^{O(1)}(1+s).
\]
Here the degree costs, including those for removing a common
monomial, are polynomial in \(N\) since \(Q\le m^\delta\).
Every edge is active in the multiple, so \(1+s\ge\binom N2\)
by the closed coordinate-subspace argument of Chapter~I.
Consequently \eqref{eq:powered-clocks} holds for
\(\log_2(1+s)\) itself after decreasing \(c\), for all large \(m\).
In particular both conclusions exclude polynomial cost when
\(k\ge N^\eta\) for fixed \(\eta>0\).
Section~\ref{sec:power-lower} gives a lower bound in every
characteristic for a smaller range of \(Q\), allowing also
polylogarithmic \(k\).

\subsection{The same circuit exponent for choosing and omitting \texorpdfstring{\(k\)}{k} vertices}
\label{sec:clique-exponent}

For fixed \(k\), a polynomial loss can change the exponent.
In \(f_{k,m}\) edges carry labels and vertices carry variables.
Zhou's clique \emph{coefficient} tensor reverses these roles
\cite[Definition~2.36, (13), pp.~42--43 and (48), p.~136]{HuanyiZhouSpectral2026}.
Its polynomial is the homomorphism form of Austrin, Kaski and
Kubjas \cite[(3.14), p.~17]{AKK2022} for the complete \(r\)-uniform hypergraph,
\[
 P_{k,r}(q)=
 \sum_{a\in[q]^k}\ \prod_{I\in\binom{[k]}r} Z_{I,a|_I}
 \qquad(2\le r<k).
\]
Here \(a|_I\) lists entries in increasing order of positions.
In their tensor network model the cost is
\(\Omega(q^{\lceil 2k/3\rceil})\) for \(r=2\) and \(\Omega(q^k)\)
for \(r\ge3\) \cite[Theorem~1.2(1), p.~7]{AKK2022}.
We count binary operations \(s(F)\) in unrestricted arithmetic circuits
over \(\mathbb F\) and set
\[
 \alpha_{k,r}=\limsup_{q\to\infty}
              \frac{\log s(P_{k,r}(q))}{\log q}.
\]
This is Zhou's \(\Gamma^C_{\mathbb F}((K_k^{(r)})^\vee)\).
Kronecker powers replace \(q\) by \(q^l\) up to reindexing.
Zero padding gives every intermediate alphabet, so powers of any
fixed base \(q\ge2\) give the same limsup
\cite[Definition~2.16, p.~25, Proposition~2.37, p.~42]{HuanyiZhouSpectral2026}.

\begin{theorem}[Fixed distance from either end]\label{thm:both-exponents}
Fix \(k\ge3\) and any field. For each of the polynomials
\(L_{N,K},C_{N,K},V_{N,K}\) and \(V_{N,K}(1-E,Y)\), at
\(K=k\) and at \(K=N-k\), the exact circuit size has logarithmic
exponent \(\alpha_{k,2}\), with a limsup as above. Their lower
limits also agree with the corresponding lower limit for \(P_{k,2}\).
In particular, at distance three the exponent is \(9/4\).

For every \(2\le r<k\),
\begin{equation}\label{eq:dual-vs-format}
 \alpha_{k,r}\ \ge\
 \max\left\{r,\ \gamma^{\rm GT}_k(\mathbb F)\right\}
 \ \ge\ \max\left\{r,\ \frac{\Gamma^C_{\mathbb F}(K_k)}{k-1}\right\}
 \ \ge\ \max\left\{r,\ \frac{b_k}{k-1}\right\}.
\end{equation}
Here \(\gamma^{\rm GT}_k\) is the worst circuit exponent of a
\(k\)-vertex graph tensor, normalized by the largest local
dimension, and \(b_k=\sqrt{k\lceil k/3\rceil(k-\lceil k/3\rceil)/2}\).
The estimate through graph tensors gives \((1/3+o(1))\sqrt k\).
Theorem~\ref{thm:edge-exterior} gives a direct bound of at least \(\sqrt{k}/2\).
\end{theorem}

Zhou's Theorem~7.12 \cite[pp.~138--139]{HuanyiZhouSpectral2026}
gives \(9/4\) for the triangle and the uniform lower bounds \(r\)
and, for graphs, \(9/4\). His question on pp.~148--149 asks whether
\(\alpha_{k,r}=o(k)\) for fixed \(r\). The lower bound here leaves
that question open.

\paragraph{Proof outline.}
A small clique encodes the pair tables by taking vertices in
distinct parts. For the converse use sorted labels, so there is
no division by \(k!\). To compute a large clique we instead sort
the omitted vertices. Their first differing bits put them in
disjoint classes. Every factor in the complementary product then
depends on at most two omissions, and all values of each pair
table can be formed in quadratic size. The reverse reduction uses
only a fixed number of coefficients of a power series. Finally,
encoding all incident labels at a vertex proves the graph comparison.

\begin{proof}
\emph{Small cliques.}
Set all within-part variables to zero in \(L_{kq,k}\) on \(k\)
parts of size \(q\), and use independent pair tables between parts.
This gives \(P_{k,2}(q)\). Conversely take \(P_{k,2}(N)\) and
replace \(Z_{\{i,j\},(u,v)}\), for \(i<j\), by \(X_{uv}\) if
\(u<v\), and by zero otherwise. Each \(k\)-set contributes just
once, including in characteristics dividing \(k!\). Thus
\begin{equation}\label{eq:clique-sandwich}
 s(P_{k,2}(\lfloor N/k\rfloor))\le s(L_{N,k})\le s(P_{k,2}(N)).
\end{equation}
Unused vertices in the first projection have all incident edges
zero. An extra factor depending on just the selected label in one
part can be multiplied into any one incident table. Doing this
for all parts costs \(O_k(N^2)\).

\emph{Partitioning the omissions.}
Represent \(1,\ldots,N\) by distinct binary words of equal length
\(b=\lceil\log_2(N+1)\rceil\), in order. For an increasing list
\(a_1<\cdots<a_k\), record the first differing bit \(h_i\) of
\(a_i,a_{i+1}\) from the left. Let \(D=\{h_i:1\le i<k\}\).
Also record \(a_i|_D\) for every \(i\). There are at most
\(b^{k-1}2^{k(k-1)}\) records. The restricted words are distinct.
Indeed for \(i<j\) the first bit distinguishing \(a_i,a_j\)
is the minimum of \(h_i,\ldots,h_{j-1}\), since words sharing
a prefix form an interval.

For a proposed record with distinct words let \(G_i\) consist
of all vertices having the prescribed restriction for position \(i\).
Put the remaining vertices in \(G_0\). The \(G_i\) are disjoint.
Require membership in \(G_i\) and enforce both the order and
the specified first differences on adjacent pairs by zero entries
in their tables. This selects exactly the tuples with the given
record. Every set of omissions occurs for a unique record.

\emph{Constructing the tables.}
Omit \(a_i\) from \(G_i\) for \(i\ge1\). Edges within \(G_0\)
give a scalar. The edges within \(G_i\) and from there to \(G_0\)
give a unary table at \(i\). These entries are the products left
after removing one vertex. For example, orient each internal edge
by the order of its endpoints and group the factors in a square
array, with ones off the strict upper triangle. Excluding one row
and the same column does exactly what is required. Edges between
two nonzero classes give a pair table on \(G_i\times G_j\)
whose entry at \(a_i,a_j\) is the product outside their row and
column. The following construction works for both kinds of arrays.

\begin{center}
\begin{tikzpicture}[x=0.46cm,y=0.46cm,font=\small]
\foreach \x/\y/\w/\h in {0/0/4/2,5/0/3/2,0/3/4/3,5/3/3/3}{
 \fill[teal!12] (\x,\y) rectangle ++(\w,\h);}
\fill[rust!15] (0,2) rectangle (8,3);
\fill[rust!15] (4,0) rectangle (5,6);
\draw[ink,thin,step=1] (0,0) grid (8,6);
\foreach \x/\y/\u/\v in {0/0/3.6/1.6,8/0/5.4/1.6,0/6/3.6/3.4,8/6/5.4/3.4}{
 \draw[teal,thick,->,>=stealth] (\x,\y)--(\u,\v);}
\node[rust,anchor=east] at (0,2.5) {\(a_i\)};
\node[rust,anchor=south] at (4.5,6) {\(a_j\)};
\node[anchor=west,text width=8cm] at (10.4,3) {Each retained edge occurs in exactly one of the four corner rectangles.
The entry for the two omitted vertices is the product of those four values.
A rectangle of zero height or width contributes one.};
\end{tikzpicture}
\end{center}

All corner products for one orientation are computed by taking
prefix products in rows and then prefix products down columns.
Reverse either or both orders for the other three orientations.
This uses a constant number of operations per cell, without ever
cancelling a variable. It also computes products against \(G_0\)
by suppressing just a row. Vertex factors on the omitted set are
unary. On its complement they are products with one deletion per
class, obtained by prefix and suffix products, and a scalar on
\(G_0\). Therefore one call to \(P_{k,2}(N)\) per record plus
\(O_k(N^2)\) operations per record suffices for all the upper
bounds. For \(V_{N,N-k}\) use that partition for the \(k\)-set
carrying the edge product, with pair entries \(X_{a_i,a_j}\)
and the unary factors on its complement. The affine change
\(X=1-E\) costs \(O(N^2)\) either way.

\emph{Recovering a small clique.}
All the upper bounds just obtained are
\(O_k((1+\log N)^{k-1}s(P_{k,2}(N)))\), since every entry
variable occurs. Putting \(Y_i=1\) reduces each lower bound to
one of the two unweighted cases. To recover \(L_{n,k}\) from
\(L_{n+1,n+1-k}\), apply \eqref{eq:star-complement} with
\(X=1+zU\) modulo \(z^{D_k+1}\). The edge product \(E\) and
all incident products \(R_i\) cost \(O_k(n^2)\) operations
in total. Each has constant term one, so compute \(A_i=E/R_i\)
in these arrays by the recurrence of Lemma~\ref{lem:removecommon}.
Compute the inverse of \(E^{n-1-k}\) by the same recurrence and
binary powering. After multiplying the difference of the two
evaluations by this inverse, take coefficient \(D_k\). We get
\[
 s(L_{n,k})\le O_k\bigl(n^2+s(L_{n+1,n+1-k})\bigr).
\]
The cost of each simulated gate depends only on \(k\) because
the given circuit computes the whole polynomial. The large clique
already uses \(\binom{n+1}2\) variables. This absorbs the quadratic
term. Together with \eqref{eq:clique-sandwich} the bounds prove
both limit assertions, since \(\lfloor(N-1)/k\rfloor\) visits
every sufficiently large integer and its logarithm is asymptotic
to \(\log N\). For \(k=3\) use the triangle case of Zhou's
Theorem~7.12 cited above.

\emph{Allowing every graph tensor.}
Use the convention of \cite[Definitions~2.23 and 3.26,
pp.~32--33 and 63]{HuanyiZhouSpectral2026}.
A graph tensor has a label on each edge. At each vertex the
variable index is the tuple of incident labels. Suppose the
largest tuple alphabet has size at most \(q\). Encode each local
tuple in \([q]\). In \(P_{k,r}(q)\) set a table entry to zero if
a code is invalid or two visible tuples disagree on a shared edge.
Every pair is tested. For each \(i\) use the cyclic interval of
\(r\) successive vertices starting at \(i\) to supply the variable
at \(i\) when the tests pass. These \(k\) intervals are distinct
since \(r<k\). Give every other valid entry value one. Global
edge labelings correspond one-to-one to surviving tuples, also
when some vertices are isolated.

The same projection works for every Kronecker power with the
alphabet raised to the same power. Dividing by the logarithm
of that alphabet and taking the supremum proves the graph term
in \eqref{eq:dual-vs-format}. The term \(r\) follows from the
\(q^r\) active variables in a single table. For the next inequality
take the complete graph with common edge dimension \(q\), whose
tuple alphabet has size \(q^{k-1}\). For the last apply
\cite[Corollary~6.24, p.~121]{HuanyiZhouSpectral2026}.
\end{proof}

For comparison, \eqref{eq:finite-cut-all} gives a finite
degree-component estimate at both ends. With \(t=\min(K,N-K)\)
tending to infinity and \(t=o(u/\sqrt{\ln u})\), take \(d=t\)
and \(m=\lfloor\log_2(N/(2t))/(t-1)\rfloor\) at the small end
(with \(N-1\) for a complement). Then \(m\sim u/t\),
\(W(P)=o(m)\) and \(b_t\sim t^{3/2}/3\). All degree extractions
and monomial removals together cost \(O(u)\) in logarithms.
The resulting leading coefficient on \(u\sqrt t\) is \(1/3\).
For fixed \(t=k\ge4\) at the small end of ordinary clique one
can instead use \(m=\lfloor\log_2(N/k)/(k-1)\rfloor\), giving
\(b_k u/(k-1)-O_k(\sqrt u)\).
Section~\ref{sec:edge-exterior} improves the leading terms by
changing both the tensor and the gate decomposition.

\subsection{The cost of a multiple at either endpoint}
\label{sec:end-jets}

A direct use of Theorem~\ref{thm:multiple-transfer} for a large
clique charges the degree \(\binom{N-k}{2}\). Instead mark a
cycle of length \(2k\). Only two choices survive at degree zero
in the marked edges, and we need to follow at most \(2k\) roots.
This gives a comparison uniform even when \(k\) grows.

Let \(N\ge2k,\ k\ge3\), and write \(S\) for the \(k\)-set
and \(T\) for its complement. Take \(F=L_{N,K},C_{N,K}\)
or \(V_{N,K}\) for \(K=k\) or \(N-k\). Thus the edge product
is \(X[S]\) or \(X[T]\), and the vertex product is \(1,Y[S]\)
or \(Y[T]\). The same comparison holds after \(X_{ij}=1-E_{ij}\).
Use \(Q=1\) in characteristic zero and any power \(Q\) of \(p\),
including one, in characteristic \(p>0\). Write \(\mu_Q(F)\)
for the minimum of \(B_{\rm all}(G)\) over nonzero multiples in
which \(F\) has multiplicity \(Qv\) with \(v\) invertible in the
field. Extra variables and arbitrary degrees are allowed. Put
\[
 R_Q(F)=
 \begin{cases}
 B_{\rm all}(L_{N,k}^Q)&\text{for \(X[S]\) without vertex weights},\\
 B_{\rm all}(C_{N,k}^Q)&\text{otherwise}.
 \end{cases}
\]
When \(N=2k\) either assignment of the sides works.

\begin{theorem}[Uniform and fixed-distance bounds for multiples]\label{thm:fixed-multiple}
With absolute constants and \(\ell(u)=\lceil\log_2(u+1)\rceil\),
\begin{equation}\label{eq:multiple-sandwich}
 \mu_Q(F)\le O(R_Q(F)),\qquad
 R_Q(F)\le O\bigl(k^4Q^2\ell(Q)\,\mu_Q(F)\bigr).
\end{equation}
The first bound uses just a monomial times \(F^Q\) in the
\(X,Y\) coordinates. In particular for fixed \(k,Q\), writing
\(B_{k,Q}(q)=B_{\rm all}(P_{k,2}(q)^Q)\),
\[
 \mu_Q(F)=\Theta_{k,Q}(B_{k,Q}(N)),\qquad
 \mu_Q(F)\le B_{\rm all}(F^Q)
 \le O_{k,Q}\bigl((1+\log N)^{k-1}B_{k,Q}(N)\bigr).
\]
For \(Q=1\) the lower limit of these logarithmic exponents
is at least \(b_k/(k-1)\) for \(k\ge4\), and at \(k=3\)
the limit is \(9/4\).
\end{theorem}

\paragraph{Recovering coefficients along a path.}
Let \(F(U,V)\) be irreducible. Suppose \(D(y)=F(yU,V)\)
has degree \(r>0\) in \(y\), \(D_y\ne0\) and \(D(0)\ne0\)
has circuit size \(A\). Let \(W(w)\) be a polynomial path
of inputs with constant centre \(W(0)\), and let \(H(w)\)
be a polynomial. Their coefficients may involve new variables.
Suppose both can be evaluated together at any scalar \(w\)
in size \(B\). For \(s=\mu_Q(F)\) and \(0\le h\le4\deg(F)Q\),
\begin{equation}\label{eq:jet-recovery}
 B_{\rm all}\bigl([w^h] H(w)F(W(w))^Q\bigr)
 \le O\bigl((h+1)(A+B+rQ\ell(Q)(s+1))\bigr).
\end{equation}
For fixed \(r,Q,h\) this also recovers the whole Taylor polynomial
through \(h\) at any centre in \(O_{r,Q,h}(1+A+s)\) operations
in full border. Use \(W=a+wX,\ H=1+w+\cdots+w^h\) if \(h\) is in range.
For larger \(h\) stop at the degree of \(F^Q\).

Indeed use the scaling of \(U\) in place of the translation in
Theorem~\ref{thm:multiple-transfer}. It is an automorphism after
adjoining \(y,y^{-1}\). The prime \(D\) survives over the
rational function field in the original variables by its positive
degree and nonzero constant term. The same separability and
cofactor tests hold. At a generic centre the \(r\) nonzero
powered branches \(\sigma_i(w)\) along the path give
\[
 F(W(w))^Q=F(0,W_V(w))^Q
                    \prod_{i=1}^r (1-\sigma_i(w)^{-1}).
\]
This is the factorization normalized at \(y=0\) and evaluated
at one. A simple constant root still lifts uniquely over the
polynomial ring in the new variables, since its initial derivative
is a nonzero scalar.

Apply \eqref{eq:displaced-error} with the Fourier calculation
of Chapter~I in the degree of \(w\), stopping at \(h\).
If \(h<Q\) use the initial constant roots at zero displacement.
Otherwise retain orders through \(\min(h,2^jQ-1)\) at step \(j\)
until reaching \(h\). Apply the transform in the path parameter alone. On each grid compute the path once per
point for all branches. Each point then costs
\(O(B+rQ\ell(Q)(1+s))\), since \(\ell(h)=O(1+s)\).
On the final grid also compute \(H\), the normalizing power
and the inverses of the branches to order \(h\) by the unit
recurrence. This adds \(O(A+r(s+1))\) per point.
All grid lengths sum to \(O(h+1)\). The transforms are absorbed
as before. Take the same successive limits and then specialize
the centre by adding a constant vector to the path and letting
it go to zero. This last map is polynomial on coefficients
and the extra additions cost \(O(s+1)\) per point on active
variables. This proves \eqref{eq:jet-recovery}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed-multiple}]
Every edge variable remains active in each nonzero multiple,
by additivity of individual degrees. Hence \(N^2=O(s)\)
by closedness of the union of coordinate subspaces. This
also pays for changing between \(X\) and \(1-E\) in either
direction. Work in \(X\).

\emph{The multiplier.}
In \(C_{N,k}\) substitute for each vertex weight \(i\) the
product of the following applicable factors. Include \(A_i\)
from \eqref{eq:cover-complement} if \(X[T]\) is required.
For \(Y[S]\) include \(Y_i\), and for \(Y[T]\) include
\(\prod_{j\ne i}Y_j\). The result is \(MF\) with a common
factor \(E^{k-1}\) for \(X[T]\), and \(Y[[N]]^{k-1}\) for
\(Y[T]\), where \(E=X[[N]]\). All entries together cost
\(O(N^2)\) by the four corner products and unary deletions
above. Use this substitution in \(C_{N,k}^Q\). No variable
divides \(F\), so \((MF)^Q\) has multiplicity exactly \(Q\).
In the unweighted small case take \(L_{N,k}^Q\) directly.
The active edges absorb the substitution cost in each case.

\emph{Small edge product.}
Without vertex weights Theorem~\ref{thm:multiple-transfer}
gives the second bound directly since \(D_k=\binom k2\).
With vertex weights fix a \(k\)-set \(A_0\) and mark as \(U\)
the vertex variables outside \(A_0\) for \(Y[S]\), inside
\(A_0\) for \(Y[T]\). Their degree is \(|S\setminus A_0|\).
Thus \(r=k\), degrees zero and one occur, and degree zero
leaves one term. Put \(X(w)=1+wX,\ W_i=1+wY_i\).
Use \(W_i\) for weights on \(S\). For weights on \(T\)
use \(1/W_i\) and multiply the powered output by
\((\prod_i W_i)^Q\). At \(h=Q(D_k+k)\) the coefficient in
both cases gives \(C_{N,k}^Q\) by homogeneity.

\emph{Large edge product.}
Mark the edges of a cycle on \(2k\) vertices. To avoid them
all, the \(N-k\) vertices of \(T\) must include all outsiders
and \(k\) independent vertices of the cycle. Every gap on
the cycle must then contain one omitted vertex. Thus \(D(0)\)
has two terms. Moving one selected cycle vertex to its next
neighbour gives exactly one marked edge, so \(D_y\ne0\).
Here \(r\le2k\) and \(A=O(N^2)\), even with weights.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \cx/\verts/\powerlabel in {0/{0,2,4,6}/0,4/{1,3,5,7}/0,8/{1,2,4,6}/1}{
 \begin{scope}[shift={(\cx,0)}]
 \draw[ink] (90:.8) \foreach \i in {1,...,7}{--({90-45*\i}:.8)}--cycle;
 \foreach \i in {0,...,7}{\draw[ink,fill=white] ({90-45*\i}:.8) circle (2.6pt);}
 \foreach \i in \verts{\fill[teal] ({90-45*\i}:.8) circle (2.8pt);}
 \ifnum\powerlabel=1 \draw[rust,very thick] (45:.8)--(0:.8);\fi
 \node at (0,-1.15) {degree \(\powerlabel\)};
 \end{scope}}
\end{tikzpicture}

\small For \(k=4\), dots in teal belong to \(T\). The first two
choices give the normalizer. The last gives a nonzero derivative
in every characteristic. All vertices off the cycle belong to \(T\).
\end{center}

We must recover weights on \(S\) even from an unweighted input.
Order \(k+1\) distinguished vertices. Partition the \(k\)-sets
by the first of these they omit. If this vertex is \(*\),
let \(J\) be its \(j\) predecessors. On the other \(n=N-1\)
vertices set
\[
 X(w)=1+wX,\qquad
 W_i=1+w^{1+\one_{i\in J}}Y_i,\qquad Z_i=A_i(X(w))/W_i .
\]
Set original vertex weights to one. In the two calls of
\eqref{eq:star-complement} use the stars \(Z\) and zero.
Multiplying the difference of the powered calls by
\((\prod_i W_i)^Q/E(X(w))^{Q(N-k-2)}\) gives
\[
 \left(\sum_{|S|=k,\ *\notin S}
              X(w)[S]\prod_{i\in S}W_i\right)^Q.
\]
Indeed the star denominators involve exactly the old vertices
outside \(S\). At \(h=Q(D_k+k+j)\) only \(S\) containing
\(J\) contribute, each with its full weight. Summing over
the \(k+1\) choices of \(*\) gives \(C_{N,k}^Q\) by additivity.

All path divisions above mean polynomial inverses through degree
\(h\), with initial value one. At any scalar argument the
reciprocal polynomials cost \(O(\ell(h))\) per inversion by
the squaring recurrence. Compute the \(A_i\)'s by corner products
and the common powers by binary powering. Thus
\(B=O(N^2+N\ell(h)+\log(NQ))\). In both constructions
\(h=O(Qk^2)\) and \(h\le4\deg(F)Q\).
Equation~\eqref{eq:jet-recovery} costs
\(O(k^3Q^2\ell(Q)s)\) per call. This proves the uniform bounds.

\emph{Fixed distance.}
Both small polynomials project onto \(P_{k,2}(\lfloor N/k\rfloor)\).
Conversely use sorted assignments and unary entries as above.
These substitutions commute with powering. A partition into
\(O_k(1)\) blocks per position, summing over block choices and
padding with zeros, restores the full alphabet \(N\).
For \(F^Q\) itself use the disjoint classes of
Theorem~\ref{thm:both-exponents}. Powering preserves the sum
over records. All substitutions preserve full border bounds by
polynomial dependence on coefficients. The small-end component
estimate above gives the assertion for \(Q=1,\ k\ge4\).

Finally take \(Q=1,\ k=3\). A size-\(s'\) circuit has a cubic
part that is a sum of at most \(s'\) products of three linear
forms. Indeed record the product of the linear parts of the
operands at each multiplication. Quadratic parts lie in the
span of these products, and cubic parts in their span with
linear forms as coefficients, by induction. Selecting degree
one in each of three blocks gives rank at most \(6s'\),
hence the same border rank bound after taking closure.
The pair tensor is the matrix multiplication tensor up to
index order. Corollary~\ref{cor:matrix-tight} gives
\(6B_{3,1}(q)\ge q^{9/4}\). The upper exponent follows from
Theorem~\ref{thm:both-exponents}.
\end{proof}

\paragraph{When lower arities can be supplied by the top arity.}
The comparison in \eqref{eq:multiple-sandwich} singles out
unweighted small cliques. In fact
\[
 B_{\rm all}(C_{N,k}^{PQ})
       \le O\bigl(k\,B_{\rm all}(L_{N,k}^Q)\bigr),
 \qquad P=\text{characteristic part of } k-1 .
\]
Thus when \(k-1\) is invertible, either small polynomial serves
at a loss polynomial in \(k\), uniformly in \(Q\).
We prove the result for all arities and identify the least
power needed for the substitution.

Take \(2\le r\le k\le N/2\), and a nonempty
\(J\subseteq\{1,\ldots,r-1\}\). For each \(k\)-set \(S\) put
\[
 X_r[S]=\prod_{B\in\binom Sr}X_B,\qquad
 Y_J[S]=\prod_{t\in J}\prod_{A\in\binom St}Y_A,\qquad
 L=\sum_S X_r[S],\qquad C=\sum_S X_r[S]Y_J[S].
\]
Write \(M=\sum_{t\in J}\binom kt\), and
\(\binom{k-t}{r-t}=P_t u_t\) with \(P_t\) the characteristic
part, taken to be one in characteristic zero. Put
\(P=\max_{t\in J}P_t\). Then
\[
                  B_{\rm all}(C^{PQ})
                 \le O_r\bigl(M B_{\rm all}(L^Q)\bigr).
\]
To see the role of these integers, consider the following
identity for every \(k\)-set at once, with \(b>0\). Its unknowns
are units \(U_B,\Lambda\) in \(K'[[w]]\), with \(K'\) the field
of rational functions in all the \(Y_A\) over the algebraic
closure.
\[
 \prod_{B\in\binom Sr} U_B
      =\Lambda\prod_{t\in J}\prod_{A\in\binom St}(1+wY_A)^b .
 \tag{VII.84a}\label{eq:edge-units}
\]
It is soluble precisely when \(P\mid b\).

\emph{Construction and cost.}
For \(|A|=t\) solve \(R_A^{u_t}=1+wY_A\) with constant
term one. Each successive coefficient is determined by division
by the unit \(u_t\). Use
\(U_B=\prod_{t\in J}\prod_{A\in\binom Bt} R_A^{P/P_t}\).
Counting the \(B\)'s over each \(A\) proves \eqref{eq:edge-units}
with \(\Lambda=1,b=P\), and powering gives all its multiples.

Truncate each \(R_A\) through degree \(M\) before forming \(U_B\).
Substitute \(X_B^P U_B\) into \(L^Q\). On each \(S\) the result is
\[
 \left(X_r[S]\prod_{t\in J}\prod_{A\in\binom St}
                      R_A^{u_t}\right)^{PQ}.
\]
Thus only degrees divisible by \(PQ\) occur, and degree \(MPQ\)
gives \(C^{PQ}\). Choose the first power \(l>M\) of two, or
of three in characteristic two, and a primitive root \(\omega\)
of that order. At \(w=\lambda\omega^i\), \(0\le i<l\), take
the Fourier coefficient of index \(MPQ\bmod l\). Divide by
\(\lambda^{MPQ}\) and specialize \(\lambda=0\). Since \(PQ\)
is prime to \(l\), no lower degree survives the Fourier sum.
Only the true polynomial needs this support. At fixed
\(\lambda\ne0\) take the full border limit of the input first,
as in Theorem~\ref{thm:multiple-transfer}.

Compute the \(X_B^P\)'s once by binary powering. Each
\(R_A\) has scalar multiples of \(Y_A^i\) as coefficients in
degree \(i\). A transform of length \(l\) gives all its
scaled values. Raising these to \(P/P_t\) costs
\(O_r(M\log(2k))\) per \(A\), including the transform,
since \(P,M\le O_r(k^r)\). There are \(O_r(N^{r-1})\)
such \(A\). All remaining products require
\(O_r(M\binom Nr)\) operations, absorbed by the active
variables of \(L^Q\). This proves the bound.

\emph{Necessity for the identity.}
We use the same inclusion matrices as in
Section~\ref{sec:modular-multiplication}. Fix \(t\in J\)
and a \(t\)-set \(A\). Apply the automorphism \(Y_A\mapsto
Y_A+1\) to \eqref{eq:edge-units} and divide by the original.
Normalize each resulting unit by its constant term. On the right,
apart from the common unit, only sets containing \(A\) acquire
a factor, namely \(V=((1+w(Y_A+1))/(1+wY_A))^b\).

Pair each member of \(A\) with a different vertex outside \(A\).
For a \((k-t)\)-set \(D\) outside these pairs, append one member
of each pair. Take the alternating product of the \(2^t\) identities,
inverting for an odd number of replacements. The common unit cancels
and the right side is \(V\). On the left each edge missing a pair
cancels, and an edge using both members never occurs. Grouping by
the remaining vertices gives
\[
                   \prod_{I\in\binom D{r-t}} W_I=V
\]
for every \(D\), with \(W_I\) independent of \(D\).
The inclusion matrix from \((r-t)\)-sets to \((k-t)\)-sets
on \(N-2t\) vertices has full column rank over \(\mathbb Q\)
by Wilson \cite[Theorem~2, p.~610]{Wilson1990}, since
\(r+k\le N\). The group \(1+wK'[[w]]\) is torsion-free.
Indeed a power prime to the characteristic preserves the
first nonconstant degree, and a characteristic power multiplies
it by that power. Hence the group embeds in its rationalization.
There the unique solution is constant, since every row has
\(\binom{k-t}{r-t}\) entries equal to one. Thus the original
\(W_I\)'s are all equal and \(V\) is a \(P_t\)-th power.
Its first nonconstant degree is the characteristic part of
\(b\), proving \(P_t\mid b\). This holds for every \(t\), hence \(P\mid b\).
The necessity concerns the unit identity alone. It gives no
separation for unrestricted circuits.

\subsection{The parameterized separation}

Bl\"aser and Engels \cite[Definitions~4.1, 4.7, 4.11 and 4.14--4.15,
pp.~3:4--3:5, 3:7--3:8]{BlaeserEngels2019Read} consider polynomial
families indexed by \(N,K\), with polynomially many variables in
\(N\) and polynomially bounded degree in \(N+K\).
The class \(\mathrm{VFPT}\) requires circuit size at most
\(f(K)N^a\) up to a constant, where \(a\) is fixed and
\(f\) may be arbitrary. The class \(\mathrm{VW}[1]\) permits
sums over Boolean strings of weight \(K\) of constant-depth,
polynomial-size arithmetic circuits with at most one unbounded
fan-in gate along each input-output path, followed by
fixed-parameter substitutions. Such substitutions allow a size
index \(r(N)s(K)\) with \(r\) polynomially bounded,
a parameter bounded in terms of \(K\), and substituted polynomials
of fixed-parameter bounded degree and circuit size. The degree
subclasses require the family to be obtained by taking the
homogeneous part of degree \(t(K)\) of a single polynomial family
indexed by \(N\).

\begin{corollary}\label{cor:vfpt}
Over every field,
\[
 \mathrm{VFPT}\subsetneq\mathrm{VW}[1],\qquad
 \mathrm{VFPT}_{\rm deg}\subsetneq\mathrm{VW}_{\rm deg}[1].
\]
Weighted clique witnesses both strict inclusions. The ordinary
edge polynomial and the general vertex-cover polynomial of
\cite[Example~4.3 and Remark~5.2]{BlaeserEngels2019Read}
also lie in \(\mathrm{VW}[1]\setminus\mathrm{VFPT}\).
\end{corollary}
\begin{proof}
The inclusions follow from \cite[Lemmas~6.1--6.2,
p.~3:10]{BlaeserEngels2019Read}. For a Boolean vector \(b\)
of weight \(K\), put \(r_i=b_i\) for clique and \(r_i=1-b_i\)
for cover. Sum
\[
 \prod_{i<j}\bigl(1+(X_{ij}-1)r_ir_j\bigr)
 \prod_i\bigl(1+(Y_i-1)b_i\bigr)
\]
over these vectors. A single product gate may take all the
displayed factors. The factors use only bounded fan-in and
constant depth. The specializations \(Y_i=1\) for ordinary
clique and \(X_{ij}=1-E_{ij}\) for cover are allowed.
The empty sum for \(K>N\) is zero. For weighted clique,
\(C_{N,K}\) is the homogeneous component of degree
\(K(K+1)/2\) in \(\sum_{j=0}^N C_{N,j}\), as in
\cite[Example~4.4]{BlaeserEngels2019Read}.

If an exponent \(a\) worked, fix \(K\ge4\) so large that
\(c\sqrt K>a\). Then let \(N\) tend to infinity at this fixed
\(K\). Theorem~\ref{thm:all-cliques} outgrows \(f(K)N^a\)
even for degree-component border size. This also applies to the
general cover polynomial via its top component.
\end{proof}

Wang \cite[Theorem~5.1, p.~10]{WangWidth2026} proves the first
separation by a grid projection for ordinary clique. For cover on a fixed graph see
Engels \cite[pp.~68--69]{EngelsThesis2015} and the disjoint proof
on p.~2. Bl\"aser and Engels \cite[Theorems~5.1 and~5.3]{BlaeserEngels2019Read}
also treat sun graphs. No Boolean separation is asserted.

\subsection{Treewidth, pathwidth and treedepth for homomorphism polynomials}
\label{sec:clique-homomorphisms}

Let \(F\) be a bipartite multigraph with specified sides \(A,B\).
Its homomorphism polynomial in the entries of an \(n\)-by-\(n\) matrix is
\[
 H_{F,n}(X)=\sum_{h:V(F)\to[n]}
             \prod_{\substack{ab\in E(F)\\a\in A,\,b\in B}} X_{h(a),h(b)}.
\]
Parallel edges give repeated factors. A pattern family has polynomial
size if \(|V(F_n)|+|E(F_n)|\le n^{O(1)}\).
Throughout this subsection the field has characteristic zero.

Dwivedi, Pago and Seppelt
\cite[p.~3, n.~1, pp.~4--6 and Theorem~E and Corollary~3.6,
p.~13]{DwivediPagoSeppelt2026} proved that, for such families with
nondecreasing treewidth, the separation in Corollary~\ref{cor:vfpt}
implies
\[
 (H_{F_n,n})\in\mathrm{VP}
 \ \Longleftrightarrow\ \sup_n\operatorname{tw}(F_n)<\infty
 \ \Longleftrightarrow\ (H_{F_n,n})\in\mathrm{symVP}.
\]
Thus the criterion applies, for instance, to complete bipartite
patterns with both sides of order \(\lfloor\log_2 n\rfloor\).
Here symmetry means that independent permutations of the rows and
columns extend to circuit automorphisms. The symmetric classes bound
the largest gate orbit by a polynomial, with no bound on total size
\cite[Definition~1.1 and \S2, pp.~4, 6--8]{DwivediPagoSeppelt2026}.

We drop monotonicity and answer the questions of
\cite[\S4, p.~14]{DwivediPagoSeppelt2026}. Wang \cite[Theorem~5.2, pp.~11--12]{WangWidth2026}
proves the ordinary and border criteria for single loopless
multigraphs in a sequence, with arbitrary endpoint orders or a
symmetric matrix with independent diagonal entries, by interpolating
colour multiplicities at fixed
\(n\). Here a sign sum treats combinations of bipartite patterns.
Chapter~II supplies fixed witnesses even on sparse subsequences.

\begin{theorem}\label{thm:hom-width-three}
For every polynomial-size family of bipartite multigraphs, each row
gives three equivalent conditions on \((H_{F_n,n})\).
The first two columns indicate membership, the third a uniform bound.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Ordinary model & Symmetric model & Bounded parameter\\
\midrule
\(\mathrm{VP}\) & \(\mathrm{symVP}\) & treewidth\\
\(\mathrm{VBP}\) & \(\mathrm{symVBP}\) & pathwidth\\
\(\mathrm{VF}\) & \(\mathrm{symVF}\) & treedepth\\
\bottomrule
\end{tabular}
\end{center}
The ordinary column can equivalently require polynomial
degree-component border size in the corresponding model.
The symmetric branching-program column uses skew circuits.
Treedepth is the minimum height, counted in vertices, of a rooted
forest in which adjacent vertices are comparable by ancestry.

The conclusions also hold for
\(P_n=\sum_F a_{F,n}H_{F,n}\), with the maximum parameter over the
nonzero terms, taken as zero for the empty sum. Assume polynomially
many terms of polynomial size, with no isolated vertices and with
isomorphic patterns combined respecting the two sides. Assume either
\begin{enumerate}
\item each side of each pattern has size at most \(n^{1-\varepsilon}\)
for some fixed \(0<\varepsilon<1\), or
\item all coefficients are positive rationals, viewed in the field.
\end{enumerate}
For a sum, the border condition means one polynomial bound on the
border sizes of all its homogeneous components.
In the second case the necessity of the width bound holds even for
arbitrarily many terms.
\end{theorem}

For the first case compare
\cite[Theorems~3.5 and~3.8, pp.~12--13]{DwivediPagoSeppelt2026}.
The second permits linear and larger volume and arbitrary cancellations
in the circuit. Wang's map \cite[pp.~11--12]{WangWidth2026} also
gives this lower bound. At fixed degree it is independent of the
pattern, so positive minor contributions add without cancellation.

For the characteristic restriction compare the example over
\(\mathbb F_2\) in \cite[p.~12]{WangWidth2026}. In characteristic
\(p\) put
\(u=p^{\lfloor\log_p n\rfloor}\). Summing first over one side of
\(K_{u,u}\) and applying Frobenius twice gives
\[
 H_{K_{u,u},n}
 =\sum_{a\in[n]^u}\left(\sum_{j=1}^n\prod_{i=1}^u X_{a_i,j}\right)^u
 =\sum_{j=1}^n\left(\sum_{b=1}^n X_{b,j}^u\right)^u
 =\sum_{b,j=1}^n X_{b,j}^{u^2}.
\]
This has polynomial formula size, although contracting a perfect
matching gives a clique of unbounded order.

\paragraph{Proof outline.}
A substitution will send every pattern containing a chosen minor
to a positive multiple of the \emph{same} polynomial, and all other
patterns to zero. We use the deletion and contraction argument of
Dwivedi, Pago and Seppelt, with a sign sum at each vertex to enforce
the incidence conditions. For arbitrary coefficients we first
separate one pattern by their interpolation argument. We then put
the independent vertex tables of Chapter~II on the edges of the
extracted minor.

\begin{lemma}\label{lem:hom-positive-minor}
Fix a connected simple graph \(S\) with at least one edge. Write
\[
 b_S=\sum_{v\in V(S)}2^{\deg_S(v)-1},\qquad
 Q_{S,m}(Y)=\sum_{a:V(S)\to[m]}
             \prod_{e=uv\in E(S)} Y^e_{a(u),a(v)},
\]
choosing an order of the ends of each edge.
If \(b_Sm\le n\), a linear map on polynomials in \(X\) sends
\(H_{F,n}\) to \(\lambda_F Q_{S,m}\), where \(\lambda_F\) is a
nonnegative integer, positive precisely when \(S\) is a minor of the
underlying graph of \(F\). On polynomials of degree at most \(D\)
the map uses at most \(2^{|E(S)|}(D+1)\) affine evaluations in
linear combination.
\end{lemma}

\begin{proof}
Compare \cite[Definition~8.1, p.~38, and Lemmas~8.14--8.16,
pp.~44--46]{DwivediPagoSeppelt2026}.
Use \(b_Sm\) states of \([n]\) of the form \((v,i,\sigma)\), where
\(i\in[m]\) and the signs \(\sigma_e\) at the edges incident with
\(v\) have product one. Form a symmetric matrix \(M\).
For \(e=uv\) in the chosen order, set
\[
 M_{(u,i,\sigma),(v,j,\tau)}
 =M_{(v,j,\tau),(u,i,\sigma)}
 =t_e\,\sigma_e\tau_e\,Y^e_{ij}.
\]
All unspecified entries vanish, including those at unused states.
With \(J\) the all-ones matrix, the map is
\[
 P\longmapsto
 \left[\prod_{e\in E(S)}t_e\right]P(J+I+M).
\]
To implement it, set \(t_e=z\) on a subset of \(E(S)\) and zero
elsewhere. Inclusion--exclusion over the subsets retains just the
terms using every marker. Interpolating the coefficient of
\(z^{|E(S)|}\) gives the asserted evaluation count.

Expand the three choices at each edge of \(F\). The \(J\)-edges
are deleted. The \(I\)-edges force a common state on each component
they span, including singleton components. Contract them. The
remaining edges must use each marker once. Thus at a contracted
vertex of colour \(v\) the used signs form a subset of its incident
signs in \(S\). Summing over the sign vector kills every nonempty
proper subset, by flipping one sign inside and one outside. For the
full set the sum is \(2^{\deg_S(v)-1}\). Vertices meeting no marker
contribute \(n\) each.

Consequently all the incidences at a given colour must meet a
single contracted vertex. The nonisolated part is then a copy of
\(S\), and summing the free indices \(i\) gives \(Q_{S,m}\).
Every surviving choice has positive integer multiplicity. Conversely,
given a minor model, contract a spanning tree of each branch set,
keep one edge for each edge of \(S\), and delete all other edges.
This gives a surviving choice. The use of both \(J\) and \(I\)
allows unwanted edges even inside the branch sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hom-width-three}]
For the upper bounds use the standard computations of
\cite[Lemma~8.17, p.~47]{DwivediPagoSeppelt2026}. A tree decomposition
stores the images of one bag at a time. Assign each edge to one bag
containing its ends, multiply the associated entries and child
contributions there, and sum over images forgotten at the parent.
Connectedness of the bags containing each vertex counts each map
once. After contracting inclusions between adjacent bags there are
at most \(|V(F)|+1\) bags. On a path this computation is skew, by
multiplying the single incoming value by the assigned entries one
at a time. For a forest of height \(h\) assign edges to their deeper
ends. Given the images of the ancestors, sum over the current image
the product of the assigned entries and the child expressions.
Each vertex needs at most \(n^h\) copies of its local expression in
the resulting formula. Components multiply, and an isolated vertex
contributes \(n\). All three constructions respect independent
permutations of the two image sets, using unordered sums over
images in the symmetric models. Polynomially many terms preserve
polynomial size.

For necessity fix one row of the table. If the parameter is
unbounded, arbitrarily large \emph{fixed} witnesses \(S\) of the
following types occur as minors of some supported pattern along
subsequences with \(n\to\infty\).
\[
\begin{array}{c|c|c}
 \text{model}& S & \text{lower bound for }Z_{S,q}\\ \hline
 \text{circuit}& r\text{-by-}r\text{ grid}&q^{\Omega(\sqrt r)}\\
 \text{ABP}&\text{complete binary tree of }h
                       \text{ levels}&q^{\Omega(\sqrt h)}\\
 \text{formula}&\text{path on }l\text{ vertices}&q^{\Omega(\log l)}
\end{array}
\]
The first two minor assertions are the excluded-grid and forest
minor theorems used in Section~\ref{sec:hierarchy-graph-classification}
\cite[Theorem~1.1, p.~2]{ChekuriChuzhoy2016v5Read}
\cite[Theorem~1.1, p.~275]{BienstockRobertsonSeymourThomas1991Read}.
For the last, a depth-first search forest makes all adjacent vertices
comparable, and every root-to-leaf path is a graph path. The lower
bounds hold for degree-component border size for all sufficiently
large \(q\) at each fixed witness, by
Theorems~\ref{thm:hierarchy-grid}, \ref{thm:hierarchy-binary-tree}
and~\ref{thm:hierarchy-tree-formulas} of Chapter~II.

\emph{Obtaining the colourful polynomial.}
Choose a supported pattern \(F_*\) with the minor and take the
component of degree \(D=|E(F_*)|\). For a single pattern or positive
coefficients apply Lemma~\ref{lem:hom-positive-minor} directly, with
\(m=\lfloor n/b_S\rfloor\). The scalar is nonzero in characteristic
zero. This argument costs no evaluations per summand.

For arbitrary coefficients in the first case, first isolate \(F_*\).
We recall the interpolation of
\cite[Lemmas~8.18 and~8.20, pp.~48--49]{DwivediPagoSeppelt2026}.
Let \(N\ge1\) be the largest side size in this degree and put
\(u=\lfloor n/N\rfloor\). For the patterns in this component the
polynomials \(H_{F,N}\) are linearly independent. Indeed, in a
putative relation take a pattern of maximum order with nonzero
coefficient and embed its two sides injectively. Its monomial records
every vertex since none is isolated. Any other contribution using as
many vertices must also be injective on each side and give the same
bipartite multigraph. The embedding multiplicity is nonzero.

Consequently there are as many \(N\)-by-\(N\) evaluation matrices
\(T\) as terms giving a nonsingular value matrix, since over an
infinite field a polynomial vanishing at every point vanishes
identically. Substitute \(X=W\otimes T\), padded to order \(n\) by
zero rows and columns. No vertex can use a padded state. Splitting
each image into its two coordinates gives
\[
 H_{F,n}(X)=H_{F,u}(W)\,H_{F,N}(T).
\]
Inverting the value matrix and dividing by \(a_{F_*,n}\) recovers
\(H_{F_*,u}\). Now apply Lemma~\ref{lem:hom-positive-minor} with
\(m=\lfloor u/b_S\rfloor\).

\emph{From edges to independent tables.}
We have \(Q_{S,m}\) up to scale. Wang
\cite[Lemmas~4.3--4.4, p.~8]{WangWidth2026} assigns vertices to
distinct incident edges, adjoining a leaf for trees. We allow two
tables on an edge. The substitution may now be quadratic, but a tree
needs no extra leaf. With \(q=\lfloor m^{1/4}\rfloor\), encode the
\(q\)-ary incident labels at each vertex by one of \(m\) states
since \(\Delta(S)\le4\). Assign each vertex to an incident edge.
Set \(Y^e_{ij}\) to zero for invalid codes or disagreement on \(e\),
otherwise to the product of the assigned tables at the decoded tuples.
The empty product is one. A global edge labeling gives exactly one
surviving tuple assignment and conversely. This gives
\[
 Z_{S,q}=\sum_{\ell:E(S)\to[q]}\prod_{v\in V(S)}X^v_{\ell|_{E(v)}},
 \qquad E(v)=\{e:v\in e\}.
\]

Suppose the degree components have polynomial border size.
The evaluations and their
linear combinations use at most
\(2^{|E(S)|}(D+1)\) copies times the number of interpolation points
in the pattern separation, which is one in the positive case.
All substitutions together replace a variable by a polynomial of
degree at most two. At each evaluation we need only degree
\(|V(S)|\) of the result. Hence Lemma~\ref{lem:hierarchy-projection}
uses just \(D-\lceil |V(S)|/2\rceil+1\) copies per evaluation.
Even an affine input can be expanded after this
substitution using \(O(n^2+1)\) terms per copy, since there are
\(n^2\) original entries and each becomes a constant plus at most
one scaled monomial. In a branching program replace the edge by
parallel paths for those terms, subdividing as necessary.
These operations and final degree selection define a linear map on
the source coefficient space, so the bound passes to its Zariski
closure. We obtain border size at most \(C_S n^A\) for \(Z_{S,q}\)
with \(A\) independent of \(S\). But
\(q\ge c_S n^{\varepsilon/4}\) for large \(n\), with
\(\varepsilon=1\) allowed in the positive case.
Choosing \(S\) first so the power of \(q\) in the table exceeds
\(4A/\varepsilon\),
then taking \(n\) large on its subsequence, gives a contradiction.

\emph{Symmetric computation.}
For single patterns and for the first case of sums the symmetric
criteria are precisely
\cite[Theorems~3.4--3.5, pp.~11--12]{DwivediPagoSeppelt2026}.
For positive sums of arbitrary volume use the characterization of
each symmetric class by existence of \emph{some} expansion into
patterns of bounded corresponding parameter
\cite[Theorem~1.1, p.~16]{DawarPagoSeppelt2026}
\cite[Theorems~B and~C, p.~5]{DwivediPagoSeppelt2026}.
For the circuit implication, stated over \(\mathbb Q\) in the first
reference, one can replace the finitely many distinct gate constants
at each \(n\) by distinct rational values. This preserves the
automorphisms. At each \(n\) take a finite
interpolation grid with pairwise disjoint rational coordinate sets,
each larger than the formal degree in the constants. Of these
specializations choose one maximizing the least treewidth bound in
an expansion. Theorem~1.1 there applies to every rational polynomial family,
without a degree bound. Extend our sequence by zero at rectangular
indices off the diagonal. Applying that theorem gives a
uniform bound for the whole grid. Interpolating recovers the original
output in the span over the given field.

Take \(S\) large enough to be excluded from all patterns in that
bounded expansion. To see the exclusion, treewidth and pathwidth
cannot increase under a minor, by replacing branch sets in the bags
by their names. An \(r\)-by-\(r\) grid requires a bag of size at
least \(r\). The subtrees of bags meeting a row together with a
column intersect pairwise, hence share a bag, and fewer than \(r\)
vertices miss both some row and some column. Indeed, root the
decomposition tree and choose the deepest among the top vertices
of these subtrees. Each other subtree contains that vertex on the
path from its own top to a point of intersection with the chosen
subtree. In a path decomposition
of a complete binary tree, a tree path from a vertex in the first
nonempty bag to one in the last meets every intervening bag.
When there are at least three levels some grandchild subtree avoids
this path. Restricting
to it lowers the bag-size bound by one, so two more levels force at
least one more unit of pathwidth. Finally a path minor lifts to a
simple path of at least the same order, whereas
height \(h\) permits paths of at most \(2^h-1\) vertices by deleting
a root and inducting on the two remaining path segments.

The map of Lemma~\ref{lem:hom-positive-minor} now vanishes on the
bounded expansion. It is nonzero on the given positive expansion at
every sufficiently large index with the witness. This contradiction
proves the remaining necessity independently of the number of terms.
\end{proof}

For single patterns the ordinary and border criteria extend to
directed multigraphs with a variable \(X_{ij}\) for each ordered pair,
and to undirected multigraphs with \(X_{ji}=X_{ij}\), in both cases
including the diagonal. Indeed the upper bounds just read the
appropriate entry, and the substitution \(J+I+M\) is symmetric,
so the same extraction applies regardless of edge orientations.
Loops contribute local factors and can be deleted in a minor model.
Widths are measured on the underlying simple graph. Omitting the
diagonal would change the problem. For instance, a clique on
\(n+1\) vertices has zero homomorphism polynomial on \(n\) states
with zero diagonal.

\subsection{A square-root lower bound for the hypercomputant circuit exponent}
\label{sec:hypercomputant-exponents}

Ikenmeyer's commutative hypercomputant pairs the steps of two
matrix products in all possible orders. Almost every individual
pairing forces a circuit exponent of order at least \(\sqrt d\)
at degree \(d\). The reason is that one can read the coefficient
tensor directly from the union of the two paths. We first give
the clique reduction to compare the exponents it yields.

Write \(H_{n,d}=\mathrm{h}\Gamma_{n,d}\) for the bottom-right entry
of Ikenmeyer's hypercomputant matrix \(\mathrm{h}\Xi_{n,d}\).
In the notation of
\cite[(3.2), (4.16), \S4.IV and (5.3), pp.~6, 14--16, 19]{Ikenmeyer2026Kronecker}
we have \(H_{n,d}=\sum_{\sigma\in\mathfrak S_d}H^\sigma_{n,d}\), where
\[
 H^\sigma_{n,d}
 =
 \sum_{\substack{a_1,\ldots,a_{d-1}\in[n]\\
                 b_1,\ldots,b_{d-1}\in[n]}}
 \prod_{i=1}^{d}
 X^{i,\sigma(i)}_{a_{i-1},a_i,b_{\sigma(i)-1},b_{\sigma(i)}},
 \qquad a_0=a_d=b_0=b_d=n.
\]
There is no factorial normalization. The matrix allows the four
end indices to vary. Each pairing can be isolated by putting
\(X^{i,j}=0\) whenever \(j\ne\sigma(i)\).

\paragraph{The clique restriction.}
In Ikenmeyer's coloured clique with loops
\cite[(4.33) and Proposition~4.34, pp.~18--19]{Ikenmeyer2026Kronecker}
the vertices are strictly increasing. At \(d=\binom{k+1}{2}\)
the restriction followed by forgetting the colours gives
\[
 H_{n,d}\ \longmapsto
 \sum_{v_1<\cdots<v_k}\prod_{i\le j} x_{v_i,i,j,v_j}
 \ \longmapsto\ C_{n,k}.
\]
The last map puts \(Y_a\) on a loop at \(a\) and \(X_{ab}\)
on a pair \(a<b\). Each subset is counted once.

Here is a variable-or-zero realization for \(k\ge2\).
List the cells \((i,j)\), \(1\le i\le j\le k\), in row order
on the first path and in column order on the second, matching
equal cells. The first path has state \(n\) between rows and a
common state \(v_i\) inside row \(i<k\). The second path chooses
\(v_j\) on the first step of column \(j\), strictly larger than
the incoming \(v_{j-1}\) when \(j>1\), and carries it to the next
column. Its last step reads \(v_k\) and returns to \(n\).
The diagonal cell equates the row and column values, using the
column value alone in the singleton final row. At each cell all
these conditions involve only the four adjacent states. Put zero
on failure and \(x_{v_i,i,j,v_j}\) otherwise. Every increasing list
determines both paths uniquely.

Ikenmeyer uses \(H_{n,d}\) for \(n\ge d\) and zero otherwise
\cite[\S7.II, Proposition~7.4 and Claim~7.5,
pp.~29--31]{Ikenmeyer2026Kronecker}.
This cutoff leaves the reduction intact for each fixed \(k\) as
\(n\) grows. Theorem~\ref{thm:all-cliques} already gives a circuit
lower bound \(n^{\Omega(d^{1/4})}\) for fixed triangular \(d\)
as \(n\) tends to infinity. The following bound holds at every
sufficiently large degree.

\begin{theorem}[The hypercomputant at a typical pairing]
\label{thm:hypercomputant-exponents}
There are absolute \(c,b>0\) and \(d_0\) with the following
property. For each \(d\ge d_0\), a fraction at least \(1-2^{-bd}\)
of the permutations \(\sigma\in\mathfrak S_d\) satisfy, over every
field and simultaneously for all \(n\ge d\), with \(L=\log_2 n\),
\[
 s_d(H_{n,d})\ \ge\ s_d(H^\sigma_{n,d})
 \ge\ n^{\,c\sqrt{\min\{d,L/\sqrt{\ln L}\}}}.
\]
For each such \(\sigma\) and fixed \(d\),
\[
    \liminf_{n\to\infty}\log_n s_d(H^\sigma_{n,d})
                 \ \ge\ \sqrt{3d/16}.
\]
The estimates hold even when the field varies with \(n\).
\end{theorem}

\paragraph{Proof outline.}
The circuit comparison needs expansion only across balanced cuts.
Count the changes of side in the two orders together. When the
degree is too large for the available alphabet, restrict to a
shorter block. Many disjoint blocks give independent opportunities
to find the required cut bound at each length.

\begin{proof}
A fixed pairing gives the state sum of Chapter~II on the union of
two paths through the \(d\) factors, with alphabet \([n]\).
The first order is \(1,\ldots,d\), the second
\(\sigma^{-1}(1),\ldots,\sigma^{-1}(d)\). Keep coincident edges distinct.
The internal states are the edge labels, and each factor supplies
an independent table on its incident labels because all end states
are fixed. In particular Theorem~\ref{thm:hierarchy-graph-classification}
applies to any sequence of pairings of polynomially bounded length.
Since these graphs are connected and have degree at most four, the
criteria for polynomial formula, branching-program and circuit size
are respectively bounded length, bounded cutwidth and bounded
treewidth.

\emph{Balanced cuts.}
Call an order on \(r\) vertices good if, in its union with the
natural path, every cut with both sides of size at least \(r/3\)
crosses at least \(3r/16\) edges, counted with multiplicity.
For a uniform order the probability \(p_r\) of failure satisfies
\begin{equation}\label{eq:pairing-bad}
 p_r\le 4(r+1)2^{-\gamma r},\qquad
 \gamma=h(1/3)-2h(3/32)>0,
\end{equation}
where \(h(x)=-x\log_2 x-(1-x)\log_2(1-x)\).
We adapt the boundary count of Enright, Meeks, Pettersson and
Sylvester \cite[Lemma~12 and (17)--(19), pp.~13--14]{EnrightMeeksPetterssonSylvester2025},
keeping the total number of changes in both paths.

Indeed, a cut gives a binary word in each order. For a fixed first
word of weight \(j\), a specified second word of that weight occurs
with probability \(1/\binom rj\). On the balanced range,
\(\binom rj\ge 2^{rh(1/3)}/(r+1)\), since \(j\) is a mode of
\(\operatorname{Bin}(r,j/r)\). The pair of initial bits and the
set of changes specify both words. Even discarding the weight
constraints, the number of pairs with at most \(3r/16\) changes is
\[
 4\sum_{i\le3r/16}\binom{2r-2}{i}
       \le 4\cdot 2^{2rh(3/32)} .
\]
For the inequality enlarge \(2r-2\) to \(2r\) and weight each
summand by \((3/32)^i(29/32)^{2r-i}\), at least
\(2^{-2rh(3/32)}\) in this range. The union bound proves
\eqref{eq:pairing-bad}. Positivity of \(\gamma\) is equivalent
to \(2^{512}<3^{57}29^{87}\).

\emph{Why balance matters.}
The exponential estimate cannot hold for the vertex expansion of
all small sets as in \cite[Lemma~13, p.~13]{EnrightMeeksPetterssonSylvester2025}.
For \(r\ge162\), with probability \(1/\binom r{81}\) the first
\(81\) vertices form the same set in both orders. That set has at
most two external neighbours, and \(2/81<1/40\). This polynomial
probability eventually exceeds \(1000r^{7/2}(3/4)^r\).
Counting a common edge twice leaves this vertex boundary unchanged.
In \cite[(22), p.~14]{EnrightMeeksPetterssonSylvester2025},
\(j^j(r-j)^{r-j}\) is minimized at \(r/2\) on the real interval,
by convexity of its logarithm. Below we give the estimates needed
for both uses of this lemma, on pp.~17 and~30 of that paper.

\emph{One permutation for all alphabet sizes.}
For each \(r\) partition the first \(r\lfloor d/r\rfloor\) factors
of the first path into successive blocks of length \(r\). The orders
induced by the second path on these blocks are independent and
uniform. Indeed, condition on the set of positions occupied by each
block. The relative orders are still independently uniform.
For the corresponding minor operation compare
\cite[Lemmas~29--31, pp.~27--28]{EnrightMeeksPetterssonSylvester2025}.
Choose \(r_0\ge4\) so that \(p_r\le 2^{-\gamma r/2}\)
for \(r\ge r_0\). The probability that some \(r_0\le r\le d\)
has no good block is at most
\[
 \sum_{r=r_0}^d p_r^{\lfloor d/r\rfloor}
      \le d\,2^{-\gamma d/4},
\]
using \(r\lfloor d/r\rfloor\ge d/2\). This proves the claimed
fraction with any fixed \(0<b<\gamma/4\) for large \(d\).

Fix a permutation outside this exceptional set and keep one good
block of length \(r\). At every omitted factor \(i\) substitute
\[
 X^{i,\sigma(i)}_{a,a',b,b'}\ \longmapsto\
                        \delta_{a,a'}\delta_{b,b'} .
\]
Each deleted run now
transmits one state unchanged. At the ends the transmitted state
is pinned to \(n\). Each pair of paths on the kept factors extends uniquely,
so we obtain the state sum on the two induced orders with alphabet
\([n]\). The restriction from \(H_{n,d}\) to \(H^\sigma_{n,d}\)
uses only zero substitutions and preserves degree. Write
\(s=s_d(H^\sigma_{n,d})\). The delta substitution drops degree
from \(d\) to \(r\). By Proposition~\ref{prop:drop-cost} the
resulting cost is at most \((d-r+1)(s+2)\le 2(d-r+1)s\),
since \(d\ge4\) forces \(s\ge2\). For \(r=d\) it is at most \(s\).

Apply Lemmas~\ref{lem:hierarchy-one-cut}
and~\ref{lem:hierarchy-balanced-products} to the two paths with
\(2r-2\) edges and orthogonal terminals. We obtain
\begin{equation}\label{eq:pairing-block-price}
 \log_2 s_d(H^\sigma_{n,d})
 \ \ge\ L\sqrt{3r/16}
     -\sqrt{4Lr(r-1)\sqrt{\pi\ln(4r)}}
     -\log_2\bigl(2(d-r+1)\bigr).
\end{equation}
For fixed \(d\) take \(r=d\) and divide by \(L\).
For a uniform bound take
\[
 r=\min\{d,\lfloor L/(256\sqrt{\ln(4L)})\rfloor\}.
\]
The ratio of the squared middle term to the squared first term is
at most \(64r\sqrt{\pi\ln(4r)}/(3L)\le\sqrt\pi/12<1/4\).
As \(n\ge d\), the last term is \(O(L)\) and the minimum possible
\(r\) tends to infinity with \(d\). This proves the theorem.
\end{proof}

\paragraph{A bias towards the natural order.}
Give the pairing \(\sigma\) probability proportional to
\(\lambda^{\operatorname{inv}(\sigma)}\), where \(0<\lambda=\lambda_d\le1\)
and \(\operatorname{inv}\) counts inversions. Write \(G_\sigma\)
for the union of the two paths above, and set
\[
 \beta=\ln(1/\lambda),\qquad
 R=\min\{d,\,1+\beta^{-1}+\sqrt{(\ln d)/\beta}\},
\]
with \(R=d\) for the uniform law. In an ordered branching program
each layer reads one factor's table. We minimize the width over
all orders, as in \eqref{eq:ordered-exact-width}.

\begin{theorem}[Widths and costs of a Mallows pairing]
\label{thm:pairing-bias}
With probability tending to one as \(d\to\infty\),
\[
 \tw(G_\sigma)=\Theta(R),\qquad \cw(G_\sigma)=\Theta(R).
\]
On the same event, simultaneously over every field and for all
\(n\ge d\), the minimum ordered width of \(H^\sigma_{n,d}\)
is \(n^{\cw(G_\sigma)}=n^{\Theta(R)}\), even in the border model.
For unrestricted circuits we have, with \(L=\log_2 n\),
\[
 n^{\,c\sqrt{\min\{R,L/\sqrt{\ln L}\}}}
 \ \le\ s_d(H^\sigma_{n,d})\ \le\ n^{C R}
\]
for absolute constants \(c,C>0\). In particular the following
conditions are equivalent.
\begin{enumerate}
\item Some \(a>0\) satisfies \(\lambda_d\le d^{-a}\) eventually.
\item For some constant \(B\), with probability tending to one,
\(H^\sigma_{n,d}\) has an exact algebraic branching program of size
at most \(n^B\) for all \(n\ge d\).
\item For some constant \(B\), with probability tending to one,
\(s_d(H^\sigma_{d,d})\le d^B\).
\end{enumerate}
\end{theorem}

The graph assertion answers the question on tight treewidth bounds
for all parameters in Enright, Meeks, Pettersson and Sylvester
\cite[Theorem~4, p.~5 and \S7, p.~37]{EnrightMeeksPetterssonSylvester2025}.
Their graph suppresses parallel edges, which leaves treewidth unchanged
and changes cutwidth by at most a factor of two. In the range of
their matching bounds the scale here agrees with theirs up to
constants. For example, at \(\beta=1/\ln d\) both widths are of
order \(\ln d\), and at \(\beta=(\ln d)^{-2}\) both are of order
\((\ln d)^2\).

\paragraph{Proof outline.}
A cut through the first order moves few vertices across the
corresponding cut in the second. Its cost is governed by the
number of displaced vertices, even if they move a long way.
The lower bound uses consecutive blocks. Near the uniform law
one block is likely to work. Under stronger bias an individual
block can be unlikely to work, but there are enough independent
trials. In both cases we count all good orders together.

\begin{proof}
\emph{The upper bound.}
The independent tables give the width identity by
\eqref{eq:ordered-exact-width}. The construction there uses one
variable per allowed transition. Thus \(O(d n^{2\cw(G_\sigma)})\)
bounds both exact branching-program size and circuit size.
For a prefix \([j]\) of the first order, let \(s_1<\cdots<s_j\)
be its positions in the second. Put
\(t_j=|\{i\le j:\sigma(i)>j\}|\).
There are \(t_j\) holes and \(t_j\) extra positions relative to
the initial segment. Each changed bit creates at most two new
transitions. Thus \(|\partial[j]|\le 2+4t_j\), counting both paths.
The statistic \(t_j\) is the arc chain of Gladkich and Peled
\cite[Definition~3.2 and Theorem~3.6, pp.~13, 15]{GladkichPeledArc2017}.
Their tail bound suffices. Here is a direct count at the required scale.

Suppose \(\beta>0\). The weight of a set of positions is proportional
to \(\exp(-\beta D)\), where \(D=\sum_{i=1}^j(s_i-i)\)
counts inversions between the prefix and its complement. The two
internal order sums are independent of this set. We have \(D\ge t_j^2\),
since every extra position pairs with every hole. The nondecreasing
displacements \(s_i-i\) specify a partition of \(D\), including the
empty partition at weight one. Thus for \(u>0\)
\[
 \Pr(t_j\ge u)\le e^{-\beta u^2/2}
 \prod_{\ell\ge1}(1-e^{-\beta\ell/2})^{-1}
 \le \exp(4/\beta-\beta u^2/2).
\]
Indeed, expanding the logarithm of the product gives
\(\sum_{a\ge1}1/(a(e^{a\beta/2}-1))
 \le (2/\beta)\sum_{a\ge1}a^{-2}\le4/\beta\).
Take \(u=4(\beta^{-1}+\sqrt{(\ln d)/\beta})\) and sum over
the cuts. The failure probability is at most \(d^{-7}\).
The deterministic bound \(2d-2\) gives the truncation and
covers \(\beta=0\). Treewidth is at most cutwidth by the path
decomposition in Chapter~II.

\emph{Blocks at every required length.}
For a fixed \(r\), take the disjoint consecutive blocks of
\(r\) positions in \(\sigma(1),\ldots,\sigma(d)\).
Condition on their sets of values and the set of remaining values.
All cross-block inversions are then fixed. The internal orders
are independent with the Mallows law on \(r\) letters. Reading a
block in the second order inverts its relative permutation, which
preserves the inversion count. Compare
\cite[Lemmas~30--31, p.~28]{EnrightMeeksPetterssonSylvester2025}.
The probability of any event on one such order lies between
\(e^{-\beta\binom r2}\) and \(e^{\beta\binom r2}\) times its
uniform probability, by bounding each weight and the normalizer.

Put \(\delta=\gamma\ln 2\) from \eqref{eq:pairing-bad} and choose
an absolute \(r_0\) so large that \(p_r\le e^{-\delta r/2}\le1/2\)
for \(r\ge r_0\).
\begin{itemize}
\item If \(\beta\ln d\le1\), use all lengths
\(r_0\le r\le\min\{d,\delta/(2\beta)\}\), allowing all lengths
through \(d\) at \(\beta=0\). One block fails with probability
at most \(e^{-\delta r/4}\). The probability of missing a good
block at any of these lengths is at most \(d e^{-\delta d/8}\).
\item If \(\beta\ln d>1\), use
\(r_0\le r\le\tfrac12\sqrt{(\ln d)/\beta}\).
One block succeeds with probability at least
\(\tfrac12 d^{-1/8}\). There are at least \(d/(2\ln d)\)
blocks per such length for large \(d\), so the probability of
missing any length is at most
\(d\exp(-d^{7/8}/(4\ln d))\).
\end{itemize}
In the first case \(\beta^{-1}\) dominates the square root,
and in the second the reverse holds. Thus, for some absolute
\(a_0>0\), with probability tending to one we have a good
block of every length from \(r_0\) through \(\lfloor a_0R\rfloor\).

\emph{Treewidth and unrestricted circuits.}
The two paths on a block form a minor. Delete the edges of the
first path outside the block, trim the second path at its ends
and contract the intervening runs of omitted vertices.
If a graph on \(r\) vertices has treewidth \(w\), some bag of
size at most \(w+1\) leaves components of size at most \(r/2\).
Indeed, assign each vertex to one of its bags and move towards
any component of the decomposition tree with more than half
the weight. No edge is traversed twice, and at the stopping bag
each remaining graph component lies on one side of that bag.
Group the components and the individual bag vertices into two
sets of sizes at least \(r/3\). Take a part already of size at
least \(r/3\), or accumulate smaller parts up to that threshold.
All crossing edges touch the bag. Hence a good block satisfies
\(4(w+1)\ge3r/16\). The largest length gives treewidth
\(\Omega(R)\), using connectedness for bounded \(R\).

For circuits take
\[
 r=\min\{\lfloor a_0R\rfloor,\lfloor L/(256\sqrt{\ln(4L)})\rfloor\}.
\]
When \(r\ge r_0\), apply \eqref{eq:pairing-block-price} and
increase \(r_0\) to absorb the logarithmic loss as before.
For smaller \(r\) the exponent claimed is bounded. Even a single
factor has at least \(n^2\) active variables, since it is incident
to an edge of each path, and all entries extend to full labelings.
Thus \(s_d\ge n^2-1\) by the closed active-variable condition in
Theorem~\ref{thm:all-cliques}. This proves both estimates.
Finally \(R=O(1)\) exactly under condition (1). The upper bound
then gives (2), which implies (3) by evaluating the program
in at most polynomial overhead in its size and \(d^2n^4\).
If \(R\) is unbounded, take a subsequence on which it diverges.
The lower bound at \(n=d\) contradicts (3).
\end{proof}

\paragraph{The two uses of vertex expansion.}
In \cite[(57), p.~30]{EnrightMeeksPetterssonSylvester2025} the
needed estimate is that the probability of treewidth at most
\(r/50\) under a uniform order is at most \(e^{-r/20}\) for \(r>100\).
Such a treewidth bound would give a balanced cut with
at most \(4(r/50+1)\le r/8\) crossing edges.
Repeating the word count with \(r/8\) in place of \(3r/16\)
bounds that probability by
\[
 4(r+1)2^{-r(h(1/3)-2h(1/16))}\le e^{-r/20}.
\]
Indeed \((h(1/3)-2h(1/16))\ln 2>0.16\) and
\(\ln(4(r+1))/r<0.061\). This supplies the estimate for
Lemma~34 there without an exponential tail for all small sets.

For \cite[Lemma~16, p.~17]{EnrightMeeksPetterssonSylvester2025}
one needs the small sets too, but only a probability tending to
one. Assume \(\lambda\ge1-1/(50d)\), so that \(\beta d\le1/49\).
For a fixed first word of weight \(j\le d/2\), the probability
of any specified second word is at most
\(e^{\beta j(d-j)}/\binom dj\). In fact rearranging the two
colours while preserving both internal orders changes only the
\(j(d-j)\) cross pairs. If there are at most \(j/40\) external
neighbours, at most \(j/10\) edges cross. The probability of
such a set of size \(j\) is therefore at most
\[
 \frac{4e^{j/49}}{\binom dj}
   \sum_{i\le j/10}\binom{2d}{i}
 \ \le\ 4\left[e^{1/49}(20e)^{1/10}(j/d)^{9/10}\right]^j .
\]
Here \(\binom dj\ge(d/j)^j\), and weighting the sum by
\((j/(20d))^i\) gives the upper estimate by the binomial theorem.
The bracket tends to zero at each fixed \(j\) and is bounded by
a constant strictly below one at \(j=d/2\). Summing gives \(o(1)\),
as required for their Theorem~1.

\paragraph{Building a pairing from a prescribed graph.}
There is a complementary deterministic construction that realizes
the entire table polynomial of a chosen graph. Take the
degree-sixteen graph on \(r\)
vertices of Lemma~\ref{lem:mean-width-graph-bound}, for sufficiently
large even \(r\) with \(16r\le d\). Make one factor per incidence,
including both occurrences of a loop. Group the factors into blocks
of sixteen by vertex on the first path and into pairs by labelled
edge on the second. Append the remaining \(d-16r\) factors to both
orders. These two lists specify the pairing.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\a/\b in {0/ue/ue,2.4/uf/ve,4.8/ve/uf,7.2/vf/vf}{
 \node[draw=ink,rounded corners=2pt,minimum width=9mm] at (\x,1.3) {\(\a\)};
 \node[draw=ink,rounded corners=2pt,minimum width=9mm] at (\x,0) {\(\b\)};
}
\foreach \x/\y in {0/0,2.4/4.8,4.8/2.4,7.2/7.2}
 \draw[ink,densely dotted] (\x,1.02)--(\y,0.28);
\foreach \x/\a/\b in {0/{(a,b)}/a,4.8/{(a,b)}/b}{
 \draw[teal,thick] (\x+0.45,1.3)--node[above]{\(\a\)}(\x+1.95,1.3);
 \draw[rust,thick] (\x+0.45,0)--node[below]{\(\b\)}(\x+1.95,0);
}
\foreach \y in {0,1.3}
 \draw[ink,dashed] (2.85,\y)--node[above,fill=white,inner sep=1pt]{\(n\)}(4.35,\y);
\node[anchor=east,text=teal] at (-0.65,1.3) {Vertex order};
\node[anchor=east,text=rust] at (-0.65,0) {Edge order};
\end{tikzpicture}

\small Two parallel edges \(e,f\) between \(u,v\) illustrate the
two orders. Dots match occurrences of the same factor. The first
path carries the tuple of labels and the second carries one label
at a time. Dashed transitions are pinned.
\end{center}

Put \(m=\lfloor L/16\rfloor\), so the tuple of sixteen \(m\)-bit
words fits in one state. Require the internal states of each
vertex block to encode the same tuple. The internal state of an
edge pair carries one \(m\)-bit word. Pin every other state to
\(n\), including those in the padding. Each incidence factor checks
the code ranges, pins and equalities at its position, and compares
its entry of the vertex tuple with the edge word. Set an invalid
entry to zero. On success use the table variable of the tuple at
the first factor of the vertex block and one elsewhere, including
valid padding. Thus each edge labeling has exactly one extension
and the projected polynomial is \(g_{r,m}\) of
Lemma~\ref{lem:mean-width-graph-bound}.

With \(\gamma=1/300\) and \(\kappa=\gamma/128\), take \(r\)
the largest even integer at most
\[
 \min\{d/16,\ \eta L/\sqrt{\ln L}\},
\]
where \(\eta>0\) is an absolute constant small enough that
\(\kappa m>2r\sqrt{\pi\ln(16r)}\). Such a choice works since
\(m\ge L/32\) and \(\ln(16r)\le2\ln L\) for large \(L\).
The degree drops from \(d\) to \(r\). As in
\eqref{eq:pairing-block-price}, Proposition~\ref{prop:drop-cost}
and the graph bound give
\[
 \log_2 s_d(H^\sigma_{n,d})>
 \tfrac12 m\sqrt{\gamma r}-\log_2\bigl(2(d-r+1)\bigr).
\]
Since \(d\le n\), the loss is \(O(L)\). Increasing \(d_0\) makes
\(r\) uniformly large enough to absorb it. This gives the same
order of lower bound with a pairing specified by the graph.

In fixed characteristic \(\chi\) the triangular pairing also gives
a stronger bound at large degrees. Put \(k=\lceil L^{A_\chi}\rceil\)
as in Theorem~\ref{thm:quasipolynomial-clique-bound}. For
\(\binom{k+1}{2}\le d\le n\), append dummy steps to both orders,
pin their states to \(n\) and put one on valid dummy steps.
Set the loop variables to one to obtain \(L_{n,k}\).
By Proposition~\ref{prop:drop-cost} the degree drop needs only
\(d-\binom{k}{2}+1\) copies, so for this
pairing and all sufficiently large \(n\) in the given characteristic,
\[
 \log_2 s_d(H^\sigma_{n,d})=\Omega\bigl(L^2/(\log L)^2\bigr).
\]

\begin{corollary}\label{cor:hypercomputant-degree}
The family \(H_{n,d}\) cut off to zero for \(d>n\) lies in
\(\mathrm{VW}[1]\setminus\mathrm{VFPT}\) over every field.
It admits no fixed-parameter bound on affine branching-program
size either. Its circuit and branching-program width exponents for fixed \(d\)
are both \(\Omega(\sqrt d)\) as \(d\to\infty\), for the scalar and
for the whole matrix.
\end{corollary}

\begin{proof}
For positive degrees we use the two-path test of
\cite[Lemma~7.3, p.~30]{Ikenmeyer2026Kronecker} with explicit
parameter substitutions. Index Boolean choices by pairs of steps,
one in each of two paths with layers in \([n]\) and states in \([n]\).
A choice specifies both layers and both transitions. For each
incompatible pair of choices \(i,j\) include the factor \(1-b_i b_j\).
Incompatibility means using the same layer on either path, or
disagreement of states at consecutive layers on either path.
Also include \(1-b_i+b_i X_i\) for each choice. Use one product
for all factors and sum over vectors of weight \(d\). Substitute
zero for variables on choices outside the first \(d\) layers or
violating the specified endpoints, and for all variables if \(d>n\).
Thus the product circuit before substitution depends only on \(n\)
and has polynomial size, constant depth and weft one. Surviving sets
use each layer exactly once on each path. They give exactly the
pairings and paths in the formula for \(H_{n,d}\).

For a cost \(A(n,d)\) its exponent is
\(\inf\{a:A(n,d)=O_d(n^a)\}\).
Theorem~\ref{thm:hypercomputant-exponents} gives the assertion for
circuit cost and rules out any fixed-parameter bound by taking \(d\)
large and then letting \(n\) grow. A width-\(w\) homogeneous
branching program has \(O(dw^2)\) linear edge forms in at most
\(d^2n^4\) variables, after combining parallel edges.
Evaluating the forms and then the program costs
\(O(d^3 n^4 w^2)\) binary operations. Hence the width exponent is
at least \((c\sqrt d-4)/2\). Taking the bottom-right entry transfers
both lower bounds to the matrix. Similarly an affine branching
program with \(s\) internal vertices has at most \((s+2)^2\) edge
forms after merging parallel edges. A fixed-parameter size bound
would again give a fixed-parameter circuit bound. This proves
nonmembership in Ikenmeyer's \(\mathrm{VBFPT}\) over
\(\mathbb C\) \cite[pp.~25, 30]{Ikenmeyer2026Kronecker}.

Over \(\mathbb C\) these bounds imply the unboundedness in
\cite[Definition~5.1, p.~19, and Claim~7.5, pp.~30--31]{Ikenmeyer2026Kronecker}
and the stronger growth \(\xi_d/\log d\to\infty\) in the hypothesis
of \cite[Proposition~7.11, p.~32]{Ikenmeyer2026Kronecker}, where
\(\xi_d\) denotes the matrix width exponent. These are bounds for
computing the polynomial itself. They make no assertion about
computing its Boolean support.
\end{proof}

\clearpage
\section{Circuit lower bounds for powers in every characteristic}
\label{sec:power-lower}

Let \(p>0\) be the characteristic of the field. A circuit for
\(f^p\) gives each variable exponent a factor of \(p\), but
removing that factor from the output exponents need not be a
circuit operation. Even if \(f\) has degree one in each of
\(d\) blocks, a product gate for \(f^p\) can use every block
on both sides. The balanced cut in Lemma~\ref{lem:balanced-cut-reconstructed}
then gives no separation of the rows. We prove a lower bound
without removing the power. The argument also covers growing
powers and arbitrary additional factors.

Use the full and degree-component geometric border sizes of
Section~\ref{sec:homogenization}. The \emph{characteristic part}
of \(e\ge1\) is \(p^{v_p(e)}\), with value one in characteristic
zero. Logarithms denoted by \(\ln\) are natural.

\begin{theorem}[Multiples and powers]\label{thm:all-power-bounds}
There are absolute \(a,c>0\) with the following property.
For every fixed characteristic \(\chi\) there are \(A_\chi,N_\chi\)
such that, over every field of that characteristic and for
\(N\ge N_\chi\), we may take \(F\) to be any of
\begin{itemize}
\item the directed Hamiltonian-cycle polynomial \(\HC_N\),
or the permanent \(\PER_N\) if \(\chi\ne2\),
\item \(L_{N,K},C_{N,K},V_{N,K}\) or \(V_{N,K}(1-E,Y)\),
provided \(\min(K,N-K)\ge\lceil(\log_2N)^{A_\chi}\rceil\).
\end{itemize}
Let \(H\ne0\) contain \(F\) with multiplicity \(e\ge1\)
and let \(Q\) be the characteristic part of \(e\). If
\(u=\ln(2Q)\le a\sqrt{\ln\ln N}\), then
\begin{equation}\label{eq:all-power-cost}
       \ln(1+B_{\rm all}(H))\ \ge\ (\ln N)^{1+c/u}.
\end{equation}
There is no bound on the degree or the extra variables of \(H\).
For a homogeneous \(H\) of polynomially bounded degree the
same inequality holds for \(B_{\deg H}(H)\), allowing the
threshold to depend also on the polynomial bound.
\end{theorem}

In particular every fixed positive power of \(\HC_N\) needs
superpolynomial circuit size over each fixed field. The power
may be divisible by the characteristic. Even at the stated
upper limit on \(u\), the ratio of the right side of
\eqref{eq:all-power-cost} to \(\ln N\) tends to infinity.
The conclusion for \(Q=1\) also follows with a stronger rate
from Chapter~I. Equation~\eqref{eq:powered-clocks} gives
stronger estimates under its respective hypotheses.

\paragraph{Plan of proof.}
We use the two cases of OpenAI
\cite[Theorems~3.1 and~12.2]{OpenAICircuit2026} for
\(\mathcal X_\chi\) from Section~\ref{sec:observable-entropy}.
In the expansion case we already have the first proof of
\eqref{eq:powered-clocks}. In the other case we will prove a
bound that uses only specific coefficients. A tree contributing
to one of these coefficients is split into small pieces.
A variable appearing in several pieces requires the same index
in all of them. We join the corresponding rows by a graph and
adapt the lamp construction of
\cite[\S7]{OpenAICircuit2026} to put adjacent rows close together.
One placement of the output rows must work for every possible
tree. At this placement the cost of sharing an index will be
small compared with the saving in sending it to the output.

\subsection{One set of row sites for a list of graphs}

Assume for now that \(\mathcal X_\chi\) has no uniform expanding
graph family. Work in the subclass \(\mathcal M\) of
Theorem~\ref{thm:product-subclass}. In particular we may take
finite quadratic products, rescale, and pass to completed tangent
cones. Write \(\rho\) for distance. In a metric cone with tip
zero use the pairing
\(\langle x,z\rangle=(\|x\|^2+\|z\|^2-\rho(x,z)^2)/2\).

\begin{lemma}[Simultaneous placement for graphs]\label{lem:graph-report}
Let \(G_1,\ldots,G_L\), \(L\ge1\), be simple graphs of maximum
degree at most \(\Delta\) on the same \(d\) vertices. Write
\(m=\log_2 d\). For all sufficiently large \(d\) there is a
Hadamard cone in \(\mathcal M\) with unit points \(x_i\) of
uniform barycenter zero and points \(z_{\ell i}\) satisfying,
for each \(\ell\),
\begin{align*}
 \sum_{i=1}^d\langle x_i,z_{\ell i}\rangle
    &\ge c_0d\sqrt m,&
 \|z_{\ell i}\|&\le C\sqrt{m+\log_2 L},\\
 \rho(z_{\ell i},z_{\ell j})&\le\sqrt m
      &&\text{for all \(i,j\)},\\
 \rho(z_{\ell i},z_{\ell j})&\le\sqrt{\log_2(2+\Delta)}
      &&\text{if \(ij\in E(G_\ell)\)}.
\end{align*}
The constants are absolute.
\end{lemma}

\paragraph{Proof outline.}
A binary report distinguishes two suppliers in
Theorem~\ref{thm:binary-lamp-certificate}. Here each letter of a
report names the row itself. Changing a letter to a neighbor
costs only the number of bits for a neighbor index. We record
the changes in order at each position, postponing the transmission
of the positions until the report is used. This permits one
batch of full letters, with no hashing.

\begin{proof}
We first fix any probability law \(\pi\) on the list.
Let \(M\) be a sufficiently large absolute integer and put
\[
 R=2+\lceil\log_2 M\rceil+\lceil(\log_2 L)/m\rceil,
 \qquad S=Rm,\qquad A=\mathbb Z/(d^R).
\]
Fix a bijection of \([d]^R\) with \(A\). A state consists of an
array \(g\in A^M\), a graph index \(\ell\), and a report
\(h\in[d]^R\). The reversible moves and their costs are
\[
\begin{array}{ll}
 \text{replace a single letter by a neighbor in \(G_\ell\)}
      &\log_2(2+\Delta),\\
 \text{replace a single letter arbitrarily}&m,\\
 \text{reset the graph index and the entire report}&S,\\
 \text{add or subtract \(h\) at one array position}&R .
\end{array}
\]
We may decrease \(\Delta\) to \(d-1\). These costs lie in
\([1,S]\), and the graph is connected. Keep parallel moves
if necessary. The demand joins two independent uniform arrays
with both auxiliary states fixed at one reference pair.

We check the entropy premise of Lemma~\ref{lem:lamp-entropy-placement}
in the form of \cite[Lemma~7.3, pp.~32--33]{OpenAICircuit2026}.
The proof there uses only the edge costs, connectedness,
the demand, and the bound on the entropy rate. Send the initial
state once and a bounded number of bits for each move type,
including a hold. A reset is sent in full, at cost \(O(S)\)
since \(\log_2 L\le S\). It discards all pending letter changes.
Between resets a decoder knows the graph. At an array move,
send the following data for the letter positions in order.
At each position send the count of pending changes in unary,
terminated by a zero. List these changes chronologically, each
with one type bit and either the neighbor number in a fixed order
or the new letter. The letter at the start of the list is known,
so each neighbor number can be decoded. Refresh the decoder's
copy and send the array address and sign.

The unary terminators and the address cost \(O(R)\) bits per
array move. The rest costs \(O(\log_2(2+\Delta))\) per neighbor
change and \(O(m)\) per arbitrary change. Changes at different
positions commute, and no change is charged twice. This record
decodes the whole array process, even if it leaves the last
unused report undetermined. For a symmetric edge law with
several moves realizing the same step, draw the move conditionally
on the step. The expected cost is then the cost of the edge law.
The initial description disappears on dividing by path length,
and every unpadded move costs at least one. Thus the array entropy
rate of the padded walk is bounded by an absolute constant times
the mean unpadded cost, independently of \(M,R,L\).

The cited lemma gives a placement \(P(g,\ell,h)\) in
\(\mathcal M\) satisfying the squared edge bounds, with mean
squared demand distance at least \(c_1MS\). Put
\[
 T(g,h)=\operatorname{bar}_{\ell\sim\pi}P(g,\ell,h).
\]
For each fixed \(h\), the reset bound puts \(T(g,h)\) within
\(\sqrt S\) of the reference point for \(g\).
For independent uniform \(g,g'\) the root mean square distance
between \(T(g,h)\) and \(T(g',h)\) is therefore at least
\((\sqrt{c_1M}-2)\sqrt S\). Take \(M\) large enough for
this to be at least \(\tfrac12\sqrt{c_1MS}\).

Choose independent uniform \(g,j,U,H\) in
\(A^M,[M],[d]^R,[d]^R\) respectively, and write
\(\widetilde g=g+e_jU\). Use
\(\|D\|_2=(\mathbb E D^2)^{1/2}\) for a random distance.
By coordinate exchange \eqref{eq:entropy-coordinate-exchange}
on the \(M\) array positions,
\[
 \big\|\rho(T(g,H),T(\widetilde g,H))\big\|_2
          \ge \tfrac12\sqrt{c_1 S}.
\]
Indeed the increment at \(j\) resamples that entry independently.
With report \(U\), the same increment has distance at most
\(\sqrt R\) by coupling the two barycenters at equal graph
indices. The array \(\widetilde g\) is uniform independently
of \(U,H\). The two report changes in the following diagram
therefore have equal root mean square length \(J\).
\begin{center}
\begin{tikzpicture}[font=\small]
\node (a) at (0,1.55) {\(T(g,H)\)};
\node (b) at (6.2,1.55) {\(T(g,U)\)};
\node (c) at (6.2,0) {\(T(\widetilde g,U)\)};
\node (d) at (0,0) {\(T(\widetilde g,H)\)};
\draw[->,teal,thick] (a) -- node[above]{install \(U\), \(J\)} (b);
\draw[->,ink,thick] (b) -- node[right]{\(\le\sqrt R\)} (c);
\draw[->,teal,thick] (c) -- node[below]{restore \(H\), \(J\)} (d);
\draw[->,densely dashed,rust] (a) -- node[left]{\(\ge\tfrac12\sqrt{c_1 Rm}\)} (d);
\end{tikzpicture}

\small The same array increment with an independent report and with
its own word. All lengths are root mean squares.
\end{center}
The triangle inequality gives \(2J+\sqrt R\ge\tfrac12\sqrt{c_1Rm}\),
so \(J^2\ge c_2 Rm\) for sufficiently large \(d\).
Apply \eqref{eq:entropy-coordinate-exchange} this time to the
\(R\) letters, conditional on \(g\). Some fixed array, letter
position and setting of the other letters give, with \(h(i)\)
denoting the resulting word at letter \(i\),
\[
 z'_{\ell i}=P(g,\ell,h(i)),\qquad
 u_i=\operatorname{bar}_{\ell\sim\pi}z'_{\ell i},\qquad
 \frac1{d^2}\sum_{i,j}\rho(u_i,u_j)^2\ge c_2m .
\]
The two kinds of letter changes give the two distance bounds of
the lemma for \(z'\). Their entire set has diameter at most
\(\sqrt S\) by resets.

For clarity we give the passage from this average to the common
placement, following \cite[\S7.4, pp.~35--36]{OpenAICircuit2026}.
Let \(p=\operatorname{bar}_i u_i\) and
\(\sigma^2=d^{-1}\sum_i\rho(p,u_i)^2\ge c_2m/4\).
In the completed tangent cone at \(p\) put \(x_i=\log_p(u_i)/\sigma\)
and \(z_{\ell i}=\log_p(z'_{\ell i})\). By
Lemma~\ref{lem:tangent-cone-realization} the cone belongs to
\(\mathcal M\). First variation gives barycenter zero for the rows,
whose mean squared norm is one. The logarithm contracts distances,
and \(p\) is in the closed convex hull of the \(z'\), so the
radius bound is \(\sqrt S\). The barycenter variance inequality
at \(p\) for the law of \(z'_{\ell i}\) gives
\[
 \mathbb E_\pi\langle x_i,z_{\ell i}\rangle
          \ge \rho(p,u_i)^2/\sigma.
\]
Thus every law admits expected total score at least \(d\sigma\).
The strict lower bounds at half the common guaranteed score
give an open cover of the probability simplex. Choose a finite
subcover and apply finite minimax to its score vectors. A convex
combination of configurations then achieves that half bound for
each graph. Realize the combination by a quadratic product,
scaling each factor by the square root of its coefficient.
Pairings add, barycenters are coordinatewise and the bounds on
squared distances are preserved.

Finally include all cyclic translates of the graphs before this
construction. Take the normalized product over the \(d\) shifts,
using \(x_{i+t}/\sqrt d\) in coordinate \(t\), and the supplier
at \(i+t\) for the graph whose edges are the translates by \(t\)
of those of \(G_\ell\), scaled the same way. All rows now have
norm one. The scores are averaged and each adjacency is preserved.
The list length is at most \(dL\), so
\(S=O(m+\log_2 L)\) as claimed.
\end{proof}

\subsection{Prescribing only the coefficients with repeated row indices}

Let \(d\) be sufficiently large and even, \(w=d^2\), and let
\(T=T_{d,w}\) be the binary tensor of
Theorem~\ref{thm:binary-exterior-tensor}, of side \(q_0\) with
\(w\le\ln q_0\le Cw\). Use \(d\) rows of variables
\(X_{ij}\), \(1\le j\le q_0\). For positive integers
\(q_i\le Q\) write \(D=\sum_i q_i\). The linear map
\[
  \mathcal R_{\boldsymbol q}:K[X]_D\longrightarrow
             (K^{q_0})^{\otimes d},\qquad
  \mathcal R_{\boldsymbol q}(P)_{j_1,\ldots,j_d}
    =\left[\prod_{i=1}^d X_{i,j_i}^{q_i}\right]P
\]
is defined over every field \(K\). Here \(K[X]_D\) denotes the
homogeneous forms of degree \(D\). We impose no conditions on the
other coefficients.

\begin{proposition}[Repeated coefficients]\label{prop:repeated-price}
In the absence of a uniform expanding graph family for
\(\mathcal X_\chi\), let \(T\) belong to the Zariski closure of
the images under \(\mathcal R_{\boldsymbol q}\) of degree-\(D\)
components of circuits of size at most \(s\) in characteristic
\(\chi\), over the algebraic closure. There are absolute \(a_0,b_0>0\)
such that, for \(u=\ln(2Q)\le a_0\sqrt{\ln d}\),
\begin{equation}\label{eq:repeated-price}
                 \ln(1+s)\ge w\exp(b_0\ln d/u).
\end{equation}
In particular the bound holds for \(s=B_{dQ}(g_T^Q)\)
for every such integer \(Q\), whether or not it is a
characteristic power.
\end{proposition}

\paragraph{Proof outline.}
A tree shape determines where the gates can be cut. Row names on
its leaves determine which pieces must agree on a letter. Neither
requires a gate name. We can therefore charge the choice of shape
and rows once, keeping the gate names as internal wires. The cost
of those wires decreases as the pieces grow. The competing cost
of agreement grows only with the logarithm of the maximum degree
of the graph of a piece and its rows.

\begin{proof}
\emph{The circuit as a sum over trees.}
Work over an algebraically closed field with compatible prices
as in Section~\ref{sec:no-expansion-circuit-estimate}. A further
extension of scalars preserves the asserted closure membership.
For each actual circuit use the table of
Lemma~\ref{lem:full-parse-table}
\cite[Lemma~16.1, pp.~65--66]{OpenAICircuit2026} with \(d q_0\)
variables. Explicitly, with \(G\le C(1+s+d q_0)\) slots, its linear
forms are \(P_{g,1}=\sum_{i,j}A_{gij}X_{ij}\). For \(2\le t\le D\),
\[
 P_{g,t}=\sum_{h=1}^{t-1}\sum_{a,b=1}^G
               B_{g,t,h,a,b}P_{a,h}P_{b,t-h}.
\]
Indeed, at fixed positive degree eliminate additions and products
by degree-zero components in gate order. Only products of two
smaller positive degrees remain, or linear inputs for degree one.
This uses one slot per gate or input, irrespective of \(D\).
The output slot is fixed.

Expand the recursion by ordered full binary trees with \(D\)
leaves. Mark each leaf by its row \(i\), with exactly \(q_i\)
leaves of row \(i\). For entry \(\boldsymbol j\), each leaf
marked \(i\) uses \(A_{g,i,j_i}\). An internal node uses the
displayed \(B\) for the sizes of its two subtrees and the
three slot labels. Sum over the slot on each tree edge.
This gives the selected coefficient on summing over marked
trees. The child order belongs to the recursion. There is
no ordering of copies within a row beyond their positions in
the tree, and no extra factorial. The number \(L\) of marked
trees is at most \((4d)^D\) by the binary tree count.

\emph{Pieces and shared letters.}
Fix an integer \(2\le r\le d\). Process a tree from its leaves
upward, joining each node to the uncut remainders of its children.
As soon as a remainder has at least \(r\) nodes, cut its edge
to its parent if present. Each piece has at most \(2r-1\)
nodes and all but possibly the root piece have at least \(r\).
There are at most \(2D/r\) cut edges.

In each piece \(B\) containing leaves choose one of their rows
\(i(B)\), for instance the first in tree order. Use row one
for a piece without leaves. On \([d]\) join each leaf row of
\(B\) to \(i(B)\), omitting loops and repetitions. A given row
belongs to at most \(Q\) pieces with leaves of that row, so the
maximum degree is at most \(2rQ\). A leafless piece adds no
edge. This supplies one graph per marked tree.

\begin{center}
\begin{tikzpicture}[font=\small,
 block/.style={draw=ink,rounded corners=2pt,minimum width=24mm,minimum height=8mm},
 dot/.style={circle,draw=teal,fill=white,inner sep=2pt}]
\node[block] (a) at (0,0) {\(B_1:(1,2)\)};
\node[block] (b) at (3.4,0) {\(B_2:(3,2)\)};
\node[block] (c) at (6.8,0) {\(B_3:(4,1)\)};
\draw[ink,thick] (a) -- node[below]{\(G\)} (b);
\draw[ink,thick] (b) -- node[below]{\(G\)} (c);
\node[dot] (i) at (0,1.45) {\(1\)};
\node[dot] (j) at (1.7,1.45) {\(2\)};
\node[dot] (k) at (3.4,1.45) {\(3\)};
\node[dot] (l) at (6.8,1.45) {\(4\)};
\draw[teal,thick] (i)--(j)--(k);
\draw[teal,thick] (i) to[bend left=22] (l);
\draw[ink,dotted] (i)--(a) (k)--(b) (l)--(c);
\draw[rust,thick,dashed] (a.north east)--(j)--(b.north west);
\node[anchor=west,teal] at (7.4,1.45) {row graph};
\node[anchor=west,ink] at (8.2,0) {pieces};
\end{tikzpicture}

\small A path of pieces, with the first listed leaf row as
representative. Row \(2\) uses one diagonal on sites \(2,1,3\)
(dashed incidences). Row \(1\) uses sites \(1,4\).
The horizontal wires carry gate slots, independently of the letters.
\end{center}

Take the common placement of Lemma~\ref{lem:graph-report}.
As in Section~\ref{sec:no-expansion-circuit-estimate}, append a
spare Hilbert factor at coordinate zero and use homogeneous prices.
Put \(m=\log_2 d\). For a marked tree \(\ell\), abbreviate
\(z_i=z_{\ell i}\) and put \(y_i=\tau z_i\), with
\[
               \tau=\frac{\eta}{dQ\sqrt m}
\]
for a small absolute \(\eta>0\). Contract each piece at
\(y_{i(B)}\), leaving the cut slots as wires. These cost at most
\[
             \frac{2dQ}{r}\,\tau\sqrt m\,\ln G
\]
in all. For each row \(i\) supply a single dimension-\(q_0\)
diagonal on \(y_i\) and on the sites of all pieces containing
a leaf of that row. A local map can repeat a basis letter within
a site by \(e_j\mapsto e_j^{\otimes t}\), extended linearly.
The sites are at most \(Q+1\) in number and lie in the ball
of radius \(\tau\sqrt{\log_2(2+2rQ)}\) about \(y_i\).
By Lemma~\ref{lem:ball-diagonal-rate}
\cite[Lemma~2.2, pp.~8--9]{OpenAICircuit2026} the total cost
of these diagonals is at most
\begin{equation}\label{eq:shared-row-diagonal}
             C\tau d w\sqrt{u\ln(2+2rQ)} .
\end{equation}
A single site costs zero. At each piece apply the local functional
given by its table entries, summing over all its internal slots.
Keep one free copy of the row letter at \(y_i\). The coefficient
array is exactly the contribution of the marked tree. In particular
the cost in \eqref{eq:shared-row-diagonal} concerns the original
letters, before any change of basis.

\emph{The saving.}
Choose the row maps of Theorem~\ref{thm:binary-exterior-tensor}
at the common output sites \(x_i\). Their tensor product takes
\(T\) to \(\widehat U\). Apply these same maps to the free copies
at \(y_i\) in each term. This cannot increase its ordinary price.
Write \(\mathcal F\) for the function in that theorem and
\(r_i=\rho(x_i,y_i)\). By \eqref{eq:weighted-transport} and
\eqref{eq:binary-partition} the additional charge for the
weighted price at the outputs is at most \(\sum_i\mathcal F(r_i)\).

Since \(\ln L=O(dQm)\), we have \(\|z_i\|^2\le C dQm\),
so \(\tau\|z_i\|\le C\eta/\sqrt{dQ}\). The cone distance
formula gives, uniformly,
\[
 r_i=1-\tau\langle x_i,z_i\rangle+O(\tau^2\|z_i\|^2).
\]
Using \(r_i\in[1/2,2]\), \eqref{eq:binary-derivatives} and
Lemma~\ref{lem:graph-report}, we obtain
\begin{align*}
 \sum_i\mathcal F(r_i)
  &\le d\mathcal F(1)-c_1\tau d w\sqrt m
                        +C\tau^2w d^2 Qm\\
  &\le d\mathcal F(1)-c_2\tau d w\sqrt m .
\end{align*}
In the last line fix \(\eta\) small, since the error divided by
\(\tau d w\sqrt m\) is at most \(C\eta\).

Summing the terms costs \(O(\sqrt m\,\ln L)\) by
\eqref{eq:weighted-sum} and Lemma~\ref{lem:ball-diagonal-rate}
at the unit rows. These estimates apply to actual circuits
and depend on \(s\) only through the slot bound. The selected
coefficient map and the fixed row maps are linear. The weighted
price sublevels are Zariski closed by
Lemma~\ref{lem:weighted-price-rules}. Thus the same upper bound
holds for \(\widehat U\) under the closure hypothesis of the
proposition. Its lower bound \eqref{eq:binary-high-price}
cancels the term \(d\mathcal F(1)\), leaving
\begin{equation}\label{eq:occurrence-costs}
 c_2\tau d w\sqrt m\ \le\
 C\left(
      \frac{\tau dQ\sqrt m}{r}\ln G
      +\tau d w\sqrt{u\ln(2+2rQ)}
      +dQm^{3/2}+d+m^5
   \right).
\end{equation}
Here we may use the common integer slot bound
\(G=\lceil C'(1+s+d q_0)\rceil\) for all circuits. No gate
label has been charged to the choice among the \(L\) trees.

\emph{Choosing the piece size.}
Take \(r=\lfloor\exp(b\ln d/u)\rfloor\), first choosing a
small absolute \(0<b<\ln 2\), then a sufficiently small
\(a_0>0\). For \(u\le a_0\sqrt{\ln d}\) we have
\(2\le r\le d\) eventually and
\[
 u\ln(2+2rQ)\le b\ln d+3u^2
                         \le (b+3a_0^2)\ln d .
\]
Thus the diagonal charge in \eqref{eq:occurrence-costs} is at most
a quarter of the left side. The last three terms together are
\(o(w/Q)\), since \(w=d^2\) and \(Q\le\exp(a_0\sqrt{\ln d})\).
The left side is \(c_2\eta w/Q\). It follows that
\[
 \ln(1+s)+O(w)\ \ge\ \ln G\ \ge\ c_3w\,r/Q.
\]
For \(a_0^2\le b/2\),
\(r/Q\ge \exp(b\ln d/u-u)\ge\exp(b\ln d/(2u))\)
for large \(d\). Reducing the exponent constant absorbs the
additive \(O(w)\) and the fixed coefficient. This proves
\eqref{eq:repeated-price}.

Finally, in \(g_T^Q\) a term giving
\(\prod_i X_{i,j_i}^Q\) must choose the very same row tuple in
all \(Q\) copies. Its coefficient is
\(T_{j_1,\ldots,j_d}^Q=T_{j_1,\ldots,j_d}\) since \(T\) is binary.
No property of the mixed coefficients is required.
\end{proof}

\subsection{Returning to the complete polynomials and the two ends of clique}

\begin{proof}[Proof of Theorem~\ref{thm:all-power-bounds}]
We reduce to a power of one of two explicit forms. We keep
track of the loss in the logarithm since the power is allowed
to vary with \(N\).

\emph{The cost of the reduction.}
All the factors in the statement are absolutely irreducible
by the proofs of Corollaries~\ref{cor:orbit-multiples}
and~\ref{cor:clique-multiples}. Apply
Theorem~\ref{thm:multiple-transfer} with \(s=B_{\rm all}(H)\).
Since \(\deg F=O(N^2)\) and \(Q\le N\) for large \(N\),
\[
                     1+B_{\rm all}(F^Q)\le N^{O(1)}(1+s).
\]
For \(F=\HC_N,\PER_N\) retain this output. For the other
four choices undo the affine change of edge variables if present,
then set all vertex weights to one. The result is \(L_{N,J}^Q\)
for \(J=K\) or \(N-K\). If \(J>N/2\), put \(n=N-1\).
By \eqref{eq:star-complement},
\[
   L_{N,J}(X;A)^Q-L_{N,J}(X;0)^Q
                    =E^{(J-2)Q}L_{n,N-J}(X)^Q .
\]
This is where we need \(Q=1\) or a characteristic power.
Lemma~\ref{lem:removecommon} removes the common monomial,
at polynomial cost also for the powered instance. Indeed the
new degree and the total exponent removed are \(O(QN^3)\),
and the substituted stars are monomials of degree \(O(N^2)\).
Use Proposition~\ref{prop:approximation-maps} to pass back to
full approximation. We are left with \(L_{n,k}^Q\) for
\(n=N\) or \(N-1\), \(k=\min(K,N-K)\le n/2\).

In either case, if \(P\) is the homogeneous form given by a
variable and constant projection of the unpowered polynomial
now at hand, then
\begin{equation}\label{eq:powered-transfer-all}
       \ln(1+B_{Q\deg P}(P^Q))
          \le \ln(1+s)+O(\ln N).
\end{equation}
Substitution acts on the full approximation before degree
selection. All the projections below have polynomially bounded
input and output degrees. In characteristic zero \(Q=1\),
so Theorems~\ref{thm:complete-polynomial-border-bound}
and~\ref{thm:quasipolynomial-clique-bound}, with the singleton
padding of Section~\ref{sec:all-cliques}, already suffice.
Henceforth the characteristic is positive.

\emph{No uniform expansion.}
Write \(v=\ln N\), choose a small absolute \(\kappa>0\), and
take \(d\) the largest even integer at most \(\kappa\sqrt v\).
Then \(w=d^2=\Theta(v)\). Use \(P=g_{T_{d,w}}\).
The address and gate tests at the end of
Section~\ref{sec:no-expansion-circuit-estimate} give a
variable and constant projection from Hamiltonian cycle, and
from permanent outside characteristic two, of order at most
\(\exp(Cw)\). Indeed the entry computation takes time polynomial
in \(w\), and the row selectors cost \(O(d q_0\log q_0)\).
Decrease \(\kappa\) so that this order is at most \(N\)
and use the padding there.

For clique use the same binary address predicate. By
Lemma~\ref{lem:clique-trace-compatibility} its compatible sum
has \(w^{O(1)}\) sites and at most \(dq_0+w^{O(1)}\) alphabet
vertices. Choose \(\kappa\) so that \(q_0\le N^{1/4}\).
Take \(A_\chi\) sufficiently large for \(k\) to exceed the
site count by at least one. With an anchor and singleton
padding at most \(dq_0+w^{O(1)}+k\le n\) vertices suffice.
Lemma~\ref{lem:compatibility-to-ordinary-clique} gives the
projection to the very same \(P\).

For large \(N\), \(\ln d\ge(\ln v)/3\). Take
\(a\le a_0/\sqrt3\). Proposition~\ref{prop:repeated-price}
and \eqref{eq:powered-transfer-all} now give
\[
             \ln(1+s)+O(v)\ge c_1v\exp(b_0\ln v/(3u)).
\]
The exponential factor tends to infinity uniformly in the
allowed range. Reducing the exponent constant gives
\eqref{eq:all-power-cost}.

\emph{Uniform expansion.}
This is hypothesis \(\mathrm E\) of \eqref{eq:powered-clocks}.
For Hamiltonian cycle and the indicated permanent, the bound
there suffices because \(Q=N^{o(1)}\). For clique, use the
intermediate signed polynomial bound in the proof under
\(\mathrm E\). There are \(b,\sigma>0\) for which
\[
   B_{tQ}((P_t^*)^Q)>2^{t^\sigma}
                 \qquad(Q\le t^{b/2},\ t\text{ sufficiently large}).
\]
Choose \(t=\lceil v^B\rceil\) with \(B\sigma>2\).
Then \(Q\le\exp(a\sqrt{\ln v})\le t^{b/2}\) eventually.
As in Theorem~\ref{thm:quasipolynomial-clique-bound},
the signed computation uses polynomially many sites and
vertices in \(t\), with one weight per bit and the final
sign. The exponent \(A_\chi\) can be taken large enough
that \(k\) accommodates these sites and the anchor. With
singleton padding the number of vertices is at most
\(v^{O(1)}+k\le n\). Apply \eqref{eq:powered-transfer-all}
with \(P=P_t^*\). The resulting bound is stronger than
\eqref{eq:all-power-cost} for small absolute \(c\).

Finally if \(H\) is homogeneous of polynomially bounded degree,
Proposition~\ref{prop:approximation-maps} costs \(O(\ln N)\)
in the logarithm. Taking a smaller absolute \(c\) at the outset
absorbs this loss as well.
\end{proof}

The proof does not give a procedure for extracting \(p\)-th
roots of general circuits. It also leaves open here whether
\(\HC_N^Q\) needs superpolynomial size throughout the larger
range of characteristic powers \(Q\le N^\delta\) for some
fixed \(\delta>0\) in each positive characteristic.
The two rates in \eqref{eq:powered-clocks} treat that range
in their stated cases. In \eqref{eq:occurrence-costs}, choosing
\(r\) large compared with \(Q\) makes the diagonal term too
large for this estimate once \((\ln Q)^2\) is large compared
with \(\ln d\).

\clearpage
\section{Clique exponents from three factors and a Vandermonde determinant}
\label{sec:edge-exterior}

At a multiplication gate one can keep \emph{both} input factors
and the polynomial describing the uses of the gate. All three
factors share the same gate index. We use its price on a triangle
to bound the exponent of the clique coefficient tensor in
Zhou's Problem~8.4 \cite[pp.~148--149]{HuanyiZhouSpectral2026}.
In the notation of Theorem~\ref{thm:both-exponents}, put
\[
 \beta_d=
 \begin{cases}
  \sqrt{d+2}/2& d\ \text{even},\\
  (d+1)/(2\sqrt d)& d\ \text{odd}.
 \end{cases}
\]

\begin{theorem}[Pair tables and higher arities]\label{thm:edge-exterior}
For every field and \(2\le r<d\),
\begin{equation}\label{eq:edge-exponent}
 \liminf_{n\to\infty}
 \frac{\ln(1+B_{\binom dr}(P_{d,r}(n)))}{\ln n}
                \ \ge\ \max\{r,\beta_d\}.
\end{equation}
In particular \(\alpha_{d,r}\ge \beta_d\). More generally, if
\(d\to\infty\) and \(d\sqrt{\ln d}=o(\ln n)\), then
\[
 \ln(1+B_{\binom d2}(P_{d,2}(n)))\ge (1/2-o(1))\sqrt d\,\ln n
\]
uniformly over the fields. For the clique and cover families
of Theorem~\ref{thm:all-cliques} at the component degrees there,
the same estimate holds with \(n=N\) and \(d=\min(K,N-K)\)
in this growing range.
\end{theorem}

The bound for fixed \(d\) and \(r=2\) holds for the lower exact
exponent at both ends of each of the four families by
Theorem~\ref{thm:both-exponents}. The growth question
\(\alpha_{d,r}=o(d)\) remains open here.

\paragraph{Plan of proof.}
We need a tensor with \(d\) rows, about \(n\) letters per row
and price close to the cost of sending them from the origin.
The exterior construction of OpenAI
\cite[\S\S8--11]{OpenAICircuit2026} supplies the price.
To fit inside the \(d\) vertices themselves, we use a single
determinant. Each entry splits into one factor per row and
one per pair of rows. A bound on the number of admissible
letters with small penalty lets us use almost all of \(\ln n\)
in the derivative of the transport cost. We then optimize the
three sites for a regular simplex of output points. The same
determinant at another placement will give a bound for powers.

\subsection{One exterior copy with a prescribed alphabet size}

Write \(K\) for the algebraic closure. Work over \(K\), with homogeneous prices on a
Hadamard cone, a spare Hilbert factor, and unit points
\(x_1,\ldots,x_d\) of uniform barycenter zero. Let \(d\ge3\),
\(v=\ln n\to\infty\), \(d=o(v)\). All estimates below are
uniform over the points and the characteristic.

\begin{lemma}[One determinant on the row pairs]\label{lem:edge-exterior}
There exist a weighted alphabet \(V\), a tensor \(U\) in
\((K^V)^{\otimes d}\), and a function \(F\) on \((0,\infty)\)
such that
\begin{align*}
 \mathcal B_x(U)&\ge dF(1)-O(d+\ln v),&
 F'(1)&=(1-o(1))v,\\
 r\ln\sum_{a\in V}e^{t(a)/r}&\le F(r),&
 \sup_{1/2\le r\le2}|F''(r)|&=O(v).
\end{align*}
Here \(t\le0\) gives the weights. The polynomial \(g_U\) is
obtained from \(P_{d,2}(n)\) by replacing each variable by a
constant or a scalar times one variable. For any positive integer
\(Q\) a second substitution ensures that in the \(Q\)-th power of the
resulting polynomial the coefficients of
\(\prod_i X_{i,a_i}^{Q}\) are the entries of \(U\).
\end{lemma}

\begin{proof}
\emph{Choosing the number of columns.}
Write
\[
 f_z(r)=r\ln(1+e^{-z/r}),\quad
 J=\int_0^\infty f'_z(1)\,dz,\quad
 M=500\ln v,\quad \varepsilon=((d+\ln v)/v)^{1/4}.
\]
Take \(q\) to be the largest even integer at most
\((1-3\varepsilon)Mv/J\), and set \(D=dq\).
Use the midpoint biases \(\theta_j=M(2j-1-q)/q\) and put
\[
 F(r)=\sum_{j=1}^q f_{|\theta_j|}(r),\qquad H=F'(1).
\]
Indeed \(f'_z(1)=\ln(1+e^{-z})+z/(1+e^z)\) is positive,
decreasing and integrable. The positive half of the grid
has spacing \(2M/q\), and each absolute bias occurs twice.
The difference between its upper and lower rectangular sums
is at most one mesh times \(f'_0(1)\). The tail past \(M\)
is \(O((1+M)e^{-M})\). Thus
\[
 H=(q/M)J+O(1)=(1-3\varepsilon)v+O(1).
\]
As in \eqref{eq:binary-free-energy}, the second derivative is
bounded on the stated interval by summing \(C e^{-|\theta_j|/4}\),
giving \(O(q/M)=O(v)\).

\emph{The determinant and its price.}
We have \(M\ge100\ln D\) eventually. Take the \(D/2\) by \(D\)
Vandermonde matrix of Theorem~\ref{thm:exterior-near-star}.
There is one column with parameter \(\xi_{ij}\) at slot \(j\)
of row \(i\). Use increasing row order and then increasing slot
order. The columns are \((1,\xi,\ldots,\xi^{D/2-1})^{\mathsf T}\).
For the moment allow every subset \(a\subseteq[q]\) in a row,
with weight
\[
 t(a)=\sum_{j\in a}\theta_j-\sum_{j=1}^q\max(\theta_j,0),
 \qquad r\ln\sum_{a\subseteq[q]}e^{t(a)/r}=F(r).
\]
Use the tensor \(U_0=\Omega_1(C)\), the determinant on the
chosen columns when their number is \(D/2\), and zero otherwise.

The parity comparison preceding \eqref{eq:binary-before-truncation}
works with one copy. In detail, in the \(\ell\)-th tensor power
the change from copy order to slot order uses one local sign at
each row and the sign \eqref{eq:binary-batch-sign} on the row
parity words. The latter costs at most \(d\ell\ln 2\) from
the tip. Prescribing all slot counts fixes the total weight
at each row. Projecting that weight sector to the prescribed
counts therefore gives the corresponding exterior sector after
the sign correction. Maximizing, dividing by \(\ell\) and
using the definition of \(\lambda\) gives
\[
 \mathcal B_x(U_0)\ge
 \lambda(C;x,\theta)-d\sum_j\max(\theta_j,0)-d\ln2
                 \ge dF(1)-O(d+\ln v),
\]
since \(M(1+D/q^2)=O(\ln v)\). The identity
\(A(1,\theta)=\ln(1+e^\theta)\) accounts for the shift.

\emph{Truncating at the derivative.}
Keep precisely the letters in
\[
 V=\{a:-t(a)\le H-F(1)+\varepsilon v\}.
\]
There are at most \(\exp(H+\varepsilon v)\) of them by the
partition sum at one. To estimate the excluded sum, put
\(r=1+\delta\), \(0<\delta\le1/2\). Then
\[
 \ln\sum_{a\notin V}e^{t(a)}
 \le \frac{F(1+\delta)-\delta(H-F(1)+\varepsilon v)}{1+\delta}
 \le F(1)+\frac{C\delta^2v-\delta\varepsilon v}{1+\delta}.
\]
Taking \(\delta\) a sufficiently small constant times
\(\varepsilon\) saves \(c\varepsilon^2 v\). Split \(U_0\)
into its restriction \(U\) and the \(d\) terms indexed by
the first excluded row. By transport from the tip each discarded
term has weighted price at most \(dF(1)-c\varepsilon^2v\).
Summing costs \(O((\ln d)^{3/2})\) by
\eqref{eq:weighted-sum} and Lemma~\ref{lem:ball-diagonal-rate}.
Since \((d+\ln v)/(\varepsilon^2 v)\to0\), the lower bound
must come from \(U\), with the stated error. Zero padding and
its inverse projection are local maps preserving weights.

\emph{The pair tables.}
Index row \(i\) by \((a_i,s_i)\) with \(a_i\in V\) and
\(0\le s_i\le D/2\). The number of choices is at most \(n\),
since \(H+\varepsilon v+\ln(D/2+1)\le v\).
Enforce \(s_0=0\), \(s_i=s_{i-1}+|a_i|\) and \(s_d=D/2\)
by unary tests at the ends and tests on consecutive pairs.
A tuple of subsets of the required total size has exactly one
extension. The scalar in its coefficient is
\begin{equation}\label{eq:edge-minor}
 \prod_i\prod_{\substack{j<l\\j,l\in a_i}}(\xi_{il}-\xi_{ij})
 \ \cdot\
 \prod_{i<i'}\prod_{j\in a_i,\,l\in a_{i'}}
                              (\xi_{i'l}-\xi_{ij}).
\end{equation}
This is the Vandermonde determinant in the specified order.
Put the second set of factors in their pair tables. Put each
unary factor, including \(X_{i,a_i}\), on the outgoing edge of
a directed cycle through the rows as in Lemma~\ref{lem:cycleclique}.
Set failed tests and unused entries to zero. This is the claimed
substitution. For the assertion about \(Q\), use a separate
substitution taking one \(Q\)-th root of each scalar, possible
over the algebraic closure. The selected monomial in the power
uses the same tuple in every copy. Its coefficient is the
original product, regardless of the mixed terms.
\end{proof}

\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
\foreach \x/\i/\a/\s in {0/1/{1,2}/2,3/2/{2}/3,6/3/{1}/4,9/4/{}/4}{
 \node[draw=ink,rounded corners,minimum width=22mm,minimum height=8mm]
 (p\i) at (\x,0) {\(\{\a\},\,\s\)};
 \node at (\x,-1.34) {row \(\i\)};
}
\foreach \i/\j in {1/2,2/3,3/4}
 \draw[teal,thick,->] (p\i)--(p\j);
\draw[teal,thick,->] (p4.north) to[bend right=22] (p1.north);
\draw[rust,thick,dashed] (p1.south east) to[bend right=14] (p3.south west);
\draw[rust,thick,dashed] (p2.south east) to[bend right=23] (p4.south west);
\end{tikzpicture}

\small Pair tables for \(d=4,q=2\), illustrating the subset and
counter rule before truncation. All six edges carry their cross
factors in \eqref{eq:edge-minor}. Arrows carry the tail's unary
weight as well. Only consecutive pairs check the count.
\end{center}

\subsection{Three factors with one gate index}

\begin{lemma}[A three-part decomposition]\label{lem:edge-three}
For \(d\ge3\), take the coefficient tensor using one letter in
each of \(d\) rows of a circuit with \(s\) binary operations.
It is a sum over ordered partitions into three nonempty sets
\(A,B,C\), each of size at most \(\lfloor d/2\rfloor\).
For a fixed partition the summand has the form
\[
           \sum_{g=1}^s U_{g,A}\otimes V_{g,B}\otimes W_{g,C}.
\]
\end{lemma}

\begin{proof}
Use the component recursion of
Lemma~\ref{lem:complete-network-balanced-gates}
with threshold \(h=\lceil d/2\rceil\).
Expand components of size at least \(h\) through additions
and subtractions. At a multiplication split the current row set
between the two inputs in all ordered ways. If a child has at
least \(h\) rows continue through one such child, preferring
the left in a tie, and multiply the other factor into the
context. Otherwise stop at this multiplication and keep both
child components. An input cannot contribute at size at least \(h\).
At a stop, both child sets are nonempty and have size less
than \(h\). Their union has size at least \(h\) and at most
\(2h-2<d\), so its complement has the required size as well.
At a given stopping gate and ordered partition the two child
components are fixed. Sum all their contexts, with signs, on
the complementary rows. This gives one common index, even for
gates with fan-out.
\end{proof}

\begin{lemma}[Three sites for the regular simplex]\label{lem:edge-triangle}
Let \(x_i=\sqrt{d/(d-1)}(e_i-\mathbf1/d)\) in \(\mathbb R^d\).
For a partition as in Lemma~\ref{lem:edge-three} put
\(u_I=\sum_{i\in I}x_i\), \(I=A,B,C\), and write
\(a,b,c\) for the part sizes. There are points \(y_A,y_B,y_C\)
of norm at most two forming a triangle of semiperimeter one with
\[
 \sum_I\langle u_I,y_I\rangle
       =\sqrt{\frac{(d-a)(d-b)(d-c)}{d(d-1)}}\ \ge\ \beta_d.
\]
The displayed score is maximal for this partition.
\end{lemma}

\begin{proof}
Draw a triangle with vertices \(z_{AB},z_{BC},z_{CA}\) such that
\[
 z_{AB}-z_{CA}=u_A,\qquad z_{BC}-z_{AB}=u_B,\qquad
 z_{CA}-z_{BC}=u_C.
\]
It closes because the \(u_I\) sum to zero. Its angles are acute,
since \(\langle u_A,u_B\rangle=-ab/(d-1)\) and cyclically.
Translate the circumcenter to zero and denote the radius by \(R\).
For any \(y\),
\[
 \sum_I\langle u_I,y_I\rangle
 =\sum_{IJ=AB,BC,CA}\langle z_{IJ},y_I-y_J\rangle
 \ \le\ R\sum_{IJ=AB,BC,CA}\|y_I-y_J\|.
\]
To reach equality, choose positive barycentric coordinates
\(\lambda_{IJ}\) of zero in the acute triangle. The three
differences \(y_I-y_J=2\lambda_{IJ} z_{IJ}/R\) sum to zero,
so they give a triangle of perimeter two. Set \(y_A=0\).

\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
\coordinate (o) at (0,0);
\coordinate (a) at (90:1.27);
\coordinate (b) at (210:1.27);
\coordinate (c) at (330:1.27);
\draw[ink!45] (o) circle (1.27);
\draw[ink,->] (c)--node[right]{\(u_A\)} (a);
\draw[ink,->] (a)--node[left]{\(u_B\)} (b);
\draw[ink,->] (b)--node[below]{\(u_C\)} (c);
\foreach \p/\t in {a/AB,b/BC,c/CA}{
 \draw[teal,thick,->] (o)--(\p);
 \fill[ink] (\p) circle (1.3pt);
}
\node[above] at (a) {\(z_{AB}\)};
\node[left] at (b) {\(z_{BC}\)};
\node[right] at (c) {\(z_{CA}\)};
\node at (3.4,0) {\(\displaystyle y_I-y_J=\frac{2\lambda_{IJ}}R z_{IJ}\)};
\coordinate (A) at (6.6,1);
\coordinate (B) at (6.6,-1);
\coordinate (C) at (8.332,0);
\draw[teal,thick,->] (B)--(A);
\draw[teal,thick,->] (C)--(B);
\draw[teal,thick,->] (A)--(C);
\node[above] at (A) {\(y_A\)};
\node[below] at (B) {\(y_B\)};
\node[right] at (C) {\(y_C\)};
\end{tikzpicture}

\small Equal parts, with each triangle drawn to its own scale.
Each radius on the left points along the corresponding directed
difference on the right. The common gate label costs half the
perimeter on the right per natural unit of information.
\end{center}

Now \(\|u_A\|^2=a(d-a)/(d-1)\), and the area of the first
triangle is \(\sqrt{dabc}/(2(d-1))\) by the two-vector Gram
determinant. The circumradius formula gives the displayed score
\(2R\). To minimize the product of the three complementary sizes,
transfer one unit from a smaller part to a larger one as long
as both stay in \([1,\lfloor d/2\rfloor]\). This decreases the
product. For \(d=2h\) the extreme sizes are \(h,h-1,1\), and
for \(d=2h+1\) they are \(h,h,1\). These give \(\beta_d\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edge-exterior}]
Put \(v=\ln n\), where \(d\sqrt{\ln d}=o(v)\), allowing fixed \(d\).
Write \(s=B_{\binom d2}(P_{d,2}(n))\). Each of the
\(\binom d2 n^2\) variables is active, so \(s+1\ge\binom d2 n^2\)
by the closed coordinate-subspace argument. Use
Lemma~\ref{lem:edge-exterior} at the simplex sites with the
compatible homogeneous Hilbert prices of
Theorem~\ref{thm:hilbert-prices-reconstructed}.
A full approximation followed by the pair substitution gives
\(B_d(g_U)\le S\) with
\[
             \ln S\le\ln(1+s)+O(\ln d).
\]
Indeed Proposition~\ref{prop:approximation-maps} converts
component approximation at cost \(O(d^2(s+1))\).
One multiplication for each table variable suffices for
scaling. The choices of scalars and the output coefficient
map are fixed independently of the approximating circuits.

For each actual approximant use Lemma~\ref{lem:edge-three}.
For each partition place its three factors at the sites
\(\tau y_I\) from Lemma~\ref{lem:edge-triangle}.
One diagonal label suffices to select \(g\) at all three.
It costs at most \(\tau\ln S\) by
Theorem~\ref{thm:mean-width-law-reconstructed}, since the
normalized Gaussian mean width of three planar points is
the semiperimeter. Indeed the integral of the support function
over angles is the perimeter, and the radial Gaussian mean in
the plane is \(\sqrt{\pi/2}\).
Send the letters to the \(x_i\) by \eqref{eq:weighted-transport}.
For \(0<\tau\le1/4\) and \(i\in I\),
\[
 F(\|x_i-\tau y_I\|)
 \le F(1)-\tau F'(1)\langle x_i,y_I\rangle+C v\tau^2
\]
by Taylor's formula and \(\|y_I\|\le2\). Thus the weighted
price for this partition is at most
\[
 dF(1)+\tau\ln S-\tau F'(1)\beta_d+Cvd\tau^2 .
\]
There are at most \(3^d\) summands. Adding them costs
\(O(d\sqrt{\ln d})\) by \eqref{eq:weighted-sum}.
The price bound passes to the prescribed tensor \(U\) by
Zariski closure. Its lower bound now gives
\[
 \ln S\ge F'(1)\beta_d-Cvd\tau
               -C(d\sqrt{\ln d}+\ln v)/\tau .
\]
Take \(\tau=\sqrt{(d\sqrt{\ln d}+\ln v)/(vd)}\).
Both errors are \(o(v\sqrt d)\), including at each fixed \(d\).
This gives the pair bound, with no change of exponent from
working over the algebraic closure.

For fixed \(d,r\), assign each pair to one containing \(r\)-set.
In each \(r\)-table of \(P_{d,r}\) use the product of the
assigned pair entries at the corresponding restricted tuple,
using one for an empty product. The output is \(P_{d,2}\).
This costs \(O_{d,r}(n^r)\) operations, absorbed by the active
variables of \(P_{d,r}\). The degree conversion has constant
cost factor for fixed \(d,r\). This proves \eqref{eq:edge-exponent}.

Finally take \(d=\min(K,N-K)\to\infty\) in the stated range.
At the small end use \(d\) parts of size
\(n=\lfloor (N-1)/d\rfloor\), zero inside the parts and on
unused vertices, with arbitrary pair tables between parts.
Thus \(\ln n\sim\ln N\). For the large end use the star
difference \eqref{eq:star-complement} and
Lemma~\ref{lem:removecommon}. As in
Theorem~\ref{thm:all-cliques}, putting vertex weights at one
and using the top sign for the affine cover reduces to one of
these cases. The loss is \(O(\ln N)\) in logarithms, which is
\(o(\sqrt d\ln N)\).
\end{proof}

\subsection{The cost of powers when there is no uniform expansion}

The substitution in Lemma~\ref{lem:edge-exterior} uses exactly \(d\)
parts however large the alphabet. This feature matters if very
few vertices are selected or omitted. We record explicitly which
part of the argument needs the geometric hypothesis.

\begin{theorem}[Few chosen or omitted vertices]\label{thm:edge-powers}
Suppose \(\mathcal X_\chi\) has no uniform expanding graph family.
Let \(G\ne0\) be a multiple of any of the four clique or cover
polynomials in Theorem~\ref{thm:all-power-bounds} over a field
of characteristic \(\chi\). Write \(Q\) for the characteristic
part of the multiplicity, \(u=\ln(2Q)\), \(k=\min(K,N-K)\),
\(v=\ln N\), and
\[
             t=\min\{k,v/(\ln v)^{3/2}\}.
\]
There are absolute \(a,c>0\) such that, for all sufficiently
large \(t\), if \(u\le a\sqrt{\ln t}\), then
\begin{equation}\label{eq:edge-powered}
 \ln(1+B_{\rm all}(G))\ \ge\
 \begin{cases}
 c\,v t/\sqrt{\ln t},&Q=1,\\
 c\,v t^{c/u},&Q>1 .
 \end{cases}
\end{equation}
For homogeneous \(G\) of polynomially bounded degree the same
holds for the degree component, with the threshold allowed to
depend on the polynomial bound.
\end{theorem}

Consequently under the same hypothesis, for each fixed characteristic part
\(Q\), polynomial-size multiples with that characteristic part
exist along a sequence with \(2\le K\le N-2\) exactly when
\(k\) is bounded. Indeed an unbounded sequence contains
one on which \eqref{eq:edge-powered} is superpolynomial in
size, and at bounded \(k\) one may take the \(Q\)-th power of
the enumerated polynomial itself. Also
\(\alpha_{k,r}\ge c k/\sqrt{\ln k}\) for all large \(k\)
and \(2\le r<k\), by the first line applied at fixed \(k\),
Theorem~\ref{thm:both-exponents} and the pair assignment above.

\paragraph{Proof outline.}
The case of invertible multiplicity uses two suppliers.
The other case uses the graph of pieces from
Proposition~\ref{prop:repeated-price}. In both cases the
row alphabet may grow independently of the number of parts.

\begin{proof}
For \(4\le d\le k\) put \(n=\lfloor N/(3d)\rfloor\).
Reduce \(G\) to \(L_{N',k}^Q\) as in the proof of
Theorem~\ref{thm:all-power-bounds}, with \(N'\ge N-1\).
Use \(d\) parts of size \(n\), padding by \(k-d\) singletons.
This fits since \(dn+k-d\le N-1\). On the active pairs
use the substitution of Lemma~\ref{lem:edge-exterior}
for \(Q\), at the sites chosen below. Set all allowed edges
to singleton parts to one and all forbidden edges to zero.
Thus with cost \(S\) satisfying
\[
          \ln(1+S)\le\ln(1+B_{\rm all}(G))+O(v)
\]
we obtain, in the closure of the selected coefficients of
degree \(dQ\), the tensor \(U\) of that lemma. The cost
includes \(O(N^2)\) scalar multiplications. In both applications
\(\ln n\sim v\), \(d=o(v)\), and \(Q\le N\) eventually.

For \(Q=1\) take \(d\) the largest even integer at most
\(\beta t\), for a small absolute \(\beta>0\).
Use the balanced cuts and common placement of
Section~\ref{sec:no-expansion-circuit-estimate}. With
\(m=\lceil\log_2d\rceil\) and \(\tau=\eta/(d\sqrt m)\),
the proof of \eqref{eq:no-expansion-price-cancellation}
now gives
\[
     \tau\ln(1+S)+C(d\sqrt m+\ln v)\ge c_1v/m.
\]
Indeed the row maps are identities, the derivative is
\((1-o(1))v\), and the quadratic error \(O(v\tau^2d^2)\)
is absorbed in the saving of order \(v\tau d/\sqrt m\)
by choosing \(\eta\) small. The displayed error includes the
selector and the loss in Lemma~\ref{lem:edge-exterior}.
Since \(d m^{3/2}\le C'\beta v\), choose \(\beta\) small
and obtain \(\ln(1+S)\ge c_2vd/\sqrt m\).

For \(Q>1\) take the largest even \(d\le\sqrt t\).
Use the placement of Lemma~\ref{lem:graph-report} for the
marked trees with \(Q\) copies in every row. The alphabet is
\(V\), and \(\ln |V|\le\ln n\le v\).
In \eqref{eq:occurrence-costs} replace \(w\) by \(v\), the
slot bound by \(C(1+S+dn)\), and the exterior loss by
\(O(d+\ln v)\). Indeed the row maps are identities, the diagonal charge uses
\(\ln|V|\), and the transport and lower estimates use \(F\)
and the price of \(U\) in Lemma~\ref{lem:edge-exterior}.
The selector still costs \(O(dQ(\ln d)^{3/2})\).
This and the exterior loss are \(o(v/Q)\) since
\(d\le\sqrt v\) and \(Q\le\exp(a\sqrt{\ln t})\).
As \(\ln d\ge(\ln t)/3\) for large \(t\), choose \(a\)
small enough for the same piece size and absorption as in
Proposition~\ref{prop:repeated-price}. Thus
\(\ln(1+S)\ge v\exp(c_3\ln t/u)\), after decreasing \(c_3\).

Both estimates absorb the \(O(v)\) logarithmic cost of the
reduction. The homogeneous case follows by
Proposition~\ref{prop:approximation-maps}, with the same type
of loss.
\end{proof}

\clearpage
\def\chaptermarktext{VIII\qquad Composing crossings}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v8.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v8.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{VIII\quad Composing crossings}
\refstepcounter{bookpart}\label{chapter-8}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter VIII\par\smallskip
\noindent\LARGE\bfseries\color{ink}Composing crossings\par}
\medskip
\noindent
The unrestricted geometric mean cost of the tensor swap has
exponent \(\sqrt2\) over every field. We first prove this and
the corresponding weighted result for rectangular formats,
then ask which constructions realize the crossing exponent. A single
finite identity can be short and yet resist amplification. Here we
quantify the limitation, then give reductions that do preserve the
unrestricted exponent. We also study an alternative based on
coefficients of determinants in characteristic two. In that case
one must control both reconstruction of the crossing and the ranks
after reconstruction.

\paragraph{The two cuts.}
The tensor with coordinates $\delta_{ac}\delta_{bd}$ represents two
independent wires on the four terminals $a,b,c,d$. Regard it as
the identity matrix with row $(a,b)$ and column $(c,d)$. The other
adjacent cut uses rows $(a,d)$ and columns $(c,b)$. Passing from one
matrix to the other is the linear involution
\[
             (\Gamma M)_{ab,cd}=M_{ad,cb}.
\]
It is the transpose on the second factor of the matrix algebra.
With all four terminal dimensions equal to $q$, the least total
number of simple terms, allowing either adjacent cut for each term,
is
\begin{equation}\label{eq:pt-crossing-definition}
 P_F(q)=\min_{I=M+\Gamma N}
       \bigl(\operatorname{rank} M+\operatorname{rank} N\bigr)
                         \quad(M,N\in\operatorname{Mat}_{q^2}(F)).
\end{equation}
Indeed, grouping the terms by cut gives one inequality and
factorizing the two matrices gives the other. The rank here is the
bridge dimension for a two-hub layout in Chapter~VII. In particular
the cost of a complete sum also depends on how its alternatives
are selected.

\section{The geometric mean of the two ranks}
\label{sec:weighted-swap}

There are two ways to charge a tensor which can be factored on
either of two cuts. In \eqref{eq:pt-crossing-definition} we
choose one cut on which to pay. Bulgaru
\cite[Theorem~1.1 and Section~2, pp.~1--3]{BulgaruSwap}
charges each summand the geometric mean of its two ranks.
He proves an integral upper bound by means of the Hall lattice and
asks for the unrestricted exponent and the logarithmic power
\cite[Section~12.6, p.~52]{BulgaruSwap}. We determine the
exponent for both exact and geometric border cost. The argument
also gives the dependence on the two dimensions and on the
weight assigned to each rank.

For \(m,l\ge1\) write \(I_{m,l}\) for the identity on
\(F^m\otimes F^l\), a product of the two wires. Put
\[
 r(X)=\operatorname{rank}X,\qquad
 s(X)=\operatorname{rank}\Gamma X.
\]
Given \(0\le\theta\le1\), define
\[
 D_\theta(m,l)=\min_{I_{m,l}=\sum_j X_j}
                    \sum_j r(X_j)^\theta s(X_j)^{1-\theta}
\]
over finite sums of nonzero matrices. For
\(\underline D_\theta(m,l)\) minimize
\(\sum_j r_j^\theta s_j^{1-\theta}\) over finite lists of
positive integer pairs with
\[
 I_{m,l}\in\overline{\left\{\sum_j X_j:
        r(X_j)\le r_j,\ s(X_j)\le s_j\right\}}^{\,\mathrm{Zar}}
\]
over the algebraic closure. This allows poles in the summands.
Both minima exist: no cap need exceed \(ml\), every term costs
at least one and the one-term decomposition costs \(ml\).

The distinction between two total rank budgets and a charge on
each summand matters here. For square tables with two prescribed
pairings, Feng \cite[Theorem~14.3, pp.~97--101]{FengWidths2026}
studies approximate recovery with modular decoding. With a bounded
ratio of fractional to integer bits, the relative error tends to
one below the quarter circle of width exponents
\(\rho^2+\sigma^2=4\). Here each summand has both ranks, and
the weight is applied before summing. The lower bound below
passes from such a list to two total budgets by taking powers.

\begin{theorem}[Unrestricted weighted rank cost]\label{thm:weighted-swap}
Put \(x=\log_2m,\ y=\log_2l,\ S=x^2+y^2\), and define
\begin{equation}\label{eq:swap-support}
 B_\theta(x,y)=\max_{-1\le c\le1}
 \left(\theta\sqrt{S+2xyc}+(1-\theta)\sqrt{S-2xyc}\right).
\end{equation}
Over every field,
\begin{equation}\label{eq:weighted-both}
 2^{B_\theta(x,y)}\le \underline D_\theta(m,l)
   \le D_\theta(m,l)
   \ll (2+x+y)^{1+\sqrt{\theta^2+(1-\theta)^2}}\,2^{B_\theta(x,y)}
\end{equation}
with an absolute implied constant. The upper bound uses one integral
decomposition for all \(\theta\). In particular
\[
 \lim_{n\to\infty}D_\theta(m^n,l^n)^{1/n}
 =\lim_{n\to\infty}\underline D_\theta(m^n,l^n)^{1/n}
 =2^{B_\theta(x,y)}.
\]
For \(m=l=N\) the exponent in \(N\) is
\(2\sqrt{\theta^2+(1-\theta)^2}\).
\end{theorem}

\paragraph{Proof outline.}
A placement of the wires gives two critical ranks. Divide each
summand's rank bounds by these two numbers and assign the summand
to the cut with the smaller ratio. If the total weighted cost were
too small, doing this \emph{after} taking a large tensor power
would beat both critical ranks exponentially. Chapter~I forbids
that simultaneous saving. The upper bound uses the simultaneous
factorizations of intervals from Chapter~I. Only a band near
the maximizing angle contributes at leading order.

\begin{proof}
The case \(ml=1\) is immediate. Fix \(c\) and put
\[
 a_\pm=\sqrt{S\pm2xyc},\qquad U_\pm=2^{a_\pm}.
\]
Suppose a geometric border profile \((r_j,s_j)\) has
\[
 \eta=\sum_j(r_j/U_+)^\theta(s_j/U_-)^{1-\theta}<1.
\]
For the \(n\)-fold product regroup all first factors together
and all second factors together. Partial transpose then acts
factorwise. The product profile consists of the pairs
\(r_{\boldsymbol j}=\prod_{i=1}^n r_{j_i}\),
\(s_{\boldsymbol j}=\prod_{i=1}^n s_{j_i}\).
It is a border profile for \(I_{m^n,l^n}\): the polynomial map
\(Z\mapsto Z^{\otimes n}\) sends an approximating sum to the
sum over all ordered words, with the indicated rank caps.
Continuity sends the closure into the closure of that image.
No specialization of individual summands is needed.

Assign each word to the smaller of
\(r_{\boldsymbol j}/U_+^n\) and \(s_{\boldsymbol j}/U_-^n\).
The sum of these minima is bounded above by the sum of the
weighted geometric means, exactly \(\eta^n\).
Rank subadditivity within each group therefore gives a grouped
border decomposition with caps
\[
 R_+\le U_+^n\eta^n,\qquad R_-\le U_-^n\eta^n .
\]
Indeed the grouping works on every sum before closure and
depends only on the caps. Place the two directions with inner
product \(c\) in Proposition~\ref{prop:crossing-deficits}.
The critical logarithms are \(na_+\) and \(na_-\). Every
nonempty group has deficit at least \(n\log_2(1/\eta)\),
whereas \(L=n(x+y)\) and \(W\) is fixed. The left side of
\eqref{eq:crossing-deficits} tends to zero, a contradiction.
This proves the lower bound for each \(c\).

For the upper bound put \(W=2+x+y\) and use the same summands
for every \(\theta\), as in Lemma~\ref{lem:crossing-all-shifts}.
Their two cuts can be ordered to give ordinary rank and rank
after partial transpose. With \(X,Y,R,u,q_j\) as in that lemma,
put
\[
 f(q)=\theta\sqrt q+(1-\theta)\sqrt{1-q},\qquad
 \tau=\sqrt{\theta^2+(1-\theta)^2}.
\]
On \([u,1-u]\) the maximum of \(Rf\) is \(B_\theta(X,Y)\).
Let \(q_*\) attain it. The inequality \(f''\le-1/4\) on
\((0,1)\) implies
\[
 f(q)\le f(q_*)-(q-q_*)^2/8
 \quad (u\le q\le 1-u),
\]
also for a boundary maximum, by strong concavity on the closed
interval. Since \(R\asymp W\) and each interval of length
\(1/W\) contains \(O(1)\) parameters,
\[
 \sum_j 2^{-R(q_j-q_*)^2/8}
 \ll 1+\int_0^\infty 2^{-c t^2/W}\,dt\ll\sqrt W
\]
for an absolute \(c>0\). Thus \eqref{eq:crossing-arc} gives
\[
 \sum_j r_j^\theta s_j^{1-\theta}
       \ll W\,2^{B_\theta(X,Y)}.
\]
At each fixed angle the two norms are subadditive in the
pair of lengths. Their weighted sum and its maximum over
angles are therefore subadditive. The equal-length quarter
circle gives \(B_\theta(a,a)=2a\tau\) for \(a\ge0\). Hence
\[
 B_\theta(X,Y)\le B_\theta(x,y)+\tau\log_2 W+2C\tau.
\]
Base change preserves the integral maps, giving the asserted
upper bound. Homogeneity gives the limits.
\end{proof}

\begin{corollary}[The tensor swap over an arbitrary field \(K\)]
\label{cor:bulgaru-exponent}
In Bulgaru's notation,
\[
 N^{\sqrt2}\le\underline D_K(N)\le D_K(N)
      \ll N^{\sqrt2}(\log N)^{1+1/\sqrt2}\qquad(N\ge2).
\]
Thus both unrestricted exponents are \(\sqrt2\).
\end{corollary}
\begin{proof}
Take \(\theta=1/2\). The power \(1+1/\sqrt2\) in the upper
bound can be compared with \(2\sqrt2+1/2\) in
\cite[equations (49)--(54), pp.~51--52]{BulgaruSwap}.
The gain comes from using unequal set sizes, keeping all
energies up to each cutoff and factoring entire intervals of
coefficients before summing the costs.
\end{proof}

There is also a short proof of the lower bound in this symmetric
case. Grouping by the smaller rank gives \(P_K(N)\le D_K(N)\).
Taking powers first gives
\[
 P_K(N^n)\le D_K(N^n)\le D_K(N)^n.
\]
The two-wire exponent of
Corollary~\ref{cor:crossing-sharp-reconstructed} gives the
result on taking \(n\)-th roots. The same proof works with
geometric border profiles. It uses no condition on the grading
or on either unweighted sum of ranks. The exact order of the
factor between the two bounds in Corollary~\ref{cor:bulgaru-exponent}
remains open.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.27cm,y=1.27cm,font=\small]
\draw[->,ink] (0,0)--(2.42,0) node[right] {\(a_+\)};
\draw[->,ink] (0,0)--(0,2.38) node[above] {\(a_-\)};
\draw[teal,line width=1.2pt] (2,0) arc(0:90:2);
\draw[densely dotted,ink] (1.414214,0)--(1.414214,1.414214)--(0,1.414214);
\draw[rust,thick] (.67,2.158427)--(2.158427,.67);
\fill[rust] (1.414214,1.414214) circle(1.9pt);
\node[left] at (0,1.414214) {\(\sqrt2\)};
\node[below] at (1.414214,0) {\(\sqrt2\)};
\node[left] at (0,2) {\(2\)};
\node[below] at (2,0) {\(2\)};
\begin{scope}[xshift=5.75cm,yshift=-1.27cm]
\draw[->,ink] (0,1)--(2.81,1) node[right] {\(\theta\)};
\draw[->,ink] (0,1)--(0,3.37) node[above] {\(B_\theta(1,1)\)};
\draw[teal,line width=1.2pt,domain=0:1,samples=60,variable=\u]
 plot ({2.5*\u},{3*(2*sqrt(\u^2+(1-\u)^2)-1)});
\draw[densely dotted,ink] (0,3)--(2.5,3)--(2.5,1)
 (0,1.242641)--(1.25,1.242641)--(1.25,1);
\fill[rust] (1.25,1.242641) circle(1.9pt);
\node[below] at (0,1) {\(0\)};
\node[below] at (1.25,1) {\(1/2\)};
\node[below] at (2.5,1) {\(1\)};
\node[left] at (0,1.26) {\(\sqrt2\)};
\node[left] at (0,3) {\(2\)};
\end{scope}
\end{tikzpicture}
\caption{For two wires of equal dimension \(N\), the two
critical log ranks in units of \(\log_2 N\) trace a quarter
circle. Maximizing their weighted average gives the exponent
on the right. The tangent at equal weights picks out the
geometric mean cost. See Theorem~\ref{thm:weighted-swap}.}
\label{fig:weighted-swap}
\end{figure}

For unequal dimensions the same picture is truncated at
\(|x-y|\) and \(x+y\) on each axis. If
\(\max(\theta,1-\theta)/\sqrt{\theta^2+(1-\theta)^2}
\le (x+y)/\sqrt{2S}\), the support value is
\(\sqrt{2S}\sqrt{\theta^2+(1-\theta)^2}\).
Otherwise it is
\(\max(\theta,1-\theta)(x+y)+\min(\theta,1-\theta)|x-y|\).
Here \(S>0\). These alternatives follow by projecting the
weight vector radially onto the circle and checking the larger
coordinate against the endpoint.

\paragraph{A general consequence for transversal cuts.}
The normalized assignment used in the proof works for any fixed
number of wires. For any geometric border profile of the identity
with positive caps \(r_{j,\sigma}\) on every transversal cut of
summand \(j\), any probability vector \(\lambda\) on those cuts,
and any vectors \(w_i\) of lengths \(\log_2 d_i\),
\[
 \sum_j\prod_\sigma r_{j,\sigma}^{\lambda_\sigma}
 \ \ge\ 2^{\sum_\sigma\lambda_\sigma\|\sum_i\sigma_i w_i\|}.
\]
Indeed assign each product word to a cut minimizing its rank cap
divided by \(2^{n\|\sum_i\sigma_i w_i\|}\). If the inequality
failed then every nonempty group would again have a linear
deficit in \eqref{eq:crossing-deficits}. Unit directions for
zero-length vectors may be chosen arbitrarily. When all dimensions
are one the assertion is immediate. For more than two wires
Theorem~\ref{thm:gram-crossing} assigns one cut to each tensor,
whereas this last bound charges each tensor on all cuts. The
grouped construction alone does not give a matching upper bound
for this cost.

\section{The exponent for multilinear combinations of crossings}
\label{sec:all-multilinear}

One way to use a short crossing identity is to take one copy at each
of several sites. A tensor product of chosen summands will usually
involve mixed cuts. We allow a fresh choice of all coefficients in
the product space and require only that the final two matrices solve
the crossing equation. Even with this freedom there is a gap. As both the
number of sites and the least site dimension tend to infinity,
with no single site contributing a positive fraction of the
logarithmic dimension, the best exponent approaches $1+1/\sqrt2$,
whereas the unrestricted exponent is $\sqrt2$.
The comparison of exponents uses a two-factor result. The finite
bounds below are independent of that result.

Work over a fixed field $F$ of characteristic different from two.
Let $\Gamma$ denote partial transpose in the second factor.
Write
\[
 h(q)=\min\{\operatorname{rank} A:A+\Gamma A=I_{q^2}\}.
\]
We impose no symmetry on $A$. Recall the elementary bounds
\begin{equation}\label{eq:pencil-seed-interval}
 q\le h(q)\le 1+\binom q2\le q^2/2 \qquad(q\ge2).
\end{equation}
Indeed, fixing the second index gives the principal block $I_q/2$.
For the upper bound use $(I-F_{\rm sw}+\Omega)/2$, where $F_{\rm sw}$
interchanges the two factors, $v=\sum_j e_j\otimes e_j$ and
$\Omega=vv^{\mathsf T}$. Partial transpose interchanges
$F_{\rm sw}$ and $\Omega$, and $I-F_{\rm sw}$ has rank $\binom q2$.

Choose $k\ge1$ dimensions $q_i\ge2$, and write
$d_i=q_i^2$, $Q=\prod_i q_i$. Choose matrices
$A_i+\Gamma A_i=I_{d_i}$. Regroup all first factors and all second
factors, so that the global partial transpose acts copywise. Put
\[
     \mathcal L(A)=\bigotimes_{i=1}^k
              \operatorname{span}_F\{I_{d_i},A_i\}.
\]
Let $H(q_1,\ldots,q_k)$ be the minimum rank of a matrix $B$ in this
space satisfying $B+\Gamma B=I_{Q^2}$, minimizing also over the $A_i$.
Let $P_{\rm lin}(q_1,\ldots,q_k)$ be the corresponding minimum sum
of ranks in $M+\Gamma N=I_{Q^2}$ with $M,N$ in the same space.

For two lists of positive real numbers define
\[
 \begin{split}
 w(S;u,v)&=\prod_{i\in S}u_i\prod_{i\notin S}v_i,\\
 \mathcal B(u,v)&=\sum_{S\subseteq[k]}
       \min\{w(S;u,v),w(S^{\rm c};u,v)\}.
 \end{split}
\]
The two arguments in each minimum are interchanged on replacing
$S$ by its complement. Write $h_i=h(q_i)$.
For $q_i\ge3$ put $u_i=\min\{h_i,d_i/3\}$ and
$v_i=d_i-2u_i$. For $q_i=2$ put $u_i=v_i=2$.

\begin{theorem}[Finite comparison]\label{thm:mixed-multilinear}
Over every field $F$ of characteristic different from two,
\[
 \begin{split}
 \mathcal B(u,v)&\le P_{\rm lin}(q_1,\ldots,q_k)
                         \le\mathcal B(h,d-h),\\
 \tfrac12\mathcal B(u,v)&\le H(q_1,\ldots,q_k)
                         \le\tfrac12\mathcal B(h,d-h).
 \end{split}
\]
In the lower bounds the matrices at all the sites are arbitrary.
They may have nontrivial Jordan blocks. One may decrease any $u_i$
for $q_i\ge3$ to a positive number and set $v_i=d_i-2u_i$.
\end{theorem}

The upper bound chooses a set from each complementary pair of
tensor words. The lower bound needs to exclude cancellations between
all of those words. We do this first for a single matrix pencil with
matrix coefficients. It is important that the weights in the next
lemma work simultaneously for all the coefficient matrices.

\begin{lemma}[Weighted evaluations of a pencil]\label{lem:pencil-matrix}
Over an algebraically closed field let $A$ have size $d$. For each
eigenvalue $\lambda$ write $b_{\lambda,j}$ for the number of its
Jordan blocks of size at least $j$. For any finitely supported
collection of nonnegative weights $a_\lambda$ on the field set
$T=\sum_\lambda a_\lambda$, $\delta=d-T$. Then
\begin{equation}\label{eq:pencil-measure}
 \operatorname{rank}(I\otimes X+A\otimes Y)
    \ge\sum_\lambda a_\lambda\operatorname{rank}(X+\lambda Y)
\end{equation}
for all equally sized, possibly rectangular $X,Y$, of every size,
if and only if $T\le d$ and
\begin{equation}\label{eq:pencil-conditions}
  a_\lambda\ge\sum_{j\ge1}(b_{\lambda,j}-\delta)_+
                 \qquad\text{for every eigenvalue }\lambda .
\end{equation}
Here $t_+=\max\{t,0\}$.
\end{lemma}

\begin{proof}
A constant pencil gives $T\le d$. Test also on the $e$ by $e$
pencil $(z-\lambda)I_e+J_e$, where $J_e$ is a nilpotent Jordan block.
Its polynomial Smith factors are $e-1$ units and $(z-\lambda)^e$,
since the superdiagonal gives a unit minor of order $e-1$.
Thus the rank loss on substituting $A$ is
$\sum_{j=1}^e b_{\lambda,j}$, while among scalar evaluations only
$\lambda$ loses rank and it loses one. Hence
$a_\lambda\ge\sum_{j=1}^e b_{\lambda,j}-e\delta$. Taking the maximum
over $e\ge0$ proves necessity.

Conversely, let the nonzero invariant factors of $X+zY$ over the
polynomial ring be $f_1,\ldots,f_R$. Their product divides every
nonzero $R$-minor, so $\sum_i\deg f_i\le R$. Unimodular row and
column transformations stay invertible after substituting $A$ in
the polynomial entries. The left side of \eqref{eq:pencil-measure}
is therefore $\sum_i\operatorname{rank}f_i(A)$.
If $e_{i,\lambda}$ is the multiplicity of $\lambda$ in $f_i$,
\[
 \dim\ker f_i(A)=\sum_\lambda\sum_{j=1}^{e_{i,\lambda}} b_{\lambda,j}
 \le\delta\deg f_i+\sum_{\lambda:f_i(\lambda)=0}a_\lambda ,
\]
where missing Jordan columns have height zero. Now sum over $i$.
The first term costs at most $\delta R$. Each $\lambda$ occurs on
the right exactly $R-\operatorname{rank}(X+\lambda Y)$ times.
Subtracting the loss from $dR$ gives \eqref{eq:pencil-measure}.
\end{proof}

\begin{lemma}[Two reflected distributions]\label{lem:pencil-reflection}
For every $A+\Gamma A=I_{q^2}$ over $F$, and the corresponding
$u,v$ above, there is a finitely supported probability measure $\pi$
on the algebraic closure such that
\begin{equation}\label{eq:pencil-paired}
 \operatorname{rank}(I\otimes X+A\otimes Y)
 \ \ge\ \mathbb E_{\lambda\sim\pi}
 \left[v\operatorname{rank}(X+\lambda Y)
       +u\operatorname{rank}(X+(1-\lambda)Y)\right]
\end{equation}
for all $X,Y$ over the closure.
\end{lemma}

\begin{proof}
For $q=2$ the two-by-two blocks of $A-I/2$ are skew-symmetric.
Conjugation on the second factor by $\operatorname{diag}(1,-1)$
therefore sends $A$ to $I-A$. The empirical eigenvalue measure,
counted with algebraic multiplicities, is invariant under reflection.
Triangularizing $A$ proves the bound, since the rank of a block
triangular matrix is bounded below by the sum of its diagonal ranks.

Suppose $q\ge3$, $d=q^2$. If an eigenspace has dimension exceeding
$d-u$, its eigenvalue belongs to $F$. Indeed the number of invariant
factors of $zI-A$ over $F$ vanishing at that eigenvalue is exactly
the eigenspace dimension. If the eigenvalue had degree at least two,
these factors alone would have total degree exceeding $d$.
This also handles inseparable eigenvalues. An eigenvalue
$\lambda\in F$ different from $1/2$ with that multiplicity would
give the seed $(A-\lambda I)/(1-2\lambda)$ of rank below $u\le h(q)$,
a contradiction. If the eigenvalue is $1/2$, restrict to its
eigenspace. The point mass there works since $u+v=d-u$.

It remains to consider the case where every Jordan column has height
at most $d-u$. The heights sum to $d$, so
\[
 \sum_{\lambda,j}\min\{b_{\lambda,j},u\}\ge2u.
\]
Indeed if the tallest has height at least $u$, the others have total
height at least $u$, and otherwise the sum is $d$.
Consequently the sum of the right sides in
\eqref{eq:pencil-conditions} with $\delta=u$ is at most $d-2u=v$.
Choose a positive measure of total mass $v$ dominating these lower
bounds and divide it by $v$ to obtain $\pi$. Add to $v\pi$ the
reflection of $u\pi$. The resulting measure has mass $d-u$ and
still satisfies the conditions. Lemma~\ref{lem:pencil-matrix} gives
\eqref{eq:pencil-paired}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed-multilinear}]
For the lower bound write $M=P(A)$, $N=R(A)$, using multilinear
polynomials evaluated on the respective tensor factors. Use no
variable at a scalar site, where the matrix can only be $I/2$.
The remaining local pairs $I,A_i$ are independent. Hence the
equation is the polynomial identity
\[
                      P(z)+R(\mathbf1-z)=1 .
\]
Apply \eqref{eq:pencil-paired} successively in the $k$ positions.
The two matrices admit the same measures. For independent
$\lambda_i\sim\pi_i$, write $z_S$ for the tuple equal to
$1-\lambda_i$ on $S$ and $\lambda_i$ off $S$. We obtain
\[
 \operatorname{rank}M\ge
    \mathbb E\sum_S w(S;u,v)\,\mathbf1_{P(z_S)\ne0}
\]
and the corresponding estimate for $N$. In the second sum replace
$S$ by $S^{\rm c}$. Since $P(z_S)+R(z_{S^{\rm c}})=1$,
at least one of the two terms is present. This proves the lower
bound, also with $P=R$.

For the upper bound choose matrices of ranks $h_i$. We need an
upward closed family $\mathcal U$ selecting exactly one member
of each complementary pair, always one with smaller or equal
$w(S;h,d-h)$. Give $i$ weight $\ln((d_i-h_i)/h_i)\ge0$ and take
sets above half the total weight. Break ties in favor of membership
at the first coordinate in a fixed order, using the lexicographically
larger of the two indicator strings. Equivalently, on ties take
the sets containing coordinate one. This rule is increasing.
Put
\[
 B=\sum_{S\in\mathcal U}\bigotimes_i Z_i(S),\qquad
 Z_i(S)=\begin{cases}A_i&i\in S,\\I-A_i&i\notin S.\end{cases}
\]
Complementation exchanges the two halves, so $B+\Gamma B=I$.
Decompose each input space into $\ker A_i$ and a vector space
complement. On the input block using the complement exactly on
$T$, only terms $S\subseteq T$ can act. Thus $B$ kills every
block with $T\notin\mathcal U$. These are input blocks only.
No invariance under the local matrices is required. The total
dimension left is
$\sum_{T\in\mathcal U}w(T;h,d-h)=\mathcal B(h,d-h)/2$.
This proves both upper bounds by taking $M=N=B$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.18cm,y=.79cm,font=\small]
\node[ink] at (0,3.98) {Input blocks for three equal sites};
\foreach \x/\y/\s/\o in {
   0/0/000/0,-1.7/1/100/0,0/1/010/0,1.7/1/001/0,
   -1.7/2/110/1,0/2/101/1,1.7/2/011/1,0/3/111/1}
  \coordinate (x\s) at (\x,\y);
\foreach \i/\j in {000/100,000/010,000/001,100/110,100/101,
 010/110,010/011,001/101,001/011,110/111,101/111,011/111}
 \draw[black!36] (x\i)--(x\j);
\foreach \s in {000,100,010,001}
 \node[fill=white,rounded corners=2pt,draw=ink,text=ink,
 font=\small\ttfamily,inner sep=3pt] at (x\s) {\s};
\foreach \s in {110,101,011,111}
 \node[fill=teal,rounded corners=2pt,draw=teal,text=white,
 font=\small\ttfamily,inner sep=3pt] at (x\s) {\s};
\draw[rust,dashed] (-2.15,1.5)--(2.15,1.5);
\node[anchor=west,ink] at (2.65,3.98) {Total dimension at each level};
\foreach \y/\s in {0/{(d-h)^3},1/{3h(d-h)^2},
                      2/{3h^2(d-h)},3/{h^3}}
 \node[anchor=west] at (2.65,\y) {$\s$};
\draw[teal,line width=1.15pt] (2.4,1.75)--(2.4,3.25);
\draw[ink,line width=1.15pt] (2.4,-.25)--(2.4,1.25);
\node[anchor=west,teal] at (5.4,2.5) {Charged to $B$};
\node[anchor=west,ink] at (5.4,.5) {Killed by $B$};
\end{tikzpicture}
\caption{The construction in Theorem~\ref{thm:mixed-multilinear}.
A zero denotes the kernel of the corresponding local matrix and a
one denotes a chosen complement. Here $d=q^2$ and $h=h(q)$.
The filled sets are upward closed, with exactly one member of each
complementary pair. Only their total input dimension enters the
rank bound.}
\label{fig:three-sites}
\end{figure}

\subsection{Finite accuracy and limiting exponents}
\label{sec:pencil-exponents}

When the individual costs $h_i$ are small compared with the
ambient dimensions, the two bounds agree closely. If $h_i\le d_i/3$
for all $i$, their ratio is at most
\begin{equation}\label{eq:pencil-ratio}
             \prod_i\frac{d_i-h_i}{d_i-2h_i}.
\end{equation}
This follows term by term, including under the minimum.
The bound tends to one whenever $\sum_i h_i/d_i\to0$.
In particular, for a fixed number $k$ of equal large sites, put
$j=\lceil k/2\rceil$ and
$c_k=\binom kj$ for even $k$, $c_k=2\binom kj$ for odd $k$.
As $h(q)/q^2\to0$ we have
\begin{equation}\label{eq:pencil-asymptotic}
 P_{\rm lin}(q,\ldots,q)\sim 2H(q,\ldots,q)
       \sim c_k h(q)^j q^{2(k-j)} .
\end{equation}
Indeed, among the complementary pairs the central layer or layers
give the displayed terms, and each step farther costs an additional
factor $h(q)/(q^2-h(q))$ up to a constant depending on $k$.

\begin{lemma}\label{lem:pencil-sum}
For positive $u_i,v_i$,
\[
 \frac12\exp\left(-\sqrt{\tfrac12\sum_i\ln^2(u_i/v_i)}\right)
  \ \le\ \frac{\mathcal B(u,v)}{\prod_i2\sqrt{u_iv_i}}\ \le\ 1 .
\]
\end{lemma}
\begin{proof}
The ratio is $\mathbb E e^{-|Z|}$ for
$Z=\tfrac12\sum_i\epsilon_i\ln(u_i/v_i)$ with independent uniform
signs $\epsilon_i$. Chebyshev's inequality gives probability at
least $1/2$ to $|Z|\le\sqrt{2\operatorname{Var}Z}$, including the
constant case.
\end{proof}

\begin{corollary}[Mixtures of local dimensions]\label{cor:pencil-mixture}
Let $Q\to\infty$ with $\max_i\ln q_i=o(\ln Q)$.
Without any external estimate for the crossing problem,
\[
 \liminf\frac{\ln H(q_1,\ldots,q_k)}{\ln Q}\ge\frac32 .
\]
Suppose in addition that $\min_i q_i\to\infty$ and that
$h(q)=q^{\theta+o(1)}$ for some $\theta<2$. Then
\[
 \frac{\ln P_{\rm lin}(q_1,\ldots,q_k)}{\ln Q},
 \quad\frac{\ln H(q_1,\ldots,q_k)}{\ln Q}
                   \ \longrightarrow\ 1+\frac{\theta}{2}.
\]
\end{corollary}
\begin{proof}
For the first claim take $u_i=q_i$ at every site with $q_i\ge3$.
Then $2\sqrt{u_iv_i}=2q_i\sqrt{q_i-2}\ge q_i^{3/2}$.
For $q_i=2$ the factor is four. The logarithm of the loss in
Lemma~\ref{lem:pencil-sum} is $o(\ln Q)$ since
$\sum_i\ln^2q_i\le(\max_i\ln q_i)\ln Q$.
For the second claim take $u_i=h_i$ for all sufficiently large
members of the sequence. In both bounds $2\sqrt{u_iv_i}$ or
$2\sqrt{h_i(d_i-h_i)}$ is $q_i^{1+\theta/2+o(1)}$, with uniform
error because the least dimension tends to infinity. The same
estimate on the logarithmic loss applies by
\eqref{eq:pencil-seed-interval}. This gives both limits.
\end{proof}

We give the precise input for $\theta$. Let $P_F(q)$ be the
unrestricted minimum of $\operatorname{rank}M+\operatorname{rank}N$
in $I=M+\Gamma N$. Then
\[
                    h(q)\le P_F(q)\le 2h(q).
\]
The lower inequality follows by taking $(M+N)/2$ and the upper by
using the same matrix twice. Corollary~\ref{cor:crossing-sharp-reconstructed}
gives $P_F(q)=q^{\sqrt2+o(1)}$. This is the two-block case of
Sra \cite[Theorem~1.1, p.~2]{SraComposition}, who assumes the
Euclidean price theorem and the integral crossing lemma.
Indeed the least sum of the two grouped ranks is between the least
maximum and twice that maximum. For intermediate dimensions use
projection at the two neighboring powers of two. Thus $\theta=\sqrt2$.
This also gives $h(q)/q^2\to0$ as required in
\eqref{eq:pencil-asymptotic}.

\begin{corollary}\label{cor:multilinear-cost}
If the least site dimension tends to infinity
and $\max_i\ln q_i=o(\ln Q)$, the optimal exponent of multilinear
recombination is $1+1/\sqrt2$. For a fixed number $k$ of equal
sites of dimension $q\to\infty$, the exponent in $Q=q^k$ is
\[
               2-(2-\sqrt2)\frac{\lceil k/2\rceil}{k}.
\]
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:pencil-mixture} and
\eqref{eq:pencil-asymptotic}, respectively.
\end{proof}

For example, one site allows the full exponent $\sqrt2$, while
two sites already cost exponent $1+1/\sqrt2$. Three sites bring
the exponent down to $(2+2\sqrt2)/3$. This parity effect is the
choice of one side of the middle layers. None of these statements
applies to replacing the two local matrices by an arbitrary operator
algebra.

\section{An equivalent crossing problem in weight blocks over every field}
\label{sec:weight-block-gate}

There is a coordinate projection that restricts the crossing search
over every field, including characteristic two. Its rank overhead is
polynomial for one weight and subexponential for a suitable collection
of weights. It uses integer counts of binary coordinates; it does not
average over the points of a finite-field group.

Let \(U=(\kk^2)^{\otimes k}\), let \(J e_a=e_{\bar a}\) complement
the binary string \(a\), and put
\[
 \Gamma_J=\operatorname{id}\otimes(X\mapsto JX^{\mathsf T}J).
\]
Conjugating the second summand by \(I\otimes J\) preserves
its rank and changes between ordinary and twisted partial transpose.
Thus the unrestricted minimum for \(I=M+\Gamma_J(N)\) is
\(P_\kk(2^k)\) from \eqref{eq:pt-crossing-definition}.

Partition the \(k\) coordinates into nonempty blocks \(B_i\) of sizes
\(k_i\). For \(h=(h_i)\), \(0\leq h_i\leq2k_i\), set
\[
 W_h=\operatorname{span}\{
 e_a\otimes e_b:
 \operatorname{wt}(a|_{B_i})+\operatorname{wt}(b|_{B_i})=h_i
 \text{ for every }i\}.
\]
All weights in this definition are integers, even when the field has
positive characteristic. Let \(Q_h\) be the coordinate projection onto
\(W_h\), and define
\[
 \mathcal A_{\boldsymbol k}
   =\bigoplus_h\operatorname{End}(W_h),\qquad
 P_{\rm wt}(\boldsymbol k)
   =\min_{\substack{I=M+\Gamma_J(N)\\
                    M,N\in\mathcal A_{\boldsymbol k}}}
      \bigl(\operatorname{rank}M+\operatorname{rank}N\bigr).
\]

\begin{proposition}[Weight-block projection]
\label{prop:weight-block-gate}
Over every field,
\begin{equation}\label{eq:weight-block-cost}
 P_\kk(2^k)\leq P_{\rm wt}(\boldsymbol k)
 \leq\left(\prod_i(2k_i+1)\right)P_\kk(2^k).
\end{equation}
The admissible algebra has dimension
\begin{equation}\label{eq:weight-block-dimension}
 \dim\mathcal A_{\boldsymbol k}
   =\prod_i\binom{4k_i}{2k_i}<2^{4k}.
\end{equation}
For one block the rank overhead is \(2k+1\).
\end{proposition}
\begin{proof}
Put \(\mathcal E(X)=\sum_hQ_hXQ_h\). This projection fixes \(I\).
For rows \((a,b)\) and columns \((c,d)\), twisted partial transpose
takes the entry of \(X\) at
\((a,\bar d;c,\bar b)\). In a block of size \(k_i\), the condition
\[
 \operatorname{wt}(a)+\operatorname{wt}(b)
 =\operatorname{wt}(c)+\operatorname{wt}(d)
\]
is equivalent to
\[
 \operatorname{wt}(a)+k_i-\operatorname{wt}(d)
 =\operatorname{wt}(c)+k_i-\operatorname{wt}(b).
\]
The two coordinate masks therefore agree:
\(\mathcal E\Gamma_J=\Gamma_J\mathcal E\).
Applying \(\mathcal E\) to any feasible identity gives another
feasible identity whose two summands lie in
\(\mathcal A_{\boldsymbol k}\).

There are \(H=\prod_i(2k_i+1)\) nonempty weight spaces. Since the
compressed blocks have disjoint row and column spaces,
\[
 \operatorname{rank}\mathcal E(X)
 =\sum_h\operatorname{rank}(Q_hXQ_h)
 \leq H\operatorname{rank}X.
\]
This proves the upper bound in \eqref{eq:weight-block-cost};
the lower bound follows by inclusion of feasible sets.
No division or averaging is used.

In block \(i\), the weight-\(h_i\) space has dimension
\(\binom{2k_i}{h_i}\). Thus
\[
 \dim\mathcal A_{\boldsymbol k}
 =\prod_i\sum_{h_i=0}^{2k_i}\binom{2k_i}{h_i}^{\,2}
 =\prod_i\binom{4k_i}{2k_i},
\]
by Vandermonde's identity. Each factor is strictly smaller than
\(2^{4k_i}\), proving properness.
\end{proof}

\begin{example}[One coordinate]\label{ex:weight-block-one-site}
In the ordered basis \(00,01,10,11\), the three weight spaces have
dimensions \(1,2,1\). The projection keeps precisely matrices of
the form
\[
 X=\begin{pmatrix}
 a&0&0&0\\
 0&b&c&0\\
 0&d&e&0\\
 0&0&0&f
 \end{pmatrix},\qquad
 \Gamma_J(X)=\begin{pmatrix}
 b&0&0&0\\
 0&a&c&0\\
 0&d&f&0\\
 0&0&0&e
 \end{pmatrix}.
\]
The algebra dimension is six, and the general rank overhead is three.
In characteristic two, \(p=I+F\), where \(F\) interchanges the two
spinors, has only the middle \(2\)-by-\(2\) all-one block.
It has rank one and satisfies
\(p+\Gamma_J(p)=I_4\).
This is a finite identity within the restricted space; tensoring it
does not by itself retain the two allowed cuts.
\end{example}

\begin{corollary}[The same asymptotic exponent in a proper subspace]
\label{cor:weight-block-square-gate}
Choose a partition \(\boldsymbol k=\boldsymbol k(k)\) for each \(k\)
such that
\[
 \log_2\!\left(\prod_i(2k_i+1)\right)=o(k).
\]
Then
\[
 \begin{split}
 \liminf_{k\to\infty}\frac{\log_2P_{\rm wt}(\boldsymbol k(k))}{k}
 &=\liminf_{q\to\infty}\frac{\log P_\kk(q)}{\log q},\\
 \limsup_{k\to\infty}\frac{\log_2P_{\rm wt}(\boldsymbol k(k))}{k}
 &=\limsup_{q\to\infty}\frac{\log P_\kk(q)}{\log q}.
 \end{split}
\]
One block satisfies the hypothesis. So does the partition with all
blocks of size \(\lceil\sqrt k\rceil\), except possibly its final block.
\end{corollary}
\begin{proof}
Taking logarithms in \eqref{eq:weight-block-cost} shows that the two
ratios at \(q=2^k\) differ by \(o(1)\); this proves equality of their
lower and upper limits separately.
Restriction of all four index sets shows that \(P_\kk(q)\) is
nondecreasing. For \(2^k\leq q<2^{k+1}\),
\[
 P_\kk(2^k)\leq P_\kk(q)\leq P_\kk(2^{k+1}).
\]
The bounds $1\le P_\kk(q)\le q^2$ and \(k/(k+1)\to1\) transfer
both limits from powers of two to all integer \(q\).

For \(b=\lceil\sqrt k\rceil\), the rank overhead satisfies
\[
 \log_2 H\leq
 \left\lceil\frac{k}{b}\right\rceil\log_2(2b+1)
 =O(\sqrt k\log k)=o(k).
\]
\end{proof}

This is a smaller admissible operator space at the same wire dimension,
including in characteristic two. For growing block sizes its dimension
still has the same leading exponential rate as the unrestricted space.
For one block over \(\mathbb C\), the full
\(\mathrm{SL}_2\) centralizer restriction of
Section~\ref{sec:centralizer-gates} is stronger. No full
\(\mathrm{SL}_2\)-equivariance assertion in characteristic two is made.

\section{Equivalent crossing problems in diagonal centralizers}
\label{sec:centralizer-gates}

The crossing search can be restricted to full diagonal centralizers
without changing its asymptotic exponent. These are much larger than
the fixed local algebras studied in Section~\ref{sec:hurwitz-amplification}.
The full centralizers retain the unrestricted
asymptotic crossing exponent: a compact-group average incurs only
a polynomial rank overhead. In the averaging arguments the field is
$\mathbb C$, and $P(q)$ is the unrestricted two-cut cost in
\eqref{eq:pt-crossing-definition}.

\begin{proposition}[Orthogonal averaging with polynomial overhead]
\label{prop:orthogonal-average-gate}
Fix integers $r\ge2$ and $k\ge1$, put $q=r^k$, and identify
$U=(\mathbb C^r)^{\otimes k}$. Let
\[
 \mathcal C_{r,k}=
 \operatorname{End}_{\mathrm O(r,\mathbb R)}(U\otimes U),
\]
where $g$ acts diagonally as $g^{\otimes2k}$. Define
\[
 P_{\mathrm O}(r,k)=
 \min\{\operatorname{rank}M+\operatorname{rank}N:
       I=M+\Gamma N,\ M,N\in\mathcal C_{r,k}\}.
\]
Then
\begin{equation}\label{eq:orthogonal-average-cost}
 P(r^k)\le P_{\mathrm O}(r,k)
 \le\binom{4k+r^2-1}{r^2-1}P(r^k).
\end{equation}
The same bound holds with $\mathrm{SO}(r,\mathbb R)$.
For fixed $r$, both the upper and the lower asymptotic exponents
are unchanged by replacing $P(q)$, for all integer $q$, by
$P_{\mathrm O}(r,k)$ at $q=r^k$.
\end{proposition}

\begin{proof}
Write $R(g)=g^{\otimes2k}$ and let
$L_g(X)=R(g)XR(g)^{\mathsf T}$. Every matrix entry of the
linear operator $L_g$ is a homogeneous polynomial of degree $4k$
in the $r^2$ entries of $g$. Expanding in monomials therefore gives
\[
 \dim\operatorname{span}\{L_g:g\in\mathrm O(r,\mathbb R)\}
 \le D:=\binom{4k+r^2-1}{r^2-1}.
\]
The normalized Haar average
$\mathcal R=\int L_g\,dg$ belongs to this finite-dimensional
span. Indeed, every linear functional annihilating the span also
annihilates the integral. Choosing a basis from the maps $L_g$
expresses $\mathcal R$ as a linear combination of at most $D$
conjugations from the group. Consequently
\[
 \operatorname{rank}\mathcal R(X)\le D\operatorname{rank}X.
\]
This exact finite expression is simultaneous for all $X$; its
coefficients need not be positive.

The average fixes $I$ and has image in $\mathcal C_{r,k}$.
It commutes with $\Gamma$: for $h=g^{\otimes k}$ the elementary
identity $(hYh^{\mathsf T})^{\mathsf T}=hY^{\mathsf T}h^{\mathsf T}$
proves this on simple tensors, hence on all matrices. Averaging
$I=M+\Gamma N$ and applying the rank bound to both summands gives
the upper inequality in \eqref{eq:orthogonal-average-cost}.
The lower inequality follows by restricting the feasible set.
Nothing in the argument changes for the special orthogonal group.

Compression to the first $q$ coordinates commutes with partial
transpose and does not increase rank, so $P(q)$ is nondecreasing.
For $r^k\le q\le r^{k+1}$ one therefore has
\[
 P(r^k)\le P(q)\le P(r^{k+1}).
\]
Divide logarithms by $\log q$, which lies between $k\log r$
and $(k+1)\log r$. Both the limsup and liminf agree along the
geometric subsequence and along all integers. The factor $D$
has logarithm $O_r(\log k)$, so it changes neither exponent.
\end{proof}

The classical orthogonal centralizer theorem identifies
$\mathcal C_{r,k}$ with the image of the Brauer algebra on $2k$
strands at parameter $r$. We use this as a cited external
identification; see \cite[Section~3.2 and Corollary~3.8]{LZ2012}
for the action by place permutations and pair contractions and its
surjectivity, attributed there to Brauer. The compact real and
complex orthogonal centralizers coincide by complexification.
At small $r$ the word ``image'' is essential: no faithfulness or
semisimplicity of the abstract Brauer algebra is assumed.
For \(k\ge2\) it strictly contains the tensor power of the
one-pair algebra \(\mathcal B_r\) of
Section~\ref{subsec:flip-cup}. For example the permutation
interchanging the first two pairs commutes with the common
orthogonal action, but fails to commute with the flip on the first
pair. The tensor power is commutative. At \(k=1\) the two algebras
coincide.

\subsection{A spinor gate in the Temperley--Lieb centralizer}

The two-dimensional alternating form gives a polynomial
overhead and a description by noncrossing diagrams. The transpose
convention matters: it changes the second summand by a rank-preserving
conjugation, and does not identify the corresponding self equations.

\begin{proposition}[Temperley--Lieb reduction of the unrestricted cost]
\label{prop:temperley-lieb-gate}
Let $W=\mathbb C^2$, $U=W^{\otimes k}$, $q=2^k$, and put
\[
 \epsilon=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 J=\epsilon^{\otimes k},\qquad
 t_J(X)=J^{-1}X^{\mathsf T}J,\qquad
 \Gamma_J=\operatorname{id}\otimes t_J.
\]
Let $\mathcal T_k=\operatorname{End}_{\mathrm{SL}_2(\mathbb C)}
(W^{\otimes2k})$ for the diagonal action, and define
\[
 P_{\mathrm{TL}}(k)=
 \min\{\operatorname{rank}M+\operatorname{rank}N:
 I=M+\Gamma_JN,\ M,N\in\mathcal T_k\}.
\]
For every $k\ge1$,
\begin{equation}\label{eq:temperley-lieb-overhead}
 P(2^k)\le P_{\mathrm{TL}}(k)
       \le\binom{4k+3}{3}P(2^k).
\end{equation}
The algebra $\mathcal T_k$ is the image of
$\mathrm{TL}_{2k}(2)$, generated by $e_i=I-F_i$, where $F_i$
exchanges adjacent spinor factors. It is also the image of the
symmetric-group algebra on these factors, and $\Gamma_J$ preserves
it. Both asymptotic exponents of $P$ are unchanged by this reduction.
\end{proposition}

\begin{proof}
The matrix $J$ is real orthogonal, so $J^{-\mathsf T}=J$.
If $\mathcal A_J$ denotes conjugation by $I\otimes J$, then
\begin{equation}\label{eq:spinor-transpose-conversion}
 \Gamma_J\mathcal A_J(X)=\Gamma(X).
\end{equation}
To verify it, apply the two sides to a simple tensor and use
\[
 J^{-1}(JYJ^{-1})^{\mathsf T}J
  =J^{-1}J^{-\mathsf T}Y^{\mathsf T}J^{\mathsf T}J
  =Y^{\mathsf T}.
\]
Thus conjugating only the second summand gives a bijection between
unrestricted decompositions for $\Gamma$ and $\Gamma_J$, preserving
both ranks. This holds also for odd $k$, when $J$ is alternating.

Every $g\in\mathrm{SL}_2(\mathbb C)$ preserves $\epsilon$.
For $h=g^{\otimes k}$ this gives $h^{\mathsf T}Jh=J$, hence
\[
 t_J(hYh^{-1})=h\,t_J(Y)\,h^{-1}.
\]
It follows that $\Gamma_J$ commutes with conjugation by
$h\otimes h=g^{\otimes2k}$. Average these conjugations over
$\mathrm{SU}(2)$. The average fixes $I$ and lands in $\mathcal T_k$:
the compact and complex centralizers agree because the complex
span of $\mathfrak{su}(2)$ is $\mathfrak{sl}_2(\mathbb C)$.

The entries of $g^{\otimes2k}$ are homogeneous of degree $2k$
in the four entries of $g$. Since $\det g=1$, the inverse of $g$
is its adjugate and is linear in those same entries. Therefore
the conjugation superoperator has homogeneous degree $4k$.
Its span has dimension at most $\binom{4k+3}{3}$. The exact
finite-span averaging argument in
Proposition~\ref{prop:orthogonal-average-gate} now bounds the
rank of each averaged summand by this factor times its original
rank. Together with \eqref{eq:spinor-transpose-conversion} this
proves \eqref{eq:temperley-lieb-overhead}.

The centralizer identification is classical dimension-two
Schur--Weyl duality. A precise primary reference is
\cite[Section~6.1, Theorem~6.4, pp.~28--29]{CruzErdmann2026}, whose convention
uses $U_i=F_i-I$ and parameter $-2$; taking $e_i=-U_i$ gives
parameter $2$. Equivalently, the adjacent permutations generate
the commutant and the antisymmetrizer on three spinors vanishes.
The resulting Temperley--Lieb action has its usual noncrossing
pairing basis. The covariance proved above shows that $\Gamma_J$
preserves the commutant. Finally, the polynomial overhead and
monotonicity of $P(q)$ give both exponent equalities exactly as in
Proposition~\ref{prop:orthogonal-average-gate}.
\end{proof}

The permitted operators here are arbitrary linear combinations
of the noncrossing pairing operators on all $2k$ spinor strands.
They couple different copies and form a noncommutative algebra.
Consequently the bounds below for tensor products of local
flip--cup or Hodge algebras have a smaller scope. No rank bound
for arbitrary planar combinations, or multiplicative rule for
the minimum two-cut cost, is asserted.

\subsection{A fixed octonion output span cannot be split more cheaply}

The classical eight-square composition formula gives a two-cut
cost of sixteen at input dimension eight. One possible finite
improvement would divide its output space between the two cuts.
The following calculation excludes that particular operation.
It imposes no restriction on other output spaces.

\begin{proposition}[Rigidity of the fixed octonion output span]
\label{prop:octonion-fixed-span}
Let $\kk$ have characteristic different from two. Form the
quaternion algebra with basis $1,i,j,k$, relations
$i^2=j^2=k^2=ijk=-1$, and its usual conjugation. On pairs of
quaternions use the Cayley--Dickson product
\[
 (x,y)(u,v)=(xu-\bar v y,\;vx+y\bar u).
\]
Let $e_0,\ldots,e_7$ be its ordered basis
$(1,i,j,k)$ in the first component followed by the same basis
in the second component. Let $V$ be the $64$ by $8$ matrix
whose row $(a,b)$ is the coefficient vector of $e_ae_b$.
Write $A_R=VRV^{\mathsf T}$ for $R\in\operatorname{Mat}_8(\kk)$.
Both linear maps
\[
 R\longmapsto (\mathrm{Id}+\Gamma)A_R,
 \qquad R\longmapsto(\mathrm{Id}-\Gamma)A_R
\]
are injective. Consequently the only solution of
\[
 I_{64}=A_R+\Gamma A_S
\]
in this fixed common output span is $R=S=I_8/2$.
Its two summands each have rank eight, so its total cost is sixteen.
\end{proposition}
\begin{proof}
The quaternion norm is $N(x)=x\bar x$, the sum of the four
coordinate squares. Expanding the displayed Cayley--Dickson
product gives
\[
 N(xu-\bar v y)+N(vx+y\bar u)
  =(N(x)+N(y))(N(u)+N(v)).
\]
Indeed the unmixed terms give the right-hand side; the two cross
terms cancel because the scalar parts of $xu\bar yv$ and
$vxu\bar y$ agree by cyclicity in the associative quaternion
algebra. Polarizing in the two input blocks therefore gives
\begin{equation}\label{eq:octonion-gram}
 VV^{\mathsf T}+\Gamma(VV^{\mathsf T})=2I_{64}.
\end{equation}

Suppose $A_R+\sigma\Gamma A_R=0$, where $\sigma\in\{1,-1\}$,
and put $r(e_a)=R_{0a}$. The matrix entry with row $(0,0)$
and column $(a,b)$ says
\[
 r(e_ae_b)+\sigma R_{ba}=0.
\]
If $\sigma=1$, taking $b=0$ shows $2r(e_a)=0$ for every $a$,
and then every entry of $R$ is zero. If $\sigma=-1$, the equation
instead gives $R_{ba}=r(e_ae_b)$. The entry with row $(0,j)$
and column $(a,b)$ now gives
\[
 r\bigl((e_ae_b)e_j-(e_ae_j)e_b\bigr)=0.
\]
The following products, computed directly from the defining
quaternion relations, span the eight-dimensional output space:
\[
\begin{array}{c|c@{\qquad}c|c}
(j,a,b)&\text{product difference}&(j,a,b)&\text{product difference}\\ \hline
(1,2,3)&-2e_0&(1,0,5)&2e_4\\
(1,2,2)&-2e_1&(1,0,4)&-2e_5\\
(1,0,3)&2e_2&(1,0,7)&-2e_6\\
(1,0,2)&-2e_3&(1,0,6)&2e_7
\end{array}
\]
Thus $r=0$ and $R=0$, proving both injectivity assertions.

Apply $\mathrm{Id}-\Gamma$ to $I=A_R+\Gamma A_S$.
The second injectivity assertion gives $R=S$.
Equation~\eqref{eq:octonion-gram} and the first injectivity assertion
then give $R=S=I_8/2$. Finally $V^{\mathsf T}V=8I_8$:
each output basis element occurs with a sign in exactly eight
multiplication-table entries, and each entry has one output.
Since eight is invertible, $VRV^{\mathsf T}$ has rank eight for
$R=I_8/2$. This proves the stated cost and its precise scope.
\end{proof}

The proof concerns the $64$-dimensional space of matrices
$VRV^{\mathsf T}$. It does not show that sixteen is the unrestricted
minimum at dimension eight, and it gives no tensor-power rule for
that minimum.
\subsection{A limitation of linear averaging in characteristic two}

The complex averaging proof uses a projection onto invariant
operators. The corresponding linear projection is unavailable in
characteristic two, even before a rank bound is imposed.

\begin{proposition}[Equivariant linear maps kill the identity]
\label{prop:char2-reynolds-obstruction}
Let $\kk$ have characteristic two, let $m\geq1$, and let
$V=(\kk^2)^{\otimes m}$ carry the diagonal action of
$G=\mathrm{SL}_2(\kk)$. Put $Z=\operatorname{End}_G(V)$.
Every $G$-equivariant linear map
\[
 \pi:\operatorname{End}_{\kk}(V)\longrightarrow Z
\]
for the conjugation actions satisfies $\pi(I_V)=0$.
In particular there is no equivariant linear retraction onto $Z$.
The assertion also applies to the algebraic group $\mathrm{SL}_2$.
\end{proposition}
\begin{proof}
Let $P=E_{00}\otimes I$ project onto the first basis vector in
the first spinor factor. In characteristic two,
$s=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
belongs to $G$. For $S=s^{\otimes m}$ one has
$SPS^{-1}=I_V-P$. Equivariance and the fact that every value of
$\pi$ commutes with $S$ give
\[
 \pi(I_V)=\pi(P)+\pi(SPS^{-1})
          =\pi(P)+S\pi(P)S^{-1}=2\pi(P)=0.
\]
Since $I_V\in Z$ is nonzero, a retraction cannot have this property.
\end{proof}

This rules out a Reynolds-type equivariant linear averaging map.
It does not rule out a polynomial-rank reduction to the modular
centralizer by a different procedure, or a crossing construction
inside that centralizer.

\subsection{A product-Bell diagonal construction problem}

A second explicit ansatz uses a complete diagonal algebra. It need
not be invariant under the diagonal spinor action, so it is a
separate construction family from the full centralizer above.

\begin{proposition}[Product-Bell diagonal reduction]
\label{prop:bell-diagonal-pt}
Put $q=2^n$, $U=(\mathbb C^2)^{\otimes n}$, and
$J=\epsilon^{\otimes n}$ as above. Pair the corresponding factors
of the two copies of $U$. On each pair let $P_0,P_1,P_2,P_3$ be
the rank-one projectors onto the four standard Bell vectors
\[
 (|00\rangle+|11\rangle)/\sqrt2,\quad
 (|00\rangle-|11\rangle)/\sqrt2,\quad
 (|01\rangle+|10\rangle)/\sqrt2,\quad
 (|01\rangle-|10\rangle)/\sqrt2.
\]
For $a\in\mathbb C^{\{0,1,2,3\}^n}$ set
$M(a)=\sum_xa_xP_{x_1}\otimes\cdots\otimes P_{x_n}$.
With $\mathbf1$ denoting the all-one vector and
\[
 G=\frac12(\mathbf1\mathbf1^{\mathsf T}-2I_4),
\]
one has
\[
 \Gamma_J M(b)=M(G^{\otimes n}b),\qquad
 \operatorname{rank}M(a)=|\operatorname{supp}a|.
\]
Consequently every solution
\begin{equation}\label{eq:bell-diagonal-affine}
 a+G^{\otimes n}b=\mathbf1
\end{equation}
gives an ordinary partial-transpose decomposition of total cost
$|\operatorname{supp}a|+|\operatorname{supp}b|$.
Conversely every decomposition with both twisted summands in this
diagonal algebra is represented by this equation.
\end{proposition}
\begin{proof}
For a two-by-two matrix,
$\epsilon^{-1}X^{\mathsf T}\epsilon=\operatorname{tr}(X)I-X$.
Each Bell projector has partial trace $I_2/2$, and therefore
\[
 \Gamma_\epsilon(P_j)=I_4/2-P_j
       =\sum_iG_{ij}P_i.
\]
Tensoring proves the transform. The mutually orthogonal projectors
have rank one, so the rank is precisely the number of nonzero
eigenvalues. Equation~\eqref{eq:spinor-transpose-conversion}
converts the second twisted summand to an ordinary one by
conjugation, preserving its rank. No restriction on the parity of
$n$ is needed.
\end{proof}

There is also a signed Fourier description. Identify each coordinate
with $\mathbb F_2^2$, put
$Q_0(z)=z_1+z_2+z_1z_2$, and define
$D_{xx}=(-1)^{\sum_iQ_0(x_i)}$.
Let $\mathcal F$ be the normalized Walsh transform for the
coordinatewise symplectic pairing:
\[
 \mathcal F_{xy}=2^{-n}
 (-1)^{\sum_i(x_{i,1}y_{i,2}+x_{i,2}y_{i,1})}.
\]
The quadratic identity
$Q_0(x+y)=Q_0(x)+Q_0(y)+x_1y_2+x_2y_1$
gives
\[
 G^{\otimes n}=(-1)^nD\mathcal F D.
\]
Thus \eqref{eq:bell-diagonal-affine} asks for
\[
 Da+(-1)^n\mathcal F(Db)=D\mathbf1
\]
with small supports on both sides. This is an exact reformulation
of this diagonal ansatz; no claim about the support minimum is
implicit in it.

\begin{example}[A finite dimension-eight witness]
\label{ex:bell-diagonal-eight}
Use base-four integer labels for three coordinates and put
\[
 \begin{split}
 A&=\{0,10,12,20,25,27,38,54\},\\
 B&=\{5,7,10,18,20,30,40,56\}.
 \end{split}
\]
Then $a=4\mathbf1_A$, $b=4\mathbf1_B$ solve
\eqref{eq:bell-diagonal-affine}. Indeed, if
$H=(\mathbf1\mathbf1^{\mathsf T}-2I_4)^{\otimes3}$, direct
integer summation gives
\[
 H\mathbf1_B=2\mathbf1-8\mathbf1_A.
\]
There are only $64$ entries to check: the signed sum is $-6$
on $A$ and $2$ elsewhere. The two ordinary summands consequently
have ranks eight and eight. This recovers a cost-sixteen upper
bound at $q=8$ within an explicitly diagonal family.
It neither proves optimality at $q=8$ nor gives a valid
tensor-power amplification rule.
\end{example}

\section{Finite Hurwitz identities and valid amplification}
\label{sec:hurwitz-amplification}

A short identity at one dimension need not give an asymptotic saving.
This issue matters for the complex formula of type $[12,12,18]$ of
Zhang--Zhu \cite[Theorem~1.1, equations~(3.1)--(3.3)]{ZhangZhu2026}:
\[
 \Bigl(\sum_{i=1}^{12}x_i^2\Bigr)
 \Bigl(\sum_{j=1}^{12}y_j^2\Bigr)
   =\sum_{\alpha=1}^{18}z_\alpha(x,y)^2.
\]
The squares are algebraic squares, without complex conjugation.
The following results analyze two valid ways to amplify it. Neither
method reaches the exponent $\sqrt2$ relevant to the square.

\subsection{Tensor products with a parity correction}

Write a formula of this type as Hurwitz--Radon matrices
$H_1,\ldots,H_{12}\in\mathbb C^{12\times18}$ satisfying
\[
 H_iH_i^{\mathsf T}=I_{12},\qquad
 H_iH_j^{\mathsf T}+H_jH_i^{\mathsf T}=0\quad(i\ne j).
\]
For a word $a\in[12]^\ell$ put
$H_a=H_{a_1}\otimes\cdots\otimes H_{a_\ell}$.
These matrices do not themselves satisfy the Hurwitz--Radon conditions:
a product of an even number of nonzero skew matrices, on separate
factors, is symmetric. A valid construction adds a vector $\xi_a$ to
correct this parity; see \cite[Section~5.2, p.~12]{Hrubes2026}.

\begin{proposition}[Cost of the full-word parity correction]
\label{prop:hurwitz-parity-cost}
For each $a\in[12]^\ell$, choose $\xi_a\in\mathbb C^t$ with
$\xi_a^{\mathsf T}\xi_a=1$ and put
$K_a=H_a\otimes\xi_a^{\mathsf T}$.
The matrices $K_a$ define a Hurwitz formula if and only if
\[
 \xi_a^{\mathsf T}\xi_b=0
 \quad\hbox{whenever }a\ne b\hbox{ have even Hamming distance}.
\]
Consequently
\[
 t\ge12^{\lfloor\ell/2\rfloor}.
\]
Its declared output length $18^\ell t$ has asymptotic exponent at
least $\log_{12}18+1/2$. Moreover the Gram matrix of its coefficient
vectors has rank at least
$12^{\ell+\lfloor\ell/2\rfloor}$; a compression preserving that Gram
matrix therefore still has exponent at least $3/2>\sqrt2$.
\end{proposition}

\begin{proof}
Each $H_i$ has row rank twelve. Sylvester's rank inequality gives
$\operatorname{rank}(H_iH_j^{\mathsf T})\ge12+12-18=6$,
so all these products are nonzero. Thus
$H_aH_b^{\mathsf T}$ is nonzero, and its transpose is itself times
$(-1)^{d_H(a,b)}$. Since
\[
 K_aK_b^{\mathsf T}
   =(H_aH_b^{\mathsf T})(\xi_a^{\mathsf T}\xi_b),
\]
the off-diagonal Hurwitz--Radon condition is automatic at odd
Hamming distance and requires exactly the stated orthogonality at
even distance.

Consider words whose consecutive coordinate pairs are equal, fixing
the last coordinate when $\ell$ is odd. There are
$12^{\lfloor\ell/2\rfloor}$ such words, and any two distinct ones have
positive even Hamming distance. Their vectors $\xi_a$ are mutually
orthogonal of norm squared one, hence linearly independent. This
proves the bound on $t$.

For each word in this set, all $12^\ell$ rows of $K_a$ are
orthonormal. Rows from different words in the set are orthogonal
because their correction vectors are. These rows form an identity
principal submatrix of the coefficient-vector Gram matrix of size
$12^{\ell+\lfloor\ell/2\rfloor}$. This proves the rank bound and its
consequence for Gram-preserving compression.
\end{proof}

Hrube\v{s}'s construction supplies correction vectors with
$t\le48^{\ell/2}$ \cite[Section~5.2, p.~12]{Hrubes2026}. Thus its
stated upper exponent for this seed is
\[
 \log_{12}(18\sqrt{48})=1.9421141086\ldots,
\]
whereas the declared-length lower bound in the proposition is
\[
 \log_{12}18+1/2=1.6631711630\ldots.
\]
The proposition concerns all tensor words with this scalar-vector
correction. It does not constrain a different composition rule,
a selected subfamily of words, or a recompression that changes the
Gram matrix while preserving only the polynomial identity.

The failure of uncorrected tensor powering is already explicit in
the Zhang--Zhu table. With one-based indices, put
$R=H_1H_2^{\mathsf T}$. Its entries satisfy $R_{12}=1$ and
$R_{21}=-1$. For the word pair $(1,1),(2,2)$, the corresponding
Hurwitz anticommutator has entry
$R_{12}^2+R_{21}^2=2$ at row pair $(1,1),(2,2)$, where zero is
required. This disproves that particular tensor-power construction,
not the existence of other formulas at the enlarged dimensions.

\subsection{The optimal permutation-invariant coefficients}

For the crossing in \eqref{eq:pt-crossing-definition}, a complex
sum of squares with coefficient vectors \(v_{ij}\) gives a seed.
Indeed, writing \(V\) for the matrix of rows \(v_{ij}^{\mathsf T}\),
polarization gives
\[
      A=VV^{\mathsf T}/2,\qquad A+\Gamma A=I.
\]
Conversely, if a complex seed \(B\) is symmetric of rank \(R\),
then \(2B\) is a sum of \(R\) outer squares by diagonalization by
congruence. Its value on \(x\otimes y\) is
\((x^{\mathsf T}x)(y^{\mathsf T}y)\) because partial transpose
preserves the value on product vectors. Thus a rank bound for
a symmetric seed directly bounds a formula length.

Fix \(A+\Gamma A=I_d\) over a field of characteristic different
from two, with \(d=q^2\), \(r=\operatorname{rank} A<d/2\),
\(w=d-r\). Write \(A_S\) for the tensor word of length \(k\)
using \(A\) in \(S\) and \(I-A\) elsewhere. Every seed in their
span has a unique expression
\[
 B=\sum_S c_S A_S,\qquad c_S+c_{S^{\rm c}}=1 .
\]
Indeed \(A\) and \(I-A\) are independent, their words sum to the
identity, and partial transpose complements the words. Put
\(j=\lceil k/2\rceil\). Write \(B_k\) for the seed taking
\(c_S=1\) above half size, \(0\) below it and \(1/2\) at equality.

\begin{theorem}[Majority at each power]\label{thm:hurwitz-majority-rate}
Suppose \(\operatorname{rank} A^2=r\). Then
\begin{equation}\label{eq:majority-rank-bounds}
 \binom{k}{j}r^j w^{k-j}\le\operatorname{rank} B_k
       \le\sum_{i=j}^k\binom{k}{i}r^i w^{k-i},\qquad
 \lim_{k\to\infty}(\operatorname{rank}B_k)^{1/k}=2\sqrt{rw}.
\end{equation}
If \(r\le d/5\), for \emph{each} \(k\ge1\) the unique seed of
least rank among those with \(c_S\) depending only on \(|S|\)
is \(B_k\). The conclusion includes even powers.
\end{theorem}
\begin{proof}
Write \(U=\operatorname{im}A\), \(W=\ker A\).
The rank condition makes these spaces complementary. Both letters
preserve both spaces, \(A\) is invertible on \(U\), and \(I-A\)
is the identity on \(W\). A word \(A_S\) kills the input block
with \(U\) in positions \(T\) and \(W\) elsewhere unless
\(S\subseteq T\). For \(B_k\) this leaves only \(|T|\ge j\).
On every block of size \(j\) exactly the word \(A_T\) survives,
with nonzero coefficient, and acts invertibly. This proves the
bounds. The successive terms in the upper tail have ratio at most
\(r/w<1\). Taking roots and using \(\binom{k}{j}^{1/k}\to2\)
gives the limit.

Now take any other permutation-invariant seed. Its first size \(t\)
with nonzero coefficient is strictly below \(j\), since the
complement equation determines all coefficients once the lower
half is given. Again exactly one word acts on each block of
size \(t\), and these blocks contribute separately. Its rank is at
least \(a_t=\binom{k}{t}r^t w^{k-t}\). By log concavity,
\(a_t\ge\min\{a_0,a_{j-1}\}\). When \(r/w\le1/4\) both endpoints
strictly exceed the whole upper tail for \(B_k\). Indeed
\[
 \sum_{i=j}^k a_i < w^k\, 2^k 4^{-j}\le a_0,\qquad
 \sum_{i=j}^k a_i\le \tfrac43 a_j,\qquad
 \frac{a_{j-1}}{a_j}=\frac{j}{k-j+1}\frac{w}{r}\ge2 .
\]
The strict inequality drops the positive binomial coefficients
below \(j\). This proves uniqueness.
\end{proof}

For the array of Zhang and Zhu
\cite[equations (3.1)--(3.3), pp.~6--7]{ZhangZhu2026}, the first
three columns of \(V\) have Gram matrix
\[
 \begin{pmatrix}12&0&-8i\\0&8&0\\-8i&0&-8\end{pmatrix}.
\]
It is the sum of four outer squares of each of the vectors
\((1,0,0),(-1,1,i),(1,1,-i)\). The remaining columns have disjoint
supports away from these entries. The labels \(2,3,4\) occur
twelve times each up to sign, and \(5,\ldots,16\) occur eight times
each. Thus the remaining block is \(12I_3\oplus8I_{12}\).
The first block is diagonalizable with eigenvalues \(8,8,-4\).
The invertible matrix \(V^{\mathsf T}V\) identifies the action
of \(2A\) on \(\operatorname{im}V\), complementary to
\(\ker V^{\mathsf T}\). Consequently \(A\) has eigenvalues
\(0,6,4,-2\) of multiplicities \(126,3,14,1\), respectively.
Theorem~\ref{thm:hurwitz-majority-rate} applies with \(r=18\) and
gives the optimal permutation-invariant exponent
\(\log_{12}(2\sqrt{18\cdot126})\).
In general \(r\ge q\) by \eqref{eq:pencil-seed-interval}, so even
majority with the smallest possible rank in this range costs rate
at least \(2q\sqrt{q-1}>q^{3/2}\).

\subsection{What arbitrary coefficients can save}

There are two useful lower bounds for the same fixed seed.
Neither requires \(\operatorname{rank} A^2=r\).
\begin{proposition}\label{prop:hurwitz-multilinear-barrier}
Every such \(B\) satisfies \(\operatorname{rank}B\ge r^j w^{k-j}\).
For the second bound, list the heights of the Jordan columns of
\(A\) over the algebraic closure, omitting only the first column
at zero. Let \(b\) be the largest remaining height.
Then
\[
 \operatorname{rank} B\ge
    \tfrac12\sum_{i=0}^k\binom ki
      \min\{r^i(w-b)^{k-i},r^{k-i}(w-b)^i\}.
\]
In particular for the Zhang--Zhu seed, with a fresh choice of
coefficients at each power,
\[
  2\sqrt{18\cdot112}\ \le\
  \liminf_{k\to\infty}\bigl(\min_B\operatorname{rank}B\bigr)^{1/k}
  \ \le\ \limsup_{k\to\infty}\bigl(\min_B\operatorname{rank}B\bigr)^{1/k}
  \ \le\ 2\sqrt{18\cdot126}.
\]
\end{proposition}
\begin{proof}
Choose \(S\) of least size \(t\) with \(c_S\ne0\).
Complementarity gives \(t\le j\). Use any complement of \(\ker A\)
in the positions of \(S\) and the kernel elsewhere. Only \(A_S\)
acts and it acts injectively, giving \(r^t w^{k-t}\ge r^j w^{k-j}\).

The first Jordan column at zero has height \(w\) and all remaining
columns together have height \(r\), so \(b\le r<w\).
Use weights \(a_0=w-b,\ a_1=r\) in
Lemma~\ref{lem:pencil-matrix}. The deficit is \(b\), so only
the first column at zero requires a positive weight, exactly
\(w-b\). Iterating the inequality evaluates the multilinear
polynomial at the binary strings, where its values are \(c_S\).
Each complementary pair contributes at least the cheaper of the
two weights. This proves the sum. For the indicated spectrum
\(b=14\). Lemma~\ref{lem:pencil-sum} gives the lower rate and
majority supplies the upper rate.
\end{proof}
The interval concerns the full multilinear span of this one seed.
It leaves open the optimum without permutation symmetry, even
though the gap from \(12^{\sqrt2}\) already follows from the
weaker single-block estimate.

\subsection{Asymmetric decompositions in the flip--cup algebra}
\label{subsec:flip-cup}

The elementary asymmetric decomposition supplies a different possible
starting point. On $H=\mathbb C^q\otimes\mathbb C^q$ let
\[
 F(e_i\otimes e_j)=e_j\otimes e_i,\qquad
 v=\sum_{i=1}^q e_i\otimes e_i,\qquad \Omega=vv^{\mathsf T}.
\]
Then $\Gamma F=\Omega$, $\Gamma\Omega=F$, and
\[
 I=(I-F)+\Gamma\Omega,\qquad
 \operatorname{rank}(I-F)=b:=\frac{q(q-1)}2,\qquad
 \operatorname{rank}\Omega=1.
\]
For $q=4$ this has total cost $7<4^{\sqrt2}$. The following finite
obstruction explains why multiplying this cost does not even give a
valid two-copy decomposition within the full algebra generated by
these three operators. Put
$\mathcal B_q=\operatorname{span}_{\mathbb C}\{I,F,\Omega\}$;
on its tensor powers, $\Gamma$ acts separately in every copy.

\begin{proposition}[Exact self-complementary rank in two copies]
\label{prop:flip-cup-two-copy}
For $q\ge4$, the minimum rank of
$A\in\mathcal B_q\otimes\mathcal B_q$ satisfying
$A+\Gamma A=I_{q^4}$ is
\[
 R=q^2+b^2.
\]
Consequently every asymmetric decomposition
$I_{q^4}=M+\Gamma N$ with
$M,N\in\mathcal B_q\otimes\mathcal B_q$ has
\[
 \operatorname{rank}M+\operatorname{rank}N
 \ge q^2+b^2=(b+1)^2+q-1.
\]
This last inequality is a lower bound on the asymmetric cost; the
first equality computes the self-complementary minimum.
\end{proposition}

\begin{proof}
Write $K=F-\Omega$ and $J=F+\Omega$. These are respectively odd and
even under $\Gamma$. Every self-complementary matrix therefore has
\[
 2A=I\otimes I+xK\otimes I+yI\otimes K
                  +zK\otimes J+wJ\otimes K.
\]
The three simultaneous eigenspaces are the cup line, of dimension
$1$ and eigenvalues $(K,J)=(1-q,1+q)$; the symmetric traceless
space, of dimension $a=q(q+1)/2-1$ and eigenvalues $(1,1)$; and the
antisymmetric space, of dimension $b$ and eigenvalues $(-1,-1)$.
Use symbols $0,+,-$ for these spaces.
The eigenvalues of $2A$ on $++,+-,-+,--$ are, respectively,
\[
 1+x+y+z+w,\quad 1+x-y-z-w,\quad
 1-x+y-z-w,\quad 1-x-y+z+w.
\]
Their block dimensions are $a^2,ab,ab,b^2$. Since
\[
 ab-R=\frac{q(q^2-4q+1)}2>0\qquad(q\ge4),
\]
any matrix of rank at most $R$ must vanish on the first three
blocks. This forces $x=y=-1$ and $z+w=1$, while the last eigenvalue
is $4$. The five remaining eigenvalues, in the order
$00,0+,0-,+0,-0$, are
\[
 -q(q-2),\quad 2q(1-z),\quad2qz,\quad2qz,\quad2q(1-z).
\]
Their nonzero block dimensions sum to $1+a+b=q^2$ when $z=0$ or
$z=1$, and to $1+2(a+b)$ otherwise. This both proves the lower bound
and gives a rank-$R$ matrix. Finally,
$A=(M+N)/2$ is self-complementary for every asymmetric decomposition,
and its rank is at most $\operatorname{rank}M+\operatorname{rank}N$.
\end{proof}

\begin{proposition}[Exact asymmetric cost in two copies]
\label{prop:flip-cup-asymmetric-two-copy}
For every $q\ge4$, the exact minimum of
$\operatorname{rank}M+\operatorname{rank}N$ over
$I_{q^4}=M+\Gamma N$ with
$M,N\in\mathcal B_q\otimes\mathcal B_q$ is
\[
 C=b^2+2q^2-1.
\]
In particular the minimum is $67$ when $q=4$.
\end{proposition}

\begin{proof}
The functional averaging the $+$ and $-$ eigenvalues is invariant
under $\Gamma$, since it takes values $1,0,0$ on $I,F,\Omega$.
Consequently the sum of the four $\{+,-\}^2$ eigenvalues across $M$
and $N$ is $4$. At least one of these blocks survives. Each costs
at least $b^2$, and $2b^2>C$ for $q\ge4$. Thus any pair of cost at
most $C$ has exactly one such block, with eigenvalue $4$.
Its type cannot be $++$, since $a^2>C$.
Exchanging the pair and the two copies reduces the possibilities to
one block of $M$, of type $--$ or $+-$.

Let $(s,t)$ be that pair of signs. The space of operators vanishing
on all four $\{+,-\}^2$ blocks is
\[
 S_0=\operatorname{span}\{
 \Omega\otimes I,\Omega\otimes F,\Omega\otimes\Omega,
 I\otimes\Omega,F\otimes\Omega\}.
\]
The tensor basis $I,F,\Omega$ gives
$S_0\cap\Gamma S_0=\operatorname{span}\{
\Omega\otimes F,F\otimes\Omega\}$.
Every pair in the given case is therefore
\begin{align*}
 M&=(I+sF)\otimes(I+tF)
       +\alpha\Omega\otimes F+\beta F\otimes\Omega,\\
 N&=-s\Omega\otimes I-tI\otimes\Omega-st\Omega\otimes\Omega
       -\alpha F\otimes\Omega-\beta\Omega\otimes F.
\end{align*}
For $s=t=-1$, the four axis blocks associated with each parameter
$z=\alpha$ or $\beta$ have total rank contribution
\[
 (a+b)\mathbf1_{z\ne0}
       +a\mathbf1_{z\ne1}+b\mathbf1_{z\ne-1}\ge a+b.
\]
The two scalar-scalar eigenvalues sum to $q(2-q)\ne0$, so these
blocks together contribute at least one more. Adding the $--$
block proves the lower bound $b^2+2(a+b)+1=C$.
For $s=1,t=-1$, the four axis blocks associated with $\beta$ alone
contribute
\[
 (a+b)\mathbf1_{\beta\ne0}
       +a\mathbf1_{\beta\ne-1}+b\mathbf1_{\beta\ne1}\ge a+b.
\]
Together with the $+-$ block this gives $ab+a+b>C$, by the same
positive difference $q(q^2-4q+1)/2$ used above.
Finally the pair
\[
 M=(I-F)\otimes(I-F),\qquad
 N=\Omega\otimes I+I\otimes\Omega-\Omega\otimes\Omega
\]
attains $C$: its ranks are $b^2$ and $2q^2-1$.
\end{proof}

\begin{proposition}[An all-copy bound in the same algebra]
\label{prop:flip-cup-all-copy}
For all $q\ge2$ and $k\ge1$, every self-complementary
$A\in\mathcal B_q^{\otimes k}$ satisfies
\[
 \operatorname{rank}A\ge b^k.
\]
The same lower bound holds for the total rank of any asymmetric
$I=M+\Gamma N$ with $M,N\in\mathcal B_q^{\otimes k}$.
For each fixed $q\ge5$, this rate is strictly greater than
$q^{\sqrt2}$. Thus arbitrary recombinations in this full tensor
algebra cannot give the desired exponent in those dimensions.
This bound alone leaves the dimensions $q=2,3,4$ open.
Theorem~\ref{prop:full-flip-cup-four} supplies a stronger
all-copy bound that resolves the $q=4$ case.
\end{proposition}

\begin{proof}
Every self-complementary matrix is $I/2$ plus a linear combination
of words in $I,J,K$ with an odd number of $K$ factors. On the
$2^k$ blocks using only $+$ and $-$, both $J$ and $K$ have the
same sign eigenvalue in each coordinate. Every odd word becomes
a nonconstant sign monomial, whose average over these blocks is
zero. The average eigenvalue of $A$ is consequently $1/2$.
At least one such block survives, and each has dimension at least
$b^k$. Averaging an asymmetric pair proves its bound as before.
For $q\ge6$, $(q-1)^2>4q$ gives $b>q^{3/2}>q^{\sqrt2}$.
For $q=5$, the exact inequalities
$10^7>5^{10}$ and $10/7>\sqrt2$ give the same conclusion.
\end{proof}

These bounds impose no condition on decompositions leaving
$\mathcal B_q^{\otimes k}$ and supply no assertion that the optimal
finite cost is submultiplicative. For $q=4$, the stronger conclusion in
Theorem~\ref{prop:full-flip-cup-four} is obtained by tensoring
explicit support-packing certificates. That argument is what
justifies an all-copy obstruction; the finite optimal cost alone
does not supply it.

\subsection{A moment bound for flip and cup coding}

A natural asymmetric extension of the one-copy decomposition keeps
one summand in the algebra of flips and the other in the algebra of
cups. This allows arbitrary coefficient choices, including coding
and threshold rules. The next result excludes all such rules for
$q=4$. Its rank argument is the classical character-moment mechanism
behind the Rao bound for orthogonal arrays
\cite{Rao1947}; see also \cite[Section~3.4 and Theorem~4.1]{Stinson2018}.
The proof below permits arbitrary complex weights and gives the
specific operator-rank consequence needed here.

\begin{proposition}[All-copy bound for two separate operator algebras]
\label{prop:flip-cup-separated-barrier}
Let $q\ge2$, $d=q^2$, $b=q(q-1)/2$, and suppose
\[
 I=M+\Gamma N,\qquad
 M\in\operatorname{span}\{I,F\}^{\otimes k},\qquad
 N\in\operatorname{span}\{I,\Omega\}^{\otimes k}.
\]
Put $C=\operatorname{rank}M+\operatorname{rank}N$.
For every integer $0\le L\le k$,
\[
 C<(d-1)^{k-L}
 \quad\Longrightarrow\quad
 \operatorname{rank}M\ge
 b^k\sum_{j=0}^{\lfloor L/2\rfloor}\binom{k}{j}.
\]
Consequently every sequence of such decompositions, with coefficients
chosen arbitrarily at each $k$, satisfies, for $0<\rho<1/2$,
\[
 \liminf_{k\to\infty}C_k^{1/k}
 \ge\min\left\{(d-1)^{1-2\rho},
       \frac{b}{\rho^\rho(1-\rho)^{1-\rho}}\right\}.
\]
In particular, for $q=4$ and $\rho=1/10$ this lower rate is
\[
 \min\{15^{4/5},60/9^{9/10}\}>8>4^{\sqrt2}.
\]
This concerns the two separate algebras displayed above, rather than
arbitrary pairs in $\mathcal B_q^{\otimes k}$.
\end{proposition}

\begin{proof}
For $S\subseteq[k]$, write $F_S$ for the tensor word with $F$ in
positions $S$ and $I$ elsewhere, and define $\Omega_S$ likewise.
Unique expansion in the flip algebra gives
\[
 M=\sum_S c_SF_S,\qquad N=I-\sum_Sc_S\Omega_S.
\]
On the cup eigenspace in exactly the positions $T\subseteq[k]$,
and its kernel elsewhere, $N$ has eigenvalue
\[
 n(T)=1-\sum_{S\subseteq T}c_Sq^{|S|}.
\]
This block has dimension $(d-1)^{k-|T|}$. The strict cost hypothesis
therefore forces $n(T)=0$ for every $|T|\le L$. Induction on $|T|$
gives
\[
 c_\varnothing=1,\qquad c_S=0\quad(1\le|S|\le L).
\]
On the flip eigenspaces, label signs by $x\in\{-1,1\}^k$ and put
$f(x)=\sum_Sc_S\chi_S(x)$, where
$\chi_S(x)=\prod_{i\in S}x_i$. Every nonzero $f(x)$ contributes
at least $b^k$ to $\operatorname{rank}M$.

Let $t=\lfloor L/2\rfloor$ and index a matrix by subsets of size
at most $t$. Character orthogonality gives
\[
 H_{S,T}=2^{-k}\sum_x f(x)\chi_S(x)\chi_T(x)
        =c_{S\mathbin\triangle T}=\mathbf1_{S=T}.
\]
Thus $H$ is the identity matrix of size
$\sum_{j=0}^{t}\binom{k}{j}$. On the other hand it is a sum of
$|\operatorname{supp}f|$ rank-one matrices,
\[
 H=\sum_{x\in\operatorname{supp}f}
     2^{-k}f(x)\,v(x)v(x)^{\mathsf T},
 \qquad v(x)=(\chi_S(x))_{|S|\le t}.
\]
Its rank is at most that support size, even when the coefficients
are complex. Multiplication by $b^k$ proves the finite bound.

Take $L=\lfloor2\rho k\rfloor$. For each $k$, either the cost
is at least $(d-1)^{k-L}$ or the finite conclusion applies. Taking
$k$th roots and using the binomial-entropy asymptotic gives the
stated minimum. Finally $15^4=50625>32768=8^5$, while
$5^{10}=9765625>6718464=2^{10}3^8$ proves
$60/9^{9/10}>8$. These exact comparisons establish the claimed
strict gap above the square exponent.
\end{proof}

\subsection{The Hodge algebra and a quaternary Fourier equation}

The four-dimensional Hodge operator enlarges the local flip--cup
algebra. The following exact reformulation keeps every coefficient
in the enlarged algebra. Its Fourier matrix is the classical
quaternary MacWilliams matrix
\cite[Theorems~5 and~16]{CRSS1998}; the shadow transform and the
positivity hypotheses used for quantum-code bounds are discussed in
\cite[Theorems~1, 4 and Corollary~7]{Rains1999}.

\begin{proposition}[Hodge algebra as a binary tensor transform]
\label{prop:hodge-fourier}
On $\mathbb C^4\otimes\mathbb C^4$ let
\[
 H_{ij,ab}=\frac12\epsilon_{ijab},\qquad
 \mathcal H=\operatorname{span}_{\mathbb C}\{I,F,\Omega,H\},
\]
where $\epsilon_{1234}=1$ is the alternating symbol. The algebra
$\mathcal H$ is commutative and has four common eigenspaces labelled
$00,01,10,11$, of dimensions $1,3,3,9$. On their scalar eigenvalues
partial transpose acts as $T\otimes T$, where
\[
 T=\frac12\begin{pmatrix}-1&3\\1&1\end{pmatrix}.
\]
Consequently $\mathcal H^{\otimes k}$ identifies with all complex
functions $a$ on $\{0,1\}^{2k}$, with
\[
 \operatorname{rank}a
   =\sum_{x:a(x)\ne0}3^{|x|},\qquad
 \Gamma a=T^{\otimes2k}a.
\]
No sign or permutation-symmetry condition is imposed on $a$.
\end{proposition}

\begin{proof}
Contraction of two alternating symbols gives
$H^2=(I-F)/2$. Also $FH=HF=-H$, $\Omega H=H\Omega=0$,
$\Omega^2=4\Omega$ and $F\Omega=\Omega$. Thus the four pairwise
orthogonal projectors are
\[
 P_{00}=\frac\Omega4,\quad
 P_{01}=\frac{I-F}4+\frac H2,\quad
 P_{10}=\frac{I-F}4-\frac H2,\quad
 P_{11}=\frac{I+F}2-\frac\Omega4.
\]
They sum to $I$. The first and last images are the cup line and
the symmetric traceless subspace. On the six-dimensional exterior
square, $H^2=I$ and $\operatorname{tr}H=0$, so its two eigenspaces
have dimension three each. These observations establish the stated
dimensions and the algebra decomposition.

Partial transpose fixes $I$, exchanges $F,\Omega$, and sends
$H$ to $-H$. Evaluating the transformed projectors gives, in the
specified order,
\[
 \frac14\begin{pmatrix}
 1&-3&-3&9\\-1&-1&3&3\\-1&3&-1&3\\1&1&1&1
 \end{pmatrix}=T\otimes T.
\]
Tensoring these projectors proves both the function-space
identification and the weighted-support rank formula.
\end{proof}

Call a function on $\mathbb F_4^n$ \emph{coordinate-radial} if it
depends only on which coordinates are zero. Here $\mathbb F_4$ is
used as the additive group $\mathbb F_2^2$, with its nondegenerate
alternating form $B$. Define the normalized Fourier transform
\[
 (\mathcal Fg)(y)=2^{-n}\sum_{x\in\mathbb F_4^n}
 (-1)^{\sum_iB(x_i,y_i)}g(x).
\]

\begin{corollary}[An exact support formulation]
\label{cor:hodge-fourier-sparsity}
Put $n=2k$ and $s(x)=(-1)^{\#\{i:x_i=0\}}$.
The equation $A+\Gamma A=I$ in $\mathcal H^{\otimes k}$ is
exactly equivalent to
\[
 g+\mathcal Fg=s
\]
for a coordinate-radial complex function $g$, and
$\operatorname{rank}A=|\operatorname{supp}g|$.
Likewise $M+\Gamma N=I$ is equivalent to
$h+\mathcal Fj=s$, with both functions coordinate-radial and
cost $|\operatorname{supp}h|+|\operatorname{supp}j|$.
\end{corollary}

\begin{proof}
On a single coordinate, a radial function with values $(a,b)$
at zero and at the three nonzero elements transforms to
$((a+3b)/2,(a-b)/2)$. Hence the radial transform is
$K^{\otimes n}$, where
\[
 K=\frac12\begin{pmatrix}1&3\\1&-1\end{pmatrix},\qquad
 D=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\qquad T=-DKD.
\]
Since $n$ is even, $T^{\otimes n}=D^{\otimes n}
K^{\otimes n}D^{\otimes n}$. Multiplication by $D^{\otimes n}$
is multiplication by $s$. Apply this operation to the equation
in Proposition~\ref{prop:hodge-fourier}. A binary word $x$ has
$3^{|x|}$ preimages under the zero/nonzero map, so the weighted
support becomes ordinary support cardinality. The same calculation
proves the asymmetric statement. It also gives $\mathcal Fs=s$.
\end{proof}

This formulation does not import the nonnegativity conditions for
code enumerators. For example, an additive self-dual code $C$ has
$\mathcal F\mathbf1_C=\mathbf1_C$ by character orthogonality,
since $|C|=2^n$. Its indicator therefore gives
$2\mathbf1_C$ on the left, which cannot equal the everywhere
nonzero sign function $s$. Its coordinate-radial average is
nonnegative and likewise cannot equal $s/2$. This excludes that
direct substitution only; linear combinations of code and shadow
data require separate analysis. The support reformulation supplies
no multiplicativity assertion for its minimum cost.

\section{All tensor powers of the flip--cup algebra in wire dimension four}
\label{sec:full-flip-cup}

The finite two-copy calculation leaves open whether different
coefficients at larger copy numbers could improve the exponent.
An invariant-support argument resolves that question for the entire
flip--cup algebra in wire dimension four. The bound applies to arbitrary
coefficients in both summands, including coefficients that change with
the number of copies. It is not a statement about unrestricted
partial-transpose decompositions.

The algebra generated by the identity, flip and cup is the familiar
algebra of orthogonally invariant operators; its three projectors and
their partial transposes are described in
\cite[Section~VI.B, pp.~5--6]{ADVW2002}. That work concerns positive
states and entanglement quantities. We impose no positivity condition
and prove the rank bound below directly.

\begin{lemma}[Invariant supports and product packings]
\label{lem:invariant-support-packing}
Let $T$ be a linear involution on $\kk^J$, where $J$ is finite,
and suppose $T\mathbf1=\mathbf1$. Assign positive real weights
$w_x$ to $x\in J$. Suppose linear functionals $\ell_j$ satisfy
\[
 \ell_jT=\ell_j,\qquad \ell_j(\mathbf1)=1,
 \qquad \operatorname{supp}\ell_j\subseteq E_j\subseteq J.
\]
Let $\lambda_j\geq0$ be real numbers such that
\[
 \sum_{j:x\in E_j}\lambda_j\leq w_x\qquad(x\in J),
 \qquad L=\sum_j\lambda_j.
\]
If $m,n\in\kk^{J^t}$ satisfy
$m+T^{\otimes t}n=\mathbf1$, then
\[
 \sum_{x\in\operatorname{supp}m}\prod_{a=1}^t w_{x_a}
 +\sum_{x\in\operatorname{supp}n}\prod_{a=1}^t w_{x_a}
 \geq L^t.
\]
If $\operatorname{char}\kk\ne2$ and
$a+T^{\otimes t}a=\mathbf1$, the same lower bound holds for the
single weighted support of $a$. The conclusion also holds for a
product of different finite systems, with the product of their
packing totals on the right.
\end{lemma}
\begin{proof}
For every tuple $\mathbf j=(j_1,\ldots,j_t)$, the tensor product
$\ell_{j_1}\otimes\cdots\otimes\ell_{j_t}$ is invariant under
$T^{\otimes t}$ and takes value one on $\mathbf1$.
Thus its values on $m,n$ sum to one. At least one of the two vectors
has a nonzero coordinate in
$E_{j_1}\times\cdots\times E_{j_t}$.
In the self-complementary case its value on $a$ is $1/2$, so the
same product set meets the support of $a$.

Give this product set weight $\prod_a\lambda_{j_a}$.
Their total weight is $L^t$. Each support coordinate $x$ can account
for at most
\[
 \sum_{\mathbf j:x_a\in E_{j_a}\ \forall a}
       \prod_a\lambda_{j_a}
 =\prod_a\left(\sum_{j:x_a\in E_j}\lambda_j\right)
 \leq\prod_a w_{x_a}
\]
of that weight. Summing over the support, or the two supports,
proves the inequalities. The argument uses no tensorization claim
about minimum rank. It works unchanged with different systems
in the factors.
\end{proof}

\begin{theorem}[The full algebra in wire dimension four stays above the square exponent]
\label{prop:full-flip-cup-four}
Let $\kk$ have characteristic other than two. On
$\kk^4\otimes\kk^4$, let $F$ be the flip and
$\Omega=vv^{\mathsf T}$, where $v=\sum_{i=1}^4e_i\otimes e_i$.
Put $\mathcal B_4=\operatorname{span}\{I,F,\Omega\}$, and let
$\Gamma$ be partial transpose in the second factor, extended
copywise. For every $k\geq0$, every
$A\in\mathcal B_4^{\otimes k}$ satisfying $A+\Gamma A=I$ obeys
\begin{equation}\label{eq:full-flip-cup-four-bound}
 \operatorname{rank}A\geq
 52^{\lfloor k/2\rfloor}7^{k\bmod2}.
\end{equation}
For every $M,N$ in the same algebra with $I=M+\Gamma N$,
their total rank obeys the same bound.

Consequently every sequence of such decompositions has lower
asymptotic rank rate at least $\sqrt{52}$ and exponent, in wire
dimension $4^k$, at least
\[
 \tfrac12\log_4 52=1.4251099\ldots>\sqrt2.
\]
\end{theorem}
\begin{proof}
The simultaneous invariant spaces are the cup line, the symmetric
trace-zero space, and the antisymmetric space. Denote their types
by $0,+,-$; their dimensions are respectively $1,9,6$.
This is a direct sum over every field under consideration: the
eigenvalues of $F$ are $1,-1$, and $\Omega$ acts by the nonzero
scalar four on the cup line and by zero on its complement.
An element of $\mathcal B_4$ is scalar on each of these spaces.

Partial transpose fixes $I$ and exchanges $F,\Omega$.
If an operator has eigenvalues $(a_0,a_+,a_-)$, direct substitution
in $\alpha I+\beta F+\gamma\Omega$ shows that its partial
transpose has eigenvalue vector $Ta$, where
\begin{equation}\label{eq:flip-cup-four-transform}
 T=\frac14\begin{pmatrix}
 1&9&-6\\1&1&2\\-1&3&2
 \end{pmatrix}.
\end{equation}
In $k$ copies, eigenvalue coordinates are indexed by $\{0,+,-\}^k$,
their block dimensions are the products of $w=(1,9,6)$, and the
transformation is $T^{\otimes k}$. Matrix rank is exactly the
weighted support of the eigenvalue vector.

For two copies use the coordinate order
\[
 00,\ 0+,\ 0-,\ +0,\ ++,\ +-,\ -0,\ -+,\ --.
\]
The following five rows define the functionals $8\ell_1,\ldots,8\ell_5$:
\begin{equation}\label{eq:flip-cup-four-certificate}
 \begin{pmatrix}
 -1&0&0&0&-3&6&0&6&0\\
 0&1&1&0&3&3&0&0&0\\
 0&0&0&1&3&0&1&3&0\\
 0&0&0&0&2&2&0&2&2\\
 0&1&0&1&2&2&0&2&0
 \end{pmatrix}.
\end{equation}
Every row sums to eight. Multiplying each row by $T\otimes T$
leaves it unchanged, as direct multiplication of the displayed
integer matrices verifies. These identities only divide by powers
of two, so they hold in every characteristic in the theorem.
Take $E_j$ to be the displayed rational support of row $j$, even
if some of its entries vanish after reduction, and assign weights
\[
 (\lambda_1,\ldots,\lambda_5)=(1,6,6,36,3).
\]
Their total is $52$. Their coordinate loads are
\[
 (1,9,6,9,52,46,6,46,36)
 \leq(1,9,6,9,81,54,6,54,36)=w\otimes w.
\]
Lemma~\ref{lem:invariant-support-packing} applied to $t$ such
two-copy systems proves the factor $52^t$.

For a remaining single copy, use
$\ell_0=(1,3,0)/4$ and $\ell_1=(0,2,2)/4$.
Both are invariant under $T$ and take value one on $\mathbf1$.
Assign their supports weights one and six. The coordinate loads
are $(1,7,6)\leq(1,9,6)$, with total seven. The mixed product
version of the lemma proves \eqref{eq:full-flip-cup-four-bound}
for odd $k$ as well. For $k=0$, the self-complementary scalar is
$1/2$ and has rank one; the asserted bound is also one.
The lemma gives the asymmetric claim directly, or it follows by
applying the self-complementary bound to $(M+N)/2$ and using rank
subadditivity.

Taking $k$th roots gives the rate $\sqrt{52}$. To check the strict
comparison without decimal approximations, note that
\[
 52^6=19770609664>17179869184=4^{17},
 \qquad \sqrt2<\frac{17}{12}.
\]
Hence $\sqrt{52}>4^{17/12}>4^{\sqrt2}$, proving the exponent claim.
\end{proof}

\section{The cost of scalar commutators in a local factor}
\label{sec:cross-scalar}

Over a field of prime characteristic a small matrix can implement
differentiation on truncated polynomials. To use several differentiations
in a local tensor factor one needs to know how much dimension they cost.
In the usual Weyl relations the differentiations commute with each other,
as do the multiplication operators. Here we prescribe only the commutators
between the two lists. The exact answer depends on the power of the
characteristic dividing the local dimension. The connection to the
crossing is visible in the product of two local sums. Write
\(Z_i=L_i\otimes I+I\otimes R_i\). Then
\begin{equation}\label{eq:pt-commutator}
 \Gamma(Z_i Z_j)-\Gamma(Z_i)\Gamma(Z_j)
                   = I\otimes [R_i,R_j]^{\mathsf T}.
\end{equation}
This follows by expanding the four terms. The two sides of the
next theorem are the two lists of right factors in such products.
The same calculation works with a conjugate of transpose.

\begin{theorem}\label{thm:cross-scalar}
Let $F$ have characteristic $p>0$, let $d\ge1$, and let $C$ be a
rectangular matrix over $F$ of rank $n$. There are two lists of
$d$-by-$d$ matrices satisfying
\[
             [A_i,B_j]= C_{ij} I_d
\]
if and only if $p^{\lceil n/2\rceil}$ divides $d$.
If either list is required to commute internally, the condition is
$p^n\mid d$.

More precisely, suppose $C=I_n$ and the commutators among the $B_j$
are prescribed by $[B_i,B_j]=\Omega_{ij} I_d$, with $\Omega$
alternating of rank $2s$. The exact condition is $p^{n-s}\mid d$.
\end{theorem}

For instance, in characteristic two a local factor of dimension $6$
allows just two independent cross relations. The larger dimension $7$
allows none. A tensor product of local factors of dimensions $d_i$
allows exactly $2\sum_i v_p(d_i)$ independent relations even when the
matrices on the tensor product can act jointly on all factors.

In the order-five swap problem Bulgaru
\cite[p.~19, the length-\((5,5)\) case]{BulgaruSwap}
obtains three pairs satisfying
\([T_i,B_j]=\delta_{ij} Z\) with \(Z\) invertible.
Bulgaru already excludes the case of a cyclic general linear
combination of the \(T_i\). He shows that in this case the \(B_j\)
commute with \(Z\), so replacing \(T_i\) by \(Z^{-1}T_i\) gives
the scalar relations. Our divisibility test recovers his contradiction
in positive characteristic, since \(p^2\) cannot divide five.
The same substitution requires a commutation hypothesis in
general. We make no assertion for a general invertible \(Z\).

With both lists commuting and \(C=I_n\) one has
the Weyl algebra in characteristic \(p\). The division by \(p^n\)
in that case is also explained by the matrix fibers of the algebra
of crystalline differential operators on affine space
\cite[Section~2.2, Theorem~2.2.3]{BMR2006Az}.
The truncated polynomial algebra that will appear in the argument
also occurs in Block's classification of differentiably simple
algebras \cite[Main Theorem, p.~434]{Block1969Diff}.
We need to count directions when the same-side commutators need
not even be scalar. We give the module argument directly.

\begin{proof}
Row and column operations on $C$ are changes of the two lists.
Removing the zero rows and columns loses no constraint on the active
block, and the inactive matrices can be set to zero for existence.
We work with $C=I_n$.

First there is a useful size bound that keeps track of the algebra in
which the calculation takes place. Put $\mathcal B=F[B_1,\ldots,B_n]$,
where all words are allowed, and write $D_i=[A_i,-]$ on $\mathcal B$.
These derivations commute and have $D_i^p=0$, since their commutators
and their $p$th powers are derivations killing all generators.
On ordered monomials,
\[
 D_i(B_1^{e_1}\cdots B_n^{e_n})
   =e_i B_1^{e_1}\cdots B_i^{e_i-1}\cdots B_n^{e_n}.
\]
In a dependence among the monomials with $0\le e_i<p$, take a
nonzero coefficient of highest total degree and apply
$\prod D_i^{e_i}$ for that index. Only the chosen term survives,
multiplied by $\prod e_i!\ne0$. Thus $p^n\le\dim\mathcal B\le d^2$.
This also bounds the space of ordered words in any implementation
that uses only a prescribed subalgebra.

To prove divisibility we account separately for the directions that
act inside a simple $\mathcal B$-module and those that move it.
The latter each cost a full factor $p$. Inside a simple module the
directions have scalar mutual commutators, so at least half can be
chosen to commute.

\smallskip\noindent
\emph{Commuting directions.}
Suppose $X_1,\ldots,X_b$ commute on a finite dimensional space $U$,
and $[X_i,Y_j]=\delta_{ij} I$, with no condition on the $Y_j$.
Then $p^b\mid\dim U$. We can extend scalars to an algebraic closure.
The operators $X_i^p$ commute with both lists. On a simple composition
factor for their joint algebra all $X_i^p$ are scalars by Schur's
lemma. Subtract scalar roots to make $X_i^p=0$. On this factor
\[
 X_1^{p-1}Y_1^{p-1}v=(p-1)!\,v\quad(v\in\ker X_1).
\]
In particular $\ker X_1=\operatorname{im} X_1^{p-1}$, so every
Jordan block has length $p$. The space $\ker X_1$ is stable under
both remaining lists. Induction on $b$ proves the assertion on each
factor, hence on $U$ by addition.

\smallskip\noindent
\emph{Directions preserving a simple module.}
Extend scalars and take a simple composition factor $V$ for the
joint algebra of both lists. Continue to write $\mathcal B$ for
its acting image on $V$. Choose a simple $\mathcal B$-submodule $U$
of $V$, write $J$ for its annihilator in $\mathcal B$, and put
\[
              E=\{v\in V:Jv=0\},\qquad S=\mathcal B/J.
\]
We have $S=\operatorname{End}(U)$ by the finite dimensional density
theorem. Indeed, evaluating the algebra on a basis of $U$ gives a
submodule of $U^{\dim U}$. A proper submodule would be killed by a
nonzero map from that direct sum to $U$, since the sum is semisimple.
Such a map is a scalar row by Schur's lemma and would give a linear
dependence among the basis vectors by evaluation at the identity.
Thus the evaluation is onto. In particular $E$ is a direct sum of
copies of $U$, by the matrix units of $S$.

For $\lambda\in F^n$ (now over the algebraic closure) put
$A_\lambda=\sum_i\lambda_iA_i$, $D_\lambda=[A_\lambda,-]$, and
\[
 H=\{\lambda: D_\lambda J\subseteq J\},\qquad
 h=\dim H,\qquad t=n-h.
\]
Each $A_\lambda$ for $\lambda\in H$ preserves $E$.
The corresponding derivation of $S$ is inner, say $[T_\lambda,-]$,
with $T_\lambda$ chosen linearly in $\lambda$. For matrix units
$e_{ab}$ one can take $T_\lambda=\sum_i D_\lambda(e_{i1})e_{1i}$,
as the product rule for $e_{ab}e_{i1}$ shows. The derivations
commute, so $[T_\lambda,T_\mu]$ is scalar. These scalars define an
alternating form on $H$, also when $p=2$. If it has rank $2r$, a
totally isotropic subspace has dimension $h-r$ by taking the radical
and one vector from each symplectic pair. For a basis $\lambda_i$
of that subspace the $T_{\lambda_i}$ commute. Choose $h-r$ linear
combinations $Y_j$ of the images of the $B_k$ with
$[T_{\lambda_i},Y_j]=\delta_{ij} I_U$, using the full row rank of
the $\lambda_i$. The commuting case gives
\[
                    p^{h-r}\mid\dim U,\qquad
                    p^{h-r}\mid\dim E .
\]

\smallskip\noindent
\emph{The other directions.}
Choose a basis of a complement of $H$, and denote its operators and
derivations by $L_i,\partial_i$, $1\le i\le t$. We claim that
\[
           V=\bigoplus_{0\le e_i<p} L_1^{e_1}\cdots L_t^{e_t} E .
           \tag{*}\label{eq:cross-blocks}
\]
First consider the span $V_a$ of all words of length at most $a$
in the $L_i$ applied to $E$, and set $V_a=0$ for $a<0$. It is stable under
$\mathcal B$, by moving algebra elements past the letters using
$[L_i,\mathcal B]\subseteq\mathcal B$. The centralizer of $\mathcal B$
preserves $E$ and is closed under commutators with each $L_i$, by
Jacobi. It therefore preserves each $V_a$ as well. In particular
$[L_i,L_j]$ and $L_i^p$ preserve each $V_a$, since the derivations
commute and have zero $p$th powers. Interchanging two letters changes
a word only by terms of lower filtration degree. A run of $p$ equal
letters also reduces to lower degree. Hence the displayed words span
$\bigcup_a V_a$. This union is stable under every $A_\lambda$ for
$\lambda\in H$ by the same commutation argument, since
$[A_\lambda,L_i]$ centralizes $\mathcal B$. It is nonzero and is
therefore all of $V$.

For independence the map
\[
      J\longrightarrow S^t,\qquad
      x\longmapsto(\partial_i x\bmod J)_{i=1}^t
\]
is onto. Its image is an $S$-bimodule by the product rule, as
$\partial_i(J^2)\subseteq J$. Multiplication on the two sides by
matrix units extracts every common matrix entry and places it at
any position. Thus a proper image would satisfy a nontrivial scalar
linear relation among the $t$ coordinates, contradicting the choice
of complement. Choose $x_j\in J$ mapping to the $j$th unit tuple.
Since $JE=0$, commuting $J$ through words gives $JV_a\subseteq V_{a-1}$.
More precisely, for $|e|=a\ge1$ and $v\in E$,
\[
        x_j L^e v\equiv -e_j L^{e-\mathbf e_j}v
                      \pmod{V_{a-2}},
\]
with a zero term when $e_j=0$. Indeed a single commutation gives
$-\partial_i x_j$, which acts on $E$ as $-\delta_{ij}$, and every
further commutation loses another letter. In a relation choose a term
of maximal degree and apply $x_1^{e_1}\cdots x_t^{e_t}$. The only
survivor is $(-1)^{|e|}\prod_i e_i!$ times its coefficient vector
in $E$. This proves both directness and injectivity on each copy in
\eqref{eq:cross-blocks}. Consequently
\[
           \dim V=p^t\dim E,\qquad
           p^{n-r}\mid\dim V,\qquad r\le\lfloor n/2\rfloor .
\]
Summing the factor dimensions proves the required divisibility.

\smallskip\noindent
\emph{Prescribed scalar commutators and attainment.}
If the $B$-commutators are given by $\Omega$, an isotropic subspace
of dimension $n-s$ gives commuting $B$ combinations with dual $A$
combinations. This proves necessity by the commuting case. Change
the $B$ basis and the inverse dual $A$ basis to put $\Omega$ in
symplectic blocks and a zero block. On $F[x]/(x^p)$ let $M$ multiply
by $x$ and let $\partial$ differentiate. Then $[\partial,M]=I$,
including on the top monomial. Use a fresh tensor factor for each
symplectic pair and put
\[
           (B_1,B_2)=(M,-\partial),\qquad
           (A_1,A_2)=(\partial,M).
\]
Use one further factor with $(A,B)=(\partial,M)$ for each radical
direction. This uses exactly $n-s$ factors. Undo the basis change
and take direct sums for arbitrary multiples. Choosing $s=\lfloor n/2\rfloor$
gives attainment with free same-side commutators, and $s=0$ gives
attainment with both lists commuting.
\end{proof}

\section{Multiplication operators in characteristic two}
\label{sec:modular-multiplication}

The failure of equivariant averaging in characteristic two leaves room
for constructions that use nilpotent operators. We describe one such
space explicitly. It contains finite decompositions whose cost lies
below the square-root-of-two benchmark, but its commuting pair
subalgebra has a uniform obstruction to asymptotic improvement.
Throughout this section the field \(K\) has characteristic two.

\begin{proposition}[Multiplication and partial transpose]
\label{prop:modular-multiplication}
Put
\[
 A_k=K[x_1,y_1,\ldots,x_k,y_k]/(x_i^2,y_i^2),
 \qquad U=(K^2)^{\otimes k},\qquad q=2^k.
\]
Let \(E|1\rangle=|0\rangle\), \(E|0\rangle=0\), and \(F=E^{\mathsf T}\).
Identify \(A_k\) with \(U\otimes U\) by making
\[
 x_i=E\otimes I+I\otimes E,\qquad
 y_i=F\otimes I+I\otimes F
\]
on the \(i\)-th pair and taking the product of the cyclic vectors
\(|01\rangle\). Regroup the first and second spinors into the two
copies of \(U\). Write \(m_f\) for multiplication by \(f\), and set
\[
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}^{\otimes k},
 \qquad
 \Gamma_J=\mathrm{id}\otimes
       \bigl(T\mapsto J^{-1}T^{\mathsf T}J\bigr).
\]
Then
\begin{equation}\label{eq:multiplication-pt}
 \Gamma_J(m_f)=m_{\mathcal Lf},
 \qquad
 \mathcal L=\prod_{i=1}^k
           (1+\partial_{x_i}\partial_{y_i}).
\end{equation}
Consequently \(f+\mathcal Lg=1\) gives
\(I_{q^2}=m_f+\Gamma_J(m_g)\). Conjugating \(m_g\) by \(I\otimes J\)
converts this to ordinary partial transpose and preserves both ranks.
\end{proposition}
\begin{proof}
The displayed \(x,y\) commute and square to zero. On one pair the
images of \(1,x,y,xy\) applied to the cyclic vector are
\[
 |01\rangle,\quad |00\rangle,\quad |11\rangle,\quad
 |01\rangle+|10\rangle.
\]
They form a basis, proving the regular-module identification.
On the corresponding four multiplication operators, \(\Gamma_J\)
fixes \(1,x,y\) and sends \(xy\) to \(xy+1\). This is exactly
\(1+\partial_x\partial_y\). Tensoring the local identities proves
\eqref{eq:multiplication-pt}. Finally \(J=J^{-1}=J^{\mathsf T}\),
which gives the stated conversion to ordinary partial transpose.
\end{proof}

\begin{corollary}[Size of a local realization]\label{cor:local-pt-size}
Consider \(k\) pairs of local sums
\(Z_i=L_i\otimes I+I\otimes R_i\) and
\(Z'_i=L'_i\otimes I+I\otimes R'_i\) on a product with
second factor of dimension \(d\) in characteristic two.
For any invertible \(d\)-by-\(d\) matrix \(J_*\), put
\(\Gamma_*=\mathrm{id}\otimes(Y\mapsto J_*^{-1}Y^{\mathsf T}J_*)\)
and
\[
  \Delta(X,Y)=\Gamma_*(XY)-\Gamma_*(X)\Gamma_*(Y).
\]
Prescribing just \(\Delta(Z_i,Z'_j)=\delta_{ij}I\) is possible
exactly when \(2^{\lceil k/2\rceil}\mid d\).
If one also prescribes \(\Delta(Z_i,Z_j)=0\), the condition is
\(2^k\mid d\). The latter dimension is attained with both lists
having zero internal defects and with all sums commuting and
square-zero, for a suitable first factor and transpose.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:pt-commutator} reduces the first two claims to
Theorem~\ref{thm:cross-scalar}, with \(C=I_k\). In the preceding
multiplication model take \(Z_i=m_{x_i}\), \(Z'_i=m_{y_i}\).
The transformation in \eqref{eq:multiplication-pt} fixes each
variable and adds the constant one precisely on products
\(x_i y_i\) among pairs of variables. This has \(d=2^k\).
Tensoring the second factor with an identity realizes its multiples.
\end{proof}
Thus even if the realization is required to reproduce the
transformation only through degree two, the full list of those
products already forces the second dimension used above.
Put \(p_i=x_i y_i\). In the spinor coordinates,
\(m_{p_i}=I+F_i\), where \(F_i\) exchanges the two spinors at site \(i\).
For a polynomial in the \(p_i\), the map \(\mathcal L\) is the
linear substitution
\[
 \tau(p_S)=\prod_{i\in S}(1+p_i).
\]
Substitution here is applied to the unique multilinear
representative; it is not a homomorphism of the square-zero algebra.

\begin{corollary}[Two finite decompositions]
\label{cor:char2-eight-wire}
\label{cor:char2-thirty-two-wire}
Let \(s_j\) denote the elementary symmetric polynomial of degree \(j\)
in the indicated pair variables. For \(k=3\), take \(f=s_2\);
for \(k=5\), take \(f=s_3+s_4\). In both cases
\(\mathcal Lf+f=1\). The multiplication ranks are respectively
\(8\) and \(66\). Thus there are ordinary partial-transpose
decompositions of \(I_{64}\) and \(I_{1024}\) with rank pairs
\[
 (8,8)\qquad\hbox{and}\qquad(66,66).
\]
Their total costs \(16\) and \(132\) are below
\(8^{\sqrt2}\) and \(32^{\sqrt2}\), respectively.
These are finite statements.
\end{corollary}
\begin{proof}
The binomial formula for \(\tau(s_j)\) gives
\[
 \tau(s_2)=1+s_2\quad(k=3),\qquad
 \tau(s_3)=s_2+s_3,\quad
 \tau(s_4)=1+s_2+s_4\quad(k=5).
\]
For the ranks, decompose each local algebra as a module for \(p_i\):
\[
 K[1,p_i]\ \oplus\ Kx_i\ \oplus\ Ky_i.
\]
A set of \(r\) active pairs therefore contributes \(2^{k-r}\)
copies of the regular square-zero algebra on those \(r\) pair variables.
For \(k=3\), the two-active-pair sectors contribute \(6\), and the
three-active-pair sector contributes \(2\). The latter multiplication
has rank one from degree zero to degree two and rank one from degree
one to degree three.

For \(k=5\), sectors with fewer than three active pairs contribute zero.
The three-active-pair sectors contribute
\(\binom53 2^2=40\). On four active pairs, multiplication by
\(s_3+s_4\) has rank two, contributing \(\binom54 2\cdot2=20\).
On five active pairs, the degree-zero image has a nonzero degree-three
part. The five degree-one images have degree-four coefficient matrix
\(I_5+\mathbf1\mathbf1^{\mathsf T}\), of rank four. Its
one-dimensional kernel is generated by \(\mathbf1\), and that
combination of the degree-one images is the nonzero top monomial.
Thus these images have rank five. All degree-two images lie in the
same top-monomial line, and higher input degrees vanish. The full
five-pair sector has rank six, giving \(40+20+6=66\).
All ranks in this argument are unchanged on extending \(K\).
The benchmark comparisons are exact: \(4<3\sqrt2\), while
\(24^2<2\cdot17^2\) and \(132^{17}<2^{120}\) imply
\(132<2^{120/17}<32^{\sqrt2}\).
\end{proof}

The inclusion-matrix rank used below is a special case of Wilson's
integral diagonal form~\cite{Wilson1990}; a precise statement and proof
appear in Ghorbani, Khosrovshahi, Maysoori and Mohammad-Noori,
Corollary~3, printed page~10~\cite{Ghorbani2007}.
For an inclusion matrix from \(r\)-subsets to \((r+d)\)-subsets of an
\(m\)-set with \(2r+d\le m\), its diagonal entries are
\(\binom{r+d-i}{r-i}\), with multiplicity
\(\binom mi-\binom m{i-1}\), for \(0\le i\le r\).
When \(d\) is a power of two and \(r<d\), all these entries are odd.
We give an elementary proof of this special case as part of the rank
calculation, so no general diagonal-form theorem is needed below.

\begin{proposition}[Exact ranks of a binary-degree family]
\label{prop:elementary-pair-rank}
Let \(d\) be a power of two, \(k=2d-1\), and \(f=s_d(p_1,\ldots,p_k)\).
Then \(f+\mathcal Lf=1\), and the rank of multiplication by \(f\) is
\begin{equation}\label{eq:elementary-pair-rank}
 R_{k,d}=\binom{2k}{k-d}
          +2\sum_{j=0}^{k-d-1}\binom{2k}{j},
\end{equation}
where an empty sum is zero. Along this sequence,
\[
 \frac{\log_2(2R_{k,d})}{k}
 \longrightarrow 2H_2(1/4)
 =4-\frac32\log_2 3>\frac32>\sqrt2.
\]
Here \(H_2(u)=-u\log_2u-(1-u)\log_2(1-u)\).
\end{proposition}
\begin{proof}
The coefficient of \(s_i\) in \(\tau(s_d)\) is
\(\binom{2d-1-i}{d-i}\). It is one for \(i=0,d\) and zero for
\(0<i<d\). Indeed, in characteristic two,
\[
 (1+z)^{2d-1-i}=(1+z^d)(1+z)^{d-1-i},
\]
whose coefficient of \(z^{d-i}\) is zero for \(0<i<d\).
This proves the self equation.

On \(m\) active pair variables, multiplication by \(s_d\) maps
degree \(r\) to degree \(r+d\) by the subset-inclusion matrix.
Suppose first \(2r+d\leq m\). Restrict to any universe of
\(2r+d\) coordinates and index target rows by their complementary
\(r\)-subsets. The resulting square matrix \(D\) has entry one
exactly on disjoint \(r\)-subsets. Thus
\[
 (D^2)_{S,T}=\binom{d+|S\cap T|}{r}.
\]
Since \(r\leq(m-d)/2<d\), Frobenius gives
\(\binom{d+u}{r}=\binom ur\) in \(K\). Consequently \(D^2=I\).
A kernel vector for the larger inclusion matrix restricts to a
kernel vector on every such universe, so it vanishes.
Complementing subsets proves the dual full-row-rank case.
Each degree block therefore has rank
\(\binom m{\min(r,m-d-r)}\).

The active-sector decomposition gives
\[
 R_{k,d}=\sum_{m=d}^k\binom km2^{k-m}
       \sum_{r=0}^{m-d}\binom m{\min(r,m-d-r)}.
\]
The inner sum is the coefficient of \(z^d\), plus twice the sum
of coefficients of \(z^\ell\) for \(\ell>d\), in
\((z+z^{-1})^m\). Summing the active-sector weights replaces this
Laurent polynomial by
\[
 (z+2+z^{-1})^k=z^{-k}(1+z)^{2k}.
\]
Its coefficient of \(z^\ell\) is \(\binom{2k}{k-\ell}\),
proving \eqref{eq:elementary-pair-rank}. The integer coefficients
in this counting step are ordinary dimensions, not field elements.

The binomial tail differs from its largest term by at most a factor
\(2k+1\). Stirling's formula and
\((k-d)/(2k)\to1/4\) give the stated limit.
Finally \(3^3<2^5\) implies
\(4-\frac32\log_2 3>\frac32\).
\end{proof}

\begin{proposition}[Forms supported above the middle degree]
\label{prop:high-degree-multiplication}
Restrict \(f\in A_k\) to monomials of ordinary total degree greater
than \(k\). Then \(f+\mathcal Lf=1\) has no solution for even \(k\).
For odd \(k\) it has exactly one solution. This solution belongs to
the pair algebra and its Boolean evaluation is
\[
 f(1_S)=[\,|S|>k/2\,].
\]
No symmetry assumption on \(f\) is required.
\end{proposition}
\begin{proof}
Decompose the monomial basis by the sites occupied by exactly one
of \(x_i,y_i\). Fix such a choice on \(u\) sites. The remaining
\(m=k-u\) sites carry a polynomial \(h\) in their pair variables,
and the degree restriction says that every term of \(h\) has pair
degree greater than \(m/2\). The operator \(\mathcal L\) preserves
this sector and acts on it by \(\tau\).

If \(u>0\), the equation in this sector is \(h+\tau h=0\).
The degree restriction makes \(h(1_S)=0\) for \(|S|\leq m/2\).
Complement invariance makes it zero on the other Boolean points
as well. Boolean evaluation determines a multilinear polynomial,
so \(h=0\). Thus every solution lies in the pair sector \(u=0\).

In that sector, evaluation gives
\(f(1_S)+f(1_{S^{\mathrm c}})=1\).
For even \(k\), both values vanish on the middle layer, a
contradiction. For odd \(k\), low-weight values vanish and the
complement equation forces all high-weight values to be one.
There is a unique multilinear polynomial with these values.
Its coefficients in degrees at most \(\lfloor k/2\rfloor\) vanish,
by triangular Boolean interpolation from its zero low-weight
values. Its ordinary degree is therefore greater than \(k\),
and its complementary values prove \(f+\tau f=1\).
\end{proof}

A finite cost below \(q^{\sqrt2}\) does not by itself supply an improving
sequence: tensoring a two-cut decomposition creates mixed cut patterns.
The following theorem controls all tensor powers within the pair
algebra, including arbitrary coefficients that do not factor between
copies.

\begin{theorem}[Projected pair-polynomial rank bound]
\label{thm:projected-pair-barrier}
Let \(S\subseteq\{0,1\}^k\) be nonempty and stable under bitwise
complement, put \(Q=|S|\), and let \(U_S\) be its coordinate span.
Let \(P\) project onto \(U_S\otimes U_S\), and write
\[
 M_f=P f(p_1,\ldots,p_k)P.
\]
Let \(J\) be the complement permutation on \(U_S\).
Suppose only that
\[
 I_{U_S\otimes U_S}=M_f+\Gamma_J(M_g).
\]
For \(A\subseteq[k]\), define
\[
 w(A)=\bigl|\{a|_{A^{\mathrm c}}:
          a\in S,\ a\mathbin{\triangle}A\in S\}\bigr|.
\]
Here binary strings are identified with subsets. Then
\begin{equation}\label{eq:projected-pair-finite}
 \operatorname{rank}M_f+\operatorname{rank}M_g
 \geq \sum_{A\subseteq[k]}\min\{w(A),w(A^{\mathrm c})\}.
\end{equation}
On \(t\) copies of \(U_S\), allow arbitrary polynomials in all \(kt\)
pair variables. Every corresponding projected identity has cost at least
\begin{equation}\label{eq:projected-pair-words}
 B_{S,t}=
 \sum_{A_1,\ldots,A_t}
 \min\left\{\prod_iw(A_i),\prod_iw(A_i^{\mathrm c})\right\}.
\end{equation}
For each fixed \(S\),
\begin{equation}\label{eq:projected-pair-rate}
 \lim_{t\to\infty}B_{S,t}^{1/t}
 =D_S:=\sum_A\sqrt{w(A)w(A^{\mathrm c})}
 \geq Q^{3/2}.
\end{equation}
\end{theorem}
\begin{proof}
The local operator \(p_i=I+F_i\) annihilates \(|00\rangle,|11\rangle\)
and preserves their complementary two-dimensional space.
Consequently pair polynomials preserve the xor \(A=a\triangle b\)
and the common coordinates \(a|_{A^{\mathrm c}}\). After projection
these index \(w(A)\) disjoint nonempty blocks. Every diagonal entry
in such a block is \(f(1_A)\), so
\[
 \operatorname{rank}M_f
 \geq\sum_Aw(A)[f(1_A)\ne0].
\]
The diagonal of \(\Gamma_J(M_g)\) at \(|a,b\rangle\) is the diagonal
of \(M_g\) at \(|a,b^{\mathrm c}\rangle\). Therefore the projected
identity gives
\[
 f(1_A)+g(1_{A^{\mathrm c}})=1
\]
whenever \(w(A)>0\). Complement stability implies
\(w(A)>0\) if and only if \(w(A^{\mathrm c})>0\).
Apply the same rank bound to \(g\), reindex by complement, and take
the smaller coefficient term by term. This proves
\eqref{eq:projected-pair-finite}. The coordinate set on \(t\) copies is
\(S^t\), whose weights factor, proving
\eqref{eq:projected-pair-words} without any factorization assumption
on the polynomials.

Discard zero terms and give the remaining subsets the probability law
\[
 \pi_A=\frac{\sqrt{w(A)w(A^{\mathrm c})}}{D_S},
 \qquad Z_A=\ln\frac{w(A)}{w(A^{\mathrm c})}.
\]
Complementation preserves \(\pi\) and negates \(Z\). Thus \(Z\)
has mean zero and finite variance. For independent samples,
\[
 B_{S,t}=D_S^t\,
   \mathbb E\exp\left(-\frac12|Z_1+\cdots+Z_t|\right).
\]
The expectation is at most one. If the variance is positive,
Chebyshev's inequality bounds it below by
\(\frac12\exp(-\sqrt{2t\operatorname{Var}Z}/2)\);
if the variance is zero it equals one. This proves the limit.

Put \(T_A=S\cap(S\triangle A)\) and \(m(A)=|T_A|\).
Complement stability gives \(T_A=T_{A^{\mathrm c}}\).
The map \(a\mapsto(a|_A,a|_{A^{\mathrm c}})\) is injective on \(T_A\),
and its two coordinates range over the patterns counted by
\(w(A^{\mathrm c})\) and \(w(A)\). Hence
\[
 m(A)\leq w(A)w(A^{\mathrm c}),\qquad
 m(A)\leq Q,\qquad \sum_A m(A)=Q^2.
\]
The last equality counts ordered pairs in \(S\). It follows that
\[
 D_S\geq\sum_A\sqrt{m(A)}
       \geq\frac1{\sqrt Q}\sum_A m(A)=Q^{3/2}.
\]
\end{proof}

The limit in \eqref{eq:projected-pair-rate} is for a fixed coordinate
set \(S\). It does not assert a uniform finite bound for arbitrary
varying coordinate sets.

\begin{corollary}[The full pair algebra]
\label{thm:pair-product-barrier}
On all \(k\) spinor pairs, every identity \(f+\tau g=1\) has cost at least
\[
 \sum_{j=0}^k\binom kj2^{\min(j,k-j)}.
\]
This quantity lies between
\(2^{k+\lfloor k/2\rfloor}/(k+1)\) and \(2^{3k/2}\).
Thus the pair algebra has lower exponent \(3/2\) uniformly as \(k\)
varies, over every characteristic-two extension field.
\end{corollary}
\begin{proof}
For the full cube, \(w(A)=2^{k-|A|}\), so the first claim follows
from \eqref{eq:projected-pair-finite}. The middle binomial coefficient
is at least \(2^k/(k+1)\), giving the lower bound; bounding every
factor \(2^{\min(j,k-j)}\) by \(2^{k/2}\) gives the upper bound.
\end{proof}

\begin{proposition}[The balanced compound is a projected pair family]
\label{prop:balanced-pair-identification}
Let \(T(z)\) be the scalar balanced compound of
Section~\ref{sec:balanced-compound}, with \(2n\) sites and
weight-\(n\) endpoints. On the same endpoint spaces put
\(F(t)=\prod_{i=1}^{2n}(I+t p_i)\). Then
\begin{equation}\label{eq:balanced-pair-identification}
 F(t)_{A,B,C,D}=T(1+t^2)_{A,B^{\mathrm c},C^{\mathrm c},D}.
\end{equation}
Consequently their coefficient spans agree after these fixed endpoint
permutations. The odd coefficients of \(F(t)\) vanish on this projection.
\end{proposition}
\begin{proof}
After complementing the second and third binary indices, the
one-site minor tensor has the following nonzero entries:
\[
\begin{array}{c|rrrrrr}
 (a,b,c,d)&0000&1111&0101&1010&0110&1001\\ \hline
 T(z)&1&1&1&z&1&1+z.
\end{array}
\]
Set \(z=(1+t)^2\). Multiplying an index-one coordinate on the four
legs by \(1,t(1+t),(1+t)^{-1},t^{-1}\), respectively, changes these
entries to \(1,1,1+t,1+t,t,t\), exactly those of \(I+t p_i\).
This calculation is over \(K(t)\). On four weight-\(n\) endpoints
the total multiplier is
\[
 [1\cdot t(1+t)\cdot(1+t)^{-1}\cdot t^{-1}]^n=1.
\]
The multipliers therefore disappear exactly, proving the polynomial
identity \eqref{eq:balanced-pair-identification}.
Substitution \(z=1+t^2\) is triangular and invertible on the two
coefficient spaces.

For completeness, these permutations also transport the cut
convention. With \(R=I\otimes J\), \(C=J\otimes I\), and \(M=RTC\),
ordinary second-factor transpose satisfies
\[
 \Gamma_2(M)=\Gamma_2(T)(J\otimes J),
 \qquad \Gamma_J(M)=R\Gamma_2(T)C.
\]
Thus both ranks are preserved and the crossing at \(z=1\) becomes
the identity at \(t=0\).
\end{proof}

The general bound therefore contains the scalar-compound
tensor-power obstruction as a special case. It also allows arbitrary
nonsymmetric pair-polynomial coefficients on those projected spaces.
It does not cover the full algebra in the separate \(x_i,y_i\),
all diagram operators, or unrestricted crossing decompositions.

\subsection{Two triangular graph ideals}

Another way to impose low multiplication rank is to take a principal
ideal obtained by a triangular change of variables. The following
obstruction allows two different such ideals in a common set of coordinates.

\begin{proposition}\label{prop:triangular-graph-ideals}
Let \(K\) have characteristic two, put
\[
 B=K[y_1,\ldots,y_k]/(y_i^2),\qquad
 A=B[x_1,\ldots,x_k]/(x_i^2),\qquad
 L=\prod_i(1+\partial_{x_i}\partial_{y_i}),
\]
and let \(F_i,G_i\in B\) have zero constant term. For arbitrary
\(u,v\in B\), set
\[
 f=u\prod_i(x_i+F_i),\qquad g=v\prod_i(x_i+G_i).
\]
Then \(\operatorname{rank}_A(m_f)=\operatorname{rank}_B(m_u)\leq2^k\).
If \(k\geq4\), no such pair satisfies \(f+Lg=1\).
\end{proposition}
\begin{proof}
Every zero-constant element of \(B\) squares to zero. Thus the
substitution \(x_i\mapsto x_i+F_i\), fixing \(B\), is an involutive
algebra automorphism. It reduces the rank assertion to multiplication
by \(u x_1\cdots x_k\), whose image is a copy of \(uB\).

Suppose that \(f+Lg=1\). Its coefficient of \(x_1\cdots x_k\)
gives \(u=v\). First suppose that this common element is a nonunit.
Both \(f\) and \(g\) then have minimum ordinary degree greater than
\(k\). The proof of Proposition~\ref{prop:high-degree-multiplication}
shows that the only \(L\)-fixed polynomial of minimum degree greater
than \(k\) is zero: in each singleton-occupancy sector its Boolean
values vanish below the middle layer, and complement invariance kills
the remaining values. Applying \(L\) to the equation shows that
\(f+g\) is fixed, hence \(f=g\). The coefficient of
\(\prod_{j\ne i}x_j\) in \(f+Lf=1\) is \(\partial_{y_i}u\).
Consequently \(u\) is constant and, being a nonunit, zero, a contradiction.

It remains to treat unit \(u\). Write \(X=\prod_i x_i\) and
\(X_i=\prod_{j\ne i}x_j\). Complementation of the squarefree
\(x\)-indices conjugates \(L\) to the automorphism
\(\sigma:y_i\mapsto y_i+x_i\), fixing the \(x_i\). The equation becomes
\[
 H+\sigma H^\prime=X,\qquad
 H=u\prod_i(1+x_iF_i),\qquad H^\prime=u\prod_i(1+x_iG_i).
\]
Both \(H,H^\prime\) are units. Direct differentiation, using \(F_i^2=0\), gives
\[
 \frac{\partial_{x_i}(H+X)}{H+X}=F_i+u^{-1}X_i.
\]
For example, \((H+X)^{-1}=H^{-1}+XH^{-2}\), and the two terms
containing \(XF_i\) cancel. The chain rule for \(\sigma\), followed
by another application of \(\sigma\), therefore yields
\begin{equation}\label{eq:graph-ideal-logarithm}
 G_i+u^{-1}\partial_{y_i}u
       +\sum_jx_j\partial_{y_i}G_j
 =F_i(y+x)+u(y+x)^{-1}X_i.
\end{equation}
The left side has \(x\)-degree at most one. Since \(k\geq4\), the
last term on the right has \(x\)-degree at least three. Comparing
each coefficient \(x_ax_b\), \(a\ne b\), gives
\(\partial_{y_a}\partial_{y_b}F_i=0\). Thus every \(F_i\) is linear.
Now the coefficient of \(X_i\) in \eqref{eq:graph-ideal-logarithm}
is zero on the left and \(u^{-1}\ne0\) on the right, the final
contradiction.
\end{proof}

The cutoff is sharp for this family: at \(k=1,2,3\), respectively,
the self pairs with
\[
 f=(1+y_1)x_1,\qquad
 f=x_2(x_1+y_2),\qquad
 f=\prod_{i=1}^3\left(x_i+\prod_{j\ne i}y_j\right)
\]
have \(f+Lf=1\) and ranks \(2,4,8\). The third expression expands to
\(x_1x_2x_3+s_2(p_1,p_2,p_3)\).
The proposition excludes these triangular factors, not arbitrary
low-rank elements of \(A\) or unrestricted partial-transpose identities.

\section{Ranks in a scalar balanced-compound family}
\label{sec:balanced-compound}

In the balanced projection above we may take the same scalar
at every site. The resulting minors split into intersection matrices. Throughout this section the field has
characteristic two.

Fix $n\geq1$, set $M=2n$ and $q=\binom{2n}{n}$, and put
\[
 L(z)=\begin{pmatrix}I_M&zI_M\\ I_M&I_M\end{pmatrix}.
\]
Index each terminal by an $n$-subset of $[M]$. For indices $A,B,C,D$,
let $T(z)_{A,B,C,D}$ be the determinant of the $M$ by $M$ minor
whose rows are $A$ in the first block and $C$ in the second, and
whose columns are $D$ in the first block and $B$ in the second.

\begin{proposition}[The scalar compound and its rank blocks]
\label{prop:scalar-compound-blocks}
The tensor $T(z)$ has degree at most $n$, and
\[
 T(1)_{A,B,C,D}=[C=A^{\mathrm c}][B=D^{\mathrm c}].
\]
Thus $T(1)$ is a pair of dimension-$q$ crossing wires after local
complement permutations. Its reflection is
\begin{equation}\label{eq:scalar-compound-reflection}
 z^nT(1/z;A,B,C,D)=T(z;A,D,C,B).
\end{equation}
Write $T(z)=\sum_{j=0}^n z^jT_j$ and
$T_a=\sum_{j=0}^n a_jT_j$. Define
\[
 d_k=\binom{2n}{k}\binom{2n-k}{k}\qquad(0\leq k\leq n).
\]
For $r=n-k$, let $H_k(a)$ be the matrix indexed by $r$-subsets
$S,U$ of a $2r$-element set, with entries
\[
 H_k(a)_{S,U}=\sum_{\ell=0}^{r}
                a_{k+\ell}\binom{|S\cap U|}{\ell}.
\]
Then the exact adjacent-cut rank is
\begin{equation}\label{eq:scalar-compound-rank}
 \operatorname{rank}_{ad\mid bc}T_a
 =\sum_{k=0}^n d_k\operatorname{rank}H_k(a).
\end{equation}
\end{proposition}
\begin{proof}
The one-particle matrix couples only equal mode indices. A minor can
therefore be nonzero only if each mode has the same row and column
multiplicity. Equivalently,
\[
 P=A\setminus D=B\setminus C,\qquad
 Q=D\setminus A=C\setminus B.
\]
These disjoint sets have the same size $k$. A mode in $P$ contributes
$z$, a mode in $Q$ contributes one, and a mode occupied twice in
both the row and column sets contributes $1+z$. All other nonzero
one-mode factors are one. If $v=|A\cap C|$, the entry is therefore
\[
 z^k(1+z)^v.
\]
Since $P$ and $A\cap C$ are disjoint subsets of $A$, we have
$k+v\leq n$, proving the degree bound. At $z=1$ only $v=0$
survives, which forces $C=A^{\mathrm c}$ and $B=D^{\mathrm c}$.
Interchanging $B,D$ replaces $k$ by $n-v-k$, proving the reflection.

In the $ad\mid bc$ flattening, distinct ordered pairs $(P,Q)$
index disjoint row and column blocks. There are $d_k$ such pairs
of size $k$. Inside one block write
\[
 A=P\cup S,\quad D=Q\cup S,\quad
 B=P\cup U,\quad C=Q\cup U.
\]
The two common subsets $S,U$ have size $n-k$ in the complement
of $P\cup Q$, which has size $2(n-k)$. The block entry is
$z^k(1+z)^{|S\cap U|}$. Extracting the chosen linear combination
of coefficients gives $H_k(a)$, and additivity of matrix rank over
disjoint blocks proves \eqref{eq:scalar-compound-rank}.
\end{proof}

\begin{theorem}[The scalar coefficient span has exponent at least three halves]
\label{thm:scalar-compound-barrier}
For arbitrary coefficients in any characteristic-two extension
field, let $A=T_a$ and $B=T(1)-A$. For every $k$,
\[
 \operatorname{rank}_{ad\mid bc}A+
 \operatorname{rank}_{ab\mid cd}B
 \geq\min(d_k,d_{n-k}).
\]
In particular this sum is at least
\[
 \frac{q^{3/2}}{2(n+1)}.
\]
Consequently the total rank of these decompositions has asymptotic
exponent at least $3/2$ as $n\to\infty$.
\end{theorem}
\begin{proof}
The $t=1$ specialization of
\eqref{eq:scalar-compound-word-bound}, proved below from the
projected pair-polynomial theorem, is a sum of the nonnegative
terms $\min(d_k,d_{n-k})$. This proves the first bound.

Take $k=\lfloor n/2\rfloor$. If $n$ is even,
\[
 d_k=q\binom{n}{n/2}\geq\frac{q2^n}{n+1}.
\]
If $n$ is odd, the smaller of $d_k,d_{n-k}$ is
\[
 \frac q2\binom{n}{\lfloor n/2\rfloor}
 \geq\frac{q2^{n-1}}{n+1}.
\]
The central binomial coefficient is at least the average of all
$n+1$ coefficients. Finally $q\leq4^n$, so $2^n\geq\sqrt q$.
This proves the displayed uniform bound and its exponent.
\end{proof}

\begin{theorem}[Tensor powers of the full scalar coefficient span]
\label{thm:scalar-compound-tensor-barrier}
Fix $n$. For $t\geq1$, let $A$ be any element of the span of
\[
 T_{j_1}\otimes\cdots\otimes T_{j_t},\qquad 0\leq j_i\leq n,
\]
with the four terminal groups retained, and put $B=T(1)^{\otimes t}-A$.
The sum of the $ad\mid bc$ rank of $A$ and the $ab\mid cd$ rank of
$B$ is at least
\begin{equation}\label{eq:scalar-compound-word-bound}
 \sum_{\mathbf j\in\{0,\ldots,n\}^t}
 \min\left\{\prod_{i=1}^t d_{j_i},\,
                  \prod_{i=1}^t d_{n-j_i}\right\}.
\end{equation}
The exponential rate of this lower bound is
\[
 D_n=\sum_{k=0}^n\sqrt{d_kd_{n-k}}\geq q^{3/2}.
\]
Thus every such sequence of decompositions has crossing exponent
at least $3/2$, including arbitrary coefficients over
characteristic-two extension fields.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:projected-pair-barrier} to the coordinate set
of weight-$n$ strings on $2n$ sites, using the exact coefficient
identification and transpose transport in
Proposition~\ref{prop:balanced-pair-identification}.
To specify the order of the cuts, rewrite the decomposition as
\(B+\Gamma_2(\Gamma_2 A)=T(1)^{\otimes t}\), with \(\Gamma_2\)
interchanging the second and fourth indices. By
\eqref{eq:scalar-compound-reflection} this reverses the coefficient
order in each factor and preserves the span. Thus the two ordinary
matrix ranks are precisely the prescribed ranks of \(B\) and \(A\).
For a subset $A$ of size $2j$ the two weights are
\[
 w(A)=\binom{2n-2j}{n-j},\qquad
 w(A^{\mathrm c})=\binom{2j}{j};
\]
odd cardinalities have weight zero. There are $\binom{2n}{2j}$
subsets of size $2j$. Multiplying this common multiplicity into
each alternative turns the two weights into $d_{n-j}$ and $d_j$.
On $t$ copies this gives exactly
\eqref{eq:scalar-compound-word-bound}, allowing arbitrary
coefficient vectors. The fixed-coordinate-set rate in
\eqref{eq:projected-pair-rate} becomes
$D_n=\sum_j\sqrt{d_jd_{n-j}}\geq q^{3/2}$.
\end{proof}

For each \(n\) below, let \(R(a)\) be the right-hand side of
\eqref{eq:scalar-compound-rank}. Over all \(2^{n+1}\) binary
vectors \(a\), minimize \(R(a)+R(b)\), where \(b_j=1+a_{n-j}\)
by reflection. In every row a minimizing vector is
\(a_j=[2j<n]\). The two columns give \(R(a)\) and \(R(b)\).

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $q$ & First cut & Second cut & Minimum total\\
\midrule
$1$&$2$&$1$&$1$&$2$\\
$2$&$6$&$1$&$15$&$16$\\
$3$&$20$&$36$&$36$&$72$\\
$4$&$70$&$63$&$783$&$846$\\
$5$&$252$&$1926$&$1926$&$3852$\\
$6$&$924$&$4356$&$44188$&$48544$\\
\bottomrule
\end{tabular}
\end{center}
These finite minima concern coefficients over $\mathbb F_2$;
Theorem~\ref{thm:scalar-compound-barrier} holds over every extension
without that search restriction. The calculation uses binary row elimination on the
\(H_k\). Run \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/compound.py}{\texttt{compound.py}} with Python 3.10 or later.
Each output tuple gives the sum, the two ranks and a minimizing
binary vector in increasing order of the coefficient index.
The code also evaluates every minor directly for \(n=1,2\)
and computes the multiplication ranks eight and sixty-six of
Corollary~\ref{cor:char2-eight-wire}.

The parameter-dependent exterior changes of basis connecting the
digit kernel to a scalar block matrix need not preserve coefficient
ranks. Thus this obstruction leaves the coefficient-rank problem
for the original digit construction unresolved.

\subsection{A canonical higher exterior-power identity}
\label{sec:higher-car}

Higher creation and annihilation operators suggest a low-dimensional
intermediate exterior power. Their partial contractions must also be
charged. The following exact calculation groups all those corrections
into one opposite-cut operator and then bounds its actual rank.
It concerns this canonical grouping only.

Work over a field $K$ of characteristic two. For $L\ge2p\ge2$, put
$U=\Lambda^pK^L$ and $Q=\binom Lp$, using the standard subset bases.
Let $\mu:U\otimes U\to\Lambda^{2p}K^L$ be wedge multiplication and put
$B=\mu^{\mathsf T}\mu$. Let $a_S$ remove the subset $S$ when present
and give zero otherwise. Define
\[
\begin{gathered}
 D_r=\sum_{|S|=r}a_S\otimes a_S:
 U\otimes U\longrightarrow
 \Lambda^{p-r}K^L\otimes\Lambda^{p-r}K^L,\\
 K_r=D_r^{\mathsf T}D_r,
 \qquad N=\sum_{r=1}^pK_r.
\end{gathered}
\]
Transposes here use the displayed bases, and $\Gamma$ is ordinary
partial transpose on the second $U$.

\begin{proposition}[Exact canonical contraction accounting]
\label{prop:higher-car-grouping}
One has
\[
 I=B+\Gamma N,\qquad \operatorname{rank}B=\binom L{2p}.
\]
Let $\mathrm{KG}(n,b)$ be the matrix on $b$-subsets of $[n]$ whose
entry is one precisely for disjoint pairs. Then
\begin{equation}\label{eq:higher-car-rank}
 \operatorname{rank}N
 =\sum_{a=0}^{p-1}\binom L{2a}\binom{2a}a\,
   \operatorname{rank}\bigl(I+\mathrm{KG}(L-2a,p-a)\bigr).
\end{equation}
These identities hold over every characteristic-two extension field.
\end{proposition}
\begin{proof}
A basis pair $(I,J)$ has symmetric difference $A=I\mathbin\triangle J$, of size $2a$,
a fixed orientation $I|_A$ of size $a$, and common subset
$C=I\cap J$ of size $b=p-a$. Each $D_r$ preserves the symmetric difference and its
orientation. On the remaining $n=L-2a$ coordinates it is the inclusion
matrix from $b$-subsets to $(b-r)$-subsets. Thus the corresponding
$K_r$ block has entry
$\binom{|C\cap C'|}{b-r}$. If $b\ge1$, summing over $1\le r\le b$
gives one on the diagonal and on disjoint pairs, and zero otherwise:
for $t=|C\cap C'|<b$ the sum is $2^t$, while for $t=b$ it is $2^b-1$.
The block is therefore $I+\mathrm{KG}(n,b)$; when $b=0$ it is zero.
There are $\binom L{2a}\binom{2a}a$ choices of symmetric difference and orientation,
proving~\eqref{eq:higher-car-rank}.

Include $K_0=I$. An entry of $\Gamma\sum_{r=0}^pK_r$ with row
$(I,J)$ and column $(K,T)$ vanishes unless
$I+J=K+T$ as integer occupancy vectors. Under that condition the
intersection of the common subsets in the transposed block is
$C_0=I\cap J=K\cap T$. Summing all the allowed $r$ counts every
subset of $C_0$, so the entry is $2^{|C_0|}$. It is therefore one
exactly when the two pairs are disjoint and have the same union.
This is $B$. Hence $B=\Gamma(I+N)$, which gives the claimed identity.
The matrix $B$ consists of nonempty all-one blocks indexed by the
$2p$-element union, so its rank is $\binom L{2p}$.

\end{proof}

\begin{theorem}[Cost of the canonical contractions]\label{thm:car-cost}
Write $C_{L,p}=\operatorname{rank} B+\operatorname{rank} N$,
$Q=\binom Lp$ and $t=\log_2 Q$. Uniformly for $L\ge 2p\ge2$,
\begin{equation}\label{eq:finite-car}
 \binom L{2p}+\binom{L-1}{p-1}^{\!2}
 \ \le C_{L,p}\ \le
 \binom L{2p}+\sum_{j=1}^p\binom L{p-j}^{\!2}.
\end{equation}
In particular the exponent of this construction is two on every
sequence on which $Q$ tends to infinity. More precisely,
\[
 \limsup_{\substack{L\ge2p\ge2\\ Q\to\infty}}
       \frac{\log_2(Q^2/C_{L,p})}{\sqrt{\log_2 Q}}=2.
\]
If $p\to\infty$ and $p/L\to0$, then
\[
 \operatorname{rank} N=(1+o(1))Q^2(p/L)^2 .
\]
\end{theorem}

\begin{proof}
Fix one ground element. On the principal submatrix indexed by pairs
of $p$-sets both containing this element, $\Gamma B$ vanishes. Indeed,
the crossed pair still shares that element and its wedge is zero.
Thus $N=I+\Gamma B$ contains an identity of the asserted order.
In the other direction $K_j$ factors through two copies of the
$(p-j)$th exterior power. Summing those dimensions proves
\eqref{eq:finite-car}. In particular, with $\rho=p/(L-p+1)<1$,
\[
 (p/L)^2\ \le\ \frac{\operatorname{rank}N}{Q^2}
       \ \le\ \sum_{j=1}^p\rho^{2j}\ \le\ \frac{\rho^2}{1-\rho^2}.
\]
This proves the asymptotic formula. The identity submatrix measures
the cost of all partial contractions together, even if those maps
cancel on other subspaces.

For the uniform assertion write $u=\log_2(L/p)$. We have
$pu\le t\le p(u+\log_2 e)$, by the elementary binomial bounds.
If $u\le\sqrt t$, the identity submatrix already gives
$C_{L,p}/Q^2\ge 2^{-2\sqrt t}$. Otherwise $p<\sqrt t$ and
$p^2/L=p2^{-u}\le\sqrt t\,2^{-\sqrt t}$. Two independent uniform
$p$-sets intersect with probability at most $p^2/L$, by their
expected intersection size. Counting disjoint pairs by their union
therefore gives
\[
 \frac{\binom L{2p}}{Q^2}
   =\frac{\Pr(\text{disjoint})}{\binom{2p}p}
   \ \ge\ (1-\sqrt t\,2^{-\sqrt t})\,2^{-2\sqrt t}.
\]
This proves the upper bound on the limsup. Since always
$C_{L,p}\le 2Q^2$, the exponent tends to two.

For attainment take $L=p2^p$ and let $p$ tend to infinity.
Now $t=p^2+O(p)$ and $\rho=O(2^{-p})$. The same disjoint-pair
identity and $\binom{2p}p\ge4^p/(2p+1)$ give
$C_{L,p}/Q^2\le (2p+1+O(1))4^{-p}$. This proves the matching
lower bound on the limsup.
\end{proof}

The argument uses the canonical choice of $N$. It leaves open
what other combinations of exterior maps can achieve.

\section{A deformation of the crossing identity on a Fermat curve}\label{sec:deformed-crossing}
Assign the binary digits of a mode different weights in the
crossing construction of \cite[Appendix B.3]{Anthropic2026}.
The normalizing function is then algebraic. We give the resulting exact identity on a curve, including its two local rank estimates. The global reconstruction cost is a separate issue, addressed in the following section. No improved crossing exponent follows from the local estimates alone.

Fix $q=2^p$ with $p\geq1$, and put $N=q-1$. For a nonnegative integer $i$, define
\[
 E_q(i)=\sum_{j\geq0}\operatorname{bit}_j(i)q^j,
 \qquad \ell_q(i)=2N E_q(i)+1.
\]
The operation $i\mathbin{\&}j$ denotes the integer whose binary digits are the products of the corresponding digits of $i$ and $j$. A symbol is a pair $(I,J)$ of finite subsets of nonnegative integers with $|I|=|J|$. Its size is \(|I|\), and its energy is the sum of $\ell_q$ over both sets. Let $P_q(k)$ count symbols of energy at most $k$.

Work over $\mathbb F_2$ on the projective curve
\[
 \mathcal F_q:\quad X^N+Y^N=Z^N.
\]
For $N=1$ this is a line. For all $N$ it is smooth: its three partial derivatives cannot vanish simultaneously at a projective point, since $N$ is odd. It is absolutely irreducible. Indeed, in the affine equation $Y^N+(1+X^N)$, the prime $X-1$ divides the constant term exactly once; Eisenstein's criterion over the algebraic closure proves irreducibility. In the affine chart $Z=1$ set
\[
 y=X^{2N},\quad f=Y^2,\quad D_i=X^{\ell_q(i)},\quad
 B_{ij}=y^{E_q(j)-E_q(i\mathbin{\&}j)},\quad
 C_{ij}=y^{E_q(i\mathbin{\&}j)}.
\]
All these functions are regular on the affine curve. The points used below are
$P_0=[0:1:1]$, $P_\infty=[1:1:0]$, and $P_*=[1:0:1]$.

\begin{lemma}[Digit orthogonality on the distinguished branch]\label{lem:curve-orthogonality}
The formal series
\[
 \mathcal T_q(y)=\prod_{j\geq0}(1+y^{q^j})
\]
satisfies $\mathcal T_q(y)^{q-1}=(1+y)^{-1}$. At $P_0$ the coordinate $X$ is a uniformizer, $f=\mathcal T_q(y)^{-1}$, and
\begin{equation}\label{eq:curve-orthogonality}
 f\sum_{r\geq0}D_r B_{ri}B_{rj}=\delta_{ij}D_i.
\end{equation}
\end{lemma}
\begin{proof}
The product is a well-defined formal power series. Frobenius gives
$\mathcal T_q(y)=(1+y)\mathcal T_q(y^q)=(1+y)\mathcal T_q(y)^q$,
which proves the first assertion. The derivative of the curve equation with respect to $Y$ is one at $P_0$, so $Y$ has a unique power-series expansion with constant term one. Its square satisfies
$f^N=1+X^{2N}=1+y$. Since $N$ is odd, the $N$th root with constant term one is unique. This identifies $f$ with $\mathcal T_q^{-1}$.

For one binary digit, direct multiplication gives
\[
 \begin{pmatrix}1&1\\z&1\end{pmatrix}
 \begin{pmatrix}1&0\\0&z\end{pmatrix}
 \begin{pmatrix}1&z\\1&1\end{pmatrix}
 =(1+z)\begin{pmatrix}1&0\\0&z\end{pmatrix}.
\]
Multiply these identities over the digits, with $z=y^{q^j}$. Digits beyond those occurring in $i,j$ contribute the scalar $1+y^{q^j}$; a differing digit in $i,j$ contributes zero. Thus
$\sum_r y^{E_q(r)}B_{ri}B_{rj}=\mathcal T_q(y)\delta_{ij}y^{E_q(i)}$.
Multiplication by $Xf$ proves \eqref{eq:curve-orthogonality}. All infinite sums converge formally because $E_q(r)$ tends to infinity, while every $B_{ri}$ is a polynomial with nonnegative exponents.
\end{proof}

Fix the full nonempty classes $\Sigma_1,\Sigma_2$ of symbols of sizes $n_1,n_2$ and energies $e_1,e_2$. Full classes are used so that exchanging the two sets of a symbol permutes its class. Take labels $s_a,s_c\in\Sigma_1$ and $s_b,s_d\in\Sigma_2$, and write $s_v=(I_v,J_v)$. Define a square matrix $M$, with rows indexed by $I_a,I_d,I_c,I_b$ and columns by $J_a,J_d,J_c,J_b$, by the following block entries. Within each entry $i$ is the row index and $j$ the column index:
\[
\begin{array}{c|cccc}
 &a&d&c&b\\\hline
 a&0&C_{ij}&\delta_{ij}D_i&fD_iB_{ij}\\
 d&C_{ji}&0&D_jB_{ji}&\delta_{ij}D_i\\
 c&\delta_{ij}D_i&D_iB_{ij}&0&fC_{ij}\\
 b&fD_jB_{ji}&\delta_{ij}D_i&fC_{ji}&0
\end{array}
\]
Let $\Psi=\det M$, a tensor-valued regular function, and put $\Theta=2(e_1+e_2)$.

\begin{theorem}[Crossing, reflection, and the two local rank bounds]\label{thm:curve-crossing}
The value $\Psi(P_*)$ is the product of the two crossing wires of dimensions $|\Sigma_1|,|\Sigma_2|$, after exchanging $I,J$ in the labels at $c,d$. The involution
\[
 \sigma(X,Y)=(1/X,Y/X)
\]
interchanges $P_0,P_\infty$ and satisfies
\begin{equation}\label{eq:curve-reflection}
 X^\Theta\Psi(\sigma(X,Y);s_a,s_b,s_c,s_d)
 =\Psi(X,Y;s_a,s_d,s_c,s_b).
\end{equation}
The coefficient of $X^k$ in the expansion at $P_0$ has matrix rank at most $(k+1)P_q(k)$ across $\{a,d\}\mid\{b,c\}$. The coefficient of $t^k$ in the expansion of $X^{-\Theta}\Psi$ at $P_\infty$, using $t=1/X$, has the same bound across $\{a,b\}\mid\{c,d\}$.
\end{theorem}
\begin{proof}
At $P_*$, $f=0$, $D_i=1$ and $B_{ij}=C_{ij}=1$. Partition the rows and columns into the pairs $\{a,d\}$ and $\{c,b\}$. The second diagonal block vanishes. Each block between the pairs is triangular with diagonal blocks given by the appropriate Kronecker deltas. Its determinant is consequently
\[
 [I_a=J_c][I_c=J_a][I_b=J_d][I_d=J_b],
\]
as asserted.

The projective transformation $[X:Y:Z]\mapsto[Z:Y:X]$ preserves the curve and restricts to $\sigma$. It sends $y$ to $1/y$ and $f$ to $f/X^2$. Moreover
\[
 B_{ij}\circ\sigma=y^{-E_q(j)}C_{ij},\qquad
 C_{ij}\circ\sigma=y^{-E_q(j)}B_{ij},\qquad
 D_i\circ\sigma=D_i^{-1}.
\]
In $M\circ\sigma$, multiply both the row and column at index $i$ of parties $a,c$ by $D_i$, of party $d$ by $f y^{E_q(i)}$, and of party $b$ by $X^2y^{E_q(i)}$. Substitution in the displayed block matrix gives $M$ with $b,d$ exchanged, and with both rows and columns of the old party $b$ additionally multiplied by $f$. The total multiplier on the left determinant is
$X^{2e_1+(e_2-2n_2)+(e_2+2n_2)}f^{2n_2}=X^\Theta f^{2n_2}$.
The extra multiplier on the right is $f^{2n_2}$. Cancelling this nonzero function proves \eqref{eq:curve-reflection}.

For the coefficient bound at $P_0$, keep only auxiliary indices $r$ with $\ell_q(r)\leq k$, and let $D$ be the corresponding diagonal matrix with entries $D_r$. Let $F$ have rows $(\delta_{ir})_r$ at $a$ and $(B_{ri})_r$ at $d$. Let $G$ have columns $(\delta_{rj})_r$ at $c$ and $(fB_{rj})_r$ at $b$. Orthogonality shows that the block between these two pairs is congruent to $FDG$ modulo $X^{k+1}$. The reverse block is congruent to $G'DF'$, with the corresponding transposed choices. All omitted terms have order greater than $k$.

Write the two diagonal blocks as $M_1,M_2$. The block determinant identity replaces
$\left(\begin{smallmatrix}M_1&FDG\\G'DF'&M_2\end{smallmatrix}\right)$,
without division by any power of $X$, by the auxiliary determinant
\[
 \det\begin{pmatrix}
 M_1&0&F&0\\
 0&M_2&0&G'\\
 0&DG&1&0\\
 DF'&0&0&1
 \end{pmatrix}.
\]
This is the Schur-complement identity over the power-series ring; signs disappear in characteristic two. Expand each of its last block rows into its $D$-part and its identity part. Choosing the $D$-parts on subsets $T_1,T_2$ contributes the factor
$X^{\sum_{T_1}\ell_q+\sum_{T_2}\ell_q}$.
After the unused identity rows and columns are removed, the remaining determinant is a product of a function of $(s_a,s_d)$ and a function of $(s_b,s_c)$. It vanishes unless $|T_1|=|T_2|$, since otherwise the two separated blocks are rectangular. Thus at most $P_q(k)$ symbols can contribute to the coefficient of degree $k$. For each such symbol, splitting the remaining coefficient degree between the two factors uses at most $k+1$ products. This proves the first rank bound. Applying \eqref{eq:curve-reflection} proves the second one.
\end{proof}

\begin{corollary}[The full pole divisor]\label{cor:curve-poles}
There are $N$ distinct points at infinity over $\mathbb F_q$. The function $\Psi$ has pole order at most $\Theta$ at every one of them and has no affine poles.
\end{corollary}
\begin{proof}
The infinity points are $[1:\zeta:0]$, with $\zeta^N=1$, and $X$ has a simple pole at each. Under $\sigma$ they are the points $[0:\zeta:1]$. The determinant is regular at every affine point. Formula \eqref{eq:curve-reflection} therefore gives the asserted pole bound at all infinity points, not just at $P_\infty$.
\end{proof}

The local orthogonality proof singles out $P_0$. At another zero of $X$, with $Y=\zeta\ne1$, the value of the normalizer is multiplied by $\zeta^2$. The auxiliary block product then has a residual $(1+\zeta^2)D$ term. Consequently the same low-rank statement at every other branch has not been established. Ignoring these other poles would omit the global reconstruction problem.

\begin{lemma}[Exact interleaving for the sparse energies]\label{lem:curve-interleaving}
For nonnegative integer bounds $A,B$,
\[
 P_q(q(A+B))\geq P_q(A)P_q(B).
\]
\end{lemma}
\begin{proof}
The digit definition gives
$\ell_q(2r)=q\ell_q(r)-N$ and $\ell_q(2r+1)=q\ell_q(r)+N$.
Given symbols $(I_1,J_1)$ and $(I_2,J_2)$, put
\[
 I=2I_1\,\cup\,(2I_2+1),\qquad
 J=(2J_1+1)\,\cup\,2J_2.
\]
This is an injective map to symbols. Within each input symbol the positive and negative offsets cancel because its two sets have equal cardinality. Its output energy is exactly $q$ times the sum of the input energies.
\end{proof}

This interleaving does not by itself prove a limit of the form $\log P_q(E)\sim\kappa E^\alpha$. Sparse digit energies can produce scale-dependent leading factors. The finite bounds in Theorem~\ref{thm:curve-crossing} use the exact counting function and require no such asymptotic claim.

\subsection{A counting bound without a smooth entropy asymptotic}
The sparse energies need not have a constant leading entropy factor. Concavity of a suitable envelope suffices to test the generic counting budget. Natural logarithms are used in this subsection.

\begin{theorem}[Concave envelope for the symbol count]\label{thm:curve-count-envelope}
Fix $q=2^p$ and put $\alpha=1/(p+1)$. There is an increasing concave function $S_q:[0,\infty)\to[0,\infty)$, with $S_q(0)=0$, such that
\[
 S_q(E)=\Theta(E^\alpha),\qquad
 \ln P_q(E)=S_q(E)+o(E^\alpha)\quad(E\longrightarrow\infty).
\]
Consequently, for every fixed $0<\lambda\leq1$,
\[
 \ln P_q(\lambda E)\geq(\lambda-o(1))\ln P_q(E),
\]
and
\begin{equation}\label{eq:curve-count-ratio}
 \liminf_{E\to\infty}
 \frac{\ln P_q(2(q-1)E)}{\ln P_q(E)}\geq2-\frac2q.
\end{equation}
\end{theorem}
\begin{proof}
First count single finite subsets of the mode indices. Their weights satisfy
$\ell_q(r)\asymp(r+1)^p$,
because $2^j\leq r<2^{j+1}$ implies
$q^j\leq E_q(r)\leq(q^{j+1}-1)/(q-1)$; the index zero is absorbed into the constants. Let $\beta=1/p$ and define, for $t>0$,
\[
 H(t)=\sum_{r\geq0}\ln(1+e^{-t\ell_q(r)}),\qquad
 m(t)=\sum_{r\geq0}\frac{\ell_q(r)}{1+e^{t\ell_q(r)}}.
\]
Comparison with the integrals of $e^{-ct x^p}$, $x^pe^{-ct x^p}$ and $x^{2p}e^{-ct x^p}$ gives
\[
 H(t)=\Theta(t^{-\beta}),\qquad
 m(t)=\Theta(t^{-\beta-1}),\qquad
 v(t):=\sum_r\frac{\ell_q(r)^2e^{t\ell_q(r)}}{(1+e^{t\ell_q(r)})^2}
 =O(t^{-\beta-2})
\]
as $t\downarrow0$. For the lower bounds, restrict to a fixed interval of $\Theta(t^{-\beta})$ indices for which the weights lie between two positive constant multiples of $1/t$. For the upper bounds, use the displayed exponential comparisons. The sums converge locally uniformly for $t>0$, so differentiation is permitted. In particular $m=-H'$ is continuous and strictly decreasing from infinity to zero.

Set
\[
 S_1(E)=\inf_{t>0}\{tE+H(t)\}.
\]
This is increasing and concave, with $S_1(0)=0$. Its minimizing parameter is determined by $m(t)=E$, so $t\asymp E^{\alpha-1}$ and $S_1(E)=\Theta(E^\alpha)$.

Let $A(E)$ count finite subsets of total weight at most $E$. The generating product gives $\ln A(E)\leq S_1(E)$. For the matching estimate, use independent Bernoulli occupancies with probabilities $(1+e^{t\ell_q(r)})^{-1}$. They occupy only finitely many indices almost surely, since the sum of these probabilities converges. A subset of weight $w$ has probability $e^{-tw-H(t)}$; the mean and variance of its weight are $m(t),v(t)$.

Choose $\delta=E^{-\alpha/4}$ and the parameter with $m(t)=(1-\delta)E$. Then $v(t)=O(E^{2-\alpha})$. Chebyshev's inequality shows that the weight lies within $\delta E/2$ of its mean with probability $1-O(E^{-\alpha/2})$. This interval lies below $E$. Counting its states gives
\[
 \ln A(E)\geq S_1((1-\delta)E)-t\delta E/2+o(1).
\]
The variational definition also gives
$S_1(E)\leq S_1((1-\delta)E)+t\delta E$.
Since $t\delta E=O(E^{3\alpha/4})=o(E^\alpha)$, we obtain
$\ln A(E)=S_1(E)+o(E^\alpha)$.

Now impose equal cardinality on a pair of subsets. The unrestricted two-colour generating function is $\exp(2H(t))$, giving
\[
 \ln P_q(E)\leq\inf_t\{tE+2H(t)\}=2S_1(E/2).
\]
If $A_j(E/2)$ counts subsets with cardinality $j$ and weight at most $E/2$, then
\[
 P_q(E)\geq\sum_j A_j(E/2)^2
 \geq\frac{A(E/2)^2}{\lfloor E/2\rfloor+1}.
\]
The last denominator suffices because every mode has weight at least one. Hence
$\ln P_q(E)=2S_1(E/2)+o(E^\alpha)$.
Take $S_q(E)=2S_1(E/2)$. Its concavity and its value at zero imply
$S_q(\lambda E)\geq\lambda S_q(E)$ for $0<\lambda\leq1$, proving the first consequence.

Finally put $\lambda=(q-1)/q$ and $a=\lfloor\lambda E\rfloor$. Lemma~\ref{lem:curve-interleaving} gives
$P_q(2(q-1)E)\geq P_q(2qa)\geq P_q(a)^2$.
Concavity gives $S_q(a)\geq(a/E)S_q(E)$, and $a/E=\lambda+o(1)$. Dividing by $\ln P_q(E)=\Theta(E^\alpha)$ proves \eqref{eq:curve-count-ratio}.
\end{proof}

For every fixed radix $q\geq4$, the ratio in \eqref{eq:curve-count-ratio} is at least $3/2>\sqrt2$. Thus a reconstruction certificate charged by a polynomial factor times $P_q(2(q-1)E)$ cannot, on the strength of that assigned budget, certify a crossing exponent below $\sqrt2$. A fixed-energy class has cardinality at most $P_q(E)$, which only strengthens this comparison. This is a limitation of the generic count estimate; it is not a lower bound for actual coefficient ranks or for the smaller span of the particular determinants. The constants here depend on the fixed radix, and no uniform assertion for a radix growing with $E$ is made.

\subsection{What the Galois trace retains}
Taking a trace gives a polynomial in $X$, but may discard the local low-rank property that made the curve construction useful.

\begin{proposition}[Trace collapse in the first symbol sizes]\label{prop:curve-trace-collapse}
Replace $f$ in the matrix by an independent variable $u$, and write the resulting determinant as $\Psi(X,u)$. Then $\deg_u\Psi\leq2\min(n_1,n_2)$, and its constant term is $X^{e_1+e_2}$ times the crossing tensor. On the curve, trace over $Y\mapsto\zeta Y$, $\zeta^N=1$, preserves the crossing evaluation and yields a polynomial in $X$ of degree at most $\Theta$. If $2\min(n_1,n_2)<N$, this trace is exactly its constant term in $u$. Its only nonzero coefficient has adjacent flattening rank $|\Sigma_1||\Sigma_2|$ across both cuts.
\end{proposition}
\begin{proof}
Consider a nonzero permutation monomial in the determinant. Let $\alpha$ count entries between $a,c$ in either direction, and $\beta$ entries between $b,d$. Counting rows and columns in the pair $\{a,c\}$ gives
$2n_1-\alpha=2n_2-\beta$.
Every entry incident to $b$ contributes $u$ except those between $b,d$. Thus its $u$-degree is
$h=2n_2-\beta=2n_1-\alpha\leq2\min(n_1,n_2)$.
When $h=0$, only the two crossing-wire blocks can occur. Their Kronecker deltas give the crossing tensor and their powers of $X$ sum to $e_1+e_2$.

The trace of $u^h=f^h=Y^{2h}$ is zero unless $N$ divides $h$, in which case it equals $f^h$: the sum of $\zeta^{2h}$ over the $N$ roots of unity is zero or one, respectively. The trace therefore lies in $\mathbb F_2[X]$, using $f^N=1+X^{2N}$. The pole bound in Corollary~\ref{cor:curve-poles} bounds its degree by $\Theta$. At $P_*$ every conjugate has the same crossing value, and the odd number $N$ equals one in the base field. If the degree in $u$ is smaller than $N$, only $h=0$ survives. Each of the two crossing wires crosses each adjacent partition, so both flattening ranks equal the product of their dimensions.
\end{proof}

For a finite comparison, the calculation in
Section~\ref{sec:finite-jet-rank} uses arithmetic in
$\mathbb F_2[X,f]/(f^N+1+X^{2N})$, expands determinants by a subset recurrence, and extracts the trace by retaining the reduced $f^0$ coefficient. It verifies the crossing evaluation entry by entry. Here terms means the number of nonzero coefficient tensors.
\begin{center}
\begin{tabular}{rrrrrr}
radix & size & $E$ & $Q$ & terms & max. smaller rank\\\hline
$2$ & $1$ & $4$ & $2$ & $8$ & $2$\\
$4$ & $2$ & $64$ & $8$ & $65$ & $64$
\end{tabular}
\end{center}
Here $E$ is the symbol energy, $Q$ the wire dimension, and the last column is the maximum over coefficients of the smaller of the two adjacent flattening ranks. The second row uses all eight labels whose four digit energies sum to ten, with available mode digit energies $0,1,4,5$. Its coefficient of degree $128$ is exactly the original crossing tensor, entry by entry; both adjacent flattening ranks there are $64$. Its bridge ratio is $\log_8 64=2$, so this trace supplies no strict shortening through the two-hub criterion. These are exact finite examples, not an exhaustive test of symbol classes or a lower bound for all deformed identities. 

\subsection{An exact expansion at the other branches}
The loss of orthogonality at the other branches can be expressed by finitely many deleted-row and deleted-column determinants. This isolates the algebraic terms that a recursive rank estimate would have to control.

\begin{proposition}[Bad-branch defect expansion]\label{prop:curve-defects}
Let $M_z$ be the displayed crossing matrix with $f$ replaced by $zf$, where $z^N=1$, and let $M_1$ denote the matrix on the distinguished branch. For
\[
 S\subseteq I_d\cap J_b,\qquad T\subseteq I_b\cap J_d,
\]
put $d(S,T)=|S|+|T|$ and
$w(S,T)=\sum_{i\in S}\ell_q(i)+\sum_{i\in T}\ell_q(i)$.
Let $M_1[S,T]$ be obtained by deleting rows $(d,S),(b,T)$ and columns $(b,S),(d,T)$. Then
\begin{equation}\label{eq:curve-defect-expansion}
 \det M_z=\sum_{S,T}
 z^{2n_2-d(S,T)}(1+z)^{d(S,T)}
 X^{w(S,T)}\det M_1[S,T].
\end{equation}
Consequently its root-of-unity trace is
\begin{equation}\label{eq:curve-defect-trace}
 \sum_{z^N=1}\det M_z
 =\sum_{S,T}a_{d(S,T)}X^{w(S,T)}\det M_1[S,T],
 \qquad
 a_d=\sum_{j=0}^d\binom dj[\,N\mid2n_2-d+j\,]
 \quad\text{in }\mathbb F_2.
\end{equation}
The residual labels at $b,d$ both have energy $e_2-w(S,T)$. Their charges, defined as $|I|-|J|$, are respectively $|S|-|T|$ and $|T|-|S|$. Thus the minor has ordinary balanced symbol labels at these parties precisely when $|S|=|T|$.
\end{proposition}
\begin{proof}
Let \(G_z\) act diagonally on the row and column spaces, by \(z\) on the indices of party \(b\) and by one elsewhere. Let $R_{bd}$ have entries $\delta_{ij}D_i$ in the $b,d$ and $d,b$ blocks and zero elsewhere. Checking the four blocks incident with $b$ gives
\[
 M_z=G_zM_1G_z+(1+z)R_{bd}.
\]
In the determinant expansion, select the entries drawn from the second summand. They form a partial matching: a subset $S$ uses rows of $d$ and matching columns of $b$, while a subset $T$ uses rows of $b$ and matching columns of $d$. Such entries are available exactly for the intersections stated above. Their product is $(1+z)^{|S|+|T|}X^{w(S,T)}$. The remaining minor of $G_zM_1G_z$ has $n_2-|T|$ remaining $b$ rows and $n_2-|S|$ remaining $b$ columns, hence the scalar factor $z^{2n_2-|S|-|T|}$. Signs vanish in characteristic two. Summing over all selected partial matchings proves \eqref{eq:curve-defect-expansion}.

For any integer $h$, the sum of $z^h$ over the $N$th roots of unity is zero unless $N\mid h$, and equals $N=1$ in the field when $N\mid h$. Expanding $(1+z)^d$ therefore gives \eqref{eq:curve-defect-trace}. At $b$ the surviving row and column sets are $I_b\setminus T,J_b\setminus S$; at $d$ they are $I_d\setminus S,J_d\setminus T$. This proves both the energy and the charge formulas.
\end{proof}

For $N=3,n_2=2$, the trace weights $(a_0,a_1,a_2,a_3,a_4)$ are $(0,1,0,1,1)$. Every surviving proper partial deletion therefore has total size one or three, with opposite charges $+1,-1$ on $b,d$. The only possible surviving balanced nonempty deletion has total size four, which removes all rows and columns of those parties; it occurs only when the required intersections contain both indices. This finite identity does not close a recurrence on the original balanced symbol classes. A useful recursion would also need rank bounds for the charged minors and a quantitative count of the resulting terms and their selector costs.

\begin{proposition}[The coarse charged-minor bound]\label{prop:charged-minors}
Let $P_{q,\delta}(k)$ count pairs $(U,V)$ of finite mode sets with $|U|-|V|=\delta$ and total energy at most $k$. For fixed defects $S,T$, the coefficient of $X^k$ in $\det M_1[S,T]$ has rank at most
\[
 (k+1)P_{q,|T|-|S|}(k)
\]
across $ad\mid bc$. Let $Q_q(k)$ count quadruples $(S,T,U,V)$ with total energy at most $k$ and $|S|+|U|=|T|+|V|$. At any branch $z^N=1$, the corresponding coefficient of $\det M_z$ has rank at most $(k+1)Q_q(k)$. For fixed $q=2^p$, with $\alpha=1/(p+1)$ and the envelope from Theorem~\ref{thm:curve-count-envelope},
\[
 \ln Q_q(E)=2S_q(E/2)+o(E^\alpha),\qquad
 \lim_{E\to\infty}\frac{\ln Q_q(2E)}{\ln P_q(E)}=2.
\]
\end{proposition}
\begin{proof}
In the residual matrix, the $ad$ block has $r_1=n_1+n_2-|S|$ rows and $c_1=n_1+n_2-|T|$ columns. Apply the auxiliary determinant expansion from Theorem~\ref{thm:curve-crossing}; it does not require the two diagonal blocks to be square. If its third and fourth block rows select the diagonal factors on $U,V$, respectively, the separated first block has $r_1+|V|$ rows and $c_1+|U|$ columns. It can be nonzero only when
$|U|-|V|=r_1-c_1=|T|-|S|$.
The auxiliary monomial has the total energy of $U,V$, and all remaining entries have nonnegative valuation. Splitting the remaining degree uses at most $k+1$ products of functions on the two sides. This proves the first assertion. Fixed deletions are local linear relabelings of the terminal spaces and cannot increase this flattening rank.

Sum the rank bounds over the defects in \eqref{eq:curve-defect-expansion}. Their energy plus the auxiliary energy is at most $k$, and the cardinality condition is precisely $|S|+|U|=|T|+|V|$. Discarding the restrictions imposed by the original symbol classes gives the asserted coarse bound using $Q_q$.

For the asymptotic count, two independently balanced symbols, each of energy at most $E/2$, give a quadruple counted by $Q_q(E)$. Hence
$Q_q(E)\geq P_q(E/2)^2$.
For the upper bound discard the cardinality condition and use the one-colour function $H$ from the proof of Theorem~\ref{thm:curve-count-envelope}:
\[
 Q_q(E)\leq\inf_{t>0}\exp(tE+4H(t))
 =\exp(4S_1(E/4))=\exp(2S_q(E/2)).
\]
The already proved asymptotic for $P_q$ supplies the matching lower logarithm. Substituting $2E$ and dividing by $\ln P_q(E)=\Theta(E^\alpha)$ proves the limit.
\end{proof}

Thus this direct treatment of all defects assigns an exponent of two at the budget $2E$. It gives no improvement over the full rank of the crossing. This is a limitation of the coarse count, not a lower bound on the actual coefficient ranks: the fixed symbol classes, the trace weights, and cancellations between defects have been discarded in its derivation.

\begin{proposition}[The highest normalizer coefficient]\label{prop:top-normalizer-coefficient}
Suppose both symbol classes have size $n$, and retain the normalizer as an independent variable:
\[
 \Psi(X,u)=\sum_{h=0}^{2n}u^h A_h(X).
\]
At the distinguished branch, with $f(0)=1$, the top coefficient satisfies
\begin{equation}\label{eq:top-normalizer-defects}
 f^{2n}A_{2n}(X)
 =\sum_{S,T}X^{w(S,T)}\det M_1[S,T].
\end{equation}
Here the defects and their energies are those of Proposition~\ref{prop:curve-defects}. Consequently, for every $k\geq0$,
\[
 \operatorname{rank}_{ad\mid bc}[X^k]A_{2n}
 \leq(k+1)^2Q_q(k).
\]
If $G\in\mathbb F_2[X]$ divides every coordinate of $A_{2n}$ and $G(0)=1$, the corresponding bound for $A_{2n}/G$ is $(k+1)^3Q_q(k)$. If both input classes have energy $E$, then
\begin{equation}\label{eq:top-normalizer-reflection}
 X^{4E-4n}A_{2n}(1/X;s_a,s_b,s_c,s_d)
 =A_{2n}(X;s_a,s_d,s_c,s_b).
\end{equation}
\end{proposition}
\begin{proof}
The determinant expansion proving \eqref{eq:curve-defect-expansion} uses the relation $z^N=1$ only for its subsequent trace. It is therefore valid with an independent indeterminate $z$. Its scalar factor for defects of total size $d$ is $z^{2n-d}(1+z)^d$, whose coefficient of $z^{2n}$ is one. Extracting that coefficient from $\Psi(X,zf)$ proves \eqref{eq:top-normalizer-defects}.

The charged-minor proof bounds each degree-$j$ coefficient of the right side by $(j+1)Q_q(j)$. Since $f^{2n}$ is a scalar unit in the power-series ring at $X=0$, multiplication by its inverse expresses the degree-$k$ coefficient of $A_{2n}$ as a sum of at most $k+1$ such earlier coefficients. Rank subadditivity and monotonicity of $Q_q$ give $(k+1)^2Q_q(k)$. A second scalar-unit convolution with $G^{-1}$ gives the stated cubic factor.

Finally, the row-and-column proof of \eqref{eq:curve-reflection} is valid with $u$ independent, provided the involution sends $u$ to $u/X^2$. It gives
\[
 X^{4E}\Psi(1/X,u/X^2;s_a,s_b,s_c,s_d)
 =\Psi(X,u;s_a,s_d,s_c,s_b).
\]
Comparing coefficients of $u^{2n}$ proves \eqref{eq:top-normalizer-reflection}.
\end{proof}

Thus a common scalar divisor can reduce the degree needed for polynomial reconstruction while preserving an explicit coefficient bound. The bound above retains all defect choices; improving the actual ranks requires additional information about their cancellations. It does not assert that the normalized top coefficient has a full crossing-wire output.

\subsection{Character projections at the output point}
Character traces can select residue classes of powers of $f$. Their values at the crossing point are particularly restrictive.

\begin{proposition}[Only the trivial character retains this output]\label{prop:character-output}
Use fixed-size, equal-energy classes at opposite parties, with injective individual mode energies. Specialize $D_i=B_{ij}=C_{ij}=1$ but retain $f=u$ as an independent indeterminate. The determinant is the crossing tensor for every $u$ in characteristic two.

Write the unspecialized determinant as $\Psi(X,f)=\sum_h f^h A_h(X)$. For $0\leq r<N$, the divided character trace
\[
 T_r(X)=f^{-r}\sum_{z^N=1}z^{-r}\Psi(X,zf)
 =\sum_{h\equiv r\;({\rm mod}\,N)}
 (1+X^{2N})^{(h-r)/N}A_h(X)
\]
is a polynomial. At $X=1$, $T_0$ is the crossing tensor and $T_r=0$ for every $r>0$.
\end{proposition}
\begin{proof}
Group rows and columns by the opposite pairs $ac$ and $bd$. The two diagonal blocks, denoted $A,B$, contain only the Kronecker-delta matchings between opposite parties. The off-diagonal blocks have rank at most one: all entries on the $ac$ side are one, while the $bd$ side has weights one at $d$ and $u$ at $b$. The block determinant formula, valid as a polynomial identity, is
\[
 \det\begin{pmatrix}A&av^{\mathsf T}\\wa'^{\mathsf T}&B\end{pmatrix}
 =\det A\det B+
 (a'^{\mathsf T}\operatorname{adj}(A)a)
 (v^{\mathsf T}\operatorname{adj}(B)w),
\]
where $a,a'$ are the respective all-ones vectors. It follows, for example, by applying the rank-one determinant lemma when $A,B$ are invertible and then clearing denominators.

We show that the first adjugate contraction vanishes. If $A$ is invertible, it is a permutation matrix and the contraction is $2n_1=0$. If its rank is at most $2n_1-2$, its adjugate is zero. The remaining rank $2n_1-1$ cannot occur. Indeed, the two Kronecker blocks then have ranks $n_1$ and $n_1-1$. One opposite matching is exact, while the other two sets differ by one mode. Equality of the two symbol energies makes those two modes have equal weight, contradicting injectivity unless the sets agree. When $n_1=0$ the determinant assertion is immediate. Hence the update term is always zero, and $\det A\det B$ is exactly the crossing.

It follows that $A_0(1)$ is the crossing and $A_h(1)=0$ for $h>0$. The root-of-unity sum retains exactly $h\equiv r$; division by $f^r$ leaves a nonnegative power of $f^N=1+X^{2N}$. At $X=1$ only $h=r$ can survive, giving the stated values.
\end{proof}

This excludes using a single nontrivial character trace with the same output evaluation. It does not exclude a combination with the trivial character, a derivative at the output point, or a different linear reconstruction functional.

\paragraph{A higher local coefficient in the eight-label example.}
For radix four, size two and energy $64$, exact calculation gives the following character data. ``Order'' is the common order of vanishing at $X=1$; the primitive polynomial is obtained by dividing by the complete polynomial gcd of its coordinates.
\begin{center}
\begin{tabular}{@{}crrrrrc@{}}
\toprule
Char. & Span & Order & Gcd deg. & Degree & Wire & Ranks\\
\midrule
$0$&$13$&$0$&$38$&$180$&$8$&$0+64$\\
$1$&$28$&$42$&$62$&$192$&$8$&$1+28$\\
$2$&$16$&$4$&$68$&$120$&$2$&$0+4$\\
\bottomrule
\end{tabular}
\end{center}
The wire-rank column gives the rank of each of the two opposite-pair matrices in the primitive output at $X=1$. The grouped ranks are the pair minimizing the sum over contiguous low-degree/high-degree splits in either order of the adjacent cuts; they are not an optimization over all decompositions.

For character one, the gcd is exactly
$(1+X^6)^5(1+X)^{32}$.
At \(X=1\) the primitive polynomial gives a product of two permutation wires, each with permutation $P=(2\ 5)(3\ 4)$ in the zero-based eight-label ordering of Proposition~\ref{prop:finite-two-bit}. At \(X=0\) it gives the other pairing, with permutation $Q=(3\ 4)$ on both wires. After normalizing the output wires, this parallel pairing acts across $ab\mid cd$ as
$(R\otimes R)\mathsf F$, where $R=PQ=(2\ 5)$ and $\mathsf F$ swaps the two factors. Since $R^2=1$, this operator is conjugate to $\mathsf F$. The remainder is therefore conjugate to $1+\mathsf F$, whose rank in characteristic two is $\binom82=28$: it vanishes on diagonal basis vectors and has rank one on each two-dimensional off-diagonal pair. Thus this particular recovery is the usual exterior-square routing identity. It provides no improved asymptotic crossing estimate. Across the opposite cut \(ac\mid bd\) the primitive polynomial has constant
coefficient equal to a permutation matrix of order \(64\), since the
parallel pairing determines \(b,d\) from \(a,c\). Thus the determinant
of this flattening has constant term one, proving full rank over
\(\mathbb F_2(X)\). The product of two crossing wires at \(X=1\)
is a special value.

\subsection{Finite truncations of the digit kernel}
A finite product makes the normalizer rational, but also changes the crossing specialization. The following elementary facts isolate this issue.

\begin{proposition}[Finite normalization and reciprocal scaling]\label{prop:finite-kernel-gates}
Fix $L\geq1$, let $M=2^L$, and put
$H=1+q+\cdots+q^{L-1}$. For $0\leq i<M$ use the same digit energies $E_q(i)$ and set
\[
 \mathcal T_L(y)=\prod_{j<L}(1+y^{q^j})=(1+y)^H,
 \qquad f_L(y)=\mathcal T_L(y)^{-1}.
\]
Then
\[
 f_L(y)\sum_{r<M}y^{E_q(r)}B_{ri}B_{rj}
 =\delta_{ij}y^{E_q(i)},\qquad
 f_L(1/y)=y^Hf_L(y).
\]
The normalizer has no finite zero. More generally, suppose a finite sum satisfies
\[
 f\sum_rD_rB_{ri}B_{rj}=\delta_{ij}D_i.
\]
There is no specialization at which $f=0$, all its entries are regular, and one target $D_i$ has nonzero value.

For the fixed crossing block pattern, let \(s>0\) and \(\beta\) be integers, \(y=X^{2s}\) and \(D_i=X^\beta y^{E_q(i)}\). Suppose inversion $X\mapsto1/X$, followed by arbitrary nonzero row and column multipliers, gives the same block matrix with $b,d$ exchanged, without permuting mode indices. If all four parties contain mode zero in both index sets, this requires
\[
 \beta=-sH.
\]
These centered weights have both positive and negative exponents.
\end{proposition}
\begin{proof}
Frobenius gives $1+y^{q^j}=(1+y)^{q^j}$, proving the product formula. The finite product of the binary Gram identities in Lemma~\ref{lem:curve-orthogonality} proves the finite sum. Reciprocity follows by inverting every factor. The obstruction to a regular specialization is immediate on setting $i=j$: its left side vanishes and its right side does not.

For the scaling assertion write $t=X^\beta$ and $\kappa=f_L(1/y)/f_L(y)=y^H$. At mode zero, all $B,C$ entries are one. The cross ratio using rows $a,b$ and columns $c,d$ is invariant under arbitrary row and column multiplication. For the inverted matrix it is
\[
 \frac{M_{ac}M_{bd}}{M_{ad}M_{bc}}
 =\frac1{\kappa f_Lt^2},
\]
whereas the matrix with $b,d$ exchanged has cross ratio $1/f_L$. Thus $\kappa t^2=1$, which is exactly $\beta=-sH$. Since $E_q(0)=0$ and $E_q(M-1)=H$, the exponents $2sE_q(i)-sH$ have both signs.
\end{proof}

The regular-specialization obstruction concerns the original output mechanism. For a particular finite family, the crossing can also fail to belong to the span of every coefficient tensor, as the next exact identity shows.

\begin{proposition}[A two-bit coefficient-span obstruction]\label{prop:finite-two-bit}
Use four modes $0,1,2,3$, with
$a_i=x^{\operatorname{bit}_1(i)}y^{\operatorname{bit}_0(i)}$,
$D_i=ta_i$, $C_{ij}=a_{i\mathbin{\&}j}$ and
$B_{ij}=a_j/a_{i\mathbin{\&}j}$. Let the eight symbol labels, in order, be
\[
\begin{array}{c|cccc}
 j&0&1&2&3\\\hline
 I_j&01&02&03&03\\
 J_j&23&13&03&12
\end{array}
\qquad
\begin{array}{c|cccc}
 j&4&5&6&7\\\hline
 I_j&12&12&13&23\\
 J_j&03&12&02&01
\end{array}
\]
where, for example, $01$ denotes $\{0,1\}$. Retain $f$ as an independent variable in the crossing matrix and write $\Psi_{abcd}$ for its determinant at these labels. Over $\mathbb F_2[f,t,x,y]$,
\begin{align}\label{eq:two-bit-annihilator}
 &\Psi_{7610}+\Psi_{7660}+\Psi_{7700}+\Psi_{7770}\nonumber\\
 &\quad=\bigl[1+f^2(1+x^2)(1+y^2)\bigr]\nonumber\\
 &\qquad\quad\cdot\bigl[t^4f^2x^4y^2(1+y^2)
       +t^8x^4y^4\{1+f^2x^2(1+y^2)\}\bigr].
\end{align}
For the finite normalizer $f=((1+x)(1+y))^{-1}$, the crossing tensor is therefore outside the span of all coefficient tensors and regular values of this rational family.
\end{proposition}
\begin{proof}
Expanding the four determinants, their sum is
\begin{align*}
 t^8x^4y^4
 &+f^2\bigl[t^4x^4(y^2+y^4)+t^8x^4(y^4+y^6)\bigr]\\
 &+f^4\bigl[t^4x^4(y^2+y^6)(1+x^2)
             +t^8x^6y^4(1+y^4)(1+x^2)\bigr].
\end{align*}
This expansion has thirteen monomials; multiplying the right side of \eqref{eq:two-bit-annihilator} gives the same expression. With the stated normalizer the first factor vanishes. Hence the sum of these four coordinates annihilates the complete rational family, and therefore every coefficient or regular value. On the crossing tensor these four coordinates are $0,0,1,0$, respectively. Their sum is one, proving the exclusion.
\end{proof}

The annihilator fixes the terminal coordinates. A locally equivalent product of two full-rank wires would also be a useful output, and is not excluded by this linear test. The displayed obstruction is specific to the four-mode family. Keeping the same eight labels and adding four unused auxiliary modes changes the normalizer and removes it. For example, with radix four and $D_i=X^{6E_4(i)+1}$, exact elimination gives coefficient-span dimensions $24$ and $45$ for four and eight auxiliary modes, respectively. The crossing is absent in the first span and present in the second. In the second case, after clearing the common denominator $(1+X^6)^{84}$, the coefficient of degree $512$ is exactly the crossing and has adjacent flattening ranks $64$. Thus this recovery does not itself provide a smaller-rank crossing term or a strict shortening.

\subsection{A genuine quadratic-weight kernel and its valuation cost}
The quadratic argument of the Racah and dual-Hahn polynomials is distinct from a quadratic grading in a generating parameter \cite[Table~18.25.1]{NISTDLMF}. Likewise, the Poisson kernel in \cite[equations~(1.6)--(1.10), pp.~1--2 of the preprint]{AlbaneseLawi2006} uses the linear index factor $e^{-nt}$, distinguished there from the heat eigenvalues. The Stieltjes--Wigert family does provide a bilateral quadratic weight \cite[equation~(2.2), Corollary~2.4 and Remark~2.5, pp.~2--5]{ChristiansenKoelink2006}. The following characteristic-two version is proved formally and does not import an analytic positivity assertion.

\begin{proposition}[A bilateral kernel and its monomial-gauge cost]\label{prop:bilateral-kernel}
Over $\mathbb F_2((t))$, let
\[
 P_n(x)=\sum_{j=0}^n t^{2j^2-j}\genfrac{[}{]}{0pt}{}{n}{j}_{t^2}x^j,
 \qquad
 B_{r,n}=\frac{t^nP_n(t^{2r})}{\prod_{j=1}^n(1+t^j)},
 \quad r\in\mathbb Z, n\geq0,
\]
where $\genfrac{[}{]}{0pt}{}{n}{j}_z$ is the Gaussian binomial polynomial. Then the bilateral sums converge coefficientwise and
\[
 \sum_{r\in\mathbb Z}t^{r^2}B_{r,i}B_{r,j}=\delta_{ij}.
\]
Their exact valuations are
\[
 \operatorname{val}_t B_{r,n}
 =n+\min_{0\leq j\leq n}\{2j^2+(2r-1)j\}.
\]
Suppose $c>0$ and $0\leq b<1/2$ satisfy
\[
 br^2+\tfrac c2n^2+\operatorname{val}_t B_{r,n}\geq0
 \quad(r\in\mathbb Z, n\geq0).
\]
Then $b\geq2/(c+4)$, and this condition is sufficient. In particular, with $a=1-2b>0$,
\[
 \frac ca\geq c+4>4.
\]
When the exponents lie in the chosen value group, the monomial gauge
$\widetilde B_{r,n}=t^{br^2+cn^2/2}B_{r,n}$
changes the Gram identity to
$\sum_r t^{ar^2}\widetilde B_{r,i}\widetilde B_{r,j}=\delta_{ij}t^{ci^2}$.
\end{proposition}
\begin{proof}
Define a functional on polynomials by $\mathcal L(x^m)=t^{-m^2}$. It has the bilateral representation
\[
 \sum_{r\in\mathbb Z}t^{r^2}(t^{2r})^m
 =t^{-m^2}\sum_{s\in\mathbb Z}t^{s^2}=t^{-m^2}.
\]
The terms indexed by $s$ and $-s$ cancel for $s\ne0$. Each Laurent coefficient receives only finitely many contributions. More generally, the same quadratic growth gives coefficientwise convergence after evaluating any fixed polynomial pair.

The finite Gaussian-binomial identity gives
\[
 \mathcal L(P_nx^k)
 =t^{-k^2}\prod_{j=0}^{n-1}(1+t^{2(j-k)}).
\]
This vanishes for $0\leq k<n$. Since the leading coefficient of $P_n$ is $t^{2n^2-n}$, taking $k=n$ shows
\[
 \mathcal L(P_n^2)=t^{-2n}\prod_{j=1}^n(1+t^{2j}).
\]
Division by its square root proves the stated orthogonality. All denominators are units at $t=0$.

Every Gaussian binomial polynomial has constant coefficient one. The difference between two candidate exponents is
\[
 \bigl(2j^2+(2r-1)j\bigr)
 -\bigl(2k^2+(2r-1)k\bigr)
 =(j-k)\bigl(2(j+k+r)-1\bigr),
\]
which is nonzero for distinct integers $j,k$. Hence the minimum is unique and cannot cancel, proving the valuation formula.

If $b=0$, take $n=1$ and let $r$ tend to negative infinity to contradict the required inequality. For $0<b<1/2$, choose integers $r_n$ with $r_n/n\to-1/b$. For sufficiently large $n$, the minimum in the valuation formula occurs at $j=n$. Divide the assumed inequality by $n^2$ and pass to the limit. This yields
$c/2+2-1/b\geq0$, or $b\geq2/(c+4)$. Consequently $a\leq c/(c+4)$, proving the ratio bound. The estimate on $b$ is sufficient as well. In fact for each
$j\le n$ the expression being minimized after the gauge change is
\[
 b(r+j/b)^2+(c/2)(n^2-j^2)+(c/2+2-1/b)j^2+n-j ,
\]
which is nonnegative. The final Gram formula follows by substituting the monomial factors. The numerical inequality permits real $b,c$; actual formal series require the displayed exponents to belong to their value group, for example rational exponents after ramification.
\end{proof}

This kernel has genuine quadratic auxiliary weights. Its normalizer is one, so the original regular specialization with vanishing normalizer is absent. Moreover, within the stated monomial-gauge family, making all entries regular forces at least the displayed factor four between the target and auxiliary quadratic coefficients. A reciprocal crossing identity and a useful finite rank estimate for a different normalization remain unproved.

\section{Reconstructing the crossing from two points of a curve}
\label{sec:curve-reconstruction}

The two local rank bounds of the deformed crossing construction
must be turned into one finite sum identity. On the projective
line, coefficients at zero and infinity do this with a total
budget determined by one pole. On the Fermat curve there are
several poles. We give a valid reconstruction and determine the
exact budget required by the full function
space. A smaller space spanned by the particular determinants can
have a better reconstruction.

Work in characteristic two. Put $q=2^p$ for an integer $p\geq1$,
$N=q-1$, and consider
\[
 C_N:\quad U^N+V^N=W^N.
\]
Write $X=U/W$ and $Y=V/W$ on its affine chart. The curve is
smooth, since $N$ is odd and its three partial derivatives do
not vanish simultaneously. Its genus is
\[
 g=\frac{(N-1)(N-2)}2;
\]
this includes the projective line when $N=1$.
The smoothness and genus calculation are also recorded in
\cite[Tags 0BYA and 0BYD]{StacksCurves}.
After adjoining the $N$th roots of unity, its points at infinity
are the $N$ distinct points $P_\zeta=[1:\zeta:0]$ with
$\zeta^N=1$. The divisor formed by their sum is defined over
the original field. In the chart $U=1$, the equation is
$1+(V/U)^N=(W/U)^N$. Thus $t=W/U=1/X$ is a uniformizer at
each $P_\zeta$, and $X$ has a simple pole there.

Fix a nonnegative integer $\Theta$ and put
\[
 D=\Theta\sum_{\zeta^N=1}P_\zeta,\qquad
 P_0=[0:1:1],\quad P_\infty=[1:1:0],\quad P_*=[1:0:1].
\]
For a divisor $E$, let $L(E)$ be the vector space of rational
functions $h$ with $\operatorname{div}(h)+E\geq0$, together
with zero, and write $\ell(E)=\dim L(E)$.
Every $h\in L(D)$ is regular at $P_0$ and $P_*$, and
$t^\Theta h$ is regular at $P_\infty$.
The first $L$ jets mean the coefficients of orders
$0,\ldots,L-1$ in the indicated local parameter.

\begin{theorem}[The two marked points]\label{thm:sharp-marked-jets}
Let $C_N$ be the Fermat curve above and write the requested numbers
of jets as
\[
   L_0=aN+r,\qquad L_\infty=bN+s,\qquad
   0\le r,s<N,\qquad e=\Theta-a-b .
\]
On the full space $L(D)$, evaluation at $P_*$ is a linear combination
of the indicated jets exactly in the following cases:
\[
 \begin{array}{c|l}
   e &\text{condition for reconstruction}\\ \hline
   e<0&\text{always}\\
   e=0&r+s>0\\
   e=1&r,s>0\ \text{and}\ \max(r,s)\ge 2\\
   e\ge2&\text{never}.
 \end{array}
\]
In each case where reconstruction is possible the joint jet map is
in fact injective.
\end{theorem}
\begin{proof}
Think of $h\in L(D)$ as a section of $\mathcal O_{C_N}(\Theta)$,
using the section $W^\Theta$ to identify the two descriptions.
Its local functions are $h$ at $P_0$ and $t^\Theta h$ at $P_\infty$.
On $C_N$ the linear forms
\[
                    V+W,\qquad U+V
\]
cut out exactly $NP_0$ and $NP_\infty$, respectively, by substitution
in the equation. Neither vanishes at $P_*$. Thus division by
$(V+W)^a(U+V)^b$ identifies the kernel of the jet map with sections
of $\mathcal O_{C_N}(e)$ vanishing to orders at least $r,s$ at
$P_0,P_\infty$. This division preserves nonvanishing at $P_*$.

For $e<0$ there is no nonzero section, and for $e=0$ only constants
are available. For $e\ge2$ the product of the two linear forms,
multiplied by $W^{e-2}$, vanishes to sufficient order and is nonzero
at $P_*$. This proves three rows and also handles $N=1$ for these
degrees. When $e=1$ and one remainder is zero, a single one of the
two forms suffices.

Suppose finally that $e=1$ and both remainders are positive, so
$N\ge3$. Every section is a linear form. Indeed the restriction
sequence from the plane has kernel sheaf $\mathcal O_{\mathbb P^2}(1-N)$
with vanishing first cohomology \cite[Lemma~30.8.1]{StacksProject}.
Up to scale the only line through both points is $U+V+W=0$.
Its restriction has order one at each point, because it differs from
the form vanishing to order $N$ there by the local parameter in the
corresponding chart. Its value at $P_*$ is nonzero. This gives
precisely the remaining row. A functional factors through a linear
map exactly when it kills the kernel, proving both assertions.
\end{proof}

For equal budgets and $\Theta=4E$, the least possible number at
each end is $2NE+1$. In fact at $2NE$ the section
$(V+W)^{2E}(U+V)^{2E}$ witnesses failure. This is the threshold on the
full linear system. The span of the determinant entries may be
smaller, as the example below shows.

\begin{corollary}[A finite crossing cover from the two germs]
\label{cor:fermat-finite-cover}
Let $\Psi$ be a tensor-valued function whose entries belong to
$L(D)$ and whose value at $P_*$ is a crossing tensor.
Suppose the coefficient of order $j$ at $P_0$ has rank at most
$(j+1)P_q(j)$ across one adjacent cut, and the coefficient of
order $j$ of $t^\Theta\Psi$ at $P_\infty$ has the same bound
across the other adjacent cut, where $P_q$ is nondecreasing.
Put
\[
 K=\left\lceil\frac{N\Theta+1}{2}\right\rceil.
\]
Then the crossing tensor is a linear combination of at most
$2K$ such coefficient tensors, and its two-cut rank is at most
\[
 K(K+1)P_q(K-1).
\]
For equal symbol classes of energy $E$ in the deformed
construction, $\Theta=4E$ and the bound becomes
\[
 (2NE+1)(2NE+2)P_q(2NE).
\]
\end{corollary}

\begin{proof}
The inequality $2K>N\Theta$ makes the map consisting of the
first $K$ jets at each point injective on $L(D)$.
Theorem~\ref{thm:sharp-marked-jets} expresses evaluation
at $P_*$ as a linear combination of these $2K$ coordinate
functionals. Their coefficients depend only on the function
space, points and local trivializations, so the same combination
applies simultaneously to every entry of $\Psi$.

Group the terms from $P_0$ into the first cut and those from
$P_\infty$ into the second. Scalars cannot increase matrix
rank, and rank is subadditive. The sum of the two resulting
rank bounds is at most
\[
 2\sum_{j=0}^{K-1}(j+1)P_q(j)
 \leq 2P_q(K-1)\frac{K(K+1)}2.
\]
This is the asserted bound. Substituting $\Theta=4E$ gives
$K=2NE+1$ and the final expression.
\end{proof}

The corollary completes a finite algebraic decomposition, even
without an asymptotic formula for the symbol-counting function.
An improved square exponent would require sharper coefficient
ranks, a smaller reconstruction space, or another global
identity. Replacing the digital counting function by a smooth
power law without controlling its possible oscillations would
not justify such an improvement.

\subsection{The eight-symbol crossing has cost 29 in the determinant space}
\label{sec:finite-jet-rank}

One can recover the crossing with many fewer jets than the full
linear system requires. Does the smaller space also give a cheaper
decomposition than the elementary flip and cup? In the first
eight-symbol example we can decide this by a rank certificate.

Take \(q=4\), size two, energy \(64\), and the ordered labels of
Proposition~\ref{prop:finite-two-bit}. Thus \(\Theta=256\).
Write \(Z_i,W_i\) for the two jet tensors at order \(i\), with
\(W_i\) using \(t^\Theta\Psi\) at infinity.
Let \(\tau\) exchange \(b,d\), so \(W_i=\tau Z_i\).
Write \(\mathcal Z_l,\mathcal W_l\) for the spans at orders
strictly below \(l\), and \(C=\Psi(P_*)\) for the crossing.
Define \(\mathcal V\) to be the span of all coefficient tensors
of the reduced expression
\[
        \Psi=\sum_{j=0}^2 T_j(X)f^j,\qquad f^3=1+X^6.
\]
It contains both jet spaces at every order, since substitution
and expansion are linear. In fact \(\mathcal V\) is the smallest
constant tensor space over which this curve is defined.
Indeed \(Y=f^2/(1+X^3)\) in the function field, of degree three
over \(\mathbb F_2(X)\), so a functional annihilates the function
precisely when it kills every coefficient.

\begin{theorem}\label{thm:jet-rank-exact}
For \(0\le l,m\le257\), recovery \(C\in\mathcal Z_l+\mathcal W_m\)
is possible precisely when \(\max(l,m)=257\) and
\(\min(l,m)\ge65\). In particular the minimum equal budget
is \(257\) at each end, compared with \(385\) for the ambient space.

For \(C=Z+W\) charge the sum of the \(ad\mid bc\) rank of \(Z\)
and the \(ab\mid cd\) rank of \(W\). The minimum cost is \(29\)
in both of the following problems.
\begin{enumerate}
\item \(Z\in\mathcal Z_{257}\), \(W\in\mathcal W_{257}\),
over any field of characteristic two.
\item \(Z,W\in\mathcal V\), over \(\mathbb F_2\).
\end{enumerate}
\end{theorem}

We first give the linear identities and the attaining pair.
For the lower bound we use two steps of a generalized Wong
sequence \cite[Definition~4, p.~6]{IKQS2014Wong}, then use
symmetry to count the image a second time outside a restricted
form. This cuts the binary verification from a space of dimension
\(45\) to one of dimension seven.

\begin{proof}[Recovery and attainment]
The dimensions from coefficient elimination are
\[
\begin{array}{c|c}
\text{space}&\text{dimension}\\\hline
 \mathcal Z_{257},\ \mathcal W_{257}&37\text{ each}\\
 \mathcal Z_{257}+\mathcal W_{257}=\mathcal V&45\\
 \mathcal Z_{256}+\mathcal W_{256}&44\\
 \mathcal Z_{64}+\mathcal W_{257}&44 .
\end{array}
\]
The following functional, written as the sum of seven entries
in the zero-based label order, will also detect rank:
\[
 \lambda= [7610]+[7660]+[7676]+[7700]+[7761]+[7766]+[7770] .
\]
It kills \(\mathcal Z_{256}+\mathcal W_{256}\), has
\(\lambda(C)=1\), and satisfies \(\lambda\tau=\lambda\) on
\(\mathcal V\). Adjoining \(C\) to
\(\mathcal Z_{64}+\mathcal W_{257}\) raises its dimension by one.
These tests exclude every smaller pair by nesting and reflection.
For the converse an explicit identity is
\[
 C=\sum_{i\in\{0,12,48,60,64\}} Z_i+
   \sum_{i\in\{36,60,64,96,112,128,140,164,176,256\}} W_i .
\]
All these tests are linear over the prime field and hold after
extension.

For the cost bound use a different identity:
\begin{equation}\label{eq:jet-rank-attainment}
 S=\sum_{i\in\{24,48,72,96,128,152,176,200\}} Z_i,\qquad
 C+S=W_0+W_{112}+W_{256}.
\end{equation}
We have \(S_{abcd}=[d=\pi(a)][c=\pi(b)]\) for
\(\pi=(2\ 5)(3\ 4)\), of \(ad\mid bc\) rank one.
The crossing has \(c=\sigma(a),d=\sigma(b)\), where
\(\sigma\) exchanges the two sets of a label.
These permutations commute, so normalizing the output of the
crossing turns \(S\) into \((R\otimes R)F_{\rm sw}\) with
\(R=\sigma\pi\) an involution. This operator is conjugate to
the flip by \(R\otimes I\). Hence \(C+S\) has \(ab\mid cd\)
rank \(\binom82=28\), one for each two-element orbit.
\end{proof}

\begin{lemma}[A bound on a symmetric matrix coset]\label{lem:jet-rank-coset}
Let \(A\) and every member of a matrix space \(\mathcal E\)
be symmetric on the same coordinate space. Suppose
\(\mathcal E P=0\) on a subspace \(P\), and put
\[
 Q=\{v: Ev\in AP\text{ for every }E\in\mathcal E\}.
\]
Suppose \(u^{\mathsf T}Ev=0\) for all \(u,v\in Q\) and
\(E\in\mathcal E\). Write \(r_Q\) for the rank of the bilinear
form of \(A\) restricted to \(Q\times Q\). Then
\[
       \min_{E\in\mathcal E}\operatorname{rank}(A+E)
                    \ \ge\ 2\dim AQ-r_Q .
\]
\end{lemma}
\begin{proof}
Write \(B=A+E\). Since \(P\subseteq Q\), \(BP=AP\) and
\(EQ\subseteq AP\), one has \(BQ=AQ\). The restricted form
of \(B\) has rank \(r_Q\), so \(\dim(BQ\cap Q^\perp)=
\dim BQ-r_Q\). On the other hand projection of the entire
image of \(B\) to the dual of \(Q\) has rank \(\dim BQ\)
by symmetry. Its kernel contains \(BQ\cap Q^\perp\). Adding
the two bounds proves the claim without requiring the restricted
form to be nondegenerate.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{thm:jet-rank-exact}]
Let \(D(T)\) have rows \(ab\), columns \(cd\), and entries
\(T_{abcd}\). For every \(T\in\mathcal V\) this matrix is
symmetric. The other cut has the rank of \(D(\tau T)\).
Use the spaces
\[
 P=\bigcap_{i=0}^{255}\ker D(W_i),\qquad
 \mathcal E=\{D(T):T\in\mathcal V,\ D(T)P=0\}.
\]
Their dimensions are \(34\) and \(38\). Here \(P\) is the
common kernel of \(\mathcal E\), since the matrices defining
\(P\) already lie in \(\mathcal E\). Put \(A=D(C+S)\).
Starting at zero
and iterating \(Y\mapsto A\{v:\mathcal E v\subseteq Y\}\),
the first two images are \(AP\) and \(AQ\).
The functional
\(\lambda\) vanishes on \(D^{-1}(\mathcal E)\).
The data in Lemma~\ref{lem:jet-rank-coset} for this \(A\) are
\[
  \dim AP=8,\qquad \dim Q=54,\qquad
  \dim AQ=21,\qquad r_Q=14,\qquad \mathcal E Q\subseteq Q^\perp .
\]
Thus every matrix in \(A+\mathcal E\) has rank at least \(28\).
The same holds for any nonzero multiple of that coset over any
extension field. The defined kernels, images and inclusions are
preserved by scalar extension.

In the first problem at least one of \(W,\tau Z\) has nonzero
\(\lambda\), since their two values sum to one. Each belongs to
\(\mathcal W_{257}\). By \eqref{eq:jet-rank-attainment}, this
space is generated by \(\mathcal W_{256}\) and \(C+S\).
The indicated nonzero value therefore places the matrix in a
nonzero multiple of the coset just considered.

For the second problem the quotient \(D(\mathcal V)/\mathcal E\)
has dimension seven. Only \(64\) binary classes have
\(\lambda=1\). On a representative \(A\) the following is the
complete table. In the first row the restriction to \(P\) alone
suffices. In the other two rows the hypothesis
\(\mathcal E Q\subseteq Q^\perp\) holds throughout.
\[
 \begin{array}{r|rrrr|r}
 \#&\dim AP&\dim Q&\dim AQ&r_Q&\text{rank at least}\\\hline
 32&34&-&-&-&34\\
  8& 8&54&21&14&28\\
 24& 8&54&22&14&30
 \end{array}
\]
Changing representatives leaves \(AP,Q,AQ\) and, where used,
the restricted form unchanged. Hence every tensor in this
space with \(\lambda=1\) costs at least \(28\) on either cut,
using reflection for the second cut.

In both problems a second nonzero term costs at least one.
If it vanishes, the other term is \(C\) and costs \(64\).
Together with \eqref{eq:jet-rank-attainment} this proves both
minima.
\end{proof}

\paragraph{Reproducing the finite certificates.}
The program \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/digits.py}{\texttt{digits.py}} reproduces the certificates in this
section and the finite tables in Sections~\ref{sec:deformed-crossing}
and~\ref{sec:fock-smith}. Run \texttt{python digits.py} with Python 3.10
or later and assertions enabled. The \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/tree/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits}{companion files} include
the expected output. No external packages are needed.
The following specifies the calculation independently of the code.

Compute the \(8^4\) determinants over \(\mathbb F_2[X,f]\).
For a column subset \(J\), start at \(d_\varnothing=1\) and
add \(d_J M_{|J|+1,j}\) to \(d_{J\cup\{j\}}\) for each
\(j\notin J\). This lists each permutation once. Reducing the
powers by \(f^3=1+X^6\) gives the \(T_j\).
Through degree \(256\), \(f\) at zero is the reciprocal of
\((1+X^6)(1+X^{24})(1+X^{96})\).
Use reflection for the second list of jets. Binary row reduction
checks every displayed dimension and summing the indicated
coefficients verifies the identities. To compute the last table
take a basis of \(P\), row reduce the images on this basis while
carrying the tensors along, and use the seven independent rows as
representatives for a quotient basis. For each required sum form
\(Q\) by annihilating the rows \(Ey\) with \(E\) in a basis of
\(\mathcal E\) and \(y\) in a basis of \((AP)^\perp\).
Check \(EQ\subseteq Q^\perp\) on bases and compute
\(r_Q=\dim(AQ+Q^\perp)-\dim Q^\perp\).

The second minimum uses the prime field in the quotient table.
It does not settle the cost of the full space over extensions,
other symbol classes, or decompositions using arbitrary tensors.

\section{Common factors of the highest-degree kernel minors}
\label{sec:digit-kernel-divisors}

A scalar factor common to every tensor coordinate may be divided out
before a local reconstruction is attempted. The following calculation
identifies such factors in the highest power of the normalizer in
Section~\ref{sec:deformed-crossing}. It explains why the order at the
point $X=1$ can be much larger than the orders at the other roots of
$1+X^{2(q-1)}$. Dividing these factors does not, by itself, bound the
ranks of the remaining coefficients.

Work over $\F_2$. Fix $q=2^p$, $p\geq1$, and $s\geq1$, and put
\[
 M=2^s,\qquad N=q-1,\qquad
 H=\frac{q^s-1}{q-1},\qquad H'=\frac{q^{s-1}-1}{q-1},
 \qquad y=X^{2N}.
\]
For $0\leq i<M$ let $E(i)=\sum_{j=0}^{s-1}\operatorname{bit}_j(i)q^j$.
Besides the bitwise intersection $i\mathbin{\&}j$, use
$i\mathbin{|}j$ for bitwise union. Define $M$-by-$M$ matrices
\[
 C_{ij}=y^{E(i\mathbin{\&}j)},\qquad
 U_{ij}=y^{E(i\mathbin{|}j)},\qquad
 \mathcal K=\begin{pmatrix}C&XU\\XU&C\end{pmatrix}.
\]
The greatest common divisor below is monic and is taken in $\F_2[X]$.

\begin{proposition}[The middle minors of the digit kernel]
\label{prop:digit-kernel-minor-divisor}
The greatest common divisor of all $M$-by-$M$ minors of $\mathcal K$ is
\begin{equation}\label{eq:digit-kernel-gcd}
 G=(1+y)^{MH'/2}(1+X)^{M q^{s-1}}.
\end{equation}
In the deformed crossing determinant with $n=M/2$ indices from
\(\{0,\ldots,M-1\}\) in every row and column group, every coordinate of the coefficient of $f^{2n}$
is divisible by $G^2$. This remains true after restricting the symbols
to any prescribed equal-energy class. No equality is asserted for the
greatest common divisor after that restriction.
\end{proposition}

\begin{proof}
In binary tensor coordinates,
\[
 C=\bigotimes_{j=0}^{s-1}
       \begin{pmatrix}1&1\\1&y^{q^j}\end{pmatrix},\qquad
 J=\bigotimes_{j=0}^{s-1}
       \begin{pmatrix}0&y^{q^j}\\1&0\end{pmatrix}.
\]
A direct two-by-two multiplication gives $U=CJ$,
$J^{\mathsf T}C=CJ$, and $J^2=y^H I$.
The following row and column operations are polynomially unimodular:
\begin{equation}\label{eq:digit-kernel-congruence}
 \begin{pmatrix}I&0\\XJ^{\mathsf T}&I\end{pmatrix}
 \mathcal K
 \begin{pmatrix}I&XJ\\0&I\end{pmatrix}
 =\begin{pmatrix}C&0\\0&(1+X^2y^H)C\end{pmatrix}.
\end{equation}
Indeed $J^{\mathsf T}C=CJ$ cancels the lower-left block, and
$J^2=y^H I$ gives the lower-right block. Since $1+NH=q^s$,
\[
 1+X^2y^H=(1+X)^{2q^s}.
\]

We compute valuations of determinantal divisors at each irreducible
polynomial. Invertible row and column operations over the corresponding
local ring preserve the ideal generated by minors of a fixed size:
Cauchy--Binet expresses each transformed minor as a linear combination
of the old ones, and the inverse operations give the reverse inclusion.
For a diagonal matrix, the smallest valuation of an $r$-minor is the
sum of its $r$ smallest diagonal valuations. These two elementary facts
suffice for the calculation.

Adding the first row to the second and then the first column to the
second changes each factor of $C$ into
$\operatorname{diag}(1,1+y^{q^j})$.
Since $q$ is a power of two, $1+y^{q^j}=(1+y)^{q^j}$.
Thus $C$ is polynomially equivalent to the diagonal matrix with entries
$(1+y)^{E(i)}$ for $0\leq i<M$.

Every irreducible factor of $1+X^N$ occurs with multiplicity one,
since $N$ is odd. Hence every factor of $1+y=(1+X^N)^2$ has
multiplicity two. At a factor other than $X+1$, the diagonal valuations
of $\mathcal K$ are the numbers $2E(i)$, each repeated twice.
The function $E(i)$ is strictly increasing in $i$: at the highest
changed bit, its contribution exceeds the sum of all lower bit weights.
The $M$ smallest valuations therefore sum to
\[
 4\sum_{i=0}^{M/2-1}E(i)=MH'.
\]
Here each of the $s-1$ lower bits is present in exactly half of those
$M/2$ integers; the sum is zero when $s=1$.

At $X+1$ the valuations are instead
\[
 \{2E(i):0\leq i<M\}
 \ \cup\ \{2E(i)+2q^s:0\leq i<M\}.
\]
Since $H<q^s$, all entries of the first group are smaller than all
entries of the second. Their sum is
$2\sum_{i=0}^{M-1}E(i)=MH$.
There are no other factors: the displayed equivalent matrices have
unit determinants at all other nonzero primes, and $\mathcal K(0)$ is
invertible because $C(0)$ is a tensor product of invertible matrices
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$.
The polynomial in \eqref{eq:digit-kernel-gcd} has valuation $MH'$
at every other factor of $1+y$, and valuation
$MH'+M q^{s-1}=MH$ at $X+1$. It is therefore the exact greatest
common divisor.

For the last assertion, recall that the entries involving the $b$ row
or column group carry one factor $f$, except for the $bd$ and $db$
blocks. A term of degree $2n$ in $f$ must use all $n$ such row factors
and all $n$ such column factors. It consequently uses no entry of
those two exceptional blocks. The $a,c$ groups together have $2n$
rows and columns, exactly the number needed to match the $d,b$ groups.
Thus no $ac$ or $ca$ entry can occur either. After grouping $a,c$
against $d,b$, the highest coefficient is the determinant of a
bipartite block matrix, hence the product of two $2n$-minors of
$\mathcal K$. In characteristic two there is no sign to keep track of.
For $2n=M$, each minor is divisible by $G$, proving the claim for
all index choices and therefore for every restricted symbol class.
\end{proof}

For $q=4$, $s=2$, one has $M=4$, $H=5$ and $H'=1$, so
\[
 G^2=(1+X^6)^4(1+X)^{32}.
\]
Its degree is $56$; its order at $X=1$ is $40$, while its order at
each other root of $1+X^3$ is only $8$.
This difference between the distinguished root and the other roots
must be preserved in any degree estimate after division.
For larger alphabets the proposition supplies the divisor directly;
an improving construction would still need an adjacent-cut rank
bound for the divided coefficient tensors.

\subsection{The crossing recovered after division}

The common factor can be removed without losing the desired output.
The resulting polynomial deformation still requires a coefficient-rank
estimate, but its value at the distinguished point is exact.
Let $n=M/2$, and let $\mathcal S$ be the set of all $n$-element
subsets of $\{0,\ldots,M-1\}$. For $A,B,C_0,D\in\mathcal S$ put
\[
 H_X(A,B,C_0,D)=
 \frac{\det\mathcal K[A\cup(M+C_0),\,B\cup(M+D)]}{G},
 \qquad
 \tau(A)=\{M-1-i:i\notin A\}.
\]
Here $M+C_0=\{M+i:i\in C_0\}$, and the indices in each block
are placed in increasing order. The notation $C_0$ denotes a subset,
not the matrix $C$. Proposition~\ref{prop:digit-kernel-minor-divisor}
makes every entry of $H_X$ a polynomial.

\begin{proposition}[A polynomial crossing after removing the common factor]
\label{prop:normalized-minor-crossing}
For all $A,B,C_0,D\in\mathcal S$,
\begin{equation}\label{eq:normalized-minor-output}
 H_1(A,B,C_0,D)=[C_0=\tau(A)]\,[D=\tau(B)].
\end{equation}
The map $\tau$ is an involution preserving $\sum_{i\in A}E(i)$.
Thus the same statement gives a crossing after restriction to any
$\tau$-stable family, including every complete fixed-energy class.
The tensor $H_0$ on the full subset spaces has rank one across
$AB\mid C_0D$; on any restricted family its rank is at most one.

Over $\F_2(X)$ the full tensor $H_X$ is locally equivalent to
the balanced middle compound of
\begin{equation}\label{eq:scalar-balanced-kernel}
 \begin{pmatrix}I&XI\\Xy^H I&I\end{pmatrix}.
\end{equation}
These local changes depend on $X$ and do not assert equality of
coefficient ranks.

Finally, let $A_{2n}(X)$ be the coefficient of $f^{2n}$ in the
four-group deformed determinant, with every symbol $(I,J)$ consisting
of two $n$-subsets in the stated finite alphabet. On every complete
fixed combined-energy symbol class, $A_{2n}/G^2$ is a polynomial
crossing deformation and
\begin{equation}\label{eq:normalized-top-output}
 (A_{2n}/G^2)(1;s_a,s_b,s_c,s_d)
   =[s_c=\tau_2(s_a)]\,[s_d=\tau_2(s_b)],
 \qquad \tau_2(I,J)=(\tau(I),\tau(J)).
\end{equation}
Its value at zero has rank at most one across $ad\mid bc$.
\end{proposition}

\begin{proof}
Write $L$ and $R$ for the two unimodular matrices on the left
of \eqref{eq:digit-kernel-congruence}. In characteristic two they
are their own inverses. Consequently
\[
 \mathcal K=L\,\operatorname{diag}(C,hC)\,R,
 \qquad h=(1+X)^{2q^s}.
\]
At $X+1$, the diagonal valuations of $C$ are the $M$ numbers
$2E(i)$, all at most $2H$, and their sum is $MH$.
Any nonzero middle minor of $\operatorname{diag}(C,hC)$ other
than the full first block uses some $j\geq1$ rows and columns
from its second block. Removing $j$ entries from the first block
can decrease the valuation by at most $2jH$, whereas the second
block contributes at least $2jq^s$. Its valuation is therefore
at least
\[
 MH+2j(q^s-H)>MH.
\]
This argument is valid before diagonalization as well: invertible
row and column operations over the local ring preserve all ideals
of minors, as proved above. Since $G$ has valuation $MH$, every
such entry of the middle compound divided by $G$ vanishes at one.
The remaining entry has value one, because
\[
 \frac{\det C}{G}
   =\left(\frac{1+X^N}{1+X}\right)^{M q^{s-1}},
 \qquad
 \left.\frac{1+X^N}{1+X}\right|_{X=1}=N=1\quad\text{in }\F_2.
\]

Apply Cauchy--Binet to the middle compound of the displayed
factorization. After division by $G$ and evaluation at one,
only the first-block intermediate index survives. The answer
is the outer product of the maximal minors of
\[
 \begin{pmatrix}I\\J(1)^{\mathsf T}\end{pmatrix}
 \quad\text{and}\quad
 \begin{pmatrix}I&J(1)\end{pmatrix}.
\]
The matrix $J(1)$ is the permutation $i\mapsto M-1-i$.
The balanced row minor is therefore one precisely when
$C_0=\tau(A)$, and the balanced column minor is one precisely
when $D=\tau(B)$. This proves \eqref{eq:normalized-minor-output}.

Bit complementation gives $E(M-1-i)=H-E(i)$, while
$\sum_{i=0}^{M-1}E(i)=MH/2=nH$. Thus
\[
 \sum_{i\in\tau(A)}E(i)
 =nH-\sum_{i\notin A}E(i)
 =\sum_{i\in A}E(i).
\]
The definition also gives $\tau^2(A)=A$.
At zero, $G(0)=1$ and
$\mathcal K(0)=\operatorname{diag}(C(0),C(0))$.
The balanced minor factors as
$\det C(0)[A,B]\det C(0)[C_0,D]$.
Since $C(0)$ is invertible, its $n$th compound is nonzero,
proving the full rank-one assertion; restriction can only lower it.

For the generic local equivalence, multiply $\mathcal K$ on the
left by $\operatorname{diag}(C^{-1},C^{-1})$ to obtain
$\left(\begin{smallmatrix}I&XJ\\XJ&I\end{smallmatrix}\right)$.
Multiply this matrix on the right by
$\operatorname{diag}(I,J^{-1})$ and on the left by
$\operatorname{diag}(I,J)$. The result is
\eqref{eq:scalar-balanced-kernel}, because $J^2=y^H I$.
All three operations are invertible over $\F_2(X)$ and act
within the separate mode blocks. Their exterior powers are
therefore local invertible maps on the four subset spaces.
The scalar $G^{-1}$ can also be absorbed in one such map.
Nothing in this reasoning commutes coefficient extraction
with an $X$-dependent map.

To check the last assertion with the original party ordering,
the highest coefficient is the product of the two middle minors
with row and column indices
\[
 (I_a,I_c;J_d,J_b),\qquad (I_d,I_b;J_a,J_c).
\]
Equation~\eqref{eq:normalized-minor-output} makes their divided
values at one equal to
\[
 [I_c=\tau(I_a)][J_b=\tau(J_d)]\,
 [I_b=\tau(I_d)][J_c=\tau(J_a)].
\]
Using $\tau^2=1$ gives exactly
\eqref{eq:normalized-top-output}. The preserved subset energies
make $\tau_2$ a permutation of every complete symbol class in
the statement. At zero the first minor splits between $(a,d)$
and $(c,b)$, and the second between $(d,a)$ and $(b,c)$, proving
the stated adjacent-cut rank bound. This remains true after
restricting each local symbol space.
\end{proof}

The proposition identifies the output and a regular polynomial
family. It does not transfer a rank bound from the scalar family
through the parameter-dependent local maps. The unresolved issue
is the rank of the divided digit coefficients, or of suitable
linear combinations of them, across the two adjacent cuts.

\section{Local Smith factors of the full exterior tensor}
\label{sec:fock-smith}

The coefficient-rank question can also be examined before imposing
particle and energy restrictions. In that larger space the local
valuation spectrum is explicit. The restrictions remain essential:
their Smith factors need not agree with those of the larger tensor.

Let $\kk$ have characteristic two and put $R=\kk[[X]]$.
For an $M$-mode space, its full exterior space is
$\bigoplus_{r=0}^M\bigwedge^r\kk^M$, with basis indexed by all
subsets of the modes. Let $p$ be an involution of the mode indices,
$P$ its permutation matrix, and $w_i\geq0$ integers. Suppose
$C\in\operatorname{GL}_M(R)$, and set
\[
 J=P\operatorname{diag}(X^{w_i}),\qquad
 K=\begin{pmatrix}C&XCJ\\XCJ&C\end{pmatrix}.
\]
Define a four-party tensor $\mathcal F_K(A,B,C_0,D)$ by the minor
with row sets $(A,C_0)$ and column sets $(D,B)$ in these two blocks.
Its value is zero when the total row and column cardinalities differ.
All four terminals use the full exterior space.

\begin{proposition}[The unrestricted exterior valuation spectrum]
\label{prop:fock-smith-spectrum}
The Smith valuations of the $ad\mid bc$ flattening of $\mathcal F_K$
over $R$ are the multiset
\[
 \left\{\sum_{i\in U}(1+w_i)+
              \sum_{i\in V}(1+w_{p(i)}):
              U,V\subseteq[M]\right\}.
\]
Its multiplicity generating polynomial, with ordinary integer
coefficients, is
\[
 \prod_{i=1}^M(1+t^{1+w_i})(1+t^{1+w_{p(i)}}).
\]
Tensoring two such tensors and grouping their four parties adds
the valuation multisets. For identical mode-weight multisets this
gives $\prod_i(1+t^{1+w_i})^4$.

Multiplication or division by a scalar formal unit does not change
these valuations. No equality of spectra is asserted after
restricting the terminal particle or energy classes.
\end{proposition}
\begin{proof}
Multiply $K$ on the left by
$\operatorname{diag}(C^{-1},C^{-1})$. On the full exterior tensor
this applies separate invertible exterior maps at terminals $a,c$.
Their matrices and inverses have entries in $R$, so they preserve
the Smith valuations of the adjacent flattening. Next permute the
second row block and the second column block by $P$. Since
$P^2=I$, the resulting one-particle matrix is a direct sum over
modes of
\[
 \begin{pmatrix}1&t_i\\s_i&1\end{pmatrix},\qquad
 s_i=X^{1+w_i},\quad t_i=X^{1+w_{p(i)}}.
\]
All minors consequently factor over the modes. Characteristic two
removes the signs from reordering exterior factors.

For one mode, list row indices $(a,d)$ and column indices $(b,c)$
as $00,01,10,11$. The full-minor flattening is
\[
 \begin{pmatrix}
 1&0&0&1\\
 0&s_i&0&0\\
 0&0&t_i&0\\
 1&0&0&1+s_it_i
 \end{pmatrix}.
\]
Adding its first row to its last row and then its first column to
its last column makes it diagonal, with entries
$1,s_i,t_i,s_it_i$. These are invertible row and column operations
over $R$. Tensoring their diagonal forms proves the stated
multiset; it also proves the tensor-product assertion. The
multiplicities count distinct diagonal positions as integers and
must not be reduced modulo two. Finally a scalar unit is itself
an invertible row operation. A terminal restriction instead takes
a submatrix, for which this equality of Smith spectra need not
persist.
\end{proof}

For the finite digit kernel,
$w_i=2(q-1)E_q(i)$ and $p(i)=M-1-i$. Its matrix $C$ is a tensor
product of $\left(\begin{smallmatrix}1&1\\1&X^{2(q-1)q^j}
\end{smallmatrix}\right)$, each invertible at zero. Thus the
proposition gives two unrestricted exterior species with mode
energies $\ell_q(i)=1+w_i$ for one minor, and four for the product
of the two minors. The common divisor removed at $X=1$ has value
one at zero and hence does not alter this local unrestricted
spectrum. A better estimate must use the selected classes or
additional cancellation between coefficients.

\subsection{Exact local spectra in two finite restricted classes}

The restricted matrices can be substantially smaller than the
full exterior spaces. For radix four, size-two symbols of combined
energy $64$, the dimension-eight highest-normalizer coefficient
has the following $64$ Smith valuations across $ad\mid bc$:
\[
\begin{aligned}
 &0^1,\ 38^6,\ 56^4,\ 64^{10},\ 70^2,\ 72^2,\ 76^2,\ 128^{10},\\
 &180^2,\ 184^2,\ 186^2,\ 192^{10},\ 200^4,\ 218^6,\ 256^1.
\end{aligned}
\]
Here a superscript is a multiplicity. All factors are resolved by
exact elimination modulo $X^{257}$. As a separate finite check,
the matrix of multiplication modulo $X^{97}$ has binary rank
$1091$, equal to $\sum_v\max(97-v,0)$ over this multiset. The
radix-two example with size one and energy four has valuations $0^1,8^2,16^1$.

For a single normalized middle minor in eight modes, restrict each
terminal to the four-element subsets of digit energy $42$.
There are eight such subsets, and the normalized output is a
dimension-eight crossing. The common divisor has degree $248$;
the divided polynomial has degree $768$ and scalar coefficient
span dimension $51$. Its coordinates have no additional common
polynomial factor. The best contiguous low/high coefficient
grouping has ranks $1$ and $28$. Its Smith spectrum has $27$
factors across $AB\mid C_0D$ of valuation at most the midpoint $384$; the preceding
size-two-symbol example also has $27$ at its midpoint $96$.
Indeed, in that example the reciprocal degree in
\eqref{eq:top-normalizer-reflection} is \(248\). Removing \(G^2\)
of degree \(56\) leaves degree \(192\), since the valuation
list includes zero.

For a direct computation in \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/digits.py}{\texttt{digits.py}}, store each
row as a series of binary vectors. Process the rows by increasing
valuation. When the leading vector has the same pivot as an earlier
one, add the earlier row shifted up to the current valuation and
continue until a fresh pivot appears or the valuation increases.
All these row operations are invertible. After dividing the surviving
rows by their separate powers of $X$, their constant vectors are
independent. They can thus be completed to a basis over the power
series ring. The recorded valuations below the truncation order
are exactly the Smith valuations in that range.

The valuations describe a local factorization. The minimum over
linear combinations of coefficients after division is a separate
question.

\section{The complete coefficient span of a one-particle digit family}
\label{sec:one-particle-digits}

The sparse-digit construction has a particularly explicit family
when both symbol sizes are one. We determine its entire space of
coefficient tensors and prove a rank obstruction for every scalar
linear reconstruction in that space. This restriction concerns the
specified family; it does not apply to larger symbol sizes or to
arbitrary crossing decompositions.

Work in characteristic two. Fix $q=2^p\ge4$ and $h\ge1$, and put
\[
 m=2^h,\quad H=m-1,\quad
 S=\sum_{j=0}^{h-1}q^j,\quad e=2(q-1)S+2=2q^h.
\]
Take $n_1=n_2=1$ in Section~\ref{sec:deformed-crossing}, with the
full symbol class of energy $e$. It is precisely
\[
 \Sigma=\{(\{i\},\{H\mathbin{\mathrm{xor}}i\}):0\le i<m\}.
\]
Indeed, $E_q(i)+E_q(j)=S$ has no carries in radix $q\ge4$:
each digit of either summand is zero or one, and the target digits
are all one in the first $h$ positions. Thus the two bit strings
are complementary. Label the parties by $a,b,c,d\in\{0,\ldots,m-1\}$
before exchanging the two sets of the symbols at $c,d$.
Write
\[
 C_h(a,b,c,d)=[a=H\mathbin{\mathrm{xor}}c]
                         [b=H\mathbin{\mathrm{xor}}d].
\]
This is the crossing tensor up to those local permutations.

\begin{proposition}[Three surviving determinant terms]
\label{prop:one-particle-formula}
The determinant in Theorem~\ref{thm:curve-crossing} satisfies
\begin{align}
 \Psi={}&X^{2e}C_h
   +f^2y^{E_q(a\mathbin{\mathrm{xor}}d)+
                    E_q(b\mathbin{\mathrm{xor}}c)}\notag\\
 &\quad+f^2X^4y^{4S-E_q(a\mathbin{\mathrm{xor}}b)-
                           E_q(c\mathbin{\mathrm{xor}}d)}.
 \label{eq:one-particle-formula}
\end{align}
This identity holds with $f$ an independent indeterminate,
before imposing its curve equation.
\end{proposition}

\begin{proof}
For labels $i,j$ set
\[
 H(i,j)=y^{E_q(i\mathbin{\&}(H\mathbin{\mathrm{xor}}j))},
 \qquad
 L(i,j)=Xy^{E_q(i)+E_q(H\mathbin{\mathrm{xor}}j)-
                   E_q(i\mathbin{\&}(H\mathbin{\mathrm{xor}}j))}.
\]
These are respectively the $C$ entry and the $D_iB_{ij}$ entry
of the determinant, with the column index complemented.
For any two labels the ratio of a nonzero matrix entry to its
transposed entry is $y^{E_q(i)-E_q(j)}$; the assertion also holds
for the Kronecker-delta entries on their support.
Multiplying the row with label $i$ by $y^{-E_q(i)}$ therefore
makes the matrix symmetric with zero diagonal.
In a four-by-four symmetric zero-diagonal matrix in characteristic
two, the six four-cycle terms of the determinant cancel in reverse
pairs. Only its three products of two transpositions remain.
Undoing the row scalings gives the same conclusion for $\Psi$.

The transpositions $(a,c)(b,d)$ give $X^{2e}C_h$.
For the other terms, digitwise calculation gives
\[
 H(i,j)H(j,i)=y^{E_q(i\mathbin{\mathrm{xor}}j)},\qquad
 L(i,j)L(j,i)=X^2y^{2S-E_q(i\mathbin{\mathrm{xor}}j)}.
\]
The transpositions $(a,d)(b,c)$ and $(a,b)(c,d)$ thus give the
second and third terms in \eqref{eq:one-particle-formula}.
The calculation in the function field is an identity of polynomials
in $X,f$, so no nonzero-coordinate restriction remains.
\end{proof}

For binary labels define $\delta(i,j)=[i=j]$ and
$\eta(i,j)=[i\ne j]$. Introduce the four-party tensors
\[
\begin{array}{lll}
 A_0=\delta(a,d)\delta(b,c),&
 A_1=\eta(a,d)\delta(b,c)+\delta(a,d)\eta(b,c),&
 A_2=\eta(a,d)\eta(b,c),\\
 B_0=\delta(a,b)\delta(c,d),&
 B_1=\eta(a,b)\delta(c,d)+\delta(a,b)\eta(c,d),&
 B_2=\eta(a,b)\eta(c,d).
\end{array}
\]
Let $\mathcal A=\operatorname{span}\{A_0,A_1,A_2\}$ and
$\mathcal B=\operatorname{span}\{B_0,B_1,B_2\}$, and put
$C=\eta(a,c)\eta(b,d)$. Products group the $h$ bits at each party,
so $C_h=C^{\otimes h}$.

\begin{proposition}[The exact coefficient space]
\label{prop:one-particle-span}
The space spanned by all coefficient tensors of the function $\Psi$
on the Fermat curve is
\[
 \mathcal S_h=\mathcal A^{\otimes h}+
                  \mathcal B^{\otimes h}+\operatorname{span}\{C_h\}.
\]
Its dimension is $2\cdot3^h-2^h+1$ when $h\ge2$, and four when
$h=1$. Every tensor obtained by a scalar linear functional on the
coordinate-function space of $\Psi$ belongs to this space, including
all jets at either distinguished point after the stated scalar
normalizations and reflection.
\end{proposition}

\begin{proof}
The exponents $E_q(a\mathbin{\mathrm{xor}}d)+
E_q(b\mathbin{\mathrm{xor}}c)$ have independent radix-$q$ digits
in $\{0,1,2\}$. Their coefficient tensors in the second term of
\eqref{eq:one-particle-formula} are exactly the products of the
$A_0,A_1,A_2$. The third term gives exactly the products of the
$B_0,B_1,B_2$. The scalar monomials within each family are distinct.
A collision between the two families would require
$2(q-1)$ to divide four, which is impossible for odd $q-1\ge3$.
Finally $f^2=Y^4$ is not rational in $X$: the extension
$\kk(X,Y)/\kk(X)$ has degree $q-1$, by Eisenstein at $X-1$,
and $\gcd(4,q-1)=1$ means that rationality of $Y^4$ would imply
rationality of $Y$ itself. Thus the rational function $X^{2e}$
is independent of all the scalar functions $f^2X^j$ above.
These facts prove the asserted coefficient space.

Let $O$ be the indicator of odd total bit parity and $E$ the
indicator of even total bit parity. Direct evaluation gives
\[
 A_1=B_1=O,\qquad A_0+A_2=B_0+B_2=E,\qquad C=A_0+B_0.
\]
The tensors $E,O,A_0,B_0$ are linearly independent: the coordinates
$0101,0001,0110,0011$, in that order, isolate the necessary
coefficients. Hence
$\mathcal A\cap\mathcal B=\operatorname{span}\{E,O\}$.
Choose this common basis and extend it by $A_0$ on one side and
$B_0$ on the other. The resulting tensor-product basis shows
\[
 \mathcal A^{\otimes h}\cap\mathcal B^{\otimes h}
       =\operatorname{span}\{E,O\}^{\otimes h}.
\]
For $h\ge2$, the expansion of $(A_0+B_0)^{\otimes h}$ contains
mixed $A_0,B_0$ basis words, so $C_h$ is outside the sum of the
two spaces. The dimensions follow. For $h=1$, $C$ already belongs
to their four-dimensional sum.

Multiplying all scalar functions by a fixed nonzero function and
applying a scalar functional cannot enlarge the tensor span.
Reflection exchanges $b,d$, which exchanges $\mathcal A$ with
$\mathcal B$ and fixes $C$. It consequently preserves $\mathcal S_h$.
This covers the normalized jets at infinity as well as those at zero.
\end{proof}

\begin{theorem}[A rank obstruction for every linear reconstruction]
\label{thm:one-particle-rank-barrier}
Let $h\ge2$ and let $\alpha\ne0$ belong to any field of
characteristic two. Every tensor
\[
 T\in\alpha C_h+\mathcal A^{\otimes h}+\mathcal B^{\otimes h}
\]
has rank at least $(4^h-2^h)/2$ across each of the two adjacent cuts.
Consequently, if $C_h=T_1+T_2$ with $T_1,T_2\in\mathcal S_h$, then
\[
 \operatorname{rk}_{ad\mid bc}T_1+
 \operatorname{rk}_{ab\mid cd}T_2\ge\frac{4^h-2^h}{2}.
\]
The minimum such rank sum has exponent exactly two in the wire
dimension $2^h$ as $h\to\infty$.
\end{theorem}

\begin{proof}
First flatten across $ad\mid bc$. In each four-dimensional pair
space use the basis
\[
 x=e_{00}+e_{11},\quad y=e_{01}+e_{10},\quad
 z=e_{00},\quad w=e_{01}.
\]
For a two-by-two matrix $R$ write
\[
 D(R)=\begin{pmatrix}0&R\\0&0\end{pmatrix}
\]
relative to the decomposition
$\operatorname{span}(x,y)\oplus\operatorname{span}(z,w)$.
Let $P=\operatorname{diag}(1,0)$ and
$J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
The displayed tensors have the following exact matrix forms:
\[
 \begin{array}{lll}
 A_0=D(P),&A_1=D(J),&A_2=D(I-P),\\
 B_0=I,&B_1=D(J),&B_2=I+D(I),\qquad C=I+D(P).
 \end{array}
\]
These identities follow by applying each operator to $x,y,z,w$.

Give a product of $D$ factors degree equal to the number of such
factors; identity factors have degree zero. Since $D(R)D(R')=0$,
all positive-degree operators strictly raise the number of factors
in $\operatorname{span}(x,y)$. If the degree-zero coefficient of
$T$ is nonzero, $T$ is a nonzero scalar identity plus a nilpotent
operator, hence has full rank $4^h$.

Otherwise, since $h\ge2$, the summand from $\mathcal A^{\otimes h}$
does not affect degree one. The degree-one part of $T$ is
\[
 L=\sum_{i=1}^h I^{\otimes(i-1)}\otimes D(R_i)
                       \otimes I^{\otimes(h-i)},\qquad
 R_i=\alpha P+a_iI+b_iJ.
\]
In characteristic two, $\operatorname{tr}R_i=\alpha\ne0$.
Thus $\rho_i=\operatorname{rk}D(R_i)=\operatorname{rk}R_i\ge1$.
Conjugate each pair factor by
$\operatorname{diag}(tI_2,I_2)$, and divide the full operator by $t$.
Over the rational function field this preserves rank, and its limit
at $t=0$ is $L$. Vanishing of matrix minors gives
$\operatorname{rk}T\ge\operatorname{rk}L$.

Each square-zero operator $D(R_i)$ is a direct sum of $\rho_i$
Jordan blocks of size two and $4-2\rho_i$ zero blocks of size one.
On a tensor product of these blocks, $L$ is the sum of their
individual differentials. If at least one factor is a size-two
block, choose its inverse-direction map $H$. Then
$LH+HL=I$: on that factor this is the elementary Jordan-block
identity, and the cross terms cancel because the characteristic
is two. Hence the kernel and image of $L$ coincide on that summand,
and $L$ has half its dimension as rank. The only remaining summands
are products of zero blocks, with total dimension
$\prod_i(4-2\rho_i)\le2^h$. Therefore
\[
 \operatorname{rk}L=
 \frac{4^h-\prod_i(4-2\rho_i)}2
 \ge\frac{4^h-2^h}2.
\]
This proves the bound for the first cut. Exchanging $b,d$ interchanges
$\mathcal A,\mathcal B$, preserves $C_h$, and interchanges the cuts,
so it proves the other bound as well.

By Proposition~\ref{prop:one-particle-span}, $C_h$ is independent
of $\mathcal A^{\otimes h}+\mathcal B^{\otimes h}$.
In a decomposition $C_h=T_1+T_2$, the two coefficients of $C_h$
therefore sum to one. At least one is nonzero, and its appropriate
cut rank has the preceding lower bound. The trivial decomposition
$C_h+0$ has rank sum $4^h$. These two bounds have logarithmic
exponent two in $2^h$, proving the final assertion.
\end{proof}

This theorem covers arbitrary scalar combinations of the entire
coefficient space, including combinations chosen separately for each
$h$. It therefore includes a reconstruction based on fewer scalar
functions than the ambient Riemann--Roch space. It does not cover
larger symbol sizes, new kernels, or local tensor transformations
that leave this coefficient space.

\begin{corollary}[Exact cost in the one-particle space]\label{cor:one-cost}
For $h\ge2$ the minimum total rank in the preceding theorem equals
\[
                      1+\binom{2^h}{2}.
\]
It is attained over the prime field. For $h=1$ the minimum is two.
\end{corollary}
\begin{proof}
If both summands are nonzero, the summand with nonzero $C_h$
coefficient costs at least $\binom{2^h}{2}$ and the other costs
at least one. If one vanishes the other has rank $4^h$.
For equality take $T_2=B_0^{\otimes h}$, of rank one across
$ab\mid cd$. In the $ad\mid bc$ flattening $T_2$ is the identity.
On a pair of binary words the matrix $C_h$ is the involution
$(a,d)\mapsto(\bar d,\bar a)$, with $2^h$ fixed points.
Thus $T_1=C_h+T_2$ has rank one on each orbit of size two
and vanishes on the fixed points. This proves attainment.
For $h=1$ the same construction works, and a single nonzero
summand would have to have rank four.
\end{proof}

\clearpage
\def\chaptermarktext{IX\qquad Six sites and two triangles}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v9.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v9.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{IX\quad Six sites and two triangles}
\refstepcounter{bookpart}\label{chapter-9}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter IX\par\smallskip
\noindent\LARGE\bfseries\color{ink}Six sites and two triangles\par}
\medskip
{\small\noindent Over every field the graph tensor of \(K_{3,3}\) supplies
two disjoint triangles at asymptotic rate one. At every equal
tensor power, even border restriction fails. Without cancellation
at zero entries, one restriction requires at least \(13/12\)
source copies per target copy, and at equal powers the number of
summands must be exponential. The finite obstruction extends to
\(K_{r,s}\) and its two shore cliques for \(r\ge3,\ s\in\{r-1,r\}\).
For the binary four-cycle the single-copy crossing is a border
restriction precisely in characteristic two.\par}
\medskip
\section{The conversion problem}
In Chapter~VIII a sum of tensors may use different factorizations
in different terms. Here we prescribe the source of every wire.
Even when every spectral comparison succeeds, a single product
of local maps can fail at every equal power.

Let \(F\) be a field. We use the graph tensor of Christandl,
Vrana and Zuiddam \cite[Definition~1.1.1, p.~4]{CVZgraph},
over \(F\). Give each end of an edge a copy of \(F^q\), with basis indexed by \(0,\ldots,q-1\).
The \emph{graph tensor} \(T_q(J)\) of a finite simple graph \(J\) is the product over its edges of the vectors \(E_q=\sum_{a=0}^{q-1}e_a\otimes e_a\), with factors regrouped at vertices. Its space at \(v\) is \(V_v(J)=\bigotimes_{e\ni v}F^q\).
First take equal shores and compare
\[
 G=T_q(K_{r,r}),\qquad H=T_q(K_r\sqcup K_r)
\]
on the same labels \(L_1,\ldots,L_r,R_1,\ldots,R_r\). Each clique uses one shore.
An \emph{exact restriction} is an equality \(H=(\bigotimes_v A_v)G\) for linear maps
\(A_v:V_v(K_{r,r})\to V_v(K_r\sqcup K_r)\).
For \emph{border restriction} extend to \(k=\overline F\) and ask for membership in the Zariski closure \(X\) of the image of the polynomial map
\(\Phi:(A_v)_v\mapsto(\bigotimes_v A_v)G\) over \(k\).

\begin{theorem}\label{net:main}
For every field \(F\), \(r\ge3\) and \(q\ge2\), all bipartition flattening ranks of \(H\) are at most the corresponding ranks of \(G\). Nevertheless \(H\notin X\).
This holds for \(G^{\otimes N},H^{\otimes N}\) for each \(N\ge1\), allowing arbitrary local maps on the enlarged vertex spaces.
\end{theorem}

A cut with \(a\) left and \(b\) right vertices on one side has excess crossing edges
\begin{equation}\label{net:cut}
 r(a+b)-2ab-a(r-a)-b(r-b)=(a-b)^2.
\end{equation}
Each crossing edge contributes rank \(q\) and each internal edge rank one. This proves the rank assertion.
For real Hilbert space placements \(x_v\), the Euclidean price of a graph tensor is
\((\log_2q)\sum_{uv\in E(J)}\|x_u-x_v\|\) by \cite[Theorem 1.1, p.~2]{OpenAIEuclidean2026}.
Its value on \(G\) is also at least its value on \(H\). Indeed, each distance is
\(\sqrt{\pi/2}\,\mathbb E|\langle g,x_u-x_v\rangle|\) for a standard Gaussian \(g\) in the finite span of the points.
Integrating the cuts at all thresholds of this scalar projection gives the absolute difference. Apply \eqref{net:cut} before integrating.

Across each cut one can convert the two grouped tensors by matrix rank. The difficulty is to use the same local maps for all cuts, even in a limit. Pair the shores in every possible way. For \(r\ge4\) the resulting tangent spaces intersect in a space too small to contain the tangent of \(X\) at \(H\). For \(r=3\) disjoint supports or two coprime minors give the needed lower bound for \(\dim X\). For unequal shores we exchange two slices and apply a polynomial invariant.

\par\noindent\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=.86cm, every node/.style={font=\small}]
\foreach \i in {1,2,3}{
 \coordinate (L\i) at (0,2.4-.92*\i);
 \coordinate (R\i) at (2.65,2.4-.92*\i);
 \coordinate (U\i) at (6.2,2.4-.92*\i);
 \coordinate (V\i) at (8.85,2.4-.92*\i);
}
\foreach \i in {1,2,3}{\foreach \j in {1,2,3}{
 \ifnum\i=\j\draw[rust,thick,dashed] (L\i)--(R\j);\else\draw[teal,thick] (L\i)--(R\j);\fi}}
\draw[teal,thick] (U1)--(U2)--(U3) to[bend left=56] (U1);
\draw[teal,thick] (V1)--(V2)--(V3) to[bend right=56] (V1);
\foreach \i in {1,2,3}{
 \draw[rust,dotted,very thick] (U\i)--(V\i);
 \foreach \z in {L,R,U,V}{\fill[ink] (\z\i) circle(2.4pt);}
 \node[left=3pt] at (L\i){\(L_{\i}\)};
 \node[right=3pt] at (R\i){\(R_{\i}\)};
 \node[right=3pt,fill=white,inner sep=1pt] at (U\i){\(L_{\i}\)};
 \node[left=3pt,fill=white,inner sep=1pt] at (V\i){\(R_{\i}\)};
}
\node[ink] at (1.32,-.86){\(G\) with a matching};
\node[ink] at (7.53,-.86){\(H\) with the same pairing};
\node[ink,align=center] at (4.42,.58){\(\not\longrightarrow\)\\[-1pt]\footnotesize border};
\end{tikzpicture}

\begin{minipage}{.93\linewidth}\small
The three horizontal pairs are groups. Dashes mark internal edges and dots indicate pairing only. In both graphs every two groups share two wires. Use all six pairings in \eqref{net:common}.
\end{minipage}
\end{minipage}

\section{Intersecting the tangents of the grouped orbits}\label{net:orbits}
Work over \(k\). We first justify the tangent description in arbitrary characteristic. The characteristic-zero stabilizer calculation is due to Bernardi, De Lazzari and Gesmundo \cite[Corollary 3.7, p.~13]{bdg}.
For a simple graph with \(v\ge1\) vertices and \(e\) edges write \(n_i=q^{\deg(i)}\). Its physical orbit is the orbit of \(T_q(J)\) under \(\prod_i\mathrm{GL}_{n_i}(k)\).

\begin{lemma}\label{net:orbit}
The orbit has dimension
\[
 d_J=\sum_i n_i^2-e(q^2-1)-v+1.
\]
At the graph tensor its tangent space is the sum of the images of the separate vertex endomorphisms.
\end{lemma}
\begin{proof}
Split the space of each edge as \(kE_q\oplus W_e\), taking \(W_e\) to be the kernel of the coefficient at \((0,0)\).
This gives a direct sum of tensor spaces indexed by subsets of edges. The image of \(\operatorname{End}(V_i(J))\) acting at \(i\) is the sum of the components supported on subsets of its star. Indeed, matrix units at \(i\) give all pairs of local and opposite labels on its incident edges. This image has dimension \(n_i^2\). The empty subset occurs \(v\) times, each singleton twice, and every larger subset at most once by simplicity. Thus the differential has rank \(d_J\).

For the reverse dimension bound, act on the two ends of each edge by \(g_e\) and \(g_e^{-\mathsf T}\), and scale the vertices by \(\lambda_i\) with \(\prod_i\lambda_i=1\). These operations fix the tensor. Restrict to \(g_e\) with upper left entry one. The resulting family in the stabilizer has dimension \(e(q^2-1)+v-1\). In fact the parametrization is injective, since equality of two nonzero decomposable operators forces corresponding factors to be proportional, the chosen entries then fix the \(g_e\), and the vertex scalars are determined. The fibre dimension theorem gives the asserted upper bound for the orbit.

The orbit is open in its closure by local closedness \cite[Proposition~1.65(b), p.~27]{milne}. Its reduced variety is smooth because the nonempty smooth locus is carried transitively around the orbit. Its tangent dimension therefore equals the orbit dimension, which is at least the rank just computed. Equality identifies the full tangent space.
\end{proof}

For \(\sigma\in S_r\), group \(L_i\) with \(R_{\sigma(i)}\). The two edges between any two groups combine into one edge of dimension \(q^2\). Contracting each internal edge gives a map at the group from a space of dimension \(q^{2(r-1)}\) to a space of that same dimension. All these maps are generically invertible. To see this, project the matched edge to label zero at both ends and pass the other labels through unchanged. The resulting maps are permutation matrices.
Consequently \(X\) is contained in the closure \(Y_\sigma\) of the physical orbit of \(T_{q^2}(K_r)\) in this grouping. Indeed the inverse image of that closed set contains a dense open set of the affine parameter space. The target \(H\) itself is in the orbit, since the two clique edges between each pair of groups form one \(q^2\)-wire.

Let \(T_i\) denote the image of acting at vertex \(i\) by arbitrary endomorphisms on one clique. The endomorphism algebra of a grouped space is the tensor product of its two endomorphism algebras. Thus Lemma~\ref{net:orbit} gives
\[
 T_HY_\sigma=\sum_i T_i\otimes T_{\sigma(i)}.
\]
The variety \(X\) is irreducible as the closure of the image of an affine space. If \(H\in X\), then
\begin{equation}\label{net:common}
 \dim X\le\dim T_H X\le
 \dim\bigcap_{\sigma\in S_r}\left(\sum_i T_i\otimes T_{\sigma(i)}\right).
\end{equation}
For an edge set \(S\) of a clique let \(A(S)\) be the vertices incident to every edge in \(S\), with all vertices allowed for \(S=\varnothing\).
Use the common edge decomposition of the two cliques from Lemma~\ref{net:orbit}. The component indexed by \(S,U\) occurs for \(\sigma\) if and only if
\(\sigma(A(S))\cap A(U)\ne\varnothing\).
It occurs for all \(\sigma\) exactly when
\begin{equation}\label{net:pigeon}
 |A(S)|+|A(U)|>r,
\end{equation}
since otherwise an injection into the complement extends to a permutation. A nonempty set has at most two common endpoints, with equality only for a single edge.

For \(r\ge4\), two nonempty edge sets cannot pass \eqref{net:pigeon}. The surviving components give exactly the tangent of the ungrouped orbit of \(H\). Hence the right side of \eqref{net:common} equals
\[
 d=2r q^{2(r-1)}-r(r-1)(q^2-1)-2r+1.
\]
But for every perfect matching \(M\), pinning its labels to zero shows that \(X\) contains the whole physical orbit of \(T_q(K_{r,r}\setminus M)\). That orbit also has dimension \(d\), by the degrees and edge count.
Two distinct matchings give disjoint orbits. Flattening across the endpoints of an edge deleted in only one matching gives ranks \(q^{2(r-1)}\) and \(q^{2(r-2)}\).
If \(\dim X=d\), both orbits would be dense and locally closed, hence open in \(X\), contradicting irreducibility. Thus \(\dim X>d\). This proves Theorem~\ref{net:main} for \(r\ge4\).

For \(r=3\), precisely nine additional components survive, one edge from each triangle. Their individual dimension is \((q^2-1)^2\). Now \(H\in X\) would force
\begin{equation}\label{net:upper}
 \dim X\le6q^4-6q^2+1+9(q^2-1)^2=15q^4-24q^2+10.
\end{equation}

\section{Two triangles from six sites}\label{net:six}
We contradict \eqref{net:upper} in two cases. We can use the differential of \(\Phi\) at any one point. Indeed a nonzero minor remains nonzero on a dense open set, which meets the inverse image of the smooth locus of \(X\). On that locus differential rank is at most \(\dim X\). This argument works in positive characteristic.

\subsection{Local label equations for \texorpdfstring{\(q\ge3\)}{q at least three}}
The aim is to distinguish a change at one site from every change at the other five sites by looking only at the output. We arrange that each vertex reports the labels it sees. A disagreement on two edges identifies their common vertex.

Use a finite additive group \(D\) of order \(q\) to label the basis, independently of the coefficient field. For \(q\ne4\) take \(D=\Z/q\Z\) and \(\lambda=-1\). For \(q=4\) use the additive group of \(\F_4\) and choose \(\lambda\in\F_4\setminus\{0,1\}\).
Put
\[
 h=|D/(\lambda-1)D|=
 \begin{cases}2& q\text{ even and }q\ne4,\\1&\text{otherwise}.\end{cases}
\]
At \(L_i\) allow the triples satisfying \(\sum_j x_{ij}=0\). At \(R_j\) allow those satisfying
\(\sum_i w_{ij}x_{ij}=0\), where \(w_{jj}=\lambda\) and \(w_{ij}=1\) for \(i\ne j\).
Each vertex has \(q^2\) allowed triples, since all coefficients are units. Label the output basis by these triples, via any bijection with its two wire indices. Define \(A_v:k^{q^3}\to k^{q^2}\) on basis vectors by sending allowed input triples to their own output label and all others to zero.

\begin{lemma}\label{net:extend}
Fix the three input labels at a vertex \(v\). The other five equations admit a simultaneous completion exactly when the three fixed labels sum to zero in \(D/(\lambda-1)D\).
\end{lemma}
\begin{proof}
In the quotient every coefficient is one. Subtracting the sum of the remaining right equations from the sum of the remaining left equations gives necessity.
For sufficiency delete \(v\). The remaining graph is \(K_{2,3}\) with the two shores possibly interchanged. It contains a square with exactly one diagonal edge \(L_iR_i\). For example after deleting \(L_3\) take rows \(1,2\) and columns \(1,3\) of the edge array. Simultaneous permutations of indices and transposition give every case. Attach the fifth vertex by one edge to the square, and set the unused edge to zero. Solve the leaf equation using its unit coefficient.
On the square choose \(x\) on the diagonal edge and solve around the other three edges starting at its left end. Each of the other edges has coefficient one at each end. Its successive values have the form \(b_1-x,b_2+x,b_3-x\). The last right equation is therefore \((\lambda-1)x=b\), with \(b\) fixed. In the quotient that equation is automatic by the same subtraction, since the four other equations hold. Thus \(b\in(\lambda-1)D\) and a solution exists.
\end{proof}

Vary \(A_v\) by the matrix unit taking one input triple \(z\) to one allowed output \(y\). Write \(\delta=z-y\). The derivative is the sum of the output basis vectors that report \(y\) at \(v\) and the true incident triples at all other sites. Each has coefficient one, since the other five reports determine every edge. By Lemma~\ref{net:extend} this derivative is nonzero exactly when the entries of \(\delta\) sum to zero in the quotient. Here \(y\) satisfies that condition even at a right vertex.

Use only \(\delta\) with at least two nonzero entries. The edges whose two reports differ then determine \(v\) uniquely, and the reports recover \(z,y\). Consequently all the selected derivatives have disjoint supports, including across different sites. The number of allowed differences per \(y\) is \(q^3/h\), less one for zero and \(3(q/h-1)\) for single-edge differences. We obtain
\begin{equation}\label{net:lower}
 \dim X\ \ge\ 6q^2\bigl(q^3/h-1-3(q/h-1)\bigr).
\end{equation}
For \(q=3\) this gives \(1080>1009\). For \(h=1,\ q\ge4\) the excess over \eqref{net:upper} is
\(q^3(6q^2-15q-18)+36q^2-10>0\). For \(h=2\) it is
\(q^3(3q^2-15q-9)+36q^2-10>0\) since \(q\ge6\).

\subsection{A characteristic-free binary certificate}\label{net:binary}
At \(q=2\) the upper bound is \(154\). Two coprime minors of order \(160\) suffice over all fields. We specify the point and the selection algorithm in full.

Order the edges by the rows of the \(3\times3\) array, starting at zero. The six local input orders are
\[
 (0,1,2),\ (3,4,5),\ (6,7,8),\ (0,3,6),\ (1,4,7),\ (2,5,8).
\]
Write \(u_i(x)\) for the corresponding three-bit integer, most significant bit first, for \(x\in\{0,1\}^9\). Take the six \(4\times8\) matrices \(A_i\) with row-major binary entries encoded by the following hexadecimal words, most significant bit first.
\begin{center}\small\ttfamily
FA007670 \quad 4B4B7761 \quad 263901BC \quad EB26017E \quad 9804A921 \quad 8F9C5E3C
\end{center}
For \(i=0,\ldots,5\), \(a=0,\ldots,3\), \(b=0,\ldots,7\), the \(4096\times192\) integer Jacobian has entries
\[
 J_{y,32i+8a+b}=\mathbf1_{y_i=a}
 \sum_{\substack{x\in\{0,1\}^9\\u_i(x)=b}}\prod_{j\ne i} A_j[y_j,u_j(x)],
 \qquad y\in\{0,1,2,3\}^6
\]
with \(y\) in lexicographic order. This follows by varying one matrix entry in the sum over edge labels.

Use two initial orders for the zero-based rows and columns. The first is increasing in both. The second takes row \(105-i\bmod 4096\) in position \(i\) and column \(33-j\bmod192\) in position \(j\). Work modulo two to select indices. Scan columns in order. If a column has a one in the remaining rows, swap the first such row with the first remaining row, record that row's original index and the column index, then add the pivot row to each lower row with a one in this column. Remove the pivot row from consideration. Stop at \(160\) pivots.

In the recorded orders, the determinants of the selected submatrices of the \emph{original integer matrix} are
\[
 \begin{gathered}
 42288107833797510799758025607765625,\\
 179204480653109364316066715281.
 \end{gathered}
\]
Their greatest common divisor is one. The computations in this chapter use the Python program
\href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/verify.py}{\texttt{verify.py}}. Run \texttt{python verify.py} with Python~3.9 or later
and assertions enabled. The program constructs the Jacobian and
selects the two minors in the orders specified above.
It uses only integer arithmetic, with fraction-free elimination
for the determinants. At least one minor is nonzero in every characteristic. Hence \(\dim X\ge160\), contradicting \eqref{net:upper}. This proves the remaining one-copy case. Grouping the \(N\) labels of each edge in a tensor power replaces \(q\) by \(q^N\) via a basis permutation at each end, proving Theorem~\ref{net:main} in full.

In fact \(\dim X=160\) at \(q=2\), attaining in every characteristic
the bound of \cite[Corollary~1.3, pp.~3--4]{bdg} over the complex
numbers. Precompose the six local maps with the normalized edge
gauges and vertex scalars of Lemma~\ref{net:orbit}. For each tuple
\(A\) this defines a map from a smooth parameter space of dimension
\(9\cdot3+5=32\) into \(\Phi^{-1}(\Phi(A))\).
Its differential at the identity has rank \(32\) for
generic local maps. Indeed, take all six maps to have coordinate
rows \(000,100,010,001\). At each vertex a vector in the kernel
acts on the right of these rows as a scalar plus the sum of three
single-slot operators. The latter have zero upper left entry by
normalization, also at inverse-transpose ends. The row \(000\)
forces the scalar and all upper right entries to vanish. The
three other rows force the lower left and lower right entries of
the corresponding operators to vanish. Thus the differential
is injective, an open condition. The generic fibre has dimension
at least \(32\) by the same differential bound as above, so
\(\dim X\le192-32=160\).

\paragraph{Why the one-term qualification matters.}
For each matching, \(Y_\sigma\) contains all pure tensors, by applying rank-one maps at the grouped vertices. Such maps belong to the closure of the invertible maps. Hence \(Y_\sigma\) spans the ambient tensor space. For any \(T\in Y_\sigma\) the line \(H+tT\) belongs to the sum of two copies of that cone. Its derivative is \(T\). Thus \(T_H\overline{Y_\sigma+Y_\sigma}\) is the
whole ambient space for each \(\sigma\). Intersecting these
tangent spaces gives no obstruction to two summands. We now
compare the number of summands with the number of extra source
copies.

\section{Two triangles at asymptotic rate one}\label{net:sec:two-triangle-rate}
For \(r=3\) the distinction between equal powers and asymptotic
restriction is sharp. The comparison holds at \emph{every} point
of Strassen's spectrum, including those whose wire distances are
non-Euclidean. The reason is specific to the six sites. A theorem
of Ercan gives a quadratic inequality on their distances, and the
signs required for that inequality are exactly the two shores.

\begin{theorem}\label{net:thm:two-triangle-rate}
Over any field \(F\), let \(q\ge2\),
\(G=T_q(K_{3,3})\) and \(H=T_q(K_3\sqcup K_3)\) on the two shores.
For \(N\ge1\) let \(b_N\) and \(a_N\) be the least numbers of copies
of \(G\) needed to obtain \(H^{\otimes N}\) by border restriction over \(\overline F\)
and by exact restriction over \(F\), respectively. Then
\[
 N<b_N\le a_N,\qquad
 \lim_{N\to\infty}\frac{b_N}{N}
 =\lim_{N\to\infty}\frac{a_N}{N}=1 .
\]
At equal powers the least
number \(h_N\) of exact restrictions of \(G^{\otimes N}\) whose
sum is \(H^{\otimes N}\) satisfies
\[
 h_N\ge2\quad\text{for every }N,\qquad
 \lim_{N\to\infty} h_N^{1/N}=1 .
\]
\end{theorem}

\paragraph{Proof outline.}
The equal-power obstruction is local at the target. For asymptotic
restriction we must instead compare all spectral points.
Negative type compares the two products of wires, and connectivity
lets the source itself supply a subexponential diagonal.

\begin{proof}
The cut isolating \(L_1,R_1\) has rank \(q^4\) on both tensors.
Rank upper bounds are closed, so fewer than \(N\) copies cannot
suffice even for border restriction. Theorem~\ref{net:main} excludes
equality and gives \(h_N\ge2\).

A spectral point \(\varphi\) assigns a nonnegative real number to
each six-party tensor over \(F\). It preserves zero and the unit,
adds on direct sums, multiplies on tensor products grouped by party
and is monotone under restriction. Its value on any nonzero tensor is
at least one, since local functionals can extract the scalar one.
Write \(d(u,v)=\log_2\varphi(E_{uv}(2))\), where \(E_{uv}(2)\)
is a binary wire with trivial factors at the other sites, and put
\(d(u,u)=0\). For any graph \(J\) on the six sites,
\[
 \log_2\varphi(T_q(J))
   =(\log_2 q)\sum_{uv\in E(J)}d(u,v).
\]
Indeed, compare \(n\) copies of the \(q\)-wire with
\(\lfloor n\log_2 q\rfloor\) and \(\lceil n\log_2 q\rceil\)
binary wires by coordinate projections, and divide log values by \(n\).

By OpenAI's spectral geometry theorem
\cite[\S2.2, pp.~7--9, and Theorem~4.3, p.~21]{OpenAIEuclidean2026},
after sites at distance zero are identified these are distances in a
\(\operatorname{CAT}(0)\) space. Such spaces satisfy Ptolemy's inequality
\cite[abstract]{fls-ptolemy}.
As Zhou notes \cite[Lemma~2.48, p.~46]{HuanyiZhouSpectral2026}, Ercan's
six-point theorem \cite[Theorem~9.1, p.~13]{ercan} therefore gives
\[
  \sum_{u,v} c_uc_vd(u,v)\le0
  \qquad\text{whenever}\quad \sum_u c_u=0,\quad c_u\in\mathbb R .
\]
For coincident sites one adds their coefficients before applying
the inequality. Take \(c=1\) on the left and \(c=-1\) on the right.
The sum is twice the total length of the two triangles less twice
the total length of the nine cross edges. Thus
\(\varphi(H)\le\varphi(G)\) for every spectral point over \(F\).
Compare Tomar \cite[Theorems~8.6 and~8.18, pp.~25 and~35]{TomarPrices},
where negative type is used in bounding the rank of one graph
tensor. Here the signed test compares two labelled graphs at
the same spectral point.

Strassen's duality theorem
\cite[Corollary~2.6, pp.~114--115]{Strassen1988Original}, in the tensor formulation
of \cite[Definition~2.11 and Theorem~2.15, pp.~23--25]{HuanyiZhouSpectral2026},
gives positive integers \(s_N\) with \(\log_2 s_N=o(N)\) such that
\(H^{\otimes N}\) is an exact restriction over \(F\) of the direct
sum of \(s_N\) copies of \(G^{\otimes N}\). Restricting the local
maps to their separate input blocks gives an ordinary sum of \(s_N\)
restrictions, so \(h_N\le s_N\).

To supply the block index from the source, retain a spanning tree
in \(\lceil\log_q h_N\rceil\) extra copies of \(G\), fixing every
other edge to label zero at both ends. Combine the labels of each
tree edge into one string. At each vertex send a tuple of identical
incident strings to their common label if it is among the first
\(h_N\) labels, and send every other tuple to zero. Connectivity
gives exactly \(\sum_{j=1}^{h_N} e_j^{\otimes6}\), each coefficient
one. Tensoring with this diagonal supplies the direct sum, and
concatenating the local maps of the \(h_N\) terms realizes the desired
restriction. Hence \(a_N\le N+\lceil\log_q h_N\rceil\).
Conversely, expanding each extra source copy in its \(q^9\) edge
assignments gives \(h_N\le q^{9(a_N-N)}\).
\end{proof}

\paragraph{Comparison with paths.}
Routing the \(6N\) target wires along edge-disjoint paths requires
at least \(12N\) source wires, since every path between vertices on
one shore has length at least two. This costs at least \(4N/3\)
copies of \(G\). For \(3\mid N\) route \(N/3\) wires of each target
pair through each of the three opposite vertices. Every source edge
then carries \(2N/3\) wires for each shore. Thus \(4/3\) is the
optimal asymptotic number of source copies per target for this
routing model. General local linear maps achieve the smaller
limiting cost one.

For comparison, orient the six demand edges arbitrarily and ask
each tail to send an independent message to its head in a classical
undirected network. The demand graph has matching number two, so
the theorem of Cai and Chen \cite[\S II, Theorem~1, pp.~1--2]{cai-chen}
gives the same capacity region as fractional routing in their
zero-error model. There each transmission can depend only on local
messages and earlier transmissions. Tensor restriction instead
contracts a product of local matrices against all edge assignments.

\subsection{The cost of forbidding cancellation}
To reach rate one for the two triangles, some zero entries of the
target must arise by cancellation. Expand a sum of
restrictions in the standard edge bases. Each entry is a sum over
the choice of a term and of all the source edge labels. With
nonnegative real local matrices, every summand at every zero entry
of the target vanishes. For this notion of nonnegativity in tensor
networks, see \cite[Definition~13(ii), pp.~17--18]{knc}
with trivial symmetry group.

\begin{proposition}\label{net:prop:clique-support}
Let \(r\ge3\), \(s\in\{r-1,r\}\), \(q\ge2\) and \(M,N\ge1\).
Over any field, suppose a sum of \(h\) exact restrictions of
\(T_q(K_{r,s})^{\otimes M}\) equals
\(T_q(K_r\sqcup K_s)^{\otimes N}\), and every summand in the
edge expansion vanishes separately at each zero entry of the target. Then
\[
 h\,q^{(r+s-2)(M-N)}
 \ \ge\ q^{\binom{r-1}{2}N/s}.
\]
For the two triangles, one nonnegative restriction requires
\(M\ge13N/12\), and at equal powers at least \(q^{N/3}\)
nonnegative terms are necessary.
The same bounds hold for entrywise real limits of sums with the
given numbers of copies and terms and nonnegative local matrices.
\end{proposition}
\paragraph{Proof outline.}
At a cut, agreeing source data can be spliced. In the absence of
cancellation this forces agreement of the target labels across
that cut. Choose cuts that jointly see every source edge but miss
an entire subgraph of the target.
\begin{proof}
Choose for each assignment of target edge labels one witness,
consisting of a term and source edge labels giving a nonzero product
of local entries. The target entry is one, so a witness exists.
Regard each edge label as a word of length \(M\) or \(N\) in
the appropriate graph.

On any cut, the term and its crossing source words determine the
crossing target words among these witnesses. Indeed, if two
witnesses agree on this source data, use the local entries of the
first on one side and of the second on the other. The crossing
source words match, so the resulting product is nonzero.
Disagreement on a crossing target word would give a nonzero
summand at a zero entry.

Take the \(s\) cuts isolating \(L_1,R_j\), one for each \(j\).
Each cuts \(c=r+s-2\) edges in either graph. Hide the
\(d=\binom{r-1}{2}\) target edges among \(L_2,\ldots,L_r\), and
write \(z\) for the words on all other target edges. For cut \(j\)
and a list \(w\) of its \(c\) crossing target words, let \(n_j(w)\)
count distinct lists of the term and crossing source words in
witnesses giving \(w\). The preceding observation gives
\(\sum_w n_j(w)\le hq^{cM}\).
No hidden edge crosses any chosen cut. Hence for uniform \(z\)
the crossing list \(w_j(z)\) is uniform and
\[
 \mathbb E_z n_j(w_j(z))\le h q^{c(M-N)}.
\]

Together the cuts see every source edge. An edge at \(L_i\) with
\(i\ne1\) crosses the cut indexed by its right endpoint, and an edge
at \(L_1\) crosses any cut indexed by a different right endpoint.
Thus the \(s\) source lists recover the term and all source words.
These determine the whole target assignment by the same splicing
argument on singleton cuts. For fixed \(z\) the \(q^{dN}\) choices
of hidden words therefore give distinct tuples of lists. It follows
that
\[
 q^{dN}\le\prod_{j=1}^s n_j(w_j(z)).
\]
Take the \(s\)-th root, bound by the arithmetic mean, and average
over \(z\).

For the assertion about limits, each individual product of local
entries lies between zero and the corresponding entry of the sum.
There are finitely many products, so along a subsequence they all
converge. Choose witnesses with positive limiting products.
Splicing two witnesses in both complementary ways preserves the
product of their two contributions, since it merely interchanges
local factors. Both spliced products therefore have positive limits.
This proves the same determination on each cut and the counting
argument applies unchanged.
\end{proof}

The argument gives no polynomial bound on \(h_N\). Nor does it
determine the optimal rate for nonnegative maps, which lies
between \(13/12\) and \(4/3\). The spectral argument used
six sites and equal shore sizes. For unequal shores the two
signs have different multiplicities, so the coefficient vector
used above no longer has zero sum.

\section{Deleting one right vertex}\label{net:unequal}
For \(s=r-1\), the left spaces already have the target dimension. This gives another obstruction. Slice the right side in four ways and take products of opposite slices. Exchanging a single right input changes such a product by conjugated permutations at the left vertices. An invariant detects the failure of this identity at the target.

\begin{theorem}\label{net:unbalanced}
For \(r\ge3\), \(s=r-1\), \(q\ge2\) and every field, \(T_q(K_r\sqcup K_s)\) satisfies all cut and Euclidean price inequalities for restriction from \(T_q(K_{r,s})\), but is outside its border restriction image at every equal tensor power.
\end{theorem}

We use the following form of the semistability test of Christandl, Lysikov and Zuiddam \cite[Lemma 23 and Appendix A]{clz}. We give the argument for any number of vertices to specify its use in positive characteristic.

\begin{lemma}\label{net:semistable}
Over an algebraically closed field, the tensor \(T_b(K_r)\), \(b\ge2\), has a nonzero value under some homogeneous polynomial of positive degree invariant under the product of the special linear groups of its vertex spaces.
\end{lemma}
\begin{proof}
Suppose every such polynomial vanishes. The tensor is unstable for the product of special linear groups, since a polynomial invariant decomposes into invariant homogeneous parts. For a nonzero vector take the minimum weight
occurring in it, relative to a one-parameter subgroup, and
maximize the ratio of this minimum to the length of a nontrivial
subgroup. By Kempf's optimal subgroup theorem
\cite[Lemma~4 and Theorem~6, pp.~5--8]{kempf}, the indivisible optimal one-parameter subgroups determine the same parabolic subgroup. Take the invariant length given by the sum of squares of all diagonal weights under a square root. Conjugation by a stabilizer element preserves optimality. Consequently the stabilizer preserves the weight flags of an optimal subgroup. Indeed, the parabolic is the product of the groups preserving those flags, as seen by writing the conjugation action in weight bases, and a flag is recovered from its stabilizer by taking
its invariant subspaces. In a basis adapted to the flag the
diagonal torus forces such a subspace to be coordinate, and the
permitted elementary matrices force it to be an initial union
of whole blocks. At least one flag is nontrivial, since scalar one-parameter subgroups of a special linear group are trivial.

But on each edge the action of \(\mathrm{SL}_b\) by \(g,g^{-\mathsf T}\) fixes the wire and induces determinant-one operators at its endpoints. At each vertex these independent actions are irreducible. The linear span of the elementary unipotents and their products contains all matrix units, by subtracting the identity and multiplying opposite off-diagonal units. Tensoring these spans gives the full endomorphism algebra. No proper nonzero subspace can be preserved, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{net:unbalanced}]
The crossing excess is now \((a-b)(a-b-1)\), nonnegative for integers. The price comparison follows as in \eqref{net:cut}.
Choose two right vertices. At their ends of the edge joining them in the target take coordinate covectors indexed by \(a,b\in\{0,1\}\), respectively. Use coordinate zero at all other right edge ends. Denote the resulting four left tensors of any proposed output \(Z\) by \(Z_{ab}\).
For the target they are \(\mathbf1_{a=b}M\), with \(M=T_q(K_r)\).

Write \(m=q^s\). Each left map \(g_i\) is square of order \(m\), and we may first work on the dense open set where all are invertible. Contracting a right output against a covector selects a tensor on the \(r\) edges incident there. Thus for an exact image
\[
 Z_{ab}=(\bigotimes_i g_i)
  \bigl(U_a\boxtimes V_b\boxtimes W\bigr).
\]
Here \(U_a,V_b\in(k^q)^{\otimes r}\), \(W\) is the product of the remaining right tensors (one if none), and \(\boxtimes\) regroups equal left vertices. At each left vertex let \(P_i\) swap the two \(V\)-slots between copies and fix the other slots. Then
\[
 Z_{01}\boxtimes Z_{10}
 =\left(\bigotimes_i (g_i\otimes g_i)P_i(g_i\otimes g_i)^{-1}\right)
   (Z_{00}\boxtimes Z_{11}).
\]
Each operator squares to the identity, so its determinant has square one. Let \(f\) be the invariant from Lemma~\ref{net:semistable} for \(M\boxtimes M=T_{q^2}(K_r)\), with the corresponding regrouping of bases. Write each operator as \(\xi g\) with determinant-one \(g\), choosing an \(m^2\)-th root \(\xi\) of its determinant in \(k\). Then \(\xi^{2m^2}=1\). Hence for \(D=2m^2\) we have
\[
 f(Z_{01}\boxtimes Z_{10})^D=f(Z_{00}\boxtimes Z_{11})^D .
\]
This polynomial identity holds on the closure by density. Its left side vanishes at the target and its right side does not. Replacing \(q\) by \(q^N\) proves the assertion for powers.
\end{proof}

Only the doubled clique requires a nonvanishing invariant. No assertion about products of arbitrary semistable tensors is needed.

\paragraph{Two summands on five vertices.}
For \(K_{3,2}\) with \(q=2\), exactly two restrictions suffice in a sum over any field. For the upper bound in arbitrary dimension let \(J^{ij}=E_{ij}-E_{ji}\) for \(i<j\), using matrix units. The integer identity
\[
 \delta_{xy}\delta_{uv}=\delta_{xv}\delta_{yu}
      +\sum_{i<j}J^{ij}_{xu}J^{ij}_{yv}
\]
follows by expanding the two nonzero entries of each \(J^{ij}\).
Use left input pairs \((a_i,b_i)\), \(i=0,1,2\), with the two right vertices seeing the \(a\)- and \(b\)-triples. Label the left outputs \((X,x),(X',Z),(y,Z')\) and right outputs \(u,v\). In the first term keep all left pairs and use right entries
\(\delta_{a_0a_1}\delta_{u a_2}\) and \(\delta_{b_1b_2}\delta_{v b_0}\).
For each \(J=J^{ij}\) swap all left pairs and use right entries
\(\delta_{a_1a_2}J_{a_0u}\) and \(\delta_{b_0b_1}J_{b_2v}\).
The common factor is \(\delta_{XX'}\delta_{ZZ'}\), so the identity supplies the target in \(1+\binom q2\) terms. Theorem~\ref{net:unbalanced} excludes even one border term. For \(q=2^N\), powering the binary construction gives \(q\) terms.

\section{What happens when vertices are merged}\label{net:routing}
Return to equal shores. A partition of the labels gives grouped tensors by allowing a single linear map on the product of the spaces in each group. The following routing argument is a special case of the two-commodity setting of Hu, discussed by Itai \cite[pp.~596--598]{itai}. We give the maps and counts explicitly.

\begin{proposition}\label{net:group}
For every \(r,q\ge2\) over every field, the grouped \(H\) is an exact restriction of the grouped \(G\) for every partition into at most three groups. With at most four groups the same holds after squaring both tensors.
\end{proposition}
\begin{proof}
Let \(a_i,b_i\) count left and right labels in group \(i\). Put \(c_i=a_i-b_i\), so \(\sum_i c_i=0\). Between \(i\) and \(j\) there are \(a_ib_j+a_jb_i\) source wires and \(a_ia_j+b_ib_j\) target wires. The target minus the source is \(c_ic_j\). After matching as many as possible directly, same-sign pairs need wires and opposite-sign pairs have capacity.

A route through a third group uses the functional \(\sum_a e_a^*\otimes e_a^*\) there, leaving \(E_q\) at the ends. Project unused wires to label zero at both ends. For each internal source edge use \(e_0^*\otimes e_0^*\), and tensor the local output with all internal target wires. The product of these maps, with endpoint factors permuted into order, has coefficient one on each target assignment. In particular there is no factor \(q\) to divide out.

If all \(c_i\) vanish we are done. If one sign occurs only once, route all demands through its group. Writing \(P\) for the total positive imbalance, a group of the opposite sign of magnitude \(a\) uses \(a(P-a)\le aP\). This covers at most three groups and all but one sign pattern for four.

In the last case write the imbalances as \(a,b,-c,-d\), reversing signs and ordering so that \(0<a\le c\le d\le b\) and \(a+b=c+d\). Split demand \(ab\) via the opposite groups in amounts \(x,ab-x\) and demand \(cd\) via the first two in amounts \(y,cd-y\), where
\(x=ac-a^2/2\), \(y=a^2/2\). These are nonnegative and the loads on the four bundles are
\[
 \begin{aligned}
 x+y&=ac, & ab-x+y&=ad,\\
 x+cd-y&=bc-(c-a)^2, & ab-x+cd-y&=bd-(d-a)^2.
 \end{aligned}
\]
Doubling makes all counts integral. The halves concern wire counts only and impose no field restriction.
\end{proof}

\section{Sums with a deleted matching}\label{net:matchsum}
Index both shores from zero in this section. For \(K_{3,3}\) a direct routing gives a sum of \(q^2\) restrictions. Fix the two target labels on \(L_0L_2\) and \(R_0R_2\) and sum over them. Route \(L_0L_1,L_1L_2\) via \(R_0,R_2\), respectively, and \(R_0R_1,R_1R_2\) via \(L_2,L_0\). These four paths are edge-disjoint. Prepare the fixed labels at their endpoints and use the maps of Proposition~\ref{net:group}.

A different question arises if each term must discard a perfect matching and only permute the remaining slots locally. For binary wires use
\(\epsilon=e_0\otimes e_1-e_1\otimes e_0\), obtained from \(E_2\) by an invertible map at one end. Orient clique edges in increasing order and bipartite edges from left to right. Write \(H^\epsilon\) for the two alternating cliques and let \(J_\tau\) be the alternating graph tensor with edges \(L_iR_{\tau(i)}\) removed.

\begin{proposition}\label{net:match}
In any expression \(H^\epsilon=\sum_{\tau,\pi} c_{\tau,\pi}\,\pi J_\tau\) over any field, with \(\pi\) a product of local slot permutations,
\[
 \sum_\pi c_{\tau,\pi}=(-1)^{\binom r2}\operatorname{sgn}(\tau).
\]
In particular every one of the \(r!\) matchings is compulsory. For \(r=3\) such an identity exists with eighteen terms, or thirteen if local linear combinations of permutations are allowed.
\end{proposition}
\begin{proof}
At each site map a string of \(r-1\) bits of weight \(w\) to \(z_0^{r-1-w}z_1^w\), with separate variables for each site. This linear map forgets slot order without averaging. Fix \(\sigma\in S_r\) and extract weights \(i\) at \(L_i\) and \(\sigma^{-1}(j)\) at \(R_j\). Write the left endpoint bits as a matrix with columns ordered by \(\sigma\), filling each deleted edge by zero. Its row sums must be \(i\) and column sums \(r-1-j\) in the reordered positions \(j\). The unique matrix is \(\mathbf1_{i>j}\), since row zero vanishes, column zero is then forced, and deletion of both gives the smaller problem. Thus \(\sigma^{-1}\tau(i)\ge i\) for every \(i\), forcing equality throughout. The surviving coefficient is \((-1)^{\binom r2}\). On the target, the alternating products on each shore are Vandermonde determinants, with coefficients \(1\) and \(\operatorname{sgn}(\sigma)\) at the indicated weights. This proves the formula. Expanding local linear combinations gives the same constraint.

Here is a full tensor identity for \(r=3\). At each vertex order the two slots by the other labels of its own shore. In \(J_\tau\) the edge \(L_iR_{\tau(j)}\) uses slot \(j\) on the left and slot \(\tau(i)\) on the right. Let \(S_i\) swap slots at site \(i\) in the order \(L_0,L_1,L_2,R_0,R_1,R_2\), and put \(P(M)=\prod_{i:\,\text{bit }i\text{ of }M=1}S_i\) for a mask \(M\), with bit zero least significant. Then \(H^\epsilon\) is the sum of the following operators applied to their respective \(J_\tau\).
\[
\begin{array}{c|l}
 \tau&\text{operator}\\\hline
 012&-S_1S_2(I-S_3)-S_0S_3+S_2S_3S_5(S_0-I)\\
 021&I\\
 102&S_0(I-S_3)+S_3\\
 120&-S_0S_4(I-S_1)-S_1S_4-S_1S_2S_5(I-S_4)\\
 201&-I\\
 210&P(22)+P(33)-P(55)
\end{array}
\]
To verify, choose one bit at the first end of each of the six oriented edges. Put its complement at the other end and add \((-1)^{\text{sum of first bits}}\) at the resulting coordinate. Applying the table and summing gives the target in all \(4096\) coordinates over the integers. This finite expansion is included in \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/verify.py}{\texttt{verify.py}}. There are thirteen products of local maps and eighteen signed permutations after expansion.
\end{proof}

\section{The binary four-cycle}\label{net:cycle}
For \(r=q=2\), label the vertices cyclically so the shores are \(1,3\) and \(2,4\). Then \(G\) is the binary cycle and the target consists of the two crossed pairs
\[
 P=\sum_{a,b\in\{0,1\}} e_a\otimes e_b\otimes e_a\otimes e_b.
\]
The complex obstruction is due to Akibue and Murao
\cite[Theorem~4 and Lemma~3, pp.~12--13]{AMswap}.
Group adjacent input and output pairs. The crossed tensor is
the swap, and the two columns of the square are the two
factors of operator Schmidt rank at most two in their
equation~(58). Meignant, Grosshans and Markham
\cite[Fig.~3 and (12)--(17), pp.~4--5]{MGMcross} formulate
the contraction directly. Meignant \cite[Fig.~3.2, p.~51]{MeignantThesis}
routes the square of the tensor. We give an exact obstruction
over arbitrary fields and distinguish it from its border version.

We use the sextic of Luque and Thibon \cite[eqs.~(12)--(14), p.~2]{lt}. Bernardi, De Lazzari and Gesmundo identify the complex cycle hypersurface in \cite[Theorem 5.3, pp.~23--24]{bdg}. Its value at \(P\) makes characteristic two exceptional. We determine what vanishing means there by a direct degeneration.

\begin{theorem}\label{net:small}
Over every field \(P\) is not an exact restriction of the binary cycle. It is a border restriction if and only if the characteristic is two, in which case there is a degeneration over \(F((t))\). In every characteristic the tensor squares admit an exact restriction.
\end{theorem}
\begin{proof}
Cycle restrictions have coordinates \(t_{abcd}=\tr(A_aB_bC_cD_d)\), where each pair of \(2\times2\) matrices gives a local map by using the incoming and outgoing edge labels as row and column. For a tensor \(T\) put \(M_T(x,z)_{bd}=\sum_{a,c}t_{abcd}x_a z_c\). Define \(K_T\) and \(I(T)\) by
\[
 \det M_T(x,z)=(x_0^2,x_0x_1,x_1^2)K_T
 (z_0^2,z_0z_1,z_1^2)^{\mathsf T},\qquad I(T)=\det K_T.
\]
All coefficients are obtained by multiplication and addition with signs.

First suppose \(P\) is an exact restriction and extend to \(k\). The two slices \(A_0,A_1\) are independent since the flattening of \(P\) at vertex one has rank two. The binary determinant of their pencil has a projective zero, even if it is identically zero. Thus some nonzero \(\alpha\) gives \(A(\alpha)=uv^{\mathsf T}\) of rank one. Write
\(R_{b,:}=v^{\mathsf T}B_b\) and \(S_{:,d}=D_du\).
Then
\[
 R C(z)S=M_P(\alpha,z)=(\alpha_0 z_0+\alpha_1 z_1)I_2 .
\]
Some \(z\) makes this invertible. Hence \(R,S\) are invertible and both \(C\)-slices lie in a line, contradicting the rank-two flattening at vertex three.

For border restriction, generic \(A,C\) each span a pencil with two distinct singular members over \(k\). This is a nonempty open condition in every characteristic, as shown by the diagonal pencil. Use those rank-one members as the slices. At each pair of coordinate vectors \(e_i,e_j\), \(M_T(e_i,e_j)\) has rank at most one by the same contraction with the rank-one \(C_j\). Hence the four corners of \(K_T\) vanish and \(I(T)=0\). Changing the two pencil bases acts by invertible symmetric squares, so vanishing is independent of those choices. By density it holds on the entire image closure. But
\[
 K_P=\operatorname{diag}(1,2,1),\qquad I(P)=2.
\]

In characteristic two take \(E=\operatorname{diag}(0,1)\), let \(S\) now denote the matrix exchanging the two basis vectors, and choose
\[
 (A_0,A_1)=(I_2,tE),\quad(B_0,B_1)=(I_2,S),\quad
 (C_0,C_1)=(tE,I_2),\quad(D_0,D_1)=(I_2,S).
\]
Since \(ESE=0\) and \(\tr E=1\), the coordinate over the integers equals
\[
 2\mathbf1_{\{a=0,c=1\}}\mathbf1_{b=d}
 +t\mathbf1_{a=c}\mathbf1_{b=d}+t^2\mathbf1_{(a,b,c,d)=(1,0,0,0)} .
\]
Reducing and multiplying one map by \(t^{-1}\) gives \(P+t e_1\otimes e_0\otimes e_0\otimes e_0\). Specialization at zero gives the required degeneration. The exact square follows from Proposition~\ref{net:group} with four singleton groups.
\end{proof}

All adjacent two-vertex flattenings are invertible at \(P\), hence also on the generic fibre of this degeneration. For either partition into adjacent pairs the grouped maps are square of order four and their product, up to permutations and transpose, is the flattening. Thus, over the algebraic closure in characteristic two, even requiring all these grouped maps to be invertible does not make the restriction image relatively closed in the open set of invertible adjacent flattenings.

\begin{proposition}\label{net:sextic}
Over every algebraically closed field the binary cycle image closure is the irreducible sextic \(I=0\).
\end{proposition}
\begin{proof}
We first rule out a quadratic factor, then give a dimension certificate.
The polynomial \(I\) is invariant under \(\mathrm{SL}_2^4\). On the first and third factors use \(\det(\mathrm{Sym}^2 g)=(\det g)^3\), and on the other two use left and right multiplication in \(M_T\). The connected group preserves each irreducible factor up to scalar because it acts on a finite set of factor lines. Each scalar character is trivial, as the elementary additive subgroups generate and have only constant invertible regular functions.

Index the coordinates by \(8a+4b+2c+d\). For any invariant, each monomial has weight zero under the four diagonal tori, so its degree is even. A proper factorization of the homogeneous sextic would therefore give an invariant quadratic. Its possible monomials are exactly \(t_i t_{15-i}\), \(0\le i<8\). Take \(t_i=1\) for \(i\in\{0,3,5,9,14\}\)
and zero otherwise. The support contains no complementary
pair, so every such quadratic vanishes. But direct expansion gives
\[
 K_T=\begin{pmatrix}1&0&0\\0&0&-1\\0&-1&0\end{pmatrix},
 \qquad I(T)=-1.
\]
This rules out a quadratic factor in every characteristic.

For the dimension use the following pairs of slices, each listed consecutively in row order,
\[
 00011111,\qquad11001011,\qquad11101100,\qquad01000010.
\]
Rows of the Jacobian are in tensor coordinate order and columns in the displayed parameter order, from zero. An entry is the trace of the product with the indicated slice replaced by the corresponding matrix unit, or zero when that slice is absent. The minor on the following rows and columns in order has integer determinant \(-1\), as computed in \href{https://github.com/KokunoYumeto/geometric-complexity-theory-workbench/blob/7e77b692f14d7800caf72be7873999f0d1f0abd4/code/clique-circuits/verify.py}{\texttt{verify.py}}.
\[
 \begin{aligned}
 R&=(1,5,2,6,9,13,10,14,8,12,4,0,11,15,7),\\
 C&=(0,1,2,3,4,5,6,7,8,9,10,11,17,19,29).
 \end{aligned}
\]
The image closure has dimension at least fifteen. Its containment in the irreducible hypersurface of dimension fifteen gives equality.
\end{proof}

\clearpage
\def\chaptermarktext{X\qquad Affine determinants and tangent Hessians}
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\thebookpart.\arabic{section}}
\renewcommand{\theHsection}{v10.\arabic{section}}
\renewcommand{\theequation}{\thebookpart.\arabic{equation}}
\renewcommand{\theHequation}{v10.\arabic{equation}}
\phantomsection
\addcontentsline{toc}{part}{X\quad Affine determinants and tangent Hessians}
\refstepcounter{bookpart}\label{chapter-10}
\thispagestyle{plain}
{\noindent\large\bfseries\color{teal}Chapter X\par\smallskip
\noindent\LARGE\bfseries\color{ink}Affine determinants and tangent Hessians\par}
\medskip
{\small\noindent Let a nonzero homogeneous form of degree \(m\ge2\) be an
affine determinant of order \(n>m\). Over every field its
Hessian at a zero has rank at most \(2n-2\). At a smooth zero
the tangent restriction has rank at most \(2n-4\). By deforming
an arrowhead along a path we obtain exact determinantal complexity
at least \(\lceil m^2/2\rceil+1\) for the permanent for \(m\ge3\)
and at least \(\lceil m(m+1)/4\rceil+1\) for its symmetric
restriction for \(m\ge4\), in every characteristic other than two.
For \(r=m-1\ge9\) in characteristic zero, an affine-subspace
argument gives border lower bounds \(\lceil(6r^2-r+3)/9\rceil\)
and \(\lceil(r^2+1)/3\rceil\), respectively.
For \(j\ge1\) the complex permanent of order \(36j\) admits
an affine restriction to a smooth projective hypersurface of
degree \(4j\) in \((3j+1)^2\) variables. Its border determinantal
order is at least \((4j-1)(9j^2+6j)/(4\mathrm e)+1/2\).
The coefficient construction also gives bounds for Pfaffians
and for permanents in odd characteristic.\par}
\medskip
\section{Tangent curvature and the size of a determinant}
Chapter~I, Theorem~\ref{thm:determinantal-orbit-lower-bound},
transfers asymptotic circuit lower bounds to determinants.
What obstruction applies to one specified order over a given
field, before any asymptotic threshold?
The Hessian test of Mignon and Ressayre compares a polynomial at a
zero with a determinant at a singular matrix. The order of an affine
determinant may exceed the degree of the polynomial it represents.
In this case its constant matrix must be nonzero. We show that
this fact removes two dimensions from the Hessian bound, even in
characteristics dividing the degree or its predecessor.

For a field \(k\) and a vector space \(V=k^D\), write
\[
 f(x)=\det A(x),\qquad A(x)=A_0+L(x),\qquad
 L:V\longrightarrow\Mat_n(k)\text{ linear}.
\]
We require a polynomial identity, including over finite fields.
The least possible \(n\) is \(\dc_k(f)\), the determinantal
complexity of \(f\) \cite[Definition~1.1, p.~2]{MignonRessayre2004AuthorRead}.
We use the bilinear Hessian \(H_f(y)(u,v)=\partial_u\partial_v f(y)\).
The tangent space at a smooth zero \(y\) is \(T_y=\ker df_y\).

\begin{theorem}\label{thm:hessian-extra-one}
Let \(f\ne0\) be homogeneous of degree \(m\ge2\), represented
as above with \(n>m\). For every extension of the ground field
and every zero \(y\) over that extension,
\[
 \rank H_f(y)\le2n-2.
 \qquad
 \text{If }df_y\ne0,\quad
 \rank\big(H_f(y)|_{T_y\times T_y}\big)\le2n-4.
\]
Both bounds are sharp. When \(n=m\) the corresponding sharp bounds
are \(2n\) and \(2n-2\).
\end{theorem}

\begin{corollary}\label{cor:hessian-rank-dc}
If the Hessian at a zero of a nonzero homogeneous form of degree
\(m\ge2\) has rank \(r>2m\), then \(\dc_k(f)\ge\lceil r/2\rceil+1\).
\end{corollary}
\begin{proof}
The determinant has Hessian rank at most \(2n\) at any zero
\cite[Proposition~3.2 and Theorem~2, p.~10]{MignonRessayre2004AuthorRead}.
Lemma~\ref{lem:hessian-det-radical} gives the field-independent
calculation. Thus \(n>m\), and Theorem~\ref{thm:hessian-extra-one}
applies.
\end{proof}

Let \(\per_m\) be the sum over permutations of the products of the
corresponding matrix entries. For \(\sper_m\) take the same
polynomial on symmetric matrices with independent upper-triangular
coordinates. The representing determinant need not be symmetric.

\begin{theorem}\label{thm:allodd}
Over every field of characteristic different from two,
\[
 \begin{aligned}
 \dc_k(\per_m)&\ge\left\lceil\frac{m^2}{2}\right\rceil+1
 &&(m\ge3),\\
 \dc_k(\sper_m)&\ge\left\lceil\frac{m(m+1)}4\right\rceil+1
 &&(m\ge4).
 \end{aligned}
\]
\end{theorem}

The first inequality over \(\C\) appears in
the PEqualNP formalization~\cite[L015]{PEqualNPFleetMRPlusOne2026}. Mignon and Ressayre
provide the full-rank witnesses in characteristic zero and
the quadratic case of the local bound. In small characteristic
the factorials at their witnesses can vanish. Our replacement
uses the arrowhead family of Cai, Chen and Li at the zero chosen
by Bedi and Suagee. We compute its full Hessian and then perturb
the peripheral block along a tree. The missing tangent directions
are measured by a reduced weighted Laplacian. This calculation
works over a formal extension, so no lower bound on field size
enters. In characteristic two the permanent is the determinant.

The bounds in Theorem~\ref{thm:allodd} concern exact representations
at specified sizes. Sheshadri gives an asymptotically stronger
cubic bound for each fixed odd prime \(p\), starting at
\(128(5p+38)\) \cite[Theorem~1.1]{SheshadriOdd2026}. In Section~\ref{sec:dc-smooth}
we use the adjugate scheme of OpenAI
\cite[Sections~4--6]{OpenAICubicDet2026} and Sheshadri
\cite[Appendix~B]{SheshadriOdd2026} to obtain a larger smooth
section. The characteristic-zero construction also uses a
smaller permanent to select a coefficient. Stronger asymptotic
bounds follow uniformly from arithmetic circuit lower
bounds. Section~\ref{sec:finite-asymptotic-dc} gives the reduction. Sections~\ref{sec:hessian-comparison}--\ref{sec:positive-cover} compare the
finite estimates with affine-space methods. In Section~\ref{sec:positive-cover} we
vary an entire peripheral square subject to one equation, then
free the first row as well in the ordinary case. A change of
coordinates turns the second and third coefficients simultaneously
into weighted power sums. The cost of the new coordinates is
controlled by counting which blocks of the stabilizer algebra
can have weight zero.
The tangent proof uses the homogeneity of the represented polynomial
itself and does not give the same additional unit for a limit of
inhomogeneous determinants.

\paragraph{How the rank is lost.}
At a smooth zero the ambient tangent pairing of a determinant has
\(n-1\) hyperbolic pairs. If all but at most one dimension of rank
survive restriction, the image of the tangent space in these pairs
is nondegenerate. Its radial vector must then map to zero.
This forces the constant matrix to annihilate both kernels.
Along each formal tangent arc the same statement holds. Its
derivative removes at least one left and one right direction,
a contradiction. We give also a homogenized proof, which
identifies exactly where divisions by \(m-1\) and \(n-1\)
would otherwise enter.

\paragraph{Nearest comparisons.}
The singular-locus theorem of
Alper, Bogart and Velasco~\cite[Theorem~1.2]{AlperBogartVelasco2015v1Read} assumes degree
greater than two and singular codimension greater than four.
Theorem~\ref{thm:hessian-extra-one} has no such codimension premise.
Ju~\cite[Theorem~1.2, p.~4]{Ju2026v1Read} bounds border determinantal
complexity by affine subspaces through points of the hypersurface;
his Theorem~1.4, p.~5, uses Hessian rank loci inside a singular locus
of codimension greater than four.
Proposition~\ref{prop:hessian-comparison-family} exhibits forms on
which the latter hypothesis fails and the affine-subspace bound is
strictly weaker than Corollary~\ref{cor:hessian-rank-dc}.
Ju credits discussions with GPT-5.6 Sol for the proofs of his
Lemmas~3.2 and~4.5, Proposition~3.4 and the choice of quadratic
form in~(4.2) \cite[p.~20]{Ju2026v1Read}.
At size four, the stronger exact complex value
\(\dc_{\C}(\per_4)=15\) is proved in
Sheshadri~\cite[Theorem~1.1, revision~1]{Sheshadri2026Per4Rev1Read}.
The finite-size comparison and that source's disclosed mathematical
assistance are specified in Section~\ref{sec:hessian-comparison}.

\section{The Hessian of an affine pencil}\label{sec:hessian-proof}

We first state the determinant calculation in the form needed over
arbitrary fields. The rank bound is Mignon--Ressayre's calculation;
the corank-one image and kernel conditions also appear in
Landsberg, Manivel and Ressayre~\cite[Lemma~3.3.1, p.~477]{LandsbergManivelRessayre2013Read}.
The following short calculation specifies the field and radical
conventions used here.

\begin{lemma}\label{lem:hessian-det-radical}
Let \(M\in\Mat_n(k)\) be singular. Then
\(\rank H_{\det_n}(M)\le2n\).
If \(n\ge2\) and \(E\in\rad H_{\det_n}(M)\), then
\[
                       \adj(M)E=E\adj(M)=0.
\]
At a corank-one matrix, the restriction of the Hessian to the
hyperplane \(\ker d(\det_n)_M\) has rank \(2n-2\).
\end{lemma}
\begin{proof}
Invertible row and column changes preserve the assertions: the
determinant is multiplied by a nonzero scalar, and
\[
 \adj(UMV)=\det(U)\det(V)V^{-1}\adj(M)U^{-1}.
\]
Reduce \(M\) to a diagonal matrix with entries zero and one.
At corank at least three its determinant has no quadratic term in
a perturbation. At corank two the quadratic term is a
\(2\)-by-\(2\) determinant, with Hessian rank four, and the
adjugate vanishes. At corank one write
\[
 M=\diag(0,I_{n-1}),\qquad
 X=\begin{pmatrix}a&b\\c&F\end{pmatrix}.
\]
The linear and quadratic terms are respectively
\(a\) and \(a\tr F-bc\). The latter pairs \(a\) with
\(\tr F\), and pairs each \(b_i\) with \(c_i\). Thus its
Hessian has rank \(2n\), with radical
\(a=b=c=0\), \(\tr F=0\). In invariant terms these conditions are
\[
  \im X\subseteq\im M,\qquad \ker M\subseteq\ker X,\qquad
  \tr(\bar M^{-1}\bar X)=0 ,
\]
where bars denote the induced maps \(k^n/\ker M\to\im M\).
Indeed the first two conditions give the block \(F\), and in
these bases \(\bar M=I\), \(\bar X=F\). Their quotient transforms
by conjugation under changes of bases. Since \(\adj(M)=E_{11}\)
in the normalized coordinates, the two product identities follow. On the tangent hyperplane \(a=0\),
only the \(n-1\) pairs remain. This calculation uses no division
by two and is valid in characteristic two as well.
For \(n=1\) the rank assertion is immediate; the radical assertion
was not made in that case.
\end{proof}

\begin{lemma}\label{lem:hessian-singular-zero}
Let \(f=\det(A_0+L(x))\) have order \(n\ge3\) over any field.
At a zero \(y\) with \(df_y=0\), one has
\(\rank H_f(y)\le2n-2\).
\end{lemma}
\begin{proof}
Put \(M=A(y)\). If \(M\) has corank at least two,
Lemma~\ref{lem:hessian-det-radical} gives
\(\rank H_f(y)\le4\le2n-2\) by the affine chain rule.
At corank one, \(df_y=0\) says that \(\im L\) is contained in
\(\ker d(\det_n)_M\). The Hessian pulls back from the restriction
to that hyperplane, whose rank is \(2n-2\).
\end{proof}

The next local fact is the simple-root Newton--Hensel construction
\cite[Lemma~10.153.9 and Lemma~10.153.3(2)]{StacksFormalHensel2026Read}.
We give the coefficient argument for the prescribed tangent vector,
which also records all characteristic requirements.

\begin{lemma}\label{lem:hessian-formal-arc}
Let \(f\in k[x_1,\ldots,x_d]\), let \(f(y)=0\), and suppose
\(df_y\ne0\). For every \(v\in\ker df_y\) there exists
\(y(t)\in k[[t]]^d\) with
\[
             f(y(t))=0,\qquad y(t)=y+tv+O(t^2).
\]
\end{lemma}
\begin{proof}
Choose \(j\) with \(b=\partial_jf(y)\ne0\), and set
\(F(t,Z)=f(y+tv+Ze_j)\). Then \(F(t,0)\) is divisible by
\(t^2\), while \(F_Z(0,0)=b\). Starting with \(z_1=0\),
if \(F(t,z_N)\) vanishes modulo \(t^{N+1}\), set
\[
 z_{N+1}=z_N-b^{-1}[t^{N+1}]F(t,z_N)\,t^{N+1}.
\]
Since \(F_Z(t,z_N)\equiv b\pmod t\), this kills the next
coefficient without changing earlier coefficients. Terms quadratic
in the correction have order at least \(2N+2\ge N+2\).
The compatible coefficients define \(z\in t^2k[[t]]\) with
\(F(t,z)=0\). Take \(y(t)=y+tv+z(t)e_j\).
\end{proof}

\subsection{Restriction to the tangent hyperplane}
\begin{proof}[Proof of Theorem~\ref{thm:hessian-extra-one}]
Extend the ground field to contain \(y\). If \(df_y=0\) and
\(n>m\), Lemma~\ref{lem:hessian-singular-zero} applies. At a
smooth zero the matrix \(A(y)\) has corank one. Normalize it by
constant invertible row and column changes to
\(\diag(0,I_{n-1})\), carrying \(A_0,L\) through those same
changes. This scales the represented polynomial by a nonzero
constant. Write the blocks of \(L(v)\) as \(a(v),b(v),c(v),F(v)\)
in reading order. By Lemma~\ref{lem:hessian-det-radical},
\(T_y=\ker a\), and the tangent Hessian up to scale is pulled
back from the nondegenerate pairing
\[
 ((b,c),(b',c'))\longmapsto -bc'-b'c.
\]
This already gives the bound for \(n=m\).

Suppose \(n>m\) and the pullback has rank at least \(2n-3\).
Let \(W\) be the image of \(T_y\) under \(v\mapsto(b(v),c(v))\).
If \(W\) fills the \(2n-2\) dimensions the restricted pairing is
nondegenerate. Otherwise \(\dim W=2n-3\) and the rank assumption
again implies nondegeneracy. Homogeneity gives
\[
 df_y(y)=mf(y)=0,\qquad
 H_f(y)(y,v)=(m-1)df_y(v).
\]
Thus \(y\) belongs to the tangent radical, so
\(b(y)=c(y)=0\). Also \(a(y)=0\). It follows that
\(A_0=\diag(0,D_0)\), equivalently \(A_0\) kills the right
kernel and is killed by the left kernel of \(A(y)\).
Here \(D_0\ne0\), since a homogeneous linear determinant of
order \(n>m\) cannot represent a nonzero form of degree \(m\).

Fix \(v\in T_y\) and lift it to the arc of
Lemma~\ref{lem:hessian-formal-arc}. The same rank inequality
holds over \(k((t))\), writing \(k\) for the extended field.
Indeed one partial derivative stays a unit, so solving the
tangent equation for that coordinate gives a basis over
\(k[[t]]\) reducing to a basis at \(y\). A witnessing minor
remains nonzero. The two intrinsic kernel conclusions therefore
hold on the arc. In the fixed coordinates used at \(y\) the
lower right block is invertible over \(k[[t]]\). The right
and left kernels, normalized to first entry one, are
\[
 \binom{1}{-t c(v)+O(t^2)},\qquad
 \big(1,-t b(v)+O(t^2)\big).
\]
Taking coefficients in the two annihilation identities gives
\(D_0c(v)=0\) and \(b(v)D_0=0\). Hence
\[
  \dim W\le 2(n-1-\rank D_0)\le2n-4,
\]
contradicting the rank assumption. Adding one row and column to
pass from \(T_y\) to \(V\) costs at most two ranks. Sharpness
is proved in Proposition~\ref{prop:hessian-sharpness}.
\end{proof}

\subsection{What homogenization detects}
The PEqualNP proof for the complex permanent
\cite[L015, L021 and \texttt{Helpers/MRPlusOne.lean}]{PEqualNPFleetMRPlusOne2026}
homogenizes the pencil, forces the constant matrix to annihilate
the adjugate on both sides, then differentiates on the zero set.
We give this argument for arbitrary nonzero homogeneous forms,
including those with degenerate Hessian. We assume \((m-1)1_k\ne0\) and \((n-1)1_k\ne0\).
The argument identifies the annihilating direction in the whole matrix
pencil and the dimension of the adjugate image. These data are
useful when the tangent form is given only through an ambient
Hessian.

The quotient by the radical is nondegenerate, as is any complementary
subspace; these standard facts are stated in
Conrad~\cite[Section~3, Exercise~3, p.~24]{ConradBilinearFormsRead}.
The following short consequence is the form we need.

\begin{lemma}\label{lem:hessian-rank-pullback}
Let \(Q\) be a symmetric bilinear form on a finite-dimensional
space \(V\), and let \(J:k^s\to V\) be linear.
If \(\rank Q\le s\) and \(J^{\mathsf T}QJ\) is singular, then
\(\ker(QJ)\ne0\).
\end{lemma}
\begin{proof}
Otherwise the induced map
\(k^s\to V/\rad Q\) would be injective. The target has dimension
at most \(s\), so this map would be an isomorphism. Its pullback
of the nondegenerate quotient form would be nondegenerate, a
contradiction. The argument applies to alternating symmetric forms
in characteristic two.
\end{proof}

\begin{lemma}\label{lem:hessian-constant-annihilation}
Let \(f\) satisfy the hypotheses of
Theorem~\ref{thm:hessian-extra-one}, now in \(d\) variables, with \(m-1\) and \(n-1\) nonzero in \(k\).
Assume \(2n\le d+1\). At any zero \(y\) with invertible Hessian,
\[
                    \adj(A(y))A_0=A_0\adj(A(y))=0.
\]
The assertion holds after any extension of the field.
\end{lemma}
Homogenization exposes a one-dimensional Hessian kernel. Its image
in the determinant-Hessian radical will force the two adjugate products;
the final scalar calculation identifies the precise residue condition.
\begin{proof}
Write \(a=(n-m)1_k\), \(c=a/((m-1)1_k)\),
\(H=H_f(y)\), \(g=df_y\) as a column, and \(M=A(y)\).
Homogeneity gives the polynomial identity
\[
                  \det(sA_0+L(x))=s^{n-m}f(x).
\]
Indeed it follows in \(k[s,s^{-1},x]\) by factoring \(s^n\),
and the polynomial ring embeds in that localization. No
infinite-field evaluation argument is required.
At \((1,y)\) the Hessian of the right side is
\[
 B=\begin{pmatrix}0&ag^{\mathsf T}\\ag&H\end{pmatrix}.
\]
Euler's identities give \(Hy=(m-1)g\) and \(g^{\mathsf T}y=0\).
Solving the lower block equation shows
\[
                   \ker B=k(1,-cy),\qquad\rank B=d.
\]
This remains true if \(a=0\) in the field.

Set \(Q=H_{\det_n}(M)\) and \(J(t,v)=tA_0+L(v)\).
The chain rule and Lemma~\ref{lem:hessian-det-radical} give
\[
 B=J^{\mathsf T}QJ,\qquad \rank Q\le2n\le d+1.
\]
Lemma~\ref{lem:hessian-rank-pullback} supplies a nonzero element of
\(\ker(QJ)\), which lies in the displayed one-dimensional kernel
of \(B\). Therefore
\[
 E=J(1,-cy)=(1+c)A_0-cM\in\rad Q.
\]
The radical lemma and \(\adj(M)M=M\adj(M)=0\) imply
\((1+c)\adj(M)A_0=(1+c)A_0\adj(M)=0\).
Now
\(1+c=((n-1)1_k)/((m-1)1_k)\ne0\), giving the assertion.
Every step is unchanged under field extension.
\end{proof}

\begin{proof}[Full-rank argument under the two residue assumptions]
We differentiate both
annihilation identities along formal arcs and compare the resulting
injective tangent image with a matrix space of dimension at most
\(2n-3\). We then restrict a deficient Hessian to a nondegenerate
complement containing the chosen zero.
Extend the ground field to include the specified zero. The order
of the representation and the residue conditions do not change.
The critical-zero case follows from
Lemma~\ref{lem:hessian-singular-zero}, since \(n>m\ge2\).
We may assume \(df_y\ne0\).

First suppose \(H_f(y)\) is nonsingular in all \(d\) variables,
and suppose for contradiction that \(2n\le d+1\).
Let \(M=A(y)\), \(C=\adj(M)\), and define the linear map
\[
                 D(v)=d(\adj)_M(L(v)).
\]
For \(v\in T:=\ker df_y\), choose the formal arc of
Lemma~\ref{lem:hessian-formal-arc}. The Hessian determinant along
the arc has the nonzero constant coefficient \(\det H_f(y)\),
so it is a unit of \(k[[t]]\). Apply
Lemma~\ref{lem:hessian-constant-annihilation} at this point over
\(k((t))\). The identities already have coefficients in
\(k[[t]]\). Their linear terms give
\begin{equation}\label{eq:hessian-tangent-annihilation}
                    D(v)A_0=A_0D(v)=0.
\end{equation}
Taking the linear coefficient in
\(\adj(A(y(t)))A(y(t))=0\) also gives
\begin{equation}\label{eq:hessian-adjugate-derivative}
                         D(v)M=-CL(v).
\end{equation}
Jacobi's formula, differentiated along the affine matrix map, says
\[
                H_f(y)(v,u)=\tr(D(v)L(u)).
\]
Thus \(D(v)=0\) implies \(v=0\). In particular,
\begin{equation}\label{eq:hessian-tangent-lower-dimension}
                          \dim D(T)=d-1.
\end{equation}

Smoothness implies \(C\ne0\), since
\(df_y(u)=\tr(CL(u))\). Hence \(M\) has corank one.
Write \(M=U\diag(0,I_{n-1})V\) with \(U,V\) invertible, and
put \(A'_0=U^{-1}A_0V^{-1}\), \(D'=VDU\).
The two identities \(CA_0=A_0C=0\) give
\[
                    A'_0=\begin{pmatrix}0&0\\0&B_0\end{pmatrix}.
\]
Here \(B_0\ne0\): otherwise \(A_0=0\), so \(\det L(x)\)
would be zero or homogeneous of degree \(n\), contradicting
the nonzero degree-\(m\) identity with \(m<n\).
Equation~\eqref{eq:hessian-adjugate-derivative} forces
\(D'\diag(0,I)\) to have support only in its first row. Consequently
\[
                         D'=\begin{pmatrix}a&b\\c&0\end{pmatrix}.
\]
Equation~\eqref{eq:hessian-tangent-annihilation} becomes
\(bB_0=0\) and \(B_0c=0\). If \(s=\rank B_0\ge1\), the space
of all these blocks has dimension
\[
                      1+2(n-1-s)\le2n-3.
\]
Together with~\eqref{eq:hessian-tangent-lower-dimension}, this gives
\(d-1\le2n-3\), contradicting \(2n\le d+1\).

For a Hessian \(H\) of rank \(r\), let \(K=\rad H\).
Euler gives \(Hy=(m-1)df_y\ne0\), so \(y\notin K\).
Choose a vector-space complement \(W\) of \(K\) containing \(y\),
by extending its nonzero quotient class to a basis of \(k^D/K\).
Then \(\dim W=r\), and \(H|_W\) is nondegenerate: a vector of
\(W\) orthogonal to \(W\) is also orthogonal to \(K\), hence
belongs to \(W\cap K=0\).
Moreover
\(df_y|_W=(m-1)^{-1}H(y,-)|_W\ne0\).
The restricted polynomial is nonzero and homogeneous of degree
\(m\); its Hessian is \(H|_W\), and its matrix representation
still has order \(n\). The nonsingular-Hessian case with \(d=r\)
finishes the proof.
\end{proof}

The residue conditions identify the two divisions in this
second argument. For example, in characteristic two the cubic
\(xy^2+zwy\) has a smooth zero at \((0,1,0,0)\) lying in the
Hessian radical. A nondegenerate restriction containing the
point is unavailable. In characteristic three at
\(M=\diag(0,1,1,1)\), the direction \(M\) belongs to the
determinant Hessian radical. For degree two and order four
the coefficient \(1+c\) in the annihilation proof vanishes.
The tangent proof avoids both problems.

\begin{proposition}\label{prop:hessian-sharpness}
The bound \(\rank H_f(y)\le2n-2\) is sharp among the
representations in Theorem~\ref{thm:hessian-extra-one}.
The inequality \(n>m\) cannot be replaced by \(n\ge m\).
\end{proposition}
\begin{proof}
For \(n\ge3\), the homogeneous quadratic
\[
 f(b,c)=-\sum_{i=1}^{n-1}b_ic_i
       =\det\begin{pmatrix}0&b\\c&I_{n-1}\end{pmatrix}
\]
has Hessian rank \(2n-2\), and \(b=e_1,c=0\) is a smooth zero.
It attains equality. At this zero the tangent equation is
\(dc_1=0\), removing one hyperbolic pair, so the tangent
rank is precisely \(2n-4\).
This is the quadratic construction underlying the known
Mignon--Ressayre theorem, with its Schur-complement sign made explicit.
For the second assertion, take \(f=\det_m\) and a corank-one
zero. Its Hessian rank is \(2m\), while the representation has
order \(n=m\), and its tangent rank is \(2m-2\).
\end{proof}

\section{From the arrowhead to a tree}\label{sec:hessian-applications}

\subsection{The arrowhead witness in every odd characteristic}

Cai, Chen, and Li introduced the arrowhead family
\[
 M_v^t=\begin{pmatrix}I_t&\mathbf1\\
                         \mathbf1^{\mathsf T}&v\end{pmatrix}
\]
\cite[Section~2.2, pp.~43--44]{CaiChenLi2010Read}.
Its only possibly nonzero terms are the identity and the \(t\)
transpositions involving the central index, so
\(\per_{t+1}(M_v^t)=v+t\). Their theorem uses \(v=1,2\)
on specified congruence classes. Taking \(v=-t\) and moving the
central row and column to the first position gives the zero
\(A_m\), \(m=t+1\), used by Bedi and Suagee
\cite[Section~1.3 and Definition~2.1.1, pp.~2--5]{BediSuagee2024Read}.
Their truncated Hessian is nonsingular of rank \(m(m-1)\)
\cite[Proposition~2.2.14 and Theorem~2.2.17, pp.~13--14]{BediSuagee2024Read}.
Their Remark~2.2.18, p.~14, reports numerical rank of the full Hessian
\(m(m-1)+2\) for \(3\le m\le25\). We prove this rank formula
uniformly, and compute the symmetric restriction as well.
The point of retaining the diagonal variables is that, after the
known off-diagonal block is eliminated, they contribute exactly
one further hyperbolic pair.

\begin{proposition}\label{prop:hessian-arrowhead-ranks}
Let \(\operatorname{char}k\ne2\), let \(m\ge2\), and put
\[
 A_m=\begin{pmatrix}1-m&\mathbf1^{\mathsf T}\\
                     \mathbf1&I_{m-1}\end{pmatrix}.
\]
Then \(\per_m(A_m)=\sper_m(A_m)=0\), and
\[
 \rank H_{\per_m}(A_m)=m(m-1)+2,
 \qquad
 \rank H_{\sper_m}(A_m)=\frac{m(m-1)}2+2.
\]
\end{proposition}
\begin{proof}
We use the two-deletion formula for the permanent Hessian, as in
Cai--Chen--Li's Lemma~2.5, p.~44, and Bedi--Suagee's Section~2.2,
and keep the diagonal coordinates
which their truncated calculation discards. Write \(t=m-1\)
and a matrix perturbation as
\[
 Z=\begin{pmatrix}a&b^{\mathsf T}\\c&\diag(z)+W\end{pmatrix},
 \qquad W_{ii}=0,
\]
where the peripheral indices run from \(1\) to \(t\).
Expanding the permanent of \(A_m\) in its first row gives
\(-t+t=0\).

Let \(E\) be the space with coordinates \(w_{ij}\), \(i\ne j\),
and let \(P:E\to E\) interchange \(w_{ij}\) and \(w_{ji}\).
Define the incidence matrices
\[
 R_{h,(i,j)}=\delta_{hi},\qquad C_{h,(i,j)}=\delta_{hj}.
\]
The Hessian block on \((b,c)\) is
\(K=\left(\begin{smallmatrix}0&I_t\\I_t&0\end{smallmatrix}\right)\),
its coupling to \(E\) is \(F=(R^{\mathsf T},C^{\mathsf T})^{\mathsf T}\),
and the block on \(E\) is
\[
                       R^{\mathsf T}C+C^{\mathsf T}R-4P.
\]
Indeed, a reversed peripheral pair has entry \(-2\), a pair
forming a directed path with three distinct peripheral vertices
has entry \(1\), and the remaining entries vanish. A central
row or column variable couples with entry \(1\) precisely at
the corresponding end of a peripheral edge. These are the
minor cases in Bedi--Suagee's Proposition~2.2.9, pp.~11--12.
Since \(K^{-1}=K\), eliminating this block leaves \(-4P\) on \(E\).

For completeness, the entries involving the diagonal coordinates
follow from the same minors:
\[
 \begin{gathered}
 H(a,z_i)=1,\quad H(a,a)=H(a,b_i)=H(a,c_i)=H(a,w_{ij})=0,\\
 H(z_i,z_j)=2\delta_{ij}-2,\qquad
 H(z_i,b_j)=H(z_i,c_j)=1-\delta_{ij},\\
 H(z_i,w_{jk})=1-\delta_{ij}-\delta_{ik}\quad(j\ne k).
 \end{gathered}
\]
Thus eliminating \(K\) leaves the \(z\)-block
\(-2(t-1)J_t\), where \(J_t\) is the all-one matrix, and
every entry coupling \(z\) to \(E\) is \(-1\).
The coordinate \(a\) still pairs with every \(z_i\) by \(1\)
and with \(E\) by zero.
Because \((-4P)^{-1}=-P/4\), a second elimination gives
\[
 H_{\per_m}(A_m)\ \cong\ K\ \oplus\ (-4P)\ \oplus\ S,
 \qquad
 S=\begin{pmatrix}0&\mathbf1^{\mathsf T}\\
          \mathbf1&\lambda J_t\end{pmatrix},
 \quad \lambda=\frac{(t-1)(t-8)}4.
\]
Here the correction to the \(z\)-block is
\(t(t-1)J_t/4\). Both eliminations are ordinary invertible
triangular congruences: subtract the inverse of the block being
eliminated times its coupling. The \(t\) bottom rows of \(S\)
coincide, and any one of them is independent of the top row.
Consequently \(\rank S=2\), giving
\(2t+t(t-1)+2=m(m-1)+2\).

Matrix transposition interchanges \(b\) and \(c\), reverses
peripheral edges, and fixes the diagonal coordinates. Each eliminated
block and its coupling respects this action, so both congruences
commute with transposition. We may therefore restrict the displayed decomposition
to the symmetric subspace, as in the transpose splitting used for
Mignon--Ressayre's symmetric witness. On that subspace, \(K\)
becomes \(2I_t\), while \(-4P\) becomes
\(-8I_{\binom t2}\) in the matrix-unit basis \(E_{ij}+E_{ji}\), \(i<j\).
The residual block remains \(S\). Its rank is therefore
\(t+\binom t2+2=m(m-1)/2+2\).
Empty peripheral-edge blocks when \(t=1\) cause no exception.
\end{proof}

\begin{corollary}\label{cor:hessian-arrowhead-bounds}
In characteristic different from two put \(q_m=m(m-1)/2\).
The full arrowhead calculation alone yields
\[
 \dc_k(\per_m)\ge q_m+2\quad(m\ge3),\qquad
 \dc_k(\sper_m)\ge\lceil q_m/2\rceil+2\quad(m\ge5).
\]
\end{corollary}
\begin{proof}
The two ranks \(2q_m+2\) and \(q_m+2\) exceed \(2m\) in
the respective ranges. Apply Corollary~\ref{cor:hessian-rank-dc}.
\end{proof}

\subsection{Perturbing the peripheral entries}
\label{sec:tree}

The arrowhead leaves a space of peripheral diagonal directions
unpaired. Turn on the entries of a tree, in both orientations,
to first order in \(t\). After two symmetric eliminations the
leading term on this space is a Laplacian. This calculation
avoids the factorials of the all-ones witness.

\begin{proposition}\label{prop:treerank}
Let \(\operatorname{char} k\ne2\) and \(m\ge3\). Write \(M=m^2\)
for \(\per_m\) and \(M=m(m+1)/2\) for \(\sper_m\).
Each polynomial admits a smooth zero over \(k((t))\) at which
the tangent Hessian has rank \(M-2\).
\end{proposition}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {1,...,5}{
 \pgfmathsetmacro{\xx}{1.3*(\i-1)}
 \node[ink,draw=ink,circle,fill=white,inner sep=3pt] (v\i) at (\xx,0) {\(\i\)};
}
\node[draw=ink,rounded corners=3pt,fill=ink!6] (o) at (2.6,1.8) {\(s\)};
\foreach \i in {1,...,5}{\draw[ink] (o)--(v\i);}
\foreach \i/\j in {1/2,2/3,3/4,4/5}{
 \draw[very thick,teal] (v\i)--node[below]{\(t\)}(v\j);}
\node[anchor=west,text width=7.1cm] at(6.1,.78)
{For \(m=6\) the five diagonal entries of the peripheral
block are \(1\). Each spoke has weight \(1\) and each
path edge weight \(t\), in both directions. The central entry
\(s\) keeps the permanent zero.};
\end{tikzpicture}
\end{center}

\begin{proof}
Put \(r=m-1\). For the block matrix and permanent
\[
 \begin{pmatrix}s&u^{\mathsf T}\\ v&W\end{pmatrix},
 \qquad P(W)=\per_r W,\qquad
 C_{ij}(W)=P(W)^{-1}\frac{\partial P}{\partial w_{ji}}(W)
\]
take independent entries of \(W\) for the cofactor derivative.
Then impose \(W=W^{\mathsf T}, v=u\) in the symmetric case.
Expansion along the first row and column gives
\(f=P(W)(s+\psi)\) with \(\psi=u^{\mathsf T}C(W)v\).
Let \(u=v=\mathbf1,\ W=I+tA\), where \(A\) is the adjacency
matrix of a tree on \([r]\), and set \(s=-\psi\).
Both \(P\) and \(\det C\) have constant term one and \(f_s=P\)
is a unit. On the tangent space \(ds=-d\psi\), the two cross
terms involving \(dP\) vanish, so the Hessian is \(P H_\psi\)
in the free coordinates.

\paragraph{First elimination.}
Write \(R=C^{-1}\). The \((u,v)\) block of \(H_\psi\) is
\(\left(\begin{smallmatrix}0&C\\ C^{\mathsf T}&0\end{smallmatrix}\right)\),
invertible of order \(2r\). In the symmetric case it is \(2C\),
invertible of order \(r\). The Schur complement on \(W\) is
the Hessian of
\begin{equation}\label{eq:frozen}
 -\alpha^{\mathsf T}R(W)\beta,\qquad
 \alpha^{\mathsf T}=u^{\mathsf T}C,\quad\beta=Cv,
\end{equation}
where \(\alpha,\beta\) are held constant in differentiation, at
their values at the chosen point. Indeed \(R'_H=-RC'_H R\).
The mixed derivative in directions \(H,J\) gives
\[
 u^{\mathsf T}(C''_{HJ}-C'_H R C'_J-C'_J R C'_H)v,
\]
the same subtraction as elimination of the two vector blocks.
For the symmetric restriction the mixed column is \(2C'_H u\)
and \((2C)^{-1}=R/2\), giving the same expression since the
two scalar cross terms agree. Both frozen vectors are
\(\mathbf1+O(t)\).

\paragraph{Off-diagonal expansion.}
Write \(W=D+X\) with \(D=\diag(d_i)\) and zero diagonal in \(X\).
Degrees in this paragraph count only off-diagonal entries.
Through degree three \(P/\prod_i d_i\) is one plus the
transposition terms \(x_{ij}x_{ji}/(d_i d_j)\), once per
unordered pair, plus \(x_{ij}x_{jk}x_{ki}/(d_i d_j d_k)\),
once per oriented three-cycle. Every other permutation moves
at least four indices. The cofactor ratios satisfy
\begin{align*}
 C_{ii}&=d_i^{-1}-\sum_{j\ne i}\frac{x_{ij}x_{ji}}{d_i^2d_j}+O(X^3),\\
 C_{ij}&=\frac{x_{ij}}{d_i d_j}
   +\sum_{k\ne i,j}\frac{x_{ik}x_{kj}}{d_i d_k d_j}+O(X^3)
   \qquad (i\ne j).
\end{align*}
Multiplication through degree two now gives
\begin{equation}\label{eq:inverse-expansion}
 R_{ii}=d_i+2\sum_{j\ne i}\frac{x_{ij}x_{ji}}{d_j}+O(X^3),
 \qquad R_{ij}=-x_{ij}+O(X^3)\quad(i\ne j).
\end{equation}
The two-step terms cancel off the diagonal. On the diagonal the
second-order cofactor term and the product of first-order terms
have the same sign before solving for \(R_{ii}\). The calculation
takes place in the power series ring in \(X\) with invertible
diagonal entries.

\paragraph{Second elimination.}
Suppress the minus sign in \eqref{eq:frozen} temporarily.
The first two degrees in \eqref{eq:inverse-expansion} are linear
in all variables. The degree-two terms are a sum over unordered
pairs with leading weights
\[
 h(d)x_{ij}x_{ji},\qquad h(d)=2(d_i^{-1}+d_j^{-1}),
\]
or \(h(d)x_{ij}^2\) in the symmetric case. At \(D=I,\ X=tA\)
the off-diagonal block modulo \(t\) consists of independent pairs
\(\left(\begin{smallmatrix}0&4\\4&0\end{smallmatrix}\right)\)
or scalar blocks \(8\). The mixed block starts at order \(t\),
and the diagonal-variable block at order \(t^2\).
The remainders in \eqref{eq:inverse-expansion} contribute
\(O(t),O(t^2),O(t^3)\), respectively, according to how many
derivatives fall on off-diagonal variables. The \(O(t)\)
changes in the frozen weights also affect only these higher
orders. Thus neither alters the degree-two coefficient of the
last Schur complement.

An active pair with \(x_{ij}=x_{ji}=t\) contributes at degree two
\[
 \nabla^2 h-\frac{2}{h}\nabla h\,\nabla h^{\mathsf T}
 =2\begin{pmatrix}1&-1\\-1&1\end{pmatrix}
 \quad\text{at }d_i=d_j=1
\]
on its two diagonal coordinates. For independent variables the
mixed columns are both \(t\nabla h\) to leading order, with
inverse pair block having off-diagonal entries \(1/h\).
For a symmetric variable the column is \(2t\nabla h\)
and the inverse is \(1/(2h)\). Inactive pairs contribute zero
at degree two.

Restoring the sign leaves \(-2t^2 L_A+O(t^3)\), with \(L_A\)
the tree Laplacian. Delete the row and column of a root.
The reduced incidence matrix with edges oriented away from
that root is triangular with diagonal entries of absolute value
one when the vertices are ordered with parents first and edges
are indexed by children. Its product with its transpose has
determinant one. The reduced minor therefore has leading term
\((-2)^{r-1}t^{2r-2}\), nonzero in the stated characteristics.
The remaining rank is at least \(r-1\). The preceding eliminations
used every other free variable, so the tangent rank is at least
\(M-2\). The nonzero radial vector is in the tangent radical by
homogeneity, proving equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allodd}]
A representation over \(k\) extends to \(k((t))\).
Degree forces \(n\ge m\). If \(n=m\), the tangent rank is
at most \(2m-2\), less than \(M-2\) in the indicated ranges.
Thus \(n>m\). Theorem~\ref{thm:hessian-extra-one} gives
\(M-2\le2n-4\), which yields both inequalities.
\end{proof}

\subsection{The all-ones witness when the factorial is invertible}
The witness of Mignon and Ressayre~\cite[Propositions~3.1 and~3.3, pp.~8--11]{MignonRessayre2004AuthorRead}
gives an alternative argument in characteristic zero and in
prime characteristic \(\ell\ge m\), \(m\ge3\).
Take the matrix with every entry one except the first,
which is \(1-m\). Its permanent is \(m!-m(m-1)! = 0\).

Divide its
Hessian by \((m-3)!\). Its diagonal blocks vanish; its first
off-diagonal block row and column have block
\[
 B=(m-2)(\mathbf1\mathbf1^{\mathsf T}-I_m),
\]
and its other off-diagonal blocks are
\[
 C=\begin{pmatrix}
 0&(m-2)\mathbf1^{\mathsf T}\\
 (m-2)\mathbf1&-2(\mathbf1\mathbf1^{\mathsf T}-I_{m-1})
 \end{pmatrix}.
\]
These are precisely the blocks in
Mignon and Ressayre~\cite[Lemmas~3.4--3.6, pp.~8--10]{MignonRessayre2004AuthorRead}.
In their block-kernel argument, a matrix with invertible first-row
and first-column block \(Q\), and invertible remaining off-diagonal
block \(R\), reduces to \(Q=I\). A kernel vector then satisfies
\(\sum_{j=2}^m u_j=0\) and \(u_1=Ru_j\), so
\((m-1)u_1=0\) and every component vanishes.
Apply this first to the scalar blocks of \(B,C\), and then to the
full Hessian. The scalars \(2,m-2,m-1\) and \((m-3)!\) are
nonzero because the characteristic is zero or \(\ell\ge m\ge3\). Thus its rank is \(m^2\).

Transposition preserves this bilinear form because the permanent
is transposition invariant and the base point is symmetric.
If \(S\) is symmetric and \(T\) is skew-symmetric, invariance gives
\(H(S,T)=H(S,-T)=-H(S,T)\), so \(H(S,T)=0\).
Here the characteristic differs from two; consequently the
symmetric and skew-symmetric spaces are complementary and orthogonal.
Nondegeneracy of the full form implies nondegeneracy of each
restriction. This is the argument of
Mignon and Ressayre~\cite[Section~3.5, p.~11]{MignonRessayre2004AuthorRead}, with
its field requirements made explicit. The symmetric Hessian
therefore has rank \(h_m=m(m+1)/2\).

Corollary~\ref{cor:hessian-rank-dc} now gives both conclusions
of Theorem~\ref{thm:allodd} in these characteristics. The
calculation breaks down when the relevant factorials vanish.

\section{Comparison with affine-subspace and singular-locus bounds}\label{sec:hessian-comparison}

Here \(\underline{\dc}(f)\) is the least order \(n\) for which
\(f\) is a coefficientwise limit of polynomials represented by
affine \(n\)-by-\(n\) determinants in the same variables.
This is the border convention in
Ju~\cite[Lemma~2.2, p.~8]{Ju2026v1Read}.

For a nonzero concise homogeneous complex polynomial \(f\), define the affine-subspace obstruction
\[
 a(f)=\max_{y\in V(f)}
       \min_{y+W\subseteq V(f)}\codim W,
\]
where \(W\) ranges over complex linear subspaces of the ambient
variable space. Ju's Theorem~1.2 gives
\(\underline{\dc}(f)\ge a(f)\)
\cite[p.~4, proof on p.~9]{Ju2026v1Read}.
The example below shows that this bound and the singular-locus
theorems do not themselves imply the general extra-one conclusion.

\begin{proposition}\label{prop:hessian-comparison-family}
Let \(m\ge3\) and \(s>m\) be integers and, over \(\C\), set
\[
 q=2x_1x_2+\sum_{i=3}^{2s}x_i^2,
 \qquad f=x_1^{m-2}q.
\]
At \(e_1\), the polynomial \(f\) has a smooth zero and Hessian
rank \(2s\). Moreover \(a(f)=s\), while
\[
 \codim\Sing(f)=
 \begin{cases}2,&m=3,\\1,&m\ge4.\end{cases}
\]
Consequently Corollary~\ref{cor:hessian-rank-dc} gives
\(\dc(f)\ge s+1\), whereas Ju's affine-subspace obstruction
has value \(s\), and the codimension hypotheses of the
Alper--Bogart--Velasco and Ju singular-locus theorems fail.
\end{proposition}
The quadratic factor controls the largest affine spaces in the zero
set, while the hyperplane factor controls its singular locus. Computing
these two features separately, after the direct Hessian calculation,
will distinguish the two prior obstructions from the extra-one bound.
\begin{proof}
At \(e_1\), the differential is \(2\,dx_2\), and the Hessian is
\[
 \begin{pmatrix}0&2(m-1)\\2(m-1)&0\end{pmatrix}\oplus2I_{2s-2}.
\]
This proves smoothness and the full rank. The polynomial is concise: a constant direction in which its derivative
vanished identically would lie in this Hessian's kernel.
Off \(x_1=0\), the
partial derivative \(\partial_2f=2x_1^{m-1}\) is nonzero.
On \(x_1=0\), the differential vanishes exactly where
\(\sum_{i=3}^{2s}x_i^2=0\) if \(m=3\), and everywhere if
\(m\ge4\). These equations have the stated codimensions.

The zero set is the union of the hyperplane \(H=\{x_1=0\}\)
and the nondegenerate quadric \(Q=V(q)\).
Every affine subspace is irreducible, so one contained in
\(H\cup Q\) is contained in one member. An affine subspace
through a point outside \(H\) must lie in \(Q\).
Its direction space is totally isotropic for the quadratic form
\(q\): compare the quadratic and mixed coefficients after
restriction to that affine subspace. A totally isotropic subspace
for a nondegenerate form on \(\C^{2s}\) has dimension at most
\(s\), since it lies in its orthogonal complement.
Conversely, every nonzero isotropic vector extends to an
\(s\)-dimensional totally isotropic subspace. Indeed, split off
a hyperbolic plane containing it and repeat in its nondegenerate
orthogonal complement, using the hyperbolic splitting of
Conrad~\cite[Theorem~6.36, p.~43]{ConradBilinearFormsRead}; over \(\C\) each remaining even-dimensional
nondegenerate form splits into hyperbolic planes.
Thus every point of \(Q\) lies in such a linear subspace, and
points of \(H\) lie in \(H\) itself. At \(e_1\notin H\) the
minimal codimension is exactly \(s\), proving \(a(f)=s\).
Finally \(2s>2m\), so the extra-one corollary applies.
\end{proof}

For the permanent, Ju's Theorem~1.3 gives
\cite[p.~4]{Ju2026v1Read}
\[
 \underline{\dc}_{\C}(\per_m)
 \ge\left\lceil\frac{2(m-2)(m-3)}3\right\rceil+1,
 \qquad m\ge4.
\]
The numerical bound in Theorem~\ref{thm:allodd}
is larger for \(4\le m\le18\), while Ju's displayed bound
is at least as large for every \(m\ge19\).
For the latter assertion, the difference between the unrounded
quadratic expressions is
\((m^2-20m+24)/6\), positive at \(m=19\) and increasing
thereafter. For the finite range, direct substitution in these
two integer formulas suffices.
For every field of characteristic different from two,
Alper, Bogart and Velasco \cite[Corollary~1.4, p.~2]{AlperBogartVelasco2015v1Read}
already give \(\dc_k(\per_3)=7\) and \(\dc_k(\per_4)\ge9\).
Theorem~\ref{thm:allodd} gives \(6\) and \(9\), respectively. The stronger exact value
\(\dc_{\C}(\per_4)=15\) is established by
Sheshadri~\cite[Theorem~1.1, revision~1, 15 November 2026]{Sheshadri2026Per4Rev1Read}.
That proof classifies the possible endpoint kernels and excludes
them using isotropic frames and nilpotent pencils, with exact
polynomial certificates for its finite calculations
\cite[Sections~2--7 and Appendices~A--B]{Sheshadri2026Per4Rev1Read}.
Its acknowledgment, p.~45, credits ChatGPT Pro with mathematical
assistance, Claude Opus~5.5 with refinement and simplification,
and Fable~5.1 with help on a missing step.
This result concerns the single size \(4\) over \(\C\);
it asserts no border or uniform positive-characteristic conclusion.
The preceding comparisons are comparisons of explicit formulas
over their stated domains and retain the separate border scope
of Ju's theorem.

\subsection{The cubic permanent and the choice of point}
For the complex permanent there is a uniform obstruction to
improving an affine-space estimate by moving the base point.
At every zero \(y\) there is a linear space of zeros containing
\(y\) of dimension at least \(2m-2\). If a row vanishes,
keep that row zero, giving dimension \(m(m-1)\). Otherwise let
\(c(x)=\per_m(x,y_2,\ldots,y_m)\), with \(y_i\) the rows.
The space
\[
 \{(x,\lambda_2 y_2,\ldots,\lambda_m y_m):
     x\in\ker c,\ \lambda_i\in\C\}
\]
has the required dimension and contains \(y\). Row multilinearity
gives zero throughout. Hence \(a(\per_m)\le m^2-2m+2\).

At the order-three all-ones witness with first entry \(-2\),
the full Hessian is nondegenerate. A direction space of an
affine space of zeros through this point is totally isotropic
for that form, by comparing the quadratic coefficients.
Its dimension is at most \(\lfloor9/2\rfloor=4\), and the row
construction gives four. Thus \(a(\per_3)=5\).
This is an exact evaluation of the obstruction. The actual
border complexity could be greater.

\section{Affine spaces in positive characteristic}
\label{sec:positive-cover}
We give a separate border argument. First we extend the
affine-space test of Ju~\cite[Theorem~1.2]{Ju2026v1Read}
to arbitrary algebraically closed fields. We then adapt the
power-sum argument of his Lemma~3.2 and Theorem~1.3. In positive
characteristic the ambient trace pairing can become degenerate
upon restriction to a coordinate subalgebra. The size of that radical controls the loss. This also
permits a weighted version for symmetric matrices.

Throughout this section, \(\underline{\dc}\) uses Zariski closure
of the coefficient vectors of affine determinants over an
algebraic closure, allowing inhomogeneous approximants. Use the
definition of \(a(f)\) over that algebraic closure.

\begin{lemma}\label{lem:allaffine}
For a nonconstant polynomial \(f\) in \(D\) variables over
an algebraically closed field, \(\underline{\dc}(f)\ge a(f)\).
\end{lemma}
\begin{proof}
Fix an order \(n<D\), the other case being immediate.
Let \(g\) vary over all polynomials of degree at most \(n\).
The pairs \((g,y)\) such that \(g\) vanishes on \(y+L\)
for some \((D-n)\)-plane \(L\) form a closed set.
Indeed, adjoining \(L\) as a Grassmannian coordinate gives
a closed incidence on each chart by setting the coefficients of
the restriction to zero. Projection is closed by projectivity
\cite[Theorem~1.10]{BuchGrass}, \cite[Tag 01WC]{StacksCurveProper}.
For any order-\(n\) determinant \(g\) this condition holds at
every zero. Fix a nonzero right kernel vector there. Requiring
the variable part of the pencil to annihilate this vector imposes
at most \(n\) linear conditions on the directions.

To pass to closure even at a multiple zero, fix a line \(y+tv\)
on which \(f\) is not identically zero. For any defining equation
\(F\) of the closed incidence after projection, put
\(G(t)=g(y+tv)\), \(H(t)=F(g,y+tv)\).
For a represented \(g\) with \(G\ne0\) each root of \(G\)
is a root of \(H\). Thus \(G\) divides \(H^n\).
This divisibility is closed on \(G\ne0\), including at drops
of degree. Indeed if \(\deg H^n\le b\) uniformly,
multiplication by \(G\) from polynomials of degree at most \(b\)
to those of degree at most \(b+n\) has constant rank \(b+1\)
on that open set. Membership of \(H^n\) in its image is the
vanishing of the augmented minors of size \(b+2\).
Consequently divisibility holds also at \(g=f\) whenever \(f\)
lies in the closure. Indeed \(f\) lies in the open set \(G\ne0\),
where the represented locus is dense in the restriction of its
closure. For any specified zero \(y\) we can choose
such a line through it. Evaluation at \(t=0\) gives \(F(f,y)=0\)
for every defining equation, as required.
\end{proof}

In particular the isotropic direction bound used for the cubic
gives the following for the two polynomials of
Proposition~\ref{prop:treerank} in every characteristic other
than two:
\[
                       \underline{\dc}\ge\lceil M/2\rceil .
\]
Indeed an affine space of zeros through the tree point has
direction space contained in the tangent hyperplane and totally
isotropic there. That hyperplane has dimension \(M-1\) and
radical dimension one. Its totally isotropic subspaces have
dimension at most \(1+\lfloor(M-2)/2\rfloor\). One may work
over an algebraic closure of \(k((t))\), since a coefficient
closure relation persists on extension of algebraically closed
fields. To see the latter assertion, decompose any polynomial
equation of the extended parametrized image in a basis of the
span of its coefficients over the old field. The parameter
identities hold separately for each old-field coefficient
polynomial, and therefore on the old closure.

\begin{theorem}\label{thm:weightedju}
Let \(m\ge4\), with characteristic zero or prime characteristic
\(p>3\) satisfying \(p\ge m-2\). In the ordinary and symmetric
cases respectively put
\[
 (N,d)=\big((m-1)^2,(m-2)^2\big),\qquad
 (N,d)=\big(m(m-1)/2,(m-1)(m-2)/2\big).
\]
In characteristic zero put \(b=0,\ \delta=1\).
Otherwise put \(b=\lfloor(m-1)^2/p\rfloor\) and
\(\delta=\mathbf1_{p>m-2}\). Then for the corresponding
permanent
\[
 \underline{\dc}\ \ge\
 d+\delta-\left\lfloor\frac{N+b-\mathbf1_{b=0}}3\right\rfloor .
\]
\end{theorem}

\begin{proof}
At the matrix \(J-mE_{11}\), with \(J\) all ones, use the
space \(K\) of perturbations supported on the peripheral
\((m-1)\)-square with zero row and column sums. For the symmetric
case require also symmetry. In either case one can fill the last
row and column from the preceding square, so the dimension is \(d\).
The space is in the differential kernel. Indeed the derivative
in each independent ordinary peripheral entry is \(-(m-2)!\).
When \(\delta=1\) the point is smooth also in the symmetric
space, since a diagonal peripheral entry has that derivative.

By Lemma~\ref{lem:allaffine}, if the border order is \(n\) there
is a direction space \(L\) of codimension at most \(n\) giving
zeros through this point. Write \(W=L\cap K\). Intersecting
inside the differential kernel yields
\(\dim W\ge d+\delta-n\).
For \(Z\in W\) its entries satisfy
\begin{equation}\label{eq:moments}
 \sum z_{ij}=\sum z_{ij}^2=\sum z_{ij}^3=0,
\end{equation}
counting both orientations. Here is the calculation of
Ju~\cite[pp.~12--13]{Ju2026v1Read} with the field restrictions
made explicit. For \(j=2,3\) the coefficient of \(t^j\) in
the perturbed permanent is \(-j(m-1-j)!\) times the sum of
the permanents of the \(j\)-square submatrices of \(Z\).
Indeed the remaining all-ones matrix with the exceptional entry
has permanent \((m-j)!-m(m-1-j)!\).
The submatrix sum is \(1/j!\) times the ordered sum of products
on distinct rows and distinct columns. Impose these two
distinctness conditions by inclusion-exclusion. For \(j=2\)
the row indicator is \(1-\mathbf1_{i_1=i_2}\). For \(j=3\)
it is \(1-\sum_{a<b}\mathbf1_{i_a=i_b}
+2\mathbf1_{i_1=i_2=i_3}\), and likewise for columns.
Any singleton row or column in the equality conditions makes
the sum zero by the corresponding line sums. Only the two
full equalities survive. The coefficients are therefore
\(-(m-3)!\sum z_{ij}^2\) and \(-2(m-4)!\sum z_{ij}^3\).
These factors are invertible under the hypotheses.

Use the \(N\) independent coordinates with weights \(\mu_i=1\)
in the ordinary case, and weights one on the diagonal and two
off it in the symmetric case. In the nondegenerate pairing
\(\langle x,y\rangle=\sum_i\mu_i x_i y_i\), polarization of
\eqref{eq:moments} gives \(W\perp B\), where \(A=\langle
\mathbf1\rangle+W\) and \(B=A^2\). Products of subspaces denote
linear spans of coordinatewise products. Set
\[
 S=\{s:sB\subseteq B\},\qquad C=SW,\qquad D'=S+C.
\]
Then \(S\subseteq B,\ W\subseteq C\subseteq B^\perp\),
since \(\langle sw,z\rangle=\langle w,sz\rangle\) for \(z\in B\).
Also \(D'=SA\), so \((D')^2=SB=B\).
By the linear Kneser inequality
\cite[Theorem~3.3, p.~7]{MirandolaZemor2015v2Read},
\[
 \dim B\ge2\dim D'-\dim S,\qquad
 N\ge3\dim C+\dim S-2e,\qquad e=\dim(S\cap C).
\]

The unital algebra \(S\) consists of functions constant on
blocks of a partition. Indeed identify coordinates agreeing
on \(S\), choose an element separating the finitely many
distinct classes over the infinite field, and interpolate their
indicators. On this basis the restricted pairing has as diagonal
entries the total weights of the blocks. Thus \(e\), bounded
by its radical dimension, is at most \(b\). Each vanishing block
in positive characteristic uses at least \(p\) of the total
integer weight \((m-1)^2\). As \(\dim S\ge\max\{1,e\}\), we have
\(3\dim W\le N+b-\mathbf1_{b=0}\). This proves the formula.
\end{proof}

The ordinary characteristic-zero formula is precisely the bound
of Ju~\cite[Theorem~1.3]{Ju2026v1Read}. The argument above also
counts symmetric variables with their multiplicities. In the
indicated range of positive characteristics \(b=O(m)\). Thus
the leading lower bound is two thirds of the number of independent
variables in both cases. This use of three moments requires the
factorials in the proof. The tree argument for the one-half
bound has no such restriction.

\subsection{One equation on the peripheral square}

In the preceding proof a space of codimension \(2r-1\) in
the ordinary peripheral block enforced the moment equations,
where \(r=m-1\). We can impose just one equation. Completing
the squares and the cubes simultaneously then costs extra coordinates
in the product argument. The dimension we gain exceeds that cost.

\begin{theorem}\label{thm:total}
In characteristic zero, for \(r=m-1\ge9\),
\[
 \underline{\dc}(\per_m)\ge
 \left\lceil\frac{2r^2-2r+1}{3}\right\rceil,\qquad
 \underline{\dc}(\sper_m)\ge
 \left\lceil\frac{r^2+1}{3}\right\rceil.
\]
In characteristic \(p>3\), \(p\ge m-2\), \(m\ge4\), put
\(u=m-1\) unless \(p=m-1\), in which case put \(u=m\).
Put \(\epsilon=1\) for \(p>m-1\) and \(0\) otherwise. With
\((R,a)=(u^2,2u)\) for the ordinary and
\((R,a)=(u(u+1)/2,u)\) for the symmetric permanent, one has
\[
 \underline{\dc}\ge R-1+\epsilon-
 \left\lfloor\frac{R+2a+\lfloor u^2/p\rfloor}{3}\right\rfloor .
\]
\end{theorem}

\begin{proof}
Put \(u=r\) in characteristic zero and set \(\epsilon=1\).
At \(J-mE_{11}\) vary the peripheral square by a matrix \(B\)
of total sum zero, symmetric if required. When \(p=m-1\), use
instead the whole square at \(J\). This is a zero since \(m!=0\).
In both cases the variation space has dimension \(R-1\) and
is in the differential kernel. As before its intersection \(W\)
with the directions of an affine space of zeros satisfies
\[
 \dim W\ge R-1+\epsilon-n,\qquad
 S_2(B)=S_3(B)=0\quad(B\in W),
\]
where \(n\) is the border order and \(S_j\) is the sum of all
\(j\)-square subpermanents. At \(J\) the coefficients are
\((m-j)!S_j\), with nonzero factorials for both \(j=2,3\).
The incidence proof allows this multiple zero.

Let \(z_i=\sum_j B_{ij}\), \(c_j=\sum_i B_{ij}\) and
\(U_k=\sum_i z_i^k+\sum_j c_j^k\). Counting both orientations
as before gives
\begin{align*}
 2S_2&=\sum B_{ij}^2-U_2,\\
 6S_3&=4\sum B_{ij}^3+2U_3
      -6\sum B_{ij}^2(z_i+c_j)+6\sum B_{ij}z_i c_j .
\end{align*}
Indeed, in the cubic inclusion--exclusion two triple equalities
give the first term. One triple alone gives the second. A triple
and a pair give the third. Two pairs sharing just one position
give the last. All remaining cases leave an entire entry free,
giving a factor of the total sum.

Set \(X_{ij}=B_{ij}-(z_i+c_j)/2\). Expanding powers and using
\(\sum z_i=\sum c_j=0\) gives
\begin{equation}\label{eq:shift}
 2S_2=\sum X_{ij}^2-\frac u4 U_2,\qquad
 \frac32 S_3=\sum X_{ij}^3+\frac{u-2}8 U_3.
\end{equation}
Use the \(R\) independent entries of \(X\) with their ordinary
multiplicities. Adjoin the lists
\[
 -\frac{u-2}{2u}z,\quad -\frac{u-2}{2u}c,
 \qquad\text{each of weight }-\frac{u^3}{(u-2)^2}
 \text{ per coordinate}.
\]
In the symmetric case combine the identical lists at twice the
weight. The choice of \(u\) ensures \(u(u-2)\ne0\) in the field.
These coordinates recover \(z,c\) and hence \(B\), so the map is
injective. Their first weighted moment vanishes and their second
and third are exactly the right sides of \eqref{eq:shift}.

Apply the product-space argument of Theorem~\ref{thm:weightedju}
in the new \(R+a\) coordinates. In positive characteristic at most
\(a\) blocks touch an added entry, and at most
\(\lfloor u^2/p\rfloor\) other blocks have total weight zero.
This proves the stated estimate. In characteristic zero let
\(s=1\) or \(2\) according as the matrix is ordinary or symmetric.
A block of weight zero would use original weight at least
\[
 \frac{s u^3}{\gcd(su^3,(u-2)^2)}\ \ge\ \frac{u^3}{8}.
\]
Indeed the gcd with \(u^3\) has no odd prime divisor. For \(4\mid u\)
the square has 2-adic valuation two, and for \(u\equiv2\bmod4\)
the cube has valuation three. Multiplication by \(s\) increases
the gcd by a factor at most \(s\). For \(u\ge9\) the required
original weight exceeds the available \(u^2\). Hence
\(3\dim W\le R+a-1\), as claimed.
\end{proof}

\subsection{Varying the first row}

In the ordinary case one further list of coordinates suffices
to free \(r-1\) additional entries. The computation depends on
using the same shifted coordinates for the two nontrivial moments.

\begin{theorem}\label{thm:freerow}
In characteristic zero, for \(r=m-1\ge9\),
\[
 \underline{\dc}(\per_m)\ge
 \left\lceil\frac{6r^2-r+3}{9}\right\rceil .
\]
\end{theorem}
\begin{proof}
Put \(t=r-2\) and consider perturbations of \(J-mE_{11}\) by
\[
 Z=\begin{pmatrix}0&a^{\mathsf T}\\0&B\end{pmatrix},
 \qquad \sum_j a_j=\sum_{i,j}B_{ij}=0.
\]
This is an \((r^2+r-2)\)-dimensional subspace of the tangent
hyperplane. Thus the intersection \(W\) with the affine directions
as above has dimension at least \(r^2+r-1-n\).
Divide the second and third coefficients in the direction \(Z\)
by \(-(r-2)!\) and \(-2(r-3)!\), respectively. The resulting forms
are
\begin{align*}
 Q&=2S_2(B)+(r-1)\sum_j a_j c_j,\\
 P&=\tfrac32 S_3(B)
   +\frac t2\sum_j a_j
   \left(\sum_i B_{ij}^2-\sum_i z_i B_{ij}-c_j^2\right).
\end{align*}
In fact the first-row term at column \(j\) leaves an all-ones
matrix with the perturbation \(B\) missing column \(j\) and
with a zero perturbation column. Its linear coefficient is
\(-(r-1)!\,c_j\). The quadratic coefficient is \((r-2)!\)
times the sum of two-square subpermanents after the deletion.
By the distinct-row and distinct-column expansion this sum is
\(S_2(B)+c_j^2+\sum_i z_i B_{ij}-\sum_i B_{ij}^2\).
The common summand drops out.

Write
\[
 \ell_j=\frac t6a_j-\frac{c_j}2,\quad h_j=\ell_j+c_j,\quad
 X_{ij}=B_{ij}-z_i/2+\ell_j,\qquad
 A=\frac{2r-1}t,\quad D=\frac{r+1}t .
\]
Then
\begin{align*}
 Q&=\sum X_{ij}^2-\frac r4\sum z_i^2
       +A\sum h_j^2-(r-1)D\sum\ell_j^2,\\
 P&=\sum X_{ij}^3+\frac t8\sum z_i^3
       -\sum h_j^3-(r-1)\sum\ell_j^3 .
\end{align*}
For the quadratic identity the column terms left after the shift
are \(-c_j^2-2c_j\ell_j-r\ell_j^2+(r-1)a_jc_j\).
Use \(a_j c_j=3(h_j^2-\ell_j^2)/t\).
For the cubic the terms with \(a_j B_{ij}^2\) and \(a_j z_i B_{ij}\)
are absorbed by \(X^3\). The remaining column terms are
\[
 \tfrac12 c_j^3-\tfrac t2 a_jc_j^2-3c_j\ell_j^2-r\ell_j^3
 =-h_j^3-(r-1)\ell_j^3 .
\]

Use the following \(r^2+3r\) coordinates, whose weighted power
sums of orders one, two and three are \(0,Q,P\).
\[
 \begin{array}{c|cccc}
 \text{coordinate}& X_{ij}&-t z_i/(2r)&-h_j/A&\ell_j/D\\ \hline
 \text{weight}&1&-r^3/t^2&A^3&-(r-1)D^3
 \end{array}
\]
They recover \(Z\) since \(c=h-\ell\). Write \(Y,P',Q'\) for the
lists after \(X\) in the table. Identify \(W\) with its image
in these \(N'=r^2+3r\) coordinates. We will use the linear relations
satisfied by this image to control the radical in the product-space
argument. Write \(S,C,e\) as in Theorem~\ref{thm:weightedju}, and put
\(k=\dim C-\dim W\). The ideal \(S\cap C\) of \(S\) has a basis
of \(e\) block indicators. Each has total weight zero since
\(C\perp\mathbf1\). At least one further block has nonzero weight,
since \(A^3-(r-1)D^3=-r\) makes the sum of all weights
\(-r^4/t^2\). Thus
\begin{equation}\label{eq:first-row-count}
 3\dim W\le N'-1+e-3k .
\end{equation}
All four lists sum to zero separately on \(W\), without weights.
In particular \(k\ge1\) if \(e>0\).

\paragraph{How many entries must an indicator use?}
For a block among these \(e\) let \(x,y,v,w\) count its entries
in \(X,Y,P',Q'\), respectively. The zero weight equation reads
\begin{equation}\label{eq:indicator-size}
 x=rw+\frac{r^3}{t^2}y-A^3(v-w),\qquad t\mid27(v-w),
\end{equation}
where the divisibility follows on clearing denominators modulo \(t\).
If \(v=w\), then \(y=0\). Indeed, for \(y>0\) the \(X\)-weight required
by the second term is at least \(r^3/8>r^2\), by the gcd estimate
in the proof of Theorem~\ref{thm:total}. Hence these blocks have
\((x,y,v,w)=(rj,0,j,j)\) for some \(j\ge1\).

If \(v\ne w\) and \(v+w\le5\), the only possibilities are
\[
  r=11,\qquad (x,y,v,w)=(73+11j,3,j,j+1),
                \qquad j=0,1,2.
\]
Here is a short reproducible integer calculation of the complete
list. It uses \(7\le t\le135\) by \eqref{eq:indicator-size}.
\begin{verbatim}
for t in range(7,136):
    r = t+2
    for v in range(6):
        for w in range(6-v):
            if v == w or 27*(v-w) % t: continue
            for y in range(r+1):
                a = r*w*t**3 + r**3*t*y - (2*r-1)**3*(v-w)
                x,rem = divmod(a,t**3)
                if rem == 0 and 0 <= x <= r*r:
                    print(r,x,y,v,w)
\end{verbatim}
At most one of these exceptional blocks fits, since \(2\cdot73>121\).
All blocks use at least two of the \(2r\) positions in \(P',Q'\)
except possibly this one. Thus \(e\le r\).

\paragraph{The row and column equations.}
The following relations hold on \(W\), by substitution:
\[
  \sum_j X_{ij}=rY_i,\qquad
  \Phi_j:=\sum_i X_{ij}+A P'_j-(r-1)D Q'_j=0 .
\]
Consider a block with counts \((rj,0,j,j)\) for \(j=1,2\).
On its indicator the components of \(\Phi\) sum to zero, since
\((r-1)D=r+A\). They can be negative only at the \(j\) positions
from \(Q'\). If \(\Phi\) vanishes there and everywhere else,
the \(X\)-entries must be exactly the \(j\) whole columns
at those positions, and \(P'\) must use the same positions.
Call such a block aligned.

Let \(u\) count the unaligned blocks of these two sizes together.
For each one, sum its negative components and normalize its vector
of residuals by a positive factor to make that sum \(-1\).
The \(u\) sets of negative positions are pairwise disjoint.
Apply their \(u\) summation maps to all the normalized vectors.
The resulting rational matrix has trace \(-u\) and absolute
column sums at most two. Over \(\mathbb C\) its eigenvalues
therefore have modulus at most two, and its rank is at least
\(u/2\). Rational minors give the same rank over the original
field. Since the map \(\Phi\) kills \(W\), we have \(u\le2k\).
If an exceptional block is present, then \(u\le2(k-1)\):
the sum of the \(Y\)-list kills \(W\) and these \(u\) indicators
but takes value three on the exceptional indicator.

\paragraph{A saving from an aligned block.}
If such a block of length \(l=j(r+2)\) occurs, project away its
coordinates. In the remaining blocks the sum of three times the
dimensions of the projections of \(C\) is at most
\(N'-1+e-(l+1)\). Indeed the spaces \(C\) and \(B\) of the
product-space proof split by the block idempotents. On any one
block the stabilizer of the projected square consists of the
scalars, since every stabilizer there extends by zero. The same
Kneser inequality gives \(3\dim C_{\rm block}\le l-1+2e_{\rm block}\)
with \(e_{\rm block}\) equal to one or zero according as its
indicator belongs to \(C\) or does not. At least one remaining
block has nonzero weight.

The kernel of the projection on \(W\) consists of vectors supported
on the selected block. If \(j=1\), the row equations and the zero
list sums kill every entry. This saves \(r+3\) in place of
\(3k\) in \eqref{eq:first-row-count}. If \(j=2\), the two columns
are opposites, as are the two entries of each of \(P'\) and \(Q'\).
The second weighted moment on the space of these vectors is a
nondegenerate diagonal form on \(r+2\) parameters, with coefficients
\(2,2A^3,-2(r-1)D^3\) on the three groups. The kernel is totally
isotropic and has dimension at most \(\lfloor(r+2)/2\rfloor\).
Thus the saving in this case is at least
\(2r+5-3\lfloor(r+2)/2\rfloor\ge r/2+2\).

\paragraph{Combining the bounds.}
We claim that
\[
                 3\dim W\le N'-1+r/3-3 .
\]
An aligned single column gives this at once from \(e\le r\).
If there is no such column, let \(u_1\) count the blocks with
\(j=1\). Then \(u_1\le u\). In the absence of an exceptional
block, counting \(P',Q'\) gives \(4e\le2r+2u_1\), so
\(e\le r/2+k\). If an aligned double column occurs, we obtain
\[
 e-\max\{3k,r/2+2\}
       \le r/6-4/3\le r/3-3\qquad(r\ge10).
\]
For \(r=9\) the left side in the dimension estimate, after subtracting
\(N'-1\), is integral and at most \(1/6\), which suffices.
If an exceptional block and an aligned double column both occur,
\(r=11\). At most \(48\) entries of \(X\) remain after the exceptional
block. A block with unequal \(v,w\) at \(r=11\) must have
\(y\equiv3(w-v)\pmod{81}\) by \eqref{eq:indicator-size}.
Since \(0\le y\le11\) and \(|w-v|\le11\), this forces \(w>v\)
and \(y\ge3\), hence \(x\ge73\). Every other block therefore
uses at least eleven entries of \(X\), so \(e\le5\), as needed.

It remains to consider the case without aligned blocks. Let
\(\eta\) indicate the presence of the exceptional block.
Counting the last two lists now gives
\[
    6e\le2r+4u+5\eta,\qquad u\le2(k-\eta).
\]
For \(k\ge2\) this gives \(e-3k\le r/3-5k/3-\eta/2\),
which suffices. For \(k=0\) we have \(e=0\). Suppose \(k=1\).
If \(e\le1\) the claim follows directly. Otherwise all the
indicator images modulo \(W\) are positive rational multiples
of one another, by taking the sum of all coordinates. An exceptional
indicator would have relatively prime list counts, since \(w-v=1\).
Every other one would therefore have counts an integer multiple
of its counts, impossible with only \(121\) positions in \(X\).
Nor can an unaligned indicator occur. Its negative column residual
would be negative in every other indicator at the same position,
which would use the same \(Q'\)-entry twice. Thus \(6e\le2r\).
This finishes the dimension estimate in every case.

Substitute \(N'=r^2+3r\) and \(\dim W\ge r^2+r-1-n\).
Rearranging gives the stated bound.
\end{proof}

At \(m=21\) the ordinary estimates from the three moment
arguments are \(229,254,265\), respectively. For the symmetric
permanent the first two give \(122,134\). All the ordinary
improvements concern the terms below quadratic order.
At \(J-mE_{11}\) the first three coefficients of the ordinary
permanent, used in this affine-space test, cannot improve the
leading constant \(2/3\), by
Ju~\cite[Proposition~3.4, p.~14]{Ju2026v1Read}.

\section{Large smooth sections of the permanent}
\label{sec:dc-smooth}

The Hessian argument uses one zero. For a different finite bound
one can arrange that \emph{all} projective zeros of a section
are smooth, and count a finite intersection with its polars.
For a smooth complex section of degree \(r\ge2\) in \(d\ge3\)
variables, Sheshadri \cite[Theorems~1.1--1.2, p.~3]{SheshadriSlices}
obtains a border determinantal lower bound of
\((r-1)(d-1)/(4\mathrm e)\). For instance, setting the off-diagonal
variables to zero in the homomorphism polynomial of a connected
bipartite multigraph in Section~\ref{sec:clique-homomorphisms}
leaves the sum of the \(r\)-th powers of the diagonal entries,
where \(r\) is the edge count. For the permanent the issue is to
obtain a smooth section of large degree in many variables at once.
OpenAI \cite[Propositions~3.1, 6.1 and~7.3]{OpenAICubicDet2026}
extracts a coefficient using a permanent of order \(11k-2q\).
For \(q=\lfloor(k-1)/3\rfloor\) the gradient estimate there
allows \(\binom{q+2}{2}-k\) variables in a smooth section.
We use two rows per position for the coefficient extraction and
a rectangular set of monomials on the adjugate scheme. Varying
the spectrum of the pencil then removes the loss of \(k\)
in the dimension count.

\begin{theorem}[A smooth restriction with two prescribed counts]
\label{thm:dc-smooth}
Let \(a,b\ge1\) and \(k\ge a+b+2\) be integers. Put
\[
 h=a+b,\qquad r=k-h,\qquad d=(a+1)(b+1).
\]
Over \(\mathbb C\), an affine restriction of \(\per_{3k+h}\) is
a homogeneous form of degree \(r\) in \(d\) variables defining a
smooth hypersurface in \(\mathbb P^{d-1}\).
Over any algebraically closed field the analogous statement holds
for a linear restriction of the coefficient
\[
 [s^a t^b]\det(X+sI+tD),\qquad
 D=\operatorname{diag}(\theta_1,\ldots,\theta_k),
\]
for general \(\theta\), where \(X\) is a \(k\)-square variable matrix.
\end{theorem}

\subsection{Two rows per position}

Write \(\boldsymbol J\) for the \(k\times h\) all-ones matrix.
Let \(U\) have \(a\) rows of \(k\) ones and \(b\) rows equal to
\((\theta_1,\ldots,\theta_k)\). Over the integers there is an
identity
\begin{equation}\label{eq:dc-selector}
 \per_{3k+h}
 \begin{pmatrix}
 X&0&-I&0\\
 I&I&I&\boldsymbol J\\
 -I&I&I&-\boldsymbol J\\
 0&U&0&0
 \end{pmatrix}
 =2^k a!\,b!\,h!\,[s^a t^b]\per_k(X+sI+tD).
\end{equation}
In particular the coefficient can be realized by scaling one row
over \(\mathbb C\). The identity also holds when either count
is zero. We use its scalar division only in characteristic zero.

\begin{proof}
Call the four column blocks \(Y,C,E,Z\). Pair rows \(i\) of
the second and third block rows. The entries of this pair have
opposite signs on \(Y_i\) and \(Z\), and equal signs on \(C_i,E_i\).
Sum the two assignments of any two distinct columns to the pair.
If just one column comes from the opposite-sign group their
contributions cancel. The nonzero possibilities are
\[
 \begin{array}{c|c|c}
 \text{columns of the pair}&\text{sum}&
      \text{columns left for the first and last block rows}\\ \hline
 C_i,E_i& 2 &Y_i\\
 Y_i,Z_j&-2 &C_i,E_i\\
 Z_j,Z_{j'}\ (j\ne j')&-2 &Y_i,C_i,E_i .
 \end{array}
\]
Every pair in the last two rows leaves \(C_i\) to \(U\) and
\(E_i\) to the entry \(-1\) in the first block row. There are
exactly \(h\) such pairs, because the \(h\) rows of \(U\) use
precisely the free \(C_i\). Each such pair uses at least one of
the \(h\) columns in \(Z\). This rules out the last row of the
table and gives \(h!\) bijections onto \(Z\).

Thus each selected position consumes its own row and column of
\(X\) and contributes a sign from \(-I\) that cancels the sign of
the pair. On a given selected set \(S\) of size \(h\), the
assignments of \(U\) have total weight
\(a!b!\sum_{B\subseteq S,\ |B|=b}\prod_{i\in B}\theta_i\).
The remaining contribution is \(\per(X_{S^c,S^c})\).
Summing over \(S\) proves \eqref{eq:dc-selector}.
\end{proof}

\subsection{A rectangle of independent functions}

Work over an algebraically closed field \(K\) of arbitrary
characteristic and assume the \(\theta_i\) are distinct. Set
\[
 G_D(X)=[s^at^b]\det(X+sI+tD),\quad c=r-1,\qquad
 M=sI+tD+uX,\quad C_X=V(\det M)\subset\mathbb P^2_K .
\]
Let \(Z_X\) be cut out by all entries of \(\operatorname{adj}M\).
The curve is reduced, and \(Z_X\) is finite and disjoint from
\(u=0\). Indeed, at infinity the determinant is the squarefree
product of the \(s+t\theta_i\) and the matrix has corank one at
each of its roots. Every component meets that line.

We use the following results about this pencil from OpenAI
\cite[Lemma~4.2, Proposition~5.2, Lemma~6.2 and Proposition~6.5,
pp.~13--22]{OpenAICubicDet2026}, also proved over arbitrary
characteristic by Sheshadri
\cite[Lemmas~B.1 and~B.3--B.5, pp.~13--15]{SheshadriOdd2026}.
These statements about the pencil are independent of \(a,b\).
\begin{enumerate}
\item Every degree-\((k-1)\) form vanishing on \(Z_X\) as a scheme
is a constant linear combination of the entries of the adjugate.
\item The length of \(Z_X\) is at most the normalization defect
\(\delta(C_X)\), the length of the quotient of the normalization
sheaf by the structure sheaf.
\item Reduced plane curves of degree \(k\) with defect at least
\(d\) form a constructible locus of dimension at most
\(k(k+3)/2-d\) in the projective linear system. For fixed
\(D\) the matrices giving any one such curve have dimension at
most \(k(k-1)/2\).
\end{enumerate}

\begin{lemma}\label{lem:dc-rectangle}
If \(\nabla G_D(X)=0\), the \((a+1)(b+1)\) functions
\[
 (s/u)^i(t/u)^j,\qquad 0\le i\le a,\quad0\le j\le b,
\]
are linearly independent on the scheme \(Z_X\).
\end{lemma}
\begin{proof}
Differentiating \(\det M\) in the entries of \(X\) gives
\(u(\operatorname{adj}M)^{\mathsf T}\). Hence
\([s^at^bu^c]\) annihilates every degree-\((k-1)\) form vanishing
on \(Z_X\), by the first pencil result.

Suppose a nonzero combination of the displayed functions vanishes.
Choose a term \((i,j)\) of largest total degree \(e=i+j\)
with nonzero coefficient. Homogenize the relation to degree \(e\)
using \(u\). This gives a form vanishing on \(Z_X\), since \(u\)
never vanishes there. Multiply it by
\(s^{a-i}t^{b-j}u^c\). The product has degree \(k-1\), and its
selected coefficient is exactly the chosen nonzero coefficient.
This contradicts annihilation.
\end{proof}

The use of the largest occupied degree is essential to this test.
It allows the entire rectangle without requiring \(c\ge a+b\).
The same reasoning is related to the monomial apolar length bound
of Ranestad and Schreyer \cite[Proposition~1 and Corollary~2,
pp.~1--2]{RanestadSchreyerRank}. Here the avoided line is specified
by the pencil, and coefficient extraction works even when
differentiating a monomial repeatedly would kill it in the ground
field. The dimension of functions on the finite scheme is its
length, so \(\delta(C_X)\ge d\).

\subsection{Recovering the diagonal parameters from the curve}

\begin{proof}[Proof of Theorem~\ref{thm:dc-smooth}]
Let \(\theta\) vary over the open set of distinct \(k\)-tuples.
Map the locus of pairs \((\theta,X)\) with \(\nabla G_D(X)=0\)
to the plane linear system by sending a pair to \(C_X\).
The coefficient of \(s^k\) is one. Restricting the equation
of the curve to \(u=0\) therefore recovers the unordered list of
\(\theta_i\). For any fixed curve only finitely many ordered
lists occur. The bound on a fiber for fixed \(D\) consequently
bounds the whole fiber. By Lemma~\ref{lem:dc-rectangle} and the
last pencil result, the locus of pairs has dimension at most
\[
  \left(\frac{k(k+3)}2-d\right)+\frac{k(k-1)}2
       = k^2+k-d.
\]
Discard the closures of the images of components not dominating
the parameter space. The generic fiber dimension theorem on each
remaining component gives
\begin{equation}\label{eq:dc-generic-gradient}
 \dim V(\nabla G_D)\le k^2-d
 \qquad\text{for general }\theta .
\end{equation}
This step uses variation of the parameters. It gives no such
claim for every prescribed \(D\).

In characteristic two the determinant coefficient equals the
permanent coefficient. For the latter, use the integral family of
all its partial derivatives, projectivized in the \(X\) variables.
Its projection to the parameter scheme over \(\mathbb Z\) is
proper. The upper bound \(k^2-1-d\) on projective fiber dimension
holds on an open set containing a characteristic-two point by
\eqref{eq:dc-generic-gradient}. The base is integral, so this open
set meets the complex fiber. This is the transfer of
\cite[Lemma~7.1, pp.~22--23]{OpenAICubicDet2026}. It is the
coefficient polynomial, before the scalar in
\eqref{eq:dc-selector}, that is reduced modulo two.

For either coefficient under consideration, set \(v=k^2\).
The projective singular locus has dimension at most \(v-1-d\).
A general vector \(d\)-plane avoids it projectively. Indeed the
incidence has dimension at most
\(v-1-d+(d-1)(v-d)=d(v-d)-1\).
Over the smooth locus the incidence of nontransverse planes has
dimension at most \(v-2+(d-1)(v-d-1)=d(v-d)-1\), since such
a plane must contain the point and lie in its tangent hyperplane.
Both dimensions are strictly below that of the Grassmannian.
Thus the restriction is nonzero and smooth projectively, as in
\cite[Proposition~7.2, p.~24]{OpenAICubicDet2026}.
Only containment of the singular locus in the gradient locus
is used, even if the characteristic divides \(r\).
Compose the complex linear section with \eqref{eq:dc-selector}
and scale one row. This proves the theorem.
\end{proof}

\subsection{Finite bounds for determinants and Pfaffians}

Here \(\underline{\dc}\) denotes border order for affine matrices
and \(\underline{\operatorname{pc}}\) the analogous least \(n\)
for alternating matrices of order \(2n\) with the Pfaffian in
place of the determinant. The closures are in the full polynomial
coefficient space over the indicated algebraically closed field.
They allow inhomogeneous approximants. Write subscripts \(z\)
on the two measures when the entries may instead be polynomials
of total degree at most \(z\).

\begin{corollary}\label{cor:dc-finite-polar}
Use either row of the following table for \(\per_m\).
In the second row \(p\) is odd, \(k\ge4\), and
\(q=\lfloor(k-1)/3\rfloor\).
\[
 \begin{array}{c|c|c|c}
 \text{field}&\text{size condition}&r&d\\ \hline
 \mathbb C & m\ge3k+a+b & k-a-b &(a+1)(b+1)\\
 \overline K,\ \operatorname{char}K=p
          & m\ge(5p+38)k & k-2q &(q+1)^2
 \end{array}
\]
The first row uses the parameters of Theorem~\ref{thm:dc-smooth}.
Then
\begin{align}
 \underline{\dc}(\per_m)&\ge
          \frac{(r-1)(d-1)}{4\mathrm e}+\frac12 ,
 &\underline{\operatorname{pc}}(\per_m)&\ge
          \frac{(r-1)(d-1)}{8\mathrm e}+\frac34 .
 \label{eq:dc-finite-polar}
\end{align}
For \(1\le z\le\eta r\), \(0<\eta<1\), put
\(L_\eta=\ln(2/(1+\eta))\). The corresponding bounds are
\[
 \underline{\dc}_z(\per_m)\ge
 \frac{(d-1)(1-\eta)L_\eta r}{8z}+\frac12,\qquad
 \underline{\operatorname{pc}}_z(\per_m)\ge
 \frac{(d-1)(1-\eta)L_\eta r}{16z}+\frac34 .
\]
In particular, for \(j=\lfloor m/36\rfloor\ge1\),
\begin{equation}\label{eq:dc-36}
 \underline{\dc}_{\mathbb C}(\per_m)
 \ge \frac{(4j-1)(9j^2+6j)}{4\mathrm e}+\frac12 .
\end{equation}
\end{corollary}

\begin{proof}
In the first row use the permanent section in
Theorem~\ref{thm:dc-smooth}. In the second, apply its determinant
statement with \(a=b=q\), then use Sheshadri's permanent
representation of that coefficient in odd characteristic
\cite[Theorem~4.3(ii), pp.~6--7]{SheshadriOdd2026}.
In both cases padding with an identity matrix reaches order \(m\).
The substitutions are fixed affine maps, hence induce linear maps
on coefficient spaces and preserve the entry-degree bound.

The resulting smooth form has \(d\) variables and degree \(r\).
Apply \cite[Theorem~3.1(i)--(ii), p.~4]{SheshadriOdd2026}.
For instance the necessary inequality for affine determinant order
\(n\) is
\[
 r(r-1)^{d-2}\le 2^{d-2}\binom{2n-1}{d-1}.
\]
It counts the polar scheme with multiplicities. Replacing \(2n-1\)
by \(4n-3\) gives the Pfaffian test. The complex determinant
argument is also in \cite[Theorem~2.3 and Section~8]{OpenAICubicDet2026}.
For \eqref{eq:dc-36} choose \(k=10j,\ a=b=3j\), so that
\(3k+a+b=36j\), \(r=4j\) and \(d=(3j+1)^2\).
\end{proof}

The leading coefficient in \eqref{eq:dc-36} is
\(1/(5184\mathrm e)\). The choice of proportions maximizes
that coefficient within the first row and the estimate
\eqref{eq:dc-finite-polar}. At fixed \(a+b\) the product is largest
when the two counts differ by at most one. For \(a=b=xk\) the
quantity to maximize is \(x^2(1-2x)/(3+2x)^3\) on \([0,1/2]\).
Its derivative is \(2x(3-10x)/(3+2x)^4\).
For a concrete comparison the bound exceeds \(2m^2/3\) for every
\(m\ge9720\). Indeed \(j\ge270\), \(m<36(j+1)\), and
\[
 (4j-1)(9j^2+6j)\ge36j^3>
  11\cdot864(j+1)^2>4\mathrm e\cdot(2m^2/3).
\]
Here \(4\mathrm e<11\). At small orders the bounds from a single
point can be stronger.

\subsection{An affine count with both kernel equations}

For the complex determinant case we give a second route to the
constant in \eqref{eq:dc-finite-polar}. The multihomogeneous
coefficient estimate of \cite[Proposition~8.3, pp.~28--31]{OpenAICubicDet2026}
is sharper. The following argument uses only an affine count
of simple zeros and keeps both full kernel equations. One
additional variable accounts for their dependence. This also
gives a test with an arbitrary degree bound on the matrix entries.

\begin{lemma}[Weighted affine count]\label{lem:dc-weighted-count}
For \(N\) equations in \(N\) complex variables with positive
integer variable weights \(w_j\) and weighted degrees at most
\(D_i\), any finite collection of \(M\) simple common zeros satisfies
\(M\prod_jw_j\le\prod_i D_i\).
\end{lemma}
\begin{proof}
For ordinary degrees \(E_i\), first perturb equation \(i\) by
adding \(\epsilon X_i^{E_i+1}\) for small nonzero \(\epsilon\).
The selected simple zeros persist in disjoint neighborhoods by
the implicit function theorem. On these perturbed zeros, replacing
\(X_i^{E_i+1}\) by the negative original polynomial divided by
\(\epsilon\) strictly lowers total degree. Consequently the
monomials with exponents at most \(E_i\) in each variable span
all polynomial functions on the selected set. Coordinate
separators multiplied over the other points give its individual
indicator functions. This proves \(M\le\prod_i(E_i+1)\), even
if the original zero locus has components of positive dimension.

Now choose a complex number \(b\) different from every coordinate
of every selected zero. Substitute \(X_j=Z_j^{mw_j}+b\) with
\(m\) a positive integer. The ordinary degrees are at most \(mD_i\).
Every selected point has \(\prod_j(mw_j)\) distinct lifts with
invertible substitution Jacobian. Thus
\(M m^N\prod_j w_j\le\prod_i(mD_i+1)\). Divide by \(m^N\)
and let \(m\) tend to infinity.
\end{proof}

\begin{proposition}[A normalized polar test]\label{prop:dc-polar-test}
Let \(F\) be a complex form of degree \(r\ge2\) in \(d=h+2\)
variables defining a smooth projective hypersurface. If \(F\)
is in the closure of determinants of order \(n\) with entries
of degree at most \(z\ge1\), then for every real \(x>0\),
\begin{equation}\label{eq:dc-polar-test}
 r(r-1)^h x^{h+1}\le
            (1+zx)^{2n-1}\bigl(2+(z-1)x\bigr)^h.
\end{equation}
\end{proposition}

\begin{proof}
Choose directions \(w_1,\ldots,w_h\) and a linear form \(l\) so
that \(F=0,\ l=1,\ \partial_{w_i}F=0\) have \(r(r-1)^h\)
distinct simple solutions
\cite[Lemma~8.1, pp.~26--27]{OpenAICubicDet2026}.
Over \(\mathbb C\) a polynomial image of an affine space is
constructible and its Euclidean and Zariski closures agree.
We can therefore choose one nearby determinant \(f=\det A\)
for which these simple zeros persist. The implicit function
theorem applies to the coefficients of the full polynomials,
with the degrees bounded by \(\max(r,nz)\).
At all selected solutions \(df\ne0\), so \(A\) has corank one.
Use linear forms \(\lambda,\mu\) nonvanishing on the finitely
many respective right and left kernel lines. Write
\(B_i=\partial_{w_i}A\). In the original variables \(y\),
kernel vectors \(u,v\) and a scalar \(t\), impose
\[
 Au=0,\quad v^{\mathsf T}A=t\lambda,\quad
 v^{\mathsf T}B_i u=0\ (1\le i\le h),\qquad
 l(y)=\lambda(u)=\mu(v)=1 .
\]
There are \(h+2n+3\) variables and as many equations. Each
selected point lifts with \(t=0\) and
\(\operatorname{adj}A=cuv^{\mathsf T}\), \(c\ne0\).

To check simplicity, let dots denote a vector in the kernel of
the lifted Jacobian. Multiplying the differentiated right kernel
equation by \(v^{\mathsf T}\) gives \(v^{\mathsf T}\dot A u=0\),
so \(\dot f=0\). Multiplying the differentiated left kernel
equation by \(u\) now gives \(\dot t=0\). Differentiate both
adjugate identities. For \(N=\operatorname{adj}A\) they imply
that
\[
 \dot N-c\dot u v^{\mathsf T}-cu\dot v^{\mathsf T}
\]
is killed by \(A\) on both sides. It must equal
\(\kappa uv^{\mathsf T}\) for a scalar \(\kappa\).
Jacobi's formula consequently gives
\[
 (\partial_{w_i} f)^{\displaystyle\cdot}
 =\operatorname{tr}(\dot N B_i+N\dot B_i)
 =\kappa v^{\mathsf T}B_i u+
       c\,(v^{\mathsf T}B_i u)^{\displaystyle\cdot}=0 .
\]
The \(\dot B_i\) term is needed for polynomial entries.
The original simple Jacobian and \(l(\dot y)=0\) force
\(\dot y=0\). The remaining variations lie in the two kernel
lines and are killed by the normalizations.

Give \(y\) weight \(P\), both kernel vectors weight \(Q\), and
\(t\) weight \(zP+Q\), for positive integers \(P,Q\).
Lemma~\ref{lem:dc-weighted-count} gives
\[
 r(r-1)^h P^{h+2}Q^{2n}(zP+Q)
 \le (zP+Q)^{2n}\bigl((z-1)P+2Q\bigr)^h P Q^2.
\]
Cancel and set \(x=P/Q\). Continuity supplies all positive \(x\).
\end{proof}

For \(z=1\), put \(s=h+1,\ b=2n-1\).
Letting \(x\) tend to infinity in \eqref{eq:dc-polar-test} forces
\(b\ge s\). If \(b=s\), it also gives
\((r-1)^s\le2^{s-1}\). If \(b>s\), put \(x=s/(b-s)\).
Since \((1+s/(b-s))^{(b-s)/s}\le\mathrm e\), we have
\[
 (r-1)s\le 2^{1-1/s} b\,\mathrm e\le 2 b\,\mathrm e.
\]
The same final inequality holds at \(b=s\), giving the affine
determinant estimate of \eqref{eq:dc-finite-polar}.

\section{How the finite bounds compare with circuit lower bounds}
\label{sec:finite-asymptotic-dc}

The comparison with unrestricted circuits works also for the
symmetric permanent, including when one takes closure only in the
desired degree. We give the map explicitly because the usual
identity with a square requires care in a closure.

\begin{proposition}\label{prop:dc-symmetric-transfer}
In characteristic different from two, let \(s=\lfloor m/2\rfloor\ge2\)
and \(a_s=s+2+5\lceil\log_2(s+1)\rceil\). Then
\[
 B_s(\per_s)\ \le\ B_{\rm all}(\sper_m)+a_s
                  \ \le\ m\bigl(2B_m(\sper_m)+3\bigr)+a_s .
\]
Consequently, writing
\(u=\log_2m\), both \(P_m=\per_m\) and \(P_m=\sper_m\) satisfy
\[
 \log_2\dc_{[m]}(P_m)\ \ge\
 \begin{cases}
  c\,u^{3/2}/(\log_2 u)^{1/4}&(m\ge m_0),\\
  c\,u^2/(\log_2 u)^2 &(m\ge m_\chi).
 \end{cases}
\]
Here \(\dc_{[m]}\) is the degree-component determinantal order of
Chapter~I, \(c,m_0\) are absolute, and \(m_\chi\) may depend
on the characteristic. These are simultaneous lower bounds
where both thresholds hold.
Both estimates also hold, with adjusted absolute constants, for
\(\log_2 B_{\rm all}(G)\) and \(\log_2\underline{\dc}(G)\) whenever
\(G\ne0\) is a polynomial multiple of \(P_m\) in which \(P_m\)
has positive multiplicity invertible in the field. There is no
bound on the degree or number of extra variables of the multiplier.
\end{proposition}
\paragraph{Proof outline.}
The block substitution gives a square. Translate to the identity
and apply inverse square root iteration to the polynomial with
its constant reset to one. The iteration is defined on the entire
coefficient space and needs only one copy of the input circuit.
Irreducibility then lets us use the factor bound of Chapter~I.
\begin{proof}
For an \(s\)-square matrix \(X\) put \(A=I+X\). Then
\[
 \sper_{2s}\begin{pmatrix}0&A\\A^{\mathsf T}&0\end{pmatrix}
       =\per_s(A)^2 .
\]
Each permutation must exchange the two blocks, giving two
independent bijections. Adjoin a \(1\)-square identity block for
odd \(m\).

For an arbitrary circuit output make the same substitution and
call the result \(Q(X)\). Form \(U=Q+1-Q(0)\) by adding one
scalar. Use the inverse square root iteration of Brent
\cite[Lemma~3.9, equation~(3.34), p.~7]{BrentMultiplePrecision}
in the ideal of positive-degree terms,
\[
 V_0=1,\qquad V_{i+1}=\tfrac12 V_i(3-UV_i^2),\qquad
 E_i=1-UV_i^2,\qquad E_{i+1}=\tfrac14 E_i^2(3+E_i).
\]
After \(l=\lceil\log_2(s+1)\rceil\) steps \(E_l\) vanishes
through degree \(s\). At the symmetric permanent put
\(P=\per_s(I+X)\). Then \(U=P^2\) and \(1+PV_l\) is a unit
at zero, since its constant is two. Factoring \(E_l\) now
gives \(PV_l=1\) through degree \(s\). Thus
\([UV_l]_s=[P]_s=\per_s(X)\). All operations, including the
constant adjustment and final component projection, are polynomial
on the full coefficient space of any fixed degree bound, so the
same transfer holds in closure. There are \(s\) diagonal additions,
one constant adjustment, at most five operations per step and one
final multiplication. This proves the first inequality. The second
is Proposition~\ref{prop:approximation-maps}.

Apply Chapter~I, Theorems~\ref{thm:mean-width-complete-bound}
and~\ref{thm:complete-polynomial-border-bound} to the ordinary
permanent. The polynomial loss costs only \(O(u)\) in logarithms.
For the final step, Proposition~\ref{prop:determinant-degree-closure}
gives \(B_m(P_m)\le8n^4+2n^2m^2+1\) when the order is \(n\),
and \(n\ge m\).

For multiples, the ordinary permanent is irreducible by the
row and column argument of Corollary~\ref{cor:orbit-multiples}.
The symmetric permanent is linear in each diagonal variable,
and their product has coefficient one. A factorization partitions
the diagonal variables. For any pair \(i,j\), set all off-diagonal
variables except \(x_{ij}=x_{ji}\) to zero. The result is
\[
 (x_{ii}x_{jj}+x_{ij}^2)\prod_{a\ne i,j}x_{aa}.
\]
The binomial is primitive linear in \(x_{ii}\) with coprime
coefficients, hence irreducible. Both diagonal variables must
belong to the same factor, since the specialization preserves
every diagonal degree. Thus a second factor is independent of
all diagonal variables and divides the coefficient one.
Theorem~\ref{thm:multiple-transfer} gives the claimed circuit
bound for \(G\). For affine determinants specialize the extra
variables to constants preserving the multiplicity as in
Corollary~\ref{cor:orbit-multiples}. The full approximation
then uses at most \(8n^4+2n^2m^2+1\) operations on the remaining
variables. Since \(n\ge m\), this proves the order bound.
\end{proof}

The finite estimates in this chapter specify starting sizes and
work with explicit local obstructions. For example, the complex
border lower bound \(m^3/(5\,529\,600\,\mathrm e)\) for the ordinary
permanent in \cite[Theorem~1.1, p.~2]{OpenAICubicDet2026}
holds from \(m=1408\). With the coefficient selection in
\eqref{eq:dc-selector} and the dimension in
Theorem~\ref{thm:dc-smooth}, inequality~\eqref{eq:dc-36} holds
from \(m=36\). The asymptotic circuit method eventually
exceeds every fixed power, but its threshold need not allow a
comparison at a prescribed small size.

\paragraph{The mixed derivatives in a padded form.}
The Hessian test of Landsberg, Manivel and Ressayre
\cite[Lemma~2.4.1, pp.~474--475]{LandsbergManivelRessayre2013Read}
also applies to a padded form
\(P(u,\ell)=\ell^r R(u)\). Take \(R\) homogeneous of degree
\(m\ge2\), the variable \(\ell\) independent, and \(r\ge1\).
To separate the padding direction we first need the mixed
column. With \(g=\nabla R\) the Hessian is
\[
 H_P=\begin{pmatrix}
 \ell^r H_R&r\ell^{r-1}g\\
 r\ell^{r-1}g^{\mathsf T}&r(r-1)\ell^{r-2}R
 \end{pmatrix}.
\]
The lower-right entry is identically zero for \(r=1\).
For \(R=u_1^2+u_2^2+u_3^2\), \(r=1\) and \(u=(1,i,0)\)
over \(\C\), the mixed column is nonzero even on \(R=0\).

On \(\ell\ne0\) and with \(m-1\) invertible, put
\[
 T=\begin{pmatrix}
 I&-\dfrac{r}{(m-1)\ell}u\\0&1
 \end{pmatrix}.
\]
Euler's identity and \(H_Ru=(m-1)g\) give
\[
 T^{\mathsf T}H_PT
   =\diag\!\left(\ell^rH_R,
          -\frac{r(m+r-1)}{m-1}\ell^{r-2}R\right).
\]
In particular the ranks at \(R=0\) agree there. This uses no
inverse of \(H_R\).

This yields the divisibility criterion over \(\C\).
Let \(R\) be irreducible, with generic Hessian rank \(\kappa+2\)
on its zero set. Write \(t=\kappa+3\). Every \(t\)-minor of
\(H_P\) vanishes on the dense open part of this hypersurface
just considered, so is divisible by \(R\). Each determinant
term also contains \(\ell^{rt-2}\), since only one row and one
column can lose a power of \(\ell\) each. Now \(rt-2\ge r\)
and \(R,\ell\) are coprime. Cauchy--Binet therefore gives
divisibility by \(P\) for the Hessian determinant on every
fixed \(t\)-plane. For the converse, at a point of rank
\(\kappa+2\) on \(R=0\), choose a constant complement to the radical
in the \(u\)-directions. Its restricted determinant for \(R\)
is nonzero there. Padding multiplies that determinant by
\(\ell^{r(\kappa+2)}\), so divisibility fails on this
\((\kappa+2)\)-plane and hence on a general one.

\paragraph{The opposite inequality.}
For orientation, the upper bound \(\dc(\per_m)\le 2^m-1\)
of Grenet \cite[Lemma and Theorem, pp.~2--3]{Grenet2012AuthorRead}
is an integral identity using only variables and \(0,\pm1\).
Number layers from the empty set, indexed by zero. Give the arc
\(S\to S\cup\{j\}\), \(j\notin S\), weight \(x_{|S|+1,j}\).
Paths from the empty to the full set are permutations, with
their permanent monomials. For \(m\ge2\) identify the two
endpoints, add unit loops elsewhere, and for even \(m\) negate
the loops at singleton vertices. A cycle cover has one path
closed through the identified vertex, since all other nonloop
arcs increase cardinality. Its cycle sign is \((-1)^{m-1}\).
For even \(m\) the \(m-1\) unused singletons contribute the
opposite sign to the unsigned product, cancelling the cycle
sign. The determinant of the adjacency matrix is therefore the
permanent. For \(m=1\) use \([x_{11}]\).

\subsection{Specializing determinant orders independently of the ambient dimension}
\label{sec:good-orders}

An affine determinant may have every variable at every entry.
Counting variables syntactically, as for circuits, would make the
exceptional primes depend on the ambient space. Instead we reduce the
dimension by the rank of the first derivatives.

\begin{theorem}[Preserving finite determinant tests]\label{thm:good-orders}
Fix \(N\ge1\). Test an integral polynomial \(f\) at every order
\(1\le n\le N\) for membership in the full coefficient closure of
affine determinants. Also test \(f_{[j]}\) in the closure of their
degree-\(j\) components, \(0\le j\le n\). All tests use algebraic
closures. For \(j=n\) this includes the determinant orbit test in
every ambient dimension at least \(n^2\).

Put \(A=N^4\log_2(2N)\). Outside at most \(2^{O(A)}\) primes,
every positive answer in characteristic zero persists for every
integral \(f\). For any list of \(l\) such polynomials with
coefficients of absolute value at most \(2^H\), \(H\ge0\), every
answer is preserved outside at most \(l(1+H)2^{O(A)}\) primes.
In particular one prime of \(O(A+\log_2(l+1)+\log_2(1+H))\)
bits suffices for the list, independently of the ambient dimensions.
\end{theorem}

\paragraph{Proof outline.}
A determinant of order \(n\) and each of its components depend on
at most \(n^2\) linear forms. For a polynomial of sufficiently small
derivative rank, a restriction to coordinate variables recovers the
whole polynomial by a linear substitution. For the upper transfer
we can choose those coordinates \emph{after} reduction. For the
reverse transfer one failed restriction or one nonzero rank minor
suffices.

\begin{proof}
Exclude primes at most \(N\). At order \(n\) write \(r=n^2\) and
let \(g\) be the polynomial being tested. A full test with
\(\deg g>n\) fails. In that case preserve one nonzero coefficient
above degree \(n\) for the reverse transfer. Otherwise form the
matrix \(J_g\) whose columns list the coefficients of the first
partial derivatives of \(g\). Both the determinant and any fixed
degree component are polynomials in the \(r\) linear parts of the
entries. Thus \(\operatorname{rank}J_g\le r\) on each image and
by minors on its closure.

Suppose this rank is \(k\le r\) and choose \(k\) independent
columns indexed by \(I\). Let \(i_I\) be coordinate inclusion.
There is a linear map \(P\) onto these \(k\) coordinates satisfying
\[
 P i_I=1,\qquad J_g=J_g i_I P,\qquad g=(g\circ i_I)\circ P .
\]
Indeed take for \(P\) the matrix of the column expansions.
The directions of \(\ker P\) have zero derivative. In coordinates
adapted to this kernel every monomial involving a kernel coordinate
has nonzero exponent there of size at most \(n\), invertible in
the field. This proves independence of those coordinates and the
last equality, including the constant case \(k=0\). Both closure
tests are preserved by linear substitutions. Hence the test for
\(g\) is equivalent to that for \(g\circ i_I\), enlarged to \(r\)
variables by unused names.

Apply Theorem~\ref{thm:image-primes} of Chapter~I in precisely
\(r\) variables. For the coefficient map of an affine determinant
of order \(n\) or any one of its components we can take
\[
 \begin{gathered}
 h=r(r+1),\qquad b=0,\qquad d=\max(2,n),\\
 2^a\ge n!(r+1)^n,\qquad a=O(n\log_2(2n)).
 \end{gathered}
\]
The norm estimate counts the permutation and the term chosen in
each entry. Since \(h\log_2(2d)=O(A)\), the exceptional
integers have log size at most \((1+H)2^{O(A)}\).
For the top component the affine
constants disappear. When the ambient dimension is at least \(r\),
all tuples of \(r\) linear forms are in the closure of the independent
tuples, which are the substitutions from invertible changes of
variables. Thus the top test is exactly the orbit closure test.

For an affirmative answer over characteristic zero, the rank cannot
increase on reduction. Every restriction to at most \(r\) coordinates
passes before reduction. All these restrictions therefore pass
after reduction away from the \emph{same} membership integer for this
map. Now choose \(I\) over the residue field and apply the recovery
above. For a negative answer of rank at most \(r\), choose \(I\)
in characteristic zero. The failed test on that coordinate restriction
persists away from its nonmembership integer and prevents membership
of the full polynomial. Restriction does not increase coefficient
height. For rank above \(r\) preserve one nonzero \((r+1)\)-minor
of \(J_g\). Its entries have absolute value at most \(n2^H\), so
its logarithmic cost is \(O((r+1)(H+\log_2(2n)))\).
There are \(O(N^2)\) tests per polynomial. Multiplying the indicated
integers and applying Lemma~\ref{lem:small-prime-avoidance} proves
the assertions.
\end{proof}

\clearpage
\def\chaptermarktext{References}
\phantomsection
\addcontentsline{toc}{part}{References}
\begingroup\small\microtypesetup{protrusion=false}

\endgroup
\end{document}